\documentclass[11pt]{article}
\usepackage[a4paper,left=27mm,right=27mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[LGR,T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{textcomp}
\usepackage[english]{babel}
\usepackage{textalpha}
\usepackage{amsmath,amssymb}
\usepackage[nointegrals]{wasysym}
\usepackage{etoolbox,newunicodechar,needspace,array,longtable,booktabs,multirow,graphicx,trimclip,adjustbox,pdflscape}
\usepackage{tikz}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage[unicode,colorlinks=true,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage{bookmark}
\usepackage[user,abspage,lastpage]{zref}
\usepackage{multicol}
\input{glyphtounicode}\pdfgentounicode=1
\usepackage{glyphsource}
\definecolor{Ink}{HTML}{182D3E}\definecolor{Sea}{HTML}{185966}\definecolor{Ochre}{HTML}{88471F}\definecolor{Hairline}{HTML}{A8BCC0}\definecolor{Faint}{HTML}{8A9AA3}
\newcommand{\Pre}{Khwarizmi-}
\hypersetup{pdflinkmargin=0pt,pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdfinfoomitdate=1 \pdftrailerid{} \pdfsuppressptexinfo=15

\makeatletter
\newcommand{\Uni}[2]{\ifmmode\text{\Real{#1}{#2}}\else\Real{#1}{#2}\fi}
\newcommand{\Real}[2]{\leavevmode\pdfliteral page{/Span<</ActualText<FEFF#1>>>BDC}#2\pdfliteral page{EMC}}
\newcommand{\DotB}[1]{\setbox0\hbox{#1}\rlap{\hbox to\wd0{\hss\raisebox{-.52ex}{.}\hss}}#1}
\newcommand{\BrB}[1]{\setbox0\hbox{#1}\rlap{\hbox to\wd0{\hss\raisebox{-1.45ex}{\u{}}\hss}}#1}
\newcommand{\Ast}[1]{{\normalfont\upshape#1}}
\newcommand{\Vulg}[2]{\textsuperscript{#1}\kern-.1em/\kern-.12em\textsubscript{#2}}
\newcommand{\Asterism}{\raisebox{-.35ex}{\shortstack{\(\ast\)\\[-.9ex]\(\ast\,\ast\)}}}
\newdimen\Sc@dim
\newcommand{\ScaleText}[1]{\Sc@dim=#1\dimexpr\f@size\p@\relax\Sc@dim=2\Sc@dim\Sc@cnt=\numexpr\Sc@dim/65536\relax\Sc@dim=.5\dimexpr\Sc@cnt\p@\relax\fontsize{\strip@pt\Sc@dim}{\f@baselineskip}\selectfont}
\newcount\Sc@cnt
\newcommand{\RtoL}[1]{\leavevmode{\GS@rtltrue\beginR#1\endR}}
\newcommand{\AR}[1]{\leavevmode{\ScaleText{1.14}\GlyphFace{AR}\GS@rtltrue\beginR#1\GS@flush\endR}}
\newcommand{\Wd}[2]{\leavevmode\begingroup\GlyphFace{#1}\ifcsname GS@u@#1@\detokenize{#2}\endcsname\edef\GS@word{\csname GS@u@#1@\detokenize{#2}\endcsname}\else\def\GS@word{#2}\fi\GS@flush\endgroup}
\newcommand{\WK}[3]{\expandafter\gdef\csname GS@u@#1@\detokenize{#2}\endcsname{#3}}
\newcommand{\Gr}[1]{{\fontencoding{LGR}\selectfont\hyphenchar\font=-1 #1}}
\DeclareFontFamily{U}{eur}{\skewchar\font'177}\DeclareFontShape{U}{eur}{m}{n}{<-6>eurm5<6-8>eurm7<8->eurm10}{}
\newcommand{\ThetaTwo}{{\fontencoding{U}\fontfamily{eur}\fontseries{m}\fontshape{n}\selectfont\char35}}
\newcommand{\Over}[1]{\leavevmode\vbox{\hrule\@height.4\p@\kern1.1\p@\hbox{#1}}}
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=\Pre#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\Needspace{5\baselineskip}\noindent{\large\bfseries\color{Ink}#1}\par\nobreak\smallskip}
\newcommand{\OtherKey}{\Cur\PgMarks}\newmarks\FolMarks\newmarks\PgMarks\newmarks\UnMarks\newif\ifFirstPage
\newcommand{\WorkKey}{}\newcommand{\WorkName}{}\newcommand{\WorkLangs}{}\newcommand{\Here}{en}\newcommand{\Other}{en}
\def\L@ar{Arabic}\def\L@la{Latin}\def\L@en{English}\def\L@de{German}\def\L@it{Italian}
\newcommand{\LangName}[1]{\csname L@#1\endcsname}
\newcommand{\OpenWork}[3]{\clearpage\renewcommand{\OtherKey}{\Cur\PgMarks}\renewcommand{\WorkKey}{#1}\renewcommand{\WorkName}{#2}\renewcommand{\WorkLangs}{#3}}
\newcommand{\Enter}[2]{\clearpage\renewcommand{\Here}{#1}\renewcommand{\Other}{#2}\setcounter{footnote}{0}\marks\UnMarks{}}
\newcommand{\Cur}[1]{\ifFirstPage\firstmarks#1\else\topmarks#1\fi}
\newcommand{\HeadLine}[2]{\vbox{\hbox to\textwidth{\normalfont\sffamily\footnotesize\color{Ink}\Go{cover}{\bfseries al-Khwārizmī}\quad #1\hfil #2}\kern4pt\Rule}}
\newcommand{\OtherLinks}[1]{\@for\LC:=\WorkLangs\do{\ifx\LC\Here\else\edef\@tempa{\WorkKey-\LC-#1}\zref@ifrefundefined{\@tempa}{}{\quad\Go{\@tempa}{\LangName{\LC}}}\fi}}
\newcommand{\UnitWord}{\if\relax\detokenize\expandafter{\firstmarks\UnMarks}\relax\else\enspace\textcolor{Hairline}{/}\enspace\firstmarks\UnMarks\fi}
\def\ps@text{\def\@oddhead{\HeadLine{\WorkName\enspace\textcolor{Hairline}{/}\enspace\LangName{\Here}\UnitWord}{\GoContents\quad\textcolor{Hairline}{\textbar}\enspace p.~\Cur\PgMarks\OtherLinks{\OtherKey}}}\let\@evenhead\@oddhead\def\@oddfoot{\Foot}\let\@evenfoot\@oddfoot}
\def\ps@textfirst{\ps@text\def\@oddhead{\HeadLine{\WorkName\enspace\textcolor{Hairline}{/}\enspace\LangName{\Here}}{\GoContents}}}
\def\ps@guide{\def\@oddhead{\HeadLine{}{\Go{contents}{Contents}\GuideLinks}}\let\@evenhead\@oddhead\def\@oddfoot{\Foot}\let\@evenfoot\@oddfoot}
\newcommand{\GuideLinks}{}
\newcommand{\GoContents}{\zref@ifrefundefined{contents-\WorkKey}{\Go{contents}{Contents}}{\Go{contents-\WorkKey}{Contents}}}
\newcommand{\Foot}{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}
\long\def\@makefntext#1{\lineskiplimit=1.2pt\lineskip=2pt\noindent\hangindent=1.7em\hangafter=1 \hb@xt@1.7em{\hss\@makefnmark\kern.35em}#1}
\makeatother
\newcommand{\SideR}[1]{\vbox to 0pt{\vss\hbox to\hsize{\hfil\rlap{\hskip 4.5mm\normalfont\sffamily\footnotesize #1}}\kern\dp\strutbox}}
\newcommand{\SideL}[1]{\vbox to 0pt{\vss\hbox to\hsize{\llap{\normalfont\sffamily\footnotesize #1\hskip 4.5mm}\hfil}\kern\dp\strutbox}}
\newcommand{\Pg}[1]{\leavevmode\strut\AtKey{\WorkKey-\Here-#1}\marks\PgMarks{#1}\vadjust{\SideR{\GoX{\WorkKey-\Other-#1}{#1}}}}

\newcommand{\BkPre}{}
\newcommand{\LangTitle}[4]{\noindent\Drop{\WorkKey-\Here-start}{0}{\BkPre#4}\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\raggedright\noindent #2\par}\vskip 5pt{\large\noindent\raggedright #3\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\ChHead}[4]{\par\addvspace{20pt plus 6pt minus 4pt}\Needspace{6\baselineskip}\noindent\Drop{\WorkKey-\Here-#1}{1}{#3}\marks\UnMarks{\unexpanded{#4}}{\Large\bfseries\color{Ink}\raggedright\strut#2\par}\nobreak\vskip 7pt\nobreak}
\newcommand{\ShHead}[4]{\par\addvspace{15pt plus 5pt minus 3pt}\Needspace{5\baselineskip}\noindent\Drop{\WorkKey-\Here-#1}{2}{#3}\marks\UnMarks{\unexpanded{#4}}{\large\bfseries\color{Ink}\raggedright\strut#2\par}\nobreak\vskip 5pt\nobreak}
\newcommand{\Un}[1]{\par\noindent\AtKey{\WorkKey-\Here-u#1}\vadjust{\SideL{\scriptsize\Go{\WorkKey-\Other-u#1}{\textcolor{Faint}{#1}}}}}
\newcommand{\Note}[1]{\footnote{#1}}
\newcommand{\Fig}[1]{\par\addvspace{10pt plus 3pt}\noindent\hbox to\linewidth{\hfil#1\hfil}\par\addvspace{12pt plus 3pt}}
\newcommand{\LatinHyphens}{\ifcsname l@latin\endcsname\language\csname l@latin\endcsname\fi\lefthyphenmin=2 \righthyphenmin=2 }
\newcommand{\EnglishHyphens}{\ifcsname l@english\endcsname\language\csname l@english\endcsname\fi\lefthyphenmin=2 \righthyphenmin=3 }
\newcommand{\GermanHyphens}{\ifcsname l@ngerman\endcsname\language\csname l@ngerman\endcsname\fi\lefthyphenmin=2 \righthyphenmin=2 }
\makeatletter\newcommand{\EndRtl}{\GS@rtlfalse\def\GS@rpar{}}\makeatother
\newcommand{\Work}[2]{\par\noindent\hangindent=1.4em\hangafter=1 \AtKey{w-#1}#2\par\vskip 3pt}
\newcommand{\Cell}[2]{\vtop{\hsize=#1\parindent=0pt\raggedright\strut#2\strut}}
\newcommand{\CPage}[1]{\hbox to 14mm{\hfil\if\relax\detokenize{#1}\relax\textcolor{Hairline}{–}\else\Go{#1}{\PageFor{#1}}\fi}}
\newcommand{\GRow}[4]{\par\noindent\hbox to\linewidth{\Cell{38mm}{\emph{#1}}\hskip3mm\Cell{34mm}{#2}\hskip3mm\Cell{44mm}{#3}\hskip3mm\Cell{30mm}{#4}\hfil}\par\vskip 1.5pt\Rule\vskip 1.5pt}
\newcommand{\MRow}[3]{\par\noindent\hbox to\linewidth{\Cell{12mm}{#1}\hskip3mm\Cell{68mm}{#2}\hskip4mm\Cell{68mm}{#3}\hfil}\par\vskip 1pt\Rule\vskip 1pt}
\makeatletter
\newcommand{\PrMark}[1]{\nobreak\hbox{\textsuperscript{\normalfont\footnotesize#1)}}}
\newcommand{\PrText}[3]{\begingroup\def\@thefnmark{}\long\def\@makefntext##1{\normalfont\footnotesize\noindent\hangindent=1.7em\hangafter=1 ##1}\@footnotetext{\hbox to 1.7em{#1)\hss}{\sffamily\scriptsize[#2]}\enspace #3}\endgroup}
\makeatother
\newcommand{\PrNote}[3]{\PrMark{#1}\PrText{#1}{#2}{#3}}
\newcommand{\Name}[1]{\textls[60]{#1}}
\newcommand{\Mg}[1]{\leavevmode\vadjust{\SideL{\scriptsize\textcolor{Faint}{#1}}}}
\newcommand{\Vm}[2]{\textsuperscript{\hyperlink{zi-v-#1-#2}{\textcolor{Faint}{#2}}}}
\newcommand{\Vn}[2]{\hypertarget{zi-v-#1-#2}{}\textsuperscript{#2}\,}
\newcommand{\AppP}[1]{{\sffamily\bfseries\scriptsize p.~#1}\enspace}
\newcommand{\Appar}[1]{\par\addvspace{4pt}{\noindent\hbox to 22mm{\color{Hairline}\leaders\hrule height .4pt\hfil}\par\nobreak\vskip 2pt\noindent\footnotesize\emergencystretch=3em #1\par}\addvspace{4pt}}
\newcommand{\LCen}[1]{\par\addvspace{5pt plus 2pt}{\leftskip=0pt plus 1fil\rightskip=0pt plus 1fil\parfillskip=0pt\noindent#1\par}\addvspace{5pt plus 2pt}}
\newcommand{\Colm}[2]{\par\addvspace{5pt}\noindent{\sffamily\scriptsize\color{Ochre}[#1]}\enspace #2\par}
\newcommand{\Entry}[1]{\par{\parskip=1.5pt plus .5pt\relax\noindent\hangindent=1.5em\hangafter=1 #1\par}}
\newcommand{\TTab}[3]{\par\addvspace{6pt plus 2pt}\noindent#1\hbox to\linewidth{\hfil\adjustbox{max width=.97\linewidth}{\small\begin{tabular}{@{}#2@{}}#3\end{tabular}}\hfil}\par\addvspace{6pt plus 2pt}}
\newcommand{\Sum}[1]{\vbox{\offinterlineskip\halign{\hfil##\cr\noalign{\hrule height .35pt\kern 2pt}\strut#1\cr}}}
\newcommand{\Stk}[2]{\begin{tabular}[b]{@{}c@{}}{\tiny #1}\\[-4pt]#2\end{tabular}}
\newcommand{\FracT}[2]{\ensuremath{\displaystyle\frac{\text{#1}}{\text{#2}}}}
\newcommand{\CaseFrac}[2]{\ensuremath{\textstyle\frac{\text{\scriptsize #1}}{\text{\scriptsize #2}}}}
\newcommand{\SmallStack}[2]{\begin{tabular}[c]{@{}c@{}}\footnotesize #1\\[-4pt]\footnotesize #2\end{tabular}}
\newsavebox{\TPbox}\newcommand{\ZTn}{}\newcommand{\ZTkey}{}\newcommand{\ZV}{{\color{Hairline}\vrule width .5pt}}\newcommand{\ZH}{\noalign{{\color{Hairline}\hrule height .6pt}\vskip .8pt}}
\newcommand{\Z}{\phantom{0}}
\newcommand{\Fit}[3]{\scalebox{#1}{\parbox[t]{#2}{\centering #3}}}
\newcommand{\ZC}[1]{\par{\centering\small #1\par}\vskip 3pt}
\newenvironment{ZTab}[4]{\clearpage\gdef\ZTn{#1}\gdef\ZTkey{#3\marks\UnMarks{#4}}\begin{lrbox}{\TPbox}\begin{minipage}[t]{#2}\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}\setlength{\tabcolsep}{0pt}\renewcommand{\arraystretch}{1.13}}%
 {\end{minipage}\end{lrbox}\noindent\ZTkey\Pg{\ZTn}\par\nobreak\vskip-\baselineskip\noindent\hbox to\linewidth{\hfil\adjustbox{min width=\linewidth,max width=\linewidth,max totalheight=.965\textheight}{\usebox{\TPbox}}\hfil}\par}
\newcommand{\TabStart}{\clearpage\newgeometry{left=15mm,right=17mm,top=20mm,bottom=17mm,headheight=16pt,headsep=9pt,footskip=20pt}\setcounter{footnote}{0}\let\CurOld\Cur\let\Cur\firstmarks}
\newcommand{\TabEnd}{\clearpage\restoregeometry\let\Cur\CurOld}
\newcommand{\ZL}{\raggedright\hspace*{.8mm}}\newcommand{\EH}[2]{\vtop to0pt{}\hbox to#1{\hss\parbox[b]{\dimexpr#1-1.6mm\relax}{\centering\hyphenpenalty=10000\exhyphenpenalty=10000 #2}\hss}}
\IfFileExists{figures.tex}{\input{figures}}{}
\def\SuAries{\Ast{\aries}}
\makeatletter
\newcommand{\UA}[1]{\leavevmode\AtKey{\WorkKey-\Here-u#1}}
\newcommand{\Lf}[1]{\leavevmode\strut\textcolor{Ochre}{\textbar}\kern.12em\vadjust{\SideL{\textcolor{Ochre}{#1}}}}
\newcommand{\LfFirst}[1]{\leavevmode\strut\vadjust{\SideL{\textcolor{Ochre}{#1}}}}
\newcommand{\Nt}[1]{\leavevmode\AtKey{\WorkKey-\Here-n#1}\textsuperscript{\normalfont\sffamily\hyperlink{\WorkKey-note-#1}{\textcolor{Sea}{#1}}}}
\newcommand{\Gap}{\hbox{.\kern.28em.\kern.28em.\kern.28em.}}
\newcommand{\Bn}[2]{\textsuperscript{(1)}\begingroup\def\@thefnmark{}\long\def\@makefntext##1{\normalfont\footnotesize\noindent\hangindent=1.7em\hangafter=1 ##1}\@footnotetext{\hbox to 1.7em{(1)\hss}{\sffamily\scriptsize[#1]}\enspace #2}\endgroup}
\makeatother
\newcommand{\Br}[1]{\ensuremath{\overline{\mbox{#1}}}}
\newcommand{\Ital}[1]{{\ifcsname l@italian\endcsname\language\csname l@italian\endcsname\fi #1}}
\newcommand{\LA}[1]{{\LatinHyphens #1}}
\newcommand{\MsTag}{{\sffamily\footnotesize\color{Ochre}Ms}~}\newcommand{\MsHas}[1]{\quad\MsTag«\LA{#1}»}\newcommand{\MsSame}{\quad\MsTag the same}
\newcommand{\NRow}[6]{\par\noindent\begin{minipage}{\linewidth}\vskip 3.6pt\small\AtKey{ar-note-#1}\makebox[.055\linewidth][l]{\sffamily\color{Ochre}#1}\makebox[.115\linewidth][l]{\sffamily\footnotesize #2}%
 \parbox[t]{.695\linewidth}{\raggedright\strut«\LA{#3}»#4\quad #5\strut}\hfill\parbox[t]{.115\linewidth}{\raggedleft\sffamily\footnotesize\strut #6\strut}\vskip 3.6pt\end{minipage}\par\nointerlineskip\Rule}
\newcommand{\CRow}[4]{\par\noindent\hbox to\linewidth{\vtop{\hsize=112mm\parindent=0pt\raggedright\strut#1\par{\small\itshape #2\strut\par}}\hfil\CPage{#3}\CPage{#4}}\par\vskip 2pt\Rule\vskip 2pt}
\newcommand{\PgE}[1]{\leavevmode\strut\AtKey{\WorkKey-\Here-#1}\marks\PgMarks{#1}\vadjust{\SideR{\textcolor{Faint}{#1}}}}
\newcommand{\PgN}[1]{}
\newcommand{\Fol}[1]{\leavevmode\AtKey{\WorkKey-\Here-f#1}\marks\FolMarks{#1}\vadjust{\SideL{\scriptsize\Go{\WorkKey-\Other-#1}{(#1)}}}}
\newcommand{\NoteAgain}[1]{\footnotemark[#1]}
\newcommand{\Place}[1]{\par\addvspace{11pt plus 3pt minus 2pt}\Needspace{4\baselineskip}{\centering #1\par}\nobreak\vskip 4pt\nobreak\noindent\ignorespaces}
\newcommand{\ArPar}[1]{\par\addvspace{5pt}{\leftskip=7mm\rightskip=7mm\widowpenalty=10000\clubpenalty=10000 \begin{RightToLeft}{AR}\noindent\ScaleText{1.14}#1\end{RightToLeft}}\par\addvspace{5pt}}
\newcommand{\ArVerse}[3]{\par\noindent#1\hbox to\linewidth{\hfil\hbox to 60mm{\hfil\AR{#3}}\hskip 8mm\hbox to 60mm{\hfil\AR{#2}}\hfil}\par}
\newcommand{\SkVerse}[3]{\par\noindent#1\hskip 14mm #2\par\nobreak\noindent\hskip 24mm #3\par}
\newcommand{\Disp}[1]{\par\noindent\hskip 14mm #1\par}
\newcommand{\NPar}{\par\hangindent=1.35em\hangafter=0\noindent\ignorespaces}

\newcommand{\NLead}{\lineskiplimit=1pt\lineskip=2pt }
\makeatletter
\newcommand{\GoX}[2]{\zref@ifrefundefined{#1}{#2}{\Go{#1}{#2}}}
\newcommand{\GoA}[2]{\zref@ifrefundefined{ro-ar-#1}{\zref@ifrefundefined{ro-en-f#1}{#2}{\Go{ro-en-f#1}{#2}}}{\Go{ro-ar-#1}{#2}}}
\newcommand{\OvR}[1]{\GS@flush\leavevmode\vbox{\hrule\@height.4\p@\kern1.5\p@\hbox{\beginR#1\GS@flush\endR}}}
\newcommand{\Dd}[2]{\GS@flush\leavevmode\setbox\@tempboxa\hbox{#2\GS@flush}\hbox{\if a#1\rlap{\hbox to\wd\@tempboxa{\hss\raisebox{1.78ex}{\shortstack{\Dt\\[-.42ex]\Dt\kern.16em\Dt}}\hss}}\else\rlap{\hbox to\wd\@tempboxa{\hss\raisebox{-.72ex}{\ifcase#1\or\Dt\or\Dt\kern.16em\Dt\or\Dt\kern.13em\Dt\kern.13em\Dt\fi}\hss}}\fi\box\@tempboxa}}
\makeatother
\newcommand{\Dt}{\vrule width.115em height.115em depth0pt\relax}
\newcommand{\Kop}{\raisebox{-.262em}{\rotatebox[origin=c]{180}{h}}}
\newcommand{\HalfSign}{\kern.03em\tikz[baseline=0pt]{\draw[line width=.075em,line cap=round](.27em,.66em)..controls(.02em,.64em)and(-.02em,.42em)..(.16em,.33em)..controls(.38em,.22em)and(.36em,.0em)..(.13em,-.03em);}\kern.05em}
\newcommand{\Strk}[1]{\setbox0\hbox{#1}\rlap{\hbox to\wd0{\hss\raisebox{.32ex}{\'{}}\hss}}#1}
\newcommand{\EdTag}[1]{{\sffamily\scriptsize\color{Ochre}#1.}\enspace}
\newcommand{\DispC}[1]{\par\addvspace{7pt plus 2pt}{\centering #1\par}\addvspace{7pt plus 2pt}}
\newcommand{\RkTab}[1]{\par\addvspace{9pt plus 2pt}\noindent\hbox to\linewidth{\hfil#1\hfil}\par\addvspace{10pt plus 2pt}}
\newcommand{\NumAr}[2]{\par\noindent\hbox to\linewidth{\hfil\AR{#2}\hskip 9mm\hbox to 14mm{#1\hfil}}\par}
\newcommand{\NumLine}[2]{\par{\noindent\hangindent=13mm\hangafter=1\hbox to 13mm{\hskip 4mm #1\hfil}#2\par}}
\newcommand{\ShortRule}{\par\nobreak\vskip 5pt\noindent\hbox to\linewidth{\hfil{\color{Hairline}\vrule height.4pt width 24mm}\hfil}\par\nobreak\vskip 4pt}
\newcommand{\VerseBlock}[1]{\par\addvspace{6pt}{\parskip=0pt\leftskip=14mm\noindent #1\par}\addvspace{6pt}}\newcommand{\VL}{\par\noindent}
\newcommand{\Quot}[1]{\par\addvspace{5pt plus 2pt}{\leftskip=7mm\rightskip=7mm\noindent #1\par}\addvspace{5pt plus 2pt}}
\newcommand{\ListItem}[1]{\par{\parskip=2pt plus 1pt\leftskip=7mm\noindent\hangindent=1.4em\hangafter=1 #1\par}}
\newenvironment{IxCols}{\begin{multicols}{2}\small\raggedright\parskip=0pt\hyphenpenalty=200 \interlinepenalty=10000 }{\end{multicols}}
\newcommand{\IxMain}[2]{\par\noindent\hangindent=1.6em\hangafter=1 #1\enspace #2\par}
\newcommand{\IxSub}[2]{\par\noindent\hskip .8em\hangindent=2.4em\hangafter=1 #1\enspace #2\par}
\newcommand{\IxHead}[1]{\par\noindent #1\par\nobreak}
\newcommand{\IxGap}{\par\addvspace{6pt plus 2pt}}
\newcommand{\PLink}[2]{\Go{#1}{#2\enspace p.~\PageFor{#1}}}
\newcommand{\PartName}[1]{\par\vskip 9pt\noindent\Series{#1}\par\vskip 4pt\Rule}
\newcommand{\Choice}[3]{\par\vskip 3pt\noindent\hbox to\linewidth{\vtop{\hsize=105mm\parindent=0pt\raggedright\leavevmode{\large\strut\textcolor{Ink}{#1}}\par\vskip 1pt{\small\strut#2\strut\par}}\hfil\vtop{\hsize=46mm\parindent=0pt\raggedleft\sffamily\small\leavevmode\strut#3}}\par\vskip 2pt\Rule}
\newcommand{\PartPage}[3]{\clearpage\pagestyle{guide}\noindent\AtKey{#1}\bookmark[dest=\Pre#1,level=-1]{#2}#3}
\newcommand{\CPart}[2]{\par\addvspace{16pt}\needspace{8\baselineskip}\noindent\AtKey{contents-#1}\Series{#2}\par\vskip 4pt}
\newcommand{\CWork}[3]{\par\addvspace{11pt}\needspace{6\baselineskip}\noindent\AtKey{contents-#1}\hbox to\linewidth{{\large\color{Ink}#2}\hfil{\sffamily\footnotesize\bfseries\color{Ink}#3}}\par\nobreak\vskip 3pt\Rule\nobreak\vskip 2pt}
\newcommand{\CSub}[1]{\par\addvspace{6pt}\needspace{3\baselineskip}\noindent{\bfseries\color{Ink}#1}\par\nobreak\vskip 2pt\nobreak}
\newcommand{\CHd}[1]{\hbox to 14mm{\hfil#1}}
\newdimen\CWid \CWid=121mm
\newcommand{\CLine}[3]{\par\noindent\hbox to\linewidth{\vtop{\hsize=\CWid\parindent=0pt\raggedright\hangindent=1.4em\hangafter=1\strut#1\if\relax\detokenize{#2}\relax\else\ {\small\itshape #2}\fi\strut}\hfil#3}\par}
\newcommand{\SRow}[2]{\par\noindent\hbox to\linewidth{\Cell{46mm}{#1}\hskip5mm\vtop{\hsize=105mm\parindent=0pt\strut#2\strut}\hfil}\par\vskip 2pt\Rule\vskip 2pt}
\newcommand{\GBase}[6]{\par\noindent\hbox to\linewidth{\Cell{29mm}{\if\relax\detokenize{#1}\relax–\else#1\fi\if\relax\detokenize{#2}\relax\else\ \emph{#2}\fi}\hskip2mm\Cell{31mm}{#3}\hskip2mm\Cell{29mm}{#4}\hskip2mm\Cell{31mm}{#5}\hskip2mm\Cell{26mm}{\footnotesize #6}\hfil}\par}
\newcommand{\GFive}[6]{\GBase{#1}{#2}{#3}{#4}{#5}{#6}\vskip 1pt\Rule\vskip 1pt}
\newcommand{\GFiveN}[7]{\GBase{#1}{#2}{#3}{#4}{#5}{#6}\nobreak\noindent\hskip31mm\vtop{\hsize=123mm\parindent=0pt\footnotesize\raggedright\color{Ink}#7\strut}\par\vskip 1pt\Rule\vskip 1pt}
\newcommand{\MisP}[3]{\par\noindent\hangindent=1.6em\hangafter=1 \makebox[1.6em][l]{}\kern-1.6em#1\enspace #2\enspace\textcolor{Faint}{\(\to\)}\enspace #3\par}
\newcommand{\PgA}[1]{\leavevmode\strut\AtKey{\WorkKey-\Here-#1}\marks\PgMarks{#1}\vadjust{\SideR{\Go{\WorkKey-\Other-f#1}{#1}}}}
\newcommand{\PgAF}[1]{\par\noindent\PgA{#1}\par\nobreak\vskip-\baselineskip}
\newenvironment{ArabicText}{\begin{RightToLeft}{AR}\fontsize{14}{23.5}\selectfont\parindent=1.7em\parskip=3pt plus 1.5pt\emergencystretch=4em\relax}{\end{RightToLeft}}
\newcommand{\ArStar}{\unskip\nobreak\hskip.6em\LR{\raisebox{-.1ex}{\(\ast\)}}\hskip.6em plus .2em\relax}
\makeatletter
\newcommand{\OvS}{\leaders\hrule\@height\dimexpr.8\dimexpr\f@size\p@\relax+1.9\p@\relax\@depth-\dimexpr.8\dimexpr\f@size\p@\relax+1.5\p@\relax\hskip.3em plus .16em minus .06em\relax}
\newcommand{\FL}[1]{#1\GS@flush}\newcommand{\FS}{\kern.12em}
\makeatother
\newcommand{\ArHead}[4]{\par\addvspace{18pt plus 5pt minus 3pt}\Needspace{6\baselineskip}{\color{Ink}\leftskip=0pt plus 1fil\rightskip=0pt plus 1fil\parfillskip=0pt\fontsize{18}{28}\selectfont\noindent\Drop{\WorkKey-\Here-#1}{1}{#2}\marks\UnMarks{#3}#4\par}\nobreak\vskip 7pt\nobreak}
\newcommand{\ArRun}[3]{\par\addvspace{13pt plus 4pt minus 2pt}\Needspace{4\baselineskip}\noindent\Drop{\WorkKey-\Here-#1}{1}{#2}\marks\UnMarks{#3}\ignorespaces}
\newcommand{\ArCen}[2]{{\color{Ink}\leftskip=0pt plus 1fil\rightskip=0pt plus 1fil\parfillskip=0pt\fontsize{#1}{\dimexpr#1pt*17/10\relax}\selectfont\noindent#2\par}}
\newcommand{\MisA}[3]{\par\noindent\hbox to 8mm{\Go{ro-ar-#1}{#1}\hfil}\AR{#2}\enspace\textcolor{Faint}{\(\to\)}\enspace\AR{#3}\par}
\newcommand{\CoverArabic}{}\newcommand{\RosenMade}{}\newcommand{\LiteratureList}{}

\newunicodechar{ā}{\Uni{0101}{\={a}}}
\newunicodechar{ū}{\Uni{016B}{\={u}}}
\newunicodechar{ō}{\Uni{014D}{\={o}}}
\newunicodechar{ē}{\Uni{0113}{\={e}}}
\newunicodechar{Ā}{\Uni{0100}{\={A}}}
\newunicodechar{Ī}{\Uni{012A}{\={I}}}
\newunicodechar{Ū}{\Uni{016A}{\={U}}}
\newunicodechar{Ō}{\Uni{014C}{\={O}}}
\newunicodechar{Ē}{\Uni{0112}{\={E}}}
\newunicodechar{ī}{\Uni{012B}{\=\i}}
\newunicodechar{ḥ}{\Uni{1E25}{\DotB{h}}}
\newunicodechar{Ḥ}{\Uni{1E24}{\DotB{H}}}
\newunicodechar{ṣ}{\Uni{1E63}{\DotB{s}}}
\newunicodechar{Ṣ}{\Uni{1E62}{\DotB{S}}}
\newunicodechar{ṭ}{\Uni{1E6D}{\DotB{t}}}
\newunicodechar{Ṭ}{\Uni{1E6C}{\DotB{T}}}
\newunicodechar{ḍ}{\Uni{1E0D}{\DotB{d}}}
\newunicodechar{Ḍ}{\Uni{1E0C}{\DotB{D}}}
\newunicodechar{ẓ}{\Uni{1E93}{\DotB{z}}}
\newunicodechar{Ẓ}{\Uni{1E92}{\DotB{Z}}}
\newunicodechar{ṇ}{\Uni{1E47}{\DotB{n}}}
\newunicodechar{ḳ}{\Uni{1E33}{\DotB{k}}}
\newunicodechar{Ḳ}{\Uni{1E32}{\DotB{K}}}
\newunicodechar{ṛ}{\Uni{1E5B}{\DotB{r}}}
\newunicodechar{Ẹ}{\Uni{1EB8}{\DotB{E}}}
\newunicodechar{ọ}{\Uni{1ECD}{\DotB{o}}}
\newunicodechar{ḅ}{\Uni{1E05}{\DotB{b}}}
\newunicodechar{ạ}{\Uni{1EA1}{\DotB{a}}}
\newunicodechar{ǵ}{\Uni{01F5}{\'{g}}}
\newunicodechar{Ǵ}{\Uni{01F4}{\'{G}}}
\newunicodechar{ĕ}{\Uni{0115}{\u{e}}}
\newunicodechar{Ĕ}{\Uni{0114}{\u{E}}}
\newunicodechar{ŏ}{\Uni{014F}{\u{o}}}
\newunicodechar{ŭ}{\Uni{016D}{\u{u}}}
\newunicodechar{ĭ}{\Uni{012D}{\u{\i}}}
\newunicodechar{ṅ}{\Uni{1E45}{\.{n}}}
\newunicodechar{ṡ}{\Uni{1E61}{\.{s}}}
\newunicodechar{ġ}{\Uni{0121}{\.{g}}}
\newunicodechar{Ġ}{\Uni{0120}{\.{G}}}
\newunicodechar{ṯ}{\Uni{1E6F}{\b{t}}}
\newunicodechar{ḏ}{\Uni{1E0F}{\b{d}}}
\newunicodechar{Ḏ}{\Uni{1E0E}{\b{D}}}
\newunicodechar{ḫ}{\Uni{1E2B}{\BrB{h}}}
\newunicodechar{Ḫ}{\Uni{1E2A}{\BrB{H}}}
\newunicodechar{ǹ}{\Uni{01F9}{\`{n}}}
\newunicodechar{ǧ}{\Uni{01E7}{\v{g}}}
\newunicodechar{ı}{\Uni{0131}{\i}}
\newunicodechar{ŋ}{\Uni{014B}{\ng}}
\newunicodechar{ʿ}{\Uni{02BF}{\textquoteleft}}
\newunicodechar{ʾ}{\Uni{02BE}{\textquoteright}}
\newunicodechar{‛}{\Uni{201B}{\textquoteleft}}
\newunicodechar{ʹ}{\Uni{02B9}{\ensuremath{'}}}
\newunicodechar{′}{\Uni{2032}{\ensuremath{'}}}
\newunicodechar{″}{\Uni{2033}{\ensuremath{''}}}
\newunicodechar{‴}{\Uni{2034}{\ensuremath{'''}}}
\newunicodechar{⁗}{\Uni{2057}{\ensuremath{''''}}}
\newunicodechar{°}{\Uni{00B0}{\textdegree}}
\newunicodechar{−}{\Uni{2212}{\ensuremath{-}}}
\newunicodechar{×}{\Uni{00D7}{\ensuremath{\times}}}
\newunicodechar{±}{\Uni{00B1}{\ensuremath{\pm}}}
\newunicodechar{∓}{\Uni{2213}{\ensuremath{\mp}}}
\newunicodechar{÷}{\Uni{00F7}{\ensuremath{\div}}}
\newunicodechar{·}{\Uni{00B7}{\textperiodcentered}}
\newunicodechar{∗}{\Uni{2217}{\ensuremath{\ast}}}
\newunicodechar{†}{\Uni{2020}{\textdagger}}
\newunicodechar{…}{\Uni{2026}{\ldots}}
\newunicodechar{√}{\Uni{221A}{\ensuremath{\surd}}}
\newunicodechar{≈}{\Uni{2248}{\ensuremath{\approx}}}
\newunicodechar{≥}{\Uni{2265}{\ensuremath{\geq}}}
\newunicodechar{≤}{\Uni{2264}{\ensuremath{\leq}}}
\newunicodechar{⟨}{\Uni{27E8}{\ensuremath{\langle}}}
\newunicodechar{⟩}{\Uni{27E9}{\ensuremath{\rangle}}}
\newunicodechar{⁄}{\Uni{2044}{\textfractionsolidus}}
\newunicodechar{⁂}{\Uni{2042}{\Asterism}}
\newunicodechar{☾}{\Uni{263E}{\Ast{\leftmoon}}}
\newunicodechar{☽}{\Uni{263D}{\Ast{\rightmoon}}}
\newunicodechar{⊙}{\Uni{2299}{\Ast{\astrosun}}}
\newunicodechar{☉}{\Uni{2609}{\Ast{\astrosun}}}
\newunicodechar{♈}{\Uni{2648}{\Ast{\aries}}}
\newunicodechar{♉}{\Uni{2649}{\Ast{\taurus}}}
\newunicodechar{♊}{\Uni{264A}{\Ast{\gemini}}}
\newunicodechar{♋}{\Uni{264B}{\Ast{\cancer}}}
\newunicodechar{♌}{\Uni{264C}{\Ast{\leo}}}
\newunicodechar{♍}{\Uni{264D}{\Ast{\virgo}}}
\newunicodechar{♎}{\Uni{264E}{\Ast{\libra}}}
\newunicodechar{♏}{\Uni{264F}{\Ast{\scorpio}}}
\newunicodechar{♐}{\Uni{2650}{\Ast{\sagittarius}}}
\newunicodechar{♑}{\Uni{2651}{\Ast{\capricornus}}}
\newunicodechar{♒}{\Uni{2652}{\Ast{\aquarius}}}
\newunicodechar{♓}{\Uni{2653}{\Ast{\pisces}}}
\newunicodechar{♀}{\Uni{2640}{\Ast{\female}}}
\newunicodechar{♂}{\Uni{2642}{\Ast{\male}}}
\newunicodechar{♃}{\Uni{2643}{\Ast{\jupiter}}}
\newunicodechar{♄}{\Uni{2644}{\Ast{\saturn}}}
\newunicodechar{☿}{\Uni{263F}{\Ast{\mercury}}}
\newunicodechar{☊}{\Uni{260A}{\Ast{\ascnode}}}
\newunicodechar{☋}{\Uni{260B}{\Ast{\descnode}}}
\newunicodechar{⁰}{\Uni{2070}{\textsuperscript{0}}}
\newunicodechar{¹}{\Uni{00B9}{\textsuperscript{1}}}
\newunicodechar{²}{\Uni{00B2}{\textsuperscript{2}}}
\newunicodechar{³}{\Uni{00B3}{\textsuperscript{3}}}
\newunicodechar{⁴}{\Uni{2074}{\textsuperscript{4}}}
\newunicodechar{⁵}{\Uni{2075}{\textsuperscript{5}}}
\newunicodechar{⁶}{\Uni{2076}{\textsuperscript{6}}}
\newunicodechar{⁷}{\Uni{2077}{\textsuperscript{7}}}
\newunicodechar{⁸}{\Uni{2078}{\textsuperscript{8}}}
\newunicodechar{⁹}{\Uni{2079}{\textsuperscript{9}}}
\newunicodechar{ᵖ}{\Uni{1D56}{\textsuperscript{p}}}
\newunicodechar{ᵐ}{\Uni{1D50}{\textsuperscript{m}}}
\newunicodechar{ᵈ}{\Uni{1D48}{\textsuperscript{d}}}
\newunicodechar{ʰ}{\Uni{02B0}{\textsuperscript{h}}}
\newunicodechar{ˢ}{\Uni{02E2}{\textsuperscript{s}}}
\newunicodechar{ʳ}{\Uni{02B3}{\textsuperscript{r}}}
\newunicodechar{ᵛ}{\Uni{1D5B}{\textsuperscript{v}}}
\newunicodechar{ᵉ}{\Uni{1D49}{\textsuperscript{e}}}
\newunicodechar{ᵗ}{\Uni{1D57}{\textsuperscript{t}}}
\newunicodechar{ⁱ}{\Uni{2071}{\textsuperscript{i}}}
\newunicodechar{ⁿ}{\Uni{207F}{\textsuperscript{n}}}
\newunicodechar{ᵃ}{\Uni{1D43}{\textsuperscript{a}}}
\newunicodechar{ᵒ}{\Uni{1D52}{\textsuperscript{o}}}
\newunicodechar{ᵇ}{\Uni{1D47}{\textsuperscript{b}}}
\newunicodechar{‖}{\Uni{2016}{\textbardbl}}
\newunicodechar{ǟ}{\Uni{01DF}{\={\"a}}}
\newunicodechar{ª}{\Uni{00AA}{\textordfeminine}}
\newunicodechar{º}{\Uni{00BA}{\textordmasculine}}
\newunicodechar{₀}{\Uni{2080}{\textsubscript{0}}}
\newunicodechar{₁}{\Uni{2081}{\textsubscript{1}}}
\newunicodechar{₂}{\Uni{2082}{\textsubscript{2}}}
\newunicodechar{₃}{\Uni{2083}{\textsubscript{3}}}
\newunicodechar{₄}{\Uni{2084}{\textsubscript{4}}}
\newunicodechar{₅}{\Uni{2085}{\textsubscript{5}}}
\newunicodechar{₆}{\Uni{2086}{\textsubscript{6}}}
\newunicodechar{₇}{\Uni{2087}{\textsubscript{7}}}
\newunicodechar{₈}{\Uni{2088}{\textsubscript{8}}}
\newunicodechar{₉}{\Uni{2089}{\textsubscript{9}}}
\newunicodechar{½}{\Uni{00BD}{\Vulg{1}{2}}}
\newunicodechar{¼}{\Uni{00BC}{\Vulg{1}{4}}}
\newunicodechar{¾}{\Uni{00BE}{\Vulg{3}{4}}}
\newunicodechar{⅓}{\Uni{2153}{\Vulg{1}{3}}}
\newunicodechar{⅔}{\Uni{2154}{\Vulg{2}{3}}}
\newunicodechar{⅕}{\Uni{2155}{\Vulg{1}{5}}}
\newunicodechar{⅖}{\Uni{2156}{\Vulg{2}{5}}}
\newunicodechar{⅗}{\Uni{2157}{\Vulg{3}{5}}}
\newunicodechar{⅘}{\Uni{2158}{\Vulg{4}{5}}}
\newunicodechar{⅙}{\Uni{2159}{\Vulg{1}{6}}}
\newunicodechar{⅚}{\Uni{215A}{\Vulg{5}{6}}}
\newunicodechar{⅛}{\Uni{215B}{\Vulg{1}{8}}}
\newunicodechar{⅜}{\Uni{215C}{\Vulg{3}{8}}}
\newunicodechar{∢}{\Uni{2222}{\ensuremath{\sphericalangle}}}
\newunicodechar{∠}{\Uni{2220}{\ensuremath{\angle}}}
\newunicodechar{∥}{\Uni{2225}{\ensuremath{\parallel}}}
\newunicodechar{∶}{\Uni{2236}{\ensuremath{:}}}
\newunicodechar{∽}{\Uni{223D}{\ensuremath{\backsim}}}
\newunicodechar{‐}{\Uni{2010}{-}}
\newunicodechar{ϑ}{\Uni{03D1}{\ThetaTwo}}
\newunicodechar{ϰ}{\Uni{03F0}{\ensuremath{\varkappa}}}
\DeclareUnicodeCharacter{10175}{\Uni{D800DD75}{\HalfSign}}
\newunicodechar{⸿}{\Wd{SI}{2E3F}}
\newunicodechar{ꝛ}{\Wd{SI}{A75B}}
\newunicodechar{ʒ}{\Wd{SI}{0292}}
\newunicodechar{ſ}{\Wd{SI}{017F}}
\newunicodechar{ə}{\Wd{SI}{0259}}
\newunicodechar{ɘ}{\Wd{SI}{0258}}
\newunicodechar{ɔ}{\Wd{SI}{0254}}
\newunicodechar{✜}{\Wd{SX}{271C}}
\newunicodechar{ }{~}
\newunicodechar{ }{\enspace{}}
\newunicodechar{ }{\quad{}}
\newunicodechar{ }{\,}
\newunicodechar{ }{\,}

\input{ar-glyphs}
\GlyphSourceBegin{SA}{0}{SLPCJM+Shobhika-Regular}{-592 -308 1394 1068}{1130}{-600}{1 [0] 2 [293] 3 [840] 4 [598] 5 [841] 6 [890] 7 [678] 8 [788] 9 [832] 10 [663] 11 [747] 12 [620] 13 [763] 14 [644] 15 [634] 16 [764] 17 [662] 18 [664] 19 [534] 20 [814] 21 [646] 22 [840] 23 [829] 24 [576] 25 [289] 26 [289] 27 [289] 28 [0] 29 [0] 30 [0] 31 [0] 32 [0] 33 [289] 34 [450] 35 [519] 36 [712] 37 [664] 38 [636] 39 [620] 40 [592] 41 [0] 42 [0] 43 [0] 44 [0] 45 [289] 46 [931] 47 [1128] 48 [726] 49 [1009] 50 [749] 51 [1001] 52 [620] 53 [768] 54 [1326] 55 [963] 56 [992] 57 [716] 58 [1137] 59 [1197] 60 [1109] 61 [1135] 62 [289] 63 [289] 64 [289] 65 [289] 66 [289] 67 [289] 68 [289] 69 [289] 70 [289]}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin 12 dict begin begincmap /CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def /CMapName /Adobe-Identity-UCS def /CMapType 2 def 1 begincodespacerange <0000> <FFFF> endcodespacerange
52 beginbfchar
<0003> <0905>
<0004> <0909>
<0005> <0915093E>
<0006> <0916>
<0007> <09170941>
<0008> <091A>
<0009> <0923>
<000A> <0924094B>
<000B> <0925>
<000C> <09260902>
<000D> <0930094D0927>
<000E> <0928094B>
<000F> <092A>
<0010> <092D0940>
<0011> <092E0942>
<0012> <0930094D092F0902>
<0013> <0930>
<0014> <0932>
<0015> <0935093E>
<0016> <0936>
<0017> <09380942>
<0018> <0939>
<001A> <0930093F>
<0022> <0964>
<0023> <093D>
<0024> <0965>
<0025> <0924094D>
<0026> <092A094D0930>
<0027> <09260943>
<0028> <09390943>
<002E> <0915094D0924>
<002F> <0915094D0937094D092E0903>
<0031> <0917094D092F0903>
<0032> <0918094D0928>
<0033> <0924094D092F093E>
<0034> <0926094D09170941>
<0035> <0926094D0935093E>
<0036> <0926094D0935094D092F>
<0037> <0928094D0926>
<0038> <0935094D092F093E>
<0039> <0937094D091F>
<003A> <0938094D0924>
<003B> <0938094D09250942>
<003C> <0938094D092F>
<003D> <0938094D0935>
<003F> <0930094D0939093F>
<0040> <0935093F0902>
<0041> <0924093F>
<0042> <0917094D0928093F>
<0043> <0927093F>
<0044> <091A093F>
<0045> <0923093F>
endbfchar
endcmap CMapName currentdict /CMap defineresource pop end end}
\GlyphSourceEndTrueType{9220}
\GA{09050917094D0928093F}{1855}{09050917094D0928093F}{[<000300420030>]TJ}
\GA{09090928094B}{1531}{09090928094B}{[<0004000E0021>]TJ}
\GA{0915093E0930094D092F0902}{1794}{0915093E0930094D092F0902}{[<000500190012>1 <002A>]TJ}
\GA{091509470928091A093F0924094D}{3226}{091509470928091A093F0924094D}{[<0005>227 <001F>-227 <000E004400080025>]TJ}
\GA{0916}{890}{0916}{[<0006>]TJ}
\GA{09160935093E0923093809420930094D092F}{4150}{09160935093E0923093809420930094D092F}{[<00060015001900090017001D0012>1 <0029>]TJ}
\GA{09160935093E0923093809420930094D092F09480903}{4443}{09160935093E0923093809420930094D092F09480903}{[<00060015001900090017001D0012>1 <002C>-1 <0002>]TJ}
\GA{0917094109230918094D0928092E09420932092F09410924094B}{5351}{0917094109230918094D0928092E09420932092F09410924094B}{[<0007001C000900320011001D00140012>1 <001C>-1 <000A0021>]TJ}
\GA{0917094109230918094D0928092E09420932094B0928092F094109240938094D092F}{7104}{0917094109230918094D0928092E09420932094B0928092F094109240938094D092F}{[<0007001C000900320011001D00140021000E0012>1 <001C>-1 <000A003C>]TJ}
\GA{091709410923093E0930094D0927091509430924094D092F093E}{4693}{091709410923093E0930094D0927091509430924094D092F093E}{[<0007001C00090019000D>1 <0029>-1 <0005>227 <001E>-227 <00330019>]TJ}
\GA{091709410923093E0930094D092709470928}{3206}{091709410923093E0930094D092709470928}{[<0007001C00090019000D>1 <002B>-1 <000E>]TJ}
\GA{091709410923093F092409470928}{3106}{091709410923093F092409470928}{[<0007001C00450009000A001F000E>]TJ}
\GA{091A}{788}{091A}{[<0008>]TJ}
\GA{09240926094D091709410923093E0930094D092709470928}{3811}{09240926094D091709410923093E0930094D092709470928}{1 0 0 1 0 0 Tm<000A>Tj 1 0 0 1 663 0 Tm<0034>Tj 1 0 0 1 1346 -104 Tm<001C>Tj 1 0 0 1 1283 0 Tm<0009>Tj 1 0 0 1 2115 0 Tm<0019>Tj 1 0 0 1 2404 0 Tm<000D>Tj 1 0 0 1 3166 0 Tm<002B>Tj 1 0 0 1 3167 0 Tm<000E>Tj}
\GA{09240938094D092F}{1772}{09240938094D092F}{[<000A003C>]TJ}
\GA{092609430937094D091F0938094D09240930094D0939093F}{3338}{092609430937094D091F0938094D09240930094D0939093F}{[<00270039003A003F0018>-24 <0029>]TJ}
\GA{092609430937094D091F0938094D09240938094D092F}{3582}{092609430937094D091F0938094D09240938094D092F}{[<00270039003A003C>]TJ}
\GA{092609430937094D091F0938094D092F}{2445}{092609430937094D091F0938094D092F}{[<00270039003C>]TJ}
\GA{092609430937094D091F094B}{1625}{092609430937094D091F094B}{[<002700390021>]TJ}
\GA{0926094D0935093E0935093F090209360924093F0918094D09280947}{4533}{0926094D0935093E0935093F090209360924093F0918094D09280947}{[<0035001900400015>1 <0001>-1 <00160041000A0032>-4 <001F>]TJ}
\GA{09280928094D0926}{1607}{09280928094D0926}{[<000E0037>]TJ}
\GA{092A09260902}{1254}{092A09260902}{[<000F000C>-4 <0001>]TJ}
\GA{092A0930093F0927093F0938094D09240941}{3646}{092A0930093F0927093F0938094D09240941}{1 0 0 1 0 0 Tm<000F>Tj 1 0 0 1 634 0 Tm<001A>Tj 1 0 0 1 923 0 Tm<0013>Tj 1 0 0 1 1457 0 Tm<0043>Tj 1 0 0 1 1746 0 Tm<000D>Tj 1 0 0 1 2509 0 Tm<003A>Tj 1 0 0 1 3649 -1 Tm<001C>Tj}
\GA{092A094D09300937094D091F09410930092D09400937094D091F0930093E0936093F0903}{5900}{092A094D09300937094D091F09410930092D09400937094D091F0930093E0936093F0903}{1 0 0 1 0 0 Tm<0026>Tj 1 0 0 1 636 0 Tm<0039>Tj 1 0 0 1 1148 -17 Tm<001C>Tj 1 0 0 1 1352 0 Tm<0013>Tj 1 0 0 1 1886 0 Tm<0010>Tj 1 0 0 1 2650 0 Tm<001B>Tj 1 0 0 1 2939 0 Tm<0039>Tj 1 0 0 1 3655 0 Tm<0013>Tj 1 0 0 1 4189 0 Tm<0019>Tj 1 0 0 1 4478 0 Tm<0045>Tj 1 0 0 1 4767 0 Tm<0016>Tj 1 0 0 1 5607 0 Tm<0002>Tj}
\GA{092D}{764}{092D}{[<0010>]TJ}
\GA{092D09280928094D0926093E0917094D0928093F}{3675}{092D09280928094D0926093E0917094D0928093F}{[<0010000E0037001900420030>]TJ}
\GA{092D09280928094D0926093E0917094D0928093F093909240947}{4914}{092D09280928094D0926093E0917094D0928093F093909240947}{[<0010000E00370019004200300018000A001F>]TJ}
\GA{092E094209320902}{1476}{092E094209320902}{[<0011001D0014>77 <0001>]TJ}
\GA{092E094209320938094D092F}{2585}{092E094209320938094D092F}{[<0011001D0014003C>]TJ}
\GA{092E09420932094B0928094B}{2698}{092E09420932094B0928094B}{[<0011001D00140021000E0021>]TJ}
\GA{092F0924094D}{1328}{092F0924094D}{[<00120025>]TJ}
\GA{092F0926093F}{1573}{092F0926093F}{[<00120040000C>]TJ}
\GA{092F09410915094D09240938094D092F}{2704}{092F09410915094D09240938094D092F}{[<0012>1 <001C>-1 <002E003C>]TJ}
\GA{092F094109240902}{1327}{092F094109240902}{[<0012>1 <001C>-1 <000A0001>]TJ}
\GA{092F09410924094B}{1616}{092F09410924094B}{[<0012>1 <001C>-1 <000A0021>]TJ}
\GA{092F094B}{953}{092F094B}{[<00120021>]TJ}
\GA{0930093E0936093F0903}{2245}{0930093E0936093F0903}{[<00130019004500160002>]TJ}
\GA{0930093E0936093F0930094D092D09350924093F}{4314}{0930093E0936093F0930094D092D09350924093F}{[<00130019004500160010>1 <0029>-1 <00150041000A>]TJ}
\GA{0930093E09360947}{1663}{0930093E09360947}{[<001300190016>1 <001F>]TJ}
\GA{0930094D092609430937094D091F0938094D092F}{2445}{0930094D092609430937094D091F0938094D092F}{[<0027>6 <0029>-6 <0039003C>]TJ}
\GA{09350930094D091709400915094309240902}{3117}{09350930094D091709400915094309240902}{[<0015000700460005>227 <001E>-227 <000A0001>]TJ}
\GA{09350930094D0917094B}{1613}{09350930094D0917094B}{[<00150007002D>]TJ}
\GA{0935093E}{935}{0935093E}{[<00150019>]TJ}
\GA{0935093E0923}{1767}{0935093E0923}{[<001500190009>]TJ}
\GA{0935093F092D0915094D09240947}{2630}{0935093F092D0915094D09240947}{[<004000150010002E>232 <001F>]TJ}
\GA{0935093F0939094009280902}{2444}{0935093F0939094009280902}{[<004000150018003E000E0001>]TJ}
\GA{0935093F0939094309240947}{2190}{0935093F0939094309240947}{[<004000150028000A001F>]TJ}
\GA{0935094D092F093E09380947}{2110}{0935094D092F093E09380947}{[<003800190017001F>]TJ}
\GA{09360948093209480903}{1947}{09360948093209480903}{[<0016>1 <0020>-1 <0014>77 <0020>-77 <0002>]TJ}
\GA{093809420915094D0937094D092E0903}{2250}{093809420915094D0937094D092E0903}{[<0017001D002F0002>]TJ}
\GA{093809420930094D092F}{1493}{093809420930094D092F}{[<0017001D0012>1 <0029>]TJ}
\GA{0938094D092509420932094B}{2300}{0938094D092509420932094B}{[<003B>-2 <001D>2 <00140021>]TJ}
\GA{0938094D092F093E0924094D}{2062}{0938094D092F093E0924094D}{[<003C00190025>]TJ}
\GA{0938094D092F093E0926094D0935094D092F09350939093E0930092F094B0917094D092F0903}{7024}{0938094D092F093E0926094D0935094D092F09350939093E0930092F094B0917094D092F0903}{[<003C0019003600150018001900130012002100310002>]TJ}
\GA{0938094D0935092E0942093209470928}{3255}{0938094D0935092E0942093209470928}{[<003D0011001D0014>77 <001F>-77 <000E>]TJ}
\GA{093D0925}{1266}{093D0925}{[<0023000B>]TJ}
\GA{0964}{450}{0964}{[<0022>]TJ}
\GA{0965}{712}{0965}{[<0024>]TJ}
\WK{SA}{अग्नि}{09050917094D0928093F}
\WK{SA}{उनो}{09090928094B}
\WK{SA}{कार्यं}{0915093E0930094D092F0902}
\WK{SA}{केनचित्}{091509470928091A093F0924094D}
\WK{SA}{ख}{0916}
\WK{SA}{खवाणसूर्य}{09160935093E0923093809420930094D092F}
\WK{SA}{खवाणसूर्यैः}{09160935093E0923093809420930094D092F09480903}
\WK{SA}{गुणघ्नमूलयुतो}{0917094109230918094D0928092E09420932092F09410924094B}
\WK{SA}{गुणघ्नमूलोनयुतस्य}{0917094109230918094D0928092E09420932094B0928092F094109240938094D092F}
\WK{SA}{गुणार्धकृत्या}{091709410923093E0930094D0927091509430924094D092F093E}
\WK{SA}{गुणार्धेन}{091709410923093E0930094D092709470928}
\WK{SA}{गुणितेन}{091709410923093F092409470928}
\WK{SA}{च}{091A}
\WK{SA}{तद्गुणार्धेन}{09240926094D091709410923093E0930094D092709470928}
\WK{SA}{तस्य}{09240938094D092F}
\WK{SA}{दृष्टस्तर्हि}{092609430937094D091F0938094D09240930094D0939093F}
\WK{SA}{दृष्टस्तस्य}{092609430937094D091F0938094D09240938094D092F}
\WK{SA}{दृष्टस्य}{092609430937094D091F0938094D092F}
\WK{SA}{दृष्टो}{092609430937094D091F094B}
\WK{SA}{द्वाविंशतिघ्ने}{0926094D0935093E0935093F090209360924093F0918094D09280947}
\WK{SA}{नन्द}{09280928094D0926}
\WK{SA}{पदं}{092A09260902}
\WK{SA}{परिधिस्तु}{092A0930093F0927093F0938094D09240941}
\WK{SA}{प्रष्टुरभीष्टराशिः}{092A094D09300937094D091F09410930092D09400937094D091F0930093E0936093F0903}
\WK{SA}{भ}{092D}
\WK{SA}{भनन्दाग्नि}{092D09280928094D0926093E0917094D0928093F}
\WK{SA}{भनन्दाग्निहते}{092D09280928094D0926093E0917094D0928093F093909240947}
\WK{SA}{मूलं}{092E094209320902}
\WK{SA}{मूलस्य}{092E094209320938094D092F}
\WK{SA}{मूलोनो}{092E09420932094B0928094B}
\WK{SA}{यत्}{092F0924094D}
\WK{SA}{यदि}{092F0926093F}
\WK{SA}{युक्तस्य}{092F09410915094D09240938094D092F}
\WK{SA}{युतं}{092F094109240902}
\WK{SA}{युतो}{092F09410924094B}
\WK{SA}{यो}{092F094B}
\WK{SA}{राशिः}{0930093E0936093F0903}
\WK{SA}{राशिर्भवति}{0930093E0936093F0930094D092D09350924093F}
\WK{SA}{राशे}{0930093E09360947}
\WK{SA}{र्दृष्टस्य}{0930094D092609430937094D091F0938094D092F}
\WK{SA}{वर्गीकृतं}{09350930094D091709400915094309240902}
\WK{SA}{वर्गो}{09350930094D0917094B}
\WK{SA}{वा}{0935093E}
\WK{SA}{वाण}{0935093E0923}
\WK{SA}{विभक्ते}{0935093F092D0915094D09240947}
\WK{SA}{विहीनं}{0935093F0939094009280902}
\WK{SA}{विहृते}{0935093F0939094309240947}
\WK{SA}{व्यासे}{0935094D092F093E09380947}
\WK{SA}{शैलैः}{09360948093209480903}
\WK{SA}{सूक्ष्मः}{093809420915094D0937094D092E0903}
\WK{SA}{सूर्य}{093809420930094D092F}
\WK{SA}{स्थूलो}{0938094D092509420932094B}
\WK{SA}{स्यात्}{0938094D092F093E0924094D}
\WK{SA}{स्याद्व्यवहारयोग्यः}{0938094D092F093E0926094D0935094D092F09350939093E0930092F094B0917094D092F0903}
\WK{SA}{स्वमूलेन}{0938094D0935092E0942093209470928}
\WK{SA}{ऽथ}{093D0925}
\WK{SA}{।}{0964}
\WK{SA}{॥}{0965}

\GlyphSourceBegin{HE}{0}{VBXZEN+NotoSerifHebrew-Regular}{25 -240 582 714}{896}{-290}{1 [589] 2 [630] 3 [637] 4 [569] 5 [606]}
\GlyphSourceData{78DA5D924D6CDC4414C7DF8CD7F6DA89BD3BF1D7DABB61FDB5B609D136F5EEDA6D580568D50D2542ED01092AD22DE907AC441240202844155C102738714042E2C4A1F7C00909AEA8485C38F500121252E905B85054A43A3CEFB6503AD2D3BC796FDECC7F7E6F800080008F0305F7A5EDB75FBCFEE5FE6F00A40EC025934B5B17A3FDAFAEE28E6DB46C8201FE67FE35F43F470B273B6F5C560F91D7D1FF15ADB1FDCA852DCEA016D6E312D49DADCBAF8204EBE87F8BE64EC3940855083F3B571BFE092257D6C18F37FEFEA29C6F9CBE7218EC833A1DD16B5355146603EBB8F78A9FB0F80AD890D0D1ACEEBE21C0EC1DA3BB35E4813CD0E7604C9F863E7D1336F094941EC5798CA701E8B007FB4420A7C9C7E5461863F96D54C08108D0631EEB78CC1B934F8B4FC8A0F88E5EBB93F5E845BCA17F708B76E8077002770D7A6916C75196E771140DFA59DE3374D3B2B20703A6A10B622C0A826199533F88A298E01A53625FB26A3C9BABD82B476DA92E35EAAD1F28937A966DCF294D53CF638E7F2C65CA4457AD7995D4F5E2A6B9506191E3749976F2F0A9E4D413AD81BC189995DA92FB477D998D2B15ABC3561605CBE4246145B69BF2596FE8BC6525BADB2E8F246B0FFBABD1338F1EC1D76C1CDCA6037C4D086031D43B08FC7F75F7BCD4340C5143B9D39487DE3B2ACF1AB6506D361DB2CB144731DD9ACA17DFC8A62B92F4F8199BF3621675B8464BD58E4BC5AAA9CEA2A557F62745D423BC6F15E9CD08FD07EA1E27C484D0106D9E0DFA5114F82820CB7A699915449506EF3366A961D39AAF35E311E23926C9F3C6D7E111CDF753CB0FE48794A7568F0DAB6D5FD6E364F7237F79A7CB576C6F21E9F08F085225951D5BEE9E0BDA9BEBA137DC3CF1A4B3946C6EEDED36CFEE9D341A32FE850DFC8D145526A55EDE1F9402F3358A73E0DDC7A7971A534965630D9D2F21E5164222435FD15F5699D82F7E99C26AEBB72E55B585F3AA50FCA5D63541455A6D3788B5F38AD66E5DE8BA09F39638BB39F930ECB6D9F38A6FB9ED9B94789E5815EF5C9F91B3B1538BA8E91092CBEFFDBBFFB50B0999D6AC5B5110A8146353A0B694EB352250DD0CEFAAF93DC87D52B6CE59FE9E2873AA22F03B8AF66EF785753A9552B19DC6302B9EC5EE5D6D45F2DA86178ECF2CB286FA0F7B26AC45}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin 12 dict begin begincmap /CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def /CMapName /Adobe-Identity-UCS def /CMapType 2 def 1 begincodespacerange <0000> <FFFF> endcodespacerange
5 beginbfchar
<0001> <05D0>
<0002> <05D7>
<0003> <05D8>
<0004> <05E7>
<0005> <05EA>
endbfchar
endcmap CMapName currentdict /CMap defineresource pop end end}
\GlyphSourceEndTrueType{1080}
\GA{05D0}{589}{05D0}{[<0001>]TJ}
\GA{05D705E7}{1199}{05D705E7}{[<00040002>]TJ}
\GA{05D8}{637}{05D8}{[<0003>]TJ}
\GA{05EA05E7}{1175}{05EA05E7}{[<00040005>]TJ}
\GA{05EA05EA05E7}{1781}{05EA05EA05E7}{[<000400050005>]TJ}
\WK{HE}{א}{05D0}
\WK{HE}{חק}{05D705E7}
\WK{HE}{ט}{05D8}
\WK{HE}{תק}{05EA05E7}
\WK{HE}{תתק}{05EA05EA05E7}

\tikzset{gf/.style={line width=.55pt,line cap=round,font=\itshape\small,every node/.style={inner sep=2pt}}}
\newcommand{\GFa}[2]{\begin{tikzpicture}[gf,scale=.62]
 \draw (0,0) rectangle (8,8) (2.5,0)--(2.5,8) (5.5,0)--(5.5,8) (0,2.5)--(8,2.5) (0,5.5)--(8,5.5);
 \node at (1.25,6.75){d}; \node at (4,6.75){h}; \node[below left] at (5.5,5.5){a}; \node at (1.25,4){t}; \node at (4,4){#1}; \node at (6.75,4){g}; \node[above right] at (2.5,2.5){b}; \node at (4,1.25){k}; \node at (6.75,1.25){e};
\end{tikzpicture}}
\newcommand{\GFb}[2]{\begin{tikzpicture}[gf,scale=.62]
 \draw (0,0) rectangle (8,8) (5,0)--(5,8) (0,5)--(8,5);
 \node at (2.5,6.5){g}; \node[below right] at (5,8){a}; \node at (6.5,6.5){#1}; \node[above left] at (8,5){b}; \node[below] at (2.5,5){#2}; \node[rotate=-90,below] at (5,2.5){#2}; \node at (6.5,2.5){d};
\end{tikzpicture}}
\newcommand{\GFc}[2]{\begin{tikzpicture}[gf,scale=.62]
 \draw (0,2) rectangle (10,5) (3,2)--(3,5) (5,5)--(5,0)--(10,0)--(10,2) (7,2)--(7,0);
 \node[above] at (0,5){b}; \node[above] at (3,5){z}; \node[above] at (5,5){t}; \node[above] at (10,5){g}; \node[below] at (0,2){e}; \node[below] at (3,2){a}; \node[below left] at (5,2){h}; \node[above] at (7,2){n}; \node[right] at (10,2){d}; \node[below] at (5,0){k}; \node[below] at (7,0){m}; \node[below] at (10,0){l}; \node at (1.5,3.5){#1};
\end{tikzpicture}}
\newcommand{\GFd}[2]{\begin{tikzpicture}[gf,scale=1.15]
 \draw (0,0) rectangle (4,4) (0,3)--(4,3) (2.5,4)--(2.5,1.5)--(0,1.5) (1.5,3)--(1.5,1.5);
 \node[above] at (0,4){a}; \node[above] at (2.5,4){m}; \node[above] at (4,4){b}; \node[left] at (0,3){e}; \node[below left] at (1.5,3){k}; \node[above right] at (2.5,3){n}; \node[right] at (4,3){z}; \node[left] at (0,1.5){h}; \node[below] at (1.5,1.5){t}; \node[below] at (2.5,1.5){l}; \node[below] at (0,0){g}; \node[below] at (4,0){d};
\end{tikzpicture}}
\newcommand{\GFe}[2]{\begin{tikzpicture}[gf,scale=.33]
 \draw (0,14.14)--(0,0)--(20,0); \foreach\x in{10,14.14}\draw(\x,.28)--(\x,-.28); \draw (-.28,4.14)--(.28,4.14);
 \node[above] at (0,14.14){a}; \node[right] at (.1,9.1){\upshape 10}; \node[left] at (-.2,4.14){g}; \node[left] at (0,0){b}; \node[above] at (10,.2){z}; \node[above] at (14.14,.2){e}; \node[right] at (20,0){d}; \node[above] at (10,1.7){\upshape 20};
\end{tikzpicture}}
\newcommand{\GFf}[2]{\begin{tikzpicture}[gf,scale=.33]
 \draw (0,14.14)--(0,0) (-10,0)--(20,0); \draw (-.28,4.14)--(.28,4.14); \foreach\x in{14.14,18.28}\draw(\x,.28)--(\x,-.28);
 \node[above] at (0,14.14){a}; \node[left] at (-.1,9.1){\upshape 10}; \node[left] at (-.2,4.14){g}; \node[below] at (0,0){b}; \node[left] at (-10,0){z}; \node[below] at (-5,0){\upshape 10}; \node[below] at (10,0){\upshape 20}; \node[above] at (14.14,.2){e}; \node[above] at (18.28,.2){h}; \node[right] at (20,0){d};
\end{tikzpicture}}

\newcommand\rf[1]{\expandafter\csname rosenfig#1\endcsname}
\tikzset{rosen/.style={line width=.45pt,line join=round,every node/.style={font=\small,inner sep=2pt}}}
\expandafter\def\csname rosenfig1\endcsname{\begin{tikzpicture}[rosen,x=5mm,y=5mm]
 \draw (0,0) rectangle (8,8) (2.5,0)--(2.5,8) (5.5,0)--(5.5,8) (0,2.5)--(8,2.5) (0,5.5)--(8,5.5);
 \node[above left] at (0,8) {D}; \node[below right] at (8,0) {H}; \node at (4,6.75) {G}; \node at (1.25,4) {C}; \node at (6.75,4) {K}; \node at (4,1.25) {T};
 \node[below left] at (5.5,5.5) {A}; \node[above right] at (2.5,2.5) {B};
\end{tikzpicture}}
\expandafter\def\csname rosenfig2\endcsname{\begin{tikzpicture}[rosen,x=5mm,y=5mm]
 \draw (0,0) rectangle (8,8) (5,0)--(5,8) (0,5)--(8,5);
 \node[above left] at (0,8) {S}; \node[above right] at (8,8) {A}; \node[below right] at (8,0) {H}; \node[above right] at (5,5) {B}; \node at (2.5,6.5) {G}; \node at (6.5,2.5) {D}; \node at (2.5,2.5) {25};
\end{tikzpicture}}
\expandafter\def\csname rosenfig3\endcsname{\begin{tikzpicture}[rosen,x=7mm,y=7mm]
 \draw (0,0) rectangle (10,3) (0,3)--(0,5)--(5,5)--(5,0) (3,5)--(3,3) (7,0)--(7,3);
 \node[above left] at (0,5) {M}; \node[above] at (3,5) {L}; \node[above right] at (5,5) {K}; \node[left] at (0,3) {H}; \node[below] at (3,3) {R}; \node[below right] at (5,3) {G}; \node[above] at (7,3) {A}; \node[above right] at (10,3) {C};
 \node[below left] at (0,0) {N}; \node[below] at (5,0) {T}; \node[below] at (7,0) {B}; \node[below right] at (10,0) {D};
\end{tikzpicture}}
\expandafter\def\csname rosenfig4\endcsname{\begin{tikzpicture}[rosen,x=11mm,y=11mm]
 \draw (0,0) rectangle (4,4) (0,3)--(4,3) (1.5,4)--(1.5,1.5)--(4,1.5) (2.5,3)--(2.5,1.5);
 \node[above left] at (0,4) {B}; \node[above] at (1.5,4) {M}; \node[above right] at (4,4) {A}; \node[left] at (0,3) {R}; \node[below left] at (1.5,3) {N}; \node[above] at (2.5,3) {K}; \node[right] at (4,3) {H};
 \node[left] at (1.5,1.5) {L}; \node[below] at (2.5,1.5) {T}; \node[right] at (4,1.5) {G}; \node[below left] at (0,0) {D}; \node[below right] at (4,0) {C};
\end{tikzpicture}}
\expandafter\def\csname rosenfig5\endcsname{\begin{tikzpicture}[rosen,x=3.2mm,y=3.2mm]
 \draw (0,0)--(0,14.142) (0,0)--(-20,0) (0,4.142)--(.45,4.142); \foreach \x in {-20,-14.142,-10} \draw (\x,-.25)--(\x,.25);
 \node[left] at (0,14.142) {A}; \node[right] at (.35,4.142) {C}; \node[below] at (0,0) {B}; \node[below] at (-10,-.2) {S}; \node[below] at (-14.142,-.2) {H}; \node[below] at (-20,-.2) {D};
\end{tikzpicture}}
\expandafter\def\csname rosenfig6\endcsname{\begin{tikzpicture}[rosen,x=3.2mm,y=3.2mm]
 \draw (0,0)--(0,14.142) (10,0)--(-20,0) (0,4.142)--(.45,4.142); \foreach \x in {-20,-18.284,-14.142,10} \draw (\x,-.25)--(\x,.25);
 \node[right] at (0,14.142) {A}; \node[right] at (.35,4.142) {C}; \node[below] at (0,0) {B}; \node[below] at (10,-.2) {S}; \node[below] at (-14.142,-.2) {H}; \node[below] at (-18.0,-.2) {G}; \node[below] at (-20.3,-.2) {D};
\end{tikzpicture}}
\expandafter\def\csname rosenfig7\endcsname{\begin{tikzpicture}[rosen,x=5mm,y=5mm]
 \draw (0,0) rectangle (8,8) (4,0)--(4,8) (0,4)--(8,4) (4,8)--(8,4)--(4,0)--(0,4)--cycle;
 \node[above left] at (0,8) {B}; \node[above] at (4,8) {T}; \node[above right] at (8,8) {A}; \node[left] at (0,4) {R}; \node[above left] at (4,4) {K}; \node[right] at (8,4) {H}; \node[below left] at (0,0) {D}; \node[below] at (4,0) {G}; \node[below right] at (8,0) {C};
\end{tikzpicture}}
\expandafter\def\csname rosenfig8\endcsname{\begin{tikzpicture}[rosen,x=6mm,y=6mm]
 \draw (0,0) rectangle (5,5) (0,0)--(5,5); \node[above] at (2.5,5) {5}; \node[below] at (2.5,0) {5}; \node[left] at (0,2.5) {5}; \node[right] at (5,2.5) {5}; \node at (1.6,3.4) {25};
\end{tikzpicture}}
\expandafter\def\csname rosenfig9\endcsname{\begin{tikzpicture}[rosen,x=5mm,y=5mm]
 \draw (0,0) rectangle (8,6) (0,0)--(8,6); \node[above] at (4,6) {8}; \node[below] at (4,0) {8}; \node[left] at (0,3) {6}; \node[right] at (8,3) {6}; \node at (2.6,4) {48};
\end{tikzpicture}}
\expandafter\def\csname rosenfig10\endcsname{\begin{tikzpicture}[rosen,x=5mm,y=5mm]
 \draw (0,4)--(3,0)--(0,-4)--(-3,0)--cycle (0,4)--(0,-4) (-3,0)--(3,0); \node[above right] at (1.4,2) {5}; \node[above left] at (-1.4,2) {5}; \node[below right] at (1.4,-2) {5}; \node[below left] at (-1.4,-2) {5}; \node[left] at (0,1.1) {8}; \node[below] at (1.3,0) {6};
\end{tikzpicture}}
\expandafter\def\csname rosenfig11\endcsname{\begin{tikzpicture}[rosen,x=5mm,y=5mm]
 \draw (0,0)--(13,0)--(16,4)--(3,4)--cycle (3,0)--(3,4) (13,0)--(13,4); \node[above] at (8,4) {13}; \node[above] at (14.5,4) {3}; \node[below] at (1.5,0) {3}; \node[below] at (8,0) {13}; \node[above left] at (1.6,2) {5}; \node[below right] at (14.4,2) {5}; \node[right] at (3,2) {4}; \node[left] at (13,2) {4};
\end{tikzpicture}}
\expandafter\def\csname rosenfig12\endcsname{\begin{tikzpicture}[rosen,x=5mm,y=5mm]
 \draw (0,0)--(0,6)--(8,6)--cycle; \node[above] at (4,6) {8}; \node[left] at (0,3) {6}; \node[below right] at (4,3) {10};
\end{tikzpicture}}
\expandafter\def\csname rosenfig13\endcsname{\begin{tikzpicture}[rosen,x=4mm,y=4mm]
 \draw (-5,0)--(5,0)--(0,8.66)--cycle (0,0)--(0,8.66); \node[left] at (-2.6,4.6) {10}; \node[right] at (2.6,4.6) {10}; \node[below] at (0,0) {10};
\end{tikzpicture}}
\expandafter\def\csname rosenfig14\endcsname{\begin{tikzpicture}[rosen,x=3.4mm,y=3.4mm]
 \draw (0,0)--(14,0)--(9,12)--cycle (9,0)--(9,12); \node[left] at (4.3,6.4) {15}; \node[right] at (11.6,6.4) {13}; \node[right] at (9,4.6) {12}; \node[above] at (4.6,0) {9}; \node[above] at (11.2,0) {5}; \node[below] at (7,0) {14};
\end{tikzpicture}}
\expandafter\def\csname rosenfig15\endcsname{\begin{tikzpicture}[rosen,x=6mm,y=6mm]
 \draw (0,0)--(9,0)--(5.111,3.143)--cycle (5.111,0)--(5.111,3.143); \node[above left] at (2.6,1.6) {6}; \node[above right] at (7,1.6) {5}; \node[below] at (4.5,0) {9};
\end{tikzpicture}}
\expandafter\def\csname rosenfig16\endcsname{\begin{tikzpicture}[rosen,x=5mm,y=5mm] \draw (0,0) circle (3.5) (0,-3.5)--(0,3.5); \end{tikzpicture}}
\expandafter\def\csname rosenfig17\endcsname{\begin{tikzpicture}[rosen,x=5mm,y=5mm]
 \draw (0,0)--(4,0)--(3,10)--(1,10)--cycle (4,0)--(5.2,1.1)--(3.6,10.55)--(3,10) (3.6,10.55)--(1.6,10.55)--(1,10); \node[below] at (2,10) {2}; \node at (2.6,5) {10}; \node[above] at (2,0) {4};
\end{tikzpicture}}
\expandafter\def\csname rosenfig18\endcsname{\begin{tikzpicture}[rosen,x=6mm,y=6mm]
 \draw (0,0)--(12,0)--(6,8)--cycle (3.6,0)--(3.6,4.8)--(8.4,4.8)--(8.4,0) (6,0)--(6,8); \node[left] at (3.5,5) {10}; \node[right] at (8.5,5) {10}; \node[left] at (1.75,2.6) {6}; \node[right] at (10.25,2.6) {6}; \node[above] at (4.8,0) {12};
 \node[below] at (1.8,0) {$3\frac35$}; \node[below] at (6,0) {$4\frac45$}; \node[below] at (10.2,0) {$3\frac35$};
\end{tikzpicture}}

\hypersetup{pdftitle={al-Khwārizmī: Arithmetic, Algebra, Astronomical Tables. Arabic, Latin, German and English},pdfauthor={al-Khwārizmī; Gerard of Cremona; Adelard of Bath; Frederic Rosen; Heinrich Suter; Julius Ruska},pdfsubject={Reading edition}}
\renewcommand{\GuideLinks}{\quad\Go{glossary}{Glossary}\quad\Go{notation}{Signs}\quad\Go{edition}{Edition}}
\renewcommand{\RosenMade}{Claude Opus 5.6 (effort max) put the English together from five digitised copies, word by word, looked at the page image wherever they disagreed, and read it whole once; the preface and all the notes were read in the page images, and every equation that has numbers was computed again. The eighteen figures are drawn after the print, with Latin letters for the English and with the Arabic ones for the Arabic. The Arabic was read from the page images as well. It began as a machine reading; Claude Opus 5.6 (effort max) went through all 122 pages beside the images and typed nine of them anew. A transcription of the edition of Cairo 1939 served to point out doubtful places; every reading is that of the print of 1831.}
\renewcommand{\LiteratureList}{%
\Work{Folkerts}{Menso Folkerts, with Paul Kunitzsch, \emph{Die älteste lateinische Schrift über das indische Rechnen nach al-Ḫwārizmī}, Munich: Bayerische Akademie der Wissenschaften, 1997. The complete Latin arithmetic with a German translation.}%
\Work{CrossleyHenry}{John N. Crossley and Alan S. Henry, “Thus Spake al-Khwārizmī: A Translation of the Text of Cambridge University Library Ms.\ Ii.vi.5”, \emph{Historia Mathematica} 17 (1990), 103–131.}%
\Work{Rashed}{Roshdi Rashed, \emph{Al-Khwārizmī: The Beginnings of Algebra}, London: Saqi, 2009. The Arabic text from more manuscripts, with an English translation and a commentary.}%
\Work{Hughes}{Barnabas Hughes, “Gerard of Cremona's Translation of al-Khwārizmī's \emph{al-Jabr}: A Critical Edition”, \emph{Mediaeval Studies} 48 (1986), 211–263; and \emph{Robert of Chester's Latin Translation of al-Khwārizmī's al-Jabr: A New Critical Edition}, Stuttgart: Steiner, 1989.}%
\Work{Neugebauer}{Otto Neugebauer, \emph{The Astronomical Tables of al-Khwārizmī}, Copenhagen: Munksgaard, 1962. Translation of the Latin version edited by Suter, with commentaries.}%
\Work{DalenKh}{Benno van Dalen, “Al-Khwārizmī's Astronomical Tables Revisited: Analysis of the Equation of Time”, reprinted in his \emph{Islamic Astronomical Tables}, Routledge.}%
\par\noindent None of these was used for the texts and translations of this book.\par}

\renewcommand{\CoverArabic}{\PLink{ro-ar-start}{Arabic}\\}

\usepackage{onepass}
\begin{document}
\Drop{cover}{-1}{Cover}
\thispagestyle{empty}\noindent\Series{READING EDITION IN ARABIC, LATIN, GERMAN AND ENGLISH}\par
\vspace*{3mm}
\noindent{\fontsize{27}{33}\selectfont\color{Ink}al-Khwārizmī\hfill\AR{الخوارزمى}\par}
\vskip 3mm
\noindent{\fontsize{21}{26}\selectfont\color{Ink}Arithmetic, Algebra, Astronomical Tables\par}
\vskip 4mm\Rule\vskip 4mm
\noindent Muḥammad ibn Mūsā al-Khwārizmī worked at Baghdad under the caliph al-Maʾmūn (813–833). Algebra has its name from the title of one of his books, and the algorithm has its name from him. Here are three of his works, with the older editions and studies that opened them to modern readers: the arithmetic, which survives only in Latin; the \emph{Algebra}, in Arabic, in Latin and in English; and the astronomical tables, in the Latin version of a later Arabic reworking.\par
\PartName{I\quad ARITHMETIC}
\Choice{Algoritmi de numero Indorum}{Reckoning with the Indian numerals. The Latin text of the twelfth century, after the edition of Baldassarre Boncompagni, 1857}{\PLink{ar-la-start}{Latin}\\\PLink{ar-en-start}{English}}
\PartName{II\quad ALGEBRA}
\Choice{The Algebra of Mohammed ben Musa}{Frederic Rosen's edition of the Arabic text with his English translation and notes, 1831}{\CoverArabic\PLink{ro-en-start}{English}}
\Choice{Liber de algebra et almuchabala}{The Latin translation of Gerard of Cremona, twelfth century, after the text of Guillaume Libri, 1838}{\PLink{ge-la-start}{Latin}\\\PLink{ge-en-start}{English}}
\Choice{Zur ältesten arabischen Algebra und Rechenkunst}{Julius Ruska on the words and the reckoning of the Arabic \emph{Algebra}, 1917}{\PLink{rk-de-start}{German}\\\PLink{rk-en-start}{English}}
\PartName{III\quad ASTRONOMICAL TABLES}
\Choice{Zīj al-Khwārizmī}{The rules and the 116 tables in the Latin of Adelard of Bath, with the introduction and the commentary of Heinrich Suter, 1914}{\PLink{zi-la-start}{Latin}\\\PLink{zi-de-start}{German}\\\PLink{zi-en-start}{English}}
\vskip 5mm
\noindent\begin{minipage}[t]{.47\linewidth}\Series{CONTENTS}\par\vskip 5pt\raggedright
\Go{contents}{The parts of the book}\par\smallskip\Go{concordance}{The chapters of the Algebra in its versions, side by side}\par\end{minipage}\hfill
\begin{minipage}[t]{.47\linewidth}\Series{APPENDIX}\par\vskip 5pt\raggedright
\Go{notes}{Notes on the text of the arithmetic}\par\Go{corrections}{Corrections to the prints}\par\Go{glossary}{Glossary in four languages}\par\Go{notation}{Numbers and signs}\par\Go{edition}{Text, sources and credits}\par\end{minipage}\par
\vfill
\noindent{\small The numbers in the margins are pages of the older editions. Each opens the same page in the other language. The line at the head of a page leads to the contents and to the other languages.\par}
\vskip 3mm\Rule\vskip 3mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par
\clearpage

\clearpage\pagestyle{guide}\Drop{contents}{0}{Contents}\Banner{CONTENTS}{The parts of the book}
\noindent The titles are in English, with those of the original in italics. The numbers are pages of this book and lead there.\par
\CPart{I}{I\quad THE ARITHMETIC}
\CWork{ar}{\emph{Algoritmi de numero Indorum}}{\CHd{Latin}\CHd{English}}\CWid=121mm
\CLine{The praise of God and the purpose of the book}{Praefatio}{\CPage{ar-la-u1}\CPage{ar-en-u1}}
\CLine{The nine letters; one as the root of number}{Novem literae; unum radix numeri}{\CPage{ar-la-u3}\CPage{ar-en-u3}}
\CLine{The places, and the little circle for an empty place}{Differentiae; circulus}{\CPage{ar-la-u4}\CPage{ar-en-u4}}
\CLine{Hundreds and thousands; carrying to the next place}{Centeni et milleni}{\CPage{ar-la-u5}\CPage{ar-en-u5}}
\CLine{Reading a large number}{Numerus multus legendus}{\CPage{ar-la-u6}\CPage{ar-en-u6}}
\CLine{Addition and subtraction}{Additio et diminutio}{\CPage{ar-la-u8}\CPage{ar-en-u8}}
\CLine{Halving and doubling}{Mediatio et duplatio}{\CPage{ar-la-u10}\CPage{ar-en-u10}}
\CLine{Multiplication, with the example 2326 by 214}{Multiplicatio}{\CPage{ar-la-u11}\CPage{ar-en-u11}}
\CLine{The proof by nines}{Probatio per novem}{\CPage{ar-la-u13}\CPage{ar-en-u13}}
\CLine{Division}{Divisio}{\CPage{ar-la-u14}\CPage{ar-en-u14}}
\CLine{The example 46468 by 324}{Exemplum divisionis}{\CPage{ar-la-u15}\CPage{ar-en-u15}}
\CLine{Division by one figure, and a shortening}{Divisio per unam differentiam}{\CPage{ar-la-u17}\CPage{ar-en-u17}}
\CLine{Fractions of sixty, and their multiplication}{Fractiones de sexaginta}{\CPage{ar-la-u18}\CPage{ar-en-u18}}
\CLine{Division with fractions}{Divisio cum fractionibus}{\CPage{ar-la-u22}\CPage{ar-en-u22}}
\CLine{Setting down, adding and subtracting fractions}{Fractiones constituendae}{\CPage{ar-la-u24}\CPage{ar-en-u24}}
\CLine{Doubling and halving fractions; other fractions than sixtieths}{Aliae fractiones}{\CPage{ar-la-u26}\CPage{ar-en-u26}}
\CPart{II}{II\quad THE ALGEBRA}
\par\noindent\Go{concordance}{The chapters of the Algebra in its versions, side by side}\hfill\Go{concordance}{\PageFor{concordance}}\par
\CWork{ro}{Frederic Rosen, 1831: the Arabic text and the English translation}{\CHd{Arabic}\CHd{English}}\CWid=121mm
\CLine{Preface}{}{\CPage{}\CPage{ro-en-H1}}
\CLine{The author’s preface}{}{\CPage{ro-ar-1}\CPage{ro-en-H2}}
\CLine{Mohammed ben Musa’s Compendium on Calculating by Completion and Reduction}{}{\CPage{ro-ar-3}\CPage{ro-en-H3}}
\CLine{On multiplication}{}{\CPage{ro-ar-h1}\CPage{ro-en-H7}}
\CLine{On addition and subtraction}{}{\CPage{ro-ar-h2}\CPage{ro-en-H8}}
\CLine{On division}{}{\CPage{ro-ar-h3}\CPage{ro-en-H9}}
\CLine{Of the six problems}{}{\CPage{ro-ar-h4}\CPage{ro-en-H11}}
\CLine{Various questions}{}{\CPage{ro-ar-h5}\CPage{ro-en-H18}}
\CLine{On mercantile transactions}{}{\CPage{ro-ar-h6}\CPage{ro-en-H19}}
\CLine{Mensuration}{}{\CPage{ro-ar-h7}\CPage{ro-en-H20}}
\CLine{On legacies}{}{\CPage{ro-ar-h8}\CPage{ro-en-H21}}
\CLine{\quad On Capital, and Money lent}{}{\CPage{ro-ar-h9}\CPage{ro-en-H22}}
\CLine{\quad On another Species of Legacy}{}{\CPage{ro-ar-h10}\CPage{ro-en-H23}}
\CLine{\quad On another Species of Legacies}{}{\CPage{ro-ar-h11}\CPage{ro-en-H24}}
\CLine{\quad On another Species of Legacies}{}{\CPage{ro-ar-71}\CPage{ro-en-H25}}
\CLine{\quad On another Species of Legacies}{}{\CPage{ro-ar-73}\CPage{ro-en-H26}}
\CLine{\quad On another Species of Legacies}{}{\CPage{ro-ar-76}\CPage{ro-en-H27}}
\CLine{\quad On the Legacy with a Dirhem}{}{\CPage{ro-ar-h12}\CPage{ro-en-H28}}
\CLine{\quad On Completement}{}{\CPage{ro-ar-h13}\CPage{ro-en-H29}}
\CLine{Computation of returns}{}{\CPage{ro-ar-h14}\CPage{ro-en-H30}}
\CLine{\quad On Marriage in Illness}{}{\CPage{ro-ar-h15}\CPage{ro-en-H31}}
\CLine{\quad On Emancipation in Illness}{}{\CPage{ro-ar-h16}\CPage{ro-en-H32}}
\CLine{\quad On return of the Dowry}{}{\CPage{ro-ar-h17}\CPage{ro-en-H33}}
\CLine{\quad On Surrender in Illness}{}{\CPage{ro-ar-h18}\CPage{ro-en-H34}}
\CLine{Notes}{}{\CPage{}\CPage{ro-en-H35}}
\CWork{ge}{Gerard of Cremona's Latin (12th century)}{\CHd{Latin}\CHd{English}}\CWid=121mm
\CLine{The purpose; the three kinds of number}{}{\CPage{ge-la-u1}\CPage{ge-en-u1}}
\CLine{The three simple cases}{}{\CPage{ge-la-u4}\CPage{ge-en-u4}}
\CLine{The three composite cases}{}{\CPage{ge-la-u8}\CPage{ge-en-u8}}
\CLine{The reasons for the halving, shown in figures}{}{\CPage{ge-la-u14}\CPage{ge-en-u14}}
\CLine{On multiplication}{}{\CPage{ge-la-H20}\CPage{ge-en-H20}}
\CLine{On addition and subtraction}{}{\CPage{ge-la-H36}\CPage{ge-en-H36}}
\CLine{The six questions}{}{\CPage{ge-la-H45}\CPage{ge-en-H45}}
\CLine{Various questions}{}{\CPage{ge-la-u52}\CPage{ge-en-u52}}
\CLine{The agreements of merchants}{}{\CPage{ge-la-H64}\CPage{ge-en-H64}}
\CLine{Further questions, from another copy}{}{\CPage{ge-la-H68}\CPage{ge-en-H68}}
\CWork{rk}{Julius Ruska, 1917: \emph{Zur ältesten arabischen Algebra und Rechenkunst}}{\CHd{German}\CHd{English}}\CWid=121mm
\CLine{Introduction}{Einleitung}{\CPage{rk-de-3}\CPage{rk-en-3}}
\CLine{I. The Title of the Algebra of Muḥammad b. Mūsā}{I. Der Titel der Algebra des Muḥammad b. Mūsā}{\CPage{rk-de-H1}\CPage{rk-en-H1}}
\CLine{II. The Liber augmenti et diminutionis and the kitāb alǵamʿ waltafrīḳ}{II. Das Liber augmenti et diminutionis und das kitāb alǵamʿ waltafrīḳ}{\CPage{rk-de-H2}\CPage{rk-en-H2}}
\CLine{III. The Regula Sermonis}{III. Die Regula Sermonis}{\CPage{rk-de-H3}\CPage{rk-en-H3}}
\CLine{IV. Survey of the Contents of the Algebra of Muḥammad b. Mūsā, and the Judgments on Its Sources from \textsc{Cossali} to \textsc{Cantor}}{IV. Inhaltsübersicht der Algebra Muḥammad b. Mūsās und Beurteilung ihrer Quellen von \textsc{Cossali} bis \textsc{Cantor}}{\CPage{rk-de-H4}\CPage{rk-en-H4}}
\CLine{V. On the History of the Arabic Notations for Numbers}{V. Zur Geschichte der arabischen Zahlbezeichnungen}{\CPage{rk-de-H5}\CPage{rk-en-H5}}
\CLine{VI. On the Inheritance Problems in the Algebra of Muḥammad b. Mūsā, and the Original Use of the Terms \emph{māl} and \emph{schaiʾ}}{VI. Über die Erbteilungsaufgaben in der Algebra des Muḥammad b. Mūsā und die ursprüngliche Anwendung der Termini \emph{māl} und \emph{schaiʾ}}{\CPage{rk-de-H6}\CPage{rk-en-H6}}
\CLine{VII. The Terminology of the Quadratic Equations}{VII. Die Terminologie der quadratischen Gleichungen}{\CPage{rk-de-H7}\CPage{rk-en-H7}}
\CLine{VIII. On the Construction of the Number System}{VIII. Zum Aufbau des Zahlensystems}{\CPage{rk-de-H8}\CPage{rk-en-H8}}
\CLine{IX. The Names of the Arabic Numerals}{IX. Die Namen der arabischen Ziffern}{\CPage{rk-de-H9}\CPage{rk-en-H9}}
\CLine{X. The Chapter on Dealings}{X. Das Kapitel von den Geschäften}{\CPage{rk-de-H10}\CPage{rk-en-H10}}
\CLine{XI. From the Chapter on Measurement}{XI. Aus dem Kapitel über die Messung}{\CPage{rk-de-H11}\CPage{rk-en-H11}}
\CLine{XII. Muḥammad b. Mūsā's Algebra as Part of His Whole Scientific Achievement}{XII. Muḥammad b. Mūsās Algebra als Teil seiner wissenschaftlichen Gesamtleistung}{\CPage{rk-de-H12}\CPage{rk-en-H12}}
\CLine{Supplement to \GoX{rk-en-91}{p. 91}}{Nachtrag zu \GoX{rk-de-91}{S. 91}}{\CPage{rk-de-HS}\CPage{rk-en-HS}}
\CLine{Index I. Words and Subjects}{Index I. Wort- und Sachindex}{\CPage{rk-de-I1}\CPage{rk-en-I1}}
\CLine{Index II. Proper Names}{Index II. Eigennamen}{\CPage{rk-de-I2}\CPage{rk-en-I2}}
\CPart{III}{III\quad THE ASTRONOMICAL TABLES}
\CWork{zi}{Heinrich Suter, 1914: rules, tables and commentary}{\CHd{Latin}\CHd{German}\CHd{English}}\CWid=107mm
\CSub{Before the text}
\CLine{Foreword}{Vorwort}{\CPage{}\CPage{zi-de-s0}\CPage{zi-en-F02-0}}
\CLine{Introduction}{Einleitung}{\CPage{}\CPage{zi-de-s6}\CPage{zi-en-F02-6}}
\CSub{The rules}
\CLine{1. Description of the year of the Arabs}{Descriptio anni arabum}{\CPage{zi-la-c1}\CPage{}\CPage{zi-en-c1}}
\CLine{2. Description of the year of the Romans}{Descriptio anni romanorum}{\CPage{zi-la-c2}\CPage{}\CPage{zi-en-c2}}
\CLine{3. On the headings of the numbers}{De numerorum praescriptionibus}{\CPage{zi-la-c3}\CPage{}\CPage{zi-en-c3}}
\CLine{4. On the beginning of the months of the Arabs, by the table written below}{De introitu mensium arabum secundum tabulam subscriptam}{\CPage{zi-la-c4}\CPage{}\CPage{zi-en-c4}}
\CLine{5. On finding the bissextile year}{De anni bissextilis inventione}{\CPage{zi-la-c5}\CPage{}\CPage{zi-en-c5}}
\CLine{6. On the division of the circles}{De divisione rotarum}{\CPage{zi-la-c6}\CPage{}\CPage{zi-en-c6}}
\CLine{7. On the \emph{elwacat}, that is, the mean of the planets}{De elwacat id est medio planetarum}{\CPage{zi-la-c7}\CPage{}\CPage{zi-en-c7}}
\CLine{8. On finding the place of the sun}{De loco solis inveniendo}{\CPage{zi-la-c8}\CPage{}\CPage{zi-en-c8}}
\CLine{9. On finding the place of the moon}{De inveniendo loco lunae}{\CPage{zi-la-c9}\CPage{}\CPage{zi-en-c9}}
\CLine{10. On finding the place of Saturn, Jupiter and Mars}{De inventione loci Saturni, Iovis et Martis}{\CPage{zi-la-c10}\CPage{}\CPage{zi-en-c10}}
\CLine{11. On finding the places of Venus and Mercury}{De locis Veneris et Mercurii inveniendis}{\CPage{zi-la-c11}\CPage{}\CPage{zi-en-c11}}
\CLine{12. On finding the place of the Dragon}{De loco draconis inveniendo}{\CPage{zi-la-c12}\CPage{}\CPage{zi-en-c12}}
\CLine{13. On the station, the progression and the retrogradation of the planets}{De statione et progressione et retrogradatione planetarum}{\CPage{zi-la-c13}\CPage{}\CPage{zi-en-c13}}
\CLine{14. On the interval of time, according to the stations just described}{De spatio temporis secundum praedictas stationes}{\CPage{zi-la-c14}\CPage{}\CPage{zi-en-c14}}
\CLine{15. The door to the knowledge of the declination (\emph{obliquatio}) of the sun}{Porta scientiae obliquationis solis}{\CPage{zi-la-c15}\CPage{}\CPage{zi-en-c15}}
\CLine{16. On the latitude of the moon}{De latitudine lunae}{\CPage{zi-la-c16}\CPage{}\CPage{zi-en-c16}}
\CLine{17. On the latitude of the three upper planets}{De latitudine trium superiorum planetarum}{\CPage{zi-la-c17}\CPage{}\CPage{zi-en-c17}}
\CLine{18. On the apogee (\emph{sublimatio}) and perigee (\emph{submissio}) of the planets}{De sublimatione et submissione planetarum}{\CPage{zi-la-c18}\CPage{}\CPage{zi-en-c18}}
\CLine{19. On the Dragons of the planets}{De draconibus planetarum}{\CPage{zi-la-c19}\CPage{}\CPage{zi-en-c19}}
\CLine{20. On the daily motion of the moon}{De motu lunae diurno}{\CPage{zi-la-c20}\CPage{}\CPage{zi-en-c20}}
\CLine{21. On the daily motion of the sun}{De motu solis diurno}{\CPage{zi-la-c21}\CPage{}\CPage{zi-en-c21}}
\CLine{22. On the appearance of the moon on the evening of the twenty-ninth day}{De apparitione lunae vigesima nona die ad vesperum}{\CPage{zi-la-c22}\CPage{}\CPage{zi-en-c22}}
\CLine{23. How to find the \emph{elgeib} from the arc, and conversely}{Inventio elgeib per arcum et e converso}{\CPage{zi-la-c23}\CPage{}\CPage{zi-en-c23}}
\CLine{24. On finding the latitude of any dwelling place}{De latitudine cuiuslibet habitationis invenienda}{\CPage{zi-la-c24}\CPage{}\CPage{zi-en-c24}}
\CLine{25. The ascensions (\emph{horoscopi}) of the signs by the \emph{elfelek elmustakim}}{Horoscopi signorum iuxta elfelek elmustakim}{\CPage{zi-la-c25}\CPage{}\CPage{zi-en-c25}}
\CLine{26. With how many degrees each sign rises in any region}{Quot gradibus in qualibet regione quodlibet oriatur signum}{\CPage{zi-la-c26}\CPage{}\CPage{zi-en-c26}}
\CLine{27. How great the hour of any day is in any region}{Quanta sit hora cuiuslibet diei in qualibet regione}{\CPage{zi-la-c27}\CPage{}\CPage{zi-en-c27}}
\CLine{26a. On the rising of the signs in any region by the equinoctial circle}{De ortu signorum in qualibet regione secundum aequinoctialem circulum}{\CPage{zi-la-c26a}\CPage{}\CPage{zi-en-c26a}}
\CLine{28. How the shadow \emph{elmustewia} of any body is weighed by the \emph{artifa} of the sun}{Quomodo per artifa solis cuiuslibet corporis umbra elmustewia perpendatur}{\CPage{zi-la-c28}\CPage{}\CPage{zi-en-c28}}
\CLine{28a. How the \emph{artifa} of the sun is weighed by the shadow}{Quomodo per umbram artifa solis perpendatur}{\CPage{zi-la-c28a}\CPage{}\CPage{zi-en-c28a}}
\CLine{28b. How the shadow \emph{elmankuz} is weighed by the \emph{artifa} of the sun}{Quomodo per artifa solis umbra elmankuz perpendatur}{\CPage{zi-la-c28b}\CPage{}\CPage{zi-en-c28b}}
\CLine{29. On the \emph{elbuht} and how to find it}{De elbuht et inventione eius}{\CPage{zi-la-c29}\CPage{}\CPage{zi-en-c29}}
\CLine{30. On the size of the circle of the sun}{De quantitate rotae solis}{\CPage{zi-la-c30}\CPage{}\CPage{zi-en-c30}}
\CLine{30a. On the size of the circle of the moon}{De quantitate rotae lunae}{\CPage{zi-la-c30a}\CPage{}\CPage{zi-en-c30a}}
\CLine{31. On the \emph{elistima} and the \emph{elistikbel}, that is, the conjunction and the opposition}{De elistima et elistikbel id est coniunctione et oppositione}{\CPage{zi-la-c31}\CPage{}\CPage{zi-en-c31}}
\CLine{32. The knowledge of the degree of the middle of the sky and of the arrangement of the 12 houses}{Scientia gradus medii caeli et dispositionis casarum XII}{\CPage{zi-la-c32}\CPage{}\CPage{zi-en-c32}}
\CLine{33. How an eclipse of the sun and of the moon should be noted}{Quomodo defectus solis et lunae notari debeat}{\CPage{zi-la-c33}\CPage{}\CPage{zi-en-c33}}
\CLine{34. On the differences of the sight of the moon by the hours of longitude and latitude}{De diversitatibus aspiciendi lunam secundum horas longitudinis et latitudinis}{\CPage{zi-la-c34}\CPage{}\CPage{zi-en-c34}}
\CLine{35. On the differences of the eclipses of the sun}{De diversitatibus defectuum solis}{\CPage{zi-la-c35}\CPage{}\CPage{zi-en-c35}}
\CLine{36. On the equation of the 12 houses}{De aequatione XII domorum}{\CPage{zi-la-c36}\CPage{}\CPage{zi-en-c36}}
\CLine{37. How the radiation of the stars, whether sextile, quartile or trine, is found}{Quomodo stellarum radiatio sive exagonalis sive tetragonalis sive trigonalis inveniatur}{\CPage{zi-la-c37}\CPage{}\CPage{zi-en-c37}}
\CSub{Suter's commentary}
\CLine{1. Description of the Arab year}{Beschreibung des arabischen Jahres}{\CPage{}\CPage{zi-de-k1}\CPage{zi-en-k1}}
\CLine{2. Description of the Roman year}{Beschreibung des römischen Jahres}{\CPage{}\CPage{zi-de-k2}\CPage{zi-en-k2}}
\CLine{3. On the headings of the columns of the tables}{Über die Überschriften der Tafel-Kolonnen}{\CPage{}\CPage{zi-de-k3}\CPage{zi-en-k3}}
\CLine{4. On the beginning of the Arab months}{Über den Beginn der arabischen Monate}{\CPage{}\CPage{zi-de-k4}\CPage{zi-en-k4}}
\CLine{5. On finding the Roman year}{Über die Auffindung des römischen Jahres}{\CPage{}\CPage{zi-de-k5}\CPage{zi-en-k5}}
\CLine{6. On the division of the sphere}{Über die Einteilung der Sphäre}{\CPage{}\CPage{zi-de-k6}\CPage{zi-en-k6}}
\CLine{7. On the mean motion of the planets}{Über die mittlere Bewegung der Planeten}{\CPage{}\CPage{zi-de-k7}\CPage{zi-en-k7}}
\CLine{8. On finding the (true) place of the sun}{Über die Auffindung des (wahren) Ortes der Sonne}{\CPage{}\CPage{zi-de-k8}\CPage{zi-en-k8}}
\CLine{9. On finding the (true) place of the moon}{Über die Auffindung des (wahren) Ortes des Mondes}{\CPage{}\CPage{zi-de-k9}\CPage{zi-en-k9}}
\CLine{10. Determination of the (true) place of the three upper planets}{Bestimmung des (wahren) Ortes der drei obern Planeten}{\CPage{}\CPage{zi-de-k10}\CPage{zi-en-k10}}
\CLine{11. Determination of the (true) place of the two lower planets}{Bestimmung des (wahren) Ortes der zwei untern Planeten}{\CPage{}\CPage{zi-de-k11}\CPage{zi-en-k11}}
\CLine{12. Determination of the longitude of the nodes of the moon}{Bestimmung der Länge der Mondknoten}{\CPage{}\CPage{zi-de-k12}\CPage{zi-en-k12}}
\CLine{13. On the stations and the forward and backward motion of the planets}{Über die Stationen und das Vor- und Rückwärtsschreiten der Planeten}{\CPage{}\CPage{zi-de-k13}\CPage{zi-en-k13}}
\CLine{14. On the time of the direct and the retrograde motion}{Über die Zeit der Rechtläufigkeit und Rückläufigkeit}{\CPage{}\CPage{zi-de-k14}\CPage{zi-en-k14}}
\CLine{15. On the declination of the sun}{Über die Deklination der Sonne}{\CPage{}\CPage{zi-de-k15}\CPage{zi-en-k15}}
\CLine{16. On the latitude of the moon}{Über die Breite des Mondes}{\CPage{}\CPage{zi-de-k16}\CPage{zi-en-k16}}
\CLine{17. On the latitude of the planets}{Über die Breite der Planeten}{\CPage{}\CPage{zi-de-k17}\CPage{zi-en-k17}}
\CLine{18. On the apogee and the perigee of the planets}{Über Apogeum und Perigeum der Planeten}{\CPage{}\CPage{zi-de-k18}\CPage{zi-en-k18}}
\CLine{19. On the nodes of the planets}{Über die Knotenpunkte der Planeten}{\CPage{}\CPage{zi-de-k19}\CPage{zi-en-k19}}
\CLine{20 and 21. On the daily motion of the moon and of the sun}{Über die tägliche Bewegung des Mondes und der Sonne}{\CPage{}\CPage{zi-de-k20}\CPage{zi-en-k20}}
\CLine{22. On the appearance of the moon on the evening of the 29th day (of the month)}{Über das Erscheinen des Mondes am Abend des 29. Tages (des Monats)}{\CPage{}\CPage{zi-de-k22}\CPage{zi-en-k22}}
\CLine{23. On finding the sine from the arc and conversely}{Über die Auffindung des Sinus aus dem Bogen und umgekehrt}{\CPage{}\CPage{zi-de-k23}\CPage{zi-en-k23}}
\CLine{24. On finding the latitude of any place}{Über die Auffindung der Breite eines beliebigen Ortes}{\CPage{}\CPage{zi-de-k24}\CPage{zi-en-k24}}
\CLine{25. The ascensions of the signs of the zodiac in the right sphere}{Die Aufgänge der Tierkreiszeichen in der geraden Sphäre}{\CPage{}\CPage{zi-de-k25}\CPage{zi-en-k25}}
\CLine{26 and 26$^a$. With how many degrees (of the equator) each sign of the zodiac rises at any place}{Mit wie viel Graden (des Aequators) an einem beliebigen Orte jedes Tierkreiszeichen aufsteigt}{\CPage{}\CPage{zi-de-k26}\CPage{zi-en-k26}}
\CLine{27. Determination of the size of the seasonal hour of any day for any place}{Bestimmung der Grösse der Zeitstunde eines beliebigen Tages für einen beliebigen Ort}{\CPage{}\CPage{zi-de-k27}\CPage{zi-en-k27}}
\CLine{28–28$^b$. How the two shadows are determined from the altitude of the sun, and conversely}{Wie man aus der Höhe der Sonne die beiden Schatten bestimmt und umgekehrt}{\CPage{}\CPage{zi-de-k28-28}\CPage{zi-en-k28}}
\CLine{29. On \emph{elbuht} and how to find it}{Über elbuht und seine Auffindung}{\CPage{}\CPage{zi-de-k29}\CPage{zi-en-k29}}
\CLine{30 and 30$^a$. On the apparent diameters of the sun and the moon}{Über die scheinbaren Sonnen- und Monddurchmesser}{\CPage{}\CPage{zi-de-k30}\CPage{zi-en-k30}}
\CLine{31. On the conjunction and the opposition of the sun and the moon}{Über Konjunktion und Opposition von Sonne und Mond}{\CPage{}\CPage{zi-de-k31}\CPage{zi-en-k31}}
\CLine{33. How the eclipse of the moon is determined}{Wie die Verfinsterung des Mondes bestimmt wird}{\CPage{}\CPage{zi-de-k33}\CPage{zi-en-k33}}
\CLine{34. On the parallaxes of the moon in longitude and latitude}{Über die Parallaxen des Mondes in Länge und Breite}{\CPage{}\CPage{zi-de-k34}\CPage{zi-en-k34}}
\CLine{35. On the eclipse of the sun}{Über die Verfinsterung der Sonne}{\CPage{}\CPage{zi-de-k35}\CPage{zi-en-k35}}
\CLine{32 and 36. On the division of the twelve astrological houses}{Über die Verteilung der zwölf astrologischen Häuser}{\CPage{}\CPage{zi-de-k32}\CPage{zi-en-k32}}
\CLine{37. On the places of the casting of the rays}{Über die Örter der Strahlenwerfung}{\CPage{}\CPage{zi-de-k37}\CPage{zi-en-k37}}
\CLine{On the conversion of the years of birth}{Über die Umwandlung der Geburtsjahre}{\CPage{}\CPage{zi-de-s572}\CPage{zi-en-K24-9}}
\CLine{On the domicilia, exaltationes, decani, etc. (the houses, exaltations, decans, etc.) of the planets}{Über die Domicilia, Exaltationes, Decani, etc. der Planeten}{\CPage{}\CPage{zi-de-s578}\CPage{zi-en-K24-15}}
\CSub{The tables}
\CLine{1–3a\quad The calendars: Roman, Arab, Persian and Egyptian years}{}{\CPage{zi-la-t1}\CPage{}\CPage{zi-en-t1}}
\CLine{4–8\quad The mean motions of the sun and the moon}{}{\CPage{zi-la-t4}\CPage{}\CPage{zi-en-t4}}
\CLine{9–18\quad The mean motions of the five planets}{}{\CPage{zi-la-t9}\CPage{}\CPage{zi-en-t9}}
\CLine{19–20\quad The mean motion of the node}{}{\CPage{zi-la-t19}\CPage{}\CPage{zi-en-t19}}
\CLine{21–26\quad The equations of the sun and the moon, the declination, the moon's latitude}{}{\CPage{zi-la-t21}\CPage{}\CPage{zi-en-t21}}
\CLine{27–32\quad Saturn: equations, stations, latitude}{}{\CPage{zi-la-t27}\CPage{}\CPage{zi-en-t27}}
\CLine{33–38\quad Jupiter}{}{\CPage{zi-la-t33}\CPage{}\CPage{zi-en-t33}}
\CLine{39–44\quad Mars}{}{\CPage{zi-la-t39}\CPage{}\CPage{zi-en-t39}}
\CLine{45–50\quad Venus}{}{\CPage{zi-la-t45}\CPage{}\CPage{zi-en-t45}}
\CLine{51–56\quad Mercury}{}{\CPage{zi-la-t51}\CPage{}\CPage{zi-en-t51}}
\CLine{57a, 57b\quad The first appearance of the crescent}{}{\CPage{zi-la-t57a-57b}\CPage{}\CPage{zi-en-t57a-57b}}
\CLine{58, 58a\quad The sines}{}{\CPage{zi-la-t58}\CPage{}\CPage{zi-en-t58}}
\CLine{59–59b\quad The right ascensions}{}{\CPage{zi-la-t59}\CPage{}\CPage{zi-en-t59}}
\CLine{60\quad The shadows}{}{\CPage{zi-la-t60}\CPage{}\CPage{zi-en-t60}}
\CLine{61–66\quad The hourly motions and the apparent sizes of the sun and the moon}{}{\CPage{zi-la-t61}\CPage{}\CPage{zi-en-t61}}
\CLine{67, 68\quad The equation of time}{}{\CPage{zi-la-t67}\CPage{}\CPage{zi-en-t67}}
\CLine{69–72\quad Conjunctions and oppositions}{}{\CPage{zi-la-t69}\CPage{}\CPage{zi-en-t69}}
\CLine{73–76\quad The eclipses of the moon}{}{\CPage{zi-la-t73}\CPage{}\CPage{zi-en-t73}}
\CLine{77, 77a\quad The parallaxes of the moon}{}{\CPage{zi-la-t77}\CPage{}\CPage{zi-en-t77}}
\CLine{78\quad The eclipses of the sun}{}{\CPage{zi-la-t78}\CPage{}\CPage{zi-en-t78}}
\CLine{79–90\quad The division of the houses}{}{\CPage{zi-la-t79}\CPage{}\CPage{zi-en-t79}}
\CLine{91–114\quad The projection of the rays}{}{\CPage{zi-la-t91}\CPage{}\CPage{zi-en-t91}}
\CLine{115\quad The conversion of the years of nativity}{}{\CPage{zi-la-t115}\CPage{}\CPage{zi-en-t115}}
\CLine{116\quad The lords of the signs, faces and terms}{}{\CPage{zi-la-t116}\CPage{}\CPage{zi-en-t116}}
\CSub{After the tables}
\CLine{Additions and corrections}{Nachträge und Berichtigungen}{\CPage{}\CPage{zi-de-s592}\CPage{zi-en-B01-0}}
\CLine{Glossary}{Glossar}{\CPage{}\CPage{zi-de-G01628}\CPage{zi-en-G01-1}}
\CLine{Index of names and subjects}{Namen- und Sachregister}{\CPage{}\CPage{zi-de-I01938}\CPage{zi-en-I01-0}}
\CPart{IV}{APPENDIX}
\par\noindent\Go{notes}{Notes on the text of the arithmetic}\hfill\Go{notes}{\PageFor{notes}}\par
\par\noindent\Go{corrections}{Corrections to the prints}\hfill\Go{corrections}{\PageFor{corrections}}\par
\par\noindent\Go{glossary}{Glossary: Arabic, Latin, German, English}\hfill\Go{glossary}{\PageFor{glossary}}\par
\par\noindent\Go{notation}{Numbers and signs}\hfill\Go{notation}{\PageFor{notation}}\par
\par\noindent\Go{edition}{Text, sources and credits}\hfill\Go{edition}{\PageFor{edition}}\par
\clearpage

\PartPage{part-I}{I. The arithmetic}{\Banner{I\quad THE ARITHMETIC}{Algoritmi de numero Indorum}}
\noindent al-Khwārizmī wrote a book on reckoning with the numerals of the Indians. It is not known in Arabic, and the Latin translation made of it in the twelfth century is lost too. What is left are Latin reworkings of that translation. The one printed here, which begins with the words \emph{Dixit algorizmi}, is the most direct of them.\par
\noindent It explains the nine numerals and the little circle for the empty place, how numbers are read, addition and subtraction, halving and doubling, multiplication, division, the proof by nines, and the fractions of sixty. It breaks off in the multiplication of fractions, after a little more than half of the work, because the manuscript has lost its last leaves. Baldassarre Boncompagni printed it at Rome in 1857 from this manuscript, Ii.6.5 of Cambridge University Library. A complete manuscript, in New York, was edited by Menso Folkerts in 1997.\par
\noindent The word \emph{algorithm} comes from \emph{algorizmi}, the Latin form of the author's name.\par\medskip
\noindent\PLink{ar-la-start}{Latin text}\qquad\PLink{ar-en-start}{English translation}\qquad\PLink{notes}{Notes on the text}\par

\renewcommand{\BkPre}{Arithmetic: }
\OpenWork{ar}{Arithmetic}{la,en}\Enter{la}{en}\pagestyle{text}\thispagestyle{textfirst}\LatinHyphens
\LangTitle{LATIN TEXT}{Algoritmi de numero Indorum}{an early Latin reworking of al-Khwārizmī's lost book on Indian reckoning, after the edition of Baldassarre Boncompagni, 1857}{Latin text}
\UA{1}\bookmark[dest=\Pre ar-la-u1,level=1]{The praise of God and the purpose of the book}\Pg{1}\LfFirst{102r}DIXIT algoritmi:\Nt{1} laudes deo rectori nostro atque defensori dicamus dignas, que et debitum ei reddant, et augendo multiplicent laudem, deprecemurque eum ut nos dirigat in semita rectitudinis et ducat in uiam ueritatis, et ut auxilietur nobis super bona uoluntate in his que decreuimus exponere ac patefacere de numero indorum per .\textsc{ix}. literas, quibus exposuerunt uniuersum numerum suum causa leuitatis atque abreuiationis, ut hoc opus scilicet redderetur leuius querenti arithmeticam, idest numerum tam maximum quam exiguum, et quicquid in eo est ex multiplicatione et diuisione, collectione quoque ac dispersione\Nt{2} et cetera.

\UA{2}Dixit algoritmi: Cum uidissem yndos constituisse .\textsc{ix}. literas in uniuerso numero suo, propter dispositionem suam quam posuerunt, uolui patefacere de opere quod fit per eas aliquid quod esset leuius discentibus, si deus uoluerit. Si autem indi hoc uoluerunt, et intentio eorum in his .\textsc{ix}. literis fuit causa que mihi patuit, deus direxit me ad hoc. Si uero alia de causa, preter eam quam ego exposui, hoc fecerunt per hoc quod ego exposui, eadem causa certissime et absque ulla dubitatione potuerit inueniri. Leuiterque patebit aspicientibus et discentibus.

\UA{3}\bookmark[dest=\Pre ar-la-u3,level=1]{The nine letters; one as the root of number}Fecerunt igitur .\textsc{ix}. literas, quarum figure sunt he \Gap{}\,\Bn{1}{\Ital{La lacuna indicata con quattro punti nelle linea 25 della presente pagina trovasi anche nel sopraccitato Codice \emph{Ii}. 6. 5 della Biblioteca dell’ Università di Cambridge (carta 102 \emph{recto}, lin. 18).\Nt{3}}}. est quoque diuersitas inter homines in figuris earum: fit autem hec diuersitas in figura quinte litere et sexte, septime quoque \Pg{2}et octaue. Set in hoc nullum impedimentum est. Sunt enim note signantes numerum, et he sunt figure in quibus est illa diuersitas \Gap{}\,\Bn{2}{\Ital{La lacuna indicata con quattro punti nella linea terza della presente pagina trovasi anche nel sopraccitato Codice \emph{Ii}. 6. 5. (carta 102 \emph{recto}, lin. 22).}}. Et iam patefeci in libro algebre et almucabalah, idest restaurationis et oppositionis, quod uniuersus numerus sit compositus, et quod uniuersus numerus componatur super unum. Vnum ergo inuenitur in uniuerso numero; et hoc est quod in alio libro arithmetice dicitur. Quia unum est radix uniuersi numeri, et est extra numerum. Radix numeri est, quare per eum inuenitur omnis numerus. Extra numerum uero est, quare inuenitur per se, idest absque alio aliquo numero. Reliquus autem numerus sine uno inueniri non potest. Cum enim unum dicis, inuentione sui non indiget alio numero. Reliquus autem numerus indiget indiget (\emph{sic}) uno: quare non potes dicere duo uel tria, nisi precedat unum. Nichil aliud est ergo numerus, nisi unitatum collectio; et hoc quod diximus non potes dicere duo uel tria, nisi precedat unum: non de uoce diximus, ut ita dicam, set de re. Non enim \Lf{102v}possunt esse duo uel tria, si unum auferatur. Vnum uero potest esse absque secundo uel tercio. Igitur nichil aliud sunt duo, nisi unius duplicitas uel geminatio: et similiter tria nichil aliud sunt, nisi eiusdem unitatis triplicatio: sic de reliquo numero intellige. Set nunc redeamus ad librum.

\UA{4}\bookmark[dest=\Pre ar-la-u4,level=1]{The places, and the little circle for an empty place}Inueni, inquid algorizmi, omne quod potest dici ex numero, et esse quicquid excedit unum usque in .\textsc{ix}., idest quod est inter .\textsc{ix}. et unum, idest duplicatur unum et fiunt duo; et triplicatur idem unum, fiuntque tria, et sic in ceteris usque in .\textsc{ix}. De inde ponuntur .\textsc{x}. in loco unius, et duplicantur .\textsc{x}. ac triplicantur, quemadmodum factum est de uno, fiuntque ex eorum duplicatione .\textsc{xx}., ex triplicatione .\textsc{xxx}., et ita usque ad .\textsc{xc}. Post hec redeunt .\textsc{c}. in loco unius, et \Pg{3}duplicantur ibi atque triplicantur, quemadmodum factum est de uno et .\textsc{x}.; efficiunturque ex eis .\textsc{cc}. et .\textsc{ccc}. et cetera usque in .\textsc{dcccc}. Rursum ponuntur mille in loco unius; et duplicando et triplicando, ut diximus, fiunt ex eis .\textsc{ii}. milia, et .\textsc{iii}. et cetera usque in infinitum numerum, secundum hunc modum. Et inueni quod operati sunt yndi ex his differentiis.\Nt{4} Quarum prima est differentia unitatum, in qua duplicatur et triplicatur quicquid est inter unum et .\textsc{ix}. Secunda differentia decenorum, in qua duplicatur uel triplicatur quicquid est a .\textsc{x}. in nonaginta. Tercia differentia centenorum, in qua duplicatur uel triplicatur quicquid est a .\textsc{c}. in .\textsc{dcccc}. Quarta uero est differentia milium, in qua duplicatur ac triplicatur quicquid est a mille in .\textsc{ix}. \textsc{m}. Quinta differentia est .\textsc{\Br{x}}. hoc modo: quocienscumque ascenderit numerus, adduntur differentie: erit dispositio numeri ita: Omne unum quod fuerit in superiora (\emph{sic}) differentia, erit in inferiori que est ante ipsam .\textsc{x}.; et quod fuerit .\textsc{x}. inferiori, erit unum in superiori que precedit eam; et erit inicium differentiarum in dextera scriptoris: et hec erit prima earum, et ipsa posita est unitatibus. Cum autem ponerentur .\textsc{x}. in loco unius, et fierent in secunda differentia, essetque figura eorum figura unius, necesse fuit eis figura decenorum, eo quod similis esset figure unius, ut scirent per eam quod essent .\textsc{x}. Proposuerunt igitur ei unam differentiam, et posuerunt in ea circulum paruulum in similitudine .o. litere, ut per hoc scirent quod differentia unitatum esset uacua, et nichil numeri esset in ea preter circulum paruulum, quem diximus occupare eam: et ostenditur quod numerus, qui est in sequenti differentia, esset decenis,\Nt{5} et quod hec esset differentia secunda que est differentia decenorum. Et posuerunt post circulum in predicta differentia secunda quicquid uoluerunt ex numero decenorum de hoc quod est inter .\textsc{x}. et .\textsc{xc}., et he sunt figure decenorum: figura .\textsc{x}. est \Pg{4}hec \Gap{} Figura .\textsc{xx} \Gap{}\,\Bn{4}{\Ital{Le due lacune, ciascuna delle quali è indicata con quattro punti nella prima linea della presente pagina, trovansi anche nel sopraccitato Codice \emph{Ii}. 6. 5. (carta 102 \emph{verso}, lin. 33).}}. Et similiter figura .\textsc{xxx}. est ita, \Lf{103r}et ita usque ad .\textsc{ix}.: erit scilicet circulus in prima differentia, et caracter pertinens ad ipsum numerum in secunda differentia. Hoc autem sciendum est, quod caracter qui sic\Nt{6} in prima differentia, unum; in secunda sic .\textsc{x}.; in tercia .\textsc{c}., atque in quarta .\textsc{\Br{i}}. Et similiter qui sic in prima differentia duo; in secunda sic .\textsc{xx}., et in tercia .\textsc{cc}., et in quarta .\textsc{\Br{ii}}. et sic de ceteris intellige. Nos autem redeamus ad librum.

\UA{5}\bookmark[dest=\Pre ar-la-u5,level=1]{Hundreds and thousands; carrying to the next place}Post differentiam decenorum sequitur sequitur (\emph{sic}) differentia centenorum, in qua duplicatur ac triplicatur quicquid est a .\textsc{c}. in .\textsc{dcccc}.; et eius figura est sicut figura unius in tercia differentia posita ita .100.; et figura ducentorum est sicut figura duorum posita similiter in tercia differentia ita .300.:\Nt{7} figura quoque tercentorum est figura trium posita in tercia differentia ita .300, et sic usque ad nongenta. Hac quoque sequitur differentia milium, in qua similiter duplicatur et triplicatur quicquid est a mille in .\textsc{\Br{ix}}. Cuius figura est sicut figura unius in quarta differentia posita ita .1000: figura duorum milium est sicut figura duorum in quarta differentia posita ita. 2000. et ita usque ad \textsc{ix}. milia: ponuntur autem in differentia quarta ante caracterem tres circuli, ut ostendatur, quod sit in quarta differentia, sicut positus est in secunda differentia unius, et in tercia duo, ut ostenderetur quod essent differentie decenorum uel centenorum: et hoc fit cum non fuerit ante ipsum numerum alius numerus in eadem differentia. Si autem fuerit cum numero, qui ponitur in his differentiis, aliquis numerus infra eum, debet poni in ea differentia que sibi debetur. Verbi gratia: si fuerit cum .\textsc{x}. aliquis numerus de his qui sunt infra eum, utpote .\textsc{xi}, uel \textsc{xii}.,\Nt{8} ponuntur ita .\textsc{ii}.: in prima scilicet differentia, ubi positus erat circulus, ponatur unus, et \Pg{5}in secunda differentia ponatur etiam unum quod sic .\textsc{x}. Similiter si fuerit cum .\textsc{c}. alius\Nt{9} .numerus de his qui sunt infra eum, ponatur in differentia que sibi debetur. Quod ostendamus sub quodam exemplari, et dicamus quod esset numerus .\textsc{ccc}. \textsc{xxv}. Quem cum uellemus ponere in suis differentiis, posuimus ita. Incepimus a dextera scriptoris, et posuimus in prima differentia .\textsc{v}.; in secunda, eundo uersus sinistram partem scriptoris, .\textsc{xx}., et in tercia differentia .\textsc{ccc}., unumquemque numerum in differentia sua, idest unitates in differentia unitatum, que est prima; et decenos in differentia decenorum, que est secunda. Centenos uero in differentia centenorum, que est tercia; et hec est figura .335.\Nt{10}: et similiter erit in aliis differentiis secundum hunc ordinem, idest quocienscumque augmentatus fuerit numerus et creuerint differentie, ponatur unumquodque genus numeri in sua differentia que debetur ei. Cum autem collecti fuerint in aliqua differentiarum .\textsc{x}. uel plus, erigantur ad superiorem differentiam, et fiat de unoquoque .\textsc{x}. in superiori differentia unum. Rursum si fuerit in eadem differentia, ad quam peruenerit numerus ascendendo, alter numerus addatur desuper, et colligantur insimul: et si fuerint in eo .\textsc{x}. uel plus, fiat de unoquoque .\textsc{x}. unum, et erigatur ad superiorem differentiam, idest si collecti fuerint in prima differentia decem, \Lf{103v}fiat de eis unum, et ponatur in secunda differentia: et si in eadem differentia similiter fuerit numerus, iungatur ei: et si fuerint ibi .\textsc{x}., fiat de eis unum, et erigatur etiam ad terciam differentiam. Verbi gratia. Si in prima differentia, que est differentia unitatum, habueris .\textsc{x}., fac de eis unum, et pone ipsum in secunda differentia. In prima uero differentia pone circulum sicut diximus, ut ostendatur due esse differentie. Si uero fuerint .\textsc{xi}., fac de .\textsc{x}. unum, et pone eum in secunda differentia ut supra, et dimitte unum in prima. Si autem inueneris in secunda differentia, ubi posuistis ipsum numerum quem fecisti de .\textsc{x}., aliquem numerum, iunge eum cum illo. Et \Pg{6}si fuerint .\textsc{x}. uel plus, fac de .\textsc{x}. unum, et iterum pone eum in differentia tercia; et quod remanserit infra .\textsc{x}. maneat in suo loco. Quod autem dicimus plus .\textsc{x}., hoc pertinet ad multum numerum. Verbi gratia. Si fuerit in secunda uel tercia differentia magnus numerus, utpote si inueneris in differentia tercia, que est differentia centenorum, .\textsc{ix}.; et si fuerint in differentia secunda .\textsc{x}., facies de .\textsc{x}. unum, et mutabis eum ad terciam differentiam, ubi iunges eum cum .\textsc{ix}., et fiunt .\textsc{x}.: facies unum de ipsis .\textsc{x}., et mutabis eum in quarta differentia, et ibi erit mille. Si uero inuenisses in secunda differentia .\textsc{xx}., et facies de eis duo, addensque\Nt{11} duo super .\textsc{ix}. in tercia differentia, et fierent .\textsc{xi}.: faceres iterum de .\textsc{x}. unum, et mutares eum ad quartam differentiam, ubi esset mille, et remanet unum in tercia differentia: et ideo dicit .\textsc{x}. uel plus. Et hoc sciendum, quare cum mutaueris numerum, et posueris eum in sequenti differentia, debes ponere per caracteres suos, idest si fuerint .\textsc{x}., pones pro eis caracterem qui significat in prima differentia unum; et si fuerint .\textsc{xx}., pones pro eis caracterem qui significat in prima differentia duo, et sic de ceteris intellige. Si uero remanserit in eadem differentia, de qua mutasti numerum, aliquid ex numero, dimitte eum similiter per caracteres suos, idest si remanserit unum uel duo, dimittes eum ibi per caracterem qui significat eundem numerum, idest si remanserit unum, describes ibi caracterem unius; et si remanserint duo, describes ibi caracterem duorum et cetera. Set significabit unaqueque figura secundum quod fuerit differentia, idest in prima differentia significabit unitates; in secunda deceno (\emph{sic}); in tercia centenos et cetera, sicut supra dictum est.

\UA{6}\bookmark[dest=\Pre ar-la-u6,level=1]{Reading a large number}Si autem fuerit numerus multus, et uolueris scire quotus sit, uel quot differentie sint in ipso, ut scribas eum in libro, uel loquaris de eo, scito quod non sit in aliqua differentia plus .\textsc{ix}., nec minus uno, nisi circulus sit qui nichil est. Cum ergo uolueris hoc scire, numera differentias, incipiens a prima que \Pg{7}erit in dextera parte, et hec erit differentia unitatum. Relique uero differentie erunt descripte per successiones suas uersus sinistram partem scriptoris. Ex quibus secunda erit differentia decenorum, et tercia centenorum, et quarta milium, et quinta .\textsc{x}. milium. Sexta uero differentia erit .\textsc{c}. milium, et septima mille milium. Rursum \textsc{viii}.\textsuperscript{ua} erit .\textsc{x}. milia milium, \Lf{104r}et nona .\textsc{c}. milia milium, et decima mille mille milium tribus uicibus, et undecima .\textsc{x}. millia milia milium tribus uicibus, et duodecima .\textsc{c}. millia milia milium tribus uicibus, et \textsc{\Br{xiii}}. mille mille mille milium quatuor uicibus; et similiter in omni differentia ex differentiis numeri addes in locutione tua. Quia\Nt{12} super tres differentias, idest decenorum et centenorum, et milium residuum fuerit unum, erunt .\textsc{x}. milia ipsorum milium que exierunt tibi in dictis. Si uero remanserint duo, erunt .\textsc{c}. milia ex ipsis milibus: et iam constitui tibi exemplar, quo poteris scire ac probare per eum quicquid augmentatur super numerum, uel minuitur ex eo; et hec est figura eiusdem \Gap{}\,\Bn{7}{\Ital{La lacuna indicata con quattro punti nella linea 17 della presente pagina trovasi anche nel sopraccitato Codice \emph{Ii}. 6. 5. (carta 104 \emph{recto}, lin. 8, 9).}}.

\UA{7}Due litere\Nt{13} cum collegeris eas secundum quod diximus de his notis, erit numerus milium earum notarum mille mille mille millium quinque uicibus\Nt{14} secundum numerum caracterum qui sunt sub eis; uel centum millia milia milia milium quatuor uicibus, secundum numerum caracterum qui sunt sub eis; uel octoginta milia milia milia milium quatuor uicibus, secundum quod est ex eis caracteribus. Deinde septingenta milia milia milium[milium] tribus uicibus, secundum caracteres qui sunt sub eis; et tria milia milia milium tribus uicibus; uel quinquaginta unum milia milium duabus uicibus; uel quadringenta milia et nonaginta duo milia et octingenta sexaginta tres.\Nt{15}

\UA{8}\bookmark[dest=\Pre ar-la-u8,level=1]{Addition and subtraction}Cum uolueris addere numerum super numerum, uel mi\Pg{8}nuere numerum de numero, pone utrosque numeros in duobus ordinibus, unum scilicet ex eis sub altero, et sit differentia unitatum sub differentia unitatum, et differentia decenorum sub differentia decenorum. Quod si uolueris colligere utrosque numeros, addes scilicet unum super alterum: addes unamquamque differentiam super differentiam que est super eam de genere suo, idest unitates super unitates, et decenos super decenos. Cum collecti fuerint in aliqua differentiarum, idest in differentia unitatum uel decenorum, siue in alia aliqua decem, pones pro eis unum, et eriges eum ad superiorem differentiam, idest si habueris in prima differentia, que est differentia unitatum, decem, facies de eis unum, et sub leuabis eum ad differentiam decenorum, et ibi significabit decem. Si autem remanserit aliquid de numero quod sit infra \textsc{x}; uel fuerit ipse numerus infra .\textsc{x}., dimictens eum in eadem differentia; et si nichil remanserit, pones circulum, ut non sit differentia uacua: set sit in ea circulus qui occupet ea, ne forte cum \Lf{104v}uacua fuerit, minuantur differentie, et putetur secunda esse prima; et sic decipieris in numero tuo. Sic quoque facies in omnibus differentiis. Similiter cum collecti fuerint in secunda differentia .\textsc{x}., facies de eis unum; et subleuabis eum ad differentiam terciam; ibique significabit centum; et quicquid remanserit infra .\textsc{x}., remanebit ibi. Si uero nichil in ceteris\Nt{16} remanserit, pones ibi circulum ut supra. Sic facies in ceteris differentiis, si plus fuerit. Si uero uolueris minuere unum de alio, numerum scilicet de numero, minues unam quamque differentiam de alia differentia que est super se ex genere suo, sicut supra dictum est. Quod si non fuerit in superiori differentia tantus numerus, de quo possis minuere numerum inferioris differentie, idest si fuerit minus, uel nichil ibi fuerit, accipies de secunda differentia que est alcior illo superiori unum, et de eo facies decem; minuesque de eo quod debueris, et quod remanserit dimittes in eadem superiori differentia. Si \Pg{9}uero nichil remanserit, pones ibi circulum ut supra. Si autem in secunda differentia a superiori nichil fuerit, accipe unum de tercia differentia, et erunt .\textsc{x}. in secunda. Et rursum ex illis .\textsc{x}. accipias unum, et fac de eo ut supra, et remanebunt in secunda .\textsc{ix}.; et incipe semper in augmentacione uel diminutione ab altiori differentia: postea a sequenti que eam succedit, quia utilius ac leuius erit opus, si Deus uoluerit. Quod ut facilius intelligatur, necesse est ut hoc sub exemplo notemus, et hoc dicamus tribus modis, ne quis in eo aliquo modo turbetur. Constituamus ergo aliquem numerum, et dicamus, uerbi gratia. Ponamus sex milia quadrigentos uiginti duo per differentias suas, et dicamus quod uolumus minuere de eis tria milia ducentos undecim: ponamus itaque in prima differentia que est in dextera, scilicet duo, et in secunda .\textsc{xx}. In tercia quoque quadringentos, et in quarta sex milia: et ponamus etiam ipsum numerum quem uolumus minuere de eo sub ipso per consimiles differentias ita. Ponamus scilicet unum sub duobus in prima differentia, et .\textsc{x}. sub .\textsc{xx}. in secunda; ducentos quoque sub quadringentis in tercia, et tria milia sub \textsc{vi}. milibus in quarta; et hec est eorum figura.\Nt{17}

\UA{9}Cumque uellemus minuere unum numerum de alio, minorem scilicet de maiori, cepimus a superiori differentia, idest a quarta. Minuimus itaque \textsc{iii}. de \textsc{vi}., et remanserunt tria in quarta differentia. Minuimus quoque duo de \textsc{iiii}\textsuperscript{or}, et remanserunt in tercia differentia duo. Minuimus etiam unum de \textsc{ii}.\textsuperscript{obus}, et remansit unum in secunda differentia: et similiter remansit in prima differentia unum, cum minuerimus de duobus, que erant super eum, unum; et hec \Lf{105r}remanencium figura est \Gap{}\,\Bn{9}{\Ital{La lacuna indicata con quattro punti nella linea 29 della presente pagina trovasi anche nel sopraccitato Codice \emph{Ii}. 6. 5. (carta 105 \emph{recto} , linea prima).}}. Rursum ponamus alium numerum alio modo ad placitum, de quo nichil remaneat in differentiis suis. Sitque \Pg{10}numerus noster mille centum quadraginta quatuor, de quibus minuamus .\textsc{c}.\textsc{xliiii}., et constituamus unum quemque ex eis sub alio hoc modo.\Nt{18}

\UA{10}\bookmark[dest=\Pre ar-la-u10,level=1]{Halving and doubling}Cum uolueris mediare aliquem numerum, accipe a prima differentia, et media eam: in qua si fuerit numerus inpar, media pares, et remanebit unum, quod mediabis, idest diuides in duas medietates; constituesque medietatem unam triginta partem ex sexaginta, que faciunt unum; et pone sub eadem differentia .\textsc{xxx}.: deinde mediabis sequentem differentiam, si fuerit numerus eius par; et si fuerit impar, accipe medietatem paris, et pone eam in loco eius, et constitue medietatem unius residui quinque; et pone eos in differentia que est ante ipsam. Si autem non fuerit in eadem differentia quam uolueris mediare, nisi tantum unum, pone in loco eius circulum, et pone quinque in differentia que est ante ipsam. Et similiter operare in uniuersis differentiis. Et cum uolueris duplare, incipe a superiori differentia, et dupla; et cum numerus crescendo excesserit .\textsc{x}., fac de decem unum, et pone eum in sequenti differentia, et inuenies, si Deus uoluerit.

\UA{11}\bookmark[dest=\Pre ar-la-u11,level=1]{Multiplication, with the example 2326 by 214}Etiam\Nt{19} patefeci in libro, quod necesse est omni numero qui multiplicatur in aliquo quolibet numero, ut duplicetur unus ex eis secundum unitates alterius. Cumque uolueris multiplicare aliquem numerum in alio per literas indorum, necesse est retinere multiplicationem numeri, qui est inter unum et .\textsc{ix}. in inuicem, siue concors fuerit numerus, siue diuersus. Cumque uolueris multiplicare numerum in altero, pone unum ex eis secundum quantitatem mansionum eius in tabula, uel in qualibet re alia quam uolueris. De inde pone primam differentiam alterius numeri sub altiori differentia primi. Eritque prima mansio eiusdem numeri sub ultima mansione primi numeri quem posuisti. Et erit mansio secunda precedens primum numerum uersus sinistram: cuius rei exemplar est. Quod cum uellemus multiplicare duo milia tercentos .\textsc{xxvi}. in .\textsc{ccx}.\textsc{iiii}\textsuperscript{or}, \Pg{11}posuimus duo milia tercentos .\textsc{xxvi}. per indas literas in \textsc{iiii}.\textsuperscript{or} differentiis; fueruntque in prima differentia, que est in dextera, .\textsc{vi}.; et in secunda duo, qui sunt .\textsc{xx}.; et in tercia tres, qui sunt tercenti; et in quarta duo, qui sunt duo milia. Post hec posuimus sub duobus milibus \textsc{iiii}\textsuperscript{or}; de inde in precedenti uersus sinistram unum, qui sunt .\textsc{x}.; postea in tercia duo, qui sunt ducenti: et hec est figura eorum.\Nt{20}

\UA{12}\Lf{105v}Post hec incipias ab ultima differentia superiori; et multiplica eam in ultima differentia inferioris numeri, qui est sub eo, uel\Nt{21} quod exierit de multiplicatione, scribes de super. Postea scribes etiam in differentia que succeditur,\Nt{22} redeundo uersus dexteram inferioris numeri. Deinde facies similiter, donec multiplices ultimam differentiam superioris numeri in uniuersis differentiis inferioris numeri: et cum hec perfeceris, mutabis numerum inferiorem una differentia uersus dexteram. Eritque prima differentia inferioris numeri sub differentia que succedit numerum quem multiplicasti uersus dexteram. Deinde pones reliquas differentias pur successiones\Nt{23} eorum: post hec multiplicabis etiam ipsum numerum, sub quo posuisti primam differentiam inferioris numeri ultima mansione inferioris numeri: de inde in ea que succedit, donec perficias omnes, quemadmodum fecisti in prima differentia: uel quicquid collectum fuerit ex multiplicatione unius cuiusque differentie, scribes eum in differentia que est super ipsum: uel cum hec feceris, mutabis etiam eum numerum, scilicet tuum, una differentia; et facies de eo quemadmodum fecisti in differentiis primis; et non cessabis ita facere, donec perficias omnes differentias. Sic que multiplicabis uniuersum numerum superiorem in uniuerso numero inferiori. Cumque euenerit ut prima differentia inferioris numeri sit sub aliqua differentia, in qua nullus sit numerus, idest in qua fuerit circulus, faciamus eam transire ad succedentem differentiam, in qua fuerit numerus uersus dexteram. Quia omnis circu\Pg{12}lus qui multiplicatur in aliquo numero, nichil est, idest nullus numerus surgit ex eo; et quicquid multiplicatur in circulo, similiter nichil. Cumque mutauerimus differentias uersus dexteram; postea multiplicauerimus ipsum numerum superiorem in una quaque differentia ex numero inferiori, addemus quod exierit nobis de multiplicatione super differentiam que est super illam differentiam, in qua multiplicauimus: dumque crescente numero collecti fuerint nobis in aliqua differentia .\textsc{x}., faciemus ex eis unum: ponemusque eum in sequenti differentia uersus sinistram; et si aliquid remanserit, notabimus eum in loco suo: si uero nichil remanserit, ponemus in loco eius circulum, ne minuatur aliquid ex differentiis: et cum perduxerit multiplicatio ad primam differentiam numeri inferioris, debebimus\Nt{24} quicquid fuerit in differentia, que est super eam; et notabimus id quod exierit nobis ex multiplicatione in loco eius. Sicque faciemus, donec multiplicemus uniuersas differentias superioris numeri in uniuersis differentiis inferioris; et sic multiplicabimus \Lf{106r}numerum ex eis secundum numerum unitatum alterius, et perficietur multiplicatio: et hec est figura numeri,\Nt{25} qui exiuit nobis de multiplicatione duorum milium et tercentorum uiginti sex in ducentis .\textsc{xiiii}., que sunt quadringenta milia et nonaginta septem milia et septingenta .\textsc{lxiiii}.

\UA{13}\bookmark[dest=\Pre ar-la-u13,level=1]{The proof by nines}Cum uolueris scire utrum inuenisti uel errasti in duplatione tua uel multiplicatione, accipe numerum quem uolueris duplare, et diuide eum per .\textsc{ix}. et .\textsc{ix}., et quicquid remanserit minus .\textsc{ix}., duplica eum: in quo si fuerint .\textsc{ix}., proice eos, et quod remanserit serua. Post hoc duplica numerum tuum, idest ipsum numerum quem uolueris duplare, et diuide eum per .\textsc{ix}., et .\textsc{ix}.; et quod remanserit, si fuerit simile illi qui prius remanserat dum duplicaueras eum, iam inuenisti: sin autem, errasti. Et cum multiplicare uolueris aliquem numerum in aliquo; et uolueris probare ut supra, diuide numerum quem \Pg{13}duplicasti per .\textsc{ix}., et quod remanserit infra .\textsc{ix}., serua. Iterum diuide alium numerum per .\textsc{ix}., et quod remanserit infra .\textsc{ix}. serua. Deinde multiplica quod remanserit de primo in eo quod remanserit tibi de secundo; et proinde ex eo\Nt{26} quod collectum fuerit .\textsc{ix}., si fuerit ibi; et si non fuerint ibi .\textsc{ix}., quod remanserit, erunt nota. Si autem fuerint ibi .\textsc{ix}., proice .\textsc{ix}. et serua quod remanserit; et quare hec erunt nota, intellige. Post hec multiplica unam multiplicationem in aliam; et diuide quod collectum fuit per .\textsc{ix}.; et quod remanserit, si fuerit simile illi quod dixi tibi de nota, scito quare inuenisti. Si uero non fuerit simile, errasti: intellige.

\UA{14}\bookmark[dest=\Pre ar-la-u14,level=1]{Division}In diuisione autem pones numerum quem uolueris diuidere per differentias suas: postea pones ipsum numerum, super quem uis diuidere, sub eo. Sitque ultima differentia numeri super quem diuidis sub ultima differentia superioris numeri quem diuidis. Si autem fuerit numerus, qui est ultima differentia superioris numeri quem uis diuidere, minus illo qui est ultima differentia inferioris numeri super quem diuidis, retrahe ipsam differentiam uersus dexteram, donec sit numerus superioris differentie plus 1\Nt{27}: pone ultimam differentiam inferioris numeri, super quem diuidis, sub differentia secunda que succedit ultimam differentiam superioris numeri. Post hec aspice primam differentiam numeri super quem uis diuidere, et pone in directo eius super numerum superioriorem(\emph{sic})quem diuidis, uel sub eo in directo eius aliquem \Lf{106v}numerum quem inde multiplicaueris in ultima differentia inferioris numeri super quem diuidis, erit similis illius numeri qui fuerit in superiori differentia, uel prope eum qui sit minus illo. Cumque scieris eum, multiplica eum in ultima differentia inferioris numeri, et minue quod exierit tibi de multiplicatione de eo quod est supra eum ex inferiori numero qui diuiditur.\Nt{28} Iterum multiplica eum in secunda differentia que succedit ultimam differentiam uersus dexteram; et minue eum de eo quod est super eum; et \Pg{14}fac in diminutione quem admodum fecimus in inicio libri. Cum uolueris minuere aliquem numerum de aliquo numero, et similiter fac, donec multiplices eum in uniuersis differentiis inferioris numeri super quem diuidis. Post hec muta uniuersas differentias inferioris numeri, super quem diuidis, una differentia uersus dexteram, et pone in directo prime differentie illius ad similitudinem illius quod prius posuisti. Quod cum multiplicaueris in ultima differentia inferioris numeri super quem diuidis, consument id quod supra eum est, uel quod fuerit prope eum: et multiplica illud quod posuisti in directo eius in ultima differentia numeri inferioris; et minue quod exierit tibi de multiplicatione de eo quod supra eum est; et sic facies in uniuersis differentiis: et si remanserit de differentiis numeri superioris quem diuidis aliquid quod debeat diuidi, semper muta differentias inferioris numeri una differentia, donec sit prima differentia eius in directo alicuius differentie superioris numeri: quod si fuerit in aliqua differentia, ex differentiis numeri quem diuidis, circulus, et peruenerit mutatio ad eum, non transeas eum, quem ad modum fecisti in multiplicatione. Set pones in directo eius aliquid quod multiplicabis quem ad modum narrauimus. Cumque perfeceris hec omnia, quicquid exierit tibi ex differentiis in directo numeri quem diuidis, illud debetur uni: et si aliquid remanserit, erit pars unius ex eo numero quem diuidis,\Nt{29} et numquam remanebit nisi quod erit minus illo quod diuidis. Si autem plus remanserit, scito quod errasti.

\UA{15}\bookmark[dest=\Pre ar-la-u15,level=1]{The example 46468 by 324}Et scito quod diuisio sit similis multiplicationi; set hoc fit econuerso: quare in diuisione minuimus, et ibi addimus, idest in multiplicatione eius exemplar est. Quod cum uellemus diuidere quadraginta sex milia et quadrigentos sexaginta octo super tercentos .\textsc{xxiiii}., posuimus primum in dextera parte octo; postea posuimus sex uersus sinistram qui sunt sexaginta: de inde .\textsc{iiii}.\textsuperscript{or} qui sunt quadringenti; postea sex que sunt .\textsc{vi}. \Pg{15}milia; postea .\textsc{iiii}.\textsuperscript{or} que sunt quadringinta milia.\Nt{30} Eruntque ultima harum differentiarum uersus sinistram,\Nt{31} et prima earum octo uersus \Lf{107r}dexteram: post hec scribes sub eis numerum super quem diuidis; scribesque ultimam differentiam numeri, super quem diuidis, que est figura trium, et sunt tercenti sub ultima differentia numeri superioris, que sunt \textsc{iiii}.\textsuperscript{or}, eo quod sit minus illo quod est supra eum: et si esset plus illo, retrahemus eum una mansione, ponemusque eum sub sex: post hec ponemus in ea, que succedit tres, figuram duorum que sunt .\textsc{xx}. sub sex: postea ponemus in ea que succedit .\textsc{iiii}.\textsuperscript{or} idem .\textsc{iiii}.\textsuperscript{or}:\Nt{32} et hec figura earum.

\UA{16}Post hec insipientes\Nt{33} scribamus in directo prime differentie numeri super quem diuidimus super numerum superiorem quem diuidimus qui sunt quater unum:\Nt{34} et si posuissemus eum sub .\textsc{iiii}.\textsuperscript{or}, esset conueniens. Multiplicemusque ipsum in tribus, et minuemus eum de eo quod supra ipsum est, et remanebit unum. De inde multiplicemus eum in duobus; minuemus eum de eo quod supra ipsum est, qui sunt .\textsc{vi}., et remanebunt .\textsc{iiii}.\textsuperscript{or} Post hec multiplicemus eum iterum in .\textsc{iiii}.\textsuperscript{or}, et minuemus eum de eo quod supra ipsum est, que sunt .\textsc{iiii}., et nichil remanebit: ponemusque in loco eius circulum. Postea mutabis inicium numeri super quem diuidis, uel .\textsc{iiii}.\textsuperscript{or} sub .\textsc{vi}., et erunt duo sub circulo, et \textsc{iii}. sub .\textsc{iiii}. De inde scribes in directo inferioris numeri aliquid in ordine unius, idest .\textsc{iiii}., quos multiplicabis in tribus, et erunt \textsc{xii}.; minuesque eos de eo quod est super tres qui sunt \textsc{xiiii}., et remanebunt .\textsc{ii}: post hec multiplicabis etiam ipsos .\textsc{iiii}.\textsuperscript{or} in duobus qui succedunt tres, et erunt \textsc{viii}., quos minues de eo quod supra ipsum est qui sunt .\textsc{xx}., et remanebunt \textsc{xii}., duo scilicet supra \textsc{ii}.\textsuperscript{o}, et unum supra tres. Iterum multiplicabis .\textsc{iiii}., in .\textsc{iiii}. qui succedunt dexteram, et erunt \textsc{xvi}.; minuesque eos de eo quod supra ipsos est qui sunt .\textsc{cxxvi}., et remanebunt supra .\textsc{iiii}. circulus, et supra duos unum, et \Pg{16}super tres unum. Iterum mutabis numerum super quem diuidis, idest \textsc{iiii}.\textsuperscript{or} sub \textsc{viii}., erunt duo sub circulo et tres sub uno: postea scribes in directo \textsc{iiii}. super numerum superiorem quem diuidis in ordine .\textsc{iiii}., atque unius tres, quos multiplicabis in tribus, et erunt .\textsc{ix}.; minuesque eos de eo quod est supra tres, qui sunt \textsc{xi}., et remanebunt super tres duo. Multiplicabis quoque tres in duobus qui succedunt tres, et erunt \textsc{vi}., quo minues de eo quod est supra tres qui sunt .\textsc{xx}., remanebunt .\textsc{xiiii}. Iterum multiplicabis predictos tres in .\textsc{iiii}.\textsuperscript{or} qui succedunt duos, et erunt \textsc{xii}.; minuesque eos de eo quod super illos est, qui sunt \textsc{cxxviii}.,\Nt{35} et remanebunt supra .\textsc{iiii}. sex, et supra duos tres, et supra tres unum. Exibitque nobis quod debetur uni ex eis; et hoc erit .\textsc{cxliii}., et \textsc{cxxxvi}. partes de .\textsc{ccc}.\textsc{xxiiii}. partibus unius: et hec figura eorum.\Nt{36}

\UA{17}\bookmark[dest=\Pre ar-la-u17,level=1]{Division by one figure, and a shortening}\Lf{107v}Et si uolueris diuidere differentias plures super unam, ut pote mille .\textsc{dccc}. per .\textsc{ix}., scribes mille octingentos, quorum figura est, ut ponas uersus dexteram duos circulos: postea .\textsc{viii}.; deinde unum: post hec ponas .\textsc{ix}. sub .\textsc{viii}., eo quod sint plus .\textsc{viii}.\Nt{37}: deinde scribes in directo eius super octo aliquid, quod cum multiplicaueris in .\textsc{ix}., consumet quod est super se, idest \textsc{xviii}. qui sunt super .\textsc{ix}.; inueniesque illud esse duo, quos multiplicabis .\textsc{ix}. \textsc{ix}.\Nt{38} et erunt .\textsc{xviii}.; minuesque eos de eo quod est desuper, et nichil remanebit: de inde muta .\textsc{ix}. una differentia uersus dexteram, et fient sub circulo. Ponesque aliquid de super, quod cum multiplicaueris in .\textsc{ix}., nichil erit: quare est circulus super .\textsc{ix}., et nullus numerus est ibidem. Pones ergo circulum in directo .\textsc{ix}. in ordine duorum, et multiplicabis .\textsc{ix}. in circulo, eritque circulus, idest nichil. Post hec muta etiam .\textsc{ix}. ad differentiam que est ante eam, que est prima differentia; eruntque .\textsc{ix}. sub circulo: et fac de eis quem admodum fecisti de circulo qui erat eos (\emph{sic}).\Nt{39} Eruntque ibidem duo circuli, post quos erunt duo qui sunt \Pg{17}ducenti; et hoc est quod debetur uni, et non remanebit ex eo quod diuiditur quicquam: et quocienscumque diuiseris aliquem numerum super aliquem, et remanserint de eo quod diuiditur circuli, ante quos nullus sit numerus, accipe quod residuum fuit ex circulis ab inicio differentiarum diuisi numeri uersus dexteram, et addes eos super id quod exierit de diuisione; et quod fuerit, ipsum est quod debetur uni. Et hec est quedam abreuiacio propinqua. Ordo autem primus est ordo operis: cuius rei exemplar est, quod cum scriberemus mille .\textsc{dccc}, fuerunt duo circuli et \textsc{viii}., et\Nt{40} in tercia differentia, atque unum in quarta: posuimus .\textsc{ix}. sub .\textsc{viii}, eo quod sint plus illo, quod est in ultima differentia; fuitque figura eorum ita.\Nt{41} Cumque scriberemus in directo .\textsc{ix}. supra .\textsc{viii}. duo, multiplicaremusque ea in .\textsc{ix}., fuerintque .\textsc{xviii}., quos cum minueremus de eo quod est supra .\textsc{ix}., et remanserunt duo circuli, nullum habentes ante se numerum. Scripsimus ergo duos circulos in ordine duorum, qui sunt supra .\textsc{ix}., et fuerunt .\textsc{cc}., quorum hec est figura.

\UA{18}\bookmark[dest=\Pre ar-la-u18,level=1]{Fractions of sixty, and their multiplication}Hec sunt uniuersa que necessaria sunt hominibus ex diuisione et multiplicatione in eo numero qui fuerit integer. Et nunc incipiemus tractare de multiplicatione fractionum, et earum diuisione, et de extractione radicum,\Nt{42} si Deus uoluerit.

\UA{19}Scito quod fraciones appellentur multis nominibus in numerabilibus \Lf{108r}atque infinitis, ut medietas, tercia, quarta, nona et decima, et una pars ex \textsc{xiii}., et pars ex .\textsc{x}.\textsc{viii}., et cetera. Set indi posuerunt exitum partium\Nt{43} suarum ex sexaginta: diuiserunt enim unum in .\textsc{lx}. partes, quas nominauerunt minuta. Iterum unum quodque minutum in .\textsc{lx}. partes, quas uocauerunt secunda; eritque unum ex \textsc{lx}. minutum, et unum ex tribus milibus et sexcentis erit secundum; et unum quodque secundum iterum diuiditur in .\textsc{lx}., eritque unum ex ducentis milibus et \textsc{xvi}. milibus tercium; et unum quodque tercium diuiditur in \textsc{lx}. quarta, et ita usque ad infinitum erunt diffe\Pg{18}rentie: prima igitur est differentia graduum, in qua est numerus integer, et in secunda mansione erunt minuta. In tercia quoque sunt secunda; et in quarta tercia, et ita usque in .\textsc{ix}., et .\textsc{x}. mansione: et scito quod omnis numerus integer qui multiplicatur in numero integro, efficitur numerus integer; et omnis numerus integer multiplicatus in aliqua fractione, efficitur ex genere illius fractionis; eruntque duo gradus multiplicati in duobus minutis .\textsc{iiii}. minuta, et tres gradus in sex terciis .\textsc{xviii}. tercia. Minuta quoque in minutis erunt secunda; et secunda in secundis tercia; et tercia in terciis quarta; et quarta in quartis quarta\Nt{44}: quare coniunctis\Nt{45} utrasque differentias quas multiplicas inuicem; et quod colligitur ex numero fractionum simile ei quod exit de numero integro in inuicem multiplicato. Verbi gratia. Sex minuta multiplicata in \textsc{vii}. minuciis, erunt .\textsc{xlii}. secunda: quare minuta sunt partes ex \textsc{lx}. partibus unius integri: et cum multiplicaueris partes ex \textsc{lx}. in .\textsc{lx}., erit quod exierit de multiplicacione ex \textsc{lx}. in \textsc{lx}., que sunt tria milia sexcenta: et similiter .\textsc{vii}. secunda in .\textsc{ix}. minutis erunt .\textsc{lx}. tria tercia; eruntque omnia quoque \textsc{lx}.\Nt{46} ex eis secundum unum, et remanebunt tria tercia: quare minuta sunt partes ex \textsc{lx}., et secunda partes ex tribus milibus et sexcentis. Multiplica ergo ea in inuicem, et efficientur partes ex ducentis milibus et \textsc{xvi}. milibus que sunt tercia, et sunt .\textsc{lx}. ex tribus milibus et sexcentis.

\UA{20}Et cum uolueris multiplicare unum et dimidium in duo et dimidio,\Nt{47} fac unum et dimidium minuta, et erunt .\textsc{xc}. Iterum fac unum et dimidium quem uis multiplicare in eadem minuta, et erunt similiter .\textsc{xc}.: multiplica unum ex eis in alio, et erunt .\textsc{viii}. milia et .\textsc{c}. secunda: diuide secunda per \textsc{lx}., et erunt minuta: quare omnia queque \Lf{108v}\textsc{lx}\textsuperscript{ta} \textsc{ii}\textsuperscript{da}. faciunt unum minutum. Exibuntque tibi .\textsc{c}.\textsc{xxx}.\textsuperscript{ta} \textsc{v}\textsuperscript{que} minuta: et diuide ea per \textsc{lx}., et erunt gradus: quare omnia queque .\textsc{lx}.\textsuperscript{ta} minuta faciunt unum gradum; et hoc erit unum integrum ex numero: exibuntque tibi duo et \textsc{xvi}. minuta,\Nt{48} que sunt quarta unius.

\UA{21}\Pg{19}Et si uolueris multiplicare duo integra, idest duos gradus et \textsc{xlv}. minuta in tribus integris et \textsc{x}. minutis, ac .\textsc{xxx}. secundis, pone duo integra minuta, idest multiplicabis ea in .\textsc{lx}., et erunt .\textsc{c}.\textsc{xx}., quibus addes predicta .\textsc{xlv}. minuta, et erunt .\textsc{x}\textsuperscript{.c.}\textsc{lv}.\Nt{49} minuta: serva ea; quare iam reddidisti ea in ultimam differentiam. Post hec fac predictos tres gradus minuta, multiplicando ea in \textsc{lx}. ut supra. Quibus addes .\textsc{x}. predicta minuta, et erunt .\textsc{c}.\textsc{xc}. minuta: de inde pone ipsa .\textsc{c}.\textsc{xc}. minuta secunda, multiplicando iterum ea in .\textsc{lx}., donec reddas ea in ultimam differentiam, idest in secunda. Erunt .\textsc{xi}. milia quadrigenta, quibus addes .\textsc{xxx}. secunda que sunt cum eis. Eruntque .\textsc{xi}. milia quadringenta secunda.\Nt{50} Sicque reddes ea in ultimum genus fractionis eiusdem numeri. Multiplica hec omnia predicta in .\textsc{c}. \textsc{lxv}. minuta, et erunt mille milium, et octingenta octoginta quinque milia ac nongenta quinquaginta tercia: quare multiplicasti ea, idest in secundas in minutiis, et facta sunt tercia. Quod diuides per \textsc{lx}., ut reddantur secunda. Exibuntque tibi .\textsc{xxxi}. milia et quadringenta .\textsc{xxx}.\textsuperscript{ta} \textsc{ii}.\textsuperscript{o} secunda, et remanebunt .\textsc{xxx}.\textsuperscript{ta} tercia. Item diuides secunda per .\textsc{lx}., ut reddantur minuta. Exibuntque tibi quingenta .\textsc{xx}. tria minuta, et super erunt \textsc{lii}. secunda. Rursum diuide minuta, ut reddantur gradus, idest numerus integer. Eruntque .\textsc{viii}.\textsuperscript{to}, et remanebunt .\textsc{xl}\textsuperscript{ta}\textsc{iii}\textsuperscript{a}. minuta. Eritque omne quod exierit de multiplicacione octo gradus, et \textsc{xliii}. minuta, et \textsc{lii}. secunda, ac .\textsc{xxx}. tercia: et similiter facies de uniuersis fractionibus; reddes scilicet unamquamque ex eis quam uolueris multiplicare in aliam inferiorem differentiam que fuerit in unaquaque ex eis. Post hec multiplica unam earum in aliam; et serua quod exierit; et uide ex qua differentiarum sit: deinde diuide per .\textsc{lx}. quemadmodum dixi tibi, ut erigas eas ad gradus, uel ergo\Nt{51} peruenerint ex differentiis que sunt infra gradus, et quod fuerit, ipsum erit quod exiuit tibi de multiplicacione unius earum in aliam: et est ei alius modus breuior: \Pg{20}set hic ordo est, quo usi sunt indi, super quem figurare\Nt{52} numerum suum.

\UA{22}\bookmark[dest=\Pre ar-la-u22,level=1]{Division with fractions}Scito quare cum uolueris diuidere numerum cum fractione per aliquem numerum cum fractione; uel numerum cum fractione per numerum integrum; aut numerum integrum per numerum cum fractione, facies utrumque numerum unius generis, idest uertes utrosque numeros in inferiorem differentiam. Verbi gratia. Si fuerit inferior differentia ex secundis, pones utrumque numerum secunda: quod si fuerint in uno ex eis tercia, et cum alio secunda, uertes utrosque in tercia: et si fuerit cum aliquo ex quarta, uel sexta, uel aliud quod sit his differentiis inferius, alter uero fuerit numerus integer, uertes utrosque in eam differentiam que fuerit in utrisque inferior: deinde diuide quod uolueris super quod uolueris: post quam reddideris utrumque numerum unius generis, et quod exi\Lf{109r}erit, erunt gradus, idest numerus integer: quare omnes duo numeri qui fuerint unius generis, si diuidatur unus eorum per alterum, erit quod exierit numerus integer. Verbi gratia: \textsc{xv}. tercie\Nt{53} si diuidantur per sex tercias, exibunt de equalitate diuisionis duo et dimidium: quare .\textsc{xv}. tercie faciunt .\textsc{v}. integros; quos cum diuiseris per .\textsc{vi}. tercias qui sunt duo integri, exibunt duo et dimidium: et similiter diuiduntur medietates per medietates, et quarte per quartas, minuta quoque per minuta per minuta,\Nt{54} et secunda per secunda, ac tercia per tercia: et cum uolueris diuidere .\textsc{x}. secunda super .\textsc{v}. minuta, pone minuta secunda, ut sint unius generis, atque unius differentie; eruntque tercenta secunda, super quem dum uolueris diuidere .\textsc{x}. secunda, non possunt diuidi .\textsc{x}. super tercenta. Scito itaque quod non exiuit unus integer: pone ergo circulum in loco unius, et multiplica .\textsc{x}. in .\textsc{lx}., et erunt sexcenti; quos cum diuiseris super tercentos, exibunt duo, que sunt duo secunda;\Nt{55} et hoc est quod debetur uni: quare cum multiplicasti ea in .\textsc{lx}.; postea diuisisti, iam minuisti ea \Pg{21}una differentia, que sunt secunda:\Nt{56} et scito quare omnis numerus qui diuiditur super aliquem numerum, quod extrahitur de diuiso, si multiplicatur in eo super quem diuiditur, redibit numerus primus, idest numerus qui diuiditur. Cuius rei exemplar est: quare cum diuiseris .\textsc{l}. super .\textsc{x}. exibunt que debentur uni, idest quinque. Cumque multiplicaueris id quod exiuit tibi de diuiso, idest quinque, in eo super quem diuidis que sunt .\textsc{x}., redibit numerus primus, idest .\textsc{l}. Cum ergo diuideremus .\textsc{x}. secunda super .\textsc{v}. minuta, exiuit quod debetur uni, idest duo secunda: et cum multiplicaremus duo secunda, hoc est quod exiuit nobis ex diuisione, in eo super quod diuisimus que sunt .\textsc{v}. minuta, facta sunt .\textsc{x}. secunda, et hec est probatio diuisionis. Item cum uolueris diuidere .\textsc{x}. minuta super .\textsc{v}. tercia, uerte minuta in tercia, eruntque .\textsc{xxxvi}. milia tercia; diuidesque super .\textsc{v}. tercia, et erunt .\textsc{vii}. milia ducenti gradus, et hoc est quod debetur uni.

\UA{23}Cumque hoc uolueris probare, multiplica .\textsc{vii}. milia ducentos gradus in .\textsc{v}. tercia, et exibunt .\textsc{xxxvi}. milia, que cum diuiseris per .\textsc{lx}., exibunt .\textsc{vi}. centa secunda; et cum iterum diuiseris .\textsc{vi}. centa secunda, exibunt decem minuta.

\UA{24}\bookmark[dest=\Pre ar-la-u24,level=1]{Setting down, adding and subtracting fractions}Cum uolueris constituere numerum integrum et fractiones, pone numerum integrum in altiori differentia: deinde pone quicquid fuerit ex differentia prima que sunt minuta sub numero integro, et secunda sub minutis; et similiter tercia sub secundis, et cetera que uolueris ex differentiis. Cuius rei exemplar est. Quod cum uellemus constituere .\textsc{xii}. gradus et .\textsc{xxx}. minuta, .\textsc{xl}. quoque .\textsc{vi}.\Nt{57} secunda, et .\textsc{l}. quarta, constituimus .\textsc{xii}. Post hec posuimus sub eis .\textsc{xxx}. in differentia minutorum; et sub .\textsc{xxx}. \textsc{xlv}. in differentia secundorum. In differentia uero terciorum posuimus circulos, quare carebat terciis, et ut sciremus quare adhuc restabant quarta. Deinde posuimus sub circulis quinquaginta in differentia quartorum; et hec est figura eorum.\Nt{58}

\UA{25}\Pg{22}Et similiter uniuersas differentias fractionum sub se inuicem; et quotienscumque collecta fuerint in aliqua mansione .\textsc{lx}., uel plus, ponemus in loco eorum, idest in eorum differentia quicquid residuum fuerit super .\textsc{lx}.; et faciemus de omni .\textsc{lx}. unum. \Lf{109v}Ponemus eum in superiora (\emph{sic}) differentia: et similiter si uoluerimus inuenire fractiones,\Nt{59} incipiemus a superiori differentia; minuemusque unamquamque differentiam de ea que supra ipsa est. Quod si fuerit in eadem superiori differentia minus eo quod uolueris, minue ex ea\Nt{60}: uel fuerit in ea circulus, minue unum de differentia que est super eam; fietque ipsum unum partes .\textsc{lx}. de fractione quam operaris; et minue ex eo quod operaris; et adde quod residuum fuerit super differentiam inperfectam: et si fuerit supra ipsam differentiam circulus, minue de differentia que est supra eam, unum, et redde eum partes .\textsc{lx}. in differentia que est infra ipsam: deinde minue iterum ex ea etiam unum, et fac eum partes ut supra in differentia quam uolueris. Post hec minue ex ea quod uolueris; et quod residuum fuerit pone in ea differentia qua finitum est id quod minuitur ex ea.

\UA{26}\bookmark[dest=\Pre ar-la-u26,level=1]{Doubling and halving fractions; other fractions than sixtieths}Et cum duplare\Nt{61} aliquem numerum uel fractionem, incipe a differentia altiori: de inde ab ea que eam succedit. Cumque collectum fuerit in aliqua differentiarum aliud plus\Nt{62} numero eius partium, pone superfluum in ea differentia, et subleua unum a differentia que est supra ipsam.\Nt{63} In mediatione autem incipies ab inferiori differentia, mediabisque illam; deinde sequentem: et si inueneris ibi unum, fac de eo quemadmodum exposui tibi in inicio libri. Et si uolueris multiplicare fractiones et numerum, ac fractiones extra minuta, uel secunda, ut sunt quarte et septime, ac cetere partes his similes, et diuidere eas in inuicem, erit opus in eis sicut opus minutorum et secundorum; et constituam tibi exemplar, si deus uoluerit. Et iam patefeci tibi in multiplicacione minutorum et secundorum ac terciorum de duobus numeris, quos uolueris multiplicare in \Pg{23}inuicem, idest unum eorum in alio; qualiter constitues eos unius generis, ut uertas eos, scilicet in genus ultime differentie, idest si fuerit ultima ex secundis, uerte eos .\textsc{ii}. secunda;\Nt{64} et si fuerit ex terciis in tercia, et cetera. Similiter facies in partibus, idest si fuerit ultima differentia ex quintis uel ex septimis, reddes numerum tuum ex genere eiusdem partis. Post hec multiplicabis eum in inuicem; et quod exierit, subleuabis eum ad numerum integrum, idest diuides eum per similem eiusdem generis multiplicati in alio genere, quasi uelles multiplicare .\textsc{iii}. septimas in .\textsc{iiii}.\textsuperscript{or} nouenis, essentque ille septene et nouene in prima differentia fractionis quasi minuta; multiplicaresque eas in inuicem, et fierent in sua differentia ex genere secundorum. Cumque uolueris eas subleuare ad numerum integrum, diuides eas per utrasque differentias, que sunt septene in nouenis. Quod si aliud diuisum fuerit, et exierit de diuisione, numerus erit integer; et si non poterit diuidi, erunt partes unius eiusdem generis per quod diuisisti. Eruntque tres septene in .\textsc{iiii}.\textsuperscript{or} nouenis .\textsc{xii}. partes et .\textsc{lx}. tribus partibus\Nt{65} unius. Cum ergo uolueris multiplicare tres et dimidium, idest .\textsc{viii}.\Nt{66} et tribus partibus .\textsc{xi}., scribes tres, et pones sub eis unum, et sub uno duo. Iamque scripsisti tres et dimidium: quare dimidium est una pars duorum, quemadmodum unum minutum est una pars de \textsc{lx}. partibus unius. Post hec scribes in alia parte .\textsc{viii}., et sub eis tres, et sub tribus .\textsc{xi}., sicque constitues .\textsc{viii}.\,\Bn{23}{\Ital{Nel margine inferiore della carta 109 \emph{verso} del suddetto codice \emph{Ii}. 6. 5. si legge: \emph{dicque constitues} .\textsc{viii}.\Nt{67} Più sotto nel margine stesso si legge: \emph{est quidem}. Il \emph{recto} della carta 110 del codice medesimo incomincia così (lin. 1---4): \emph{Est quidem guazal cora tabula ad celi rotunditatem conformata, cuius itemque} \emph{superficies equali spatiorum intersticione quadrifidis ab ipso centro per diametrum, fusis lineationibus, partita est.}}}.

\EnglishHyphens

\Enter{en}{la}\pagestyle{text}\thispagestyle{textfirst}
\LangTitle{ENGLISH TRANSLATION}{Algoritmi on the Number of the Indians}{translated from the Latin}{English translation}
\UA{1}\bookmark[dest=\Pre ar-en-u1,level=1]{The praise of God and the purpose of the book}\Pg{1}\LfFirst{102r}Algorizmi\Nt{1} said: Let us speak praises worthy of God, our ruler and defender, praises that both render him what is due and by their increase multiply his praise; and let us beseech him to direct us in the path of righteousness and to lead us into the way of truth, and to help us, upon our good will, in the things that we have resolved to set forth and make plain about the number of the Indians by nine letters, by which they set forth the whole of their number for the sake of ease and shortness, so that this work might be made easier for one who seeks arithmetic, that is, number, the greatest as well as the small, and whatever there is in it of multiplication and division, and also of gathering together and separating,\Nt{2} and so on.

\UA{2}Algorizmi said: When I had seen that the Indians had set up nine letters in the whole of their number, on account of the arrangement that they laid down, I wished to make plain, about the work that is done by them, something that would be easier for learners, if God wills. If, then, the Indians intended this, and their purpose in these nine letters was the reason that has become plain to me, God has directed me to it. But if they did this for some other reason than the one that I have set forth, then by what I have set forth that same reason can be found most surely and without any doubt. And it will readily be plain to those who look and learn.

\UA{3}\bookmark[dest=\Pre ar-en-u3,level=1]{The nine letters; one as the root of number}They therefore made nine letters, whose figures are these \Gap\,\Bn{1}{The lacuna marked by four dots in line 25 of this page is found also in the above-mentioned manuscript Ii. 6. 5 of the University Library, Cambridge (f. 102 recto, l. 18).}. There is also a difference among men in their figures: this difference occurs in the figure of the fifth letter and of the sixth, and also of the seventh \Pg{2}and of the eighth. But there is no hindrance in this. For they are marks that signify number, and these are the figures in which that difference is \Gap\,\Bn{2}{The lacuna marked by four dots in the third line of this page is found also in the above-mentioned manuscript Ii. 6. 5 (f. 102 recto, l. 22).}. And I have already made plain in the book of algebra and almucabala, that is, of restoration and opposition, that every number is composite, and that every number is composed upon one. One is therefore found in every number; and this is what is said in another book of arithmetic. For one is the root of every number, and it is outside number. It is the root of number, because by it every number is found. But it is outside number, because it is found by itself, that is, without any other number. But the rest of number cannot be found without one. For when you say one, it needs no other number for the finding of itself. But the rest of number needs one: for you cannot say two or three unless one goes before. Number is therefore nothing other than a collection of units; and when we said that you cannot say two or three unless one goes before, we did not say this of the word, so to speak, but of the thing. For \Lf{102v}two or three cannot be, if one is taken away. But one can be without a second or a third. Two, then, is nothing other than the doubling or twinning of one; and likewise three is nothing other than the tripling of the same unit: understand the rest of number in this way. But now let us return to the book.

\UA{4}\bookmark[dest=\Pre ar-en-u4,level=1]{The places, and the little circle for an empty place}I have found, says Algorizmi, all that can be said of number, and that it is whatever exceeds one up to nine, that is, what is between nine and one; that is, one is doubled and two are made; and the same one is tripled, and three are made; and so with the rest up to nine. Then ten are put in the place of one, and the ten are doubled and tripled, just as was done with one; and from their doubling twenty are made, from their tripling thirty, and so on up to ninety. After this a hundred come back in the place of one, \Pg{3}and are there doubled and tripled, just as was done with one and ten; and from them two hundred and three hundred are made, and the rest up to nine hundred. Again a thousand are put in the place of one; and by doubling and tripling, as we have said, two thousand and three are made from them, and so on up to infinite number, in this way. And I have found that the Indians worked by these places.\Nt{4} Of these the first is the place of the units, in which whatever is between one and nine is doubled and tripled. The second is the place of the tens, in which whatever is from ten to ninety is doubled or tripled. The third is the place of the hundreds, in which whatever is from a hundred to nine hundred is doubled or tripled. The fourth is the place of the thousands, in which whatever is from a thousand to nine thousand is doubled and tripled. The fifth place is ten thousand, in this way: as often as the number rises, places are added. The arrangement of the number will be thus: every one that is in the higher place will be ten in the lower, which is before it; and what is ten in the lower will be one in the higher, which goes before it; and the beginning of the places will be on the right of the writer, and this will be the first of them, and it is set for the units. But when ten were put in the place of one and were made in the second place, and their figure was the figure of one, they needed a figure of the tens, because it was like the figure of one, so that they might know by it that they were ten. They therefore set one place before it, and put in it a little circle in the likeness of the letter o, so that they might know by this that the place of the units was empty, and that there was nothing of number in it except the little circle, which we have said occupies it; and it is shown that the number that is in the following place is a ten,\Nt{5} and that this is the second place, which is the place of the tens. And after the circle, in the aforesaid second place, they put whatever they wished of the number of the tens, of what is between ten and ninety, and these are the figures of the tens: the figure of ten is \Pg{4}this \Gap{} The figure of twenty \Gap\,\Bn{4}{The two lacunae, each of which is marked by four dots in the first line of this page, are found also in the above-mentioned manuscript Ii. 6. 5 (f. 102 verso, l. 33).}. And likewise the figure of thirty is thus, \Lf{103r}and so on up to nine: that is, there will be a circle in the first place, and the character that belongs to the number itself in the second place. But this must be known, that the character that signifies\Nt{6} one in the first place signifies ten in the second, a hundred in the third, and a thousand in the fourth. And likewise the one that signifies two in the first place signifies twenty in the second, and two hundred in the third, and two thousand in the fourth; and understand the rest in this way. But let us return to the book.

\UA{5}\bookmark[dest=\Pre ar-en-u5,level=1]{Hundreds and thousands; carrying to the next place}After the place of the tens follows the place of the hundreds, in which whatever is from a hundred to nine hundred is doubled and tripled; and its figure is like the figure of one put in the third place, thus 100; and the figure of two hundred is like the figure of two put likewise in the third place, thus 200;\Nt{7} the figure of three hundred, too, is the figure of three put in the third place, thus 300, and so up to nine hundred. This also is followed by the place of the thousands, in which whatever is from a thousand to nine thousand is likewise doubled and tripled. Its figure is like the figure of one put in the fourth place, thus 1000: the figure of two thousand is like the figure of two put in the fourth place, thus 2000, and so up to nine thousand. In the fourth place three circles are put before the character, to show that it is in the fourth place, as in the second place one was put, and in the third two, to show that they were the places of the tens or of the hundreds; and this is done when there is no other number before that number in the same place. But if, along with a number that is put in these places, there is some number below it, it must be put in the place that is due to it. For example: if with ten there is some number of those that are below it, such as eleven or twelve, they are put thus 11:\Nt{8} that is, in the first place, where the circle had been put, let one be put, \Pg{5}and in the second place let one also be put, which signifies ten. Likewise, if with a hundred there is another number of those that are below it, let it be put in the place that is due to it. Let us show this by an example, and let us say that the number is three hundred and twenty-five. When we wished to put it in its places, we put it thus. We began from the right of the writer, and put in the first place five; and in the second, going towards the left side of the writer, twenty; and in the third place three hundred; each number in its own place, that is, units in the place of the units, which is the first, and tens in the place of the tens, which is the second. And hundreds in the place of the hundreds, which is the third; and this is the figure 325:\Nt{10} and it will be likewise in the other places according to this order, that is, as often as the number is increased and the places grow, let each kind of number be put in its own place, which is due to it. But when ten or more have been collected in any of the places, let them be raised to the higher place, and of each ten let one be made in the higher place. Again, if there is another number in the same place to which the number has come in rising, let it be added on top, and let them be collected together; and if there are ten or more in it, let one be made of each ten, and raised to the higher place; that is, if ten have been collected in the first place, \Lf{103v}let one be made of them, and put in the second place; and if there is likewise a number in that same place, let it be joined to it; and if there are ten there, let one be made of them, and raised also to the third place. For example. If in the first place, which is the place of the units, you have ten, make of them one, and put it in the second place. But in the first place put a circle, as we have said, so that it may be shown that there are two places. But if there are eleven, make one of the ten, and put it in the second place as above, and leave one in the first. And if in the second place, where you have put the number that you made of the ten, you find some number, join it with that one. And \Pg{6}if there are ten or more, make one of the ten, and again put it in the third place; and let what remains below ten stay in its place. As for our saying “more than ten”, this belongs to a large number. For example. If there is a great number in the second or third place, as if you find nine in the third place, which is the place of the hundreds, and there are ten in the second place, you will make one of the ten, and move it to the third place; there you will join it with the nine, and they become ten; you will make one of these ten, and move it into the fourth place, and there it will be a thousand. But if you had found twenty in the second place, and made of them two, and added\Nt{11} the two upon the nine in the third place, and they became eleven, you would again make one of the ten, and move it to the fourth place, where it would be a thousand, and one would remain in the third place; and therefore he says “ten or more”. And this must be known, that when you have moved a number, and put it in the following place, you must put it by its characters; that is, if there are ten, you will put for them the character that signifies one in the first place; and if there are twenty, you will put for them the character that signifies two in the first place, and understand the rest in this way. But if in that same place from which you moved the number something of the number remains, leave it likewise by its characters; that is, if one or two remain, you will leave it there by the character that signifies the same number; that is, if one remains, you will write there the character of one, and if two remain, you will write there the character of two, and so on. But each figure will signify according to what the place is; that is, in the first place it will signify units, in the second tens, in the third hundreds, and so on, as was said above.

\UA{6}\bookmark[dest=\Pre ar-en-u6,level=1]{Reading a large number}But if the number is large, and you wish to know how great it is, or how many places there are in it, so that you may write it in a book or speak of it, know that there is in no place more than nine, nor less than one, unless there is a circle, which is nothing. When, therefore, you wish to know this, count the places, beginning from the first, which \Pg{7}will be on the right side, and this will be the place of the units. The remaining places will be written in their succession towards the left side of the writer. Of these the second will be the place of the tens, and the third of the hundreds, and the fourth of the thousands, and the fifth of the ten thousands. The sixth place will be that of the hundred thousands, and the seventh of the thousand thousands. Again, the eighth will be ten thousand thousands, \Lf{104r}and the ninth a hundred thousand thousands, and the tenth a thousand thousand thousands, three times, and the eleventh ten thousand thousand thousands, three times, and the twelfth a hundred thousand thousand thousands, three times, and the thirteenth a thousand thousand thousand thousands, four times; and likewise in every place of the places of the number you will add in your speaking. For if\Nt{12} over the three places, that is, of the tens and of the hundreds and of the thousands, one is left over, there will be ten thousands of those thousands that came out for you in what was said. But if two remain, there will be a hundred thousands of those thousands; and I have already set up an example for you, by which you will be able to know and to test whatever is added to a number or taken away from it; and this is its figure \Gap\,\Bn{7}{The lacuna marked by four dots in line 17 of this page is found also in the above-mentioned manuscript Ii. 6. 5 (f. 104 recto, ll. 8, 9).}.

\UA{7}When you have collected these letters\Nt{13} according to what we have said of these marks, the number of the thousands of these marks will be a thousand thousand thousand thousands,\Nt{14} five times, according to the number of the characters that are below them; and a hundred thousand thousand thousand thousands, four times, according to the number of the characters that are below them; and eighty thousand thousand thousand thousands, four times, according to what there is of these characters. Then seven hundred thousand thousand thousands, three times, according to the characters that are below them; and three thousand thousand thousands, three times; and fifty-one thousand thousands, two times; and four hundred thousand and ninety-two thousand and eight hundred and sixty-three.\Nt{15}

\UA{8}\bookmark[dest=\Pre ar-en-u8,level=1]{Addition and subtraction}When you wish to add a number upon a number, or to \Pg{8}subtract a number from a number, put both numbers in two rows, that is, one of them below the other, and let the place of the units be below the place of the units, and the place of the tens below the place of the tens. And if you wish to collect both numbers, that is, to add one upon the other, you will add each place upon the place that is above it, of its own kind, that is, units upon units and tens upon tens. When ten have been collected in any of the places, that is, in the place of the units or of the tens or in any other, you will put one for them, and raise it to the higher place; that is, if you have ten in the first place, which is the place of the units, you will make of them one, and lift it up to the place of the tens, and there it will signify ten. But if something of the number remains that is below ten, or if the number itself is below ten, leave it in the same place; and if nothing remains, you will put a circle, so that the place may not be empty, but that there may be in it a circle to occupy it, lest perhaps, when \Lf{104v}it is empty, the places be diminished, and the second be thought to be the first; and so you will be deceived in your number. So also you will do in all the places. Likewise, when ten have been collected in the second place, you will make of them one, and lift it up to the third place, and there it will signify a hundred; and whatever remains below ten will remain there. But if nothing remains,\Nt{16} you will put a circle there as above. So you will do in the other places, if there are more. But if you wish to subtract one from another, that is, a number from a number, you will subtract each place from the other place that is above it, of its own kind, as was said above. But if there is not in the upper place so great a number that you can subtract from it the number of the lower place, that is, if it is less, or if nothing is there, you will take one from the second place, which is higher than that upper one, and make of it ten; and you will subtract from it what you must, and what remains you will leave in the same upper place. But \Pg{9}if nothing remains, you will put a circle there as above. But if there is nothing in the second place from the upper one, take one from the third place, and there will be ten in the second. And again, out of those ten take one, and do with it as above, and nine will remain in the second; and always begin, in increasing or diminishing, from the higher place, and afterwards from the next one that follows it, because the work will be more useful and easier, if God wills. That this may be more easily understood, it is necessary that we note it by an example, and that we say it in three ways, so that no one may be confused in it in any way. Let us therefore set up some number, and let us say, for example. Let us put six thousand four hundred and twenty-two in its places, and let us say that we wish to subtract from them three thousand two hundred and eleven; let us put, then, in the first place, which is on the right, two, and in the second twenty. In the third also four hundred, and in the fourth six thousand; and let us put also the number that we wish to subtract from it below it, in like places, thus. That is, let us put one below the two in the first place, and ten below the twenty in the second; also two hundred below the four hundred in the third, and three thousand below the six thousand in the fourth; and this is their figure.\Nt{17}

\UA{9}And when we wished to subtract one number from another, that is, the smaller from the greater, we began from the higher place, that is, from the fourth. We therefore subtracted three from six, and three remained in the fourth place. We also subtracted two from four, and two remained in the third place. We also subtracted one from two, and one remained in the second place; and likewise one remained in the first place, when we had subtracted one from the two that were above it; and this is \Lf{105r}the figure of what remains \Gap\,\Bn{9}{The lacuna marked by four dots in line 29 of this page is found also in the above-mentioned manuscript Ii. 6. 5 (f. 105 recto, first line).}. Again let us put another number, in another way, as we please, of which nothing remains in its places. And let \Pg{10}our number be one thousand one hundred and forty-four, from which let us subtract one hundred and forty-four, and let us set each of them below the other in this way.\Nt{18}

\UA{10}\bookmark[dest=\Pre ar-en-u10,level=1]{Halving and doubling}When you wish to halve some number, take from the first place, and halve it: if there is an odd number in it, halve the even, and one will remain, which you will halve, that is, divide into two halves; and you will make one half thirty parts of the sixty that make one; and put thirty below the same place; then you will halve the following place, if its number is even; and if it is odd, take half of the even, and put it in its place, and make the half of the one left over five, and put them in the place that is before it. But if there is only one in the place that you wish to halve, put a circle in its place, and put five in the place that is before it. And work likewise in all the places. And when you wish to double, begin from the higher place, and double; and when the number in growing exceeds ten, make of ten one, and put it in the following place, and you will find it, if God wills.

\UA{11}\bookmark[dest=\Pre ar-en-u11,level=1]{Multiplication, with the example 2326 by 214}And I have already made plain\Nt{19} in the book that it is necessary, for every number that is multiplied by any number whatever, that one of them be doubled according to the units of the other. And when you wish to multiply some number by another by the letters of the Indians, it is necessary to retain the multiplication of the number that is between one and nine by itself and by the others, whether the number is the same or different. And when you wish to multiply a number by another, put one of them, according to the quantity of its positions, on a board, or on any other thing that you wish. Then put the first place of the other number below the highest place of the first. And the first position of that number will be below the last position of the first number that you have put. And the second position will go before the first number towards the left; of which thing this is an example. When we wished to multiply two thousand three hundred and twenty-six by two hundred and fourteen, we \Pg{11}put two thousand three hundred and twenty-six by the Indian letters in four places; and there were in the first place, which is on the right, six; and in the second two, which are twenty; and in the third three, which are three hundred; and in the fourth two, which are two thousand. After this we put four below the two thousand; then, in the preceding one towards the left, one, which is ten; afterwards, in the third, two, which are two hundred; and this is their figure.\Nt{20}

\UA{12}\Lf{105v}After this you will begin from the last upper place, and multiply it by the last place of the lower number, which is below it, and\Nt{21} what comes out of the multiplication you will write above. Afterwards you will write also in the place that follows,\Nt{22} going back towards the right of the lower number. Then you will do likewise, until you multiply the last place of the upper number by all the places of the lower number; and when you have finished this, you will move the lower number by one place towards the right. And the first place of the lower number will be below the place that follows, towards the right, the number that you have multiplied. Then you will put the remaining places in\Nt{23} their succession; after this you will multiply also the number below which you have put the first place of the lower number by the last position of the lower number; then by that which follows, until you finish all, just as you did in the first place; and whatever is collected from the multiplication of each place, you will write it in the place that is above it; and when you have done this, you will also move that number, yours, that is, by one place; and you will do with it just as you did in the first places; and you will not cease to do so until you finish all the places. And so you will multiply the whole upper number by the whole lower number. And when it happens that the first place of the lower number is below some place in which there is no number, that is, in which there is a circle, let us make it pass over to the following place, towards the right, in which there is a number. For every \Pg{12}circle that is multiplied by any number is nothing, that is, no number arises from it; and whatever is multiplied by a circle is likewise nothing. And when we have moved the places towards the right, and afterwards have multiplied the upper number by each place of the lower number, we shall add what comes out for us of the multiplication upon the place that is above that place by which we have multiplied; and when, as the number grows, ten have been collected for us in some place, we shall make of them one, and put it in the following place towards the left; and if something remains, we shall note it in its place; but if nothing remains, we shall put a circle in its place, lest any of the places be diminished; and when the multiplication has come through to the first place of the lower number, we shall delete\Nt{24} whatever is in the place that is above it, and note in its place what comes out for us of the multiplication. And so we shall do until we multiply all the places of the upper number by all the places of the lower; and so we shall multiply \Lf{106r}the one number of them according to the number of the units of the other, and the multiplication will be finished; and this is the figure of the number that came out for us of the multiplication of two thousand three hundred and twenty-six by two hundred and fourteen, which is four hundred thousand and ninety-seven thousand and seven hundred and sixty-four.\Nt{25}

\UA{13}\bookmark[dest=\Pre ar-en-u13,level=1]{The proof by nines}When you wish to know whether you have found or have erred in your doubling or multiplication, take the number that you wish to double, and divide it by nine and nine, and whatever remains less than nine, double it; if there are nine in it, throw them out, and keep what remains. After this double your number, that is, the number that you wish to double, and divide it by nine and nine; and if what remains is like that which had remained before, when you doubled it, you have found; but if not, you have erred. And when you wish to multiply some number by another, and wish to test it as above, divide the number that you \Pg{13}have doubled by nine, and keep what remains below nine. Again divide the other number by nine, and keep what remains below nine. Then multiply what remains of the first by what remains for you of the second; and throw\Nt{26} out of what has been collected nine, if they are there; and if there are not nine there, what remains will be the mark. But if there are nine there, throw out the nine and keep what remains; and understand that this will be the mark. After this multiply the one number of the multiplication by the other, and divide what has been collected by nine; and if what remains is like that which I told you of the mark, know that you have found. But if it is not like it, you have erred: understand.

\UA{14}\bookmark[dest=\Pre ar-en-u14,level=1]{Division}But in division you will put the number that you wish to divide in its places; afterwards you will put the number by which you wish to divide below it. And let the last place of the number by which you divide be below the last place of the upper number, which you divide. But if the number that is the last place of the upper number, which you wish to divide, is less than that which is the last place of the lower number, by which you divide, draw that place back towards the right, until the number of the upper place is more, that is,\Nt{27} put the last place of the lower number, by which you divide, below the second place, which follows the last place of the upper number. After this look at the first place of the number by which you wish to divide, and put in line with it, above the upper number, which you divide, or below it in line with it, some \Lf{106v}number which, when you multiply it by the last place of the lower number, by which you divide, will be like the number that is in the upper place, or near it and less than it. And when you know it, multiply it by the last place of the lower number, and subtract what comes out for you of the multiplication from that which is above it, of the lower number by which it is divided.\Nt{28} Again multiply it by the second place, which follows the last place towards the right, and subtract it from that which is above it; and \Pg{14}do in the subtraction just as we did at the beginning of the book. When you wish to subtract some number from some number, do likewise, until you multiply it by all the places of the lower number, by which you divide. After this move all the places of the lower number, by which you divide, by one place towards the right, and put in line with its first place something in the likeness of that which you put before. And when you have multiplied this by the last place of the lower number, by which you divide, it will consume that which is above it, or what is near it; and multiply that which you have put in line with it by the last place of the lower number, and subtract what comes out for you of the multiplication from that which is above it; and so you will do in all the places; and if of the places of the upper number, which you divide, something remains that ought to be divided, always move the places of the lower number by one place, until its first place is in line with some place of the upper number; and if in some place, of the places of the number that you divide, there is a circle, and the moving has come to it, do not pass over it, as you did in multiplication. But you will put in line with it something that you will multiply, just as we have told. And when you have finished all this, whatever comes out for you of the places in line with the number that you divide, that is what is due to one; and if something remains, it will be a part of one out of that number by which you divide,\Nt{29} and there will never remain anything but what is less than that by which you divide. But if more remains, know that you have erred.

\UA{15}\bookmark[dest=\Pre ar-en-u15,level=1]{The example 46468 by 324}And know that division is like multiplication, but this is done the other way round: because in division we subtract, and there we add, that is, in multiplication; an example of it is this. When we wished to divide forty-six thousand and four hundred and sixty-eight by three hundred and twenty-four, we first put on the right side eight; afterwards we put six towards the left, which are sixty; then four, which are four hundred; afterwards six, which are six \Pg{15}thousand; afterwards four, which are forty\Nt{30} thousand. And the last of these places, towards the left, will be four,\Nt{31} and the first of them eight, towards \Lf{107r}the right; after this you will write below them the number by which you divide; and you will write the last place of the number by which you divide, which is the figure of three, and they are three hundred, below the last place of the upper number, which is four, because it is less than that which is above it; and if it were more than that, we shall draw it back by one position, and put it below six; after this we shall put in the one that follows the three the figure of two, which are twenty, below six; afterwards we shall put in the one that follows four, likewise four;\Nt{32} and this is their figure.

\UA{16}After this, beginning,\Nt{33} let us write in line with the first place of the number by which we divide, above the upper number, which we divide, which is four, one;\Nt{34} and if we had put it below the four, it would be fitting. And let us multiply it by three, and we shall subtract it from that which is above it, and one will remain. Then let us multiply it by two, and we shall subtract it from that which is above it, which is six, and four will remain. After this let us multiply it again by four, and we shall subtract it from that which is above it, which is four, and nothing will remain; and we shall put in its place a circle. Afterwards you will move the beginning of the number by which you divide, that is, four, below six, and two will be below the circle, and three below four. Then you will write in line with the lower number something in the row of the one, that is, four, which you will multiply by three, and they will be twelve; and you will subtract them from that which is above the three, which is fourteen, and two will remain; after this you will multiply also the same four by the two that follow the three, and they will be eight, which you will subtract from that which is above it, which is twenty, and twelve will remain, that is, two above the two, and one above the three. Again you will multiply four by the four that follow on the right, and they will be sixteen; and you will subtract them from that which is above them, which is a hundred and twenty-six, and there will remain above the four a circle, and above the two one, and \Pg{16}above the three one. Again you will move the number by which you divide, that is, four below eight; two will be below the circle and three below the one; afterwards you will write in line with the four, above the upper number, which you divide, in the row of the four and of the one, three, which you will multiply by three, and they will be nine; and you will subtract them from that which is above the three, which is eleven, and two will remain above the three. You will multiply also three by the two that follow the three, and they will be six, which you will subtract from that which is above the three, which is twenty; fourteen will remain. Again you will multiply the aforesaid three by the four that follow the two, and they will be twelve; and you will subtract them from that which is above them, which is a hundred and twenty-eight,\Nt{35} and there will remain above the four six, and above the two three, and above the three one. And there will come out for us what is due to one of them; and this will be a hundred and forty-three, and a hundred and thirty-six parts of the three hundred and twenty-four parts of one; and this is their figure.\Nt{36}

\UA{17}\bookmark[dest=\Pre ar-en-u17,level=1]{Division by one figure, and a shortening}\Lf{107v}And if you wish to divide several places by one, as one thousand eight hundred by nine, you will write one thousand eight hundred, whose figure is that you put towards the right two circles, afterwards eight, then one; after this put nine below eight, because they are more than eight;\Nt{37} then you will write in line with it, above the eight, something which, when you multiply it by nine, will consume that which is above it, that is, the eighteen that are above the nine; and you will find that it is two, which you will multiply by nine,\Nt{38} and they will be eighteen; and you will subtract them from that which is above, and nothing will remain; then move the nine by one place towards the right, and they will come below a circle. And you will put above something which, when you multiply it by nine, will be nothing: because there is a circle above the nine, and there is no number there. You will therefore put a circle in line with the nine, in the row of the two, and multiply nine by the circle, and it will be a circle, that is, nothing. After this move the nine also to the place that is before it, which is the first place, and the nine will be below a circle; and do with them just as you did with the circle that was before them.\Nt{39} And there will be two circles there, after which there will be two, which are \Pg{17}two hundred; and this is what is due to one, and nothing will remain of that which is divided; and as often as you divide some number by another, and there remain, of that which is divided, circles before which there is no number, take what was left of the circles from the beginning of the places of the divided number, towards the right, and add them upon that which comes out of the division; and what there is, this is what is due to one. And this is a certain near way of shortening. But the first order is the order of the work: of which thing this is an example, that when we wrote one thousand eight hundred, there were two circles, and eight\Nt{40} in the third place, and one in the fourth: we put nine below eight, because they are more than that which is in the last place; and their figure was thus.\Nt{41} And when we wrote in line with the nine, above the eight, two, and multiplied them by nine, and they were eighteen, and when we subtracted these from that which is above the nine, there remained two circles, having no number before them. We wrote, therefore, two circles in the row of the two that are above the nine, and they were two hundred, of which this is the figure.

\UA{18}\bookmark[dest=\Pre ar-en-u18,level=1]{Fractions of sixty, and their multiplication}These are all the things that are necessary to men, of division and multiplication, in that number which is whole. And now we shall begin to treat of the multiplication of fractions, and of their division, and of the extraction of roots, if God wills.\Nt{42}

\UA{19}Know that fractions are called by many names, innumerable \Lf{108r}and infinite, as a half, a third, a fourth, a ninth and a tenth, and one part of thirteen, and a part of eighteen, and so on. But the Indians put the outcome\Nt{43} of their parts from sixty: for they divided one into sixty parts, which they named minutes. Again, each minute into sixty parts, which they called seconds; and one of sixty will be a minute, and one of three thousand and six hundred will be a second; and each second is again divided into sixty, and one of two hundred thousand and sixteen thousand will be a third; and each third is divided into sixty fourths, and so on to infinity there will be \Pg{18}places: the first, then, is the place of the degrees, in which is the whole number, and in the second position will be minutes. In the third, too, are seconds, and in the fourth thirds, and so on to the ninth and tenth position; and know that every whole number that is multiplied by a whole number becomes a whole number; and every whole number multiplied by some fraction becomes of the kind of that fraction; and two degrees multiplied by two minutes will be four minutes, and three degrees by six thirds eighteen thirds. Minutes, too, by minutes will be seconds; and seconds by seconds thirds; and thirds by thirds fourths; and fourths by fourths fifths:\Nt{44} because you join\Nt{45} both the places that you multiply one by the other; and what is collected from the number of the fractions is like that which comes out of whole number multiplied one by the other. For example. Six minutes multiplied by seven minutes will be forty-two seconds: because minutes are parts of the sixty parts of one whole; and when you multiply parts of sixty by sixty, what comes out of the multiplication will be of sixty by sixty, which are three thousand six hundred; and likewise seven seconds by nine minutes will be sixty-three thirds; and every sixty\Nt{46} of them will be one second, and three thirds will remain: because minutes are parts of sixty, and seconds parts of three thousand and six hundred. Multiply them, therefore, one by the other, and they will be made parts of two hundred thousand and sixteen thousand, which are thirds, and are sixty of three thousand and six hundred.

\UA{20}And when you wish to multiply one and a half by two and a half,\Nt{47} make one and a half minutes, and they will be ninety. Again, make minutes of the one and a half that you wish to multiply by the same, and they will likewise be ninety; multiply one of them by the other, and they will be eight thousand and a hundred seconds; divide the seconds by sixty, and they will be minutes: because every \Lf{108v}sixty seconds make one minute. And there will come out for you a hundred and thirty-five minutes; and divide them by sixty, and they will be degrees: because every sixty minutes make one degree, and this will be one whole of number; and there will come out for you two and fifteen\Nt{48} minutes, which are a quarter of one.

\UA{21}\Pg{19}And if you wish to multiply two wholes, that is, two degrees, and forty-five minutes by three wholes and ten minutes and thirty seconds, make the two wholes minutes, that is, you will multiply them by sixty, and they will be a hundred and twenty, to which you will add the aforesaid forty-five minutes, and they will be a hundred and sixty-five\Nt{49} minutes; keep them, because you have now brought them back into the last place. After this make the aforesaid three degrees minutes, by multiplying them by sixty as above. To these you will add the aforesaid ten minutes, and they will be a hundred and ninety minutes; then make those hundred and ninety minutes seconds, by multiplying them again by sixty, until you bring them back into the last place, that is, into seconds. They will be eleven thousand four hundred, to which you will add the thirty seconds that are with them. And they will be eleven thousand four hundred\Nt{50} seconds. And so you will bring them back into the last kind of fraction of that number. Multiply all these aforesaid by a hundred and sixty-five minutes, and they will be a thousand thousands and eight hundred and eighty-five thousand and nine hundred and fifty thirds: because you have multiplied them, that is, seconds by minutes, and they have become thirds. You will divide this by sixty, so that they may be brought back to seconds. And there will come out for you thirty-one thousand and four hundred and thirty-two seconds, and thirty thirds will remain. Likewise you will divide the seconds by sixty, so that they may be brought back to minutes. And there will come out for you five hundred and twenty-three minutes, and fifty-two seconds will be left over. Again divide the minutes, so that they may be brought back to degrees, that is, to whole number. And they will be eight, and forty-three minutes will remain. And all that comes out of the multiplication will be eight degrees and forty-three minutes and fifty-two seconds and thirty thirds; and you will do likewise with all fractions: that is, you will bring back each of those that you wish to multiply by the other into the lowest place that there is in each of them. After this multiply one of them by the other, and keep what comes out, and see of which of the places it is; then divide by sixty, just as I told you, so that you may raise them to degrees, or to wherever they come\Nt{51} of the places that are below degrees; and what there is, this will be what came out for you of the multiplication of one of them by the other; and there is another, shorter way for it; \Pg{20}but this is the order that the Indians used, upon which they figured\Nt{52} their number.

\UA{22}\bookmark[dest=\Pre ar-en-u22,level=1]{Division with fractions}Know that, when you wish to divide a number with a fraction by some number with a fraction, or a number with a fraction by a whole number, or a whole number by a number with a fraction, you will make both numbers of one kind, that is, you will turn both numbers into the lower place. For example. If the lower place is of seconds, you will make both numbers seconds; but if there are thirds in one of them, and seconds with the other, you will turn both into thirds; and if with one of them there are fourths or sixths, or something that is lower than these places, but the other is a whole number, you will turn both into that place which is the lower in the two; then divide what you wish by what you wish; after you have brought back both numbers to one kind, what \Lf{109r}comes out will be degrees, that is, whole number: because, of any two numbers that are of one kind, if one of them is divided by the other, what comes out will be whole number. For example: if fifteen third parts\Nt{53} are divided by six third parts, there will come out, by equality of division, two and a half: because fifteen third parts make five wholes; and when you divide them by six third parts, which are two wholes, there will come out two and a half; and in the same way halves are divided by halves, and fourth parts by fourth parts, and minutes too by minutes,\Nt{54} and seconds by seconds, and thirds by thirds; and when you wish to divide ten seconds by five minutes, make the minutes seconds, so that they may be of one kind and of one place; and they will be three hundred seconds, and when you wish to divide ten seconds by this, ten cannot be divided by three hundred. Know therefore that one whole has not come out: put, therefore, a circle in the place of the one, and multiply ten by sixty, and they will be six hundred; and when you divide these by three hundred, there will come out two, which are two seconds;\Nt{55} and this is what is due to one: because when you multiplied them by sixty and afterwards divided, you have now lowered them \Pg{21}by one place, and they are seconds;\Nt{56} and know that, of every number that is divided by some number, if that which is drawn out of the divided one is multiplied by that by which it is divided, the first number will come back, that is, the number that is divided. Of which thing this is an example: that when you divide fifty by ten, there will come out what is due to one, that is, five. And when you multiply that which came out for you of the divided one, that is, five, by that by which you divide, which is ten, the first number will come back, that is, fifty. When, therefore, we divided ten seconds by five minutes, there came out what is due to one, that is, two seconds; and when we multiplied two seconds, that is, what came out for us of the division, by that by which we divided, which is five minutes, they became ten seconds, and this is the proof of the division. Likewise, when you wish to divide ten minutes by five thirds, turn the minutes into thirds, and they will be thirty-six thousand thirds; and you will divide by five thirds, and they will be seven thousand two hundred degrees, and this is what is due to one.

\UA{23}And when you wish to test this, multiply seven thousand two hundred degrees by five thirds, and there will come out thirty-six thousand; and when you divide these by sixty, there will come out six hundred seconds; and when you again divide the six hundred seconds, there will come out ten minutes.

\UA{24}\bookmark[dest=\Pre ar-en-u24,level=1]{Setting down, adding and subtracting fractions}When you wish to set down a whole number and fractions, put the whole number in the highest place; then put whatever there is of the first place, which is minutes, below the whole number, and seconds below the minutes, and likewise thirds below the seconds, and the rest that you wish of the places. Of which thing this is an example. When we wished to set down twelve degrees and thirty minutes, also forty-five\Nt{57} seconds, and fifty fourths, we set down twelve. After this we put below them thirty in the place of the minutes; and below thirty forty-five in the place of the seconds. But in the place of the thirds we put circles, because it lacked thirds, and so that we might know that there were still fourths left. Then we put below the circles fifty in the place of the fourths; and this is their figure.\Nt{58}

\UA{25}\Pg{22}And likewise all the places of the fractions one below another; and as often as sixty or more have been collected in some position, we shall put in the room of them, that is, in their place, whatever is left over above sixty; and of every sixty we shall make one. \Lf{109v}We shall put it in the higher place; and likewise, if we wish to subtract\Nt{59} fractions, we shall begin from the higher place, and subtract each place from that which is above it. But if in that same upper place there is less than what you wish to subtract\Nt{60} from it, or if there is a circle in it, subtract one from the place that is above it, and that one will become sixty parts of the fraction that you are working; and subtract from it what you are working, and add what is left over upon the imperfect place; and if above that place there is a circle, subtract one from the place that is above it, and bring it back as sixty parts into the place that is below it; then again subtract from it also one, and make it parts as above in the place that you wish. After this subtract from it what you wish; and what is left over, put in that place in which that which is subtracted from it was finished.

\UA{26}\bookmark[dest=\Pre ar-en-u26,level=1]{Doubling and halving fractions; other fractions than sixtieths}And when you wish\Nt{61} to double some number or a fraction, begin from the highest place, then from that which follows it. And when there has been collected in some one of the places something\Nt{62} more than the number of its parts, put the surplus in that place, and lift one up to\Nt{63} the place that is above it. But in halving you will begin from the lowest place, and halve it, then the following one; and if you find there one, do with it just as I set forth to you at the beginning of the book. And if you wish to multiply fractions and a number, and fractions other than minutes or seconds, as are fourth parts and seventh parts and the other parts like these, and to divide them one by another, the work in them will be like the work of minutes and seconds; and I shall set up an example for you, if God wills. And I have already made plain to you, in the multiplication of minutes and seconds and thirds, concerning two numbers that you wish to multiply \Pg{23}one by another, that is, one of them by the other, how you will make them of one kind, so that you turn them, that is, into the kind of the last place; that is, if the last is of seconds, turn them into seconds;\Nt{64} and if it is of thirds, into thirds, and so on. You will do likewise in parts, that is, if the last place is of fifth parts or of seventh parts, you will bring back your number to the kind of the same part. After this you will multiply them one by another; and what comes out you will lift up to whole number, that is, you will divide it by the like of the same kind multiplied by the other kind; as if you wished to multiply three sevenths by four ninths, and those sevenths and ninths were in the first place of the fraction, like minutes; and you multiplied them one by another, and they became, in their place, of the kind of seconds. And when you wish to lift them up to whole number, you will divide them by both places, which are seven by nine. And if something is divided, and comes out of the division, it will be whole number; and if it cannot be divided, they will be parts of one of the same kind by which you divided. And three sevenths by four ninths will be twelve parts of\Nt{65} the sixty-three parts of one. When, therefore, you wish to multiply three and a half by\Nt{66} eight and three eleventh parts, you will write three, and put below them one, and below the one two. And now you have written three and a half: because a half is one part of two, just as one minute is one part of the sixty parts of one. After this you will write on the other side eight, and below them three, and below three eleven, and so you will set down eight\,\Bn{23}{In the lower margin of f. 109 verso of the said manuscript Ii. 6. 5 one reads: \emph{dicque constitues .\textsc{viii}.}\Nt{67} (and say: you will set down 8). Lower down in the same margin one reads: \emph{est quidem} (there is indeed). The recto of f. 110 of the same manuscript begins thus (ll. 1--4): \emph{Est quidem guazal cora tabula ad celi rotunditatem conformata, cuius itemque superficies equali spatiorum intersticione quadrifidis ab ipso centro per diametrum, fusis lineationibus, partita est.} (There is indeed a «guazal cora», a board shaped to the roundness of the sky, whose surface likewise is divided from the centre itself along the diameter into four parts, by lines drawn out at equal intervals.)}.

\PartPage{part-II}{II. The Algebra}{\Banner{II\quad THE ALGEBRA}{Kitāb al-jabr wa-l-muqābala}}
\noindent The \emph{Algebra} names the root, the square and the simple number, solves the six kinds of equations of the first and the second degree, and proves the rules by figures. Then come examples, trade, the measurement of figures and, as the longer half of the book, the division of inheritances. All of it is in words, without signs. The book stands here in three forms.\par
\noindent \textbf{Frederic Rosen} (1805–1837) printed the Arabic text for the first time, from the manuscript in the Bodleian Library at Oxford, with an English translation and with notes that put the reckoning into the notation of his time: \emph{The Algebra of Mohammed ben Musa}, London 1831.\par
\noindent \textbf{Gerard of Cremona} (died 1187) translated the book into Latin at Toledo, without the measurement of figures and the inheritances. The text is that of Guillaume Libri (1838), with a new English translation.\par
\noindent \textbf{Julius Ruska} (1867–1949) went back to the Arabic words in 1917 and tested what Rosen's translation and the histories of mathematics had made of them: \emph{Zur ältesten arabischen Algebra und Rechenkunst}, in German and in a new English translation.\par
\Subhead{The chapters side by side}\AtKey{concordance}
{\small \noindent\hbox to\linewidth{\sffamily\footnotesize\bfseries\color{Ink}\hfil\hbox to 28mm{\hfil Rosen}\hbox to 28mm{\hfil Gerard}\CHd{Ruska}}\par\nobreak\noindent\hbox to\linewidth{\sffamily\footnotesize\color{Ink}\hfil\CHd{Arabic}\CHd{English}\CHd{Latin}\CHd{English}\CHd{English}}\par\nobreak\vskip 3pt\Rule\vskip 2pt
\par\noindent\hbox to\linewidth{The author's preface\hfil\CPage{ro-ar-1}\CPage{ro-en-1}\CPage{}\CPage{}\CPage{rk-en-5}}\par\vskip 1.5pt\Rule\vskip 1.5pt
\par\noindent\hbox to\linewidth{Numbers: root, square, simple number\hfil\CPage{ro-ar-2}\CPage{ro-en-5}\CPage{ge-la-u2}\CPage{ge-en-u2}\CPage{rk-en-61}}\par\vskip 1.5pt\Rule\vskip 1.5pt
\par\noindent\hbox to\linewidth{The three simple cases\hfil\CPage{ro-ar-3}\CPage{ro-en-6}\CPage{ge-la-u4}\CPage{ge-en-u4}\CPage{}}\par\vskip 1.5pt\Rule\vskip 1.5pt
\par\noindent\hbox to\linewidth{The three composite cases\hfil\CPage{ro-ar-5}\CPage{ro-en-8}\CPage{ge-la-u8}\CPage{ge-en-u8}\CPage{}}\par\vskip 1.5pt\Rule\vskip 1.5pt
\par\noindent\hbox to\linewidth{The proofs by figures\hfil\CPage{ro-ar-8}\CPage{ro-en-13}\CPage{ge-la-u14}\CPage{ge-en-u14}\CPage{}}\par\vskip 1.5pt\Rule\vskip 1.5pt
\par\noindent\hbox to\linewidth{Multiplication\hfil\CPage{ro-ar-15}\CPage{ro-en-21}\CPage{ge-la-H20}\CPage{ge-en-H20}\CPage{rk-en-79}}\par\vskip 1.5pt\Rule\vskip 1.5pt
\par\noindent\hbox to\linewidth{Addition and subtraction\hfil\CPage{ro-ar-19}\CPage{ro-en-27}\CPage{ge-la-H36}\CPage{ge-en-H36}\CPage{}}\par\vskip 1.5pt\Rule\vskip 1.5pt
\par\noindent\hbox to\linewidth{The six problems\hfil\CPage{ro-ar-24}\CPage{ro-en-35}\CPage{ge-la-H45}\CPage{ge-en-H45}\CPage{}}\par\vskip 1.5pt\Rule\vskip 1.5pt
\par\noindent\hbox to\linewidth{Various questions\hfil\CPage{ro-ar-29}\CPage{ro-en-41}\CPage{ge-la-u52}\CPage{ge-en-u52}\CPage{}}\par\vskip 1.5pt\Rule\vskip 1.5pt
\par\noindent\hbox to\linewidth{Trade\hfil\CPage{ro-ar-48}\CPage{ro-en-68}\CPage{ge-la-H64}\CPage{ge-en-H64}\CPage{rk-en-92}}\par\vskip 1.5pt\Rule\vskip 1.5pt
\par\noindent\hbox to\linewidth{The measurement of figures\hfil\CPage{ro-ar-49}\CPage{ro-en-70}\CPage{}\CPage{}\CPage{rk-en-103}}\par\vskip 1.5pt\Rule\vskip 1.5pt
\par\noindent\hbox to\linewidth{Legacies\hfil\CPage{ro-ar-64}\CPage{ro-en-86}\CPage{}\CPage{}\CPage{rk-en-47}}\par\vskip 1.5pt\Rule\vskip 1.5pt
\par\noindent\hbox to\linewidth{Returns: marriage, emancipation, dowry\hfil\CPage{ro-ar-98}\CPage{ro-en-133}\CPage{}\CPage{}\CPage{rk-en-110}}\par\vskip 1.5pt\Rule\vskip 1.5pt
\par\noindent\hbox to\linewidth{Further questions, from another Latin copy\hfil\CPage{}\CPage{}\CPage{ge-la-H68}\CPage{ge-en-H68}\CPage{}}\par\vskip 1.5pt\Rule\vskip 1.5pt
}

\renewcommand{\BkPre}{}
\newcommand\rfa[1]{\expandafter\csname rosenara#1\endcsname}
\newcommand\ArFrac[2]{\ensuremath{\frac{\text{\footnotesize\AR{#1}}}{\text{\footnotesize\AR{#2}}}}}
\expandafter\def\csname rosenara1\endcsname{\begin{tikzpicture}[rosen,x=5mm,y=5mm]
 \draw (0,0) rectangle (8,8) (2,0)--(2,8) (6,0)--(6,8) (0,2)--(8,2) (0,6)--(8,6);
 \node[above left] at (0,7.4) {\AR{د}}; \node[right] at (8,.2) {\AR{ه}}; \node at (4,7) {\AR{ح}}; \node at (1,4) {\AR{ج}}; \node at (7,4) {\AR{ك}}; \node at (4,1) {\AR{ط}};
 \node[below left] at (6,6) {\AR{ا}}; \node[above right] at (2,2) {\AR{ب}};
\end{tikzpicture}}
\expandafter\def\csname rosenara2\endcsname{\begin{tikzpicture}[rosen,x=5mm,y=5mm]
 \draw (0,0) rectangle (8,8) (3.4,0)--(3.4,8) (0,3.4)--(8,3.4);
 \node[below right] at (0,8) {\AR{ر}}; \node[right] at (8,7.5) {\AR{ا}}; \node[below] at (7.8,0) {\AR{ه}}; \node[above right] at (3.4,3.4) {\AR{ب}}; \node at (1.7,5.6) {\AR{ج}}; \node at (5.7,1.7) {\AR{د}}; \node at (1.7,1.7) {\AR{٢٥}};
\end{tikzpicture}}
\expandafter\def\csname rosenara3\endcsname{\begin{tikzpicture}[rosen,x=7mm,y=7mm]
 \draw (0,0) rectangle (10,3) (0,3)--(0,5)--(5,5)--(5,0) (3,5)--(3,3) (7,0)--(7,3);
 \node[above] at (0,5) {\AR{م}}; \node[above] at (3,5) {\AR{ل}}; \node[above] at (5,5) {\AR{ك}}; \node[left] at (0,3) {\AR{ه}}; \node[below] at (3,3) {\AR{ر}}; \node[below left] at (5,3) {\AR{ح}}; \node[above] at (7,3) {\AR{ا}}; \node[right] at (10,3) {\AR{ج}};
 \node[below] at (0,0) {\AR{ن}}; \node[below] at (5,0) {\AR{ط}}; \node[below] at (7,0) {\AR{ب}}; \node[below] at (10,0) {\AR{د}};
\end{tikzpicture}}
\expandafter\def\csname rosenara4\endcsname{\begin{tikzpicture}[rosen,x=11mm,y=11mm]
 \draw (0,0) rectangle (4,4) (0,3)--(4,3) (1.5,4)--(1.5,1.5)--(4,1.5) (2.5,3)--(2.5,1.5);
 \node[above] at (0,4) {\AR{ب}}; \node[above] at (1.5,4) {\AR{م}}; \node[above] at (4,4) {\AR{ا}}; \node[left] at (0,3) {\AR{ر}}; \node[below left] at (1.5,3) {\AR{ن}}; \node[above] at (2.5,3) {\AR{ك}}; \node[right] at (4,3) {\AR{ه}};
 \node[left] at (1.5,1.5) {\AR{ل}}; \node[below] at (2.5,1.5) {\AR{ط}}; \node[right] at (4,1.5) {\AR{ح}}; \node[below] at (0,0) {\AR{د}}; \node[below] at (4,0) {\AR{ج}};
\end{tikzpicture}}
\expandafter\def\csname rosenara5\endcsname{\begin{tikzpicture}[rosen,x=3.2mm,y=3.2mm]
 \draw (0,0)--(0,14.142) (0,0)--(-20,0) (0,4.142)--(.45,4.142); \foreach \x in {-14.142,-10} \draw (\x,-.35)--(\x,0);
 \node[left] at (0,13.7) {\AR{ا}}; \node[right] at (.35,4.142) {\AR{ج}}; \node[below] at (0,0) {\AR{ب}}; \node[above] at (-10,0) {\AR{ز}}; \node[above] at (-14.142,0) {\AR{ه}}; \node[above] at (-20,0) {\AR{د}};
\end{tikzpicture}}
\expandafter\def\csname rosenara6\endcsname{\begin{tikzpicture}[rosen,x=3.2mm,y=3.2mm]
 \draw (0,0)--(0,14.142) (10,0)--(-20,0) (0,4.142)--(.45,4.142); \foreach \x in {-18.284,-14.142} \draw (\x,-.35)--(\x,0);
 \node[left] at (0,13.7) {\AR{ا}}; \node[left] at (0,4.142) {\AR{ج}}; \node[below] at (0,0) {\AR{ب}}; \node[right] at (10,0) {\AR{ز}}; \node[above] at (-14.142,0) {\AR{ه}}; \node[above] at (-18.1,0) {\AR{ح}}; \node[left] at (-20,0) {\AR{د}};
\end{tikzpicture}}
\expandafter\def\csname rosenara7\endcsname{\begin{tikzpicture}[rosen,x=5mm,y=5mm]
 \draw (0,0) rectangle (8,8) (4,0)--(4,8) (0,4)--(8,4) (4,8)--(8,4)--(4,0)--(0,4)--cycle;
 \node[above] at (0,8) {\AR{ب}}; \node[above] at (4,8) {\AR{ط}}; \node[above] at (8,8) {\AR{ا}}; \node[left] at (0,4) {\AR{ر}}; \node[above left] at (4,4) {\AR{ك}}; \node[right] at (8,4) {\AR{ه}}; \node[below] at (0,0) {\AR{د}}; \node[below] at (4,0) {\AR{ح}}; \node[below right] at (7.8,.4) {\AR{ج}};
\end{tikzpicture}}
\expandafter\def\csname rosenara8\endcsname{\begin{tikzpicture}[rosen,x=6mm,y=6mm]
 \draw (0,0) rectangle (5,5) (0,0)--(5,5); \node[above] at (2.5,5) {\AR{٥}}; \node[below] at (2.5,0) {\AR{٥}}; \node[left] at (0,2.5) {\AR{٥}}; \node[right] at (5,2.5) {\AR{٥}}; \node at (1.6,3.4) {\AR{٢٥}};
\end{tikzpicture}}
\expandafter\def\csname rosenara9\endcsname{\begin{tikzpicture}[rosen,x=5mm,y=5mm]
 \draw (0,0) rectangle (8,6) (0,0)--(8,6); \node[above] at (4,6) {\AR{٨}}; \node[below] at (4,0) {\AR{٨}}; \node[left] at (0,3) {\AR{٦}}; \node[right] at (8,3) {\AR{٦}}; \node at (2.4,4) {\AR{٤٨}};
\end{tikzpicture}}
\expandafter\def\csname rosenara10\endcsname{\begin{tikzpicture}[rosen,x=5mm,y=5mm]
 \draw (0,4)--(3,0)--(0,-4)--(-3,0)--cycle (0,4)--(0,-4) (-3,0)--(3,0); \node[above right] at (1.4,2) {\AR{٥}}; \node[above left] at (-1.4,2) {\AR{٥}}; \node[below right] at (1.4,-2) {\AR{٥}}; \node[below left] at (-1.4,-2) {\AR{٥}}; \node[left] at (0,1.1) {\AR{٨}}; \node[below] at (1.1,0) {\AR{٦}};
\end{tikzpicture}}
\expandafter\def\csname rosenara11\endcsname{\begin{tikzpicture}[rosen,x=5mm,y=5mm]
 \draw (0,0)--(13,0)--(16,4)--(3,4)--cycle (3,0)--(3,4) (13,0)--(13,4); \node[above] at (8,4) {\AR{١٣}}; \node[above] at (14.5,4) {\AR{٣}}; \node[above] at (2.2,0) {\AR{٣}}; \node[below] at (8,0) {\AR{١٣}}; \node[above left] at (1.6,2) {\AR{٥}}; \node[below right] at (14.4,2) {\AR{٥}}; \node[right] at (3,2) {\AR{٤}}; \node[left] at (13,2) {\AR{٤}};
\end{tikzpicture}}
\expandafter\def\csname rosenara12\endcsname{\begin{tikzpicture}[rosen,x=5mm,y=5mm]
 \draw (0,0)--(0,6)--(8,6)--cycle; \node[above] at (4,6) {\AR{٨}}; \node[left] at (0,3.6) {\AR{٦}}; \node[below right] at (4,3) {\AR{١٠}};
\end{tikzpicture}}
\expandafter\def\csname rosenara13\endcsname{\begin{tikzpicture}[rosen,x=4mm,y=4mm]
 \draw (-5,0)--(5,0)--(0,8.66)--cycle (0,0)--(0,8.66); \node[left] at (-2.4,4.8) {\AR{١٠}}; \node[right] at (2.4,4.8) {\AR{١٠}}; \node[below] at (0,0) {\AR{١٠}};
\end{tikzpicture}}
\expandafter\def\csname rosenara14\endcsname{\begin{tikzpicture}[rosen,x=3.6mm,y=3.6mm]
 \draw (0,0)--(14,0)--(9,12)--cycle (9,0)--(9,12); \node[left] at (4.4,6.4) {\AR{١٥}}; \node[right] at (11.4,6.6) {\AR{١٣}}; \node[left] at (9,5) {\AR{١٢}}; \node[above] at (3.4,0) {\AR{٩}}; \node[above] at (7.3,0) {\AR{١٤}}; \node[above] at (11.1,0) {\AR{٥}};
\end{tikzpicture}}
\expandafter\def\csname rosenara15\endcsname{\begin{tikzpicture}[rosen,x=6mm,y=6mm]
 \draw (0,0)--(9,0)--(5.111,3.143)--cycle (5.111,0)--(5.111,3.143); \node[above left] at (2.8,1.6) {\AR{٦}}; \node[above right] at (6.8,1.6) {\AR{٥}}; \node[below] at (4.5,0) {\AR{٩}};
\end{tikzpicture}}
\expandafter\def\csname rosenara16\endcsname{\begin{tikzpicture}[rosen,x=5mm,y=5mm] \draw (0,0) circle (3.5) (-3.5,0)--(3.5,0); \end{tikzpicture}}
\expandafter\def\csname rosenara17\endcsname{\begin{tikzpicture}[rosen,x=5mm,y=5mm]
 \draw (0,0)--(4,0)--(3,10)--(1,10)--cycle (4,0)--(5.2,1.1)--(3.6,10.55)--(3,10) (3.6,10.55)--(1.6,10.55)--(1,10); \node[below] at (2,10) {\AR{٢}}; \node[left] at (3.5,5) {\AR{١٠}}; \node[above] at (2,0) {\AR{٤}};
\end{tikzpicture}}
\expandafter\def\csname rosenara18\endcsname{\begin{tikzpicture}[rosen,x=6mm,y=6mm]
 \draw (0,0)--(12,0)--(6,8)--cycle (3.6,0)--(3.6,4.8)--(8.4,4.8)--(8.4,0) (6,0)--(6,8); \node[left] at (3.4,5) {\AR{١٠}}; \node[right] at (8.6,5) {\AR{١٠}}; \node[left] at (1.75,2.6) {\AR{٦}}; \node[right] at (10.25,2.6) {\AR{٦}}; \node[above] at (4.8,0) {\AR{١٢}};
 \node[below] at (1.8,0) {\AR{٣}\,\ArFrac{٣}{٥}}; \node[below] at (6,0) {\AR{٤}\,\ArFrac{٤}{٥}}; \node[below] at (10.2,0) {\AR{٣}\,\ArFrac{٣}{٥}};
\end{tikzpicture}}
\OpenWork{ro}{Rosen 1831}{ar,en}\Enter{ar}{en}\renewcommand{\OtherKey}{f\Cur\PgMarks}\pagestyle{text}\thispagestyle{textfirst}
\LangTitle{ARABIC TEXT}{The Algebra of Mohammed ben Musa}{the Arabic text, edited by Frederic Rosen, London 1831}{Rosen: the Algebra in Arabic}
\begin{ArabicText}\parskip=0pt
\ArCen{16}{الكتاب المختصر}\vskip 4pt
\ArCen{22}{في حساب الجبر والمقابلة}\vskip 4pt
\ArCen{13}{تصنيف}\vskip 4pt
\ArCen{16}{الشيخ الاجل ابي عبد الله محمد بن موسي}\vskip 4pt
\ArCen{16}{الخوارزمي}\vskip 4pt
\vskip 3pt{\centering\LR{\color{Hairline}\vrule height .4pt width 26mm}\par}\vskip 2pt\ArCen{12}{طبع في مدينة لندن سنة ١٨٣٠ المسيحية}\vskip 20pt
\end{ArabicText}
\begin{ArabicText}
\ArCen{17}{\PgA{1}بسم الله الرحمن الرحيم}\vskip 6pt
هذا كتاب وضعه محمد بن موسي الخوارزمي افتحه بان قال الحمد لله علي نعمه بما هو اهله من محامده التي باداء ما افترض منها علي من يعبده من خلقه نقع اسم الشكر ونستوجب المزيد ونومن من الغير اقرارا بربوبيته وتذللا لعزته وخشوعا لعظمته بعث محمدا صلي الله عليه وعلي آله وسلم بالنبوة علي حين فترة من الرسل وتنكر من الحق ودروس من الهدي فبصر به من العمي واستنقذ به من الهلكة وكثر به بعد القلة والف به بعد الشتات تبارك الله ربنا وتعلي جده وتقدست اسماؤه ولا اله غيره وصلي الله علي محمد النبي وآله وسلم\ArStar{}

ولم تزل العلماء في الازمنة الخالية والامم الماضية يكتبون الكتب مما يصنفون من صنوف العلم ووجوه الحكمة نظرا لمن بعدهم واحتسابا للاجر بقدر الطاقة ورجاء ان يلحقهم من اجر ذلك وذخره وذكره ويبغي لهم من لسان الصدق ما يصغر في جنبة كثير مما كانوا يتكلفونه من المؤونة ويحملونه علي انفسهم من المشقة في كشف اسرار العلم وغامضه\ArStar{}

\PgA{2}اما رجل سبق الي ما لم يكن مستخرجا قبله فورثه من بعده واما رجل شرح مما ابقا الاولون ما كان مستغلقا فاوضح طريقه وسهل مسلكه وقرب ماخذه واما رجل وجد في بعض الكتب خللا فلمّ شعثه واقام اوده واحسن الظن بصاحبه غير زاد عليه ولا مفتخر من ذلك بفعل نفسه\ArStar{}

وقد شجعني ما فضل الله به الامام المامون امير المومنين مع الخلافة التي جاز له ارثها واكرمه بلباسها وحلاه بزينتها من الرغبة في الادب وتقريب اهله وادناءهم وبسط كنفه لهم ومعونته اياهم علي ايضاح ما كان مستبهما وتسهيل ما كان مستوعرا علي ان الفت من حساب الجبر والمقابلة كتابا مختصرا حاصرا للطيف الحساب وجليله لما يلزم الناس من الحاجة اليه في موارثتهم ووصاياهم وفي مقاسمتهم واحكامهم وتجاراتهم وفي جميع ما يتعاملون به بينهم من مساحة الارضين وكري الانهار والهندسة وغير ذلك من وجوهه وفنونه مقدما لحسن النية فيه وراجيا لان يبذله اهل الادب بفضل ما استودعوا من نعم الله تعالي وجليل الايه وجميل بلايه عندهم منزلته وبالله توفيقي في هذا وفي غيره عليه توكلت وهو رب العرش العظيم وصلي الله علي جميع الانبياء والمرسلين\ArStar{}

\PgA{3}واني لما نظرت فيما يحتاج اليه الناس من الحساب وجدت جميع ذلك عددا ووجدت جميع الاعداد انما تركبت من الواحد والواحد داخل في جميع الاعداد\ArStar{}ووجدت جميع ما يلفظ به من الاعداد ما جاوز الواحد الي العشرة يخرج مخرج الواحد ثم تثني العشرة وتثلث كما فعل بالواحد فيكون منها العشرون والثلثون الي تمام الماية ثم تثني الماية وتثلث كما فعل بالواحد وبالعشرة الي الالف ثم كذلك يردد الالف عند كل عقد الي غاية المدرك من العدد\ArStar{}

ووجدت الاعداد التي يحتاج اليها في حساب الجبر والمقابلة علي ثلثة ضروب وهي جذور واموال وعدد مفرد لا ينسب الي جذر ولا الي مال\ArStar{}فالجذر منها كل شيء مضروب في نفسه من الواحد وما فوقه من الاعداد وما دونه من الكسور\ArStar{}والمال كلما اجتمع من الجذر المضروب في نفسه\ArStar{}والعدد المفرد كل ملفوظ به من العدد بلا نسبة الي جذر ولا الي مال\ArStar{}فمن هذه الضروب الثلثة ما يعدل بعضهم بعضا وهو كقولك اموال تعدل جذورا\ArStar{}واموال تعدل عددا\ArStar{}وجذور تعدل عددا\ArStar{}

\PgA{4}فاما \OvR{الاموال}\OvS{}\OvR{التي}\OvS{}\OvR{تعدل}\OvS{}\OvR{الجذور} فمثل قولك مال يعدل خمسة اجذاره فجذر المال خمسة والمال خمسة وعشرون وهو مثل خمسة اجذاره\ArStar{}وكقولك ثلث مال يعدل اربعة اجذار فالمال كله يعدل اثني عشر جذرا وهو ماية واربعة واربعون وجذره اثني عشر\ArStar{}ومثل قولك خمسة اموال تعدل عشرة اجذار فالمال الواحد يعدل جذرين وجذر المال اثنان والمال اربعة\ArStar{}وكذلك ما كثر من الاموال او قل يردّ الي مال واحد وكذلك يفعل بما عادلها من الاجذار يردّ الي مثل ما يردّ اليه المال\ArStar{}

واما \OvR{الاموال}\OvS{}\OvR{التي}\OvS{}\OvR{تعدل}\OvS{}\OvR{العدد} فمثل قولك مال يعدل تسعة فهو المال وجذره ثلثة\ArStar{}وكقولك خمسة اموال تعدل ثمانين فالمال الواحد خمس الثمانين وهو ستة عشر\ArStar{}وكقولك نصف مال يعدل ثمانية عشر فالمال يعدل ستة وثلثين وجذره ستة\ArStar{}وكذلك جميع الاموال زايدها وناقصها تردّ الي مال واحد وان كانت اقل من مال زيد عليها حتي تكمل مالا تاما وكذلك تفعل بما عادلها من الاعداد\ArStar{}

واما \OvR{الجذور}\OvS{}\OvR{التي}\OvS{}\OvR{تعدل}\OvS{}\OvR{عددا} فكقولك جذر يعدل ثلثة من العدد فالجذر ثلثة والمال الذي يكون منه تسعة\ArStar{}وكقولك \PgA{5}اربعة اجذار تعدل عشرين والجذر الواحد يعدل خمسة والمال الذي يكون منه خمسة وعشرون\ArStar{}وكقولك نصف جذر يعدل عشرة فالجذر يعدل عشرين والمال الذي يكون منه اربعماية\ArStar{}

ووجدت هذه الضروب الثلثة التي هي الجذور والاموال والعدد يقترن فيكون منها ثلثة اجناس مقترنة وهي اموال وجذور تعدل عددا واموال وعدد تعدل جذورا وجذور وعدد تعدل اموالا\ArStar{}

فاما \OvR{الاموال}\OvS{}\OvR{والجذور}\OvS{}\OvR{التي}\OvS{}\OvR{تعدل}\OvS{}\OvR{العدد} فمثل قولك مال وعشرة اجذاره يعدل تسعة وثلثين درهما ومعناه اي مال اذا زدت عليه مثل عشرة اجذار بلغ ذلك كله تسعة وثلثين\ArStar{}\OvR{فقياسه} ان تنصف الاجذار وهي في هذه المسئله خمسة فتضربها في مثلها فيكون خمسة وعشرين فتزيدها علي التسعة والثلثين فيكون اربعة وستين فتاخذ جذره وهو ثمانية فتنقص منه نصف الاجذار وهو خمسة فيبقي ثلثة وهو جذر المال الذي تريد والمال تسعة\ArStar{}وكذلك لو ذكر مالين او ثلثة او اقل او اكثر فاردده الي مال واحد واردد ما كان معه من الاجذار والعدد الي مثل ما رددت اليه المال\ArStar{}وهو نحو قولك مالان وعشرة اجذار يعدل ثمانية واربعين درهما ومعناه اي مالين \PgA{6}اذا جمعا وزيد عليهما مثل عشرة اجذار احدهما بلغ ذلك ثمانية واربعين درهما فينبغي ان ترد المالين الي مال واحد وقد علمت ان مالا من مالين نصفهما فاردد كل شيء في المسئلة الي نصفه فكانه قال مال وخمسة اجذار يعدل اربعة وعشرين درهما ومعناه اي مال اذا زدت عليه خمسة اجذاره بلغ ذلك اربعة وعشرين فنصّف الاجذار فتكون اثنين ونصفا فاضربها في مثلها فتكون ستة وربعا فزدها علي الاربعة والعشرين فتكون ثلثين درهما وربعا فخذ جذرها وهو خمسة ونصف فانقص منها نصف الاجذار وهو اثنان ونصف تبقي ثلثة وهو جذر المال والمال تسعة\ArStar{}وكذلك لو قال نصف مال وخمسة اجذار يعدل ثمانية وعشرين درهما فمعني ذلك اي مال اذا زدت علي نصفه مثل خمسة اجذاره بلغ ذلك ثمانية وعشرين درهما فتريد ان تكمل مالك حتي يبلغ مالا تاما وهو ان تضعفه فاضعفه واضعف كلما معك مما يعادله فيكون مالا وعشرة اجذار يعدل ستة وخمسين درهما فنصّف الاجذار تكون خمسة فاضربها في مثلها تكون خمسة وعشرين فزدها علي الستة والخمسين تكون احدا وثمانين فخذ جذرها وهو تسعة فانقص منه نصف الاجذار وهو خمسة فيبقي اربعة وهو جذر المال الذي اردته والمال ستة \PgA{7}عشر ونصفه ثمانية\ArStar{}وكذلك فافعل بجميع ما جاءك من الاموال والجذور وما عادلها من العدد يصب ان شاء الله\ArStar{}

واما \OvR{الاموال}\OvS{}\OvR{والعدد}\OvS{}\OvR{التي}\OvS{}\OvR{تعدل}\OvS{}\OvR{الجذور} فنحو قولك مال واحد وعشرون درهما من العدد يعدل عشرة اجذاره ومعناه اي مال اذا زدت عليه واحدا وعشرين درهما كان ما اجتمع مثل عشرة اجذار ذلك المال\ArStar{}\OvR{فقياسه} ان تنصف الاجذار فيكون خمسة فاضربها في مثلها يكون خمسة وعشرين فانقص منها الواحد والعشرين التي ذكر انها مع المال فيبقي اربعة فخذ جذرها وهو اثنان فانقصه من نصف الاجذار وهي خمسة فيبقي ثلثة وهو جذر المال الذي تريده والمال تسعة وان شيت فزد الجذر علي نصف الاجذار فيكون سبعة وهو جذر المال الذي تريده والمال تسعة واربعون\ArStar{}فاذا وردت عليك مسئلة تخرجك الي هذا الباب فامتحن صوابها بالزيادة فان لم تكن فهي بالنقصان لا محالة وهذا الباب يعمل بالزيادة والنقصان جميعا وليس ذلك في غيره من الابواب الثلثة التي تحتاج فيها الي تنصيف الاجذار\ArStar{}واعلم انك اذا نصفت الاجذار في هذا الباب وضربتها في مثلها فكان مبلغ ذلك اقل من الدراهم التي مع المال فالمسئلة مستحيلة وان كان مثل الدراهم بعينها فجذر المال \PgA{8}مثل نصف الاجذار سوا لا زيادة ولا نقصان وكل ما اتاك من مالين او اكثر او اقل فاردده الي مال واحد كنحو ما بينت لك في الباب الاول\ArStar{}

واما \OvR{الجذور}\OvS{}\OvR{والعدد}\OvS{}\OvR{التي}\OvS{}\OvR{تعدل}\OvS{}\OvR{الاموال} فنحو قولك ثلثة اجذار واربعة من العدد يعدل مالا \OvR{فقياسه} ان تنصف الاجذار فتكون واحدا ونصفا فاضربها في مثلها فتكون اثنين وربعا فزدها علي الاربعة فتكون ستة وربعا فخذ جذرها وهو اثنان ونصف فزده علي نصف الاجذار وهو واحد ونصف فيكون اربعة وهو جذر المال والمال ستة عشر وكل ما كان اكثر من مال او اقل فاردده الي مال واحد\ArStar{}

فهذه الستة الضروب التي ذكرتها في صدر كتابي هذا وقد اتيت علي تفسيرها واخبرت ان منها ثلثة ضروب لا تنصف فيها الاجذار وقد بينت قياسها واضطرارها\ArStar{}فاما ما يحتاج فيه الي تنصيف الاجذار من الثلثة الابواب الباقية فقد وصفته بابواب صحيحة وصيرت لكل باب منها صورة يستدل بها علي العلة في التنصيف\ArStar{}

فاما \OvR{علة}\OvS{}\OvR{مال}\OvS{}\OvR{وعشرة}\OvS{}\OvR{اجذار}\OvS{}\OvR{يعدل}\OvS{}\OvR{تسعة}\OvS{}\OvR{وثلثين}\OvS{}\OvR{درهما} فصورة ذلك سطح مربع مجهول الاضلاع وهو المال الذي تريد ان تعرفه وتعرف جذره وهو سطح \OvR{\FL{ا}\FS\FL{ب}} وكل ضلع من اضلاعه \PgA{9}فهو جذره وكل ضلع من اضلاعه اذا ضربته في عدد من الاعداد فما بلغت الاعداد فهي اعداد جذور\ArStar{}كل جذر مثل جذر ذلك السطح فلما قيل ان مع المال عشرة اجذاره اخذنا ربع العشرة وهو اثنان ونصف وصيرنا كل ربع منها مع ضلع من اضلاع السطح فصار مع السطح الاول الذي هو سطح \OvR{\FL{ا}\FS\FL{ب}} وعرضه اثنان ونصف وهي سطوح \OvR{\FL{ح}\FS\FL{ط}} \OvR{\FL{ك}\FS\FL{ج}} فحدث سطح متساوي الاضلاع مجهول ايضا ناقص في زواياه الاربع في كل زاوية من النقصان اثنان ونصف في اثنين ونصف فصار الذي يحتاج اليه من الزيادة حتي يتربع السطح اثنان ونصف في مثله اربع مرات ومبلغ ذلك جميعه خمسة وعشرون\ArStar{}وقد علمنا ان السطح الاول الذي هو سطح المال والاربعة السطوح التي حوله وهي عشرة اجذار هي تسعة وثلثون من العدد\ArStar{}فاذا زدنا عليها الخمسة والعشرين التي هي المربعات الاربع التي هي علي زوايا سطح \OvR{\FL{ا}\FS\FL{ب}} تم تربيع السطح الاعظم وهو سطح \OvR{\FL{د}\FS\FL{ه}} وقد علمنا ان ذلك كله اربعة وستون واحد اضلاعه جذره وهو ثمانية فاذا نقصنا من الثمانية مثل ربع العشرة مرتين من طرفي ضلع السطح الاعظم الذي هو سطح \OvR{\FL{د}\FS\FL{ه}} وهو خمسة بقي من ضلعه ثلثة وهو جذر ذلك المال\ArStar{}وانما نصفنا العشرة الاجذار وضربناها في مثلها وزدناها علي العدد الذي هو تسعة وثلثون \PgA{10}ليتم لنا بناء السطح الاعظم بما نقص من زواياه الاربع لان كل عدد يضرب ربعه في مثله ثم في اربعة يكون مثل ضرب نصفه في مثله فاستغنينا بضرب نصف الاجذار في مثلها عن الربع في مثله ثم في اربعة وهذا صورته

\Fig{\LR{\rfa{1}}}
وله ايضا صورة اخري تودي الي هذا وهي سطح \OvR{\FL{ا}\FS\FL{ب}} وهو المال فاردنا ان نزيد عليه مثل عشرة اجذاره فنصفنا العشرة فصارت خمسة فصيرناها سطحين علي جنبتي سطح \OvR{\FL{ا}\FS\FL{ب}} وهما سطحا \OvR{\FL{ج}\FS\FL{د}} فصار طول كل سطح منهما خمسة اذرع وهو نصف العشرة الاجذار وعرضه مثل ضلع سطح \OvR{\FL{ا}\FS\FL{ب}} فبقيت لنا مربعة من زوايا سطح \OvR{\FL{ا}\FS\FL{ب}} وهي خمسة في خمسة وهي نصف العشرة الاجذار التي زدناها علي جنبتي السطح الاول فعلمنا ان السطح الاول هو المال وان السطحين الذين علي جنبتيه هما عشرة اجذار فذلك كله تسعة وثلثون وبقي الي تمام السطح الاعظم مربعة خمسة في خمسة فذلك خمسة وعشرون فزدناها \PgA{11}علي تسعة وثلثين ليتم السطح الاعظم الذي هو سطح \OvR{\FL{ر}\FS\FL{ه}} فبلغ ذلك كله اربعة وستين فاخذنا جذرها وهو ثمانية وهو احد اضلاع السطح الاعظم فاذا نقصنا منه مثل ما زدنا عليه وهو خمسة بقي ثلثة وهو ضلع سطح \OvR{\FL{ا}\FS\FL{ب}} الذي هو المال وهو جذره والمال تسعة وهذه صورته

\Fig{\LR{\rfa{2}}}
واما \OvR{مال}\OvS{}\OvR{واحد}\OvS{}\OvR{وعشرون}\OvS{}\OvR{درهما}\OvS{}\OvR{يعدل}\OvS{}\OvR{عشرة}\OvS{}\OvR{اجذاره} فانا نجعل المال سطحا مربعا مجهول الاضلاع وهو سطح \OvR{\FL{ا}\FS\FL{د}} ثم نضم اليه سطحا متوازي الاضلاع عرضه مثل احد اضلاع سطح \OvR{\FL{ا}\FS\FL{د}} وهو ضلع \OvR{\FL{ه}\FS\FL{ن}} والسطح \OvR{\FL{ه}\FS\FL{ب}} فصار طول السطحين جميعا ضلع \OvR{\FL{ج}\FS\FL{ه}} وقد علمنا ان طوله عشرة من العدد لان كل سطح مربع متساوي الاضلاع والزوايا فان احد اضلاعه مضروبا في واحد جذر ذلك السطح وفي اثنين جذراه فلما قال مال واحد وعشرون يعدل عشرة اجذاره علمنا ان طول ضلع \OvR{\FL{ه}\FS\FL{ج}} عشرة اعداد لان ضلع \OvR{\FL{ج}\FS\FL{د}} جذر المال فقسمنا ضلع \OvR{\FL{ج}\FS\FL{ه}} بنصفين علي نقطة \PgA{12}\OvR{\FL{ح}} فتبين لنا ان خط \OvR{\FL{ه}\FS\FL{ح}} مثل خط \OvR{\FL{ح}\FS\FL{ج}} وقد تبين لنا ان خط \OvR{\FL{ح}\FS\FL{ط}} مثل خط \OvR{\FL{ج}\FS\FL{د}} فزدنا علي خط \OvR{\FL{ح}\FS\FL{ط}} علي استقامة مثل فصل \OvR{\FL{ج}\FS\FL{ح}} علي \OvR{\FL{ح}\FS\FL{ط}} ليتربع السطح فصار خط \OvR{\FL{ط}\FS\FL{ك}} مثل خط \OvR{\FL{ك}\FS\FL{م}} وحدث سطح مربع متساوي الاضلاع والزوايا وهو سطح \OvR{\FL{م}\FS\FL{ط}} وقد كان تبين لنا ان خط \OvR{\FL{ط}\FS\FL{ك}} خمسة واضلاعه مثله فسطحه اذًا خمسة وعشرون وهو ما اجتمع من ضرب نصف الاجذار في مثلها وهو خمسة في خمسة يكون خمسة وعشرين\ArStar{}وقد كان تبين لنا ان سطح \OvR{\FL{ه}\FS\FL{ب}} هو الواحد والعشرون التي زيدت علي المال فقطعنا من سطح \OvR{\FL{ه}\FS\FL{ب}} بخط \OvR{\FL{ط}\FS\FL{ك}} الذي هو احد اضلاع سطح \OvR{\FL{م}\FS\FL{ط}} بقي سطح \OvR{\FL{ط}\FS\FL{ا}}\ArStar{}واخذنا من خط \OvR{\FL{ك}\FS\FL{م}} خط \OvR{\FL{ك}\FS\FL{ل}} وهو مثل خط \OvR{\FL{ح}\FS\FL{ك}} فتبين لنا ان خط \OvR{\FL{ط}\FS\FL{ح}} مثل خط \OvR{\FL{م}\FS\FL{ل}} وفصل من خط \OvR{\FL{م}\FS\FL{ك}} خط \OvR{\FL{ل}\FS\FL{ك}} وهو مثل خط \OvR{\FL{ك}\FS\FL{ح}} فصار سطح \OvR{\FL{م}\FS\FL{ر}} مثل سطح \OvR{\FL{ط}\FS\FL{ا}} فتبين لنا ان سطح \OvR{\FL{ه}\FS\FL{ط}} مزيدا عليه سطح \OvR{\FL{م}\FS\FL{ر}} مثل سطح \OvR{\FL{ه}\FS\FL{ب}} وهو واحد وعشرون وقد كان سطح \OvR{\FL{م}\FS\FL{ط}} خمسة وعشرين فلما نقصنا من سطح \OvR{\FL{م}\FS\FL{ط}} سطح \OvR{\FL{ه}\FS\FL{ط}} وسطح \OvR{\FL{م}\FS\FL{ر}} الذين هما واحد وعشرين بقي لنا سطح صغير وهو سطح \OvR{\FL{ر}\FS\FL{ك}} وهو فصل ما بين خمسة وعشرين وواحد وعشرين وهو اربعة وجذرها خط \OvR{\FL{ر}\FS\FL{ح}} وهو مثل خط \OvR{\FL{ح}\FS\FL{ا}} وهو اثنان\ArStar{}فان نقصتهما من خط \OvR{\FL{ح}\FS\FL{ج}} \PgA{13}الذي هو نصف الاجذار بقي خط \OvR{\FL{ا}\FS\FL{ج}} وهو ثلثة وهو جذر المال الاول\ArStar{}فان زدته علي خط \OvR{\FL{ج}\FS\FL{ح}} الذي هو نصف الاجذار بلغ ذلك سبعة وهو خط \OvR{\FL{ر}\FS\FL{ج}} ويكون جذر مال اكثر من هذا المال اذا زدت عليه واحدا وعشرين صار ذلك مثل عشرة اجذاره وهذا صورته وذلك ما اردنا ان نبين

\Fig{\LR{\rfa{3}}}
واما \OvR{ثلثة}\OvS{}\OvR{اجذار}\OvS{}\OvR{واربعة}\OvS{}\OvR{من}\OvS{}\OvR{العدد}\OvS{}\OvR{يعدل}\OvS{}\OvR{مالا} فانا نجعل المال سطحا مربعا مجهول الاضلاع متساوي الاضلاع والزوايا وهو سطح \OvR{\FL{ا}\FS\FL{د}} فهذا السطح كله يجمع الثلثة الاجذار والاربعة التي ذكرناها وكل سطح مربع فان احد اضلاعه في واحد جذره فقطعنا من سطح \OvR{\FL{ا}\FS\FL{د}} سطح \OvR{\FL{ه}\FS\FL{د}} فجعلنا احد اضلاعه الذي هو \OvR{\FL{ه}\FS\FL{ج}} الثلثة التي هي عدد الاجذار وهي مثل \OvR{\FL{ر}\FS\FL{د}} فتبين لنا ان سطح \OvR{\FL{ه}\FS\FL{ب}} هو الاربعة المزيدة علي الاجذار فقطعنا ضلع \OvR{\FL{ه}\FS\FL{ج}} الذي هو ثلثة اجذار بنصفين علي نقطة \OvR{\FL{ح}} ثم جعلنا منه سطحا مربعا وهو سطح \OvR{\FL{ه}\FS\FL{ط}} وهو ما كان من ضرب نصف \PgA{14}الاجذار الذي هو واحد ونصف في مثله وهو اثنان وربع ثم زدنا في خط \OvR{\FL{ح}\FS\FL{ط}} مثل خط \OvR{\FL{ا}\FS\FL{ه}} وهو خط \OvR{\FL{ط}\FS\FL{ل}} فصار خط \OvR{\FL{ح}\FS\FL{ل}} مثل خط \OvR{\FL{ا}\FS\FL{ح}} وخط \OvR{\FL{ك}\FS\FL{ن}} مثل خط \OvR{\FL{ط}\FS\FL{ل}} وحدث سطح مربع متساوي الاضلاع والزوايا وهو سطح \OvR{\FL{ح}\FS\FL{م}} وقد تبين لنا ان خط \OvR{\FL{ا}\FS\FL{ح}} مثل خط \OvR{\FL{م}\FS\FL{ل}} وخط \OvR{\FL{ا}\FS\FL{ح}} مثل خط \OvR{\FL{ح}\FS\FL{ل}} فبقي خط \OvR{\FL{ح}\FS\FL{ج}} مثل خط \OvR{\FL{ن}\FS\FL{ر}} وخط \OvR{\FL{م}\FS\FL{ن}} مثل خط \OvR{\FL{ط}\FS\FL{ل}} فنفصل من سطح \OvR{\FL{ه}\FS\FL{ب}} مثل سطح \OvR{\FL{ك}\FS\FL{ل}} وقد علمنا ان سطح \OvR{\FL{ا}\FS\FL{ر}} هو الاربعة الزايدة علي الثلثة الاجذار فصار سطح \OvR{\FL{ا}\FS\FL{ن}} وسطح \OvR{\FL{ك}\FS\FL{ل}} مثل سطح \OvR{\FL{ا}\FS\FL{ر}} الذي هو الاربعة العدد فتبين لنا ان سطح \OvR{\FL{ح}\FS\FL{م}} هو نصف الاجذار الذي هو واحد ونصف في مثله وهو اثنان وربع وزيادة الاربعة التي هي سطح \OvR{\FL{ا}\FS\FL{ن}} وسطح \OvR{\FL{ك}\FS\FL{ل}} وقد بقي لنا من ضلع المربعة الاولة التي هي سطح \OvR{\FL{ا}\FS\FL{د}} وهو المال كله نصف الاجذار وهو واحد ونصف وهو خط \OvR{\FL{ح}\FS\FL{ج}} فاذا زدناه علي خط \OvR{\FL{ا}\FS\FL{ح}} الذي هو جذر سطح \OvR{\FL{ح}\FS\FL{م}} وهو اثنان ونصف ]وزدنا عليه خط \OvR{\FL{ح}\FS\FL{ج}} الذي هو نصف الثلثة الاجذار وهو واحد ونصف[ فبلغ ذلك كله اربعة وهو خط \OvR{\FL{ا}\FS\FL{ج}} وهو جذر المال الذي هو سطح \OvR{\FL{ا}\FS\FL{د}} وهذه صورته وذلك ما اردنا ان نبين\ArStar{}

\PgAF{15}
\Fig{\LR{\rfa{4}}}
ووجدنا كل ما يعمل به من حساب الجبر والمقابلة لا بد ان يخرجك الي احد الابواب الستة التي وصفت في كتابي هذا وقد اتيت علي تفسيرها فاعرف ذلك\ArStar{}

\ArRun{h1}{On multiplication}{Multiplication}\OvR{باب}\OvS{}\OvR{الضرب}\ArStar{}وانا مخبرك كيف تضرب الاشياء وهي الجذور بعضها في بعض اذا كانت منفردة او كان معها عدد او كان مستثني منها عدد او كانت مستثناة من عدد وكيف تجمع بعضها الي بعض وكيف تنقص بعضها من بعض\ArStar{}اعلم انه لا بد لكل عدد يضرب في عدد من ان يضاعف احد العددين بعدد ما في الاخر من الاحاد\ArStar{}فاذا كانت عقود ومعها احاد او مستثنيا منها احاد فلا بد من ضربها اربع مرات العقود في العقود والعقود في الاحاد والاحاد في العقود والاحاد في الاحاد\ArStar{}فاذا كانت الاحاد التي مع العقود زايدة جميعا فالضرب الرابع زايد ايضا\ArStar{}واذا كان احدهما زايدا والاخر ناقصا \PgA{16}فالضرب الرابع ناقص\ArStar{}وهو مثل عشرة وواحد في عشرة واثنين فالعشرة في العشرة ماية والواحد في العشرة عشرة زايدة والاثنان في العشرة عشرون زايدة والواحد في الاثنين اثنان زايدان فذلك كله ماية واثنان وثلثون\ArStar{}واذا كانت عشرة الا واحدا في عشرة الا واحدا فالعشرة في العشرة ماية والواحد الناقص في العشرة عشرة ناقصة والواحد الناقص ايضا في العشرة عشرة ناقصة وذلك ثمانون والواحد الناقص في الواحد الناقص واحد زايد فذلك احد وثمانون\ArStar{}واذا كانت عشرة واثنان في عشرة الا واحدا فالعشرة في العشرة ماية والواحد الناقص في العشرة عشرة ناقصة والاثنان الزايدان في العشرة عشرون زايدة فذلك ماية وعشرة والاثنان الزايدان في الواحد المنقوص اثنان ناقصان فذلك كله ماية وثمانية\ArStar{}وانما بينت هذا ليستدل به علي ضرب الاشياء بعضها في بعض اذا كان معها عدد او استثنيت من عدد او استثني منها عدد\ArStar{}فاذا قيل لك عشرة الا شيئا ومعني الشيء الجذر في عشرة فاضرب عشرة في عشرة يكون ماية والا شيئا في عشرة يكون عشرة اجذار ناقصة فتقول ماية الا عشرة اشياء\ArStar{}\OvR{فان}\OvS{}\OvR{قال} عشرة وشيء في عشرة فاضرب عشرة في عشرة يكون ماية وشيئا في عشرة بعشرة اشياء زايدة يكون ماية وعشرة اشياء\ArStar{}\OvR{وان}\OvS{}\OvR{قال} عشرة وشيء في مثلها \PgA{17}قلت عشرة في عشرة ماية وعشرة في شيء عشرة اشياء وعشرة في شيء عشرة اشياء ايضا وشيء في شيء مال زايد فيكون ذلك ماية درهم وعشرين شيئا ومالا زايدا\ArStar{}\OvR{وان}\OvS{}\OvR{قال} عشرة الا شيئا في عشرة الا شيئا قلت عشرة في عشرة بماية والا شيئا في عشرة عشرة اشياء ناقصة والا شيئا في عشرة عشرة اشياء ناقصة والا شيئا في الا شيئا بمال زايد فيكون ذلك ماية ومالا الا عشرين شيئا\ArStar{}وكذلك لو انه قال لك درهم الا سدسا في درهم الا سدسا يكون خمسة اسداس في مثلها وهو خمسة وعشرون جزءا من ستة وثلثين من درهم وهو ثلثان وسدس السدس \OvR{وقياسه} ان تضرب درهما في درهم فيكون درهما والا سدسا في درهم بسدس ناقص والا سدسا في درهم بسدس ناقص فيبقي ثلثان والا سدسا في الا سدسا بسدس السدس زايدا وذلك ثلثان وسدس السدس\ArStar{}\OvR{فان}\OvS{}\OvR{قال} عشرة الا شيئا في عشرة وشيء قلت عشرة في عشرة بماية والا شيئا في عشرة عشرة اشياء ناقصة وشيء في عشرة عشرة اشياء زايدة والا شيئا في شيء مال ناقص فيكون ذلك ماية درهم الا مالا\ArStar{}\OvR{وان}\OvS{}\OvR{قال} عشرة الا شيئا في شيء قلت عشرة في شيء عشرة اشياء والا شيئا في شيء مال ناقص \PgA{18}فيكون عشرة اشياء الا مالا\ArStar{}\OvR{وان}\OvS{}\OvR{قال} عشرة وشيء في شيء الا عشرة قلت شيء في عشرة عشرة اشياء زايدة وشيء في شيء مال زايد والا عشرة في عشرة ماية درهم ناقصة والا عشرة في شيء بعشرة اشياء ناقصة فتقول مال الا ماية درهم بعد ان قابلت به وذلك ان تضرح عشرة اشياء زايدة بعشرة اشياء ناقصة فيبقي مال الا ماية درهم\ArStar{}\OvR{وان}\OvS{}\OvR{قال} عشرة درهم ونصف شيء في نصف درهم الا خمسة اشياء قلت نصف درهم في عشرة بخمسة دراهم زايدة ونصف درهم في نصف شيء بربع شيء زايد والا خمسة اشياء في عشرة دراهم خمسون جذرا ناقصة فيكون جميع ذلك خمسة دراهم الا تسعة واربعين جذرا وثلثة ارباع جذر ثم تضرب خمسة اجذار ناقصة في نصف جذر زايد فيكون مالين ونصفا ناقصا فذلك خمسة دراهم الا مالين ونصفا والا تسعة واربعين جذرا وثلثة ارباع جذر\ArStar{}\OvR{فان}\OvS{}\OvR{قال} عشرة وشيء في شيء الا عشرة فكانه قال شيء وعشرة في شيء الا عشرة فتقول شيء في شيء مال زايد وعشرة في شيء عشرة اشياء زايدة والا عشرة في شيء عشرة اشياء ناقصة فذهبت الزيادة بالنقصان وبقي المال والا عشرة في عشرة ماية منقوصة من المال فجميع ذلك مال الا ماية درهم\ArStar{}وكل ما كان من الضرب \PgA{19}زايدا او ناقصا مثل الا شيئا في زيادة شيء فالضرب الاخير ناقص ابدا\ArStar{}فاعلم ذلك وبالله التوفيق\ArStar{}

\ArRun{h2}{On addition and subtraction}{Addition and subtraction}\OvR{باب}\OvS{}\OvR{الجمع}\OvS{}\OvR{والنقصان}\ArStar{}اعلم ان جذر مايتين الا عشرة مجموع الي عشرين الا جذر مايتين فانه عشر سوا\ArStar{}وجذر مايتين الا عشرة منقوص من عشرين الا جذر مايتين فهو ثلثون الا جذري مايتين وجذرا مايتين هو جذر ثماني ماية\ArStar{}وماية ومال الا عشرين جذرا مجموع اليه خمسون وعشرة اجذار الا مالين فهو ماية وخمسون الا مالا والا عشرة اجذار\ArStar{}وماية ومال الا عشرين جذرا منقوص منه خمسون وعشرة اجذار الا مالين فهو خمسون درهما وثلثة اموال الا ثلثين جذرا\ArStar{}وانا مبين لك علة ذلك في صورة تودي الي الباب ان شاء الله تعالي\ArStar{}واعلم ان كل جذر مال معلوم او اصم تريد ان تضعفه ومعني اضعافك اياه ان تضربه في اثنين فينبغي ان تضرب اثنين في اثنين ثم في المال فيصير جذر ما اجتمع مثلي ]جذر[ ذلك المال\ArStar{}وان اردت ثلثة امثاله فاضرب ثلثة في ثلثة ثم في المال فيكون جذر ما اجتمع ثلثة امثال جذر ذلك المال الاول وكذلك ما زاد من الاضعاف او نقص فعلي هذا المثال فقسه\ArStar{}وان اردت ان تاخذ نصف جذر مال فينبغي ان تضرب نصفا في نصف فيكون ربعا ثم في المال \PgA{20}فيكون جذر ما اجتمع مثل نصف جذر ذلك المال\ArStar{}وكذلك ثلثة او اربعة او اقل من ذلك او اكثر بالغا ما بلغ في النقصان والاضعاف\ArStar{}ومثال ذلك اذا اردت ان تضعف جذر تسعة ضربت اثنين في اثنين ثم في تسعة فيكون ستة وثلثين فخذ جذره يكون ستة وهو ضعف جذر تسعة وكذلك لو اردت ان تضعف جذر تسعة ثلث مرات ضربت ثلثة في ثلثة ثم في تسعة فيكون احد وثمانين فخذ جذره تسعة وذلك جذر تسعة مضاعفا ثلث مرات\ArStar{}فان اردت ان تاخذ نصف جذر تسعة فانك تضرب نصفا في نصف فيكون ربعا ثم تضرب ربعا في تسعة فيكون اثنين وربعا فتاخذ جذرها وهو واحد ونصف وهو نصف جذر تسعة وكذلك ما زاد او نقص من المعلوم والاصم فهذا طريقه\ArStar{}

\ArRun{h3}{On division}{Division}\OvR{القسم}\ArStar{}وان اردت ان تقسم جذر تسعة علي جذر اربعة فانك تقسم تسعة علي اربعة فيكون اثنين وربعا فجذرها هو ما يصيب الواحد وهو واحد ونصف\ArStar{}وان اردت ان تقسم جذر اربعة علي جذر تسعة فانك تقسم اربعة علي تسعة فيكون اربعة اتساع واحد فجذرها ما يصيب الواحد وهو ثلثا واحد\ArStar{}فان اردت ان تقسم جذري تسعة علي جذر اربعة او غيرها من الاموال فاضعف جذر التسعة علي ما \PgA{21}ارايتك في عمل الاضعاف فما بلغ فاقسمه علي اربعة او علي ما اردت ان تقسم عليه واعمل به كما عملت\ArStar{}وكذلك ان اردت ثلثة اجذار تسعة او اكثر او نصف جذر تسعة او اقل او ما كان فعلي هذا القياس فاعمله تصب ان شاء الله تعالي\ArStar{}

وان اردت ان تضرب جذر تسعة في جذر اربعة فاضرب تسعة في اربعة فيكون ستة وثلثين فخذ جذرها وهو ستة وهو جذر تسعة مضروب في جذر اربعة\ArStar{}وكذلك لو اردت ان تضرب جذر خمسة في جذر عشرة فاضرب خمسة في عشرة فجذر ما بلغ هو الشيء الذي تريده\ArStar{}فان اردت ان تضرب جذر ثلث في جذر نصف فاضرب ثلثا في نصف فيكون سدسا فجذر السدس هو جذر الثلث مضروب في جذر النصف\ArStar{}وان اردت ان تضرب جذري تسعة في ثلثة اجذار اربعة فاستخرج جذري تسعة علي ما وصفت لك حتي تعلم جذر اي مال هو وكذلك فافعل بثلثة اجذار الاربعة حتي تعلم جذر اي مال هو ثم اضرب المالين احدهما في الاخر فجذر ما اجتمع لك هو جذري تسعة في ثلثة اجذار اربعة وكذلك كلما زاد من الاجذار او نقص فعلي هذا المثال فاعمل به\ArStar{}

\PgA{22}فاما \OvR{علة}\OvS{}\OvR{جذر}\OvS{}\OvR{مايتين}\OvS{}\OvR{الا}\OvS{}\OvR{عشرة}\OvS{}\OvR{مجموعا}\OvS{}\OvR{الي}\OvS{}\OvR{عشرين}\OvS{}\OvR{الا}\OvS{}\OvR{جذر}\OvS{}\OvR{مايتين} فان صورة ذلك خط \OvR{\FL{ا}\FS\FL{ب}} وهو جذر مايتين فمن \OvR{\FL{ا}} الي نقطة \OvR{\FL{ج}} هو العشرة الباقي من جذر مايتين هو الباقي من خط \OvR{\FL{ا}\FS\FL{ب}} وهو خط \OvR{\FL{ج}\FS\FL{ب}} ثم تخرج من نقطة \OvR{\FL{ب}} خطا الي نقطة \OvR{\FL{د}} وهو خط العشرين وهو مثلا خط \OvR{\FL{ا}\FS\FL{ج}} الذي هو عشرة فمن نقطة \OvR{\FL{ب}} الي نقطة \OvR{\FL{ه}} مثل خط \OvR{\FL{ا}\FS\FL{ب}} وهو جذر مايتين ايضا والباقي من العشرين هو من نقطة \OvR{\FL{ه}} الي نقطة \OvR{\FL{د}} فلما اردنا ان نجمع ما بقي من جذر المايتين بعد طرح العشرة وهو خط \OvR{\FL{ج}\FS\FL{ب}} الي خط \OvR{\FL{ه}\FS\FL{د}} الذي هو عشرون الا جذر مايتين فقطعنا من خط \OvR{\FL{ب}\FS\FL{ه}} مثل خط \OvR{\FL{ج}\FS\FL{ب}} وهو خط \OvR{\FL{ز}\FS\FL{ه}} وقد كان تبين لنا ان خط \OvR{\FL{ا}\FS\FL{ب}} الذي هو جذر مايتين مثل خط \OvR{\FL{ب}\FS\FL{ه}} وان خط \OvR{\FL{ا}\FS\FL{ج}} الذي هو العشرة مثل خط \OvR{\FL{ب}\FS\FL{ز}} والباقي من خط \OvR{\FL{ا}\FS\FL{ب}} الذي هو \OvR{\FL{ج}\FS\FL{ب}} مثل الباقي من خط \OvR{\FL{ب}\FS\FL{ه}} الذي هو \OvR{\FL{ز}\FS\FL{ه}} زدنا علي خط \OvR{\FL{ه}\FS\FL{د}} خط \OvR{\FL{ز}\FS\FL{ه}} فتبين لنا انه قد نقص من خط \OvR{\FL{ب}\FS\FL{د}} الذي هو عشرون مثل خط \OvR{\FL{ا}\FS\FL{ج}} الذي هو عشرة وهو خط \OvR{\FL{ب}\FS\FL{ز}} وبقي لنا خط \OvR{\FL{ز}\FS\FL{د}} وهو عشرة وذلك ما اردنا ان نبين وهذه صورته\ArStar{}

\PgAF{23}
\Fig{\LR{\rfa{5}}}
واما \OvR{علة}\OvS{}\OvR{جذر}\OvS{}\OvR{مايتين}\OvS{}\OvR{الا}\OvS{}\OvR{عشرة}\OvS{}\OvR{منقوصا}\OvS{}\OvR{من}\OvS{}\OvR{عشرين}\OvS{}\OvR{الا}\OvS{}\OvR{جذر}\OvS{}\OvR{مايتين} فان صورة ذلك خط \OvR{\FL{ا}\FS\FL{ب}} وهو جذر مايتين ومن \OvR{\FL{ا}} الي نقطة \OvR{\FL{ج}} هي العشرة المعلومة وتخرج من نقطة \OvR{\FL{ب}} خطا الي نقطة \OvR{\FL{د}} وتجعل العشرين وتحمل من \OvR{\FL{ب}} الي نقطة \OvR{\FL{ه}} مثل خط جذر مايتين وهو مثل خط \OvR{\FL{ا}\FS\FL{ب}} وقد تبين لنا ان خط \OvR{\FL{ج}\FS\FL{ب}} هو ما بقي من العشرين بعد القاء جذر المايتين فاردنا ان ننقص خط \OvR{\FL{ج}\FS\FL{ب}} من خط \OvR{\FL{ه}\FS\FL{د}} فاخرجنا من نقطة \OvR{\FL{ب}} خطا الي نقطة \OvR{\FL{ز}} وهو مثل خط \OvR{\FL{ا}\FS\FL{ج}} الذي هو العشرة فصار جميع خط \OvR{\FL{ز}\FS\FL{د}} مثل خط \OvR{\FL{ز}\FS\FL{ب}} وخط \OvR{\FL{ب}\FS\FL{د}} وقد تبين لنا ان ذلك كله ثلثون وقطعنا من خط \OvR{\FL{ه}\FS\FL{د}} مثل خط \OvR{\FL{ج}\FS\FL{ب}} وهو خط \OvR{\FL{ه}\FS\FL{ح}} فتبين لنا ان خط \OvR{\FL{ح}\FS\FL{د}} هو ما بقي من خط \OvR{\FL{ز}\FS\FL{د}} الذي هو ثلثون وتبين لنا ان خط \OvR{\FL{ب}\FS\FL{ه}} جذر مايتين وخط \OvR{\FL{ز}\FS\FL{ب}} و\OvR{\FL{ب}\FS\FL{ج}} جذر المايتين ايضا فلما صار خط \OvR{\FL{ه}\FS\FL{ح}} مثل خط \OvR{\FL{ج}\FS\FL{ب}} تبين لنا ان الذي نقص من خط \OvR{\FL{ز}\FS\FL{د}} الذي هو ثلثون جذرا \PgA{24}مايتين هو جذر ثماني ماية وذلك ما اردنا ان نبين وهذه صورته\ArStar{}

\Fig{\LR{\rfa{6}}}
واما \OvR{ماية}\OvS{}\OvR{ومال}\OvS{}\OvR{الا}\OvS{}\OvR{عشرين}\OvS{}\OvR{جذرا}\OvS{}\OvR{مجموع}\OvS{}\OvR{اليه}\OvS{}\OvR{خمسون}\OvS{}\OvR{وعشرة}\OvS{}\OvR{اجذار}\OvS{}\OvR{الا}\OvS{}\OvR{مالين}\OvS{}\OvR{فلم} تستقم له صورة لانه من ثلثة اجناس مختلفة اموال وجذور وعدد وليس معها ما يعادلها فتصور وقد تمكننا لها صورة لا تحسن فاما اضطرارها باللفظ فبين وذلك انك قد علمت ان معك ماية ومالا الا عشرين جذرا فلما زدت عليها خمسين وعشرة اجذار صارت ماية وخمسين ومالا الا عشرة اجذار لان هذه العشرة الاجذار المزيدة جبرت من العشرين الجذر الناقصة عشرة اجذار فبقيت ماية وخمسون ومال الا عشرة اجذار وقد كان مع الماية مال فلما نقصت من الماية والمال والمالين المستثنيين من الخمسين ذهب مال بمال وبقي عليك مال فصارت ماية وخمسين الا مالا والا عشرة اجذار وذلك ما اردنا ان نبين\ArStar{}

\ArRun{h4}{The six problems}{The six problems}\PgA{25}\OvR{باب}\OvS{}\OvR{المسائل}\OvS{}\OvR{الست}\ArStar{}وقد قدمنا قبل ابواب الحساب ووجوهه ست مسائل جعلتها امثلة للستة الابواب المتقدمة في صدر كتابي هذا الذي اخبرت ان منها ثلثة لا تنصف فيها الاجذار وذكرت ان حساب الجبر والمقابلة لا بد ان يخرجك الي باب منها ثم اتبعت ذلك من المسائل بما يقرب من الفهم وتخفّ فيه المؤنة وتسهل فيه الدلالة ان شاء الله تعالي\ArStar{}

\OvR{فالاولي}\OvS{}\OvR{من}\OvS{}\OvR{الست} نحو قولك عشرة قسمتها قسمين فضربت احد القسمين في الاخر ثم ضربت احدهما في نفسه فصار المضروب في نفسه مثل احد القسمين في الاخر اربع مرات\ArStar{}\OvR{فقياسه} ان تجعل احد القسمين شيئا والاخر عشرة الا شيئا فتضرب شيئا في عشرة الا شيئا فيكون عشرة اشياء الا مالا ثم تضربه في اربعة لقولك اربع مرات فيكون اربعة امثال المضروب من احد القسمين في الاخر فيكون ذلك اربعين شيئا الا اربعة اموال ثم تضرب شيئا في شيء وهو احد القسمين في نفسه فيكون مالا يعدل اربعين شيئا الا اربعة اموال فاجبره بالاربعة الاموال وزدها علي المال فيكون اربعين شيئا يعدل خمسة اموال فالمال الواحد يعدل ثمانية اجذار وهو اربعة وستون جذرها ثمانية وهو احد القسمين المضروب في \PgA{26}نفسه والباقي من العشرة اثنان وهو القسم الاخر فقد اخرجتك هذه المسئلة الي احد الابواب الستة وهو اموال تعدل جذورا فاعلم ذلك\ArStar{}

\OvR{والمسئلة}\OvS{}\OvR{الثانية}\ArStar{}عشرة قسمتها قسمين فضربت كل قسم في نفسه ثم ضربت العشرة في نفسها فكان ما اجتمع من ضرب العشرة في نفسها مثل احد القسمين مضروبا في نفسه مرتين وسبعة اتساع مرة او مثل الاخر مضروبا في نفسه ست مرات وربع مرة\ArStar{}\OvR{فقياس}\OvS{}\OvR{ذلك} ان تجعل احد القسمين شيئا والاخر عشرة الا شيئا فتضرب الشيء في نفسه فيكون مالا ثم في اثنين وسبعة اتساع فيكون مالين وسبعة اتساع مال ثم تضرب العشرة في مثلها فيكون ماية تعدل مالين وسبعة اتساع مال فاردده الي مال واحد وهو تسعة اجزاء من خمسة وعشرين جزءا وهو خمس واربعة اخماس الخمس فخذ خمس الماية واربعة اخماس خمسها وهو ستة وثلثون تعدل مالا فخذ جذرها ستة وهو احد القسمين والاخر اربعة لا محالة فقد اخرجتك هذه المسئلة الي احد الابواب الستة وهو اموال تعدل عددا\ArStar{}

\OvR{والمسئلة}\OvS{}\OvR{الثالثة}\ArStar{}عشرة قسمتها قسمين ثم قسمت احدهما علي الاخر فخرج القسم اربعة\ArStar{}\OvR{فقياسه} ان تجعل احد \PgA{27}القسمين شيئا والاخر عشرة الا شيئا ثم تقسم عشرة الا شيئا علي شيء ليكون اربعة وقد علمت انك متي ما ضربت ما خرج لك من القسم في المقسوم عليه عاد المال الذي قسمته والقسم في هذه المسئلة اربعة والمقسوم عليه شيء فاضرب اربعة في شيء فيكون اربعة اشياء تعدل المال الذي قسمته وهو عشرة الا شيئا فاجبر العشرة بالشيء وزده علي الاربعة الاشياء فيكون خمسة اشياء تعدل عشرة فالشيء الواحد اثنان وهو احد القسمين فقد اخرجتك هذه المسئلة الي احد الابواب الستة وهو جذور تعدل عددا\ArStar{}

\OvR{والمسئلة}\OvS{}\OvR{الرابعة}\ArStar{}مال ضربت ثلثه ودرهما في ربعه ودرهم فكان عشرين\ArStar{}\OvR{قياسه} ان تضرب ثلث شيء في ربع شيء فيكون نصف سدس مال وتضرب درهما في ثلث درهم فيكون ثلث شيء ودرهما في ربع شيء بربع شيء ودرهما في درهم بدرهم فذلك كله نصف سدس مال وثلث شيء وربع شيء ودرهم يعدل عشرين درهما فالق من العشرين درهما بدرهم فيبقي تسعة عشر درهما تعدل نصف سدس مال وثلث شيء وربع شيء وكمل مالك واكماله ان تضرب كل ما معك في اثني عشر فيصير معك مال وسبعة اجذار يعدل مايتين وثمانية وعشرين درهما فنصف \PgA{28}الاجذار واضربها في مثلها تكن اثني عشر وربعا فزدها علي الاعداد وهي مايتان وثمانية وعشرون فتكون مايتين واربعين وربعا فخذ جذرها خمسة عشر ونصفا فانقص منه نصف الاجذار وهو ثلثة ونصف فبقي اثني عشر وهو المال فقد اخرجتك هذه المسئلة الي احد الابواب الستة وهو اموال وجذور تعدل عددا\ArStar{}

\OvR{والمسئلة}\OvS{}\OvR{الخامسة}\ArStar{}عشرة قسمتها قسمين ثم ضربت كل قسم في نفسه وجمعتهما فكانا ثمانية وخمسين درهما\ArStar{}\OvR{قياسه} ان تجعل احد القسمين شيئا والاخر عشرة الا شيئا فاضرب عشرة الا شيئا في مثلها فيكون ماية ومالا الا عشرين شيئا ثم تضرب شيئا في شيء فيكون مالا ثم تجمعهما فيكون ذلك ماية ومالين الا عشرين شيئا يعدل ثمانية وخمسين درهما فاجبر الماية والمالين بالعشرين الشيء الناقصة وزدها علي الثمانية والخمسين فيكون ماية ومالين يعدل ثمانية وخمسين درهما وعشرين شيئا فاردد ذلك الي مال واحد وهو ان تاخذ نصف ما معك فيكون خمسين درهما ومالا يعدل تسعة وعشرين درهما وعشرة اشياء فقابل به وذلك انك تلقي من الخمسين تسعة وعشرين فيبقي احد وعشرون ومال يعدل عشرة اشياء فنصف الاجذار تكون خمسة واضربها في \PgA{29}مثلها فتكون خمسة وعشرين فالق منها الواحد والعشرين التي مع المال فيبقي اربعة فخذ جذرها وهو اثنان فانقصه من نصف الاجذار التي هي خمسة فبقي ثلثة وهو احد القسمين والاخر سبعة فقد اخرجتك هذه المسئلة الي احد الابواب الستة وهو اموال وعدد تعدل جذورا\ArStar{}

\OvR{المسئلة}\OvS{}\OvR{السادسة}\ArStar{}مال ضربت ثلثه في ربعه فعاد المال وزيادة اربعة وعشرين درهما\ArStar{}\OvR{فقياسه} ان تجعل مالك شيئا ثم تضرب ثلث شيء في ربع شيء فيكون نصف سدس مال يعدل شيئا واربعة وعشرين درهما ثم تضرب نصف سدس مال في اثني عشر حتي تكمل مالك فاضرب الشيء في اثني عشر يكن اثني عشر شيئا واضرب الاربعة والعشرين في اثني عشر فيصير معك مايتان وثمانية وثمانون درهما واثني عشر جذرا يعدل مالا فنصف الاجذار تكون ستة واضربها في مثلها وزدها علي مايتين وثمانية وثمانين فتكون ثلثماية واربعة وعشرين فخذ جذرها وهو ثمانية عشر فزده علي نصف الاجذار وهي ستة فيكون ذلك اربعة وعشرين وهو المال فقد اخرجتك هذه المسئلة الي احد الابواب الستة وهو جذور وعدد تعدل اموالا\ArStar{}

\ArHead{h5}{Various questions}{Various questions}{\PgA{30}\OvR{باب}\OvS{}\OvR{المسائل}\OvS{}\OvR{المختلفة}}
\OvR{فان}\OvS{}\OvR{سأل}\OvS{}\OvR{سائل} فقال عشرة قسمتها قسمين ثم ضربت احدهما في الاخر فكان واحدا وعشرين درهما \OvR{فقد}\OvS{}\OvR{علمت} ان احد القسمين من العشرة شيء والاخر عشرة الا شيئا فاضرب شيئا في عشرة الا شيئا فيكون عشرة اشياء الا مالا يعدل احدا وعشرين فاجبر العشرة الاشياء بالمال وزده علي الواحد والعشرين فيكون عشرة اشياء تعدل احدا وعشرين درهما ومالا فالق نصف الاجذار فتبقي خمسة فاضربها في مثلها تكن خمسة وعشرين فالق منها الواحد والعشرين التي مع المال فتبقي اربعة فتأخذ جذرها وهو اثنان فانقصه من نصف الاجذار وهي خمسة يبقي ثلثة وذلك احد القسمين وان شئت زدت جذر الاربعة علي نصف الاجذار فيكون سبعة وهو احد القسمين وهذه المسئلة التي تعمل بالزيادة والنقصان\ArStar{}

\OvR{وان}\OvS{}\OvR{قال} عشرة قسمتها قسمين فضربت كل قسم في نفسه ثم القيت الاقل من الاكثر فبقي اربعون \OvR{قياسه} ان تضرب عشرة الا شيئا في مثلها فتكون ماية ومالا الا عشرين شيئا وتضرب شيئا في شيء فيكون مالا فتنقصه من الماية والمال الا \PgA{31}عشرين شيئا فيبقي ماية الا عشرين شيئا يعدل اربعين درهما فاجبر الماية بالعشرين الشيء فزدها علي الاربعين فيكون ماية تعدل عشرين شيئا واربعين درهما فالق الاربعين من الماية فيبقي ستون درهما تعدل عشرين شيئا فالشيء الواحد يعدل ثلثة وهو احد القسمين\ArStar{}

\OvR{وان}\OvS{}\OvR{قال} عشرة قسمتها قسمين فضربت كل قسم في نفسه وجمعتهما وزدت عليهما فصل ما بين القسمين من قبل ان تضربهما فبلغ ذلك اربعة وخمسين درهما \OvR{فان}\OvS{}\OvR{قياسه} ان تضرب عشرة الا شيئا في مثلها فتكون ماية ومالا الا عشرين شيئا وتضرب الشيء الثاني من العشرة في مثله فيكون مالا ثم تجمع ذلك فيكون ماية ومالين الا عشرين شيئا وقال زدت عليهما فصل ما بينهما قبل ان تضربهما فقلت فصل ما بينهما عشرة الا شيئين فجميع ذلك ماية وعشرة ومالان الا اثنين وعشرين شيئا يعدل اربعة وخمسين درهما فاذا جبرت وقابلت قلت ماية وعشرة دراهم ومالان يعدل اربعة وخمسين درهما واثنين وعشرين شيئا فاردد المالين الي مال واحد وهو ان تاخذ نصف ما معك فيكون خمسة وخمسين درهما ومالا يعدل سبعة وعشرين درهما واحد عشر شيئا فالق سبعة وعشرين من خمسة وخمسين فبقي ثمانية وعشرون درهما \PgA{32}ومال يعدل احد عشر شيئا فنصف الاشياء فتكون خمسة ونصفا فاضربها في مثلها فتكون ثلثين وربعا فانقص منها الثمانية والعشرين التي مع المال فيبقي اثنان وربع فخذ جذر ذلك وهو واحد ونصف فانقصه من نصف الاجذار يبقي اربعة وهو احد القسمين\ArStar{}

\OvR{فان}\OvS{}\OvR{قال} عشرة قسمتها قسمين فقسمت هذا علي هذا وهذا علي هذا فبلغ ذلك درهمين وسدسا\ArStar{}\OvR{فقياس}\OvS{}\OvR{ذلك} انك اذا ضربت كل قسم في نفسه ثم جمعتهما كان مثل احد القسمين اذا ضربت احدهما في الاخر ثم ضربت الذي اجتمع معك من الضرب في الذي بلغ القسم وهو اثنان وسدس فاضرب عشرة الا شيئا في مثلها فتكون ماية ومالا الا عشرين شيئا واضرب شيئا في شيء فيكون مالا فاجمع ذلك فيصير ماية ومالين الا عشرين شيئا يعدل شيئا مضروبا في عشرة الا شيئا وذلك عشرة اشياء الا مالا مضروبا في ما خرج من القسمين وهو اثنان وسدس فيكون ذلك احدا وعشرين شيئا وثلثي شيء الا مالين وسدسا يعدل ماية ومالين الا عشرين شيئا فاجبر ذلك وزد مالين وسدسا علي ماية ومالين الا عشرين شيئا وزد العشرين الشيء الناقصة من الماية والمالين علي الواحد والعشرين الشيء وثلثي \PgA{33}الشيء فيكون معك ماية واربعة اموال وسدس مال يعدل احدا واربعين شيئا وثلثي شيء فاردد ذلك الي مال وقد علمت ان المال الواحد من اربعة اموال وسدس هو خمسها وخمس خمسها فخذ من جميع ما معك الخمس وخمس الخمس فيكون معك اربعة وعشرون ومال يعدل عشرة اجذار لان العشرة من احد واربعين شيئا وثلثي شيء خمسها وخمس خمسها فنصف الاجذار وهي خمسة واضربها في مثلها فتكون خمسة وعشرين فانقص منها الاربعة والعشرين التي مع المال يبقي واحد فخذ جذره وهو واحد فانقصه من نصف الاجذار وهي خمسة فبقي اربعة وهو احد القسمين\ArStar{}\OvR{واعلم} بان كل شيئين تقسم هذا علي هذا وهذا علي هذا فانك اذا ضربت الذي يخرج من هذا في الذي يخرج من هذا كان واحدا ابدا\ArStar{}

\OvR{فان}\OvS{}\OvR{قال} عشرة قسمتها قسمين وضربت احد القسمين في خمسة وقسمته علي الاخر ثم القيت نصف ما اجتمع معك وزدته علي المضروب في خمسة فكان خمسين درهما \OvR{فان}\OvS{}\OvR{قياس}\OvS{}\OvR{ذلك} ان تاخذ شيئا من العشرة فتضربه في خمسة فيكون خمسة اشياء مقسومة علي الباقي من العشرة وهو عشرة الا شيئا ماخوذ نصفه ومعلوم انك اذا قسمت \PgA{34}الخمسة الاشياء علي عشرة الا شيئا واخذت نصف ما خرج كان ذلك كقسمك نصف الخمسة الاشياء علي العشرة الا شيئا فاذا اخذت نصف الخمسة الاشياء صار شيئين ونصفا وهو الذي تريد ان تقسمه علي عشرة الا شيئا ]يخرج[ يعدل خمسين الا خمسة اشياء لانه قال تضم اليه احد القسمين مضروبا في خمسة فيكون ذلك كله خمسين وقد علمت انك متي ضربت ما خرج لك من القسم في المقسوم عليه عاد المال ومالك شيئان ونصف فاضرب عشرة الا شيئا في خمسين الا خمسة اشياء فيكون ذلك خمسماية درهم وخمسة اموال الا ماية شيء يعدل شيئين ونصفا فاردد ذلك الي مال واحد فيكون ذلك ماية درهم ومالا الا عشرين شيئا يعدل نصف شيء فاجبر ذلك الماية وزد العشرين الشيء علي نصف الشيء فيصير معك ماية درهم ومال يعدل عشرين شيئا ونصف شيء فنصف الاشياء واضربها في مثلها وانقص منها الماية وخذ جذر ما بقي وانقصه من نصف الاجذار وهو عشرة وربع فيبقي ثمانية وهو احد القسمين\ArStar{}

\OvR{فان}\OvS{}\OvR{قال} عشرة قسمتها قسمين فضربت احد القسمين في نفسه فكان مثل الاخر احد وثمانين مرة \OvR{فقياس}\OvS{}\OvR{ذلك} ان تقول عشرة الا شيئا في مثلها ماية ومال الا عشرين شيئا \PgA{35}يعدل احدا وثمانين شيئا فاجبر الماية والمال بالعشرين الشيء وزدها علي الواحد والثمانين فتكون ماية ومالا يعدل ماية جذر وجذرا فنصف الاجذار فيكون خمسين ونصفا واضربها في مثلها فيكون الفين وخمسماية وخمسين وربعا فانقص منها الماية فيبقي الفان واربع ماية وخمسون وربع فخذ جذرها وهو تسعة واربعون ونصف فانقصها من نصف الاجذار وهو خمسون ونصف فيبقي واحد وهو احد القسمين\ArStar{}

\OvR{فان}\OvS{}\OvR{قال} عشرة اقفزة حنطة او شعيرا بعت كل واحد منهما بسعر ثم جمعت ثمنهما فكان ما اجتمع مثل فصل ما بين السعرين ومثل ما بين الكيلين \OvR{فخذ} ما شئت فانه يجوز فكانك اخذت اربعة وستة فقلت بعت كل واحد من الاربعة بشيء فضربت اربعة في شيء فصار اربعة اشياء وبعت الستة كل واحد بمثل نصف الشيء الذي بعت به الاربعة وان شئت بثلثه وان شئت بربعه وما شئت فانه يجوز فاذا كان بيعك الاخر بنصف شيء فاضرب نصف شيء في ستة فيكون ثلثة اشياء فاجمعها مع الاربعة الاشياء فتكون سبعة اشياء تعدل ما بين الكيلين وهو قفيزان وفصل ما بين السعرين وهو نصف شيء فيكون سبعة اشياء تعدل اثني ونصف شيء فالق نصف شيء من سبعة اشياء \PgA{36}فيبقي ستة اشياء ونصف يعدل درهمين فالشيء الواحد اربعة اجزاء من ثلثة عشر من درهم وباع الستة كل واحد بجزؤين من ثلثة عشر من درهم فبلغ ذلك ثمانية وعشرين جزءا من ثلثة عشر من درهم وذلك مثل فصل ما بين الكيلين وهو قفيزان وصرفهما ستة وعشرون جزءا وفصل ما بين السعرين وهو جزءان فذلك ثمانية وعشرون جزءا\ArStar{}

\OvR{فان}\OvS{}\OvR{قال} مالان بينهما درهمان قسمت القليل علي الكثير فاصاب القسم نصف درهم \OvR{فاجعل} احد المالين شيئا والاخر شيئا ودرهمين فلما قسمت شيئا علي شيء ودرهمين خرج القسم نصف درهم \OvR{وقد} علمت انك متي ضربت ما خرج لك من القسم في المقسوم عليه عاد مالك الذي قسمته وهو شيء فقل شيء ودرهمان في النصف الذي هو القسم فيكون نصف شيء ودرهما يعدل شيئا فالقيت نصف شيء بنصف شيء وبقي درهم يعدل نصف شيء فاضعفه يكون الشيء يعدل درهمين والاخر اربعة\ArStar{}

\OvR{فان}\OvS{}\OvR{قال} عشرة قسمتها قسمين فضربت احدهما في عشرة والقسم الاخر في نفسه فاستويا \OvR{فقياسه} ان تضرب شيئا في عشرة فيكون عشرة اشياء ثم تضرب عشرة الا شيئا \PgA{37}في مثلها فتكون ماية ومالا الا عشرين شيئا يعدل العشرة الاجذار فقابل بها علي ما قد وصفت لك\ArStar{}

\OvR{وكذلك}\OvS{}\OvR{لو}\OvS{}\OvR{قال} عشرة قسمتها قسمين ثم ضربت احدهما في الاخر ثم قسمت ما اجتمع من الضرب علي فصل ما بين القسمين قبل ان تضرب احدهما في الاخر فخرج خمسة وربعا \OvR{قياسه} ان تاخذ شيئا من العشرة فيبقي عشرة الا شيئا فاضرب احدهما في الاخر فيكون عشرة اجذار الا مالا فهو ما خرج من ضرب احد القسمين في الاخر ثم قسمت ذلك علي فصل ما بين القسمين وهو عشرة الا شيئين فخرج من القسم خمسة وربع ومتي ضربت خمسة وربعا في عشرة الا شيئين خرج لك المال المضروب وهو عشرة اشياء الا مالا فاضرب خمسة وربعا في عشرة الا شيئين يكن اثنين وخمسين درهما ونصفا الا عشرة اجذار ونصفا يعدل عشرة اجذار الا مالا فاجبر الاثنين والخمسين والنصف بالعشرة الاجذار والنصف وزدها علي العشرة الاجذار الا مالا ثم اجبرها بالمال وزد المال علي اثنين وخمسين درهما ونصف فيكون معك عشرون جذرا ونصف جذر يعدل اثنين وخمسين درهما ونصفا ومالا وقابل به علي ما فسرنا في اول الكتاب\ArStar{}

\PgA{38}\OvR{فان}\OvS{}\OvR{قال} مال ثلثا خمسه مثل سبع جذره \OvR{فان} المال كله يعدل جذرا ونصف سبع جذر فالجذر اربعة عشر جزءا من خمسة عشر من مال \OvR{وقياسه} ان تضرب ثلثي خمس مال في سبعه ونصف ليتم المال فاضرب ما معك وهو سبع جذر في مثل ذلك فيصير المال يعدل جذرا ونصف سبع جذر ويصير جذره واحدا ونصف سبع فالمال واحد وتسعة وعشرون جزءا من ماية وستة وتسعين من درهم وثلثا خمسه يكون ثلثين جزءا من ماية وستة وتسعين وسبع جذره ايضا ثلثون جزءا من ماية وستة وتسعين\ArStar{}

\OvR{فان}\OvS{}\OvR{قال} مال ثلثة ارباع خمسه مثل اربعة اخماس جذره \OvR{فقياسه} ان تزيد علي ثلثة ارباع خمسه مثل ربعه ليكون الجذر تاما وذلك ثلثة وثلثة ارباع من عشرين فاجعلها ارباعا كلها فيكون خمسة عشر من ثمانين فاقسم الثمانين علي الخمسة عشر فيكون خمسة وثلثا فذلك جذر المال والمال ثمانية وعشرون واربعة اتساع\ArStar{}

\OvR{وان}\OvS{}\OvR{قال} مال تضربه في اربعة امثاله فيكون عشرين \OvR{فقياسه} انك اذا ضربته في مثله كان خمسة وهو جذر خمسة\ArStar{}

\OvR{فان}\OvS{}\OvR{قال} مال تضربه في ثلثة فيكون عشرة \OvR{فقياسه} انك اذا ضربته في مثله كان ثلثين فتقول المال جذر ثلثين\ArStar{}

\PgA{39}\OvR{فان}\OvS{}\OvR{قال} مال تضربه في اربعة امثاله فيعود ثلث المال الاول \OvR{فقياسه} انك اذا ضربته في اثني عشر مثله عاد المال وهو نصف سدس من ثلث\ArStar{}

\OvR{فان}\OvS{}\OvR{قال} مال تضربه في جذره فيعود ثلثة امثال المال الاول \OvR{فقياسه} انك اذا ضربت الجذر في ثلث المال عاد المال فتقول هذا مال ثلثه جذره وهو تسعة\ArStar{}

\OvR{فان}\OvS{}\OvR{قال} مال تضرب اربعة اجذاره في ثلثة اجذاره فيعود المال وزيادة اربعة واربعين درهما \OvR{فقياسه} ان تضرب اربعة اجذار في ثلثة اجذار فيكون اثني عشر مالا يعدل مالا واربعة واربعين درهما فالق من الاثني عشر المال مالا بمال فيبقي احد عشر مالا تعدل اربعة واربعين درهما فاقسمها عليها فيكون اربعة وهو المال\ArStar{}

\OvR{فان}\OvS{}\OvR{قال} مال تضرب اربعة اجذاره في خمسة اجذاره فيعود مثلي المال وزيادة ستة وثلثين درهما \OvR{فقياسه} انك تضرب اربعة اجذار في خمسة اجذار فيكون عشرين مالا يعدل مالين وستة وثلثين درهما فتلقي من العشرين المال مالين بمالين فيبقي ثمانية عشر مالا يعدل ستة وثلثين درهما فتقسم ستة وثلثين درهما علي ثمانية عشر فيكون القسم اثنين وهو المال\ArStar{}

\PgA{40}\OvR{وكذلك}\OvS{}\OvR{لو}\OvS{}\OvR{قال} مال تضرب جذره في اربعة اجذاره فيعود ثلثة امثال المال وزيادة خمسين درهما \OvR{فقياسه} ان تضرب جذرا في اربعة اجذار فيكون اربعة اموال يعدل ثلثة اموال وخمسين درهما فالق ثلثة اموال من الاربعة الاموال يبقي مال واحد يعدل خمسين درهما وهو جذر خمسين مضروب في اربعة اجذار خمسين ايضا فذلك مايتان يكون ثلثة امثال المال وزيادة خمسين درهما\ArStar{}

\OvR{فان}\OvS{}\OvR{قال} مال تزيد عليه عشرين درهما فيكون مثل اثني عشر جذره \OvR{فقياسه} ان تقول مال وعشرون درهما يعدل اثني عشر جذرا فنصّف الاجذار واضربها في مثلها تكون ستة وثلثين فانقص منها العشرين الدرهم وخذ جذر ما بقي فانقصه من نصف الاجذار وهو ستة فما بقي وهو جذر المال وهو درهمان والمال اربعة\ArStar{}

\OvR{فان}\OvS{}\OvR{قال} مال يعزل ثلثه وثلثة دراهم ويضرب ما بقي في مثله فيعود المال \OvR{فقياسه} انك اذا القيت ثلثه وثلثة دراهم بقي ثلثاه الا ثلثة دراهم وهو جذر فاضرب ثلثي شيء الا ثلثة دراهم في مثله فتقول ثلثان في ثلثين اربعة اتساع مال والا ثلثة دراهم في ثلثي شيء جذران والا ثلثة دراهم في ثلثي شيء جذران والا ثلثة دراهم في الا ثلثة دراهم تسعة دراهم \PgA{41}فيصير معك اربعة اتساع مال وتسعة دراهم الا اربعة اجذار يعدل جذرا فزد الاربعة الاجذار علي الجذر فيكون خمسة اجذار تعدل اربعة اتساع مال وتسعة دراهم فاكمل مالك وهو ان تضرب الاربعة الاتساع في اثنين وربع فيكون مالا واضرب تسعة دراهم في اثنين فربع يكون عشرين وربعا ثم اضرب الخمسة الاجذار في اثنين وربع فيكون احد عشر شيئا وربعا فيصير معك مال وعشرون درهما وربع يعدل احد عشر جذرا وربعا فقابل بذلك كنحو ما وصفت لك في تنصيف الاجذار ان شاء الله\ArStar{}

\OvR{فان}\OvS{}\OvR{قال} مال تضرب ثلثه في ربعه فيعود المال \OvR{قياسه} ان تضرب ثلث شيء في ربع شيء فيكون نصف سدس مال يعدل شيئا فالمال يعدل اثني عشر شيئا وهو جذر ماية واربعة واربعين\ArStar{}

\OvR{فان}\OvS{}\OvR{قال} مال تضرب ثلثه ودرهما في ربعه ودرهمين فيعود المال وزيادة ثلثة عشر درهما \OvR{فقياسه} ان تضرب ثلث شيء في ربع شيء فيكون نصف سدس مال وتضرب درهمين في ثلث شيء فيكون ثلثي جذر ودرهما في ربع شيء فيكون ربع جذر ودرهمين في درهم درهمان فذلك نصف سدس مال ودرهمان واحد عشر جزءا من اثني عشر \PgA{42}جزءا من جذر يعدل جذرا وثلثة عشر درهما فالق درهمين من ثلثة عشر بدرهمين فيبقي احد عشر درهما فالق احد عشر جزءا من جذر فيبقي نصف سدس جذر واحد عشر درهما يعدل نصف سدس مال فاكمله وذلك ان تضربه في اثني عشر وتضرب كل ما معك في اثني عشر فيكون مالا يعدل ماية واثنين وثلثين درهما وجذرا فقابل به يصب ان شاء الله تعالي كما وصفت لك\ArStar{}

\OvR{فان}\OvS{}\OvR{قال} درهم ونصف مقسوم علي رجل وبعض رجل فاصاب الرجل مثلي البعض \OvR{فقياسه} ان تقول الرجل والبعض هو واحد وشيء فكانه قال درهم ونصف بين واحد وشيء فاصاب الواحد شيئين فاضرب الشيئين في الواحد والشيء فيكون مالين وشيئين يعدل درهما ونصفا فردهما الي مال واحد وهو ان تاخذ من كل ما معك نصفه فتقول مال وشيء يعدل ثلثة ارباع درهم فقابل به علي نحو ما وصفت لك في صدر الكتاب\ArStar{}

\OvR{فان}\OvS{}\OvR{قال} مال عزلت ثلثه وربعه واربعة دراهم وضربت ما بقي في مثله فعاد المال وزيادة اثني عشر درهما \OvR{فقياسه} انك تاخذ شيئا فتعزل ثلثه وربعه فيبقي خمسة اجزاء من اثني عشر جزءا من شيء فتعزل منها اربعة دراهم فتبقي \PgA{43}خمسة اجزاء من اثني عشر من شيء الا اربعة دراهم فتضربها في مثلها فتكون الاجزاء الخمسة خمسة وعشرين جزءا فتضرب الاثني عشر في مثلها فيكون ماية واربعة واربعين فذلك خمسة وعشرون من ماية واربعة واربعين من مال ثم تضرب الاربعة الدراهم في الخمسة الاجزاء من اثني عشر من شيء مرتين فيكون اربعين جزءا كل اثني عشر منها شيء والاربعة الدراهم والاربعة الدراهم ستة عشر درهما زايدة فتصير الاربعون الجزء ثلثة اجذار وثلث جذر ناقص فيحصل معك خمسة وعشرون جزءا من ماية واربعة واربعين جزءا من مال وستة عشر درهما الا ثلثة اجذار وثلث جذر يعدل المال الاول وهو شيء واثني عشر درهما فاجبره وزد الثلثة الاجذار والثلث علي الشي والاثني عشر درهما فيصير اربعة اجذار وثلث جذر واثني عشر درهما فقابل به والق اثني عشر من ستة عشر يبقي اربعة دراهم وخمسة وعشرون جزءا من ماية واربعين من مال يعدل اربعة اجذار وثلثا فيحتاج ان تكمل مالك واكمالك اياه ان تضرب جميع ما معك في خمسة وتسعة عشر جزءا من اجزاء خمسة وعشرين فتضرب خمسة وعشرين في خمسة وتسعة عشر جزءا من خمسة وعشرين فيكون مالا \PgA{44}وتضرب الاربعة الدراهم في خمسة وتسعة عشر جزءا من خمسة وعشرين فيكون ثلثة وعشرين درهما وجزءا من خمسة وعشرين وتضرب اربعة اجذار وثلثا في خمسة وتسعة عشر جزءا من خمسة وعشرين فيكون اربعة وعشرين جذرا واربعة وعشرين جزءا من خمسة وعشرين من جذر فنصف الاجذار فتكون اثني عشر جذرا واثني عشر جزءا من خمسة وعشرين من جذر واضربها في مثلها فيكون ماية وخمسة وخمسين درهما واربعماية وتسعة وستين جزءا من ستماية وخمسة وعشرين فالق منها الدراهم الثلثة والعشرين والجزء من الخمسة والعشرين الذي كان مع المال فتبقي ماية واثنان وثلثون واربعماية واربعون جزءا من ستماية وخمسة وعشرين فتاخذ جذر ذلك وهو احد عشر درهما وثلثة عشر جزءا من خمسة وعشرين فتزيده علي نصف الاجذار التي هي اثني عشر درهما واثني عشر جزءا من خمسة وعشرين فيكون ذلك اربعة وعشرين وهو المال المطلوب الذي تعزل ثلثه وربعه واربعة دراهم ثم تضرب ما بقي في مثله فيعود المال وزيادة اثني عشر درهما\ArStar{}

\OvR{فان}\OvS{}\OvR{قال} مال ضربته في ثلثيه فبلغ خمسة \OvR{فقياسه} ان \PgA{45}تضرب شيئا في ثلثي شيء فيكون ثلثي مال يعدل خمسة فاكمله بمثل نصفه وزد علي الخمسة مثل نصفها فيصير معك مال يعدل سبعة ونصفا فخذ جذرها وهو الشيء الذي تريد ان تضربه في ثلثيه فيكون خمسة\ArStar{}

\OvR{فان}\OvS{}\OvR{قال} مالان بينهما درهمان قسمت القليل علي الكثير فاصاب القسم نصف درهم \OvR{فقياسه} ان تضرب شيئا ودرهمين في القسم وهو نصف فيكون نصف شيء ودرهما يعدل شيئا فالق نصف شيء بنصف شيء يبقي درهم يعدل نصف شيء فاضعفه فيكون معك شيء يعدل درهمين وهو احد المالين والمال الاخر اربعة\ArStar{}

\OvR{فان}\OvS{}\OvR{قال} قسمت درهما علي رجال فاصابهم شيء ثم زدت فيهم رجالا ثم قسمت عليهم درهما فاصابهم اقل من القسم الاول بسدس درهم \OvR{فقياسه} ان تضرب عدد الرجال الاولين وهم شيء في النقصان الذي بينهم ثم تضرب ما اجتمع في عدد الرجال الاولين والاخرين ثم تقسم ما اجتمع علي ما بين الرجال الاولين والاخرين فانه يخرج مالك الذي قسمته فاضرب عدد الرجال الاولين وهو شيء في السدس الذي بينهم فيكون سدس جذر ثم اضرب ذلك في عدد الرجال الاولين والاخرين وهو شيء وواحد يكون سدس \PgA{46}مال وسدس جذر مقسوم علي درهم يعدل درهما فكمل المال الذي معك وهو ان تضربه في ستة فيكون معك مال وجذر فاضرب الدرهم في ستة فيكون ستة دراهم فيكون مالا وجذرا يعدل ستة دراهم فنصف الجذر واضربه في مثله فيكون ربعا فزده علي الستة وخذ جذر ما اجتمع فانقص منه نصف الجذر الذي كنت ضربته في مثله وهو نصف ما بقي فهو عدد الرجال الاولين وهم في هذه المسئلة رجلان\ArStar{}

\OvR{فان}\OvS{}\OvR{قال} مال ضربته في ثلثيه فكان خمسة \OvR{فقياسه} انك اذا ضربته في مثله كان سبعة ونصفا فتقول هو جذر سبعة ونصف في ثلثي جذر سبعة ونصف فاضرب ثلثين في ثلثين فيكون اربعة اتساع واربعة اتساع في سبعة ونصف يكون ثلثة وثلثا فجذر ثلثة وثلث هو ثلثا جذر سبعة ونصف فاضرب ثلثة وثلثا في سبعة ونصف فيكون خمسة وعشرين فجذرها خمسة\ArStar{}\OvR{فان}\OvS{}\OvR{قال} مال تضربه في ثلثة اجذاره فيكون خمسة امثال المال الاول \OvR{فكانه}\OvS{}\OvR{قال} مال ضربته في جذره فكان مثل المال الاول وثلثيه فجذر المال درهم وثلثان والمال درهمان وسبعة اتساع\ArStar{}

\OvR{فان}\OvS{}\OvR{قال} مال تلقي ثلثيه ثم تضرب الباقي في ثلثة اجذار المال الاول فيعود المال الاول \OvR{وقياسه} انك اذا ضربت \PgA{47}المال الاول كله من قبل ان تلقي ثلثيه في ثلثة اجذاره كان مالا ونصفا لان ثلثيه في ثلثة اجذاره مال فهو كله في ثلثة اجذاره مال ونصف وهو كله في جذر واحد نصف مال فجذر المال نصف والمال ربع فثلثا المال سدس وثلثة اجذار المال درهم ونصف فمتي ما ضربت سدسا في درهم ونصف خرج ربعا وهو المال\ArStar{}

\OvR{فان}\OvS{}\OvR{قال} مال تعزل اربعة اجذاره ثم تاخذ ثلث ما بقي فيكون مثل الاربعة الاجذار والمال مايتان وستة وخمسون \OvR{فقياسه} انك تعلم ان ثلث ما بقي مثل الاربعة الاجذار وان بقي مثل اثني عشر جذره فزد عليه الاربعة الاجذار فيكون ستة عشر جذرا وهو جذر المال\ArStar{}

\OvR{فان}\OvS{}\OvR{قال} مال عزلت جذره وزدت علي جذره جذر ما بقي فكان درهمين \OvR{فهذا} جذر مال فجذر مال الا جذرا يعدل درهمين فالق منه جذر مال والق من الدرهمين جذر مال فيكون درهمين الا جذرا في مثله اربعة دراهم ومالا الا اربعة اجذار يعدل مالا الا جذرا فقابل به فيكون مالا واربعة دراهم يعدل مالا وثلثة اجذار فتلقي مالا بمال فيبقي ثلثة اجذار تعدل اربعة دراهم فالجذر يعدل درهما وثلثا وهو جذر المال والمال درهم وسبعة اتساع درهم\ArStar{}

\PgA{48}\OvR{فان}\OvS{}\OvR{قال} مال تعزل ثلثة اجذاره ثم تضرب ما بقي في مثله فيعود المال \OvR{فقد}\OvS{}\OvR{علمت} ان الذي بقي هو جذر ايضا والمال اربعة اجذار وهو ستة عشر\ArStar{}

\ArHead{h6}{On mercantile transactions}{Mercantile transactions}{\OvR{باب}\OvS{}\OvR{المعاملات}}
اعلم ان معاملات الناس كلها فمن البيع والشري والصرف والاجارة وغير ذلك علي وجهين باربعة اعداد يلفظ بها السائل وهي المسعر والسعر والثمن والمثمن فالعدد الذي هو المسعر مبائن للعدد الذي هو المثمن والعدد الذي هو السعر مبائن للعدد الذي هو الثمن وهذه الاربعة الاعداد ثلثة منها ابدا ظاهرة معلومة وواحد منها مجهول وهو الذي في قول القايل كم وعنه يسأل السائل\ArStar{}والقياس في ذلك ان تنظر الي الثلثة الاعداد الظاهرة فلا بد ان يكون منها اثنان كل واحد منهما مبائن لصاحبه فتضرب العددين الظاهرين المتبائنين كل واحد منهما في صاحبه فما بلغ فاقسمه علي العدد الاخر الظاهر الذي مبائنه مجهول فما خرج لك فهو العدد المجهول الذي يسأل عنه السائل فهو مبائن للعدد الذي قسمت عليه\ArStar{}

\OvR{ومثال}\OvS{}\OvR{ذلك}\OvS{}\OvR{في}\OvS{}\OvR{وجه}\OvS{}\OvR{منه} اذا قيل لك عشرة بستة كم \PgA{49}لك باربعة فقوله عشرة هو العدد المسعر وقوله بستة هو السعر وقوله كم لك هو العدد المجهول المثمن وقوله باربعة هو العدد الذي هو الثمن فالعدد المسعر الذي هو العشرة مبائن للعدد الذي هو الثمن وهو الاربعة فاضرب العشرة في الاربعة وهما المتبائنان الظاهران فيكون اربعين فاقسمها علي العدد الاخر الظاهر الذي هو السعر وهو ستة فيكون ستة وثلثين وهو العدد المجهول الذي هو في قول القائل كم وهو المثمن ومبائنه الستة الذي هو السعر\ArStar{}

\OvR{والوجه}\OvS{}\OvR{الثاني} قول القائل عشرة بثمانية كم ثمن اربعة وربما قال اربعة منها كم ثمنها فالعشرة هي العدد المسعر وهو مبائن للعدد الذي هو الثمن المجهول الذي في قوله كم والثمانية هي العدد الذي هو السعر وهو مبائن للعدد الظاهر الذي هو المثمن وهو اربعة فاضرب العددين الظاهرين المتبائنين احدهما في الاخر وهو اربعة في ثمانية فيكون اثنين وثلثين واقسمه علي العدد الاخر الظاهر الذي هو المسعر وهو عشرة فيكون ثلثة وخمسا وهو العدد الذي هو الثمن وهو مبائن للعشرة التي عليها قسمت وهكذا جميع معاملات الناس وقياسها ان شاء الله تعالي\ArStar{}

\OvR{فان}\OvS{}\OvR{سأل}\OvS{}\OvR{سائل}\OvS{}\OvR{فقال} اجير اجرته في الشهر عشرة دراهم \PgA{50}عمل بستة ايام كم نصيبه فقد علمت ان الستة الايام هي خمس الشهر وان الذي نصيبه من الدراهم بقدر ما عمل من الشهر \OvR{وقياس}\OvS{}\OvR{ذلك} ان قوله شهر هو ثلثون يوما وهو المسعر وقوله عشرة دراهم هو السعر وقوله ستة ايام هو المثمن وقوله كم نصيبه هو الثمن فاضرب السعر الذي هو عشرة في المثمن الذي هو مبائنه وهو ستة فيكون ستين فاقسمه علي الثلثين التي هي العدد الظاهر وهو المسعر فيكون ذلك درهمين وهو الثمن وهذا ما يتعامل الناس بينهم من الصرف والكيل والوزن\ArStar{}

\ArHead{h7}{Mensuration}{Mensuration}{\OvR{باب}\OvS{}\OvR{المساحة}}
اعلم ان معني واحد في واحد انما هي مساحة ومعناه ذراع في ذراع\ArStar{}وكل سطح متساوي الاضلاع والزوايا يكون من كل جانب واحد فان السطح كله واحد\ArStar{}فان كان من كل جانب اثنان وهو متساوي الاضلاع والزوايا فالسطح كله اربعة امثال السطح الذي هو ذراع في ذراع\ArStar{}وكذلك ثلثة في ثلثة وما زاد علي ذلك او نقص وكذلك نصف في نصف بربع وغير ذلك من الكسور فعلي هذا\ArStar{}وكل سطح مربع يكون من كل جانب نصف ذراع فهو \PgA{51}مثل ربع السطح الذي هو من كل جانب ذراع وكذلك ثلث في ثلث وربع في ربع وخمس في خمس وثلثان في نصف او اقل من ذلك او اكثر فعلي حسابه\ArStar{}وكل سطح مربع متساوي الاضلاع فان احد اضلاعه في واحد جذره وفي اثنين جذراه صغر ذلك السطح او كثر\ArStar{}

\OvR{وكل}\OvS{}\OvR{مثلث} متساوي الاضلاع فان ضربك العمود ونصف القاعدة التي يقع عليها العمود هو تكسير ذلك المثلث\ArStar{}

\OvR{وكل}\OvS{}\OvR{معيّنة} متساوية الاضلاع فان ضربك احد القطرين في نصف الاخر هو تكسيرها\ArStar{}

\OvR{وكل}\OvS{}\OvR{مدورة} فان ضربك القطر في ثلثة وسبع هو الدور الذي يحيط بها وهو اصطلاح بين الناس من غير اضطرار\ArStar{}ولاهل الهندسة فيه قولان اخران احدهما ان تضرب القطر في مثله ثم في عشرة ثم تاخذ جذر ما اجتمع فما كان فهو الدور\ArStar{}فالقول الثاني لاهل النجوم منهم وهو ان تضرب القطر في اثنين وستين الفا وثماني ماية واثنين وثلثين ثم تقسم ذلك علي عشرين الفا فما خرج فهو الدور وكل ذلك قريب بعضه من بعض\ArStar{}والدور اذا قسمته علي ثلثة وسبع يخرج القطر\ArStar{}وكل مدورة فان نصف القطر في نصف الدور هو التكسير لان كل ذات اضلاع وزوايا متساوية \PgA{52}من المثلثات والمربعات والمخمسات وما فوق ذلك فان ضربك نصف ما يحيط بها في نصف قطر اوسع دائره يقع فيها تكسيرها\ArStar{}وكل مدورة فان قطرها مضروبا في نفسه منقوصا منه سبعه ونصف سبعه هو تكسيرها وهو موافق للباب الاول\ArStar{}

\OvR{وكل}\OvS{}\OvR{قطعة} من مدورة مشبهة بقوس فلا بد ان يكون مثل نصف مدورة او اقل من نصف مدورة او اكثر من نصف مدورة والدليل علي ذلك ان سهم القوس اذا كان مثل نصف الوتر فهي نصف مدورة سوا واذا كان اقل من نصف الوتر فهي اقل من نصف مدورة واذا كان السهم اكثر من نصف الوتر فهي اكثر من نصف مدورة\ArStar{}واذا اردت ان تعرف من اي دائرة هي فاضرب نصف الوتر في مثله واقسمه علي السهم وزد ما خرج علي السهم فما بلغ فهو قطر المدورة التي تلك القوس منها\ArStar{}فان اردت ان تعرف تكسير القوس فاضرب نصف قطر المدورة في نصف القوس واحفظ ما خرج ثم انقص سهم القوس من نصف قطر المدورة ان كانت القوس اقل من نصف مدورة وان كانت اكثر من نصف مدورة فانقص نصف قطر المدورة من سهم القوس ثم اضرب ما بقي في نصف وتر القوس وانقصه مما \PgA{53}حفظت ان كانت القوس اقل من نصف مدورة او زده عليه ان كانت القوس اكثر من نصف مدورة فما بلغ بعد الزيادة او النقصان فهو تكسير القوس\ArStar{}

\OvR{وكل}\OvS{}\OvR{مجسم} مربع فان ضربك الطول في العرض ثم في العمق هو التكسير\ArStar{}فان كان علي غير تربيع وكان مدورا او مثلثا او غير ذلك الا ان عمقه علي الاستواء والموازاة فان مساحة ذلك ان تمسح سطحه فتعرف تكسيره فما كان ضربته في العمق وهو التكسير\ArStar{}

\OvR{واما}\OvS{}\OvR{المخروط} من المثلث والمربع والمدور فان الذي يكون من ضرب ثلث مساحة اسفله في عموده هو تكسيره\ArStar{}

\OvR{واعلم} ان كل مثلث قائم الزاوية فان الذي يكون من ضرب الضلعين الاقصرين كل واحد منهما في نفسه مجموعين مثل الذي يكون من ضرب الضلع الاطول في نفسه\ArStar{}\OvR{وبرهان}\OvS{}\OvR{ذلك} انا نجعل سطحا مربعا متساوي الاضلاع والزوايا \OvR{\FL{ا}\FS\FL{ب}\FS\FL{ج}\FS\FL{د}} ثم نقطع ضلع \OvR{\FL{ا}\FS\FL{ج}} بنصفين علي نقطة \OvR{\FL{ه}} ثم نخرجه الي \OvR{\FL{ر}} ثم نقطع ضلع \OvR{\FL{ا}\FS\FL{ب}} بنصفين علي نقطة \OvR{\FL{ط}} ونخرجه الي نقطة \OvR{\FL{ح}} فصار سطح \OvR{\FL{ا}\FS\FL{ب}\FS\FL{ج}\FS\FL{د}} اربعة سطوح متساوية الاضلاع والزوايا والمساحة وهي سطح \OvR{\FL{ا}\FS\FL{ك}} وسطح \OvR{\FL{ج}\FS\FL{ك}} وسطح \OvR{\FL{ب}\FS\FL{ك}} وسطح \OvR{\FL{د}\FS\FL{ك}} ثم نخرج من نقطة \OvR{\FL{ه}} \PgA{54}الي نقطة \OvR{\FL{ط}} خطا يقطع سطح \OvR{\FL{ا}\FS\FL{ك}} بنصفين فحدث من السطح مثلثين وهما مثلثا \OvR{\FL{ا}\FS\FL{ط}\FS\FL{ه}} و\OvR{\FL{ه}\FS\FL{ك}\FS\FL{ط}} فقد تبين لنا ان \OvR{\FL{ا}\FS\FL{ط}} نصف \OvR{\FL{ا}\FS\FL{ب}} و\OvR{\FL{ا}\FS\FL{ه}} مثله وهو نصف \OvR{\FL{ا}\FS\FL{ج}} وتوترهما خط \OvR{\FL{ط}\FS\FL{ه}} علي زاوية قائمة وكذلك نخرج خطوطا من \OvR{\FL{ط}} الي \OvR{\FL{ر}} ومن \OvR{\FL{ر}} الي \OvR{\FL{ح}} ومن \OvR{\FL{ح}} الي \OvR{\FL{ه}} فحدث من جميع المربعة ثماني مثلثات متساويات وقد تبين لنا ان اربع منها نصف السطح الاعظم الذي هو \OvR{\FL{ا}\FS\FL{د}} وقد تبين لنا ان خط \OvR{\FL{ا}\FS\FL{ط}} في نفسه تكسير مثلثين و\OvR{\FL{ا}\FS\FL{ه}} تكسير مثلثين بمثلهما فيكون جميع ذلك تكسير اربع مثلثات وضلع \OvR{\FL{ه}\FS\FL{ط}} في نفسه ايضا تكسير اربع مثلثات اخر وقد تبين لنا ان الذي يكون من ضرب \OvR{\FL{ا}\FS\FL{ط}} في نفسه و\OvR{\FL{ا}\FS\FL{ه}} في نفسه مجموعين مثل الذي يكون من ضرب \OvR{\FL{ط}\FS\FL{ه}} في نفسه وذلك ما اردنا ان نبين وهذه صورته\ArStar{}

\Fig{\LR{\rfa{7}}}
\PgA{55}\OvR{اعلم}\OvS{}\OvR{ان}\OvS{}\OvR{المربعات} خمسة اجناس \OvR{فمنها} مستوية الاضلاع قائمة الزوايا \OvR{والثانية} قائمة الزوايا مختلفة الاضلاع طولها اكثر من عرضها \OvR{والثالثة} تسمي المعينة وهي التي استوت اضلاعها واختلفت زواياه \OvR{والرابعة} المشبهة بالمعينة وهي التي طولها وعرضها مختلفان وزواياها مختلفة غير ان الطولين مستويان والعرضين مستويان ايضا \OvR{والخامسة} المختلفة الاضلاع والزوايا\ArStar{}

\OvR{فما}\OvS{}\OvR{كان} من المربعات مستوية الاضلاع قائمة الزوايا او مختلفة الاضلاع قائمة الزوايا فان تكسيرها ان تضرب الطول في العرض فما بلغ فهو التكسير\ArStar{}ومثال ذلك ارض مربعة من كل جانب خمسة اذرع تكسيرها خمسة وعشرون ذراعا وهذه صورتها\ArStar{}

\Fig{\LR{\rfa{8}}}
\OvR{والثانية} ارض مربعة طولها ثمانية اذرع ثمانية اذرع والعرضان ستة ستة فتكسيرها ان تضرب ستة في ثمانية فيكون ثمانية واربعين ذراعا وذلك تكسيرها وهذه صورتها\ArStar{}

\PgAF{56}
\Fig{\LR{\rfa{9}}}
واما \OvR{المعينة} المستوية الاضلاع التي كل جانب منها خمسة اذرع فاحد قطريها ثمانية والاخر ستة اذرع فاعلم ان تكسيرها ان تعرف القطرين او احدهما فان عرفت القطرين جميعا فان الذي يكون من ضرب احدهما في نصف الاخر هو تكسيرها وذلك ان تضرب ثمانية في ثلثة او اربعة في ستة فيكون اربعة وعشرين ذراعا وهو تكسيرها فان عرفت قطرا واحدا فقد علمت انهما مثلثان كل واحد منهما ضلعاها خمسة اذرع خمسة اذرع والضلع الثالث هو قطرهما فاحسبهما علي حساب المثلثات وهذه صورتها\ArStar{}

\Fig{\LR{\rfa{10}}}
واما \OvR{المشبهة}\OvS{}\OvR{بالمعينة} فعلي مثل المعينة\ArStar{}

واما \OvR{سائر}\OvS{}\OvR{المربعات} فانما تعرف تكسيرها من قبل القطر \PgA{57}فيخرج الي حساب المثلثات فاعلم ذلك وهذه صورة المشبهة بالمعينة\ArStar{}

\Fig{\LR{\rfa{11}}}
واما \OvR{المثلثات} فهي ثلثة اجناس القائمة والحادة والمنفرجة\ArStar{}واما القائمة فهي مثلثة اذا ضربت ضلعيها الاقصرين كل واحد منهما في نفسه ثم جمعتهما ]كان مجموع ذلك مثل الذي يكون من ضرب الضلع الاطول في نفسه\ArStar{}واما الحادة فهي مثلثة اذا ضربت ضلعيها الاقصرين كل واحد منهما في نفسه ثم جمعتهما[ كانا اكثر من الضلع الاطول مضروبا في نفسه\ArStar{}واما المنفرجة فهي كل مثلثة اذا ضربت ضلعيها الاقصرين كل واحد منهما في نفسه وجمعتهما كانا اقل من الضلع الاطول مضروبا في نفسه\ArStar{}

فاما \OvR{القائمة}\OvS{}\OvR{الزوايا} فهي التي لها عمودان وقطر وهي نصف مربعة فمعرفة تكسيرها ان تضرب احد الضلعين المحيطين بالزاوية القائمة في نصف الاخر فما بلغ ذلك فهو تكسيرها\ArStar{}ومثل ذلك مثلثة قائمة الزاوية ضلع \PgA{58}منها ستة اذرع وضلع منها ثمانية اذرع والقطر عشر فحساب ذلك ان تضرب ستة في اربعة فيكون اربعة وعشرين ذراعا وهو تكسيرها\ArStar{}وان احببت ان تحسبها بالعمود فان عمودها لا يقع الا علي الضلع الاطول لان الضلعين القصيرين عمودان فان اردت ذلك فاضرب عمودها في نصف القاعدة فما كان فهو تكسيرها وهذه صورتها\ArStar{}

\Fig{\LR{\rfa{12}}}
واما \OvR{الجنس}\OvS{}\OvR{الثاني} فالمثلثة المتساوية الاضلاع حادة الزوايا من كل جانب عشرة اذرع فان تكسيرها تعرف من قبل عمودها ومسقط حجرها واعلم ان كل ضلعين متساويين من مثلثة تخرج منهما عمود علي قاعدة فان مسقط حجر العمود يقع علي زاوية قائمة ويقع علي نصف القاعدة سوا اذا استوا الضلعان فان اختلفا خالف مسقط الحجر عن نصف القاعدة ولكن قد علمنا ان مسقط حجر هذه المثلثة علي اي اضلاعها جعلته لا يقع الا علي نصفه فذلك خمسة اذرع فمعرفة العمود ان تضرب الخمسة في مثلها وتضرب احد الضلعين في مثله وهو عشر فيكون ماية فتنقص منها \PgA{59}مبلغ الخمسة في مثلها وهو خمسة وعشرون فيبقي خمسة وسبعون فخذ جذر ذلك فهو العمود وقد صار ضلعا علي مثلثتين قائمتين فان اردت التكسير فاضرب جذر الخمسة والسبعين في نصف القاعدة وهو خمسة وذلك ان تضرب الخمسة في مثلها حتي تكون جذر خمسة وسبعين في جذر خمسة وعشرين فاضرب خمسة وسبعين في خمسة وعشرين فيكون الفا وثماني ماية وخمسة وسبعين فخذ جذر ذلك وهو تكسيرها وهو ثلثة واربعون وشيء قليل وهذه صورتها\ArStar{}

\Fig{\LR{\rfa{13}}}
وقد تكون من هذه الحادة الزوايا مختلفة الاضلاع فاعلم ان تكسيرها يعلم من قبل مسقط حجرها وعمودها وهي ان تكون مثلثة من جانب خمسة عشر ذراعا ومن جانب اربعة عشر ذراعا ومن جانب ثلثة عشر ذراعا فاذا اردت علم مسقط حجرها فاجعل القاعدة اي الجوانب شئت فجعلناها اربعة عشر وهو مسقط الحجر فمسقط حجرها يقع \PgA{60}منها علي شيء مما يلي اي الضلعين شئت فجعلنا الشيء مما يلي الثلثة عشر فضربناه في مثله فصار مالا ونقصناه من ثلثة عشر في مثلها وهو ماية وتسعة وستون فصار ذلك ماية وتسعة وستين الا مالا فعلمنا ان جذرها هو العمود وقد بقي لنا من القاعدة اربعة عشر الا شيئا فضربناه في مثله فصار ماية وستة وتسعين ومالا الا ثمانية وعشرين شيئا فنقصناه من الخمسة عشر في مثلها فبقي تسعة وعشرون درهما وثمانية وعشرون شيئا الا مالا وجذرها هو العمود فلما صار جذرها هذا هو العمود وجذر ماية وتسعة وستين الا مالا هو العمود ايضا علمنا انهما متساويان فقابل بهما وهو ان تلقي مالا بمال لان المالين ناقصان فيبقي تسعة وعشرون وثمانية وعشرون شيئا يعدل ماية وتسعة وستين فالق تسعة وعشرين من ماية وتسعة وستين فيبقي ماية واربعون يعدل ثمانية وعشرين شيئا فالشيء الواحد خمسة وهو مسقط الحجر مما يلي الثلثة عشر وتمام القاعدة مما يلي الضلع الاخر فهو تسعة فاذا اردت ان تعرف العمود فاضرب هذه الخمسة في مثلها وانقصها من الضلع الذي يليها مضروبا في مثله وهو ثلثة عشر فيبقي ماية واربعة واربعون فجذر ذلك هو العمود \PgA{61}وهو اثني عشر والعمود ابدا يقع علي القاعدة علي زاويتين قائمتين ولذلك سمي عمودا لانه مستو فاضرب العمود في نصف القاعدة وهو سبعة فيكون اربعة وثمانين وذلك تكسيرها وذلك صورتها\ArStar{}

\Fig{\LR{\rfa{14}}}
\OvR{والجنس}\OvS{}\OvR{الثالث}\OvS{}\OvR{منفرجة} وهي التي لها زاوية منفرجة وهي مثلث من كل جانب عدد مختلف وهي من جانب ستة ومن جانب خمسة ومن جانب تسعة فمعرفة تكسير هذه من قبل عمودها ومسقط حجرها ولا يقع مسقط حجر هذه المثلثة في جوفها الا علي الضلع الاطول فاجعله قاعدة ولو جعلت احد الضلعين الاقصرين قاعدة لوقع مسقط حجرها خارجها وعلم مسقط حجرها وعمودها علي مثال ما علمتك في الحادة وعلي ذلك القياس وهذه صورتها\ArStar{}

\Fig{\LR{\rfa{15}}}
\OvR{واما}\OvS{}\OvR{المدورات} التي فرغنا من صفتها وتكسيرها في صدر \PgA{62}الكتاب فمنها مدورة قطرها سبعة اذرع ويحيط بها اثنان وعشرون ذراعا فان تكسيرها ان تضرب نصف القطر وهو ثلثة ونصف في نصف الدور الذي يحيط بها وهو احد عشر فيكون ثمانية وثلثين ونصفا وهو تكسيرها فان احببت فاضرب القطر وهو سبعة في مثله فيكون تسعة واربعين فانقص منها سبعها ونصف سبعها وهو عشرة ونصف فيبقي ثمانية وثلثون ونصف وهو التكسير وهذه صورتها\ArStar{}

\Fig{\LR{\rfa{16}}}
فان قال \OvR{عمود}\OvS{}\OvR{مخروط} اسفله اربعة اذرع في اربعة اذرع وارتفاعه عشرة اذرع وراسه ذراعان في ذراعين وقد كنّا بيّنّا ان كل مخروط محدد الراس فان ثلث تكسير اسفله مضروبا في عموده هو تكسيره فلما صار هذا غير محدد اردنا ان نعلم كم يرتفع حتي يكمل رأسه فيكون لا رأس له فعلمنا ان هذه العشرة من الطول كله كعد الاثنين من الاربعة فالاثنان نصف الاربعة فاذا كان ذلك كذلك فالعشرة نصف الطول والطول كله عشرون ذراعا فلما عرفنا الطول اخذنا ثلث تكسير الاسفل وهو خمسة وثلث فضربناه في الطول \PgA{63}وهو عشرون ذراعا فبلغ ذلك ماية وستة اذرع وثلثي ذراع فاردنا ان نلقي منه ما زدنا عليه حتي يخرط وهو واحد وثلث الذي هو ثلث تكسير اثنين في اثنين في عشرة وهو ثلثة عشر وثلث وذلك تكسير ما زدنا عليه حتي انخرط فاذا رفعنا ذلك من ماية وستة اذرع وثلثي ذراع بقي ثلثة وتسعون ذراعا وثلث وذلك تكسير العمود المخروط وهذه صورته\ArStar{}

\Fig{\LR{\rfa{17}}}
وان كان المخروط مدورا فالق من ضرب قطره في نفسه سبعه ونصف سبعه فما بقي فهو تكسيره\ArStar{}

\OvR{فان}\OvS{}\OvR{قيل} ارض مثلثة من جانبيه عشرة اذرع عشرة اذرع والقاعدة اثنا عشر ذراعا في جوفها ارض مربعة كم كل جانب من المربعة \OvR{فقياس}\OvS{}\OvR{ذلك} ان تعرف عمود المثلثة وهو ان تضرب نصف القاعدة وهو ستة في مثله فيكون ستة وثلثين فانقصها من احد الجانبين الاقصرين مضروبا في مثله وهو ماية يبقي اربعة وستون فخذ جذرها ثمانية وهو \PgA{64}العمود وتكسيرها ثمانية واربعون ذراعا وهو ضربك العمود في نصف القاعدة وهو ستة فجعلنا احد جوانب المربعة شيئا فضربناه في مثله فصار مالا فحفظناه ثم علمنا انه قد بقي لنا مثلثتان عن جنبتي المربعة ومثلثة فوقها فاما المثلثتان اللتان علي جنبتي المربعة فهما متساويتان وعموداهما واحد وهما علي زاوية قائمة فتكسيرها ان تضرب شيئا في ستة الا نصف شيء فيكون ستة اشياء الا نصف مال وهو تكسير المثلثتين جميعا اللتان هما علي جنبتي المربعة فاما تكسير المثلثة العليا فهو ان تضرب ثمانية غير شيء وهو العمود في نصف شي فيكون اربعة اشياء الا نصف مال فجميع ذلك هو تكسير المربعة وتكسير الثلث المثلثات وهو عشرة اشياء تعدل ثمانية واربعين هو تكسير المثلثة العظمي فالشيء الواحد من ذلك اربعة اذرع واربعة اخماس ذراع وهو كل جانب من المربعة\ArStar{}وهذه صورتها\ArStar{}

\Fig{\LR{\rfa{18}}}
\ArHead{h8}{On legacies}{Legacies}{\PgA{65}\OvR{كتاب}\OvS{}\OvR{الوصايا}}
\ArHead{h9}{On capital, and money lent}{Legacies}{\OvR{باب}\OvS{}\OvR{من}\OvS{}\OvR{ذلك}\OvS{}\OvR{في}\OvS{}\OvR{العين}\OvS{}\OvR{والدين}}
\OvR{رجل}\OvS{}\OvR{مات} وترك ابنين واوصي بثلث ماله لرجل اخر وترك عشرة دراهم عينا وعشرة دراهم دينا علي احد الابنين \OvR{فقياسه} ان تجعل المستخرج من الدين شيئا فتزيده علي العين وهو عشرة دراهم فيكون عشرة وشيئا ثم تعزل ثلثها لانه اوصي بثلث ماله وهو ثلثة دراهم وثلث وثلث شيء فيبقي ستة دراهم وثلثان وثلثا شيء فتقسمه بين الابنين فنصيب كل ابن ثلثة دراهم وثلث درهم وثلث شيء فهو يعدل الشيء المستخرج فقابل به فتلقي ثلثا من شيء بثلث شيء فيبقي ثلثا شيء يعدل ثلثة دراهم وثلثا فتحتاج ان تكمل الشيء ]فتزيد عليه مثل نصفه وتزيد علي الثلثة والثلث مثل نصفها فيكون خمسة دراهم وهي الشيء[ الذي استخرج من الدين\ArStar{}

\OvR{فان}\OvS{}\OvR{ترك} ابنين وترك عشرة دراهم عينا وعشرة دراهم دينا علي احد الابنين واوصي لرجل بخمس ماله ودرهم \OvR{فقياسه} ان تجعل ما يستخرج من الدين شيئا فتزيده علي العين فيكون شيئا وعشرة دراهم فتعزل خمسها لانه اوصي \PgA{66}بخمس ماله وهو درهمان وخمس شيء فيبقي ثمانية دراهم واربعة اخماس شيء ثم تعزل الدرهم الذي اوصي به فيبقي سبعة دراهم واربعة اخماس شيء فتقسمه بين الابنين فيكون لكل واحد ثلثة دراهم ونصف درهم وخمسا شيء ]وهو يعدل الشيء فقابل به فتلقي خمسي شيء[ من شيء فيبقي ثلثة اخماس شيء تعدل ثلثة دراهم ونصفا فكمل الشيء وهو ان تزيد عليه مثل ثلثيه وتزيد علي الثلثة والنصف مثل ثلثيه وهو درهمان وثلث فيكون خمسة وخمسة اسداس وهو الشيء الذي استخرج من الدين\ArStar{}

\OvR{فان}\OvS{}\OvR{ترك} ثلثة بنين واوصي بخمس ماله الا درهما وترك عشرة دراهم عينا وعشرة دراهم دينا علي احد البنين \OvR{فان}\OvS{}\OvR{قياسه} ان تجعل المستخرج من الدين شيئا فتزيده علي العشرة فيكون عشرة وشيئا فتعزل خمسها للوصية وهو درهمان وخمس شيء فيبقي ثمانية دراهم واربعة اخماس شيء ثم تستثني درهما لانه قال الا درهما فيكون تسعة دراهم واربعة اخماس شيء فتقسم ذلك بين البنين فيكون لكل ابن ثلثة دراهم وخمس شيء وثلث خمس شيء فيكون ذلك يعدل شيئا فتلقي خمس شيء وثلث خمس شيء من شيء فيبقي احد عشر جزءا من خمسة عشر \PgA{67}جزءا من شيء يعدل ثلثة دراهم فتحتاج الي ان تكمل الشيء فتزيد عليه اربعة اجزاء من احد عشر من شيء وتزيد مثل ذلك علي ثلثة دراهم وهو درهم وجزؤ من احد عشر جزءا فيكون اربعة دراهم وجزءا من احد عشر جزءا من درهم يعدل شيئا وهو الذي استخرج من الدين\ArStar{}

\ArHead{h10}{On another species of legacies (1)}{Legacies}{\OvR{باب}\OvS{}\OvR{اخر}\OvS{}\OvR{من}\OvS{}\OvR{الوصايا}}
\OvR{رجل}\OvS{}\OvR{مات} وترك امه وامرأته واخاه واختيه لابيه وامه واوصي لرجل بتسع ماله \OvR{فان}\OvS{}\OvR{قياس}\OvS{}\OvR{ذلك} ان تقيم فريضتهم فتخذها من ثمانية واربعين سهما فانت تعلم ان كل مال نزعت تسعه بقيت ثمانية اتساعه وان الذي نزعت مثل ثمن ما ابقيت فتزيد علي الثمانية الاتساع ثمنها وعلي الثمانية والاربعين مثل ثمنها ليتم مالك وهو ستة فيكون ذلك اربعة وخمسين للموصي له بالتسع من ذلك ستة وهو تسع جميع المال وما بقي فهو ثمانية واربعون بين الورثة علي سهامهم\ArStar{}

\OvR{فان}\OvS{}\OvR{قال} امرأة هلكت وتركت زوجها وابنها وثلث بنات واوصت لرجل بثمن مالها وسبعه \OvR{فاقم} سهام الفريضة \PgA{68}فتاخذها من عشرين فخذ مالا فالق ثمنه وسبعه فيبقي مال الا ثمنا وسبعا فتمّم مالك وهو ان تزيد عليه خمسة عشر جزءا من احد واربعين جزءا فاضرب سهام الفريضة وهي عشرون في احد واربعين فيكون ثماني ماية وعشرين فتزيد علي ذلك خمسة عشر جزءا من احد واربعين وهو ثلثماية جزء فيصير ذلك كله الفا وماية وعشرين سهما للموصي له من ذلك بالثمن والسبع سبع ذلك وثمنه وهو ثلثماية السبع ماية وستون والثمن ماية واربعون فيبقي ثماني ماية وعشرون سهما بين الورثة علي سهامهم\ArStar{}

\ArHead{h11}{On another species of legacies (2)}{Legacies}{\OvR{باب}\OvS{}\OvR{اخر}\OvS{}\OvR{من}\OvS{}\OvR{الوصايا}}
وهو اذا لم يجز بعض الورثة واجاز بعضهم والوصية اكثر من الثلث\ArStar{}اعلم ان الحكم في ذلك ان من اجاز من الورثة اكثر من الثلث من الوصية فذلك داخل عليه في حصته ومن لم يجز فالثلث جائز عليه علي كل حال\ArStar{}\OvR{مثال}\OvS{}\OvR{ذلك} امرأة ماتت وتركت زوجها وابنها وامها واوصت لرجل بخمسي مالها ولاخر بربع مالها فاجاز الابن الوصيتين جميعا واجازت الام النصف لهما ولم يجز الزوج شيئا من ذلك الا الثلث \OvR{فقياس}\OvS{}\OvR{ذلك} ان تقيم سهام \PgA{69}الفريضة فتاخذها من اثني عشر سهما للابن من ذلك سبعة اسهم وللزوج ثلثة اسهم وللام سهمان\ArStar{}وانت تعلم ان الزوج يجوز عليه الثلث فينبغي ان يكون في يده مثلا ما يخرج من حصته للوصايا وفي يده ثلثة للوصايا سهم وله سهمان\ArStar{}واما الابن الذي اجاز الوصيتان جميعا فينبغي ان يوخذ منه خمسا جميع ماله وربعه فيبقي في يده سبعة اسهم من عشرين سهما والذي له كله عشرون سهما\ArStar{}واما الام فينبغي ان يبقي في يدها مثل ما يخرج من يدها وهو واحد وجميع ما كان لها اثنان\ArStar{}فخذ مالا يكون لربعه ثلث ولسدسه نصف ويكون ما يبقي يتقسم بين عشرين فذلك مايتان واربعون\ArStar{}للام من ذلك السدس وهو اربعون الوصية من ذلك عشرون ولها عشرون\ArStar{}وللزوج من ذلك الربع ستون الوصية من ذلك عشرون وله اربعون\ArStar{}ويبقي ماية واربعون للابن الوصية من ذلك خمساه وربعه وهو واحد وتسعون ويبقي تسعة واربعون فجميع الوصية ماية واحد وثلثون بين الرجلين الموصي لهما لصاحب الخمس من ذلك ثمانية اجزاء من ثلثة عشر جزءا ولصاحب الربع خمسة اجزاء من ثلثة عشر جزءا فان اردت تصحيح سهام الرجلين الموصي \PgA{70}لهما فاضرب سهام الفريضة في ثلثة عشر يصح من ثلثة الاف وماية وعشرين\ArStar{}

\OvR{فان}\OvS{}\OvR{اجاز} الابن الخمسين لصاحب الخمسين ولم يجز للاخر شيئا واجازت الام الربع لصاحب الربع ولم يجز للاخر شيئا ولم يجز الزوج لهما الا الثلث فاعلم ان الثلث للرجلين جائز علي جميع الورثة يضرب فيه صاحب الخمسين بثمانية اجزاء من ثلثة عشر جزءا وصاحب الربع بخمسة اجزاء من ثلثة عشر فاقم الفريضة علي ما ذكرت لك فيكون اثني عشر للزوج الربع وللام السدس وللابن ما بقي \OvR{وقياسه} انك تعلم ان الزوج يخرج من يده ثلث حصته علي كل حال فينبغي ان يكون في يده ثلثة اسهم وان الام يخرج من يدها الثلث لكل واحد بقدر حصته وهي قد اجازت لصاحب الربع من حاصه حصتها فصل ما بين الربع وحصته من نصيبها وهي تسعة عشر جزءا من ماية وستة وخمسين من جميع نصيبها فينبغي ان يكون نصيبها ماية وستة وخمسين فحصته من الثلث من نصيبها عشرون سهما والذي اجازت له ربع حصتها وهو تسعة وثلثون وتوخذ ثلث ما في يدها لهما وتسعة عشر سهما للذي اجازت له حاصة ثم الابن قد اجاز لصاحب الخمسين \PgA{71}فصل ما بين خمسي نصيبه وبين ما نصيبه من الثلث وهو ثمانية وثلثون من ماية وخمسة وتسعين من نصيب الابن بعد اخراج الثلث لهما لان الذي له من حاصة الثلث ثمانية اجزاء من ثلثة عشرة من الثلث وهو اربعون والذي اجاز له من خمسي نصيبه ثمانية وثلثون فذلك ثمانية وسبعون فيوخذ منه خمسة وستون ثلث ماله لهما والذي اجاز له حاصة ثمانية وثلثون فان اردت تصحيح سهام الفريضة صححتها فكانت من مايتي الف وتسعة عشر الفا وثلثماية وعشرين\ArStar{}

\OvR{وفي}\OvS{}\OvR{وجه}\OvS{}\OvR{اخر}\OvS{}\OvR{من}\OvS{}\OvR{الوصايا} رجل مات وترك اربعة بنين وامرأة واوصي لرجل بمثل نصيب احد البنين الا مثل نصيب المرأة فاقم سهام الفريضة وهي اثنان وثلثون سهما للمرأة الثمن اربعة ولكل ابن سبعة فانت تعلم ان الذي اوصي له به ثلثة اسباع نصيب ابن فزد علي الفريضة ثلثة اسباع نصيب ابن وهو ثلثة وهي الوصية فيكون ذلك خمسة وثلثين للموصي له ثلثة اسهم من خمسة وثلثين سهما فيبقي اثنان وثلثون بين الورثة علي سهامهم\ArStar{}

\OvR{فان}\OvS{}\OvR{ترك} ابنين وبنتا واوصي لرجل بمثل نصيب ابن ثالث لو كان فالوجه في ذلك ان تنظر الي ابن لو كان \PgA{72}البنون ثلثة كم كانت تكون سهامهم فتخذ ذلك سبعة فخذ فريضة يكون لخمسها سبع ولسبعها خمس وذلك خمسة وثلثون فزد عليه سبعيها وهو عشرة فيكون ذلك خمسة واربعين للموصي له من ذلك عشرة ولكل ابن اربعة عشر وللبنت سبعة\ArStar{}

\OvR{فان}\OvS{}\OvR{ترك} أمّا وثلثة بنين وبنتا واوصي لرجل بمثل نصيب احد بنيه الا مثل نصيب بنت اخري لو كانت فاقم سهام الفريضة واجعلها شيئا ينقسم بين هولاء الورثة وبينهم لو كانت معهم ابنة اخري فتخذها ثلثماية وستة وثلثين فنصيب ابنة لو كانت خمسة وثلثون ونصيب ابن ثمانون سهما وبينهما خمسة واربعون وهي الوصية فزدها علي ثلثماية وستة وثلثين فيكون ذلك ثلثماية وأحدا وثمانين فذلك سهام المال\ArStar{}

\OvR{فان}\OvS{}\OvR{ترك} ثلثة بنين واوصي لرجل بمثل نصيب احد البنين الا مثل نصيب ابنة لو كانت وبثلث ما بقي من الثلث \OvR{فقياس}\OvS{}\OvR{ذلك} ان تقيم سهام الفريضة علي شيء ينقسم بين هولاء الورثة وبينهم لو كانت معهم ابنة اخري فيكون ذلك واحدا وعشرين فلو كانت معهم بنت اخري لكان لها ثلثة ونصيب ابن سبعة فقد اوصي له باربعة اسباع \PgA{73}نصيب ابن وثلث ما بقي من الثلث فخذ ثلثا فاطرح منه اربعة اسباع نصيب ابن فيبقي ثلث مال الا اربعة اسباع نصيب ابن ثم الق ثلث ما بقي من الثلث وهو تسع مال الا سبع نصيب وثلث سبع نصيب فيبقي تسع مال الا سبعي نصيب وثلثي سبع نصيب فزد ذلك علي ثلثي المال فيكون ثمانية اتساع مال الا سبعي نصيب وثلثي سبع نصيب وذلك ثمانية اجزاء من واحد وعشرين جزءا من نصيب تعدل ثلثة انصبا فاجبر ذلك فيكون ثمانية اتساع مال تعدل ثلثة انصبا وثمانية اجزاء من احد وعشرين جزءا من نصيب فتمّم مالك وهو ان تزيد علي الثمانية الاتساع مثل ثمنها وعلي الانصبا مثل ثمنها فيكون معك مال يعدل ثلثة انصبا وخمسة واربعين جزءا من ستة وخمسين جزءا من نصيب والنصيب ستة وخمسون والمال مايتان وثلثة عشر سهما والوصية الاولي اثنان وثلثون سهما والثانية ثلثة عشر وبقي ماية وثمانية وستون لكل ابن ستة وخمسون سهما\ArStar{}

\OvR{وفي}\OvS{}\OvR{وجه}\OvS{}\OvR{اخر}\OvS{}\OvR{من}\OvS{}\OvR{الوصايا}\ArStar{}امرأة ماتت وتركت ابنتيها وامها وزوجها واوصت لرجل بمثل نصيب الام ولاخر بتسع جميع المال \OvR{فقياس}\OvS{}\OvR{ذلك} ان تقيم سهام الفريضة فتكون \PgA{74}ثلثة عشر سهما للام من ذلك سهمان وانت تعلم ان الوصية سهمان وتسع جميع المال فيبقي منه ثمانية اتساع المال الا سهمين بين الورثة فتمّم مالك وتمامه ان تجعل الثمانية الاتساع الا سهمين ثلثة عشر سهما فتزيد علي ذلك سهمين فيكون خمسة عشر سهما يعدل ثمانية اتساع مال ثم تزيد علي ذلك ثمنه وعلي خمسة عشر ثمنها وهو سهم وسبعة اثمان سهم لصاحب التسع من ذلك التسع وهو سهم وسبعة اثمان سهم وللاخر الموصي له بمثل نصيب الام سهمان فيبقي ثلثة عشر سهما بين الورثة علي سهامهم وتصح من ماية وخمسة وثلثين سهما\ArStar{}

\OvR{فان}\OvS{}\OvR{اوصت} بمثل نصيب الزوج وبثمن المال وعشره فاقم سهام الفريضة فتكون ثلثة عشر سهما ثم زد عليها مثل نصيب الزوج وهو ثلثة فيكون ستة عشر وذلك ما بقي من المال بعد الثمن والعشر وهو تسعة اجزاء من اربعين سهما والذي يبقي من المال بعد الثمن والعشر احد وثلثون جزءا من اربعين جزءا من مال وهو يعدل ستة عشر سهما فكمل مالك وهو ان تزيد عليه تسعة اجزاء من احد وثلثين جزءا فاضرب ستة عشر في احد وثلثين منها فيكون ذلك اربعماية وستة وتسعين فزد عليها تسعة اجزاء من \PgA{75}احد وثلثين منها وهي ماية واربعة واربعون جزءا فيكون ذلك ستماية واربعين فالق ثمنها وعشرها ماية واربعة واربعين ومثل نصيب الزوج وهو ثلثة وتسعون فيبقي اربعماية وثلثة للزوج من ذلك ثلثة وتسعون وللام اثنان وستون ولكل بنت ماية واربعة وعشرون\ArStar{}

\OvR{فان}\OvS{}\OvR{كانت} الفريضة علي حالها واوصت لرجل بمثل نصيب الزوج الا تسع وعشر ما يبقي من المال بعد النصيب \OvR{فقياس}\OvS{}\OvR{ذلك} ان تقيم سهام الفريضة فتخذها من ثلثة عشر سهما والوصية من جميع المال ثلثة اسهم فيبقي مال الا ثلثة اسهم ثم استثني تسع وعشر ما يبقي من المال فهو تسع مال وعشره الا تسع ثلثة اسهم وعشرها وذلك تسعة عشر جزءا من ثلثين جزءا من سهم فيكون ذلك مالا وتسعا وعشرا الا ثلثة اسهم وتسعة عشر جزءا من ثلثين من سهم يعدل ثلثة عشر سهما فاجبر مالك بثلثة اسهم وتسعة عشر جزءا من ثلثين جزءا من سهم فزد علي الثلثة عشر مثلها فيكون مالا وتسعا وعشرا يعدل ستة عشر سهما وتسعة عشر جزءا من ثلثين جزءا من سهم فرد ذلك الي مال واحد وهو ان تنقص من ذلك تسعة عشر جزءا من ماية وتسعة اجزاء فيبقي مال يعدل ثلثة عشر سهما وثمانين \PgA{76}جزءا من ماية وتسعة اجزاء من سهم فتجعل السهم ماية وتسعة اجزاء وتضرب الثلثة عشر في ماية وتسعة اجزاء وتزيد علي ذلك ثمانين جزءا فيكون الفا واربعماية وسبعة وتسعين ونصيب الزوج ثلثماية وسبعة وعشرون\ArStar{}

\OvR{فان}\OvS{}\OvR{ترك} اختين وامرأة واوصي لرجل بمثل نصيب اخت الا ثمن ما يبقي من المال بعد الوصية \OvR{فقياس}\OvS{}\OvR{ذلك} ان تقيم الفريضة من اثني عشر سهما لكل اخت ثلث ما يبقي من المال بعد الوصية فهذا مال الا وصية فانت تعلم ان ثمن ما يبقي مع الوصية يعدل نصيب اخت فثمن ما يبقي هو ثمن مال الا ثمن وصية فثمن مال الا ثمن وصية مع وصية يعدل نصيب اخت وذلك ثمن مال وسبعة اثمان وصية فالمال كله يعدل ثلثة اثمان مال وثلث وصايا وخمسة اثمان وصية فاطرح من المال ثلثة اثمانه فيبقي خمسة اثمان المال تعدل ثلثة وصايا وخمسة اثمان وصية فالمال كله يعدل خمس وصايا واربعة اخماس وصية فالمال تسعة وعشرون والوصية خمسة والنصيب ثمانية\ArStar{}

\OvR{وفي}\OvS{}\OvR{وجه}\OvS{}\OvR{اخر}\OvS{}\OvR{من}\OvS{}\OvR{الوصايا} رجل مات وترك اربعة بنين واوصي لرجل بمثل نصيب احد بنيه ولاخر بربع ما يبقي من الثلث فاعلم ان الوصية انما هي من ثلث \PgA{77}المال في هذا النوع \OvR{وقياسه} ان تاخذ ثلث مال فتلقي منه النصيب فيبقي ثلث مال الا نصيبا ثم تنقص منه ربع ما يبقي من الثلث وهو ربع ثلث الا ربع نصيب فيبقي ربع مال الا ثلثة ارباع نصيب فزد عليه ثلثي المال فيكون احد عشر جزءا من اثني عشر جزءا من مال الا ثلثة ارباع نصيب يعدل اربعة انصبا فاجبر ذلك بثلثة ارباع نصيب وزدها علي الاربعة الانصبا فيكون معك احد عشر جزءا من اثني عشر من مال يعدل اربعة انصبا وثلثة ارباع نصيب فكمل مالك وهو ان تزيد علي الاربعة الانصبا والثلثة الارباع جزءا من احد عشر فيكون ذلك خمسة انصبا وجزؤين من احد عشر من نصيب يعدل مالا فاجعل النصيب احد عشر والمال سبعة وخمسين والثلث تسعة عشر ترفع ذلك النصيب احد عشر فيبقي منه ثمانية للموصي له بالربع اثنان ويبقي ستة مردودة علي الثُلثين وهما ثمانية وثلثون فيكون اربعة واربعين بين اربعة بنين لكل ابن احد عشر سهما\ArStar{}

\OvR{فان}\OvS{}\OvR{ترك} اربعة بنين واوصي لرجل بمثل نصيب ابن الا خمس ما يبقي من الثلث بعد النصيب \OvR{فالوصية} من الثلث فخذ ثلثا واطرح منه نصيبا فيبقي ثلث الا نصيبا \PgA{78}ثم اردد اليه ما استثني وهو خمس الثلث الا خمس نصيب فيكون ثلثا وخمس ثلث وذلك خمسان الا نصيبا وخمس نصيب ثم زد ذلك علي ثلثي المال فيكون مالا وخمس ثلث مال الا نصيبا وخمس نصيب يعدل اربعة انصبا فاجبر المال بنصيب وخمس نصيب وزده علي الاربعة الانصبا فيكون مالا وخمس ثلث مال يعدل خمسة انصبا وخمس نصيب فاردد ذلك الي مال واحد وهو ان تنقص مما معك نصف ثمنه وهو جزؤ من ستة عشر فيصير معك مال يعدل اربعة انصبا وسبعة اثمان نصيب فاجعل المال تسعة وثلثين والمال ثلثة عشر والنصيب ثمانية فيبقي من الثلث خمسة خمسها واحد فزد عليه الواحد الذي استثناه من الوصية فتبقي الوصية سبعة ويبقي من الثلث ستة فزد عليها ثلثي المال وهو ستة وعشرون سهما فيكون اثنين وثلثين علي اربعة بنين لكل ابن ثمانية\ArStar{}

\OvR{فان}\OvS{}\OvR{ترك} ثلثة بنين وبنتا واوصي لرجل من سبعي ماله بمثل نصيب ابنته ولاخر بخمس وسدس ما يبقي من السبعين \OvR{فالوصية} في هذا الوجه من سبعي المال فخذ سبعي المال فاطرح منه نصيب ابنة فيبقي سبعا مال الا \PgA{79}نصيب ابنة فاطرح منه الوصية الاخري وهي خمسه وسدسه فيبقي سبع واربعة اجزاء من خمسة عشر جزءا من سبع الا تسعة عشر جزءا من ثلثين جزءا من نصيب فزد علي ذلك خمسة اسباع المال الباقية فيكون ستة اسباع مال واربعة اجزاء من خمسة عشر من سبع المال الا تسعة عشر جزءا من ثلثين جزءا من نصيب يعدل سبعة انصبا فاجبرها بتسعة عشر جزءا وزدها علي السبعة الانصبا فيكون ستة اسباع مال واربعة اجزاء من خمسة عشر جزءا من سبع مال يعدل سبعة انصبا وتسعة عشر جزءا من ثلثين جزءا من نصيب فكمّل مالك وهو ان تزيد علي كل ما معك احد عشر جزءا من اربعة وتسعين جزءا فيكون معك مال يعدل ثمانية انصبا وتسعة وتسعين جزءا من ماية وثمانية وثمانين جزءا من نصيب فاجعل المال كله الفا وستماية وثلثة والنصيب ماية وثمانية وثمانين ثم خذ سبعي المال وهو اربعماية وثمانية وخمسون فاطرح منه النصيب وهو ماية وثمانية وثمانون ويبقي مايتان وسبعون فاطرح خمس ذلك وسدسه تسعة وتسعين سهما فيبقي ماية وأحد وسبعون سهما فزد عليه خمسة اسباع المال وهو الف وماية وخمسة واربعون فيكون الفا وثلثماية وستة عشر سهما \PgA{80}بين سبعة اسهم لكل سهم ماية وثمانية وثمانون سهما وهو نصيب البنت وللابن ضعف ذلك\ArStar{}

\OvR{فان}\OvS{}\OvR{كانت}\OvS{}\OvR{الفريضة} علي حالها واوصي من خمسي ماله بمثل نصيب البنت ولاخر بربع وخمس ما يبقي من الخمسين بعد النصيب \OvR{فقياس}\OvS{}\OvR{ذلك} ان الوصية من الخمسين فتاخذ خمسي مال فتلقي منه النصيب فيبقي خمسا مال الا نصيبا ثم تلقي منه ربع وخمس ما يبقي وهو تسعة اجزاء من عشرين جزءا من الخمسين الا مثل ذلك من النصيب فيبقي خمس وعشر الخمس الا احد عشر جزءا من عشرين جزءا من نصيب فزد عليه ثلثة اخماس المال فيكون ذلك اربعة اخماس وعشر خمس مال الا احد عشر جزءا من عشرين جزءا من نصيب يعدل سبعة انصبا فاجبر ذلك باحد عشر جزءا من عشرين جزءا من نصيب وزدها علي السبعة فيكون ذلك يعدل سبعة انصبا واحد عشر جزءا من عشرين جزءا من نصيب فتمّم مالك وهو ان تزيد علي كل ما معك تسعة اجزاء من احد واربعين جزءا فيكون معك مال يعدل تسعة انصبا وسبعة عشر جزءا من اثنين وثمانين جزءا من نصيب فاجعل النصيب اثنين وثمانين جزءا فيكون السهام سبعماية \PgA{81}وخمسة وخمسين والخمسان من ذلك ثلثماية واثنان ثم ارفع النصيب من ذلك وهو اثنان وثمانون فيبقي مايتان وعشرون ثم ارفع من ذلك الربع والخمس تسعة وتسعين سهما فتبقي ماية وأحد وعشرون فزد عليها ثلثة اخماس المال وهو اربعماية وثلثة وخمسون فيكون خمسماية واربعة وسبعين بين سبعة اسهم لكل سهم اثنان وثمانون وهو نصيب البنت وللابن ضعف ذلك\ArStar{}

\OvR{فان}\OvS{}\OvR{كانت}\OvS{}\OvR{الفريضة} علي حالها واوصي لرجل بمثل نصيب الابن الا ربع وخمس ما يبقي من الخمسين بعد النصيب فالوصية من الخمسين ترفع من ذلك نصيبين لان للابن سهمين فيبقي خمسا مال الا نصيبين وزد ما استثنا عليه وهو ربع الخمسين وخمسها الا تسعة اعشار نصيب فيكون خمسي مال وتسعة اعشار الخمس الا نصيبين وتسعة اعشار نصيب فزد علي ذلك ثلثة اخماس المال فيكون مالا وتسعة اعشار خمس مال الا نصيبين وتسعة اعشار نصيب يعدل سبعة انصبا فاجبر ذلك بنصيبين وتسعة اعشار نصيب وزدها علي الانصبا فيكون معك مال وتسعة اعشار خمس مال يعدل تسعة انصبا وتسعة اعشار نصيب فاردد ذلك الي مال واحد وهو ان تنقص مما معك \PgA{82}تسعة اجزاء من تسعة وخمسين جزءا فيبقي مال يعدل ثمانية انصبا وثلثة وعشرين جزءا من تسعة وخمسين جزءا من نصيب فالنصيب تسعة وخمسون جزءا وتكون سهام الفريضة اربعماية وخمسة وتسعين سهما والخمسان من ذلك ماية وثمانية وتسعون سهما فارفع من ذلك النصيبين ماية وثمانية عشر سهما يبقي ثمانون سهما ترفع منه المستثني وهو ربع الثمانين وخمسها ستة وثلثون سهما فيبقي للموصي له اثنان وثمانون سهما ترفعها من سهام الفريضة وهي اربعماية وخمسة وتسعون سهما فيبقي اربعماية وثلثة عشر سهما بين سبعة انصبا لكل بنت تسعة وخمسون وللابن مثل ذلك\ArStar{}

\OvR{فان}\OvS{}\OvR{ترك} ابنين وابنتين واوصي لرجل بمثل نصيب بنت الا خمس ما يبقي من الثلث بعد النصيب ولاخر بمثل نصيب بنت اخري الا ثلث ما يبقي من الثلث بعد ذلك كله واوصي لرجل اخر بنصف سدس جميع المال \OvR{فان}\OvS{}\OvR{هذه} الوصايا كلها من الثلث فتاخذ ثلث مال فتلقي منه نصيب بنت فيبقي ثلث مال الا نصيبا ثم تزيد علي ذلك ما استثني وهو خمس الثلث الا خمس نصيب فيكون ذلك ثلثا وخمس ثلث الا نصيبا \PgA{83}وخمس نصيب ثم تلقي من ذلك نصيب بنت اخري فيبقي ثلث وخمس ثلث الا نصيبين وخمس نصيب ثم تزيد علي ذلك ما استثني فيكون ثلثا وثلثة اخماس ثلث الا نصيبين واربعة عشر جزءا من خمسة عشر جزءا من نصيب ثم تلقي من ذلك نصف سدس جميع المال فيبقي سبعة وعشرون جزءا من ستين من مال الا ما ينقص من الانصبا فزد علي ذلك ثلثي المال واجبره بما نقص من الانصبا وزدها علي الانصبا فيكون معك مال وسبعة اجزاء من ستين جزءا من مال يعدل ثمانية انصبا واربعة عشر جزءا من خمسة عشر جزءا من نصيب فاردد ذلك الي مال واحد وهو ان تنقص مما معك سبعة اجزاء من سبعة وستين منه فيكون النصيب مايتين وواحدا ويصير المال كله الفا وستماية وثمانية\ArStar{}

\OvR{فان}\OvS{}\OvR{كانت} الفريضة علي حالها واوصي بمثل نصيب بنت وبخمس ما يبقي من الثلث بعد النصيب وبمثل نصيب بنت اخري وبثلث ما يبقي من الربع بعد نصيب واحد \OvR{فقياس}\OvS{}\OvR{ذلك} ان الوصيتين من الربع ومن الثلث فتاخذ ثلث مال فتلقي منه نصيبا فيبقي ثلث مال الا نصيبا ثم تلقي خمس ما يبقي وهو خمس ثلث الا خمس نصيب فيبقي اربعة اخماس ثلث الا اربعة اخماس نصيب ثم \PgA{84}تاخذ ايضا ربع مال فتلقي منه نصيبا فيبقي معك ربع مال غير نصيب ثم تلقي ثلث ما يبقي من الربع فيبقي ثلثا ربع الا ثلثي نصيب فتزيد ذلك علي ما يبقي من الثلث فيكون ذلك ستة وعشرين جزءا من ستين جزءا من مال غير نصيب وثمانية وعشرين جزءا من ستين جزءا من نصيب ثم زد علي ذلك ما بقي من المال بعد اخذك منه الثلث والربع وهو ربع وسدس فيكون ذلك سبعة عشر جزءا من عشرين جزءا من مال يعدل سبعة انصبا وسبعة اجزاء من خمسة عشر جزءا من نصيب فتمّم مالك وهو ان تزيد علي ما معك من الانصبا ثلثة اجزاء من سبعة عشر جزءا فيكون معك مال يعدل ثمانية انصبا وماية وعشرين جزءا من ماية وثلثة وخمسين جزءا من نصيب فاجعل النصيب ماية وثلثة وخمسين فيكون المال الفا وثلثماية واربعة واربعين والوصية من الثلث بعد النصيب تسعة وخمسون والوصية من الربع بعد النصيب احد وستون\ArStar{}

\OvR{فان}\OvS{}\OvR{ترك} ستة بنين واوصي لرجل بمثل نصيب ابن وبخمس ما يبقي من الربع ولرجل اخر بمثل نصيب ابن اخر الا ربع ما يبقي من الثلث بعد الوصيتين الاوليين \PgA{85}والنصيب الاخر فان \OvR{قياسه} ان تلقي من ربع مال نصيبا فيبقي ربع غير نصيب ثم تلقي خمس ما يبقي من الربع وهو نصف عشر المال الا خمس نصيب ثم ترجع الي الثلث فتلقي منه نصف عشر المال واربعة اخماس نصيب ونصيبا اخر فيبقي ثلث الا نصف عشر المال والا نصيبا واربعة اخماس نصيب فزد علي ذلك ربع ما يبقي وهو الذي استثناه فاجعل الثلث ثمانين فاذا رفعت نصف عشر المال بقي منه ثمانية وستون الا نصيبا واربعة اخماس نصيب فزد علي ذلك ربعه وهو سبعة عشر سهما الا ربع ما تنقص من الانصبا فيكون ذلك خمسة وثمانين الا نصيبين وربع نصيب فزد ذلك علي ثلثي المال وهو ماية وستون فيكون معك مال وسدس ثمن مال الا نصيبين وربعا يعدل ستة انصبا فاجبر ذلك بما نقص منه وزده علي الانصبا فيكون مالا وسدس ثمن مال يعدل ثمانية انصبا وربع نصيب فاردد ذلك الي مال واحد وهو ان تنقص من الانصبا جزءا من تسعة واربعين جزءا من جميعها فيكون مال يعدل ثمانية انصبا واربعة اجزاء من تسعة واربعين جزءا من نصيب فاجعل النصيب تسعة واربعين فيكون المال ثلثماية وستة وتسعين والنصيب \PgA{86}تسعة واربعون والوصية من الربع عشرة والمستثني من النصيب الثاني ستة فافهم ذلك\ArStar{}

\ArHead{h12}{On the legacy with a dirhem}{Legacies}{\OvR{باب}\OvS{}\OvR{الوصية}\OvS{}\OvR{بالدرهم}}
رجل مات وترك اربعة بنين واوصي لرجل بمثل نصيب احدهم وبربع ما بقي من الثلث وبدرهم \OvR{فقياس}\OvS{}\OvR{ذلك} ان تاخذ ثلث مال فتلقي منه نصيبا فيبقي ثلث الا نصيبا ثم تلقي ربع ما يبقي معك وهو ربع ثلث الا ربع نصيب وتلقي ايضا درهما فيبقي معك ثلثة ارباع ثلث مال وهو ربع المال الا ثلثة ارباع نصيب والا درهما فتزيد ذلك علي ثلثي المال فيكون معك احد عشر جزءا من اثني عشر من مال الا ثلثة ارباع نصيب والا درهما يعدل اربعة انصبا فاجبر ذلك بثلثة ارباع نصيب وبدرهم فيكون احد عشر جزءا من اثني عشر من مال يعدل اربعة انصبا وثلثة ارباع نصيب ودرهما فكمّل مالك وهو ان تزيد علي الانصبا والدرهم جزءا من احد عشر جزءا منها فيكون معك مال يعدل خمسة انصبا وجزؤين من احد عشر جزءا من نصيب \PgA{87}ودرهما وجزءا من احد عشر من درهم\ArStar{}فان اردت ان تخرج الدرهم صحيحا فلا تكمل مالك فلكن اطرح من الاحد عشر واحدا بالدرهم واقسم العشرة الباقية علي اربعة انصبا وهي اربعة وثلثة ارباع نصيب فيكون القسم اثنين وجزءا من تسعة عشر اجزاء من درهم فاجعل المال اثني عشر والنصيب سهمين وجزؤين من تسعة عشر جزءا وان اردت ان تخرج النصيب صحيحا فتمّم مالك واجبره فيكون الدرهم احد عشر من المال\ArStar{}

\OvR{فان}\OvS{}\OvR{ترك} خمسة بنين واوصي لرجل بمثل نصيب احدهم وبثلث ما يبقي من الثلث وبدرهم وبربع ما يبقي بعد ذلك من الثلث وبدرهم \OvR{فخذ} ثلثا فالق منه نصيبا فيبقي ثلث الا نصيبا ثم الق ما يبقي معك وهو ثلث الثلث الا ثلث نصيب ثم الق مما يبقي درهما فيبقي معك ثلثا الثلث الا ثلثي نصيب والا درهما ثم الق مما معك ربعه وهو سهم من ستة اسهم من الثلث الا سدس نصيب والا ربع درهم ثم الق درهما اخر يبقي معك نصف الثلث الا نصف نصيب والا درهما وثلثة ارباع درهم فزد علي ذلك ثلثي المال فيكون خمسة اسداس مال الا نصف نصيب والا درهما وثلثة ارباع درهم يعدل \PgA{88}خمسة انصبا فاجبر ذلك بنصف نصيب وبدرهم وثلثة ارباع درهم وزدها علي الانصبا فيكون معك خمسة اسداس مال تعدل خمسة انصبا ونصف نصيب ودرهما وثلثة ارباع درهم فكمل مالك وهو ان تزيد علي الانصبا والدرهم والثلثة الارباع مثل خمسها فيكون معك مال يعدل ستة انصبا وثلثة اخماس نصيب ودرهمين وعشر درهم فاجعل النصيب عشرة والدرهم عشرة فيكون المال سبعة وثمانين سهما\ArStar{}وان اردت ان تخرج الدرهم درهما صحيحا فخذ الثلث فاطرح منه نصيبا فيكون ثلثا الا نصيبا واجعل الثلث سبعة ونصفا ثم الق ثلث ما معك وهو ثلث الثلث فيبقي معك ثلثا الثلث الا ثلثي نصيب وهو خمسة دراهم الا ثلثي نصيب فالق واحدا بالدرهم فيبقي معك اربعة دراهم الا ثلثي نصيب ثم الق ربع ما معك وهو سهم الا سدس نصيب والق سهما بالدرهم فيبقي معك سهمان الا نصف نصيب فزد ذلك علي ثلثي المال وهو خمسة عشر فيكون سبعة عشر الا نصف نصيب يعدل خمسة انصبا فاجبر ذلك بنصف نصيب وزده علي الخمسة فيكون سبعة عشر سهما يعدل خمسة انصبا ونصفا فاقسم سبعة ]عشر[ علي خمسة انصبا ونصف نصيب \PgA{89}فما بلغ فهو القسم وهو النصيب وهو ثلثة وجزء من احد عشر من درهم والثلث سبعة ونصف\ArStar{}

\OvR{فان}\OvS{}\OvR{ترك} اربعة بنين واوصي لرجل بمثل نصيب احد بنيه الا ربع ما يبقي من الثلث بعد النصيب وبدرهم ولاخر بثلث ما يبقي من الثلث وبدرهم فان الوصية من الثلث \OvR{فخذ} ثلث مال فالق منه نصيبا فيبقي ثلث الا نصيبا ثم زد علي ما معك ربعه فيكون ثلثا وربع ثلث الا نصيبا وربع نصيب والق درهما فيبقي ثلث وربع ثلث الا درهما والا نصيبا وربع نصيب ثم الق ثلث ما يبقي معك من الوصية الثانية فيبقي معك من الثلث خمسة اسهم من ستة اسهم من ثلث مال الا ثلثي درهم والا خمسة اسداس نصيب ثم الق درهما اخر فيبقي معك خمسة اسهم من ثمانية عشر سهما من مال الا درهما وثلثي درهم والا خمسة اسداس نصيب فزد علي ذلك ثلثي المال فيكون معك سبعة عشر سهما من ثمانية عشر سهما من مال الا درهما وثلثي درهم والا خمسة اسداس نصيب يعدل اربعة انصبا فاجبر ذلك بما نقص وزد مثله علي الانصبا فيكون سبعة عشر سهما من ثمانية عشر من مال يعدل اربعة انصبا وخمسة اسداس نصيب \PgA{90}ودرهما وثلثي درهم فكمل مالك وهو ان تزيد علي الاربعة الانصبا والخمسة الاسداس والدرهم وثلثي الدرهم جزءا من سبعة عشر جزءا من نصيب ودرهما وثلثة عشر جزءا من سبعة عشر جزءا من درهم فاجعل النصيب سبعة عشر سهما والدرهم سبعة عشر فيكون المال ماية وسبعة عشر وان اردت ان تخرج الدرهم صحيحا فاعمل به كما وصفت لك ان شاء الله تعالي\ArStar{}

\OvR{فان}\OvS{}\OvR{ترك} ثلثة بنين وابنتين واوصي لرجل بمثل نصيب بنت وبدرهم ولاخر بخمس ما بقي من الربع وبدرهم ولاخر بربع ما بقي من الثلث بعد ذلك كله وبدرهم ولاخر بثمن جميع المال فاجاز ذلك الورثة \OvR{فقياسه} علي ان تخرج الدراهم صحاحا وهو في هذا الوجه احسن وهو ان تاخذ ربع مال وتسميه ]فاجعله[ ستة والمال اربعة وعشرين فالق من الربع نصيبا فيبقي ستة غير نصيب ثم الق درهما فيبقي خمسة غير نصيب فالق خمس ما يبقي فيبقي اربعة غير اربعة اخماس نصيب ثم الق درهما اخر فيبقي معك ثلثة غير اربعة اخماس نصيب فقد علمت ان الوصية من الربع ثلثة واربعة اخماس نصيب ثم ارجع الي الثلث وهو ثمانية فالق منه ثلثة \PgA{91}واربعة اخماس نصيب فيبقي خمسة غير اربعة اخماس نصيب فتلق ربع ذلك ايضا للوصية ودرهما فيبقي معك سهمان وثلثة ارباع سهم الا ثلثة اخماس نصيب ثم الق ثمن المال وهو ثلثة فيبقي عليك بعد الثلث ربع سهم وثلثة اخماس نصيب فارجع الي الثلثين وهما ستة عشر فالق من ذلك ربع واحد وثلثة اخماس نصيب فيبقي من المال خمسة عشر سهما وثلثة ارباع سهم غير ثلثة اخماس نصيب ]يعدل ثمانية انصبا[ فاجبر ذلك بثلثة اخماس نصيب وزدها علي الانصبا وهي ثمانية فيكون خمسة عشر سهما وثلثة ارباع سهم يعدل ثمانية انصبا وثلثة اخماس نصيب فاقسم ذلك عليه فما بلغ فهو القسم وهو النصيب والمال اربعة وعشرون ويكون لكل بنت سهم وماية وثلثة واربعون جزءا من ماية واثنين وسبعين جزءا من سهم\ArStar{}فان اردت ان تخرج السهام صحيحة فخذ ربع مال فالق منه نصيبا فيبقي ربع مال الا نصيبا ثم الق منه درهما ثم الق خمس ما بقي من الربع وهو خمس ربع مال الا خمس نصيب والا خمس درهم والق درهما ثانيا فيبقي اربعة اخماس الربع الا اربعة اخماس نصيب والا درهما واربعة اخماس درهم فالوصية من الربع اثني عشر \PgA{92}سهما من مايتين واربعين سهما من مال واربعة اخماس نصيب ودرهم واربعة اخماس درهم فخذ الثلث وهو ثمانون فالق منه اثني عشر واربعة اخماس نصيب ودرهما واربعة اخماس درهم ثم الق ربع ما بقي معك ودرهما فيبقي معك من الثلث احد وخمسون الا ثلثة اخماس نصيب والا درهمين وسبعة اجزاء من عشرين جزءا من درهم ثم الق من ذلك ثمن المال وهو ثلثون فيبقي احد وعشرون الا ثلثة اخماس نصيب والا درهمين وسبعة اجزاء من عشرين جزءا من درهم وثلثا المال يعدل ثمانية انصبا فاجبر ذلك بما نقص وزده علي الثمانية الانصبا فيكون معك ماية واحد وثمانون سهما من مايتين واربعين سهما من مال يعدل ثمانية انصبا وثلثة اخماس نصيب ودرهمين وسبعة اجزاء من عشرين جزءا من درهم وكمّل مالك وذلك ان تزيد علي ما معك تسعة وخمسين من ماية وواحد وثمانين فيكون النصيب ثلثماية واثنين وستين والدرهم ثلثماية واثنين وستين والمال خمسة الاف ومايتين وستة وخمسين والوصايا من الربع الف ومايتان واربعة ومن الثلث اربعماية وتسعة وتسعون والثمن ستماية وسبعة وخمسون\ArStar{}

\ArHead{h13}{On completement}{Legacies}{\PgA{93}\OvR{باب}\OvS{}\OvR{التكمّلة}}
\OvR{امرأة}\OvS{}\OvR{ماتت} وتركت ثماني بنات وامها وزوجها واوصت لرجل بتكمّلة خمس المال بنصيب بنت ولاخر بتكملة ربع المال بنصيب الام \OvR{فقياس}\OvS{}\OvR{ذلك} ان تقيم سهام الفريضة فيكون ثلثة عشر سهما فتاخذ مالا فتلقي منه خمسه الا سهما نصيب بنت وهي الوصية الاولي ثم تلقي منه ايضا ربعه الا سهمين نصيب الام وهي الوصية الثانية فيبقي احد عشر جزءا من عشرين جزءا من مال وثلثة اسهم يعدل ثلثة عشر سهما فالق من الثلثة عشر السهم ثلثة اسهم بثلثة اسهم فيبقي معك احد عشر جزءا من عشرين من مال يعدل عشرة اسهم فكمل مالك وهو ان تزيد علي العشرة الاسهم تسعة اجزاء من احد عشر جزءا منها فيكون معك مال يعدل ثمانية عشر سهما وجزؤين من احد عشر جزءا من سهم فاجعل السهم احد عشر فيكون المال مايتين والسهم احد عشر والوصية الاولي تسعة وعشرون والثانية ثمانية وعشرون\ArStar{}

\OvR{فان}\OvS{}\OvR{كانت}\OvS{}\OvR{الفريضة}\OvS{}\OvR{علي}\OvS{}\OvR{حالها} واوصت لرجل بتكملة الثلث بنصيب الزوج ولاخر بتكمّلة الربع بنصيب الام \PgA{94}ولاخر بتكملة الخمس بنصيب ابنة فاجاز ذلك الورثة \OvR{فاقم} الفريضة فتخذها من ثلثة عشر ثم خذ مالا فالق منه ثلثه الا ثلثة اسهم نصيب الزوج ثم الق ربعه الا سهمين نصيب الام ثم الق خمسه الا سهما نصيب البنت فيبقي المال ثلثة عشر جزءا من ستين جزءا وستة اسهم يعدل ثلثة عشر سهما فالق الستة من ثلثة عشر سهما فيبقي ثلثة عشر جزءا من ستين جزءا من مال يعدل سبعة اسهم فكمّل مالك وهو ان تضرب السبعة الاسهم في اربعة وثمانية اجزاء من ثلثة عشر فيكون معك مال يعدل اثنين وثلثين سهما واربعة اجزاء من ثلثة عشر فيكون المال اربعماية وعشرين\ArStar{}

\OvR{فان}\OvS{}\OvR{كانت}\OvS{}\OvR{الفريضة} علي حالها واوصت لرجل بتكملة ربع المال بنصيب الام ولاخر بتكملة خمس ما يبقي من المال بعد الوصية الاولي بنصيب بنت \OvR{فاقم} سهام الفريضة فتخذها من ثلثة عشر ثم خذ مالا فالق منه ربعه الا سهمين ثم الق خمس ما بقي معك من المال الا سهما ثم انظر ما بقي من المال بعد السهام فتجد ذلك ثلثة اخماس مال وسهمين وثلثة اخماس سهم يعدل ثلثة عشر سهما فالق سهمين وثلثة اخماس سهم من ثلثة \PgA{95}عشر سهما فيبقي عشرة اسهم وخمسا سهم يعدل ثلثة اخماس مال فتمّم مالك وهو ان تزيد علي ما معك من السهام ثلثيها فيكون معك مال يعدل سبعة عشر سهما وثلث سهم فاجعل السهم ثلثة فيكون المال اثنين وخمسين والسهم ثلثة والوصية الاولي سبعة والثانية ستة\ArStar{}

\OvR{فان}\OvS{}\OvR{كانت}\OvS{}\OvR{الفريضة} علي حالها واوصت لرجل بتكملة خمس المال بنصيب الام ولاخر بسدس ما يبقي من المال \OvR{فالسهام} ثلثة عشر فخذ مالا فالق منه خمسه الا سهمين ثم الق سدس ما بقي معك فيبقي ثلثا مال وسهم وثلثا سهم يعدل ثلثة عشر سهما فالق سهما وثلثي سهم من ثلثة عشر سهما فيبقي ثلثا مال يعدل احد عشر سهما وثلثا فتمّم مالك وهو ان تزيد علي السهام نصفها فيكون معك مال يعدل سبعة عشر سهما فاجعل المال خمسة وثمانين والسهم خمسة والوصية الاولي سبعة والثانية ثلثة عشر وبقي خمسة وستون سهما للورثة\ArStar{}

\OvR{فان}\OvS{}\OvR{كانت}\OvS{}\OvR{الفريضة}\OvS{}\OvR{علي}\OvS{}\OvR{حالها} واوصت لرجل بتكملة ثلث المال بنصيب الام الا تكملة ربع ما يبقي من المال بعد التكملة بنصيب بنت فالسهام ثلثة عشر سهما \OvR{فخذ} مالا \PgA{96}فاطرح منه ثلثه الا سهمين وزد علي ما بقي معك ربعه الا سهما فيكون معك خمسة اسداس مال وسهم ونصف سهم يعدل ثلثة عشر سهما فالق من الثلثة عشر السهم سهما ونصف سهم فيبقي أحد عشر سهما ونصف يعدل خمسة اسداس مال فكمل مالك وهو ان تزيد علي السهام خمسها فيكون مالا يعدل ثلثة عشر سهما واربعة اخماس فاجعل السهم خمسة فيكون المال تسعة وستين والوصية اربعة اسهم\ArStar{}

\OvR{رجل}\OvS{}\OvR{مات} وترك ابنا وخمس بنات واوصي لرجل بتكملة الخمس والسدس بنصيب الابن الا ربع ما يبقي من الثلث بعد التكملة \OvR{فخذ} ثلث مال فالق خمس المال وسدسه ]منه[ الا سهمين فيبقي معك سهمان الا اربعة اجزاء من ماية وعشرين جزءا من مال ثم زد عليه الاستثناء وهو نصف سهم الا جزءا فيبقي معك سهمان ونصف الا خمسة اجزاء من ماية وعشرين جزءا من مال فزد عليه ثلثي المال فيكون خمسة وسبعين جزءا من ماية وعشرين جزءا من مال وسهمين ونصفا يعدل سبعة اسهم فالق سهمين ونصفا من سبعة فيبقي معك خمسة وسبعون من ماية وعشرين يعدل اربعة اسهم ونصفا \PgA{97}فتمم مالك وهو ان تزيد علي السَهام ثلثة اخماسها فيكون مالا يعدل سبعة اسهم وخمس سهم فالسهم الواحد خمسة فيكون المال ستة وثلثين والنصيب خمسة والوصية واحدة\ArStar{}

\OvR{فان}\OvS{}\OvR{ترك} امه وامرأته واربع اخوات واوصي لرجل بتكملة النصف بنصيب امرأته واخته الا سبعي ما يبقي من الثلث بعد التكملة \OvR{فقياس}\OvS{}\OvR{ذلك} انك اذا طرحت النصف من الثلث بقي عليك سدس وذلك ما استثني وهو نصيب المرأة والاخت وهو خمسة اسهم فالذي يبقي من الثلث خمسة اسهم الا سدس المال والسبعان اللذان استثناهما سبعا خمسة اسهم الا سبعي سدس مال فيكون معك ستة اسهم وثلثة اسباع سهم الا سدس مال وسبعي سدس مال فتزيد علي ذلك ثلثي المال فيكون معك تسعة عشر جزءا من اثنين واربعين جزءا من مال وستة اسهم وثلثة اسباع سهم يعدل ثلثة عشر سهما فالق منها هذه السهام فيبقي تسعة عشر جزءا يعدل ستة اسهم واربعة اسباع سهم فتمّم مالك وهو ان تزيد عليه ضعفه واربعة اجزاء من تسعة عشر جزءا فيكون معك مال يعدل اربعة عشر سهما وسبعين جزءا من ماية وثلثة وثلثين جزءا من \PgA{98}سهم فاجعل السهم ماية وثلثة وثلثين فيكون سهام الفريضة الفا وتسعماية واثنين وثلثين سهما والسهم الواحد يعدل ماية وثلثة وثلثين والتكملة ثلثماية وواحد والاستثناء من الثلث يكون ثمانية وتسعين فتبقي الوصية مايتان وثلثة ويبقي للورثة الف وسبعماية وتسعة وعشرون\ArStar{}

\ArHead{h14}{Computation of returns}{Returns}{\OvR{حساب}\OvS{}\OvR{الدور}}
\ArRun{h15}{On marriage in illness}{Returns}\OvR{باب}\OvS{}\OvR{منه}\OvS{}\OvR{في}\OvS{}\OvR{التزويج}\OvS{}\OvR{في}\OvS{}\OvR{المرض}\ArStar{}رجل تزوج امرأة في مرض موته علي ماية درهم ولا مال له غيرها ومهر مثلها عشرة دراهم ثم ماتت الامرأة واوصت بثلث مالها ثم مات الزوج \OvR{فقياسه} ان ترفع من الماية ما يصح لها من المهر وهو عشرة دراهم ويبقي تسعون درهما لها منه وصية فتجعل وصيتها شيئا من ذلك فيبقي تسعون درهما غير شيء فصار في يدها عشرة دراهم وشيء واوصت بثلث مالها وهو ثلثة دراهم وثلث درهم وثلث شيء فيبقي ستة دراهم وثلثان وثلثا شيء فيرجع الي الزوج من ذلك ميراثه النصف وهو ثلثة دراهم وثلث درهم وثلث شيء فيصير في ايدي ورثة الزوج ثلثة وتسعون درهما وثلث درهم الا ثلثي شي وهو مثلا وصية المرأة وهو شيء \PgA{99}لان المرأة يجوز لها بالوصية ثلث جميع ما ترك الزوج فمثلا وصيتها شيئان فاجبر الثلثة والتسعين والثلث بثلثي شيء وزده علي الشيئين فيكون ثلثة وتسعين درهما وثلثا يعدل شيئين وثلثي شيء فالشيء الواحد من ذلك هو ثلثة اثمانه وهو يعدل ثلثة اثمان الثلثة والتسعين والثلث وهو خمسة وثلثون درهما\ArStar{}

\OvR{فان}\OvS{}\OvR{كانت} المسئلة علي حالها وعلي مرأة دين عشرة دراهم واوصت بثلث مالها \OvR{فقياس} ذلك ان تعطي المرأة عشرة دراهم مهرها ويبقي تسعون لها منه وصية فتجعل وصيتها شيئا فيبقي تسعون الا شيئا ويصير في يد المرأة عشرة دراهم وشيء فنقص من ذلك دينها عشر دراهم فيبقي لها شيء واوصت من ذلك بثلثه وهو ثلث شيء فيبقي ثلثا شيء يرجع الي الزوج من ذلك بالميراث نصفه وهو ثلث شيء فصار في ايدي ورثة الزوج تسعون درهما الا ثلثي شيء وذلك مثلا الوصية التي هي الشيء وذلك شيئان فاجبر التسعين بثلثي شيء وزده علي الشيئين فيكون تسعين درهما يعدل شيئين وثلثي شيء فالشيء من ذلك ثلثة اثمانه وهو ثلثة وثلثون درهما وثلثة ارباع درهم وهي الوصية\ArStar{}

\PgA{100}\OvR{فان}\OvS{}\OvR{كان} تزوجها علي ماية درهم ومهر مثلها عشرة دراهم واوصي لرجل بثلث ماله \OvR{فقياس}\OvS{}\OvR{ذلك} ان تعطي المرأة مهرها وهو عشرة دراهم فيبقي تسعون درهما ثم تعطي من ذلك وصيتها شيئا ثم تعطي الموصي له بالثلث ايضا شيئا لان الثلث بينهما نصفان لا تاخذ المرأة شيئا الا اخذ صاحب الثلث مثله فتعطي صاحب الثلث ايضا شيئا ثم يرجع الي ورثة الزوج ميراثه من المرأة خمسة دراهم ونصف شيء فيبقي في ايدي ورثة الزوج خمسة وتسعون الا شيئا ونصفا وذلك يعدل اربعة اشياء فاجبر ذلك بشيء ونصف شيء فيبقي خمسة وتسعون يعدل خمسة اشياء ونصفا فاجعلها انصافا فيكون احد عشر نصفا والدراهم انصافا فتكون ماية وتسعين نصفا يعدل احد عشر شيئا فالشيء الواحد يعدل سبعة عشر درهما وثلثة اجزاء من احد عشر من درهم فهي الوصية\ArStar{}

\OvR{فان}\OvS{}\OvR{تزوجها} علي ماية درهم ومهر مثلها عشرة دراهم ثم ماتت قبل الزوج وتركت عشرة دراهم واوصت بثلث مالها ثم مات الزوج وترك ماية وعشرين درهما واوصي لرجل بثلث ماله \OvR{فقياسه} ان تعطي المرأة مهرها عشرة دراهم فيبقي في ايدي ورثة الزوج ماية درهم وعشرة \PgA{101}دراهم من ذلك وصية المرأة شيء فيبقي ماية درهم وعشرة دراهم غير شيء ويصير في ايدي ورثة المرأة عشرون درهما وشيء واوصت من ذلك بثلثه وهو ستة دراهم وثلثان وثلث شيء ويرجع الي ورثة الزوج من ذلك بالميراث نصف ما بقي وهو ستة دراهم وثلثان وثلث شيء فيصير في ايدي ورثة الزوج ماية وستة عشر درهما وثلثان غير ثلث شيء واوصي من ذلك بثلثه وهو شيء فيبقي ماية درهم وستة عشر درهما وثلثان غير شيء وثلثي شيء يعدل مثلي الوصيتين وذلك اربعة اشياء فاجبر ذلك فيكون ماية وستة عشر درهما وثلثي درهم يعدل خمسة اشياء وثلثي شيء فالشيء الواحد يعدل عشرين درهما وعشرة اجزاء من سبعة عشر جزءا من درهم وهي الوصية فاعلم ذلك\ArStar{}

\ArHead{h16}{On emancipation in illness}{Returns}{\OvR{باب}\OvS{}\OvR{العتق}\OvS{}\OvR{في}\OvS{}\OvR{المرض}}
\OvR{اذا}\OvS{}\OvR{اعتق} الرجل عبدين له في مرضه وترك السيد ابنا وابنة ثم مات احد العبدين وترك مالا اكثر من قيمته وترك ابنة \OvR{فاجعل} ثلثي قيمته وما سعي فيه العبد الاخر وميراث السيد منه بين الابن والبنت للذكر مثل حظ \PgA{102}الانثيين اذا كان العبد مات قبل السيد فان كان العبد مات بعد السيد جعلت ثلثي قيمته وما سعي فيه العبد الاخر بين الابن والبنت للذكر مثل حظ الانثيين وما بقي من بعد ذلك ]من تركة العبد[ فهو للذكر دون الانثي لان النصف من ميراث العبد لابنة العبد والنصف بالولا لابن السيد وليس للابنة شيء\ArStar{}وكذلك لو اعتق رجل عبدا له في مرض موته ولا مال له غيره ثم مات العبد قبل السيد\ArStar{}

\OvR{فان}\OvS{}\OvR{اعتق} الرجل عبدا في مرضه ولا مال له غيره فان العبد يسعي في ثلثي قيمته\ArStar{}فان كان السيد قد تعجل منه ثلثي قيمته فاستهلكها السيد ثم مات السيد فان العبد يسعي في ثلثي ما بقي\ArStar{}فان كان قد استوفي منه قيمته كلها فاستهلكها فلا سبيل علي العبد لانه قد ادّي جميع قيمته\ArStar{}

\OvR{فان}\OvS{}\OvR{اعتق} عبدا له في مرض موته قيمته ثلث ماية درهم ولا مال له غيره ثم مات العبد وترك ثلثماية درهم وترك بنتا \OvR{فقياسه} ان تجعل وصية العبد شيئا ويسعي فيما بقي من قيمته وهو ثلثماية غير شيء فصار في يد المولي السعاية وهي ثلثماية غير شيء ثم مات العبد وترك \PgA{103}شيئا وترك بنتا لها من ذلك النصف وهو نصف شيء وللمولي مثل ذلك فصار في ايدي ورثة المولي ثلثماية غير نصف شيء وهو مثلا الوصية التي هي الشيء وذلك شيئان فتجبر الثلثماية بنصف شيء وتزيد ذلك علي الشيئين فيكون ثلثماية يعدل شيئين ونصفا فالشيء من ذلك خمساه وهو ماية وعشرون وهي الوصية والسعاية ماية وثمانون\ArStar{}

\OvR{فان}\OvS{}\OvR{كان} اعتقه في مرضه وقيمته ثلثماية درهم فمات وترك اربعماية درهم وعليه دين عشرة دراهم وترك ابنتين واوصي لرجل بثلث ماله وعلي السيد دين عشرون درهما \OvR{فقياس}\OvS{}\OvR{ذلك} ان تجعل وصية العبد من ذلك شيئا وسعايته ما بقي من قيمته وهو ثلثماية غير شيء فمات العبد وترك اربعماية درهم فيودّي من ذلك السعاية الي المولي ]سعايته[ وهي ثلثماية غير شيء فيبقي في ايدي ورثة العبد ماية درهم وشيء فتقضي من ذلك الدين وهو عشرة دراهم ويبقي تسعون درهما وشيء واوصي من ذلك بثلثه وهو ثلثون درهما وثلث شيء ويبقي بعد ذلك لورثته ستون درهما وثلثا شيء للابنتين من ذلك الثلثان اربعون درهما واربعة اتساع شيء وللمولي \PgA{104}عشرون درهما وتسعا شيء فيصير في ايدي ورثة المولي ثلثماية وعشرون غير سبعة اتساع شيء يقضي من ذلك دين المولي عشرون درهما فيبقي ثلثماية غير سبعة اتساع شيء وذلك مثلا ما كان للعبد من الوصية التي هي شيء وذلك شيئان فتجبر الثلثماية بسبعة اتساع شيء تزيد ذلك علي الشيئين فيبقي ثلثماية يعدل شيئين وسبعة اتساع شيء الشيء من ذلك تسعة اجزاء من خمسة وعشرين فيكون ذلك ماية وثمانية وذلك ما كان للعبد\ArStar{}

\OvR{فان}\OvS{}\OvR{اعتق} عبدين له في مرضه ولا مال له غيرهما وقيمة كل واحد منهما ثلثماية درهم فتعجل المولي من احدهما ثلثي قيمته فاستهلكها ثم مات السيد فماله ثلث قيمة الذي تعجل منه فمال السيد جميع قيمة الذي لم يتعجل منه وثلث قيمة الذي تعجل منه وهو ماية درهم وذلك اربع ماية درهم وثلث ذلك بينهما نصفان وهو ماية درهم وثلثة وثلثون درهما وثلث درهم لكل واحد منهما ستة وستون درهما وثلثا درهم فيسعي الذي تعجل منه ثلثي قيمته في ثلثة وثلثين درهما وثلث لان له من الماية ستة وستين درهما وثلثي درهم وصية ويسعي فيما \PgA{105}بقي من الماية ويسعي الاخر في مايتين وثلثة وثلثين درهما وثلث\ArStar{}

\OvR{فان}\OvS{}\OvR{اعتق} عبدين له في مرضه قيمة احدهما ثلثماية درهم وقيمة الاخر خمسماية درهم فمات الذي قيمته ثلثماية درهم وترك بنتا وترك السيد ابنا وترك العبد اربعماية درهم في كم يسعي كل واحد منهما \OvR{فقياسه} ان تجعل وصية العبد الذي قيمته ثلثماية درهم شيئا وسعايته ثلثماية غير شيء وتجعل وصية العبد الذي قيمته خمسماية درهم شيئا وثلثي شيء وسعايته خمسماية درهم غير شيء وثلثي شيء لان قيمته مثل قيمة الاول ومثل ثلثيها فاذا كان لذلك شيء كان لهذا مثله ومثل ثلثيه فمات الذي قيمته ثلثماية درهم وترك اربعماية درهم تودي من ذلك السعاية ثلثماية غير شيء فيبقي في ايدي ورثته ماية درهم وشيء النصف من ذلك لابنته وهو خمسون درهما ونصف شيء وما بقي لورثة السيد وهو خمسون درهما ونصف شيء مضاف الي ثلثماية غير شيء فيكون ثلثماية وخمسين غير نصف شيء وياخذون من الاخر سعايته وهو خمسماية درهم غير شيء وثلثي شيء فيصير في ايديهم ثماني ماية \PgA{106}وخمسون درهما غير شيئين وسدس شيء وهو مثلا الوصيتين جميعا اللتين هما شيئان وثلثا شيء فاجبر ذلك فيكون ثماني ماية وخمسين درهما يعدل سبعة اشياء ونصفا فقابل به فيكون الشيء الواحد يعدل ماية وثلثة عشر درهما وثلث درهم وذلك وصية العبد الذي قيمته ثلثماية درهم ووصية العبد الاخر مثل ذلك ومثل ثلثيه وذلك ماية وثمانية وثمانون درهما وثمانية اتساع درهم وسعايته ثلثماية وأحد عشر درهما وتسع درهم\ArStar{}

\OvR{فان}\OvS{}\OvR{اعتق} عبدين له في مرضه قيمة كل واحد منهما ثلثماية درهم ثم مات احدهما وترك خمسماية درهم وترك بنتا وترك السيد ابنا \OvR{فقياسه} ان تجعل وصية كل واحد منهما شيئا وسعايته ثلثماية غير شيء وتجعل تركة الميت منهما خمسماية درهم وسعايته ثلثماية غير شيء فيبقي ما ترك مايتان وشيء فيرجع الي مولاه بالميراث ماية درهم ونصف شيء فيصير في ايدي ورثة مولاه اربعماية درهم غير نصف شيء وياخذون من العبد الاخر سعايته ثلثماية درهم غير شيء فيصير في ايديهم سبعماية درهم ونصف شيء فذلك مثلا وصيتهما التي هي الشيئان وذلك اربعة اشياء فاجبر ذلك بشيء \PgA{107}ونصف شيء فيصير سبعماية درهم يعدل خمسة اشياء ونصف شيء فقابل به فيصير الشيء الواحد ماية وسبعة وعشرين درهما وثلثة اجزاء من احد عشر من درهم\ArStar{}

\OvR{فان}\OvS{}\OvR{اعتق}\OvS{}\OvR{عبدا} له في مرضه قيمته ثلثماية درهم وقد تعجل المولي منه مايتي درهم فاستهلكها ثم مات العبد قبل موت السيد وترك بنتا وترك ثلثماية درهم \OvR{فقياسه} ان تجعل تركة العبد الثلثماية والمايتين اللتين استهلكهما المولي فذلك خمسماية درهم فتعزل منها السعاية وهي ثلثماية غير شيء لان وصيته شيء فيبقي مايتا درهم وشيء للابنة من ذلك النصف ماية درهم ونصف شيء ويرجع الي ورثة السيد النصف بالميراث وهو ماية درهم ونصف شيء في ايديهم من الثلثماية والدرهم غير شيء ماية درهم غير شيء لان المايتين مستهلكتان فيبقي في ايديهم بعد المايتين المستهلكين مايتا درهم غير نصف شيء وذلك يعدل وصية العبد مرتين فنصفها ماية غير ربع شيء يعدل وصية العبد وهي شيء فتجبر ذلك بربع شيء فيكون ماية درهم يعدل شيئا وربع شيء فالشيء من ذلك اربعة اخماس وهو ثمانون درهما وهي الوصية والسعاية مايتان وعشرون درهما فتجمع تركة العبد وهي \PgA{108}ثلثماية ومايتان استهلكها المولي وذلك خمسماية درهم فيعطي المولي السعاية وهي مايتان وعشرون درهما ويبقي مايتان وثمانون للابنة النصف من ذلك ماية واربعون درهما فتلقيه من تركة العبد وهي ثلثماية فيبقي في ايدي الورثة ماية وستون درهما وذلك مثلا وصية العبد التي هي شيء\ArStar{}

\OvR{فان}\OvS{}\OvR{اعتق} عبدا له في مرضه قيمته ثلثماية درهم وقد تعجل المولي منه خمسماية درهم ثم مات العبد قبل موت المولي وترك الف درهم وترك ابنة وعلي المولي دين مايتا درهم \OvR{فقياسه} ان تجعل تركة العبد الف درهم فالخمسماية التي استهلكها المولي السعاية من ذلك ثلثماية غير شيء فيبقي الف ومايتان وشيء والنصف من ذلك لابنة العبد وهو ستماية درهم ونصف شيء فتلقيه من تركة العبد وهي الف درهم فيبقي اربعماية درهم غير نصف شيء تقضي من ذلك دين المولي وهو مايتا درهم فيبقي مايتا درهم غير نصف شيء يعدل مثلي الوصية التي هي الشيء وذلك شيئان فاجبر ذلك بنصف شيء فيكون مايتي درهم يعدل شيئين ونصفا فقابل به فالشيء يعدل ثمانين درهما وهي الوصية فتجمع تركة \PgA{109}العبد وما تعجل منه المولي وذلك الف وخمسماية درهم فترفع من ذلك السعاية وهي مايتان وعشرون درهما فيبقي الف ومايتان وثمانون درهما للابنة النصف ستماية واربعون درهما فتلقيه من تركة العبد وهي الف درهم فيبقي ثلثماية وستون درهما فتقضي من ذلك دين المولي مايتا درهم ويبقي في ايدي الورثة ماية وستون درهما وذلك مثلا الوصية\ArStar{}

\OvR{فان}\OvS{}\OvR{اعتق} عبدا له في مرضه قيمته خمسماية درهم فتعجل منه ستماية درهم فاستهلكها وعلي المولي دين ثلثماية درهم ثم مات العبد وترك امه ومولاه وترك الفا وسبعماية وخمسين درهما وعلي العبد دين مايتا درهم \OvR{فقياسه} ان تجعل تركة العبد الفا وسبعماية وخمسين درهما والذي تعجل المولي وهو ستماية درهم فذلك الفان وثلثماية وخمسون درهما فتعزل منه الدين مايتي درهم وتعزل منه السعاية خمسماية درهم غير شيء والوصية شيء فيبقي الف وستماية وخمسون درهما وشيء للام من ذلك الثلث خمسماية وخمسون وثلث شيء فتلقيه هو والدين الذي هو مايتا درهم من تركة العبد الموجودة وهي الف وسبعماية وخمسون فيبقي الف درهم \PgA{110}غير ثلث شيء ثم تقضي من ذلك دين المولي وهو ثلثماية درهم فيبقي سبعماية درهم غير ثلث شيء وهو مثلا وصية العبد وهي شيء فنصف ذلك ثلثماية وخمسون غير سدس شيء يعدل شيئا فاجبر ذلك بسدس شيء فيكون ثلثماية وخمسين يعدل شيئا وسدس شيء فيكون الشيء ستة اسباع الثلثماية والخمسين وهو ثلثماية درهم وذلك الوصية فتجمع تركة العبد وما استهلك المولي وهو الفان وثلثماية وخمسون درهما فتعزل من ذلك الدين مايتي درهم ثم تعزل السعاية وهي قيمة الرقبة غير الوصية مايتا درهم فيبقي الف وتسعماية درهم وخمسون درهما للام من ذلك الثلث ستماية درهم وخمسون درهما فالقه والق الدين وهو مايتا درهم من تركة العبد الموجودة وهي الف وسبعماية وخمسون درهما فيبقي تسعماية درهم تقضي منها دين المولي ثلثماية ويبقي ستماية درهم وذلك مثلا الوصية\ArStar{}

\OvR{فان}\OvS{}\OvR{اعتق}\OvS{}\OvR{عبدا} له في مرضه قيمته ثلثماية درهم ثم مات العبد وترك بنتا وترك ثلثماية درهم ثم ماتت البنت وتركت زوجا وتركت ثلثماية درهم ثم مات السيد \OvR{فقياسه} ان تجعل تركة العبد ثلثماية درهم وتجعل \PgA{111}السعاية ثلثماية غير شيء فيبقي شيء للبنت نصفه وللسيد نصفه فتضيف حصّة البنت وهي نصف شيء الي تركتها وهي ثلثماية فيكون ثلثماية درهم ونصف شيء للزوج من ذلك النصف ويرجع الي السيد النصف وهو ماية وخمسون وربع شيء فصار جميع ما في يد السيد اربعماية وخمسين غير ربع شيء فذلك مثلا الوصية فنصف ذلك مثل الوصية وهو مايتان وخمسة وعشرون درهما غير ثمن شيء يعدل شيئا فاجبر ذلك بثمن شيء وزده علي الشيء فيكون مايتين وخمسة وعشرين درهما يعدل شيئا وثمن شيء فقابل بذلك فالشيء الواحد ثمانية اتساع مايتين وخمسة وعشرين وذلك مايتا درهم\ArStar{}

\OvR{فان}\OvS{}\OvR{اعتق}\OvS{}\OvR{عبدا}\OvS{}\OvR{له}\OvS{}\OvR{في}\OvS{}\OvR{مرضه} قيمته ثلثماية درهم فمات العبد وترك خمسماية درهم وترك بنتا واوصي بثلث ماله ثم ماتت البنت وتركت امها واوصت بثلث مالها وتركت ثلثماية درهم \OvR{فقياسه} ان ترفع من تركة العبد السعاية وهي ثلثماية درهم غير شيء فيبقي مايتا درهم وشيء وقد اوصي بثلث ماله وهو ستة وستون درهما وثلثان وثلث شيء ويرجع الي السيد بميراثه ستة \PgA{112}وستون درهما وثلثان وثلث شيء ولابنته مثل ذلك تضمّه الي ما تركت وهو ثلثماية درهم فيكون ثلثماية وستة وستون درهما وثلثي درهم وثلث شيء وقد اوصت بثلث مالها وهو ماية درهم واثنان وعشرون درهما وتسعا درهم وتسع شيء ويبقي مايتان واربعة واربعون واربعة اتساع درهم وتسعا شيء للام من ذلك الثلث واحد وثمانون درهما واربعة اتساع وثلث تسع درهم وثلثا تسع شيء ورجع ما بقي الي السيد وهو ماية واثنان وستون درهما وثمانية اتساع وثلثا تسع درهم وتسع شيء وثلث تسع شيء ميراثا له لانه حصته فحصل في ايدي ورثة السيد خمسماية وتسعة وعشرون درهما وسبعة عشر جزءا من سبعة وعشرين جزءا من درهم غير اربعة اتساع شيء وثلث تسع شيء وذلك مثلا الوصية التي هي شيء فنصف ذلك مايتان واربعة وستون درهما واثنان وعشرون جزءا من سبعة وعشرين جزءا من درهم غير سبعة اجزاء من سبعة وعشرين من شيء فاجبر ذلك بالسبعة الاجزاء وتزيد عليها الشيء فيكون ذلك مايتين واربعة وستين درهما واثنين وعشرين جزءا من سبعة وعشرين جزءا من درهم يعدل شيئا وسبعة اجزاء من \PgA{113}سبعة وعشرين جزءا من شيء فقابل به وتحطه الي شيء واحد وذلك ان تنقص منه سبعة اجزاء من اربعة وثلثين جزءا منه فيكون الشيء الواحد يعدل مايتي درهم وعشرة دراهم وخمسة اجزاء من سبعة عشر جزءا من درهم وهو الوصية\ArStar{}

\OvR{فان}\OvS{}\OvR{اعتق}\OvS{}\OvR{عبدا} له في مرضه قيمته ماية درهم ووهب لرجل جارية قيمتها خمسماية درهم وعقرها ماية درهم فوطئها الموهوب له\ArStar{}\OvR{فقول}\OvS{}\OvR{ابي}\OvS{}\OvR{حنيفة} ان العتق اولي فتبدا به \OvR{وقياسه} ان تجعل قيمة الجارية خمسماية درهم في قوله وقيمة العبد ماية درهم وتجعل وصية صاحب الجارية شيئا اخر فقد امضي عتق العبد وقيمته ماية درهم واوصي للموهوب له بشيء وزد العقر ماية درهم غير خمس شيء فصار في ايدي الورثة ستماية درهم غير شيء وخمس شيء وهو مثلا الماية الدرهم والشيء فنصف ذلك مثل وصيتهما وهو ثلثماية غير ثلثة اخماس شيء فاجبر الثلثماية بثلثة اخماس شيء وزد مثلها علي الشيء فيكون ذلك ثلثماية درهم يعدل شيئا وثلثة اخماس شيء وماية درهم فاطرح من الثلثماية ماية بماية فيبقي مايتا درهم يعدل شيئا وثلثة اخماس شيء \PgA{114}فقابل بذلك فتجد الشيء من ذلك خمسة اثمانه فتاخذ خمسة اثمان مايتين وهو ماية وخمسة وعشرون وهو الشيء وذلك وصية الذي اوصي له بالجارية\ArStar{}

\OvR{فان}\OvS{}\OvR{اعتق} عبدا له قيمته ماية درهم ووهب لرجل جارية قيمتها خمسماية درهم وعقرها ماية درهم فوطئها الموهوب له واوصي الواهب لرجل بثلث ماله \OvR{فقياسه}\OvS{}\OvR{في}\OvS{}\OvR{قول}\OvS{}\OvR{ابي}\OvS{}\OvR{حنيفة} انه لا يضرب صاحب الجارية باكثر من الثلث فيكون الثلث بينهما نصفين\ArStar{}\OvR{وقياسه} ان تجعل قيمة الجارية خمسماية درهم الوصية من ذلك شيء فصار في ايدي الورثة من ذلك خمسماية درهم غير شيء واحد والعقر ماية غير خمس شيء فصار في ايديهم ستماية غير شيء وخمس شيء واوصي لرجل بثلث ماله وهو مثل وصية صاحب الجارية وهو شيء فيبقي في ايدي الورثة ستماية غير شيئين وخمس شيء وذلك مثلا وصاياهم جميعا قيمة العبد والشيئين الموصي بهما فنصف ذلك يعدل وصاياهم وهو ثلثماية غير شيء وعشر شيء فاجبر ذلك بشيء وعشر شيء فيكون ثلثماية يعدل ثلثة اشياء وعشر شيء وماية درهم فاطرح ماية بماية فيبقي مايتان يعدل ثلثة اشياء وعشر شيء فقابل به فالشيء من ذلك \PgA{115}عشرة اجزاء من واحد وثلثين جزءا من درهم فالوصية من المايتين علي قدر ذلك وهي اربعة وستون درهما وستة عشر جزءا من واحد وثلثين جزءا من الدرهم\ArStar{}

\OvR{فان}\OvS{}\OvR{اعتق}\OvS{}\OvR{جارية} قيمتها ماية درهم ووهب لرجل جارية قيمتها خمسماية درهم فوطئها الموهوب له وعقرها ماية درهم واوصي الواهب لرجل بربع ماله \OvR{فقول} ابي حنيفة ان صاحب الجارية لا يضرب باكثر من الثلث وصاحب الربع يضرب بالربع\ArStar{}\OvR{وقياسه} ان قيمة الجارية خمسماية درهم والوصية من ذلك شيء فيبقي خمسماية درهم غير شيء واحد والعقر ماية درهم غير خمس شيء فصار في ايدي الورثة ستماية درهم غير شيء وخمس شيء ثم تعزل وصية صاحب الربع ثلثة ارباع شيء لان الثلث اذا كان شيئا فالربع ثلثة ارباعه فيبقي ستماية درهم غير شيء وثمانية وثلثين جزءا من اربعين جزءا من شيء وذلك مثلا الوصية فنصف ذلك يعدل وصاياهم وهي ثلثماية درهم غير تسعة وثلثين جزءا من اربعين جزءا من شيء فاجبر ذلك بهذه الاجزاء فيكون ثلثماية درهم يعدل ماية درهم وشيئين وتسعة وعشرين جزءا من اربعين جزءا من شيء فاطرح ماية بماية فيبقي مايتا \PgA{116}درهم يعدل شيئين وتسعة وعشرين جزءا من اربعين جزءا من شيء فقابل به فيكون الشيء يعدل ثلثة وسبعين درهما وثلثة واربعين جزءا من ماية وتسعة اجزاء من درهم\ArStar{}

\ArHead{h17}{On return of the dowry}{Returns}{\OvR{باب}\OvS{}\OvR{العقر}\OvS{}\OvR{في}\OvS{}\OvR{الدور}}
\OvR{رجل}\OvS{}\OvR{وهب}\OvS{}\OvR{لرجل}\OvS{}\OvR{جارية} في مرض موته ولا مال له غيرها ثم مات وقيمتها ثلثماية درهم وعقرها ماية درهم فوطئها الرجل الموهوب له \OvR{فقياسه} ان تجعل الوصية الموهوب له الجارية شيئا فتنقص من الهبة ثلثماية غير شيء ويرجع الي ورثة الواهب ثلث الانتقاص للعقر لان العقر ثلث القيمة وذلك ماية درهم غير ثلث شيء فصار في ايدي ورثة الواهب اربعماية غير شيء وثلث شيء وذلك مثلا الوصية التي هي شيء وذلك شيئان فاجبر الاربعماية بشيء وثلث شيء وزده علي الشيئين فيكون اربعماية يعدل ثلثة اشياء وثلث شيء فالشيء من ذلك ثلثة اعشاره وهو ماية وعشرون درهما وهي الوصية\ArStar{}

\OvR{فان}\OvS{}\OvR{قال} وهبها في مرضه وقيمتها ثلثماية وعقرها ماية فوطئها الواهب ثم مات \OvR{فقياسه} ان تجعل الوصية شيئا والمنتقص ثلثماية غير شيء فوطئها الواهب فلزمه العقر وهو ثلث الوصية لان العقر ثلث القيمة وهو ثلث شيء \PgA{117}فصار في ايدي ورثة الواهب ثلثماية غير شيء وثلث شيء وذلك مثلا الوصية التي هي شيء وهو شيئان فاجبر ذلك بشيء وثلث شيء وزده علي الشيئين فيكون ثلثماية يعدل ثلثة اشياء وثلث شيء فالشيء من ذلك ثلثة اعشاره وهو تسعون درهما وذلك الوصية\ArStar{}

\OvR{فان}\OvS{}\OvR{كانت} المسئلة علي حالها ووطئها الواهب والموهوب له \OvR{فقياسه} ان تجعل الوصية شيئا والمنتقص ثلثماية غير شيء ويلزم الواهب للموهوب له العقر بالوطيء ثلث شيء ويلزم الموهوب له ثلث الانتقاص وهو ماية غير ثلث شيء فصار في ايدي ورثة الواهب اربعماية غير شيء وثلثي شيء وذلك مثلا الوصية فاجبر الاربعماية بشيء وثلثي شيء وزدها علي الشيئين فيكون اربعماية يعدل ثلثة اشياء وثلثي شيء فالشيء من ذلك ثلثة اجزاء من احد عشر جزءا من اربعماية وهو ماية وتسعة وجزؤ من احد عشر من درهم وذلك الوصية والانتقاص ماية وتسعون وعشرة اجزاء من احد عشر جزءا من درهم\ArStar{}\OvR{وفي}\OvS{}\OvR{قول} ابي حنيفة تجعل الشيء وصية وما صار اليه بالعقر ايضا وصية\ArStar{}

\OvR{فان}\OvS{}\OvR{كانت} المسئلة علي حالها فوطئها الواهب واوصي \PgA{118}بثلث ماله فان قول ابي حنيفة الثلث بينهما نصفان \OvR{وقياسه} ان تجعل الوصية للموهوب له الجارية شيئا فيبقي ثلثماية غير شيء ثم ردّ العقر وهو ثلث شيء فيبقي معه ثلثماية غير شيء وثلث شيء فوصيته في قول ابي حنيفة شيء وثلث شيء وفي قول الاخر شيء ثم تعطي الموصي له بالثلث مثل وصية الاول وهو شيء وثلث شيء فيبقي في يده ثلثماية غير شيئين وثلثي شيء يعدل مثلي الوصيتين وهما شيئان وثلثا شيء فنصف ذلك يعدل الوصيتين وهو ماية وخمسون غير شيء وثلث شيء فاجبر ذلك بشيء وثلث شيء وزده علي الوصيتين فصار ماية وخمسين يعدل اربعة اشياء فالشيء من ذلك ربعه وهو سبعة وثلثون ونصفا\ArStar{}

\OvR{فان}\OvS{}\OvR{قال} وطئها الموهوب له ووطئها الواهب واوصي بثلث ماله\ArStar{}\OvR{فان}\OvS{}\OvR{القياس} في قول ابي حنيفة ان تجعل الوصية شيئا فيبقي ثلثماية غير شيء واخذ العقر ماية غير ثلث شيء فصار في يده اربعماية درهم غير شيء وثلث شيء وردّ العقر ثلث شيء واعطا الموصي له بالثلث مثل وصية الاول شيئا وثلث شيء فيبقي اربعماية درهم غير ثلثة اشياء يعدل مثلي الوصية وذلك \PgA{119}شيئان وثلثي شيء فاجبر ذلك بثلثة اشياء فيكون اربعماية يعدل ثمانية اشياء وثلث شيء فقابل بذلك فيكون الشيء الواحد يعدل ثمانية واربعين درهما\ArStar{}

\OvR{فان}\OvS{}\OvR{قال} رجل وهب لرجل جارية في مرضه قيمتها ثلثماية درهم وعقرها ماية درهم فوطئها الموهوب له ثم وهبها الموهوب له للواهب في مرضه ايضا فوطئها الواهب كم جاز منها وكم انتقص \OvR{فقياسه} ان تجعل قيمتها ثلثماية درهم والوصية من ذلك شيء فيبقي في ايدي ورثة الواهب ثلثماية غير شيء وصار في يد الموهوب له شيء واعطا الموهوب له الواهب بعض الشيء وبقي في يده شيء غير بعض شيء وردّ اليه ماية غير ثلث شيء واخذ العقر ثلث شيء غير ثلث بعض شيء فصار في يده شيء وثلثا شيء غير ماية درهم وغير بعض شيء وغير ثلث بعض الشيء وذلك مثلا بعض الشيء فنصفه مثل بعض الشيء وهو خمسة اسداس شيء غير خمسين درهما وغير ثلثي بعض شيء فاجبر ذلك بثلثي بعض الشيء وبخمسين درهما فيكون خمسة اسداس شيء تعدل بعض شيء وثلثي بعض شيء وخمسين درهما فاردد ذلك الي بعض شيء لتعرفه وهو ان تاخذ ثلثة اخماس \PgA{120}فيكون بعض الشيء وثلثين درهما يعدل نصف شيء فيكون نصف شيء غير ثلثين يعدل بعض الشيء الذي هو وصية الموهوب له للواهب فاعرف ذلك ثم ارجع الي ما بقي في يد الواهب وهو ثلثماية غير شيء وصار اليه بعض الشيء وهو نصف الشيء الا ثلثين درهما فيبقي في يده مايتان وسبعون غير نصف شيء واخذ العقر وهو ماية درهم غير ثلث شيء ورد العقر وهو ثلث ما بقي من الشيء بعد رفع بعض الشيء منه وهو سدس شيء وعشرة دراهم فحصل في يده ثلثماية وستون غير شيء وذلك مثلا الشيء والعقر الذي ردّ فنصف ذلك ماية وثمانون غير نصف شيء وهو مثل الشيء والعقر فاجبر ذلك بنصف شيء وزده علي الشيء والعقر فيكون ماية وثمانين درهما يعدل شيئا ونصف شيء والعقر الذي ردّ وهو سدس شيء وعشرة دراهم تسقط عشرة بعشرة فيبقي ماية وسبعون درهما يعدل شيئا وثلثي شيء فاردده لتعرف الشيء وهو ان تاخذ ثلثة اخماسه فيكون ماية واثنين يعدل الشيء الذي هو وصية الواهب للموهوب له واما وصية الموهوب له للواهب فهو نصف ذلك غير ثلثين درهما وهو احد وعشرون والله اعلم\ArStar{}

\ArHead{h18}{On surrender in illness}{Returns}{\PgA{121}\OvR{باب}\OvS{}\OvR{السلم}\OvS{}\OvR{في}\OvS{}\OvR{المرض}}
\OvR{اذا}\OvS{}\OvR{اسلم} رجل في مرضه ثلثين درهما في كرّ من طعام يساوي عشرة دراهم ثم مات في مرضه فانه يرد الكر ويرد علي ورثة الميت عشرة دراهم \OvR{قياسه} ان يرد الكر وقيمته عشرة دراهم فيكون قد حاباه بعشرين درهما فالوصية من المحاباة شيء ويصير في ايدي الورثة عشرون غير شيء وكر وكل ذلك ثلثون درهما غير شيء يعدل شيئين وهو مثلا الوصية فاجبر الثلثين بالشيء وزده علي الشيئين فيصير الثلثون يعدل ثلثة اشياء الشيء من ذلك ثلثه وهو عشرة دراهم وهو ما جاز من المحاباة\ArStar{}

\OvR{فان}\OvS{}\OvR{اسلم} الي رجل عشرين درهما وهو مريض في كر يساوي خمسين درهما ثم اقاله في مرضه ثم مات فانه يرد اربعة اتساع الكر وأحد عشر درهما وتسع درهم \OvR{وقياسه} انك قد علمت ان قيمة الكر مثل الذي اسلم اليه مرتين ونصفا فهو لا يرد من راس المال شيئا الا رد من الكر مثليه ومثل نصفه فتجعل الذي يرد من الكر بالشيء فشيئين فنصفا فزده علي ما بقي من العشرين وهو عشرون غير شيء فيصير في ايدي ورثة الميت عشرون \PgA{122}درهما وشيء ونصف شيء فمثل نصفها هو الوصية وهو عشرة دراهم وثلثة ارباع شيء وذلك ثلث المال وهو ستة عشر درهما وثلثا درهم فالق عشرة بعشرة فيبقي ستة دراهم وثلثان يعدل ثلثة ارباع شيء فكمّل الشيء وهو ان تزيد عليه ثلثه وزد علي الستة والثلثين ثلثها وهو درهمان وتسعا درهم فيكون ثمانية دراهم وثمانية اتساع درهم يعدل شيئا فانظر كم الثمانية الدراهم والثمانية الاتساع من راس المال وهو عشرون درهما فتجد ذلك اربعة اتساعها فرد من الكر اربعة اتساعه وترد خمسة اتساع العشرين فيكون قيمة اربعة اتساع الكر اثنين وعشرين درهما وتسعي درهم وخمسة اتساع العشرين احد عشر درهما وتسع درهم فيصير في ايدي الورثة ثلثة وثلثون درهما وثلث درهم وهو ثلثا الخمسين الدرهم\ArStar{}والله اعلم\ArStar{}

تمّ الكتاب بحمد الله ومنه وتوفيقه وتشديده\ArStar{}

\end{ArabicText}

\OpenWork{ro}{Rosen 1831}{ar,en}\Enter{en}{ar}\renewcommand{\OtherKey}{\Cur\FolMarks}\marks\FolMarks{1}\pagestyle{text}\thispagestyle{textfirst}
\LangTitle{ENGLISH TRANSLATION BY FREDERIC ROSEN}{The Algebra of Mohammed ben Musa}{edited and translated by Frederic Rosen, London 1831}{Rosen: the Algebra in English}
\ChHead{H1}{\PgE{v}Preface}{Preface}{Preface}
\textsc{In} the study of history, the attention of the observer is drawn by a peculiar charm towards those epochs, at which nations, after having secured their independence externally, strive to obtain an inward guarantee for their power, by acquiring eminence as great in science and in every art of peace as they have already attained in the field of war. Such an epoch was, in the history of the Arabs, that of the Caliphs \textsc{Al Mansur}, \textsc{Harun al Rashid}, and \textsc{Al Mamun}, the illustrious contemporaries of \textsc{Charlemagne}; to the glory of which era, in the volume now offered to the public, a new monument is endeavoured to be raised.

\textsc{Abu Abdallah Mohammed ben Musa}, of Khowarezm, who it appears, from his preface, wrote this Treatise at the command of the Caliph \textsc{Al Mamun}, was for a long time considered as the original inventor of Algebra. “\emph{Hæc ars olim a} \textsc{Mahomete, Mosis} \emph{Arabis filio, initium sumsit: etenim hujus rei locuples testis} \textsc{Leonardus} \PgE{vi}\textsc{Pisanus}.” Such are the words with which \textsc{Hieronymus Cardanus} commences his \emph{Ars Magna,} in which he frequently refers to the work here translated, in a manner to leave no doubt of its identity.

That he was not the inventor of the Art, is now well established; but that he was the first Mohammedan who wrote upon it, is to be found asserted in several Oriental writers. \textsc{Haji Khalfa}, in his bibliographical work, cites the initial words of the treatise now before us,\Note{I am indebted to the kindness of my friend Mr. \textsc{Gustav Fluegel} of Dresden, for a most interesting extract from this part of \textsc{Haji Khalfa’s} work. Complete manuscript copies of the \AR{كشف الظنون} are very scarce. The only two which I have hitherto had an opportunity of examining (the one bought in Egypt by Dr. \textsc{Ehrenberg}, and now deposited in the Royal Library at Berlin—the other among \textsc{Rich’s} collection in the British Museum) are only abridgments of the original compilation, in which the quotation of the initial words of each work is generally omitted. The prospect of an edition and Latin translation of the complete original work, to be published by Mr. \textsc{Fluegel}, under the auspices of the Oriental Translation Committee, must under such circumstances be most gratifying to all friends of Asiatic literature.} and \PgE{vii}states, in two distinct passages, that its author, \textsc{Mohammed ben Musa}, was the first Mussulman who had ever written on the solution of problems by the rules of completion and reduction. Two marginal notes in the Oxford manuscript—from which the text of the present edition is taken—and an anonymous Arabic writer, whose \emph{Bibliotheca Philosophorum} is frequently quoted by \textsc{Casiri},\Note{\AR{تاريخ الحكماء}, written in the twelfth century. \textsc{Casiri} \emph{Bibliotheca Arabica Escurialensis,} \textsc{t. i}. 426. 428.} likewise maintain that this production of \textsc{Mohammed ben Musa} was the first work written on the subject\Note{The first of these marginal notes stands at the top of the first page of the manuscript, and reads thus: \AR{هذا اول كتاب وضع في الجبر والمقابلة في الاسلام ولهذا ذكر فيه من كل فن طرفا ليفيد الاصول في الجبر والمقابلة} “This is the first book written on (the art of calculating by) completion and reduction by a Mohammedan: on this account the author has introduced into it rules of various kinds, in order to render useful the very rudiments of Algebra.” The other scholium stands farther on: it is the same to which I have referred in my notes to the Arabic text, p. 177.} by a Mohammedan.

\PgE{viii}From the manner in which our author, in his preface, speaks of the task he had undertaken, we cannot infer that he claimed to be the inventor. He says that the Caliph \textsc{Al Mamun} encouraged him to write a \emph{popular} work on Algebra: an expression which would seem to imply that other treatises were then already extant. From a formula for finding the circumference of the circle, which occurs in the work itself (Text p. 51, Transl. p. 72), I have, in a note, drawn the conclusion, that part of the information comprised in this volume was derived from an Indian source; a conjecture which is supported by the direct assertion of the author of the \emph{Bibliotheca Philosophorum} quoted by \textsc{Casiri} (\textsc{i}. 426, 428). That \textsc{Mohammed ben Musa} was conversant with Hindu science, is further evident from the fact\Note{Related by \textsc{Ebn al Adami} in the preface to his astronomical tables. \textsc{Casiri, i}. 427, 428. \textsc{Colebrooke}, Dissertation, \&c. p. lxiv. lxxii.} that he abridged, at \textsc{Al Mamun’s} request—but before the accession of that prince to the caliphat—the \emph{Sindhind,} or \PgE{ix}astronomical tables, translated by \textsc{Mohammed ben Ibrahim al Fazari} from the work of an Indian astronomer who visited the court of \textsc{Almansur} in the 156th year of the Hejira (A.D. 773).

The science as taught by \textsc{Mohammed ben Musa}, in the treatise now before us, does not extend beyond quadratic equations, including problems with an affected square. These he solves by the same rules which are followed by \textsc{Diophantus}\Note{See \textsc{Diophantus}, Introd. § \textsc{ii}. and Book iv. problems 32 and 33.}, and which are taught, though less comprehensively, by the Hindu mathematicians\Note{\emph{Lilavati,} p. 29, \emph{Vijaganita,} p. 347, of Mr. \textsc{Colebrooke’s} translation.}. That he should have borrowed from \textsc{Diophantus} is not at all probable; for it does not appear that the Arabs had any knowledge of \textsc{Diophantus’} work before the middle of the fourth century after the Hejira, when \textsc{Abu’lwafa Buzjani} rendered it into Arabic\Note{\textsc{Casiri} \emph{Bibl. Arab. Escur.} \textsc{i}. 433. \textsc{Colebrooke’s} Dissertation, \&c. p. lxxii.}. It \PgE{x}is far more probable that the Arabs received their first knowledge of Algebra from the Hindus, who furnished them with the decimal notation of numerals, and with various important points of mathematical and astronomical information.

But under whatever obligation our author may be to the Hindus, as to the subject matter of his performance, he seems to have been independent of them in the manner of digesting and treating it: at least the method which he follows in expounding his rules, as well as in showing their application, differs considerably from that of the Hindu mathematical writers. \textsc{Bhaskara} and \textsc{Brahmagupta} give dogmatical precepts, unsupported by argument, which, even by the metrical form in which they are expressed, seem to address themselves rather to the memory than to the reasoning faculty of the learner: \textsc{Mohammed} gives his rules in simple prose, and establishes their accuracy by geometrical illustrations. The Hindus give comparatively few examples, and are fond of investing the statement of their problems in \PgE{xi}rhetorical pomp: the Arab, on the contrary, is remarkably rich in examples, but he introduces them with the same perspicuous simplicity of style which distinguishes his rules. In solving their problems, the Hindus are satisfied with pointing at the result, and at the principal intermediate steps which lead to it: the Arab shows the working of each example at full length, keeping his view constantly fixed upon the two sides of the equation, as upon the two scales of a balance, and showing how any alteration in one side is counterpoised by a corresponding change in the other.

Besides the few facts which have already been mentioned in the course of this preface, little or nothing is known of our Author’s life. He lived and wrote under the caliphat of \textsc{Al Mamun}, and must therefore be distinguished from \textsc{Abu Jafar Mohammed ben Musa}\Note{The father of the latter, \textsc{Musa ben Shaker}, whose native country I do not find recorded, had been a robber or bandit in the earlier part of his life, but had afterwards found means to attach himself to the court of the Caliph \textsc{Al-Mamun}; who, after \textsc{Musa’s} death, took care of \PgN{xii}the education of his three sons, \textsc{Mohammed, Ahmed}, and \textsc{Al Hassan}. (\textsc{Abilfaragii} \emph{Histor. Dyn.} p. 280. \textsc{Casiri, i}. 386. 418). Each of the sons subsequently distinguished himself in mathematics and astronomy. We learn from \textsc{Abulfaraj} (\emph{l. c.} p. 281) and from \textsc{Ebn Khallikan} (art. \AR{ثابت بن قرة}) that \textsc{Thabet ben Korrah}, the well-known translator of the Almagest, was indebted to \textsc{Mohammed} for his introduction to \textsc{Al Motaded}, and the men of science at the court of that caliph. \textsc{Ebn Khallikan’s} words are: \AR{فخرج من حرّان ونزل كَفْرَتُوثَا واقام بها مدة الي ان قدم محمد بن موسي من بلاد الروم راجعا الي بغداد فاجتمع به فرأه فاضلا فصيحا فاستصحبه الي بغداد وأنزله في داره ووصله بالخليفة فادخله في جملة المنجمين} “(\textsc{Thabet ben Korrah}) left Harran, and established himself at Kafratutha, where he remained till \textsc{Mohammed ben Musa} arrived there, on his return from the Greek dominions to Bagdad. The latter became acquainted with \textsc{Thabet} and on seeing his skill and sagacity, invited \textsc{Thabet} to accompany him to Bagdad, where \textsc{Mohammed} made him lodge at his own house, introduced him to the Caliph, and procured him an appointment in the body of astronomers.” \textsc{Ebn Khallikan} here speaks of \textsc{Mohammed ben Musa} as of a well-known individual: he has however devoted no special article to an account of his life. It is possible \PgN{xiii}that the tour into the provinces of the Eastern Roman Empire here mentioned, was undertaken in search of some ancient Greek works on mathematics or astronomy.}, \PgE{xii}likewise a mathematician and astronomer, who flourished under the Caliph \textsc{Al Motaded} (who reigned A.H. 279-289, A.D. 892-902).

\PgE{xiii}The manuscript from whence the text of the present edition is taken—and which is the only copy the existence of which I have as yet been able to trace—is preserved in the Bodleian collection at Oxford. It is, together with three other treatises on Arithmetic and Algebra, contained in the volume marked \textsc{cmxviii}. \emph{Hunt.} 214, \emph{fol.,} and bears the date of the transcription A.H. 743 (A.D. 1342). It is written in a plain and legible hand, but unfortunately destitute of most of the diacritical points: a deficiency which has often been very sensibly felt; for though the nature of the subject matter can but seldom leave a doubt as to the general import of a sentence, yet the true reading of some passages, and the precise interpretation of others, remain involved in obscurity. Besides, there occur several omissions of words, and even of entire sentences; and also instances of words or short passages written \PgE{xiv}twice over, or words foreign to the sense introduced into the text. In printing the Arabic part, I have included in brackets many of those words which I found in the manuscript, the genuineness of which I suspected, and also such as I inserted from my own conjecture, to supply an apparent hiatus.

The margin of the manuscript is partially filled with \emph{scholia} in a very small and almost illegible character, a few specimens of which will be found in the notes appended to my translation. Some of them are marked as being extracted from a commentary (\AR{شرح}) by \textsc{Al Mozaihafi}\Note{Wherever I have met with this name, it is written without the diacritical points \AR{المرٮحڡى}, and my pronunciation rests on mere conjecture.}, probably the same author, whose full name is \textsc{Jemaleddin Abu Abdallah Mohammed ben Omar al Jaza’i}\Note{\AR{الحراعى} (?)} \textsc{al Mozaihafi}, and whose “Introduction to Arithmetic,” (\AR{مقدمة في الحساب}) is contained in the same volume with \textsc{Mohammed’s} work in the Bodleian library.

Numerals are in the text of the work always \PgE{xv}expressed by words: figures are only used in some of the diagrams, and in a few marginal notes.

The work had been only briefly mentioned in \textsc{Uris’} catalogue of the Bodleian manuscripts. Mr. H. T. \textsc{Colebrooke} first introduced it to more general notice, by inserting a full account of it, with an English translation of the directions for the solution of equations, simple and compound, into the notes of the “\emph{Dissertation}” prefixed to his invaluable work, “\emph{Algebra, with Arithmetic and Mensuration, from the Sanscrit of Brahmegupta and Bhascara.}” (London, 1817, 4to. pages lxxv-lxxix.)

The account of the work given by Mr. \textsc{Colebrooke} excited the attention of a highly distinguished friend of mathematical science, who encouraged me to undertake an edition and translation of the whole: and who has taken the kindest interest in the execution of my task. He has with great patience and care revised and corrected my translation, and has furnished the commentary, subjoined to the text, in the form of common algebraic notation. But my \PgE{xvi}obligations to him are not confined to this only; for his luminous advice has enabled me to overcome many difficulties, which, to my own limited proficiency in mathematics, would have been almost insurmountable.

In some notes on the Arabic text which are appended to my translation, I have endeavoured, not so much to elucidate, as to point out for further enquiry, a few circumstances connected with the history of Algebra. The comparisons drawn between the Algebra of the Arabs and that of the early Italian writers might perhaps have been more numerous and more detailed; but my enquiry was here restricted by the want of some important works. \textsc{Montucla}, \textsc{Cossali}, \textsc{Hutton}, and the Basil edition of \textsc{Cardanus’} \emph{Ars magna,} were the only sources which I had the opportunity of consulting.

\ChHead{H2}{\PgE{1}The author’s preface}{The author\9040\031s preface}{The author’s preface}
\Fol{1}\textsc{In the Name of God, gracious and merciful!} This work was written by \textsc{Mohammed ben Musa}, of \textsc{Khowarezm}. He commences it thus:

Praised be God for his bounty towards those who deserve it by their virtuous acts: in performing which, as by him prescribed to his adoring creatures, we express our thanks, and render ourselves worthy of the continuance (of his mercy), and preserve ourselves from change: acknowledging his might, bending before his power, and revering his greatness! He sent \textsc{Mohammed} (on whom may the blessing of God repose!) with the mission of a prophet, long after any messenger from above had appeared, when justice had fallen into neglect, and when the true way of life was sought for in vain. Through him he cured of blindness, and saved through him from perdition, and increased \PgE{2}through him what before was small, and collected through him what before was scattered. Praised be God our Lord! and may his glory increase, and may all his names be hallowed—besides whom there is no God; and may his benediction rest on \textsc{Mohammed} the Prophet and on his descendants!

The learned in times which have passed away, and among nations which have ceased to exist, were constantly employed in writing books on the several departments of science and on the various branches of knowledge, bearing in mind those that were to come after them, and hoping for a reward proportionate to their ability, and trusting that their endeavours would meet with acknowledgment, attention, and remembrance—content as they were even with a small degree of praise; small, if compared with the pains which they had undergone, and the difficulties which they had encountered in revealing the secrets and obscurities of science.

\Fol{2}Some applied themselves to obtain information which was not known before them, and left it to posterity; others commented upon the difficulties in the works left by their predecessors, and defined the best method (of study), or rendered the access (to science) easier or \PgE{3}placed it more within reach; others again discovered mistakes in preceding works, and arranged that which was confused, or adjusted what was irregular, and corrected the faults of their fellow-labourers, without arrogance towards them, or taking pride in what they did themselves.

That fondness for science, by which God has distinguished the \textsc{Imam al Mamun}, the Commander of the Faithful (besides the caliphat which He has vouchsafed unto him by lawful succession, in the robe of which He has invested him, and with the honours of which He has adorned him), that affability and condescension which he shows to the learned, that promptitude with which he protects and supports them in the elucidation of obscurities and in the removal of difficulties,—has encouraged me to compose a short work on Calculating by (the rules of) Completion and Reduction, confining it to what is easiest and most useful in arithmetic, such as men constantly require in cases of inheritance, legacies, partition, law-suits, and trade, and in all their dealings with one another, or where the measuring of lands, the digging of canals, geometrical computation, and other objects of various sorts and kinds are concerned—relying on the good\PgE{4}ness of my intention therein, and hoping that the learned will reward it, by obtaining (for me) through their prayers the excellence of the Divine mercy: in requital of which, may the choicest blessings and the abundant bounty of God be theirs! My confidence rests with God, in this as in every thing, and in Him I put my trust. He is the Lord of the Sublime Throne.

May His blessing descend upon all the prophets and heavenly messengers!

\ChHead{H3}{\PgE{5}Mohammed ben Musa’s Compendium on Calculating by Completion and Reduction}{Mohammed ben Musa\9040\031s Compendium on Calculating by Completion and Reduction}{Compendium}
\Fol{3}When I considered what people generally want in calculating, I found that it always is a number.

I also observed that every number is composed of units, and that any number may be divided into units.

Moreover, I found that every number, which may be expressed from one to ten, surpasses the preceding by one unit: afterwards the ten is doubled or tripled, just as before the units were: thus arise twenty, thirty, \&c., until a hundred; then the hundred is doubled and tripled in the same manner as the units and the tens, up to a thousand; then the thousand can be thus repeated at any complex number; and so forth to the utmost limit of numeration.

I observed that the numbers which are required in calculating by Completion and Reduction are of three kinds, namely, roots, squares, and simple numbers relative to neither root nor square.

\PgE{6}A root is any quantity which is to be multiplied by itself, consisting of units, or numbers ascending, or fractions descending.\Note{By the word root, is meant the simple power of the unknown quantity.}

A square is the whole amount of the root multiplied by itself.

A simple number is any number which may be pronounced without reference to root or square.

A number belonging to one of these three classes may be equal to a number of another class; you may say, for instance, “squares are equal to roots,” or “squares are equal to numbers,” or “roots are equal to numbers.”\Note{$cx^2=bx \qquad cx^2=a \qquad bx=a$}

\Fol{4}Of the case in which \emph{squares are equal to roots}, this is an example. “A square is equal to five roots of the same;”\Note{$x^2=5x \qquad \therefore x=5$} the root of the square is five, and the square is twenty-five, which is equal to five times its root.

So you say, “one third of the square is equal to four roots;”\Note{\NLead $\tfrac{x^2}{3}=4x \qquad \therefore x^2=12x \qquad \therefore x=12$} then the whole square is equal to twelve roots; that is a hundred and forty-four; and its root is twelve.

Or you say, “five squares are equal to ten roots;”\Note{$5x^2=10x \qquad \therefore x^2=2x \qquad \therefore x=2$} then one square is equal to two roots; the root of the square is two, and its square is four.

\PgE{7}In this manner, whether the squares be many or few, (\emph{i. e.} multiplied or divided by any number), they are reduced to a single square; and the same is done with the roots, which are their equivalents; that is to say, they are reduced in the same proportion as the squares.

As to the case in which \emph{squares are equal to numbers}; for instance, you say, “a square is equal to nine;”\Note{$x^2=9 \qquad x=3$} then this is a square, and its root is three. Or “five squares are equal to eighty;”\Note{\NLead $5x^2=80 \therefore x^2=\tfrac{80}{5}=16$} then one square is equal to one-fifth of eighty, which is sixteen. Or “the half of the square is equal to eighteen;”\Note{\NLead $\tfrac{x^2}{2}=18 \therefore x^2=36 \therefore x=6$} then the square is thirty-six, and its root is six.

Thus, all squares, multiples, and sub-multiples of them, are reduced to a single square. If there be only part of a square, you add thereto, until there is a whole square; you do the same with the equivalent in numbers.

As to the case in which \emph{roots are equal to numbers}; for instance, “one root equals three in number;”\Note{$x=3$} then the root is three, and its square nine. Or “four roots \Fol{5}are equal to twenty;”\Note{$4x=20 \qquad \therefore x=5$} then one root is equal to five, and the square to be formed of it is twenty-five. Or “half the root is equal to ten;”\Note{\NLead $\tfrac{x}{2}=10 \qquad \therefore x=20$} then the \PgE{8}whole root is equal to twenty, and the square which is formed of it is four hundred.

I found that these three kinds; namely, roots, squares, and numbers, may be combined together, and thus three compound species arise;\Note{The three cases considered are,\[\begin{aligned}&\text{1st. } cx^2+bx=a\\ &\text{2d. } cx^2+a=bx\\ &\text{3d. } cx^2=bx+a\end{aligned}\]} that is, “squares and roots equal to numbers;” “squares and numbers equal to roots;” “roots and numbers equal to squares.”

\emph{Roots and Squares are equal to Numbers};\Note{\NLead 1st case: $cx^2+bx=a$\NPar Example $x^2+10x=39$\[\begin{aligned}x&=\surd[(\tfrac{10}{2})^2+39]-\tfrac{10}{2}\\ &=\sqrt{64}-5\\ &=8-5=3\end{aligned}\]} for instance, “one square, and ten roots of the same, amount to thirty-nine dirhems;” that is to say, what must be the square which, when increased by ten of its own roots, amounts to thirty-nine? The solution is this: you halve the number\Note{\emph{i. e.} the coefficient.} of the roots, which in the present instance yields five. This you multiply by itself; the product is twenty-five. Add this to thirty-nine; the sum is sixty-four. Now take the root of this, which is eight, and subtract from it half the number of the roots, which is five; the remainder is three. This is the root of the square which you sought for; the square itself is nine.

\PgE{9}The solution is the same when two squares or three, or more or less be specified;\Note{\NLead $cx^2+bx=a$ is to be reduced to the form $x^2+\tfrac{b}{c}x=\tfrac{a}{c}$} you reduce them to one single square, and in the same proportion you reduce also the roots and simple numbers which are connected therewith.

For instance, “two squares and ten roots are equal \Fol{6}to forty-eight dirhems;”\Note{\NLead $\begin{aligned}[t]2x^2+10x&=48\\ x^2+5x&=24\\ x&=\surd[(\tfrac{5}{2})^2+24]-\tfrac{5}{2}\\ &=\surd[6\tfrac{1}{4}+24]-2\tfrac{1}{2}\\ &=5\tfrac{1}{2}-2\tfrac{1}{2}=3\end{aligned}$} that is to say, what must be the amount of two squares which, when summed up and added to ten times the root of one of them, make up a sum of forty-eight dirhems? You must at first reduce the two squares to one; and you know that one square of the two is the moiety of both. Then reduce every thing mentioned in the statement to its half, and it will be the same as if the question had been, a square and five roots of the same are equal to twenty-four dirhems; or, what must be the amount of a square which, when added to five times its root, is equal to twenty-four dirhems?

Now halve the number of the roots; the moiety is two and a half. Multiply that by itself; the product is six and a quarter. Add this to twenty-four; the sum is thirty dirhems and a quarter. Take the root of this; it is five and a half. Subtract from this the moiety of the number of the roots, that is two and a half; the \PgE{10}remainder is three. This is the root of the square, and the square itself is nine.

The proceeding will be the same if the instance be, “half of a square and five roots are equal to twenty-eight dirhems;”\Note{\NLead $\begin{aligned}[t]\tfrac{x^2}{2}+5x&=28\\ x^2+10x&=56\\ x&=\surd[(\tfrac{10}{2})^2+56]-\tfrac{10}{2}\\ &=\sqrt{25+56}-5\\ &=\sqrt{81}-5\\ &=9-5=4\end{aligned}$} that is to say, what must be the amount of a square, the moiety of which, when added to the equivalent of five of its roots, is equal to twenty-eight dirhems?

Your first business must be to complete your square, so that it amounts to one whole square. This you effect by doubling it. Therefore double it, and double also that which is added to it, as well as what is equal to it. Then you have a square and ten roots, equal to fifty-six dirhems. Now halve the roots; the moiety is five. Multiply this by itself; the product is twenty-five. Add this to fifty-six; the sum is eighty-one. Extract the root of this; it is nine. Subtract from this the moiety of the number of roots, which is five; the remainder is four.

This is the root of the square which you sought for; the square is sixteen, and half the \Fol{7}square eight.

Proceed in this manner, whenever you meet with squares and roots that are equal to simple numbers: for it will always answer.

\PgE{11}\emph{Squares and Numbers are equal to Roots};\Note{\NLead 2d case. $cx^2+a=bx$\NPar Example. $x^2+21=10x$\[\begin{aligned}x&=\tfrac{10}{2}\pm\surd[(\tfrac{10}{2})^2-21]\\ &=5\pm\sqrt{25-21}\\ &=5\pm\sqrt{4}\\ &=5\pm2\end{aligned}\]} for instance, “a square and twenty-one in numbers are equal to ten roots of the same square.” That is to say, what must be the amount of a square, which, when twenty-one dirhems are added to it, becomes equal to the equivalent of ten roots of that square? Solution: Halve the number of the roots; the moiety is five. Multiply this by itself; the product is twenty-five. Subtract from this the twenty-one which are connected with the square; the remainder is four. Extract its root; it is two. Subtract this from the moiety of the roots, which is five; the remainder is three. This is the root of the square which you required, and the square is nine. Or you may add the root to the moiety of the roots; the sum is seven; this is the root of the square which you sought for, and the square itself is forty-nine.

When you meet with an instance which refers you to this case, try its solution by addition, and if that do not serve, then subtraction certainly will. For in this case both addition and subtraction may be employed, which will not answer in any other of the three cases in which \PgE{12}the number of the roots must be halved. And know, that, when in a question belonging to this case you have halved the number of the roots and multiplied the moiety by itself, if the product be less than the number of dirhems connected with the square, then the instance is impossible;\Note{\NLead If in an equation, of the form $x^2+a=bx$, $(\tfrac{b}{2})^2 < a$, the case supposed in the equation cannot happen. If $(\tfrac{b}{2})^2=a$, then $x=\tfrac{b}{2}$} but if the product be equal to \Fol{8}the dirhems by themselves, then the root of the square is equal to the moiety of the roots alone, without either addition or subtraction.

In every instance where you have two squares, or more or less, reduce them to one entire square,\Note{\NLead $cx^2+a=bx$ is to be reduced to $x^2+\tfrac{a}{c}=\tfrac{b}{c}x$} as I have explained under the first case.

\emph{Roots and Numbers are equal to Squares};\Note{\NLead 3d case $cx^2=bx+a$\NPar Example $x^2=3x+4$\[\begin{aligned}x&=\surd[(\tfrac{3}{2})^2+4]+\tfrac{3}{2}\\ &=\sqrt{(1\tfrac{1}{2})^2+4}+1\tfrac{1}{2}\\ &=\sqrt{2\tfrac{1}{4}+4}+1\tfrac{1}{2}\\ &=\sqrt{6\tfrac{1}{4}}+1\tfrac{1}{2}\\ &=2\tfrac{1}{2}+1\tfrac{1}{2}=4\end{aligned}\]} for instance, “three roots and four of simple numbers are equal to a square.” Solution: Halve the roots; the moiety is one and a half. Multiply this by itself; the product is two and a quarter. Add this to the four; the sum is \PgE{13}six and a quarter. Extract its root; it is two and a half. Add this to the moiety of the roots, which was one and a half; the sum is four. This is the root of the square, and the square is sixteen.

Whenever you meet with a multiple or sub-multiple of a square, reduce it to one entire square.

These are the six cases which I mentioned in the introduction to this book. They have now been explained. I have shown that three among them do not require that the roots be halved, and I have taught how they must be resolved. As for the other three, in which halving the roots is necessary, I think it expedient, more accurately, to explain them by separate chapters, in which a figure will be given for each case, to point out the reasons for halving.

\ShHead{H4}{Demonstration of the Case: “a Square and ten Roots are equal to thirty-nine Dirhems.”\Note{Geometrical illustration of the case, $x^2+10x=39$}}{Demonstration of the Case: \9040\034a Square and ten Roots are equal to thirty-nine Dirhems.\9040\035}{Demonstrations}
The figure to explain this is a quadrate, the sides of which are unknown. It represents the square, the which, or the root of which, you wish to know. This is the figure A B, each side of which may be considered \Fol{9}as one of its roots; and if you multiply one of these sides by any number, then the amount of that number may be looked upon as the number of the roots which are added to the square. Each side of the quadrate represents the root of the square; and, as in the instance, \PgE{14}the roots were connected with the square, we may take one-fourth of ten, that is to say, two and a half, and combine it with each of the four sides of the figure. Thus with the original quadrate A B, four new parallelograms are combined, each having a side of the quadrate as its length, and the number of two and a half as its breadth; they are the parallelograms C, G, T, and K. We have now a quadrate of equal, though unknown sides; but in each of the four corners of which a square piece of two and a half multiplied by two and a half is wanting. In order to compensate for this want and to complete the quadrate, we must add (to that which we have already) four times the square of two and a half, that is, twenty-five. We know (by the statement) that the first figure, namely, the quadrate representing the square, together with the four parallelograms around it, which represent the ten roots, is equal to thirty-nine of numbers. If to this we add twenty-five, which is the equivalent of the four quadrates at the corners of the figure A B, by which the great figure D H is completed, then we know that this together makes sixty-four. One side of this great quadrate is its root, that is, eight. If we subtract twice a fourth of ten, that is five, from eight, as from the two extremities of the side of the great quadrate D H, then the remainder of such a side will be three, and that is the root of the square, or the side of the original figure A B. It must be observed, that we have halved the number of the roots, and added the product of the moiety multiplied by itself to the number \PgE{15}\Fol{10}thirty-nine, in order to complete the great figure in its four corners; because the fourth of any number multiplied by itself, and then by four, is equal to the product of the moiety of that number multiplied by itself.\Note{\NLead $4\times\left(\frac{b}{4}\right)^2=\left(\frac{b}{2}\right)^2$} Accordingly, we multiplied only the moiety of the roots by itself, instead of multiplying its fourth by itself, and then by four. This is the figure:

\Fig{\rf{1}}
The same may also be explained by another figure. We proceed from the quadrate A B, which represents the square. It is our next business to add to it the ten roots of the same. We halve for this purpose the ten, so that it becomes five, and construct two quadrangles on two sides of the quadrate A B, namely, G and D, the length of each of them being five, as the moiety of the ten roots, whilst the breadth of each is equal to a side of the quadrate A B. Then a quadrate remains opposite the corner of the quadrate A B. This is equal to five multiplied by five: this five being half of the number of the roots which we have added to each of the two sides of the first quadrate. Thus we know that \PgE{16}the first quadrate, which is the square, and the two quadrangles on its sides, which are the ten roots, make together thirty-nine. In order to complete the great quadrate, there wants only a square of five multiplied \Fol{11}by five, or twenty-five. This we add to thirty-nine, in order to complete the great square S H. The sum is sixty-four. We extract its root, eight, which is one of the sides of the great quadrangle. By subtracting from this the same quantity which we have before added, namely five, we obtain three as the remainder. This is the side of the quadrangle A B, which represents the square; it is the root of this square, and the square itself is nine. This is the figure:—

\Fig{\rf{2}}
\ShHead{H5}{Demonstration of the Case: “a Square and twenty-one Dirhems are equal to ten Roots.”\Note{Geometrical illustration of the case, $x^2+21=10x$}}{Demonstration of the Case: \9040\034a Square and twenty-one Dirhems are equal to ten Roots.\9040\035}{Demonstrations}
We represent the square by a quadrate A D, the length of whose side we do not know. To this we join a parallelogram, the breadth of which is equal to one of the sides of the quadrate A D, such as the side H N. This parallelogram is H B. The length of the two \PgE{17}figures together is equal to the line H C. We know that its length is ten of numbers; for every quadrate has equal sides and angles, and one of its sides multiplied by a unit is the root of the quadrate, or multiplied by two it is twice the root of the same. As it is stated, therefore, that a square and twenty-one of numbers are equal to ten roots, we may conclude that the length of the line H C is equal to ten of numbers, since the line C D represents the root of the square. We now divide the line C H into two equal parts at the point G: the \Fol{12}line G C is then equal to H G. It is also evident that the line G T is equal to the line C D. At present we add to the line G T, in the same direction, a piece equal to the difference between C G and G T, in order to complete the square. Then the line T K becomes equal to K M, and we have a new quadrate of equal sides and angles, namely, the quadrate M T. We know that the line T K is five; this is consequently the length also of the other sides: the quadrate itself is twenty-five, this being the product of the multiplication of half the number of the roots by themselves, for five times five is twenty-five. We have perceived that the quadrangle H B represents the twenty-one of numbers which were added to the quadrate. We have then cut off a piece from the quadrangle H B by the line K T (which is one of the sides of the quadrate M T), so that only the part T A remains. At present we take from the line K M the piece K L, which is equal to G K; it then appears that the line T G is equal to M L; more\PgE{18}over, the line K L, which has been cut off from K M, is equal to K G; consequently, the quadrangle M R is equal to T A. Thus it is evident that the quadrangle H T, augmented by the quadrangle M R, is equal to the quadrangle H B, which represents the twenty-one. The whole quadrate M T was found to be equal to twenty-five. If we now subtract from this quadrate, M T, the quadrangles H T and M R, which are equal to twenty-one, there remains a small quadrate K R, which represents the difference between twenty-five and twenty-one. This is four; and its root, represented by the line R G, which is equal to G A, is two. If you \Fol{13}subtract this number two from the line C G, which is the moiety of the roots, then the remainder is the line A C; that is to say, three, which is the root of the original square.

But if you add the number two to the line C G, which is the moiety of the number of the roots, then the sum is seven, represented by the line C R, which is the root to a larger square. However, if you add twenty-one to this square, then the sum will likewise be equal to ten roots of the same square. Here is the figure:—

\Fig{\rf{3}}
\ShHead{H6}{\PgE{19}Demonstration of the Case: “three Roots and four of Simple Numbers are equal to a Square.”\Note{Geometrical illustration of the 3d case, $x^2=3x+4$}}{Demonstration of the Case: \9040\034three Roots and four of Simple Numbers are equal to a Square.\9040\035}{Demonstrations}
Let the square be represented by a quadrangle, the sides of which are unknown to us, though they are equal among themselves, as also the angles. This is the quadrate A D, which comprises the three roots and the four of numbers mentioned in this instance. In every quadrate one of its sides, multiplied by a unit, is its root. We now cut off the quadrangle H D from the quadrate A D, and take one of its sides H C for three, which is the number of the roots. The same is equal to R D. It follows, then, that the quadrangle H B represents the four of numbers which are added to the roots. Now we halve the side C H, which is equal to three roots, at the point G; from this division we construct the square \Fol{14}H T, which is the product of half the roots (or one and a half) multiplied by themselves, that is to say, two and a quarter. We add then to the line G T a piece equal to the line A H, namely, the piece T L; accordingly the line G L becomes equal to A G, and the line K N equal to T L. Thus a new quadrangle, with equal sides and angles, arises, namely, the quadrangle G M; and we find that the line A G is equal to M L, and the same line A G is equal to G L. By these means the line C G remains equal to N R, and the line M N equal to T L, and from the quadrangle H B a piece equal to the quadrangle K L is cut off.

\PgE{20}But we know that the quadrangle A R represents the four of numbers which are added to the three roots. The quadrangle A N and the quadrangle K L are together equal to the quadrangle A R, which represents the four of numbers.

We have seen, also, that the quadrangle G M comprises the product of the moiety of the roots, or of one and a half, multiplied by itself; that is to say two and a quarter, together with the four of numbers, which are represented by the quadrangles A N and K L. There remains now from the side of the great original quadrate A D, which represents the whole square, only the moiety of the roots, that is to say, one and a half, namely, the line G C. If we add this to the line A G, which is the root of the quadrate G M, being equal to two and a half; then this, together with C G, or the moiety of the three roots, namely, one and a half, makes four, which is the line A C, or the root to a square, which is represented by the quadrate A D. Here follows the figure. This it was which we were desirous to explain.

\Fol{15}

\Fig{\rf{4}}
\PgE{21}We have observed that every question which requires equation or reduction for its solution, will refer you to one of the six cases which I have proposed in this book. I have now also explained their arguments. Bear them, therefore, in mind.

\ChHead{H7}{On multiplication}{On multiplication}{On multiplication}
I shall now teach you how to multiply the unknown numbers, that is to say, the roots, one by the other, if they stand alone, or if numbers are added to them, or if numbers are subtracted from them, or if they are subtracted from numbers; also how to add them one to the other, or how to subtract one from the other.

Whenever one number is to be multiplied by another, the one must be repeated as many times as the other contains units.\Note{If $x$ is to be multiplied by $y$, $x$ is to be repeated as many times as there are units in $y$.}

If there are greater numbers combined with units to be added to or subtracted from them, then four multiplications are necessary;\Note{If $x\pm a$ is to be multiplied by $y\pm b$, $x$ is to be multiplied by $y$, $x$ is to be multiplied by $b$, $a$ is to be multiplied by $y$, and $a$ is to be multiplied by $b$.} namely, the greater numbers by the greater numbers, the greater numbers by the \PgE{22}units, the units by the greater numbers, and the units by the units.

If the units, combined with the greater numbers, are positive, then the last multiplication is positive; if they are both negative, then the fourth multiplication is likewise positive.

But if one of them is positive, and one \Fol{16}negative, then the fourth multiplication is negative.\Note{In multiplying $(x\pm a)$ by $(y\pm b)$\[\begin{aligned}+a\times+b&=+ab\\ -a\times-b&=+ab\\ +a\times-b&=-ab\\ -a\times+b&=-ab\end{aligned}\]}

For instance, “ten and one to be multiplied by ten and two.”\Note{$(10+1)\times(10+2)=$\par\smallskip\noindent\hskip1.35em{\renewcommand{\arraystretch}{1.3}\begin{tabular}{@{}rlr@{}}10×10 & …. & 100\\ + 1×10 & …. & 10\\ + 2×10 & …. & 20\\ + 1× 2 & …. & 2\\ \cline{3-3} &  & +132\strut\end{tabular}}} Ten times ten is a hundred; once ten is ten positive; twice ten is twenty positive, and once two is two positive; this altogether makes a hundred and thirty-two.

But if the instance is “ten less one, to be multiplied by ten less one,”\Note{$(10-1)(10-1)=$\par\smallskip\noindent\hskip1.35em{\renewcommand{\arraystretch}{1.3}\begin{tabular}{@{}rlr@{}}10× 10 & .. & +100\\ − 1× 10 & .. & − 10\\ − 1× 10 & .. & − 10\\ − 1×−1 & .. & + 1\\ \cline{3-3} &  & + 81\strut\end{tabular}}} then ten times ten is a hundred; the \PgE{23}negative one by ten is ten negative; the other negative one by ten is likewise ten negative, so that it becomes eighty: but the negative one by the negative one is one positive, and this makes the result eighty-one.

Or if the instance be “ten and two, to be multiplied by ten less one,”\Note{$(10+2)\times(10-1)=$\par\smallskip\noindent\hskip1.35em{\renewcommand{\arraystretch}{1.3}\begin{tabular}{@{}rlr@{}}10×10 & …. & 100\\ − 1×10 & …. & −10\\ +10× 2 & …. & +20\\ − 1× 2 & …. & − 2\\ \cline{3-3} &  & 108\strut\end{tabular}}} then ten times ten is a hundred, and the negative one by ten is ten negative; the positive two by ten is twenty positive; this together is a hundred and ten; the positive two by the negative one gives two negative. This makes the product a hundred and eight. I have explained this, that it might serve as an introduction to the multiplication of unknown sums, when numbers are added to them, or when numbers are subtracted from them, or when they are subtracted from numbers.

For instance: “Ten less thing (the signification of thing being root) to be multiplied by ten.”\Note{$(10-x)\times10=10\times10-10x=100-10x.$} You begin by taking ten times ten, which is a hundred; less thing by ten is ten roots negative; the product is therefore a hundred less ten things.

\PgE{24}If the instance be: “ten and thing to be multiplied by ten,”\Note{$(10+x)\times10=10\times10+10x=100+10x$} then you take ten times ten, which is a hundred, and thing by ten is ten things positive; so that the product is a hundred plus ten things.

If the instance be: “ten and thing to be multiplied \Fol{17}by itself,”\Note{$(10+x)(10+x)=10\times10+10x+10x+x^2=100+20x+x^2$} then ten times ten is a hundred, and ten times thing is ten things; and again, ten times thing is ten things; and thing multiplied by thing is a square positive, so that the whole product is a hundred dirhems and twenty things and one positive square.

If the instance be: “ten minus thing to be multiplied by ten minus thing,”\Note{$(10-x)\times(10-x)=10\times10-10x-10x+x^2=100-20x+x^2$} then ten times ten is a hundred; and minus thing by ten is minus ten things; and again, minus thing by ten is minus ten things. But minus thing multiplied by minus thing is a positive square. The product is therefore a hundred and a square, minus twenty things.

In like manner if the following question be proposed to you: “one dirhem minus one-sixth to be multiplied by one dirhem minus one-sixth;”\Note{\NLead $(1-\tfrac{1}{6})\times(1-\tfrac{1}{6})=1-\tfrac{1}{3}+\tfrac{1}{6}\times\tfrac{1}{6}=\tfrac{2}{3}+\tfrac{1}{6}\times\tfrac{1}{6};\ \text{\emph{i.e.} } \tfrac{25}{36}=\tfrac{2}{3}+\tfrac{1}{6}\times\tfrac{1}{6}$} that is to say, five-sixths by themselves, the product is five and twenty parts of a dirhem, which is divided into six and thirty parts, or two-thirds and one-sixth of a sixth. Computation:

You multiply one dirhem by one dirhem, the \PgE{25}product is one dirhem; then one dirhem by minus one-sixth, that is one-sixth negative; then, again, one dirhem by minus one-sixth is one-sixth negative: so far, then, the result is two-thirds of a dirhem: but there is still minus one-sixth to be multiplied by minus one-sixth, which is one-sixth of a sixth positive; the product is, therefore, two-thirds and one sixth of a sixth.

If the instance be, “ten minus thing to be multiplied by ten and thing,” then you say,\Note{$(10-x)(10+x)=10\times10-10x+10x-x^2=100-x^2$} ten times ten is a hundred; and minus thing by ten is ten things negative; and thing by ten is ten things positive; and minus thing by thing is a square positive; therefore, the product is a hundred dirhems, minus a square.

If the instance be, “ten minus thing to be multiplied by thing,”\Note{$(10-x)\times x=10x-x^2$} then you say, ten multiplied by thing is ten \Fol{18}things; and minus thing by thing is a square negative; therefore, the product is ten things minus a square.

If the instance be, “ten and thing to be multiplied by thing less ten,”\Note{$(10+x)(x-10)=10x+x^2-100-10x=x^2-100$} then you say, thing multiplied by ten is ten things positive; and thing by thing is a square positive; and minus ten by ten is a hundred dirhems negative; and minus ten by thing is ten things negative. You say, therefore, a square minus a hundred dirhems; for, having made the reduction, that is to say, having removed the ten things positive by the ten things \PgE{26}negative, there remains a square minus a hundred dirhems.

If the instance be, “ten dirhems and half a thing to be multiplied by half a dirhem, minus five things,”\Note{\NLead $(10+\tfrac{x}{2})(\tfrac{1}{2}-5x)=\tfrac{10}{2}+\tfrac{x}{4}-50x-\tfrac{5}{2}x^2=5-49\tfrac{3}{4}x-2\tfrac{1}{2}x^2$} then you say, half a dirhem by ten is five dirhems positive; and half a dirhem by half a thing is a quarter of thing positive; and minus five things by ten dirhems is fifty roots negative. This altogether makes five dirhems minus forty-nine things and three quarters of thing. After this you multiply five roots negative by half a root positive: it is two squares and a half negative. Therefore, the product is five dirhems, minus two squares and a half, minus forty-nine roots and three quarters of a root.

If the instance be, “ten and thing to be multiplied by thing less ten,”\Note{$(10+x)(x-10)=(x+10)(x-10)=x^2+10x-10x-100=x^2-100$} then this is the same as if it were said thing and ten by thing less ten. You say, therefore, thing multiplied by thing is a square positive; and ten by thing is ten things positive; and minus ten by thing is ten things negative. You now remove the positive by the negative, then there only remains a square. Minus ten multiplied by ten is a hundred, to be subtracted from the square. This, therefore, altogether, is a square less a hundred dirhems. \Fol{19}Whenever a positive and a negative factor concur in \PgE{27}a multiplication, such as thing positive and minus thing, the last multiplication gives always the negative product. Keep this in memory.

\ChHead{H8}{On addition and subtraction}{On addition and subtraction}{Addition and subtraction}
Know that the root of two hundred minus ten, added to twenty minus the root of two hundred, is just ten.\Note{$20-\sqrt{200}+(\sqrt{200}-10)=10$}

The root of two hundred, minus ten, subtracted from twenty minus the root of two hundred, is thirty minus twice the root of two hundred; twice the root of two hundred is equal to the root of eight hundred.\Note{$20-\sqrt{200}-(\sqrt{200}-10)=30-2\sqrt{200}=30-\sqrt{800}$} A hundred and a square minus twenty roots, added to fifty and ten roots minus two squares,\Note{$50+10x-2x^2+(100+x^2-20x)=150-10x-x^2$} is a hundred and fifty, minus a square and minus ten roots.

A hundred and a square, minus twenty roots, diminished by fifty and ten roots minus two squares, is fifty dirhems and three squares minus thirty roots.\Note{$100+x^2-20x-[50-2x^2+10x]=50+3x^2-30x$}

I shall hereafter explain to you the reason of this by a figure, which will be annexed to this chapter.

If you require to double the root of any known or unknown square, (the meaning of its duplication being \PgE{28}that you multiply it by two) then it will suffice to multiply two by two, and then by the square;\Note{$\begin{aligned}[t]2\sqrt{x^2}&=\sqrt{4x^2}\\ 3\sqrt{x^2}&=\sqrt{9x^2}\end{aligned}$} the root of the product is equal to twice the root of the original square.

If you require to take it thrice, you multiply three by three, and then by the square; the root of the product is thrice the root of the original square.

Compute in this manner every multiplication of the roots, whether the multiplication be more or less than two.\Note{$n\sqrt{x^2}=\sqrt{n^2x^2}$}

\Fol{20}If you require to find the moiety of the root of the square, you need only multiply a half by a half, which is a quarter; and then this by the square: the root of the product will be half the root of the first square.\Note{\NLead $\tfrac{1}{2}\sqrt{x^2}=\sqrt{\frac{x^2}{4}}$}

Follow the same rule when you seek for a third, or a quarter of a root, or any larger or smaller quota\Note{\NLead $\tfrac{1}{n}\sqrt{x^2}=\sqrt{\frac{x^2}{n^2}}$} of it, whatever may be the denominator or the numerator.

\emph{Examples of this:} If you require to double the root of nine,\Note{$2\sqrt{9}=\sqrt{4\times9}=\sqrt{36}=6$} you multiply two by two, and then by nine: this gives thirty-six; take the root of this, it is six, and this is double the root of nine.

\PgE{29}In the same manner, if you require to triple the root of nine,\Note{$3\sqrt{9}=\sqrt{9\times9}=\sqrt{81}=9$} you multiply three by three, and then by nine: the product is eighty-one; take its root, it is nine, which becomes equal to thrice the root of nine.

If you require to have the moiety of the root of nine,\Note{\NLead $\tfrac{1}{2}\sqrt{9}=\sqrt{\tfrac{9}{4}}=\sqrt{2\tfrac{1}{4}}=1\tfrac{1}{2}$} you multiply a half by a half, which gives a quarter, and then this by nine; the result is two and a quarter: take its root; it is one and a half, which is the moiety of the root of nine.

You proceed in this manner with every root, whether positive or negative, and whether known or unknown.

\ChHead{H9}{On division}{On division}{On division}
If you will divide the root of nine by the root of four,\Note{\NLead $\frac{\sqrt{9}}{\sqrt{4}}=\sqrt{\tfrac{9}{4}}=\sqrt{2\tfrac{1}{4}}=1\tfrac{1}{2}$} you begin with dividing nine by four, which gives two and a quarter: the root of this is the number which you require—it is one and a half.

If you will divide the root of four by the root of nine,\Note{\NLead $\frac{\sqrt{4}}{\sqrt{9}}=\sqrt{\tfrac{4}{9}}=\tfrac{2}{3}$} you divide four by nine; it is four-ninths of the unit: the root of this is two divided by three; namely, two-thirds of the unit. \PgE{30}If you wish to divide twice the root of nine by the root of four, or of any other square\Note{\NLead $\frac{2\sqrt{9}}{\sqrt{4}}=\sqrt{\tfrac{36}{4}}=\sqrt{9}=3$}, you double the \Fol{21}root of nine in the manner above shown to you in the chapter on Multiplication, and you divide the product by four, or by any number whatever. You perform this in the way above pointed out.

In like manner, if you wish to divide three roots of nine, or more, or one-half or any multiple or submultiple of the root of nine, the rule is always the same:\Note{\NLead $\frac{m\sqrt{p^2}}{\sqrt{q^2}}=\sqrt{\frac{m^2p^2}{q^2}}$} follow it, the result will be right.

If you wish to multiply the root of nine by the root of four,\Note{$\sqrt{4}\times\sqrt{9}=\sqrt{4\times9}=\sqrt{36}=6$} multiply nine by four; this gives thirty-six; take its root, it is six; this is the root of nine, multiplied by the root of four.

Thus, if you wish to multiply the root of five by the root of ten,\Note{$\sqrt{10}\times\sqrt{5}=\sqrt{5\times10}=\sqrt{50}$} multiply five by ten: the root of the product is what you have required.

If you wish to multiply the root of one-third by the root of a half,\Note{\NLead $\sqrt{\tfrac{1}{2}}\times\sqrt{\tfrac{1}{3}}=\sqrt{\tfrac{1}{2}\times\tfrac{1}{3}}=\sqrt{\tfrac{1}{6}}$} you multiply one-third by a half: it is one-sixth: the root of one-sixth is equal to the root of one-third, multiplied by the root of a half.

If you require to multiply twice the root of nine by \PgE{31}thrice the root of four,\Note{$3\sqrt{4}\times2\sqrt{9}=\sqrt{9\times4}\times\sqrt{4\times9}=\sqrt{36\times36}=36$} then take twice the root of nine, according to the rule above given, so that you may know the root of what square it is. You do the same with respect to the three roots of four in order to know what must be the square of such a root. You then multiply these two squares, the one by the other, and the root of the product is equal to twice the root of nine, multiplied by thrice the root of four.

You proceed in this manner with all positive or negative roots.

\ShHead{H10}{Demonstrations}{Demonstrations}{Demonstrations}
\Fol{22}The argument for the root of two hundred, minus ten, added to twenty, minus the root of two hundred, may be elucidated by a figure:

Let the line A B represent the root of two hundred; let the part from A to the point C be the ten, then the remainder of the root of two hundred will correspond to the remainder of the line A B, namely to the line C B. Draw now from the point B a line to the point D, to represent twenty; let it, therefore, be twice as long as the line A C, which represents ten; and mark a part of it from the point B to the point H, to be equal to the line A B, which represents the root of two hundred; then the remainder of the twenty will be equal to the part of the line, from the point H to the point D. As \PgE{32}our object was to add the remainder of the root of two hundred, after the subtraction of ten, that is to say, the line C B, to the line H D, or to twenty, minus the root of two hundred, we cut off from the line B H a piece equal to C B, namely, the line S H. We know already that the line A B, or the root of two hundred, is equal to the line B H, and that the line A C, which represents the ten, is equal to the line S B, as also that the remainder of the line A B, namely, the line C B is equal to the remainder of the line B H, namely, to S H. Let us add, therefore, this piece S H, to the line H D. We have already seen that from the line B D, or twenty, a piece equal to A C, which is ten, was cut off, namely, the piece B S. There remains after this the line S D, which, consequently, is equal to ten. This it was that we intended to elucidate. Here follows the figure.

\Fol{23}

\Fig{\rf{5}}
The argument for the root of two hundred, minus ten, to be subtracted from twenty, minus the root of two hundred, is as follows. Let the line A B represent the root of two hundred, and let the part thereof, from A to the point C, signify the ten mentioned in the instance. We draw now from the point B, a line towards the point D, to signify twenty. Then we trace from B to the \PgE{33}point H, the same length as the length of the line which represents the root of two hundred; that is of the line A B. We have seen that the line C B is the remainder from the twenty, after the root of two hundred has been subtracted. It is our purpose, therefore, to subtract the line C B from the line H D; and we now draw from the point B, a line towards the point S, equal in length to the line A C, which represents the ten. Then the whole line S D is equal to S B, plus B D, and we perceive that all this added together amounts to thirty. We now cut off from the line H D, a piece equal to C B, namely, the line H G; thus we find that the line G D is the remainder from the line S D, which signifies thirty. We see also that the line B H is the root of two hundred and that the line S B and B C is likewise the root of two hundred. Now the line H G is equal to C B; therefore the piece subtracted from the line S D, which represents thirty, is equal to twice the root of two hundred, or once the root of eight hundred. \Fol{24}This it is that we wished to elucidate.

Here follows the figure:

\Fig{\rf{6}}
As for the hundred and square minus twenty roots added to fifty, and ten roots minus two squares, this does \PgE{34}not admit of any figure, because there are three different species, \emph{viz.} squares, and roots, and numbers, and nothing corresponding to them by which they might be represented. We had, indeed, contrived to construct a figure also for this case, but it was not sufficiently clear.

The elucidation by words is very easy. You know that you have a hundred and a square, minus twenty roots. When you add to this fifty and ten roots, it becomes a hundred and fifty and a square, minus ten roots. The reason for these ten negative roots is, that from the twenty negative roots ten positive roots were subtracted by reduction. This being done, there remains a hundred and fifty and a square, minus ten roots. With the hundred a square is connected. If you subtract from this hundred and square the two squares negative connected with fifty, then one square disappears by reason of the other, and the remainder is a hundred and fifty, minus a square, and minus ten roots.

This it was that we wished to explain.

\ChHead{H11}{\PgE{35}Of the six problems}{Of the six problems}{Of the six problems}
\Fol{25}Before the chapters on computation and the several species thereof, I shall now introduce six problems, as instances of the six cases treated of in the beginning of this work. I have shown that three among these cases, in order to be solved, do not require that the roots be halved, and I have also mentioned that the calculating by completion and reduction must always necessarily lead you to one of these cases. I now subjoin these problems, which will serve to bring the subject nearer to the understanding, to render its comprehension easier, and to make the arguments more perspicuous.

\ShHead{H12}{First Problem}{First Problem}{First Problem}
I have divided ten into two portions; I have multiplied the one of the two portions by the other; after this I have multiplied the one of the two by itself, and the product of the multiplication by itself is four times as much as that of one of the portions by the other.\Note{$\begin{aligned}[t]x^2&=4x(10-x)=40x-4x^2\\ 5x^2&=40x\\ x^2&=8x\\ x&=8;\ (10-x)=2\end{aligned}$}

Computation: Suppose one of the portions to be thing, and the other ten minus thing: you multiply \PgE{36}thing by ten minus thing; it is ten things minus a square. Then multiply it by four, because the instance states “four times as much.” The result will be four times the product of one of the parts multiplied by the other. This is forty things minus four squares. After this you multiply thing by thing, that is to say, one of the portions by itself. This is a square, which is equal to forty things minus four squares. Reduce it now by the four squares, and add them to the one square. Then the equation is: forty things are equal to five squares; and one square will be equal to eight roots, that is, sixty-four; the root of this is eight, and this is one of the two portions, namely, that which is to \Fol{26}be multiplied by itself. The remainder from the ten is two, and that is the other portion. Thus the question leads you to one of the six cases, namely, that of “squares equal to roots.” Remark this.

\ShHead{H13}{Second Problem}{Second Problem}{Second Problem}
I have divided ten into two portions; I have multiplied each of the parts by itself, and afterwards ten by itself: the product of ten by itself is equal to one of the two parts multiplied by itself, and afterwards by two and seven-ninths; or equal to the other multiplied by itself, and afterwards by six and one-fourth.\Note{\NLead $\begin{aligned}[t]10^2&=x^2\times2\tfrac{7}{9}\\ 100&=x^2\times\tfrac{25}{9}\\ \tfrac{9}{25}\times100&=x^2\\ 36&=x^2\\ 6&=x\end{aligned}$}

\PgE{37}Computation: Suppose one of the parts to be thing, and the other ten minus thing. You multiply thing by itself, it is a square; then by two and seven-ninths, this makes it two squares and seven-ninths of a square. You afterwards multiply ten by ten; it is a hundred, which must be equal to two squares and seven-ninths of a square. Reduce it to one square, through division by nine twenty-fifths;\Note{\NLead $\tfrac{9}{25}=\tfrac{1}{5}\times\tfrac{4}{5}+\tfrac{1}{5}$} this being its fifth and four-fifths of its fifth, take now also the fifth and four-fifths of the fifth of a hundred; this is thirty-six, which is equal to one square. Take its root, it is six. This is one of the two portions; and accordingly the other is four. This question leads you, therefore, to one of the six cases, namely, “squares equal to numbers.”

\ShHead{H14}{Third Problem}{Third Problem}{Third Problem}
I have divided ten into two parts. I have afterwards divided the one by the other, and the quotient was four.\Note{\NLead $\begin{aligned}[t]\frac{10-x}{x}&=4\\ 10-x&=4x\\ 10&=5x\\ 2&=x\end{aligned}$}

\Fol{27}Computation: Suppose one of the two parts to be thing, the other ten minus thing. Then you divide ten minus thing by thing, in order that four may be obtained. You know that if you multiply the quotient by the divisor, the sum which was divided is restored. \PgE{38}In the present question the quotient is four and the divisor is thing. Multiply, therefore, four by thing; the result is four things, which are equal to the sum to be divided, which was ten minus thing. You now reduce it by thing, which you add to the four things. Then we have five things equal to ten; therefore one thing is equal to two, and this is one of the two portions. This question refers you to one of the six cases, namely, “roots equal to numbers.”

\ShHead{H15}{Fourth Problem}{Fourth Problem}{Fourth Problem}
I have multiplied one-third of thing and one dirhem by one-fourth of thing and one dirhem, and the product was twenty.\Note{\NLead $\begin{aligned}[t](\tfrac{1}{3}x+1)(\tfrac{1}{4}x+1)&=20\\ \tfrac{x^2}{12}+\tfrac{1}{3}x+\tfrac{1}{4}x+1&=20\\ \tfrac{x^2}{12}+\tfrac{7}{12}x&=19\\ x^2+7x&=228\\ x&=\sqrt{\tfrac{49}{4}+228}-\tfrac{7}{2}=12\end{aligned}$}

Computation: You multiply one-third of thing by one-fourth of thing; it is one-half of a sixth of a square. Further, you multiply one dirhem by one-third of thing, it is one-third of thing; and one dirhem by one-fourth of thing, it is one-fourth of thing; and one dirhem by one dirhem, it is one dirhem. The result of this is: the moiety of one-sixth of a square, and one-third of thing, and one-fourth of thing, and one dirhem, is equal to twenty dirhems. Subtract now the one dirhem from \PgE{39}these twenty dirhems, there remain nineteen dirhems, equal to the moiety of one-sixth of a square, and one-third of thing, and one-fourth of thing. Now make your square a whole one: you perform this by multiplying all that you have by twelve. Thus you have one square and seven roots, equal to two hundred and twenty-eight dirhems. Halve the number of the roots, and multiply it by itself; it is twelve and one-fourth. Add this to \Fol{28}the numbers, that is, to two hundred and twenty-eight; the sum is two hundred and forty and one quarter. Extract the root of this; it is fifteen and a half. Subtract from this the moiety of the roots, that is, three and a half, there remains twelve, which is the square required.

This question leads you to one of the cases, namely, “squares and roots equal to numbers.”

\ShHead{H16}{Fifth Problem}{Fifth Problem}{Fifth Problem}
I have divided ten into two parts; I have then multiplied each of them by itself, and when I had added the products together, the sum was fifty-eight dirhems.\Note{$\begin{aligned}[t]x^2+(10-x)^2&=58\\ 2x^2-20x+100&=58\\ x^2-10x+50&=29\\ x^2+21&=10x\\ x&=5\pm\sqrt{25-21}=5\pm2=7\text{ or }3\end{aligned}$} Computation: Suppose one of the two parts to be thing, and the other ten minus thing. Multiply ten minus thing by itself; it is a hundred and a square minus twenty things. Then multiply thing by thing; it \PgE{40}is a square. Add both together. The sum is a hundred, plus two squares minus twenty things, which are equal to fifty-eight dirhems. Take now the twenty negative things from the hundred and the two squares, and add them to fifty-eight; then a hundred, plus two squares, are equal to fifty-eight dirhems and twenty things. Reduce this to one square, by taking the moiety of all you have. It is then: fifty dirhems and a square, which are equal to twenty-nine dirhems and ten things. Then reduce this, by taking twenty-nine from fifty; there remains twenty-one and a square, equal to ten things. Halve the number of the roots, it is five; multiply this by itself, it is twenty-five; take from this the twenty-one which are connected with the square, the remainder \Fol{29}is four. Extract the root, it is two. Subtract this from the moiety of the roots, namely, from five, there remains three. This is one of the portions; the other is seven. This question refers you to one of the six cases, namely “squares and numbers equal to roots.”

\ShHead{H17}{Sixth Problem}{Sixth Problem}{Sixth Problem}
I have multiplied one-third of a root by one-fourth of a root, and the product is equal to the root and twenty-four dirhems.\Note{\NLead $\begin{aligned}[t]\tfrac{x}{3}\times\tfrac{x}{4}&=x+24\\ \tfrac{x^2}{12}&=x+24\\ x^2&=12x+288\\ x&=6+\sqrt{36+288}=6+18=24\end{aligned}$}

\PgE{41}Computation: Call the root thing; then one-third of thing is multiplied by one-fourth of thing; this is the moiety of one-sixth of the square, and is equal to thing and twenty-four dirhems. Multiply this moiety of one-sixth of the square by twelve, in order to make your square a whole one, and multiply also the thing by twelve, which yields twelve things and also four-and-twenty by twelve: the product of the whole will be two hundred and eighty-eight dirhems and twelve roots, which are equal to one square. The moiety of the roots is six. Multiply this by itself, and add it to two hundred and eighty-eight, it will be three hundred and twenty-four. Extract the root from this, it is eighteen; add this to the moiety of the roots, which was six; the sum is twenty-four, and this is the square sought for. This question refers you to one of the six cases, namely, “roots and numbers equal to squares.”

\ChHead{H18}{Various questions}{Various questions}{Various questions}
\Fol{30}If a person puts such a question to you as: “I have divided ten into two parts, and multiplying one of these by the other, the result was twenty-one;”\Note{$\begin{aligned}[t](10-x)x&=21\\ 10x-x^2&=21\end{aligned}$\NPar which is to be reduced to\[\begin{aligned}x^2+21&=10x\\ x&=5\pm\sqrt{25-21}=5\pm2\end{aligned}\]} then \PgE{42}you know that one of the two parts is thing, and the other ten minus thing. Multiply, therefore, thing by ten minus thing; then you have ten things minus a square, which is equal to twenty-one. Separate the square from the ten things, and add it to the twenty-one. Then you have ten things, which are equal to twenty-one dirhems and a square. Take away the moiety of the roots, and multiply the remaining five by itself; it is twenty-five. Subtract from this the twenty-one which are connected with the square; the remainder is four. Extract its root, it is two. Subtract this from the moiety of the roots, namely, five; there remain three, which is one of the two parts. Or, if you please, you may add the root of four to the moiety of the roots; the sum is seven, which is likewise one of the parts. This is one of the problems which may be resolved by addition and subtraction.

If the question be: “I have divided ten into two parts, and having multiplied each part by itself, I have subtracted the smaller from the greater, and the remainder was forty;”\Note{$\begin{aligned}[t](10-x)^2-x^2&=40\\ 100-20x&=40\\ 100&=20x+40\\ 60&=20x\\ 3&=x\end{aligned}$} then the computation is—you multiply ten \Fol{31}minus thing by itself, it is a hundred plus one square minus twenty things; and you also multiply thing by \PgE{43}thing, it is one square. Subtract this from a hundred and a square minus twenty things, and you have a hundred, minus twenty things, equal to forty dirhems. Separate now the twenty things from a hundred, and add them to the forty; then you have a hundred, equal to twenty things and forty dirhems. Subtract now forty from a hundred; there remains sixty dirhems, equal to twenty things: therefore one thing is equal to three, which is one of the two parts.

If the question be: “I have divided ten into two parts, and having multiplied each part by itself, I have put them together, and have added to them the difference of the two parts previously to their multiplication, and the amount of all this is fifty-four;”\Note{\NLead $\begin{aligned}[t](10-x)^2+x^2+(10-x)-x&=54\\ 100-20x+2x^2+10-2x&=54\\ 110-22x+2x^2&=54\\ 55-11x+x^2&=27\\ x^2+28&=11x\\ x&=\tfrac{11}{2}\pm\sqrt{\tfrac{121}{4}-28}=\frac{11\pm3}{2}=7\text{ or }4\end{aligned}$} then the computation is this: You multiply ten minus thing by itself; it is a hundred and a square minus twenty things. Then multiply also the other thing of the ten by itself; it is one square. Add this together, it will be a hundred plus two squares minus twenty things. It was stated that the difference of the two parts before multiplication should be added to them. You say, therefore, the difference between them is ten minus two things. \PgE{44}The result is a hundred and ten and two squares minus twenty-two things, which are equal to fifty-four dirhems. Having reduced and equalized this, you may say, a hundred and ten dirhems and two squares are equal to fifty-four dirhems and twenty-two things. Reduce now the two squares to one square, by taking the moiety of all you have. Thus it becomes fifty-five dirhems and a square, equal to twenty-seven dirhems and eleven things. Subtract twenty-seven from fifty-five, there remain \Fol{32}twenty-eight dirhems and a square, equal to eleven things. Halve now the things, it will be five and a half; multiply this by itself, it is thirty and a quarter. Subtract from it the twenty-eight which are combined with the square, the remainder is two and a fourth. Extract its root, it is one and a half. Subtract this from the moiety of the roots, there remain four, which is one of the two parts.

If one say, “I have divided ten into two parts; and have divided the first by the second, and the second by the first, and the sum of the quotient is two dirhems and one-sixth;”\Note{\NLead $\begin{aligned}[t]\frac{10-x}{x}+\frac{x}{10-x}&=2\tfrac{1}{6}\\ 100+2x^2-20x&=x(10-x)\times2\tfrac{1}{6}=21\tfrac{2}{3}x-2\tfrac{1}{6}x^2\\ 100+4\tfrac{1}{6}x^2&=41\tfrac{2}{3}x\\ 24+x^2&=10x\\ x&=5\pm\sqrt{25-24}=5\pm1=4\text{ or }6\end{aligned}$} then the computation is this: If you multiply each part by itself, and add the products together, then their sum is equal to one of the parts \PgE{45}multiplied by the other, and again by the quotient which is two and one-sixth. Multiply, therefore, ten less thing by itself; it is a hundred and a square less twenty things. Multiply thing by thing; it is one square. Add this together; the sum is a hundred plus two squares less twenty things, which is equal to thing multiplied by ten less thing; that is, to ten things less a square, multiplied by the sum of the quotients arising from the division of the two parts, namely, two and one-sixth. We have, therefore, twenty-one things and two-thirds of thing less two squares and one-sixth, equal to a hundred plus two squares less twenty things. Reduce this by adding the two squares and one-sixth to a hundred plus two squares less twenty things, and add the twenty negative things from the hundred plus the two squares to the twenty-one things and two-thirds of \Fol{33}thing. Then you have a hundred plus four squares and one-sixth of a square, equal to forty-one things and two-thirds of thing. Now reduce this to one square. You know that one square is obtained from four squares and one-sixth, by taking a fifth and one-fifth of a fifth.\Note{\NLead $4\tfrac{1}{6}=\tfrac{25}{6}$, and $\tfrac{6}{25}=\tfrac{1}{5}+\tfrac{1}{5}\times\tfrac{1}{5}$} Take, therefore, the fifth and one-fifth of a fifth of all that you have. Then it is twenty-four and a square, equal to ten roots; because ten is one-fifth and one-fifth of the fifth of the forty-one things and two-thirds of a thing. Now halve the roots; it gives five. Multiply this \PgE{46}by itself; it is five-and-twenty. Subtract from this the twenty-four, which are connected with the square; the remainder is one. Extract its root; it is one. Subtract this from the moiety of the roots, which is five. There remains four, which is one of the two parts.

Observe that, in every case, where any two quantities whatsoever are divided, the first by the second and the second by the first, if you multiply the quotient of the one division by that of the other, the product is always one.\Note{\NLead $\frac{a}{b}\times\frac{b}{a}=1$}

If some one say: “You divide ten into two parts; multiply one of the two parts by five, and divide it by the other: then take the moiety of the quotient, and add this to the product of the one part, multiplied by five; the sum is fifty dirhems;”\Note{\NLead $\begin{aligned}[t]\frac{5x}{2(10-x)}+5x&=50\\ \frac{x}{2(10-x)}+x&=10\\ x^2+100&=20\tfrac{1}{2}x\\ x&=\tfrac{41}{4}-\tfrac{9}{4}=8\end{aligned}$} then the computation is this: Take thing, and multiply it by five. This is now to be divided by the remainder of the ten, that is, by ten less thing; and of the quotient the moiety is to be taken. \Fol{34}You know that if you divide five things by ten less thing, and take the moiety of the quotient, the result is \PgE{47}the same as if you divide the moiety of five things by ten less thing. Take, therefore, the moiety of five things; it is two things and a half: and this you require to divide by ten less thing. Now these two things and a half, divided by ten less thing, give a quotient which is equal to fifty less five things: for the question states: add this (the quotient) to the one part multiplied by five, the sum will be fifty. You have already observed, that if the quotient, or the result of the division, be multiplied by the divisor, the dividend, or capital to be divided, is restored. Now, your capital, in the present instance, is two things and a half. Multiply, therefore, ten less thing by fifty less five things. Then you have five hundred dirhems and five squares less a hundred things, which are equal to two things and a half. Reduce this to one square. Then it becomes a hundred dirhems and a square less twenty things, equal to the moiety of thing. Separate now the twenty things from the hundred dirhems and square, and add them to the half thing. Then you have a hundred dirhems and a square, equal to twenty things and a half. Now halve the things, multiply the moiety by itself, subtract from this the hundred, extract the root of the remainder, and subtract this from the moiety of the roots, which is ten and one-fourth: the remainder is eight; and this is one of the portions.

If some one say: “You divide ten into two parts: multiply the one by itself; it will be equal to the other \PgE{48}taken eighty-one times.”\Note{\NLead $\begin{aligned}[t](10-x)^2&=81x\\ 100-20x+x^2&=81x\\ x^2+100&=101x\\ x&=\tfrac{101}{2}-\sqrt{\tfrac{101^2}{4}-100}=50\tfrac{1}{2}-49\tfrac{1}{2}=1\end{aligned}$} Computation: You say, ten less thing, multiplied by itself, is a hundred plus a \Fol{35}square less twenty things, and this is equal to eighty-one things. Separate the twenty things from a hundred and a square, and add them to eighty-one. It will then be a hundred plus a square, which is equal to a hundred and one roots. Halve the roots; the moiety is fifty and a half. Multiply this by itself, it is two thousand five hundred and fifty and a quarter. Subtract from this one hundred; the remainder is two thousand four hundred and fifty and a quarter. Extract the root from this; it is forty-nine and a half. Subtract this from the moiety of the roots, which is fifty and a half. There remains one, and this is one of the two parts.

If some one say: “I have purchased two measures of wheat or barley, each of them at a certain price. I afterwards added the expences, and the sum was equal to the difference of the two prices, added to the difference of the measures.”\Note{\NLead The purchaser does not make a clear enunciation of the terms of his bargain. He intends to say, “I bought $m$ bushels of wheat, and $n$ bushels of barley, and the wheat was $r$ times dearer than the barley. The sum I expended was equal to the difference in the quantities, added to the difference in the prices of the grain.”\NPar If $x$ is the price of the barley, $rx$ is the price of the wheat; whence, $mrx+nx=(m-n)+(rx-x)$; $\therefore x=\tfrac{m-n}{mr+n+r-1}$ and the sum expended is $\tfrac{(mr+n)\times(m-n)}{mr+n+r-1}$.}

\PgE{49}Computation: Take what numbers you please, for it is indifferent; for instance, four and six. Then you say: I have bought each measure of the four for thing; and accordingly you multiply four by thing, which gives four things; and I have bought the six, each for the moiety of thing, for which I have bought the four; or, if you please, for one-third, or one-fourth, or for any other quota of that price, for it is indifferent. Suppose that you have bought the six measures for the moiety of thing, then you multiply the moiety of thing by six; this gives three things. Add them to the four things; the sum is seven things, which must be equal to the difference of the two quantities, which is two measures, plus the difference of the two prices, which is a moiety of thing. You have, therefore, seven things, equal to two and a moiety of thing. Remove, now, this moiety of thing, by subtracting it from the seven things. \Fol{36}There remain six things and a half, equal to two dirhems: consequently, one thing is equal to four-thirteenths of a dirhem. The six measures were bought, each at one-half of thing; that is, at two-thirteenths of a dirhem. Accordingly, the expenses amount to eight-and-twenty thirteenths of a dirhem, and this sum is equal to the difference of the two quantities; namely, \PgE{50}the two measures, the arithmetical equivalent for which is six-and-twenty thirteenths, added to the difference of the two prices, which is two-thirteenths: both differences together being likewise equal to twenty-eight parts.

If he say: “There are two numbers,\Note{\NLead In the original, “squares.” The word square is used in the text to signify either, 1st, a square, properly so called, fractional or integral; 2d, a rational integer, not being a square number; 3d, a rational fraction, not being a square; 4th, a quadratic surd, fractional or integral.} the difference of which is two dirhems. I have divided the smaller by the larger, and the quotient was just half a dirhem.”\Note{\NLead $\begin{aligned}[t]\frac{x}{x+2}&=\tfrac{1}{2}\\ x&=\frac{x+2}{2}=\frac{x}{2}+1\\ \tfrac{x}{2}&=1\text{ and }x+2=4\end{aligned}$} Suppose one of the two numbers\NoteAgain{87} to be thing, and the other to be thing plus two dirhems. By the division of thing by thing plus two dirhems, half a dirhem appears as quotient. You have already observed, that by multiplying the quotient by the divisor, the capital which you divided is restored. This capital, in the present case, is thing. Multiply, therefore, thing and two dirhems by half a dirhem, which is the quotient; the product is half one thing plus one dirhem; this is equal to thing. Remove, now, half a thing on account \PgE{51}of the other half thing; there remains one dirhem, equal to half a thing. Double it, then you have one thing, equal to two dirhems. Consequently, the other number\Note{“Square” in the original.} is four.

If some one say: “I have divided ten into two parts; I have multiplied the one by ten and the other by itself, and the products were the same;”\Note{$\begin{aligned}[t]10x&=(10-x)^2=100-20x+x^2\\ x&=15-\sqrt{225-100}=15-\sqrt{125}\end{aligned}$} then the computation is this: You multiply thing by ten; it is ten things. \Fol{37}Then multiply ten less thing by itself; it is a hundred and a square less twenty things, which is equal to ten things. Reduce this according to the rules, which I have above explained to you.

In like manner, if he say: “I have divided ten into two parts; I have multiplied one of the two by the other, and have then divided the product by the difference of the two parts before their multiplication, and the result of this division is five and one-fourth;”\Note{\NLead $\begin{aligned}[t]\frac{x(10-x)}{10-2x}&=5\tfrac{1}{4}\\ 10x-x^2&=52\tfrac{1}{2}-10\tfrac{1}{2}x\\ 20\tfrac{1}{2}x&=x^2+52\tfrac{1}{2}\\ x&=10\tfrac{1}{4}-7\tfrac{1}{4}=3\end{aligned}$} the computation will be this: You subtract thing from ten; there remain ten less thing. Multiply the one by the other, it is ten things less a square. This is the product of the multiplication of one of the two parts by the other. At \PgE{52}present you divide this by the difference between the two parts, which is ten less two things. The quotient of this division is, according to the statement, five and a fourth. If, therefore, you multiply five and one-fourth by ten less two things, the product must be equal to the above amount, obtained by multiplication, namely, ten things less one square. Multiply now five and one-fourth by ten less two things. The result is fifty-two dirhems and a half less ten roots and a half, which is equal to ten roots less a square. Separate now the ten roots and a half from the fifty-two dirhems, and add them to the ten roots less a square; at the same time separate this square from them, and add it to the fifty-two dirhems and a half. Thus you find twenty roots and a half, equal to fifty-two dirhems and a half and one square. Now continue reducing it, conformably to the rules explained at the commencement of this book.

\Fol{38}If the question be: “There is a square, two-thirds of one-fifth of which are equal to one-seventh of its root;” then the square is equal to one root and half a seventh of a root; and the root consists of fourteen-fifteenths of the square.\Note{\NLead $\begin{aligned}[t]\tfrac{2}{3}\times\tfrac{1}{5}x^2&=\tfrac{x}{7}\\ x^2&=7\tfrac{1}{2}\times\tfrac{x}{7}=1\tfrac{1}{14}x\\ x&=1\tfrac{1}{14}\\ x^2&=1\tfrac{29}{196}\\ \tfrac{2}{15}x^2&=\tfrac{30}{196}=\tfrac{x}{7}\end{aligned}$} The computation is this: You \PgE{53}multiply two-thirds of one-fifth of the square by seven and a half, in order that the square may be completed. Multiply that which you have already, namely, one-seventh of its root, by the same. The result will be, that the square is equal to one root and half a seventh of the root; and the root of the square is one and a half seventh; and the square is one and twenty-nine one hundred and ninety-sixths of a dirhem. Two-thirds of the fifth of this are thirty parts of the hundred and ninety-six parts. One-seventh of its root is likewise thirty parts of a hundred and ninety-six.

If the instance be: “Three-fourths of the fifth of a square are equal to four-fifths of its root,”\Note{\NLead $\begin{aligned}[t]\tfrac{3}{4}\times\tfrac{1}{5}x^2&=\tfrac{4}{5}x\\ \frac{3\tfrac{3}{4}}{20}x,\text{ or }\tfrac{15}{80}x,\text{ or }\tfrac{3}{16}x&=1\\ \therefore x&=\tfrac{16}{3}=5\tfrac{1}{3}\end{aligned}$} then the computation is this: You add one-fifth to the four-fifths, in order to complete the root. This is then equal to three and three-fourths of twenty parts, that is, to fifteen eightieths of the square. Divide now eighty by fifteen; the quotient is five and one-third. This is the root of the square, and the square is twenty-eight and four-ninths.

If some one say: “What is the amount of a square-root,\Note{“Square” in the original.} which, when multiplied by four times itself, \PgE{54}amounts to twenty?”\Note{$\begin{aligned}[t]4x^2&=20\\ x&=\sqrt{5}\end{aligned}$} the answer is this: If you multiply it by itself it will be five: it is therefore the root of five.

If somebody ask you for the amount of a square-root,\Note{“Square” in the original.} which when multiplied by its third amounts to ten,\Note{\NLead $\begin{aligned}[t]x\times\tfrac{x}{3}&=10\\ x^2&=30\\ x&=\sqrt{30}\end{aligned}$} the solution is, that when multiplied by itself it will amount to thirty; and it is consequently the root of thirty.

\Fol{39}If the question be: “To find a quantity,\NoteAgain{96} which when multiplied by four times itself, gives one-third of the first quantity as product,”\Note{\NLead $\begin{aligned}[t]x\times4x&=\tfrac{x}{3}\\ x&=\tfrac{1}{12}\end{aligned}$} the solution is, that if you multiply it by twelve times itself, the quantity itself must re-appear: it is the moiety of one moiety of one-third.

If the question be: “A square, which when multiplied by its root gives three times the original square as product,”\Note{$\begin{aligned}[t]x^2\times x&=3x^2\\ x&=3\end{aligned}$} then the solution is: that if you multiply the root by one-third of the square, the original square is \PgE{55}restored; its root must consequently be three, and the square itself nine.

If the instance be: “To find a square, four roots of which, multiplied by three roots, restore the square with a surplus of forty-four dirhems,”\Note{$\begin{aligned}[t]4x\times3x&=x^2+44\\ 11x^2&=44\\ x^2&=4\\ x&=2\end{aligned}$} then the solution is: that you multiply four roots by three roots, which gives twelve squares, equal to a square and forty-four dirhems. Remove now one square of the twelve on account of the one square connected with the forty-four dirhems. There remain eleven squares, equal to forty-four dirhems. Make the division, the result will be four, and this is the square.

If the instance be: “A square, four of the roots of which multiplied by five of its roots produce twice the square, with a surplus of thirty-six dirhems;”\Note{$\begin{aligned}[t]4x\times5x&=2x^2+36\\ 18x^2&=36\\ x^2&=2\end{aligned}$} then the solution is: that you multiply four roots by five roots, which gives twenty squares, equal to two squares and thirty-six dirhems. Remove two squares from the twenty on account of the other two. The remainder is eighteen squares, equal to thirty-six dirhems. Divide now thirty-six dirhems by eighteen; the quotient is two, and this is the square. \PgE{56}\Fol{40}In the same manner, if the question be: “A square, multiply its root by four of its roots, and the product will be three times the square, with a surplus of fifty dirhems.”\Note{$\begin{aligned}[t]4x^2&=3x^2+50\\ x^2&=50\end{aligned}$} Computation: You multiply the root by four roots, it is four squares, which are equal to three squares and fifty dirhems. Remove three squares from the four; there remains one square, equal to fifty dirhems. One root of fifty, multiplied by four roots of the same, gives two hundred, which is equal to three times the square, and a residue of fifty dirhems.

If the instance be: “A square, which when added to twenty dirhems, is equal to twelve of its roots,”\Note{$\begin{aligned}[t]x^2+20&=12x\\ x&=6\pm\sqrt{36-20}=6\pm4=10\text{ or }2\end{aligned}$} then the solution is this: You say, one square and twenty dirhems are equal to twelve roots. Halve the roots and multiply them by themselves; this gives thirty-six. Subtract from this the twenty dirhems, extract the root from the remainder, and subtract it from the moiety of the roots, which is six. The remainder is the root of the square: it is two dirhems, and the square is four.

If the instance be: “To find a square, of which if one-third be added to three dirhems, and the sum be subtracted from the square, the remainder multiplied by \PgE{57}itself restores the square;”\Note{\NLead $\begin{aligned}[t]\left[x-(\tfrac{x}{3}+3)\right]^2&=x\\ \text{or }\left[\tfrac{2x}{3}-3\right]^2&=x\\ \tfrac{4x^2}{9}+9&=5x\\ x^2+20\tfrac{1}{4}&=11\tfrac{1}{4}x\\ x&=9,\text{ or }2\tfrac{1}{4}\end{aligned}$} then the computation is this: If you subtract one-third and three dirhems from the square, there remain two-thirds of it less three dirhems. This is the root. Multiply therefore two-thirds of thing less three dirhems by itself. You say two-thirds by two-thirds is four ninths of a square; and less two-thirds by three dirhems is two roots: and again two-thirds by three dirhems is two roots; and less three \Fol{41}dirhems by less three dirhems is nine dirhems. You have, therefore, four-ninths of a square and nine dirhems less four roots, which are equal to one root. Add the four roots to the one root, then you have five roots, which are equal to four-ninths of a square and nine dirhems. Complete now your square; that is, multiply the four-ninths of a square by two and a fourth, which gives one square; multiply likewise the nine dirhems by two and a quarter; this gives twenty and a quarter; finally, multiply the five roots by two and a quarter; this gives eleven roots and a quarter. You have, therefore, a square and twenty dirhems and a quarter, equal to eleven roots and a quarter. Reduce this according to what I taught you about halving the roots.

\PgE{58}If the instance be: “To find a number,\Note{“Square” in the original.} one-third of which, when multiplied by one-fourth of it, restores the \NoteAgain{105}number,”\Note{\NLead $\begin{aligned}[t]\tfrac{x}{3}\times\tfrac{x}{4}&=x\\ x^2&=12x\\ x&=12\end{aligned}$} then the computation is: You multiply one-third of thing by one-fourth of thing, this gives one-twelfth of a square, equal to thing, and the square is equal to twelve things, which is the root of one hundred and forty-four.

If the instance be: “A number,\NoteAgain{105} one-third of which and one dirhem multiplied by one-fourth of it and two dirhems restore the number,\NoteAgain{105} with a surplus of thirteen dirhems;”\Note{\NLead $\begin{aligned}[t](\tfrac{x}{3}+1)\times(\tfrac{x}{4}+2)&=x+13\\ \tfrac{x^2}{12}+\tfrac{11}{12}x+2&=x+13\\ \tfrac{x^2}{12}&=\tfrac{x}{12}+11\\ x^2&=x+132\\ x&=\tfrac{1}{2}+\tfrac{23}{2}=12\end{aligned}$} then the computation is this: You multiply one-third of thing by one-fourth of thing, this gives half one-sixth of a square; and you multiply two dirhems by one-third of thing, this gives two-thirds of a root; and one dirhem by one-fourth of thing gives one-fourth of a root; and one dirhem by two dirhems gives two dirhems. This altogether is one-twelfth of a square and two dirhems and eleven-\Fol{42}twelfths of a thing, equal to thing and thirteen dir\PgE{59}hems. Remove now two dirhems from thirteen, on account of the other two dirhems, the remainder is eleven dirhems. Remove then the eleven-twelfths of a root from the one (root on the opposite side), there remains one-twelfth of a root and eleven dirhems, equal to one-twelfth of a square. Complete the square: that is, multiply it by twelve, and do the same with all you have. The product is a square, which is equal to a hundred and thirty-two dirhems and one root. Reduce this, according to what I have taught you, it will be right.

If the instance be: “A dirhem and a half to be divided among one person and certain persons, so that the share of the one person be twice as many dirhems as there are other persons;”\Note{\NLead The enunciation in the original is faulty, and I have altered it to correspond with the computation. But in the computation, $x$, the number of persons, is fractional! I am unable to correct the passage satisfactorily.} then the Computation is this:\Note{\NLead $\begin{aligned}[t]\frac{1\tfrac{1}{2}}{1+x}&=2x\\ x^2+x&=\tfrac{3}{4}\\ x&=1-\tfrac{1}{2}\\ x&=\tfrac{1}{2}\end{aligned}$} You say, the one person and some persons are one and thing: it is the same as if the question had been one dirhem and a half to be divided by one and thing, and the share of one person to be equal to two things. Multiply, therefore, two things by one and \PgE{60}thing; it is two squares and two things, equal to one dirhem and a half. Reduce them to one square: that is, take the moiety of all you have. You say, therefore, one square and one thing are equal to three-fourths of a dirhem. Reduce this, according to what I have taught you in the beginning of this work.

If the instance be: “A number,\Note{“Square” in the original.} you remove one-third of it, and one-fourth of it, and four dirhems: then you multiply the remainder by itself, and the number,\NoteAgain{110} is restored, with a surplus of twelve dirhems:”\Note{\NLead $\begin{aligned}[t](x-\tfrac{1}{3}x-\tfrac{1}{4}x-4)^2&=x+12\\ (\tfrac{5}{12}x-4)^2&=x+12\\ \tfrac{25}{144}x^2+16-3\tfrac{1}{3}x&=x+12\\ \tfrac{25}{144}x^2+4&=4\tfrac{1}{3}x\\ x^2+23\tfrac{1}{25}&=24\tfrac{24}{25}x\\ \surd\left[\left(\frac{24\tfrac{24}{25}}{2}\right)^2-23\tfrac{1}{25}\right]+\frac{24\tfrac{24}{25}}{2}&=x\\ 11\tfrac{13}{25}+12\tfrac{12}{25}&=24=x\end{aligned}$} then the computation is this: You take thing, and subtract from it one-third and one-fourth; there remain five-twelfths of thing. Subtract from this four dirhems: \Fol{43}the remainder is five-twelfths of thing less four dirhems. Multiply this by itself. Thus the five parts become five-and-twenty parts; and if you multiply twelve by itself, it is a hundred and forty-four. This makes, therefore, five and twenty hundred and forty-fourths of a square. Multiply then the four dirhems twice by the five-twelfths; this gives forty parts, every twelve of which make one root (forty-twelfths); finally, the four \PgE{61}multiplied by four dirhems, give sixteen dirhems to be added. The forty-twelfths are equal to three roots and one-third of a root, to be subtracted. The whole product is, therefore, twenty-five-hundred-and-forty-fourths of a square and sixteen dirhems less three roots and one-third of a root, equal to the original number,\Note{“Square” in the original.} which is thing and twelve dirhems. Reduce this, by adding the three roots and one-third to the thing and twelve dirhems. Thus you have four roots and one-third of a root and twelve dirhems. Go on balancing, and subtract the twelve (dirhems) from sixteen; there remain four dirhems and five-and-twenty-hundred-and-forty-fourths of a square, equal to four roots and one-third. Now it is necessary to complete the square. This you can accomplish by multiplying all you have by five and nineteen twenty-fifths. Multiply, therefore, the twenty-five-one-hundred-and-forty-fourths of a square by five and nineteen twenty-fifths. \Fol{44}This gives a square. Then multiply the four dirhems by five and nineteen twenty-fifths; this gives twenty-three dirhems and one twenty-fifth. Then multiply four roots and one-third by five and nineteen twenty-fifths; this gives twenty-four roots and twenty-four twenty-fifths of a root. Now halve the number of the roots: the moiety is twelve roots and twelve twenty-fifths of a root. Multiply this by itself. It is one hundred-and-fifty-five dirhems and four hundred-and-\PgE{62}sixty-nine six-hundred-and-twenty-fifths. Subtract from this the twenty-three dirhems and the one twenty-fifth connected with the square. The remainder is one-hundred-and-thirty-two and four-hundred-and-forty six-hundred-and-twenty-fifths. Take the root of this: it is eleven dirhems and thirteen twenty-fifths. Add this to the moiety of the roots, which was twelve dirhems and twelve twenty-fifths. The sum is twenty-four. It is the number\Note{“Square” in the original.} which you sought. When you subtract its third and its fourth and four dirhems, and multiply the remainder by itself, the number\NoteAgain{113} is restored, with a surplus of twelve dirhems.

If the question be: “To find a square-root,\NoteAgain{113} which, when multiplied by two-thirds of itself, amounts to \Fol{45}five;”\Note{\NLead $\begin{aligned}[t]x\times\tfrac{2}{3}x&=5\\ \tfrac{2}{3}x^2&=5\\ x^2&=7\tfrac{1}{2}\\ x&=\sqrt{7\tfrac{1}{2}}\end{aligned}$} then the computation is this: You multiply one thing by two-thirds of thing; the product is two-thirds of square, equal to five. Complete it by adding its moiety to it, and add to five likewise its moiety. Thus you have a square, equal to seven and a half. Take its root; it is the thing which you required, and which, when multiplied by two-thirds of itself, is equal to five.

If the instance be: “Two numbers,\Note{“Squares” in the original.} the difference \PgE{63}of which is two dirhems; you divide the small one by the great one, and the quotient is equal to half a dirhem;”\Note{\NLead $\begin{aligned}[t]\frac{x}{x+2}&=\tfrac{1}{2}\\ \tfrac{1}{2}x+1&=x\\ \tfrac{1}{2}x&=1\\ x&=2,\ x+2=4\end{aligned}$} then the computation is this: Multiply thing and two dirhems by the quotient, that is a half. The product is half a thing and one dirhem, equal to thing. Remove now half a thing on account of the half thing on the other side. The remainder is one dirhem, equal to half a thing. Double it: then you have thing, equal to two dirhems. This is one of the two numbers,\Note{“Squares” in the original.} and the other is four.

Instance: “You divide one dirhem amongst a certain number of men, which number is thing. Now you add one man more to them, and divide again one dirhem amongst them; the quota of each is then one-sixth of a dirhem less than at the first time.”\Note{\NLead $\begin{aligned}[t]\tfrac{1}{x}-\frac{1}{x+1}&=\tfrac{1}{6}\\ 1&=\frac{x(x+1)}{6}\\ x^2+x&=6\\ \sqrt{[\tfrac{1}{2}]^2+6}-\tfrac{1}{2}&=x=2\end{aligned}$} Computation: You multiply the first number of men, which is thing, by the difference of the share for each of the other number. Then multiply the product by the first and second number of men, and divide the product by the \PgE{64}difference of these two numbers. Thus you obtain the sum which shall be divided. Multiply, therefore, the first number of men, which is thing, by the one-sixth, which is the difference of the shares; this gives one-sixth of root. Then multiply this by the original number of the men, and that of the additional one, that is to say, by thing plus one. The product is one-sixth of square and one-sixth of root divided by one \Fol{46}dirhem, and this is equal to one dirhem. Complete the square which you have through multiplying it by six. Then you have a square and a root equal to six dirhems. Halve the root and multiply the moiety by itself, it is one-fourth. Add this to the six; take the root of the sum and subtract from it the moiety of the root, which you have multiplied by itself, namely, a half. The remainder is the first number of men; which in this instance is two.

If the instance be: “To find a square-root,\Note{“Square” in the original.} which when multiplied by two-thirds of itself amounts to five:”\Note{\NLead $\begin{aligned}[t]\tfrac{2}{3}x^2&=5\\ x^2&=7\tfrac{1}{2}\\ x&=\sqrt{7\tfrac{1}{2}}\\ \sqrt{7\tfrac{1}{2}}\times\tfrac{2}{3}\sqrt{7\tfrac{1}{2}}&=5\\ \sqrt{\tfrac{4}{9}\times7\tfrac{1}{2}}&=\sqrt{3\tfrac{1}{3}}=\tfrac{2}{3}\sqrt{7\tfrac{1}{2}}\\ \sqrt{3\tfrac{1}{3}\times7\tfrac{1}{2}}&=\sqrt{25}=5\end{aligned}$} then the computation is this: If you multiply it by itself, it gives seven and a half. Say, therefore, \PgE{65}it is the root of seven and a half multiplied by two-thirds of the root of seven and a half. Multiply then two-thirds by two-thirds, it is four-ninths; and four-ninths multiplied by seven and a half is three and a third. The root of three and a third is two-thirds of the root of seven and a half. Multiply three and a third by seven and a half; the product is twenty-five, and its root is five.

If the instance be: “A square multiplied by three of its roots is equal to five times the original square;”\Note{\NLead $\begin{aligned}[t]x^2\times3x&=5x^2\\ x^2\times x&=1\tfrac{2}{3}x^2\\ x&=1\tfrac{2}{3}\\ x^2&=2\tfrac{7}{9}\end{aligned}$} then this is the same as if it had been said, a square, which when multiplied by its root, is equal to the first square and two-thirds of it. Then the root of the square is one and two-thirds, and the square is two dirhems and seven-ninths.

If the instance be: “Remove one-third from a square, then multiply the remainder by three roots of the first square, and the first square will be restored.”\Note{\NLead $\begin{aligned}[t](x^2-\tfrac{1}{3}x^2)\times3x&=x^2\ \therefore\ \tfrac{2}{3}x^2\times3x=x^2\\ x^2\times3x&=1\tfrac{1}{2}x^2\\ x&=\tfrac{1}{2}\ \therefore\ x^2=\tfrac{1}{4}\end{aligned}$} Computation: If you multiply the first square, before \Fol{47}removing two-thirds from it, by three roots of the same, then it is one square and a half; for according to the statement two-thirds of it multiplied by three \PgE{66}roots give one square; and, consequently, the whole of it multiplied by three roots of it gives one square and a half. This entire square, when multiplied by one root, gives half a square; the root of the square must therefore be a half, the square one-fourth, two-thirds of the square one-sixth, and three roots of the square one and a half. If you multiply one-sixth by one and a half, the product is one-fourth, which is the square.

Instance: “A square; you subtract four roots of the same, then take one-third of the remainder; this is equal to the four roots.” The square is two hundred and fifty-six.\Note{\NLead $\begin{aligned}[t]\frac{x^2-4x}{3}&=4x\\ x^2-4x&=12x\\ x^2&=16x\\ x&=16\ \therefore\ x^2=256\end{aligned}$} Computation: You know that one-third of the remainder is equal to four roots; consequently, the whole remainder must be twelve roots; add to this the four roots; the sum is sixteen, which is the root of the square.

Instance: “A square; you remove one root from it; and if you add to this root a root of the remainder, the sum is two dirhems.”\Note{\NLead $\begin{aligned}[t]\sqrt{x^2-x}+x&=2\\ \sqrt{x^2-x}&=2-x\\ x^2-x&=4+x^2-4x\\ x^2+3x&=4+x^2\\ 3x&=4\\ x&=1\tfrac{1}{3}\end{aligned}$} Then, this is the root of a \PgE{67}square, which, when added to the root of the same square, less one root, is equal to two dirhems. Subtract from this one root of the square, and subtract also from the two dirhems one root of the square. Then two dirhems less one root multiplied by itself is four dirhems and one square less four roots, and this is equal to a square less one root. Reduce it, and you find a square and four dirhems, equal to a square and three roots. Remove square by square; there remain three roots, equal to four dirhems; consequently, one root is equal to one dirhem and one-third. This is the root of the square, and the square is one dirhem and seven-ninths \Fol{48}of a dirhem.

Instance: “Subtract three roots from a square, then multiply the remainder by itself, and the square is restored.”\Note{$\begin{aligned}[t](x^2-3x)^2&=x^2\\ x^2-3x&=x\\ x^2&=4x\\ x&=4\end{aligned}$} You know by this statement that the remainder must be a root likewise; and that the square consists of four such roots; consequently, it must be sixteen.

\ChHead{H19}{\PgE{68}On mercantile transactions}{On mercantile transactions}{On mercantile transactions}
You know that all mercantile transactions of people, such as buying and selling, exchange and hire, comprehend always two notions and four numbers, which are stated by the enquirer; namely, measure and price, and quantity and sum. The number which expresses the measure is inversely proportionate to the number which expresses the sum, and the number of the price inversely proportionate to that of the quantity. Three of these four numbers are always known, one is unknown, and this is implied when the person inquiring says \emph{how much?} and it is the object of the question. The computation in such instances is this, that you try the three given numbers; two of them must necessarily be inversely proportionate the one to the other. Then you multiply these two proportionate numbers by each other, and you divide the product by the third given number, the proportionate of which is unknown. The quotient of this division is the unknown number, which the inquirer asked for; and it is inversely proportionate to the divisor.\Note{\NLead If $a$ is given for $b$, and $A$ for $B$, then $a:b::A:B$ or $aB=bA\therefore a=\tfrac{bA}{B}$ and $b=\tfrac{aB}{A}$.}

\emph{Examples.—For the first case:} If you are told, “ten \Fol{49}for six, how much for four?” then \emph{ten} is the measure; \PgE{69}\emph{six} is the price; the expression \emph{how much} implies the unknown number of the quantity; and \emph{four} is the number of the sum. The number of the measure, which is \emph{ten}, is inversely proportionate to the number of the sum, namely, \emph{four}. Multiply, therefore, ten by four, that is to say, the two known proportionate numbers by each other; the product is forty. Divide this by the other known number, which is that of the price, namely, six. The quotient is six and two-thirds; it is the unknown number, implied in the words of the question “how much?” it is the quantity, and inversely proportionate to the six, which is the price.

\emph{For the second case:} Suppose that some one ask this question: “ten for eight, what must be the sum for four?” This is also sometimes expressed thus: “What must be the price of four of them?” Ten is the number of the measure, and is inversely proportionate to the unknown number of the sum, which is involved in the expression \emph{how much} of the statement. Eight is the number of the price, and this is inversely proportionate to the known number of the quantity, namely, four. Multiply now the two known proportionate numbers one by the other, that is to say, four by eight. The product is thirty-two. Divide this by the other known number, which is that of the measure, namely, ten. The quotient is three and one-fifth; this is the number of the sum, and inversely proportionate to the ten which was the divisor. In this manner all computations in matters of business may be solved.

\PgE{70}If somebody says, “a workman receives a pay of ten \Fol{50}dirhems per month; how much must be his pay for six days?” Then you know that six days are one-fifth of the month; and that his portion of the dirhems must be proportionate to the portion of the month. You calculate it by observing that one month, or thirty days, is the measure, ten dirhems the price, six days the quantity, and his portion the sum. Multiply the price, that is, ten, by the quantity, which is proportionate to it, namely, six; the product is sixty. Divide this by thirty, which is the known number of the measure. The quotient is two dirhems, and this is the sum.

This is the proceeding by which all transactions concerning exchange or measures or weights are settled.

\ChHead{H20}{Mensuration}{Mensuration}{Mensuration}
Know that the meaning of the expression “one by one” is mensuration: one yard (in length) by one yard (in breadth) being understood.

Every quadrangle of equal sides and angles, which has one yard for every side, has also one for its area. Has such a quadrangle two yards for its side, then the area of the quadrangle is four times the area of a quadrangle, the side of which is one yard. The same takes place with three by three, and so on, ascending or descending: for instance, a half by a half, which gives \PgE{71}a quarter, or other fractions, always following the same \Fol{51}rule. A quadrate, every side of which is half a yard, is equal to one-fourth of the figure which has one yard for its side. In the same manner, one-third by one-third, or one-fourth by one-fourth, or one-fifth by one-fifth, or two-thirds by a half, or more or less than this, always according to the same rule.

One side of an equilateral quadrangular figure, taken once, is its root; or if the same be multiplied by two, then it is like two of its roots, whether it be small or great.

If you multiply the height of any equilateral triangle by the moiety of the basis upon which the line marking the height stands perpendicularly, the product gives the area of that triangle.

In every equilateral quadrangle, the product of one diameter multiplied by the moiety of the other will be equal to the area of it.

In any circle, the product of its diameter, multiplied by three and one-seventh, will be equal to the periphery. This is the rule generally followed in practical life, though it is not quite exact. The geometricians have two other methods. One of them is, that you multiply the diameter by itself; then by ten, and hereafter take the root of the product; the root will be the periphery. The other method is used by the astronomers among them: it is this, that you multiply the diameter by sixty-two thousand eight hundred and thirty-two and then divide the product by twenty \PgE{72}thousand; the quotient is the periphery. Both methods come very nearly to the same effect.\Note{\NLead The three formulas are,\[\begin{aligned}&\text{1st, } 3\tfrac{1}{7}d=p\quad\text{i.e. }3.1428\,d\\ &\text{2d, }\sqrt{10d^2}=p\quad\text{i.e. }3.16227\,d\\ &\text{3d, }\frac{d\times62832}{20000}=p\quad\text{i.e. }3.1416\,d\end{aligned}\]} If you divide the periphery by three and one-seventh, the quotient is the diameter.

The area of any circle will be found by multiplying the moiety of the circumference by the moiety of the diameter; since, in every polygon of equal sides and \Fol{52}angles, such as triangles, quadrangles, pentagons, and so on, the area is found by multiplying the moiety of the circumference by the moiety of the diameter of the middle circle that may be drawn through it.

If you multiply the diameter of any circle by itself, and subtract from the product one-seventh and half one-seventh of the same, then the remainder is equal to the area of the circle. This comes very nearly to the same result with the method given above.\Note{\NLead The area of a circle whose diameter is $d$ is $\pi\tfrac{d^2}{4}=\tfrac{22}{7\times4}d^2=\left(1-\tfrac{1}{7}-\tfrac{1}{2\times7}\right)d^2$.}

Every part of a circle may be compared to a bow. It must be either exactly equal to half the circumference, or less or greater than it. This may be ascertained by the arrow of the bow. When this becomes equal to the moiety of the chord, then the arc is \PgE{73}exactly the moiety of the circumference: is it shorter than the moiety of the chord, then the bow is less than half the circumference; is the arrow longer than half the chord, then the bow comprises more than half the circumference.

If you want to ascertain the circle to which it belongs, multiply the moiety of the chord by itself, divide it by the arrow, and add the quotient to the arrow, the sum is the diameter of the circle to which this bow belongs.

If you want to compute the area of the bow, multiply the moiety of the diameter of the circle by the moiety of the bow, and keep the product in mind. Then subtract the arrow of the bow from the moiety of the diameter of the circle, if the bow is smaller than half the circle; or if it is greater than half the circle, subtract half the diameter of the circle from the arrow of the bow. Multiply the remainder by the moiety of the chord of the bow, and subtract the product from \Fol{53}that which you have kept in mind if the bow is smaller than the moiety of the circle, or add it thereto if the bow is greater than half the circle. The sum after the addition, or the remainder after the subtraction, is the area of the bow. The bulk of a quadrangular body will be found by multiplying the length by the breadth, and then by the height.

If it is of another shape than the quadrangular (for instance, circular or triangular), so, however, that a \PgE{74}line representing its height may stand perpendicularly on its basis, and yet be parallel to the sides, you must calculate it by ascertaining at first the area of its basis. This, multiplied by the height, gives the bulk of the body.

Cones and pyramids, such as triangular or quadrangular ones, are computed by multiplying one-third of the area of the basis by the height.

Observe, that in every rectangular triangle the two short sides, each multiplied by itself and the products added together, equal the product of the long side multiplied by itself.

The proof of this is the following. We draw a quadrangle, with equal sides and angles A B C D. We divide the line A C into two moieties in the point H, from which we draw a parallel to the point R. Then we divide, also, the line A B into two moieties at the point T, and draw a parallel to the point G. Then the quadrate A B C D is divided into four quadrangles of equal sides and angles, and of equal area; namely, the squares A K, C K, B K, and D K. Now, we draw from \Fol{54}point H to the point T a line which divides the quadrangle A K into two equal parts: thus there arise two triangles from the quadrangle, namely, the triangles A T H and H K T. We know that A T is the moiety of A B, and that A H is equal to it, being the moiety of A C; and the line T H joins them opposite the right angle. In the same manner we draw lines from T to R, and from R to G, and from G to H. Thus from \PgE{75}all the squares eight equal triangles arise, four of which must, consequently, be equal to the moiety of the great quadrate A D. We know that the line A T multiplied by itself is like the area of two triangles, and A K gives the area of two triangles equal to them; the sum of them is therefore four triangles. But the line H T, multiplied by itself, gives likewise the area of four such triangles. We perceive, therefore, that the sum of A T multiplied by itself, added to A H multiplied by itself, is equal to T H multiplied by itself. This is the observation which we were desirous to elucidate. Here is the figure to it:

\Fig{\rf{7}}
Quadrangles are of five kinds: firstly, with right \Fol{55}angles and equal sides; secondly, with right angles and unequal sides; thirdly, the rhombus, with equal sides and unequal angles; fourthly, the rhomboid, the length of which differs from its breadth, and the angles of which are unequal, only that the two long and the two short sides are respectively of equal length; fifthly, quadrangles with unequal sides and angles.

\emph{First kind.}—The area of any quadrangle with equal sides and right angles, or with unequal sides and right \PgE{76}angles, may be found by multiplying the length by the breadth. The product is the area. For instance: a quadrangular piece of ground, every side of which has five yards, has an area of five-and-twenty square yards. Here is its figure.

\Fig{\rf{8}}
\emph{Second kind.}—A quadrangular piece of ground, the two long sides of which are of eight yards each, while the breadth is six. You find the area by multiplying six by eight, which yields forty-eight yards. Here is \Fol{56}the figure to it:

\Fig{\rf{9}}
\emph{Third kind}, the Rhombus.—Its sides are equal: let each of them be five, and let its diagonals be, the one eight and the other six yards. You may then compute the area, either from one of the diagonals, or from both. As you know them both, you multiply the one by the moiety of the other, the product is the area: that is to say, you multiply eight by three, or six by four; this yields twenty-four yards, which is the area. \PgE{77}If you know only one of the diagonals, then you are aware, that there are two triangles, two sides of each of which have every one five yards, while the third is the diagonal. Hereafter you can make the computation according to the rules for the triangles.\Note{\NLead If the two diagonals are $d$ and $d'$, and the side $s$, the area of the rhombus is $\tfrac{dd'}{2}=d\times\sqrt{s^2-\tfrac{d^2}{4}}$.} This is the figure:

\Fig{\rf{10}}
\emph{The fourth kind}, or Rhomboid, is computed in the same way as the rhombus. Here is the figure to it:

\Fig{\rf{11}}
\Fol{57}The other quadrangles are calculated by drawing a diagonal, and computing them as triangles.

Triangles are of three kinds, acute-angular, obtuse-angular, or rectangular. The peculiarity of the rectangular triangle is, that if you multiply each of its two short sides by itself, and then add them together, their sum will be equal to the long side multiplied by itself. The character of the acute-angled triangle is \PgE{78}this: if you multiply every one of its two short sides by itself, and add the products, their sum is more than the long side alone multiplied by itself. The definition of the obtuse-angled triangle is this: if you multiply its two short sides each by itself, and then add the products, their sum is less than the product of the long side multiplied by itself.

The rectangular triangle has two cathetes and an hypotenuse. It may be considered as the moiety of a quadrangle. You find its area by multiplying one of its cathetes by the moiety of the other. The product is the area. \emph{Examples.}—A rectangular triangle; one cathete being \Fol{58}six yards, the other eight, and the hypotenuse ten. You make the computation by multiplying six by four: this gives twenty-four, which is the area. Or if you prefer, you may also calculate it by the height, which rises perpendicularly from the longest side of it: for the two short sides may themselves be considered as two heights. If you prefer this, you multiply the height by the moiety of the basis. The product is the area. This is the figure:

\Fig{\rf{12}}
\emph{Second kind.}—An equilateral triangle with acute angles, every side of which is ten yards long. Its area \PgE{79}may be ascertained by the line representing its height and the point from which it rises.\Note{The height of the equilateral triangle whose side is 10, is $\sqrt{10^2-5^2}=\sqrt{75}$, and the area of the triangle is $5\sqrt{75}=25\sqrt{3}$} Observe, that in every isosceles triangle, a line to represent the height drawn to the basis rises from the latter in a right angle, and the point from which it proceeds is always situated in the midst of the basis; if, on the contrary, the two sides are not equal, then this point never lies in the middle of the basis. In the case now before us we perceive, that towards whatever side we may draw the line which is to represent the height, it must necessarily always fall in the middle of it, where the length of the basis is five. Now the height will be ascertained thus. You multiply five by itself; then multiply one of the sides, that is ten, by itself, which gives a hundred. Now you subtract from this the \Fol{59}product of five multiplied by itself, which is twenty-five. The remainder is seventy-five, the root of which is the height. This is a line common to two rectangular triangles. If you want to find the area, multiply the root of seventy-five by the moiety of the basis, which is five. This you perform by multiplying at first five by itself; then you may say, that the root of seventy-five is to be multiplied by the root of twenty-five. Multiply seventy-five by twenty-five. The product is one thousand eight hundred and seventy-five; take its root, it is \PgE{80}the area: it is forty-three and a little.\Note{The root is 43.3 +} Here is the figure:

\Fig{\rf{13}}
There are also acute-angled triangles, with different sides. Their area will be found by means of the line representing the height and the point from which it proceeds. Take, for instance, a triangle, one side of which is fifteen yards, another fourteen, and the third thirteen yards. In order to find the point from which the line marking the height does arise, you may take for the basis any side you choose; \emph{e. g.} that which is fourteen yards long. The point from which the line \Fol{60}representing the height does arise, lies in this basis at an unknown distance from either of the two other sides. Let us try to find its unknown distance from the side which is thirteen yards long. Multiply this distance by itself; it becomes an [unknown] square. Subtract this from thirteen multiplied by itself; that is, one hundred and sixty-nine. The remainder is one hundred and sixty-nine less a square. The root from this is the height. The remainder of the basis is fourteen less thing. We multiply this by itself; it becomes one hundred and ninety-six, and a square less twenty-\PgE{81}eight things. We subtract this from fifteen multiplied by itself; the remainder is twenty-nine dirhems and twenty-eight things less one square. The root of this is the height. As, therefore, the root of this is the height, and the root of one hundred and sixty-nine less square is the height likewise, we know that they both are the same.\Note{$\begin{aligned}[t]169-x^2&=29+28x-x^2\\ 169&=29+28x\\ 140&=28x\\ 5&=x\end{aligned}$} Reduce them, by removing square against square, since both are negatives. There remain twenty-nine [dirhems] plus twenty-eight things, which are equal to one hundred and sixty-nine. Subtract now twenty-nine from one hundred and sixty-nine. The remainder is one hundred and forty, equal to twenty-eight things. One thing is, consequently, five. This is the distance of the said point from the side of thirteen yards. The complement of the basis towards the other side is nine. Now in order to find the height, you multiply five by itself, and subtract it from the contiguous side, which is thirteen, multiplied by itself. The remainder is one hundred and forty-four. Its root is the \Fol{61}height. It is twelve. The height forms always two right angles with the basis, and it is called the \emph{column}, on account of its standing perpendicularly. Multiply the height into half the basis, which is seven. The \PgE{82}product is eighty-four, which is the area. Here is the figure:

\Fig{\rf{14}}
\emph{The third species} is that of the obtuse-angled triangle with one obtuse angle and sides of different length. For instance, one side being six, another five, and the third nine. The area of such a triangle will be found by means of the height and of the point from which a line representing the same arises. This point can, within such a triangle, lie only in its longest side. Take therefore this as the basis: for if you choose to take one of the short sides as the basis, then this point would fall beyond the triangle. You may find the distance of this point, and the height, in the same manner, which I have shown in the acute-angled triangle; the whole computation is the same. Here is the figure:

\Fig{\rf{15}}
We have above treated at length of the circles, of their qualities and their computation. The following \Fol{62}is an example: If a circle has seven for its diameter, then it has twenty-two for its circumference. Its area you find in the following manner: Multiply the moiety \PgE{83}of the diameter, which is three and a half, by the moiety of the circumference, which is eleven. The product is thirty-eight and a half, which is the area. Or you may also multiply the diameter, which is seven, by itself: this is forty-nine; subtracting herefrom one-seventh and half one-seventh, which is ten and a half, there remain thirty-eight and a half, which is the area. Here is the figure:

\Fig{\rf{16}}
If some one inquires about the bulk of a pyramidal pillar, its base being four yards by four yards, its height ten yards, and the dimensions at its upper extremity two yards by two yards; then we know already that every pyramid is decreasing towards its top, and that one-third of the area of its basis, multiplied by the height, gives its bulk. The present pyramid has no top. We must therefore seek to ascertain what is wanting in its height to complete the top. We observe, that the proportion of the entire height to the ten, which we have now before us, is equal to the proportion of four to two. Now as two is the moiety of four, ten must likewise be the moiety of the entire height, and the whole height of the pillar must be twenty yards. At present we take one-third of the area of the basis, that is, five and one-third, and multiply it by the length, which is twenty. The product is one hundred \Fol{63}\PgE{84}and six yards and two-thirds. Herefrom we must then subtract the piece, which we have added in order to complete the pyramid. This we perform by multiplying one and one-third, which is one-third of the product of two by two, by ten: this gives thirteen and a third. This is the piece which we have added in order to complete the pyramid. Subtracting this from one hundred and six yards and two-thirds, there remain ninety-three yards and one-third: and this is the bulk of the mutilated pyramid. This is the figure:

\Fig{\rf{17}}
If the pillar has a circular basis, subtract one-seventh and half a seventh from the product of the diameter multiplied by itself, the remainder is the basis.

If some one says: “There is a triangular piece of land, two of its sides having ten yards each, and the basis twelve; what must be the length of one side of a quadrate situated within such a triangle?” the solution is this. At first you ascertain the height of the triangle, by multiplying the moiety of the basis, (which is six) by itself, and subtracting the product, which is thirty-six, from one of the two short sides multiplied by itself, which is one hundred; the remainder is \PgE{85}\Fol{64}sixty-four: take the root from this; it is eight. This is the height of the triangle. Its area is, therefore, forty-eight yards: such being the product of the height multiplied by the moiety of the basis, which is six. Now we assume that one side of the quadrate inquired for is thing. We multiply it by itself; thus it becomes a square, which we keep in mind. We know that there must remain two triangles on the two sides of the quadrate, and one above it. The two triangles on both sides of it are equal to each other: both having the same height and being rectangular. You find their area by multiplying thing by six less half a thing, which gives six things less half a square. This is the area of both the triangles on the two sides of the quadrate together.

The area of the upper triangle will be found by multiplying eight less thing, which is the height, by half one thing. The product is four things less half a square. This altogether is equal to the area of the quadrate plus that of the three triangles: or, ten things are equal to forty-eight, which is the area of the great triangle. One thing from this is four yards and four-fifths of a yard; and this is the length of any side of the quadrate. Here is the figure:

\Fig{\rf{18}}
\ChHead{H21}{\PgE{86}On legacies}{On legacies}{On legacies}
\ShHead{H22}{On Capital, and Money lent}{On Capital, and Money lent}{On Capital}
\Fol{65}“A man dies, leaving two sons behind him, and bequeathing one-third of his capital to a stranger. He leaves ten dirhems of property and a claim of ten dirhems upon one of the sons.”

Computation: You call the sum which is taken out of the debt thing. Add this to the capital, which is ten dirhems. The sum is ten and thing. Subtract one-third of this, since he has bequeathed one-third of his property, that is, three dirhems and one-third of thing. The remainder is six dirhems and two-thirds of thing. Divide this between the two sons. The portion of each of them is three dirhems and one-third plus one-third of thing. This is equal to the thing which was sought for.\Note{\NLead If a father dies, leaving $n$ sons, one of whom owes the father a sum exceeding an $n$th part of the residue of the father's estate, after paying legacies, then such son retains the whole sum which he owes the father: part, as a set-off against his share of the residue, the surplus as a gift from the father.\NPar In the present example, let each son's share of the residue be equal to $x$.\[\tfrac{2}{3}[10+x]=2x \qquad \therefore 10+x=3x \qquad \therefore 10=2x \qquad \therefore x=5.\]\NPar The stranger receives 5; and the son, who is not indebted to the father, receives 5.} Reduce it, by removing one-third from \PgE{87}thing, on account of the other third of thing. There remain two-thirds of thing, equal to three dirhems and one-third. It is then only required that you complete the thing, by adding to it as much as one half of the same; accordingly, you add to three and one-third as much as one-half of them: This gives five dirhems, which is the thing that is taken out of the debts.

If he leaves two sons and ten dirhems of capital and a demand of ten dirhems against one of the sons, and bequeaths one-fifth of his property and one dirhem to a stranger, the computation is this: Call the sum which is taken out of the debt, thing. Add this to the property; the sum is thing and ten dirhems. Subtract \Fol{66}one-fifth of this, since he has bequeathed one-fifth of his capital, that is, two dirhems and one-fifth of thing; the remainder is eight dirhems and four-fifths of thing. Subtract also the one dirhem which he has bequeathed; there remain seven dirhems and four-fifths of thing. Divide this between the two sons; there will be for each of them three dirhems and a half plus two-fifths of thing; and this is equal to one thing.\Note{\NLead $\begin{aligned}[t]&\tfrac{4}{5}[10+x]-1=2x \qquad \therefore \tfrac{2}{5}[10+x]-\tfrac{1}{2}=x\\ &\therefore 3\tfrac{1}{2}=\tfrac{3}{5}x \qquad \therefore x=\tfrac{35}{6}=5\tfrac{5}{6}\end{aligned}$\NPar The stranger receives $\tfrac{1}{5}[10+\tfrac{35}{6}]+1=4\tfrac{1}{6}$} Reduce it by subtracting two-fifths of thing from thing. Then you have three-fifths of thing, equal to three dirhems and a half. Complete the thing by adding to it two-thirds of the same: add as much to the three dirhems and a half, \PgE{88}namely, two dirhems and one-third; the sum is five and five-sixths. This is the thing, or the amount which is taken from the debt.

If he leaves three sons, and bequeaths one-fifth of his property less one dirhem, leaving ten dirhems of capital and a demand of ten dirhems against one of the sons, the computation is this: You call the sum which is taken from the debt thing. Add this to the capital; it gives ten and thing. Subtract from this one-fifth of it for the legacy: it is two dirhems and one-fifth of thing. There remain eight dirhems and four-fifths of thing; add to this one dirhem, since he stated “less one dirhem.” Thus you have nine dirhems and four-fifths of thing. Divide this between the three sons. There will be for each son three dirhems, and one-fifth and one-third and one-fifth of thing. This equals one thing.\Note{\NLead $\tfrac{4}{5}[10+x]+1=3x \qquad \therefore 9=2\tfrac{1}{5}x \qquad \therefore \tfrac{45}{11}\text{ or }4\tfrac{1}{11}=x$\NPar The stranger receives $\tfrac{1}{5}[10+\tfrac{45}{11}]-1=1\tfrac{9}{11}$} Subtract one-fifth and one-third of one-\Fol{67}fifth of thing from thing. There remain eleven-fifteenths of thing, equal to three dirhems. It is now required to complete the thing. For this purpose, add to it four-elevenths, and do the same with the three dirhems, by adding to them one dirhem and one-eleventh. Then you have four dirhems and one-eleventh, which are equal to thing. This is the sum which is taken out of the debt.

\ShHead{H23}{\PgE{89}On another Species of Legacy}{On another Species of Legacy}{On another Species of Legacy}
“A man dies, leaving his mother, his wife, and two brothers and two sisters by the same father and mother with himself; and he bequeaths to a stranger one-ninth of his capital.”

Computation:\Note{\NLead It appears in the sequel (p. 96) that a widow is entitled to $\tfrac{1}{8}$th, and a mother to $\tfrac{1}{6}$th of the residue; $\tfrac{1}{8}+\tfrac{1}{6}=\tfrac{14}{48}$, leaving $\tfrac{34}{48}$ of the residue to be distributed between two brothers and two sisters; that is, $\tfrac{17}{48}$ between a brother and a sister; but in what proportion these 17 parts are to be divided between the brother and sister does not appear in the course of this treatise.\[\begin{aligned}&\text{Let the whole capital of the testator}=1\\ &\text{and let each 48th share of the residue}=x\\ &\tfrac{8}{9}=48x \qquad \therefore \tfrac{1}{9}=6x \qquad \therefore \tfrac{1}{54}=x\end{aligned}\]\NPar that is, each 48th part of the residue $=\tfrac{1}{54}$th of the whole capital.} You constitute their shares by taking them out of forty-eight parts. You know that if you take one-ninth from any capital, eight-ninths of it will remain. Add now to the eight-ninths one-eighth of the same, and to the forty-eight also one-eighth of them, namely, six, in order to complete your capital. This gives fifty-four. The person to whom one-ninth is bequeathed receives six out of this, being one-ninth of the whole capital. The remaining forty-eight will be distributed among the heirs, proportionably to their legal shares.

If the instance be: “A woman dies, leaving her husband, a son, and three daughters, and bequeathing \PgE{90}to a stranger one-eighth and one-seventh of her capi-\Fol{68}tal;” then you constitute the shares of the heirs, by taking them out of twenty.\Note{\NLead A husband is entitled to $\tfrac{1}{4}$th of the residue, and the sons and daughters divide the remaining $\tfrac{3}{4}$ths of the residue in such proportion, that a son receives twice as much as a daughter. In the present instance, as there are three daughters and one son, each daughter receives $\tfrac{1}{5}$ of $\tfrac{3}{4}$, $=\tfrac{3}{20}$, of the residue, and the son, $\tfrac{6}{20}$. Since the stranger takes $\tfrac{1}{8}+\tfrac{1}{7}=\tfrac{15}{56}$ of the capital, the residue $=\tfrac{41}{56}$ of the capital, and each $\tfrac{1}{20}$th share of the residue $=\tfrac{1}{20}\times\tfrac{41}{56}=\tfrac{41}{1120}$ of the capital. The stranger, therefore, receives $\tfrac{15}{56}=\tfrac{15\times20}{56\times20}=\tfrac{300}{1120}$ of the capital.} Take a capital, and subtract from it one-eighth and one-seventh of the same. The remainder is, a capital less one-eighth and one-seventh. Complete your capital by adding to that which you have already, fifteen forty-one parts. Multiply the parts of the capital, which are twenty, by forty-one; the product is eight hundred and twenty. Add to it fifteen forty-one parts of the same, which are three hundred: the sum is one thousand one hundred and twenty parts. The person to whom one-eighth and one-seventh were bequeathed, receives one-eighth and one-seventh of this. One seventh of it is one hundred and sixty, and one-eighth one hundred and forty. Subtracting this, there remain eight hundred and twenty parts for the heirs, proportionably to their legal shares.

\ShHead{H24}{\PgE{91}On another Species of Legacies,\Note{The problems in this chapter may be considered as belonging rather to Law than to Algebra, as they contain little more than enunciations of the law of inheritance in certain complicated cases.} viz.}{On another Species of Legacies}{On another Species of Legacies}
If nothing has been imposed on some of the heirs,\Note{\NLead If some heirs are, by a testator, charged with payment of bequests, and other heirs are not charged with payment of any bequests whatever: if one bequest exceeds in amount $\tfrac{1}{3}$d of the testator's whole property; and if one of his heirs is charged with payment of more than $\tfrac{1}{3}$d of such bequest; then, whatever share of the residue such heir is entitled to receive, the like share must he pay of the bequest wherewith he is charged, and those heirs whom the testator has not charged with any payment, must each contribute towards paying the bequests a third part of their several shares of the residue.} and something has been imposed on others; the legacy amounting to more than one-third. It must be known, that the law for such a case is, that if more than one-third of the legacy has been imposed on one of the heirs, this enters into his share; but that also those on whom nothing has been imposed must, nevertheless, contribute one-third.

Example: “A woman dies, leaving her husband, a son, and her mother. She bequeaths to a person two-fifths, and to another one-fourth of her capital. She imposes the two legacies together on her son, and on her mother one moiety (of the mother’s share of the residue); on her husband she imposes nothing but one-third, (which he must contribute, according to the \PgE{92}law).”\Note{\NLead If the bequests stated in the present example were charged on the heirs collectively, the husband would be entitled to $\tfrac{1}{4}$, the mother to $\tfrac{1}{6}$ of the residue: $\tfrac{1}{4}+\tfrac{1}{6}=\tfrac{5}{12}$; the remainder $\tfrac{7}{12}$ would be the son's share of the residue; but since the bequests, $\tfrac{2}{5}+\tfrac{1}{4}=\tfrac{13}{20}$ of the capital, are charged upon the son and mother, the law throws a portion of the charge on the husband.\par\smallskip\noindent\hskip1.35em{\renewcommand{\arraystretch}{1.3}\begin{tabular}{@{}ll@{}}The Husband contributes $\tfrac{1}{4}\times\tfrac{1}{3}=20\times\tfrac{1}{240}$, & and retains $\tfrac{1}{4}\times\tfrac{2}{3}=40\times\tfrac{1}{240}$\\ The Mother …… $\tfrac{1}{6}\times\tfrac{1}{2}=20\times\tfrac{1}{240}$, & …… $\tfrac{1}{6}\times\tfrac{1}{2}=20\times\tfrac{1}{240}$\\ The Son …… $\tfrac{7}{12}\times\tfrac{13}{20}=91\times\tfrac{1}{240}$, & …… $\tfrac{7}{12}\times\tfrac{7}{20}=49\times\tfrac{1}{240}$\\ Total contributed $=\tfrac{131}{240}$ & Total retained $=\tfrac{109}{240}$\strut\end{tabular}}\par\smallskip \[\tfrac{2}{5}+\tfrac{1}{4}=\tfrac{8}{20}+\tfrac{5}{20}=\tfrac{13}{20}\]\NPar The Legatee, to whom the $\tfrac{2}{5}$ are bequeathed, receives $\tfrac{8}{13}\times\tfrac{131}{240}=\tfrac{8\times131}{3120}$\NPar The Legatee, to whom $\tfrac{1}{4}$ is bequeathed, receives $\tfrac{5}{13}\times\tfrac{131}{240}=\tfrac{5\times131}{3120}$} Computation: You constitute the shares of the \Fol{69}heritage, by taking them out of twelve parts: the son receives seven of them, the husband three, and the mother two parts. You know that the husband must give up one-third of his share; accordingly he retains twice as much as that which is detracted from his share for the legacy. As he has three parts in hand, one of these falls to the legacy, and the remaining two parts he retains for himself. The two legacies together are imposed upon the son. It is therefore necessary to subtract from his share two-fifths and one-fourth of the same. He thus retains seven twentieths of his entire original share, dividing the whole of it into twenty equal parts. The mother retains as much as she contributes to the legacy; this is one (twelfth part), the entire amount of what she had received being two parts.

\PgE{93}Take now a sum, one-fourth of which may be divided into thirds, or of one-sixth of which the moiety may be taken; this being again divisible by twenty. Such a capital is two hundred and forty. The mother receives one-sixth of this, namely, forty; twenty from this fall to the legacy, and she retains twenty for herself. The husband receives one-fourth, namely, sixty; from which twenty belong to the legacy, so that he retains forty. The remaining hundred and forty belong to the son; the legacy from this is two-fifths and one-fourth, or ninety-one; so that there remain forty-nine. The entire sum for the legacies is, therefore, one hundred and thirty-one, which must be divided among the two legatees. The one to whom two-fifths were bequeathed, receives eight-thirteenths of this; the one to whom one-fourth was devised, receives five-thirteenths. If you wish distinctly to express the \Fol{70}shares of the two legatees, you need only to multiply the parts of the heritage by thirteen, and to take them out of a capital of three thousand one hundred and twenty.

But if she had imposed on her son (payment of) the two-fifths to the person to whom the two-fifths were bequeathed, and of nothing to the other legatee; and upon her mother (payment of) the one-fourth to the person to whom one-fourth was granted, and of nothing to the other legatee; and upon her husband nothing besides the one-third (which he must according to law contribute) to both; then you know that this one-third \PgE{94}comes to the advantage of the heirs collectively; and the legatee of the two-fifths receives eight-thirteenths, and the legatee of the one-fourth receives five-thirteenths from it. Constitute the shares as I have shown above, by taking twelve parts; the husband receives one-fourth of them, the mother one-sixth, and the son that which remains.\Note{\NLead $\tfrac{2}{5}+\tfrac{1}{4}=\frac{8+5}{20}=\tfrac{13}{20}$\NPar The Husband, who would be entitled to $\tfrac{1}{4}$ of the residue, is not charged by the Testator with any bequest.\NPar The Mother who would be entitled to $\tfrac{1}{6}$ of the residue, is charged with the payment of $\tfrac{1}{4}$ to the Legatee A.\NPar The Son, who would be entitled to $\tfrac{7}{12}$ of the residue, is charged with payment of $\tfrac{2}{5}$ to the Legatee B.\par\smallskip\noindent\hskip1.35em{\renewcommand{\arraystretch}{1.3}\begin{tabular}{@{}ll@{}}The Husband contributes $\tfrac{1}{4}\times\tfrac{1}{3}=780\times\tfrac{1}{9360}$; & retains $\tfrac{1}{4}\times\tfrac{2}{3}=\tfrac{1560}{9360}$\\ The Mother … $\tfrac{1}{6}[\tfrac{1}{4}+\tfrac{8}{13}\times\tfrac{1}{3}]=710\times\tfrac{1}{9360}$; & retains …… $\tfrac{850}{9360}$\\ The Son …… $\tfrac{7}{12}[\tfrac{2}{5}+\tfrac{5}{13}\times\tfrac{1}{3}]=2884\times\tfrac{1}{9360}$; & retains …… $\tfrac{2576}{9360}$\\ Total contributed $=\tfrac{4374}{9360}$; & Total retained $=\tfrac{4986}{9360}$\strut\end{tabular}}\par\smallskip \NPar The Legatee A, to whom $\tfrac{1}{4}$ is bequeathed, receives $\tfrac{5}{13}\times\tfrac{4374}{9360}=\tfrac{5\times4374}{964080}$\NPar The Legatee B, to whom $\tfrac{2}{5}$ are bequeathed, receives $\tfrac{8}{13}\times\tfrac{4374}{9360}=\tfrac{8\times4374}{964080}$} Computation: You know that at all events the husband must give up one-third of his share, which consists of three parts. The mother must likewise give up one-third, of which each legatee partakes according to the proportion of his legacy. Besides, she must pay to the legatee to whom one-fourth is bequeathed, and whose legacy has been imposed on her, as much as the difference between the one-fourth and his \PgE{95}portion of the one-third, namely, nineteen one hundred and fifty-sixths of her entire share, considering her share as consisting of one hundred and fifty-six parts. His portion of the one-third of her share is twenty parts. But what she gives him is one-fourth of her entire share, namely, thirty-nine parts. One third of her share is taken for both legacies, and besides nineteen parts which she must pay to him alone. The son gives to the legatee to whom two-fifths are bequeathed as much as \Fol{71}the difference between two-fifths of his (the son’s) share and the legatee’s portion of the one-third, namely, thirty-eight one hundred and ninety-fifths of his (the son’s) entire share, besides the one-third of it which is taken off from both legacies. The portion which he (the legatee) receives from this one-third, is eight-thirteenths of it, namely, forty (one hundred and ninety-fifths); and what the son contributes of the two-fifths from his share is thirty-eight. These together make seventy-eight. Consequently, sixty-five will be taken from the son, as being one-third of his share, for both legacies, and besides this he gives thirty-eight to the one of them in particular. If you wish to express the parts of the heritage distinctly, you may do so with nine hundred and sixty-four thousand and eighty.

\ShHead{H25}{On another Species of Legacies}{On another Species of Legacies}{On another Species of Legacies}
“A man dies, leaving four sons and his wife; and bequeathing to a person as much as the share of one of the sons \PgE{96}less the amount of the share of the widow.” Divide the heritage into thirty-two parts. The widow receives one-eighth,\Note{\NLead A widow is entitled to $\tfrac{1}{8}$th of the residue; therefore $\tfrac{7}{8}$ths of the residue are to be distributed among the sons of the testator. Let $x$ be the stranger's legacy. The widow's share $=\tfrac{1-x}{8}$; each son's share $=\tfrac{1}{4}\times\tfrac{7}{8}[1-x]$; and a son's share, minus the widow's share $=[\tfrac{7}{4}-1]\tfrac{1-x}{8}=\tfrac{3}{4}\cdot\tfrac{1-x}{8}$\[\therefore x=\tfrac{3}{4}\cdot\frac{1-x}{8} \qquad \therefore x=\tfrac{3}{35};\ 1-x=\tfrac{32}{35}\]\NPar A son's share $=\tfrac{7}{35}$; the widow's share $=\tfrac{4}{35}$.} namely, four; and each son seven. Consequently the legatee must receive three-sevenths of the share of a son. Add, therefore, to the heritage three-sevenths of the share of a son, that is to say, three parts, which is the amount of the legacy. This gives thirty-five, from which the legatee receives three; and the remaining thirty-two are distributed among the heirs proportionably to their legal shares.

If he leaves two sons and a daughter,\Note{\NLead A son is entitled to receive twice as much as a daughter. Were there three sons and one daughter, each son would receive $\tfrac{2}{7}$ths of the residue. Let $x$ be the stranger's legacy.\[\therefore \tfrac{2}{7}[1-x]=x \qquad \therefore x=\tfrac{2}{9},\text{ and }1-x=\tfrac{7}{9}\]\par\smallskip\noindent\hskip1.35em{\renewcommand{\arraystretch}{1.3}\begin{tabular}{@{}ll@{}}Each Son's share …. & $=\tfrac{2}{5}[1-x]=\tfrac{2}{5}\times\tfrac{7}{9}=\tfrac{14}{45}$\\ The Daughter's share & $=\tfrac{1}{5}[1-x]$ …… $=\tfrac{7}{45}$\\ The Stranger's legacy & $=\tfrac{2}{9}$ ………… $=\tfrac{10}{45}$\strut\end{tabular}}} and bequeaths to some one as much as would be the share of a third son, if he had one; then you must consider, what \Fol{72}would be the share of each son, in case he had three. Assume this to be seven, and for the entire heritage \PgE{97}take a number, one-fifth of which may be divided into sevenths, and one-seventh of which may be divided into fifths. Such a number is thirty-five. Add to it two-sevenths of the same, namely, ten. This gives forty-five. Herefrom the legatee receives ten, each son fourteen, and the daughter seven.

If he leaves a mother, three sons, and a daughter, and bequeaths to some one as much as the share of one of his sons less the amount of the share of a second daughter, in case he had one; then you distribute the heritage into such a number of parts as may be divided among the actual heirs, and also among the same, if a second daughter were added to them.\Note{\NLead Let $x$ be the stranger's legacy; $1-x$ is the residue.\NPar A widow's share of the residue is $\tfrac{1}{6}$th: there remains $\tfrac{5}{6}[1-x]$, to be distributed among the children.\par\smallskip\noindent\hskip1.35em{\renewcommand{\arraystretch}{1.3}\begin{tabular}{@{}ll@{}}Since there are 3 sons, and 1 daughter, a son's share is …… & $\tfrac{2}{7}\times\tfrac{5}{6}[1-x]$\\ Were there 3 sons and 2 daughters, a daughter's share would be …… & $\tfrac{1}{8}\times\tfrac{5}{6}[1-x]$\\ The difference & $=\tfrac{9}{56}\times\tfrac{5}{6}[1-x]$\strut\end{tabular}}\par\smallskip \[\begin{aligned}\therefore x=\tfrac{45}{336}[1-x] \qquad \therefore x&=\tfrac{45}{381}\\ 1-x=\tfrac{336}{381};\text{ the widow's share}&=\tfrac{56}{381}\\ \text{the daughter's share}&=\tfrac{40}{381}\end{aligned}\]} Such a number is three hundred and thirty-six. The share of the second daughter, if there were one, would be thirty-five, and that of a son eighty; their difference is forty-five, and this is the legacy. Add to it three hundred and thirty-six, the sum is three hundred and eighty-one, which is the number of parts of the entire heritage.

\PgE{98}If he leaves three sons, and bequeaths to some one as much as the share of one of his sons, less the share of a daughter, supposing he had one, plus one-third of the remainder of the one-third; the computation will be this:\Note{\NLead Since there are 3 sons, each son's share of the residue $=\tfrac{1}{3}$. Were there 3 sons and a daughter, the daughter's share would be $\tfrac{1}{7}$.\[\tfrac{1}{3}-\tfrac{1}{7}=\tfrac{4}{21}\]\NPar Let $x$ be the stranger's legacy, and $v$ a son's share\[\begin{aligned}\text{Then }1-x&=3v\\ \text{but }x&=\tfrac{4}{7}v+\tfrac{1}{3}[\tfrac{1}{3}-\tfrac{4}{7}v]\\ \text{and }1-x&=\tfrac{2}{3}+\tfrac{1}{3}-\tfrac{4}{7}v-\tfrac{1}{3}[\tfrac{1}{3}-\tfrac{4}{7}v]=3v\\ \therefore \tfrac{2}{3}+\tfrac{2}{3}[\tfrac{1}{3}-\tfrac{4}{7}v]&=3v\\ \therefore \tfrac{2}{3}+\tfrac{2}{9}=3\tfrac{8}{21}\times v,\text{ or }\tfrac{8}{9}&=\tfrac{71}{21}v\\ \therefore \tfrac{8}{3}=\tfrac{71}{7}v \qquad \therefore v&=\tfrac{56}{213}=\text{a son's share}\\ x&=\tfrac{45}{213}=\text{the stranger's legacy.}\end{aligned}\]} distribute the heritage into such a number of parts as may be divided among the actual heirs, and also among them if a daughter were added to them. Such a number is twenty-one. Were a daughter among the heirs, her share would be three, and that of a son seven. The testator has therefore bequeathed to the \Fol{73}legatee four-sevenths of the share of a son, and one-third of what remains from one-third. Take therefore one-third, and remove from it four-sevenths of the share of a son. There remains one-third of the capital less four-sevenths of the share of a son. Subtract now one-third of what remains of the one-third, that is to say, one-ninth of the capital less one-seventh and one-third of the seventh of the share of a son; the remainder \PgE{99}is two-ninths of the capital less two-sevenths and two-thirds of a seventh of the share of a son. Add this to the two-thirds of the capital; the sum is eight-ninths of the capital less two-sevenths and two thirds of a seventh of the share of a son, or eight twenty-one parts of that share, and this is equal to three shares. Reduce this, you have then eight-ninths of the capital, equal to three shares and eight twenty-one parts of a share. Complete the capital by adding to eight-ninths as much as one-eighth of the same, and add in the same proportion to the shares. Then you find the capital equal to three shares and forty-five fifty-sixth parts of a share. Calculating now each share equal to fifty-six, the whole capital is two hundred and thirteen, the first legacy thirty-two, the second thirteen, and of the remaining one hundred and sixty-eight each son takes fifty-six.

\ShHead{H26}{On another Species of Legacies}{On another Species of Legacies}{On another Species of Legacies}
“A woman dies, leaving her daughter, her mother, and her husband, and bequeaths to some one as much as the share of her mother, and to another as much as one-ninth of her entire capital.”\Note{\NLead In the former examples (p. 90) when a husband and a mother were among the heirs, a husband was found to be entitled to $\tfrac{1}{4}=\tfrac{3}{12}$, and a mother to $\tfrac{1}{6}=\tfrac{2}{12}$ of the residue. Here a husband is stated to be entitled to $\tfrac{3}{13}$, and a mother to $\tfrac{2}{13}$ of the residue.\[\begin{aligned}\text{Let }\tfrac{1}{13}\text{ of the residue}&=v\\ 1-\tfrac{1}{9}-2v=13v \qquad \therefore \tfrac{8}{9}&=15v\\ \therefore v&=\tfrac{8}{135}\text{ of the capital}\\ \text{A mother's share}&=\tfrac{16}{135}\end{aligned}\]} Computation: You begin by dividing the heritage into thirteen parts, two \PgE{100}of which the mother receives. Now you perceive that the \Fol{74}legacies amount to two parts plus one-ninth of the entire capital. Subtracting this, there remains eight-ninths of the capital less two parts, for distribution among the heirs. Complete the capital, by making the eight-ninths less two parts to be thirteen parts, and adding two parts to it, so that you have fifteen parts, equal to eight-ninths of capital; then add to this one-eighth of the same, and to the fifteen parts add likewise one-eighth of the same, namely, one part and seven-eighths; then you have sixteen parts and seven-eighths. The person to whom one-ninth is bequeathed, receives one-ninth of this, namely, one part and seven-eighths; the other, to whom as much as the share of the mother is bequeathed, receives two parts. The remaining thirteen parts are divided among the heirs, according to their legal shares. You best determine the respective shares by dividing the whole heritage into one hundred and thirty-five parts.

If she has bequeathed as much as the share of the husband and one-eighth and one-tenth of the capital,\Note{\NLead $\tfrac{1}{8}+\tfrac{1}{10}=\tfrac{9}{40}$\NPar A husband's share of the residue is $\tfrac{3}{13}$\[\begin{gathered}\therefore 1-\tfrac{9}{40}-3v=13v \qquad \therefore \tfrac{31}{40}=16v\\ \therefore v=\tfrac{31}{640};\text{ a husband's share}=\tfrac{93}{640}\\ \text{The stranger's legacy}=\tfrac{237}{640}\end{gathered}\]} \PgE{101}then you begin by dividing the heritage into thirteen parts. Add to this as much as the share of the husband, namely, three; thus you have sixteen. This is what remains of the capital after the deduction of one-eighth and one-tenth, that is to say, of nine-fortieths. The remainder of the capital, after the deduction of one-eighth and one-tenth, is thirty-one fortieths of the same, which must be equal to sixteen parts. Complete your capital by adding to it nine thirty-one parts of the same, and multiply sixteen by thirty-one, which gives four hundred and ninety-six; add to this nine thirty-one parts of the same, which is one hundred and forty-\Fol{75}four. The sum is six hundred and forty. Subtract one-eighth and one-tenth from it, which is one hundred and forty-four, and as much as the share of the husband, which is ninety-three. There remains four hundred and three, of which the husband receives ninety-three, the mother sixty-two, and every daughter one hundred and twenty-four.

If the heirs are the same,\Note{\NLead $\begin{aligned}[t]\tfrac{1}{9}+\tfrac{1}{10}=\tfrac{19}{90}\\ 1-3v+\tfrac{19}{90}[1-3v]&=13v\\ \therefore \tfrac{109}{90}[1-3v]&=13v\\ \therefore \tfrac{109}{90}&=[13+\tfrac{109}{30}]v\\ \therefore v&=\tfrac{109}{1497}\\ \text{The husband's share}&=\tfrac{327}{1497}\\ \text{The stranger's legacy}&=\tfrac{80}{1497}\end{aligned}$} but that she bequeaths to a person as much as the share of the husband, less one-ninth and one-tenth of what remains of the capital, \PgE{102}after the subtraction of that share, the computation is this: Divide the heritage into thirteen parts. The legacy from the whole capital is three parts, after the subtraction of which there remains the capital less three parts. Now, one-ninth and one-tenth of the remaining capital must be added, namely, one-ninth and one-tenth of the whole capital less one-ninth and one-tenth of three parts, or less nineteen-thirtieths of a part; this yields the capital and one-ninth and one-tenth less three parts and nineteen-thirtieths of a part, equal to thirteen parts. Reduce this, by removing the three parts and nineteen-thirtieths from your capital, and adding them to the thirteen parts. Then you have the capital and one-ninth and one-tenth of the same, equal to sixteen parts and nineteen-thirtieths of a part. Reduce this to one capital, by subtracting from it nineteen one-hundred-and-ninths. There remains a \Fol{76}capital, equal to thirteen parts and eighty one-hundred-and-ninths. Divide each part into one hundred and nine parts, by multiplying thirteen by one hundred and nine, and add eighty to it. This gives one thousand four hundred and ninety-seven parts. The share of the husband from it is three hundred and twenty-seven parts.

If some one leaves two sisters and a wife,\Note{\NLead When the heirs are a wife, and 2 sisters, they each inherit $\tfrac{1}{3}$ of the residue.\NPar Let $x$ be the stranger's legacy.\[\begin{aligned}\tfrac{1}{3}[1-x]&=\text{a sister's share}\\ \tfrac{1}{3}[1-x]-\tfrac{1}{8}[1-x]&=x\\ \therefore \tfrac{5}{24}[1-x]=x \qquad \therefore \tfrac{5}{24}&=\tfrac{29}{24}x\\ \therefore x=\tfrac{5}{29} \qquad \therefore 1-x&=\tfrac{24}{29}\\ \text{and a sister's share}&=\tfrac{8}{29}\end{aligned}\]} and bequeaths to another person as much as the share of a \PgE{103}sister less one-eighth of what remains of the capital after the deduction of the legacy, the computation is this: You consider the heritage as consisting of twelve parts. Each sister receives one-third of what remains of the capital after the subtraction of the legacy; that is, of the capital less the legacy. You perceive that one-eighth of the remainder plus the legacy equals the share of a sister; and also, one-eighth of the remainder is as much as one-eighth of the whole capital less one-eighth of the legacy; and again, one-eighth of the capital less one-eighth of the legacy added to the legacy equals the share of a sister, namely, one-eighth of the capital and seven-eighths of the legacy. The whole capital is therefore equal to three-eighths of the capital plus three and five-eighth times the legacy. Subtract now from the capital three-eighths of the same. There remain five-eighths of the capital, equal to three and five-eighth times the legacy; and the entire capital is equal to five and four-fifth times the legacy. Consequently, if you assume the capital to be twenty-nine, the legacy is five, and each sister’s share eight.

\ShHead{H27}{\PgE{104}On another Species of Legacies}{On another Species of Legacies}{On another Species of Legacies}
“A man dies, and leaves four sons, and bequeaths to some person as much as the share of one of his sons; and to another, one-fourth of what remains after the deduction of the above share from one-third.” You perceive that this legacy belongs to the class of those \Fol{77}which are taken from one-third of the capital.\Note{\NLead Let the first bequest $=v$; and the second $=y$\[\begin{aligned}\text{Then }1-v-y&=4v\\ \text{i.e. }\tfrac{2}{3}+\tfrac{1}{3}-v-\tfrac{1}{4}[\tfrac{1}{3}-v]&=4v\\ \therefore \tfrac{2}{3}+\tfrac{3}{4}[\tfrac{1}{3}-v]&=4v\\ \therefore \tfrac{2}{3}+\tfrac{3}{12}=[4+\tfrac{3}{4}]v \qquad \therefore \tfrac{11}{12}&=\tfrac{19}{4}v\\ \therefore v=\tfrac{11}{57};\text{ the 2d bequest}&=\tfrac{2}{57}\end{aligned}\]} Computation:

Take one-third of the capital, and subtract from it the share of a son. The remainder is one-third of the capital less the share. Then subtract from it one-fourth of what remains of the one-third, namely, one-fourth of one-third less one-fourth of the share. The remainder is one-fourth of the capital less three-fourths of the share. Add hereto two-thirds of the capital: then you have eleven-twelfths of the capital less three-fourths of a share, equal to four shares. Reduce this by removing the three-fourths of the share from the capital, and adding them to the four shares. Then you have eleven-twelfths of the capital, equal to four shares and three-fourths. Complete your capital, by adding to the four shares and three-fourths one-fourth of the same. Then you have five shares and two-elevenths, \PgE{105}equal to the capital. Suppose, now, every share to be eleven; then the whole square will be fifty-seven; one-third of this is nineteen; from this one share, namely, eleven, must be subtracted; there remain eight. The legatee, to whom one-fourth of this remainder was bequeathed, receives two. The remaining six are returned to the other two-thirds, which are thirty-eight. Their sum is forty-four, which is to be divided amongst the four sons; so that each son receives eleven.

If he leaves four sons, and bequeaths to a person as much as the share of a son, less one-fifth of what remains from one-third after the deduction of that share, then this is likewise a legacy, which is taken from one-third.\Note{\NLead $\begin{aligned}[t]1-v+\tfrac{1}{5}[\tfrac{1}{3}-v]&=4v\\ \text{or }\tfrac{2}{3}+\tfrac{1}{3}-v+\tfrac{1}{5}[\tfrac{1}{3}-v]&=4v\\ \text{or }\tfrac{2}{3}+\tfrac{6}{5}[\tfrac{1}{3}-v]&=4v\\ \therefore \tfrac{2}{3}+\tfrac{2}{5}=[4+\tfrac{6}{5}]v \qquad \therefore \tfrac{16}{15}&=\tfrac{26}{5}v\\ \therefore v=\tfrac{8}{39},\text{ and the stranger's legacy}&=\tfrac{7}{39}\end{aligned}$} Take one-third, and subtract from it one share; there remains one-third less the share. Then return to it that which was excepted, namely, one-fifth of the one-third less one-fifth of the share. This gives \Fol{78}one-third and one-fifth of one-third (or two-fifths) less one share and one-fifth of a share. Add this to two-thirds of the capital. The sum is, the capital and one-third of one-fifth of the capital less one share and one-fifth of a share, equal to four shares. Reduce this by removing one share and one-fifth from the capital, \PgE{106}and add to it the four shares. Then you have the capital and one-third of one-fifth of the capital, which are equal to five shares and one-fifth. Reduce this to one capital, by subtracting from what you have the moiety of one-eighth of it, that is to say, one-sixteenth. Then you find the capital equal to four shares and seven-eighths of a share. Assume now thirty-nine as capital; one-third of it will be thirteen, and one share eight; what remains of one-third, after the deduction of that share, is five, and one-fifth of this is one. Subtract now the one, which was excepted from the legacy; the remaining legacy then is seven; subtracting this from the one-third of the capital, there remain six. Add this to the two-thirds of the capital, namely, to the twenty-six parts, the sum is thirty-two; which, when distributed among the four sons, yields eight for each of them.

If he leaves three sons and a daughter,\Note{\NLead Since there are three sons and one daughter, the daughter receives $\tfrac{1}{7}$, and each son $\tfrac{2}{7}$ths of the residue.\NPar If the 1st legacy $=v$, the 2d $=y$, and therefore a daughter's share $=v$,\[\begin{aligned}1-v-y=7v;\quad \tfrac{1}{5}+\tfrac{1}{6}&=\tfrac{11}{30}\\ \therefore \tfrac{5}{7}+\tfrac{2}{7}-v-\tfrac{11}{30}[\tfrac{2}{7}-v]&=7v\\ \text{i.e. }\tfrac{5}{7}+\tfrac{19}{30}[\tfrac{2}{7}-v]&=7v\\ \therefore \tfrac{5}{7}+\frac{19}{15\times7}&=[7+\tfrac{19}{30}]v\\ \therefore \tfrac{94}{7}=\tfrac{229}{2}v \qquad \therefore v&=\tfrac{188}{1603}\\ \text{The 2d legacy}=y&=\tfrac{99}{1603}\end{aligned}\]} and bequeaths to some person as much as the share of a \PgE{107}daughter, and to another one-fifth and one-sixth of what remains of two-sevenths of the capital after the deduction of the first legacy; then this legacy is to be taken out of two-sevenths of the capital. Subtract from two-sevenths the share of the daughter: there remain two-sevenths of the capital less that share. \Fol{79}Deduct from this the second legacy, which comprises one-fifth and one-sixth of this remainder: there remain one-seventh and four-fifteenths of one-seventh of the capital less nineteen-thirtieths of the share. Add to this the other five-sevenths of the capital: then you have six-sevenths and four-fifteenths of one-seventh of the capital less nineteen thirtieths of the share, equal to seven shares. Reduce this, by removing the nineteen thirtieths, and adding them to the seven shares: then you have six-sevenths and four-fifteenths of one-seventh of capital, equal to seven shares and nineteen-thirtieths. Complete your capital by adding to every thing that you have eleven ninety-fourths of the same; thus the capital will be equal to eight shares and ninety-nine one hundred and eighty-eighths. Assume now the capital to be one thousand six hundred and three; then the share of the daughter is one hundred and eighty-eight. Take two-sevenths of the capital; that is, four hundred and fifty-eight. Subtract from this the share, which is one hundred and eighty-eight; there remain two hundred and seventy. Remove one-fifth and one-sixth of this, namely, ninety-nine; the remainder is one hundred and seventy-one. Add thereto five-\PgE{108}sevenths of the capital, which is one thousand one hundred and forty-five. The sum is one thousand three \Fol{80}hundred and sixteen parts. This may be divided into seven shares, each of one hundred and eighty-eight parts; then this is the share of the daughter, whilst every son receives twice as much.

If the heirs are the same, and he bequeaths to some person as much as the share of the daughter, and to another person one-fourth and one-fifth out of what remains from two-fifths of his capital after the deduction of the share; this is the computation:\Note{\NLead $\tfrac{1}{4}+\tfrac{1}{5}=\tfrac{9}{20}$\NPar Let the 1st legacy $=v=$ a daughter's share\NPar Let the 2d legacy $=y$\[\begin{aligned}1-v-y&=7v\\ \therefore \tfrac{3}{5}+\tfrac{2}{5}-v-\tfrac{9}{20}[\tfrac{2}{5}-v]&=7v\\ \therefore \tfrac{3}{5}+\tfrac{11}{20}[\tfrac{2}{5}-v]&=7v\\ \therefore \tfrac{3}{5}+\frac{11}{10\times5}&=[7+\tfrac{11}{20}]v\\ \therefore \tfrac{41}{5}=\tfrac{151}{2}v \qquad \therefore v&=\tfrac{82}{755}\\ \text{and the 2d legacy, }y,&=\tfrac{99}{755}\end{aligned}\]} You must observe that the legacy is determined by the two fifths. Take two-fifths of the capital and subtract the shares: the remainder is, two-fifths of the capital less the share. Subtract from this remainder one-fourth and one-fifth of the same, namely, nine-twentieths of two-fifths, less as much of the share. The remainder is one-fifth and one-tenth of one-fifth of the capital less eleven-twentieths of the share. Add thereto three-fifths of the \PgE{109}capital: the sum is four-fifths and one-tenth of one-fifth of the capital, less eleven-twentieths of the share, equal to seven shares. Reduce this by removing the eleven-twentieths of a share, and adding them to the seven shares. Then you have the same four-fifths and one-tenth of one-fifth of capital, equal to seven shares and eleven-twentieths. Complete the capital by adding to any thing that you have nine forty-one parts. Then you have capital equal to nine shares and seventeen eighty-seconds. Now assume each portion to consist of eighty-two parts; then you have seven hundred and \Fol{81}fifty-five parts. Two-fifths of these are three hundred and two. Subtract from this the share of the daughter, which is eighty-two; there remain two hundred and twenty. Subtract from this one-fourth and one-fifth, namely, ninety-nine parts. There remain one hundred and twenty-one.

Add to this three-fifths of the capital, namely, four hundred and fifty-three. Then you have five hundred and seventy-four, to be divided into seven shares, each of eighty-two parts. This is the share of the daughter; each son receives twice as much.

If the heirs are the same, and he bequeaths to a person as much as the share of a son, less one-fourth and one-fifth of what remains of two-fifths (of the capital) after the deduction of the share; then you see that this legacy is likewise determined by two-fifths. Subtract two shares (of a daughter) from them, since every son receives two (such) shares; there remain \PgE{110}two-fifths of the capital less two (such) shares. Add thereto what was excepted from the legacy, namely, one-fourth and one-fifth of the two-fifths less nine-tenths of (a daughter’s) share.\Note{\NLead $\begin{aligned}[t]v&=\tfrac{1}{7}\text{ of the residue}=\text{a daughter's share.}\\ 2v&=\text{a son's share}\\ 1-2v+\tfrac{9}{20}[\tfrac{2}{5}-2v]&=7v\\ \text{i.e. }\tfrac{3}{5}+\tfrac{2}{5}-2v+\tfrac{9}{20}[\tfrac{2}{5}-2v]&=7v\\ \therefore \tfrac{3}{5}+\tfrac{29}{20}[\tfrac{2}{5}-2v]&=7v\\ \therefore \tfrac{3}{5}+\frac{29}{10\times5}=[7+\tfrac{29}{10}]v \qquad \therefore \tfrac{59}{5}&=99v\\ \therefore v=\tfrac{59}{495};\text{ a son's share}&=\tfrac{118}{495}\\ \text{and the legacy to the stranger}&=\tfrac{82}{495}\end{aligned}$} Then you have two-fifths and nine-tenths of one-fifth of the capital less two (daughter’s) shares and nine-tenths. Add to this three-fifths of the capital. Then you have one capital and nine-tenths of one-fifth of the capital less two (daughter’s) shares and nine-tenths, equal to seven (such) shares. Reduce this by removing the two shares and nine-tenths and adding them to the seven shares. Then you have one capital and nine-tenths of one-fifth of the capital, equal to nine shares of a daughter and nine-\Fol{82}tenths. Reduce this to one entire capital, by deducting nine fifty-ninths from what you have. There remains the capital equal to eight such shares and twenty-three fifty-ninths. Assume now each share (of a daughter) to contain fifty-nine parts. Then the whole heritage comprizes four hundred and ninety-five parts. Two-fifths of this are one hundred and ninety-eight \PgE{111}parts. Subtract therefrom the two shares (of a daughter) or one hundred and eighteen parts; there remain eighty parts. Subtract now that which was excepted, namely, one-fourth and one fifth of these eighty, or thirty-six parts; there remain for the legatee eighty-two parts. Deduct this from the parts in the total number of parts in the heritage, namely, four hundred and ninety-five. There remain four hundred and thirteen parts to be distributed into seven shares; the daughter receiving (one share or) fifty-nine (parts), and each son twice as much.

If he leaves two sons and two daughters, and bequeaths to some person as much as the share\Note{\NLead Since there are two sons and two daughters, each son receives $\tfrac{1}{3}$, and each daughter $\tfrac{1}{6}$ of the residue. Let $v=$ a daughter's share.\[\begin{aligned}\text{Let the 1st legacy}=x&=v-\tfrac{1}{5}[\tfrac{1}{3}-v]\\ \text{…… 2d ……}=y&=v-\tfrac{1}{3}[\tfrac{1}{3}-x-v]\\ \text{and 3d ……}&=\tfrac{1}{12}\\ 1-\tfrac{1}{12}-x-y&=6v\\ \text{i.e. }\tfrac{2}{3}-\tfrac{1}{12}+\tfrac{1}{3}-x-v+\tfrac{1}{3}[\tfrac{1}{3}-x-v]&=6v\\ \text{or }\tfrac{2}{3}-\tfrac{1}{12}+\tfrac{4}{3}[\tfrac{1}{3}-x-v]&=6v\\ \text{i.e. }\tfrac{7}{12}+\tfrac{4}{3}[\tfrac{1}{3}-v+\tfrac{1}{5}[\tfrac{1}{3}-v]-v]&=6v\\ \text{or }\tfrac{7}{12}+\tfrac{4}{3}[\tfrac{6}{5}[\tfrac{1}{3}-v]-v]&=6v\\ \text{or }\tfrac{7}{12}+\tfrac{8}{15}=\left[6+\frac{4\times11}{3\times5}\right]v&=\tfrac{134}{15}v\\ \text{or }\tfrac{7}{4}+\tfrac{8}{5}=\tfrac{134}{5}v \qquad \therefore v=\tfrac{67}{536}&=\tfrac{1}{8}\\ \text{The 1st Legacy}=x&=\tfrac{1}{12}\\ \text{The 2d ……}=y&=\tfrac{1}{12}\\ \text{A son's share}&=\tfrac{1}{4}\end{aligned}\]} of a \PgE{112}daughter less one-fifth of what remains from one-third after the deduction of that share; and to another person as much as the share of the other daughter less one-third of what remains from one-third after the deduction of all this; and to another person half one-sixth of his entire capital; then you observe that all these legacies are determined by the one-third. Take one-third of the capital, and subtract from it the share of a daughter; there remains one-third of the capital less one share. Add to this that which was excepted, namely, one-fifth of the one-third less one-fifth of the share: this gives one-third and one-fifth of one-third of \Fol{83}the capital less one and one-fifth portion. Subtract herefrom the portion of the second daughter; there remain one-third and one-fifth of one-third of the capital less two portions and one-fifth. Add to this that which was excepted; then you have one-third and three-fifths of one-third, less two portions and fourteen-fifteenths of a portion. Subtract herefrom half one-sixth of the entire capital: there remain twenty-seven sixtieths of the capital less the two shares and fourteen-fifteenths, which are to be subtracted. Add thereto two-thirds of the capital, and reduce it, by removing the shares which are to be subtracted, and adding them to the other shares. You have then one and seven-sixtieths of capital, equal to eight shares and fourteen-fifteenths. Reduce this to one capital by subtracting from every thing that you have seven-sixtieths. Then let a share be two hundred \PgE{113}and one;\Note{\NLead $\tfrac{201}{1608}=\tfrac{1}{8}=\tfrac{3}{24}=v;\text{ and }\tfrac{1}{12}=\tfrac{2}{24}=y$\NPar The common denominator 1608 is unnecessarily great.} the whole capital will be one thousand six hundred and eight.

If the heirs are the same, and he bequeaths to a person as much as the share of a daughter, and one-fifth of what remains from one-third after the deduction of that share; and to another as much as the share of the second daughter and one-third of what remains from one-fourth after the deduction of that share: then, in the computation,\Note{\NLead Let $x$ be the 1st legacy; $y$ the 2d; $v$ a daughter's share.\[\begin{aligned}1-x-y&=6v\\ x&=v+\tfrac{1}{5}[\tfrac{1}{3}-v]\\ y&=v+\tfrac{1}{3}[\tfrac{1}{4}-v]\\ \text{Then }1-\tfrac{1}{3}-\tfrac{1}{4}+\tfrac{1}{3}-v-\tfrac{1}{5}[\tfrac{1}{3}-v]+\tfrac{1}{4}-v-\tfrac{1}{3}[\tfrac{1}{4}-v]&=6v\\ \text{or }\tfrac{5}{12}+\tfrac{4}{5}[\tfrac{1}{3}-v]+\tfrac{2}{3}[\tfrac{1}{4}-v]&=6v\\ \therefore \tfrac{5}{12}+\tfrac{4}{15}+\tfrac{2}{12}&=[6+\tfrac{4}{5}+\tfrac{2}{3}]v\\ \therefore \tfrac{51}{60}=\tfrac{112}{15}v \qquad \therefore v=\tfrac{51}{448}&=\tfrac{153}{1344}\\ x=\tfrac{212}{1344};\ y&=\tfrac{214}{1344}\end{aligned}\]} you must consider that the two legacies are determined by one-fourth and one-third. Take one-third of the capital, and subtract from it one share; there remains one-third of the capital less one share. Then subtract one-fifth of the remainder, namely, one-fifth of one-third of the capital, less one-fifth of the share; there remain four-fifths of one-third, less four-fifths of the share. Then take also \Fol{84}one-fourth of the capital, and subtract from it one share; there remains one-fourth of the capital, less one share. Subtract one-third of this remainder: there \PgE{114}remain two-thirds of one-fourth of the capital, less two-thirds of one share. Add this to the remainder from the one-third of the capital; the sum will be twenty-six sixtieths of the capital, less one share and twenty-eight sixtieths. Add thereto as much as remains of the capital after the deduction of one-third and one-fourth from it; that is to say, one-fourth and one-sixth; the sum is seventeen-twentieths of the capital, equal to seven shares and seven-fifteenths. Complete the capital, by adding to the portions which you have three-seventeenths of the same. Then you have one capital, equal to eight shares and one-hundred-and-twenty hundred-and-fifty-thirds. Assume now one share to consist of one-hundred-and-fifty-three parts, then the capital consists of one thousand three hundred and forty-four. The legacy determined by one-third, after the deduction of one share, is fifty-nine; and the legacy determined by one-fourth, after the deduction of the share, is sixty-one.

If he leaves six sons, and bequeaths to a person as much as the share of a son and one-fifth of what remains of one-fourth; and to another person as much as the share of another son less one-fourth of what remains of one-third, after the deduction of the two first legacies and the second share; the computation is this:\Note{\NLead Let $x$ be the legacy to the 1st stranger, and $y$ …… 2d ……; $v=$ a son's share\[\begin{aligned}1-x-y&=6v\\ x=v+\tfrac{1}{5}[\tfrac{1}{4}-v];\ y&=v-\tfrac{1}{4}[\tfrac{1}{3}-x-v]\\ \text{i.e. }\tfrac{2}{3}+\tfrac{1}{3}-x-v+\tfrac{1}{4}[\tfrac{1}{3}-x-v]&=6v\\ \text{or }\tfrac{2}{3}+\tfrac{5}{4}[\tfrac{1}{3}-x-v]&=6v\\ \text{or }\tfrac{2}{3}+\tfrac{5}{4}[\tfrac{1}{3}-\tfrac{1}{4}+\tfrac{1}{4}-v-\tfrac{1}{5}[\tfrac{1}{4}-v]-v]&=6v\\ \text{or }\tfrac{2}{3}+\tfrac{5}{4}[\tfrac{1}{12}+\tfrac{4}{5}[\tfrac{1}{4}-v]-v]&=6v\\ \therefore \tfrac{2}{3}+\frac{5}{4\times12}+\tfrac{1}{4}&=[7+\tfrac{5}{4}]v\\ \therefore \tfrac{8}{3}+\tfrac{5}{12}+1=33v \qquad \therefore \frac{49}{12\times33}=\tfrac{49}{396}&=v\\ \therefore x=v+\tfrac{10}{396},\text{ and }y&=v-\tfrac{6}{396}\end{aligned}\]} You subtract one share from one-fourth of the capital; \PgE{115}\Fol{85}there remains one-fourth less the share. Remove then one-fifth of what remains of the one-fourth, namely, half one-tenth of the capital less one-fifth of the share. Then return to the one-third, and deduct from it half one-tenth of the capital, and four-fifths of a share, and one other share besides. The remainder then is one-third, less half one-tenth of the capital, and less one share and four-fifths. Add hereto one-fourth of the remainder, which was excepted, and assume the one-third to be eighty; subtracting from it half one-tenth of the capital, there remain of it sixty-eight less one share and four-fifths. Add to this one-fourth of it, namely, seventeen parts, less one-fourth of the shares to be subtracted from the parts. Then you have eighty-five parts less two shares and one-fourth. Add this to the other two-thirds of the capital, namely, one hundred and sixty parts. Then you have one and one-eighth of one-sixth of capital, less two shares and one-fourth, equal to six shares. Reduce this, by removing the shares which are to be subtracted, and adding \PgE{116}them to the other shares. Then you have one and one-eighth of one-sixth of capital, equal to eight shares and one-fourth. Reduce this to one capital, by subtracting from the parts as much as one forty-ninth of them. Then you have a capital equal to eight shares and four forty-ninths. Assume now every share to be forty-nine; then the entire capital will be three hundred and ninety-six: the share forty-nine; the legacy \Fol{86}determined by one-fourth, ten; and the exception from the second share will be six.

\ShHead{H28}{On the Legacy with a Dirhem}{On the Legacy with a Dirhem}{On the Legacy with a Dirhem}
“A man dies, and leaves four sons, and bequeaths to some one a dirhem, and as much as the share of a son, and one-fourth of what remains from one-third after the deduction of that share.” Computation:\Note{\NLead $\begin{aligned}[t]&\text{Let the capital}=1;\text{ a dirhem}=\delta;\\ &\text{the legacy}=x;\text{ and a son's share}=v\\ 1-x&=4v\\ x&=v+\tfrac{1}{4}[\tfrac{1}{3}-v]+\delta\\ \therefore \tfrac{2}{3}+\tfrac{1}{3}-v-\tfrac{1}{4}[\tfrac{1}{3}-v]-\delta&=4v\\ \therefore \tfrac{2}{3}+\tfrac{3}{4}[\tfrac{1}{3}-v]-\delta&=4v\\ \therefore \tfrac{2}{3}+\tfrac{1}{4}-\delta&=[4+\tfrac{3}{4}]v\\ \therefore \tfrac{11}{12}-\delta&=\tfrac{19}{4}v\\ \therefore \tfrac{11}{57}\text{ of the capital}-\tfrac{12}{57}\text{ of a dirhem}&=v\\ \text{and }\tfrac{13}{57}\text{ of the capital}+\tfrac{48}{57}\text{ of a dirhem}&=x,\text{ the legacy.}\end{aligned}$\NPar If we assume the capital to be so many dirhems, or a dirhem to be such a part of the capital, we shall obtain the value of the son's share in terms of a dirhem, or of the capital only.\NPar Thus, if we assume the capital to be 12 dirhems,\[\begin{aligned}v&=\tfrac{12}{57}[11-1]\delta=\tfrac{120}{57}\delta=2\tfrac{2}{19}\text{ dirhems,}\\ x&=\tfrac{12}{57}[13+4]\delta=\tfrac{204}{57}\delta=3\tfrac{11}{19}\text{ dirhems.}\end{aligned}\]} Take \PgE{117}one-third of the capital and subtract from it one share; there remains one-third, less one share. Then subtract one-fourth of the remainder, namely, one-fourth of one-third, less one-fourth of the share; then subtract also one dirhem; there remain three-fourths of one-third of the capital, that is, one-fourth of the capital, less three-fourths of the share, and less one dirhem. Add this to two-thirds of the capital. The sum is eleven-twelfths of the capital, less three-fourths of the share and less one dirhem, equal to four shares. Reduce this by removing three-fourths of the share and one dirhem; then you have eleven-twelfths of the capital, equal to four shares and three-fourths, plus one dirhem. Complete your capital, by adding to the shares and one dirhem one-eleventh of the same. Then you have the capital equal to five shares and two-elevenths \Fol{87}and one dirhem and one-eleventh. If you wish to exhibit the dirhem distinctly, do not complete your capital, but subtract one from the eleven on account of the dirhem, and divide the remaining ten by the portions, which are four and three-fourths. The quotient is two and two-nineteenths of a dirhem. Assuming, then, the capital to be twelve dirhems, each \PgE{118}share will be two dirhems and two-nineteenths. Or, if you wish to exhibit the share distinctly, complete your square, and reduce it, when the dirhem will be eleven of the capital.

If he leaves five sons, and bequeaths to some person a dirhem, and as much as the share of one of the sons, and one-third of what remains from one-third, and again, one-fourth of what remains from the one-third after the deduction of this, and one dirhem more; then the computation is this:\Note{\NLead Let the legacy $=x$; and a son's share $=v$\[\begin{aligned}1-x&=5v\\ \tfrac{2}{3}+\tfrac{1}{3}-v-\tfrac{1}{3}[\tfrac{1}{3}-v]-\delta-\tfrac{1}{4}[\tfrac{2}{3}[\tfrac{1}{3}-v]-\delta]-\delta&=5v\\ \text{i.e. }\tfrac{2}{3}+\tfrac{2}{3}[\tfrac{1}{3}-v]-\delta-\tfrac{1}{4}[\tfrac{2}{3}[\tfrac{1}{3}-v]-\delta]-\delta&=5v\\ \text{i.e. }\tfrac{2}{3}+\tfrac{3}{4}[\tfrac{2}{3}[\tfrac{1}{3}-v]-\delta]-\delta&=5v\\ \therefore \tfrac{2}{3}+\tfrac{1}{6}-\tfrac{1}{2}v-\tfrac{7}{4}\delta&=5v\\ \therefore \tfrac{5}{6}-\tfrac{7}{4}\delta&=\tfrac{11}{2}v\\ \therefore \tfrac{10}{66}\text{ of the capital}-\tfrac{21}{66}\text{ of a dirhem}&=v\\ \therefore \tfrac{16}{66}\text{ of the capital}+\tfrac{105}{66}\text{ of a dirhem}&=x,\text{ the legacy.}\end{aligned}\]\NPar If the capital $=\tfrac{45}{2}$ dirhems, or $\tfrac{1}{3}$ of the capital $=7\tfrac{1}{2}$ dirhems,\[v=\tfrac{34}{11}\text{ dirhems}=3\tfrac{1}{11}\text{ dirhems.}\]} You take one-third, and subtract one share; there remains one-third less one share. Subtract herefrom that which is still in your hands, namely, one-third of one-third less one-third of the share. Then subtract also the dirhem; there remain two-thirds of one-third, less two-thirds of the share and less one dirhem. Then subtract one-fourth of what you have, that is, one-eighteenth, less one-sixth of a share and less one-fourth of a dirhem, and \PgE{119}subtract also the second dirhem; the remainder is half one-third of the capital, less half a share and less one dirhem and three fourths; add thereto two-thirds of the capital, the sum is five-sixths of the capital, less one half of a share, and less one dirhem and three-fourths, \Fol{88}equal to five shares. Reduce this, by removing the half share and the one dirhem and three-fourths, and adding them to the (five) shares. Then you have five-sixths of capital, equal to five shares and a half plus one dirhem and three-fourths. Complete your capital, by adding to five shares and a half and to one dirhem and three-fourths, as much as one-fifth of the same. Then you have the capital equal to six shares and three-fifths plus two dirhems and one-tenth. Assume, now, each share to consist of ten parts, and one dirhem likewise of ten; then the capital is eighty-seven parts. Or, if you wish to exhibit the dirhem distinctly, take the one-third, and subtract from it the share; there remains one-third, less one share. Assume the one-third (of the capital) to be seven and a half (dirhems). Subtract one-third of what you have, namely, one-third of one-third;\Note{There is an omission here of the words “less one third of a share.”} there remain two-thirds of one-third, less two-thirds of the share: that is, five dirhems, less two-thirds of the share. Then subtract one, on account of the one dirhem, and you retain four dirhems, less two-thirds \PgE{120}of the share. Subtract now one-fourth of what you have, namely, one part less one-sixth of a share; and remove also one part on account of the one dirhem; the remainder, then, is two parts less half a share. Add this to the two-thirds of the capital, which is fifteen (dirhems). Then you have seventeen parts less half a share, equal to five shares. Reduce this, by removing half a share, and adding it to the five shares. Then it is seventeen parts, equal to \Fol{89}five shares and a half. Divide now seventeen by five and a half; the quotient is the value of one share, namely, three dirhems and one-eleventh; and one-third (of the capital) is seven and a half (dirhems).

If he leaves four sons, and bequeaths to some person as much as the share of one of his sons, less one-fourth of what remains from one-third after the deduction of the share, and one dirhem; and to another one-third of what remains from the one-third, and one dirhem; then this legacy is determined by one-third.\Note{\NLead Let the 1st legacy be $x$, the 2d $y$; and a son's share $=v$\[\begin{aligned}1-x-y&=4v\\ \text{i.e. }\tfrac{2}{3}+\tfrac{1}{3}-v+\tfrac{1}{4}[\tfrac{1}{3}-v]-\delta-\tfrac{1}{3}[\tfrac{1}{3}-v+\tfrac{1}{4}(\tfrac{1}{3}-v)-\delta]-\delta&=4v\\ \text{i.e. }\tfrac{2}{3}+\tfrac{2}{3}[\tfrac{1}{3}-v+\tfrac{1}{4}(\tfrac{1}{3}-v)-\delta]-\delta&=4v\\ \text{i.e. }\tfrac{2}{3}+\tfrac{2}{3}[\tfrac{5}{4}(\tfrac{1}{3}-v)-\delta]-\delta&=4v\\ \therefore \tfrac{2}{3}+\tfrac{5}{18}-\tfrac{5}{6}v-\tfrac{5}{3}\delta&=4v\\ \therefore \tfrac{17}{18}-\tfrac{5}{3}\delta&=\tfrac{29}{6}v\\ \therefore \tfrac{17}{87}-\tfrac{20}{58}\delta&=v\\ \text{also }\tfrac{14}{87}+\tfrac{33}{58}\delta&=x\\ \tfrac{5}{87}+\tfrac{47}{58}\delta&=y\end{aligned}\]} \PgE{121}Take one-third of the capital, and subtract from it one share; there remains one-third, less one share; add hereto one-fourth of what you have: then it is one-third and one-fourth of one-third, less one share and one-fourth. Subtract one dirhem; there remains one-third of one and one-fourth, less one dirhem, and less one share and one-fourth. There remains from the one-third as much as five-eighteenths of the capital, less two-thirds of a dirhem, and less five-sixths of a share. Now subtract the second dirhem, and you retain five-eighteenths of the capital, less one dirhem and two-thirds, and less five-sixths of a share. Add to this two-thirds of the capital, and you have seventeen-eighteenths of the capital, less one dirhem and two-thirds, and less five-sixths of a share, equal to four shares. Reduce this, by removing the quantities which are to be subtracted, and adding them to the shares; then you have seventeen-eighteenths of the capital, equal to four portions and five-sixths plus one \Fol{90}dirhem and two-thirds. Complete your capital by adding to the four shares and five-sixths, and one dirhem and two-thirds, as much as one-seventeenth of the same. Assume, then, each share to be seventeen, and also one dirhem to be seventeen.\Note{\NLead Capital $=\tfrac{87}{17}v+\tfrac{30}{17}\delta$ $\therefore$ if $v=17$, and $\delta=17$, capital $=117$} The whole capital will then be one hundred and seventeen. If you wish to exhibit the dirhem distinctly, proceed with it as I have shown you.

\PgE{122}If he leaves three sons and two daughters, and bequeaths to some person as much as the share of a daughter plus one dirhem; and to another one-fifth of what remains from one-fourth after the deduction of the first legacy, plus one dirhem; and to a third person one-fourth of what remains from one-third after the deduction of all this, plus one dirhem; and to a fourth person one-eighth of the whole capital, requiring all the legacies to be paid off by the heirs generally: then you calculate this by exhibiting the dirhems distinctly, which is better in such a case.\Note{\NLead Let the legacies to the three first legatees be, severally, $x$, $y$, $z$; the fourth legacy $=\tfrac{1}{8}$; and let a daughters' share $=v$.\[\begin{aligned}\therefore \tfrac{7}{8}-x-y-z&=8v\\ x=v+\delta;\quad y=\tfrac{1}{5}[\tfrac{1}{4}-x]+\delta;\quad z&=\tfrac{1}{4}[\tfrac{1}{3}-x-y]+\delta\\ \text{Then }\tfrac{7}{8}-\tfrac{1}{3}+\tfrac{1}{3}-x-y-\tfrac{1}{4}[\tfrac{1}{3}-x-y]-\delta&=8v\\ \therefore \tfrac{13}{24}+\tfrac{3}{4}[\tfrac{1}{3}-x-y]-\delta&=8v\\ \text{but }\tfrac{1}{3}-x-y&=\tfrac{1}{3}-\tfrac{1}{4}+\tfrac{1}{4}-x-\tfrac{1}{5}[\tfrac{1}{4}-x]-\delta\\ &=\tfrac{1}{12}+\tfrac{4}{5}[\tfrac{1}{4}-x]-\delta\\ &=\tfrac{1}{12}+\tfrac{1}{5}-\tfrac{4}{5}v-\tfrac{9}{5}\delta\\ &=\tfrac{17}{60}-\tfrac{4}{5}v-\tfrac{9}{5}\delta\\ \therefore \tfrac{13}{24}+\tfrac{3}{4}\times\tfrac{17}{60}-\tfrac{3}{5}v-[\tfrac{3}{4}\times\tfrac{9}{5}+1]\delta&=8v\\ \therefore \tfrac{181}{240}-\tfrac{47}{20}\delta=\tfrac{43}{5}v \quad \therefore v&=\tfrac{181}{2064}-\tfrac{564}{2064}\delta,\\ \text{and }1&=\tfrac{2064}{181}v+\tfrac{564}{181}\delta\\ x=\tfrac{181}{2064}+\tfrac{1500}{2064}\delta;\ y=\tfrac{67}{2064}+\tfrac{1764}{2064}\delta;\ z&=\tfrac{110}{2064}+\tfrac{1248}{2064}\delta\end{aligned}\]} Take one-fourth of the capital, and assume it to be six dirhems; the entire capital will be twenty-four dirhems. Subtract one share from the one-fourth; there remain six dirhems less one share. Subtract also one dirhem; there remain five dirhems less one share. Subtract \PgE{123}one-fifth of this remainder; there remain four dirhems, less four-fifths of a share. Now deduct the second dirhem, and you retain three dirhems, less four-fifths of a share. You know, therefore, that the legacy which was determined by one-fourth, is three dirhems, less four-fifths of a share. Return now to the one-third, which is eight, and subtract from it three dir\Fol{91}hems, less four-fifths of a share. There remain five dirhems, less four-fifths of a share. Subtract also one-fourth of this and one dirhem, for the legacy; you then retain two dirhems and three-fourths, less three-fifths of a share. Take now one-eighth of the capital, namely, three; after the deduction of one-third, you retain one-fourth of a dirhem, less three-fifths of a share. Return now to the two-thirds, namely, sixteen, and subtract from them one-fourth of a dirhem less three-fifths of a share; there remain of the capital fifteen dirhems and three-fourths, less three-fifths of a share, which are equal to eight shares. Reduce this, by removing three-fifths of a share, and adding them to the shares, which are eight. Then you have fifteen dirhems and three-fourths, equal to eight shares and three-fifths. Make the division: the quotient is one share of the whole capital, which is twenty-four (dirhems). Every daughter receives one dirhem and one-hundred-and-forty-three one-hundred-and-seventy-second parts of a dirhem.\Note{\NLead $v=\tfrac{181}{2064}$ of the capital $-\tfrac{564}{2064}$ of a dirhem. If we assume the capital to be equal to 24 dirhems\[\begin{aligned}v&=\frac{181\times24-564}{2064}\text{ dirhems}=\frac{4344-564}{2064}\delta\\ &=\tfrac{3780}{2064}\delta=1\tfrac{143}{172}\text{ dirhems.}\end{aligned}\]}

\PgE{124}If you prefer to produce the shares distinctly, take one-fourth of the capital, and subtract from it one share; there remains one-fourth of the capital less one share. Then subtract from this one dirhem: then subtract one-fifth of the remainder of one-fourth, which is one-fifth of one-fourth of the capital, less one-fifth of the share and less one-fifth of a dirhem; and subtract also the second dirhem. There remain four-fifths of the one-fourth less four-fifths of a share, and less one dirhem and four-fifths. The legacies paid out of one fourth amount to twelve two-hundred-and-\Fol{92}fortieths of the capital and four-fifths of a share, and one dirhem and four-fifths. Take one-third, which is eighty, and subtract from it twelve, and four-fifths of a share, and one dirhem and four-fifths, and remove one-fourth of what remains, and one dirhem. You retain, then, of the one-third, only fifty-one, less three-fifths of a share, less two dirhems and seven-twentieths. Subtract herefrom one-eighth of the capital, which is thirty, and you retain twenty-one, less three-fifths of a share, and less two dirhems and seven-twentieths, and two-thirds of the capital, being equal to eight shares. Reduce this, by removing that which is to be subtracted, and adding it to the eight shares. Then you have one hundred and eighty-one parts of the \PgE{125}capital, equal to eight shares and three-fifths, plus two dirhems and seven twentieths. Complete your capital, by adding to that which you have fifty-nine one-hundred-and-eighty-one parts. Let, then, a share be three hundred and sixty-two, and a dirhem likewise three hundred and sixty-two.\Note{\NLead The capital $=\tfrac{2064}{181}v+\tfrac{564}{181}\delta$\NPar If we assume $v=362$, and $\delta=362$, the capital $=5256$\NPar Then $x=724$; $y=480$; $z=499$; $\tfrac{1}{8}$th of capital $=657$.} The whole capital is then five thousand two hundred and fifty-six, and the legacy out of one-fourth\Note{The text ought to stand “the two first legacies are” instead of “the legacy out of one-fourth is.”\par\smallskip\noindent\hskip1.35em{\renewcommand{\arraystretch}{1.3}\begin{tabular}{@{}lr@{}}The first legacy is …………… & 724\\ The second …………………… & 480\\ $\therefore$ the first $+$ second legacy $=$ & 1204\strut\end{tabular}}} is one thousand two hundred and four, and that out of one-third is four hundred and ninety-nine, and the one-eighth is six hundred and fifty-seven.

\ShHead{H29}{On Completement}{On Completement}{On Completement}
“A woman dies and leaves eight daughters, a mo\Fol{93}ther, and her husband, and bequeaths to some person as much as must be added to the share of a daughter to make it equal to one-fifth of the capital; and to another person as much as must be added to the share of the mother to make it equal to one-fourth of \PgE{126}the capital.”\Note{\NLead In this case, the mother has $\tfrac{2}{13}$; and each daughter has $\tfrac{1}{13}$ of the residue.\[\begin{aligned}1-x-y&=13v\\ \text{i.e. }1-\tfrac{1}{5}+v-\tfrac{1}{4}+2v&=13v\\ \therefore \tfrac{11}{20}=10v \qquad \therefore v=\tfrac{11}{200};\ x=\tfrac{29}{200};\ y&=\tfrac{28}{200}\end{aligned}\]} Computation: Determine the parts of the residue, which in the present instance are thirteen. Take the capital, and subtract from it one-fifth of the same, less one part, as the share of a daughter: this being the first legacy. Then subtract also one-fourth, less two parts, as the share of the mother: this being the second legacy. There remain eleven-twentieths of the capital, which, when increased by three parts, are equal to thirteen parts. Remove now from thirteen parts the three parts on account of the three parts (on the other side), and you retain eleven-twentieths of the capital, equal to ten parts. Complete the capital, by adding to the ten parts as much as nine-elevenths of the same; then you find the capital equal to eighteen parts and two-elevenths. Assume now each part to be eleven; then the whole capital is two hundred, each part is eleven; the first legacy will be twenty-nine, and the second twenty-eight.

If the case is the same, and she bequeaths to some person as much as must be added to the share \Fol{94}of the husband to make it equal to one-third, and to another person as much as must be added to the share of the mother to make it equal to one-fourth; and to a \PgE{127}third as much as must be added to the share of a daughter to make it equal to one-fifth; all these legacies being imposed on the heirs generally: then you divide the residue into thirteen parts.\Note{\NLead $\begin{aligned}[t]1-[\tfrac{1}{3}-3v]-[\tfrac{1}{4}-2v]-[\tfrac{1}{5}-v]&=13v\\ \text{i.e. }1-\tfrac{1}{3}-\tfrac{1}{4}-\tfrac{1}{5}&=7v\\ \therefore \tfrac{13}{60}&=7v\\ \therefore v&=\tfrac{13}{420}\end{aligned}$} Take the capital, and subtract from it one-third, less three parts, being the share of the husband; and one-fourth, less two parts, being the share of the mother; and lastly, one-fifth less one part, being the share of a daughter. The remainder is thirteen-sixtieths of the capital, which, when increased by six parts, is equal to thirteen parts. Subtract the six from the thirteen parts: there remain thirteen-sixtieths of the capital, equal to seven parts. Complete your capital by multiplying the seven parts by four and eight-thirteenths, and you have a capital equal to thirty-two parts and four-thirteenths. Assuming then each part to be thirteen, the whole capital is four hundred and twenty.

If the case is the same, and she bequeaths to some person as much as must be added to the share of the mother to make it one-fourth of the capital; and to another as much as must be added to the portion of a daughter, to make it one-fifth of what remains of the capital, after the deduction of the first legacy; then \PgE{128}you constitute the parts of the residue by taking them out of thirteen.\Note{\NLead $\begin{aligned}[t]1-x-y&=13v\\ x=\tfrac{1}{4}-2v;\quad y&=\tfrac{1}{5}[1-x]-v\\ 1-x-\tfrac{1}{5}[1-x]+v&=13v\\ \tfrac{4}{5}[1-x]=12v \qquad \therefore \tfrac{4}{5}[\tfrac{3}{4}+2v]&=12v\\ \therefore \tfrac{3}{5}=[12-\tfrac{8}{5}]v&=\tfrac{52}{5}v\\ \therefore v=\tfrac{3}{52} \qquad \therefore x=\tfrac{7}{52},\ y&=\tfrac{6}{52}\end{aligned}$} Take the capital, and subtract from it one-fourth less two parts; and again, subtract one-fifth of what you retain of the capital, less one part; then look how much remains of the capital after the deduction of the parts. This remainder, namely, three-fifths of the capital, when increased by two parts and three-fifths, will be equal to thirteen parts. Subtract two parts and three-fifths from thirteen parts, \Fol{95}there remain ten parts and two-fifths, equal to three-fifths of capital. Complete the capital, by adding to the parts which you have, as much as two-thirds of the same. Then you have a capital equal to seventeen parts and one-third. Assume a part to be three, then the capital is fifty-two, each part three; the first legacy will be seven, and the second six.

If the case is the same, and she bequeaths to some person as much as must be added to the share of the mother to make it one-fifth of the capital, and to another one-sixth of the remainder of the capital; then \PgE{129}the parts are thirteen.\Note{\NLead $\begin{aligned}[t]1-x-y&=13v\\ x=\tfrac{1}{5}-2v;\quad y&=\tfrac{1}{6}[1-x]\\ 1-x-\tfrac{1}{6}[1-x]&=13v\\ \therefore \tfrac{5}{6}[1-x]&=13v\\ \therefore \tfrac{5}{6}[\tfrac{4}{5}+2v]&=13v\\ \therefore \tfrac{2}{3}+\tfrac{5}{3}v&=13v\\ \therefore \tfrac{2}{3}=\tfrac{34}{3}v \qquad \therefore v=\tfrac{1}{17};\quad x=\tfrac{7}{85};\quad y&=\tfrac{13}{85}\end{aligned}$} Take the capital, and subtract from it one-fifth less two parts; and again, subtract one-sixth of the remainder. You retain two-thirds of the capital, which, when increased by one part and two-thirds, are equal to thirteen parts. Subtract the one part and two-thirds from the thirteen parts: there remain two thirds of the capital, equal to eleven parts and one-third. Complete your capital, by adding to the parts as much as their moiety; thus you find the capital equal to seventeen parts. Assume now the capital to be eighty-five, and each part five; then the first legacy is seven, and the second thirteen, and the remaining sixty-five are for the heirs.

If the case is the same, and she bequeaths to some person as much as must be added to the share of the mother, to make it one-third of the capital, less that sum which must be added to make the share of a daughter equal to one-fourth of what remains of the capital after the deduction of the above complement; \Fol{96}then the parts are thirteen.\Note{\NLead $\begin{aligned}[t]1-x+y=13v;\quad\text{and }x=\tfrac{1}{3}-2v;\quad y&=\tfrac{1}{4}[1-x]-v\\ \therefore 1-x+\tfrac{1}{4}[1-x]-v&=13v\\ \therefore \tfrac{5}{4}[1-x]=14v \qquad \therefore \tfrac{5}{4}[\tfrac{2}{3}+2v]&=14v\\ \therefore \tfrac{5}{6}=\tfrac{23}{2}v \qquad \therefore v=\tfrac{5}{69};\quad x-y&=\tfrac{4}{69}\end{aligned}$} Take the capital, and \PgE{130}subtract from it one-third less two parts, and add to the remainder one-fourth (of such remainder) less one part; then you have five-sixths of the capital and one part and a half, equal to thirteen parts. Subtract one part and a half from thirteen parts. There remain eleven parts and a half, equal to five-sixths of the capital. Complete the capital, by adding to the parts as much as one-fifth of them. Thus you find the capital equal to thirteen parts and four-fifths. Assume, now, a part to be five, then the capital is sixty-nine, and the legacy four.

“A man dies, and leaves a son and five daughters, and bequeaths to some person as much as must be added to the share of the son to complete one-fifth and one-sixth, less one-fourth of what remains of one-third after the subtraction of the complement.”\Note{\NLead Since there are five daughters and one son, each daughter receives $\tfrac{1}{7}$, and the son $\tfrac{2}{7}$ of the residue.\[\begin{aligned}1-x=7v;\quad \tfrac{1}{5}+\tfrac{1}{6}&=\tfrac{11}{30}\\ \therefore \tfrac{2}{3}+\tfrac{1}{3}-\tfrac{11}{30}+2v+\tfrac{1}{4}[\tfrac{1}{3}-\tfrac{11}{30}+2v]&=7v\\ \therefore \tfrac{2}{3}-\tfrac{1}{30}+2v+\tfrac{1}{4}[-\tfrac{1}{30}+2v]&=7v\\ \therefore \tfrac{2}{3}+\tfrac{5}{4}[-\tfrac{1}{30}+2v]&=7v\\ \therefore \tfrac{4}{6}-\tfrac{1}{24}&=\tfrac{9}{2}v\\ \therefore \tfrac{5}{8}=\tfrac{9}{2}v \qquad \therefore v=\tfrac{5}{36},\text{ and }x&=\tfrac{1}{36}\end{aligned}\]} Take one-third of the capital, and subtract from it one-fifth and one-sixth of the capital, less two (seventh) parts; so that you retain two parts less four one hundred and twentieths of the capital. Then add it to the exception, which is half a part less one one hundred and \PgE{131}twentieth, and you have two parts and a half less five one hundred and twentieths of capital. Add hereto two-thirds of the capital, and you have seventy-five one hundred and twentieths of the capital and two parts and a half, equal to seven parts. Subtract, now, two parts and a half from seven, and you retain seventy-five one hundred and twentieths, or five-eighths, equal \Fol{97}to four parts and a half. Complete your capital, by adding to the parts as much as three-fifths of the same, and you find the capital equal to seven parts and one-fifth part. Let each part be five; the capital is then thirty-six, each portion five, and the legacy one.

If he leaves his mother, his wife, and four sisters, and bequeaths to a person as much as must be added to the shares of the wife and a sister, in order to make them equal to the moiety of the capital, less two-sevenths of the sum which remains from one-third after the deduction of that complement; the Computation is this:\Note{\NLead From the context it appears, that when the heirs of the residue are a mother, a wife, and 4 sisters, the residue is to be divided into 13 parts, of which the wife and one sister, together, take 5: therefore the mother and 3 sisters, together, take 8 parts. Each sister, therefore, must take not less than $\tfrac{1}{13}$, nor more than $\tfrac{2}{13}$. In the case stated at page 102, a sister was made to inherit as much as a wife; in the present case that is not possible; but the widow must take not less than $\tfrac{3}{13}$; and each sister not more than $\tfrac{2}{13}$. Probably, in this case, the mother is supposed to inherit $\tfrac{2}{13}$; the wife $\tfrac{3}{13}$; each sister $\tfrac{2}{13}$.\[\begin{aligned}x+5v=\tfrac{1}{2};\quad 1-x+\tfrac{2}{7}[\tfrac{1}{3}-x]&=13v\\ \therefore \tfrac{2}{3}+\tfrac{1}{3}-x+\tfrac{2}{7}[\tfrac{1}{3}-x]&=13v\\ \therefore \tfrac{2}{3}+\tfrac{9}{7}[\tfrac{1}{3}-x]&=13v\\ \therefore \tfrac{2}{3}+\tfrac{9}{7}[-\tfrac{1}{6}+5v]&=13v\\ \therefore \tfrac{2}{3}-\tfrac{3}{14}&=[13-\tfrac{45}{7}]v\\ \therefore \tfrac{19}{42}=\tfrac{46}{7}v \qquad \therefore \tfrac{19}{276}&=v\\ \therefore x=\tfrac{43}{276},\text{ and the residue}&=\tfrac{247}{276}\end{aligned}\]\NPar The author unnecessarily takes $7\times276=1932$ for the common denominator.} If \PgE{132}you take the moiety from one-third, there remains one-sixth. This is the sum excepted. It is the share of the wife and the sister. Let it be five (thirteenth) parts. What remains of the one-third is five parts less one-sixth of the capital. The two-sevenths which he has excepted are two-sevenths of five parts less two-sevenths of one-sixth of the capital. Then you have six parts and three-sevenths, less one-sixth and two-sevenths of one-sixth of the capital. Add hereto two-thirds of the capital; then you have nineteen forty-seconds of the capital and six parts and three-sevenths, equal to thirteen parts. Subtract herefrom the six parts and three-sevenths. There remain nineteen forty-seconds of the capital, equal to six parts and four-sevenths. Complete your capital by adding to it its double and four-nineteenths of it. Then you find the capital equal to fourteen parts, and seventy \Fol{98}one hundred and thirty-thirds of a part. Assume one part to be one hundred and thirty-three; then the whole capital is one thousand nine hundred and thirty-\PgE{133}two; each part is one hundred and thirty-three, the completion of it is three hundred and one, and the exception of one-third is ninety-eight, so that the remaining legacy is two hundred and three. For the heirs remain one thousand seven hundred and twenty-nine.

\ChHead{H30}{Computation of returns\Note{The solutions which the author has given of the remaining problems of this treatise, are, mathematically considered, for the most part incorrect. It is not that the problems, when once reduced into equations, are incorrectly worked out; but that in reducing them to equations, arbitrary assumptions are made, which are foreign or contradictory to the data first enounced, for the purpose, it should seem, of forcing the solutions to accord with the established rules of inheritance, as expounded by Arabian lawyers.\NPar The object of the lawyers in their interpretations, and of the author in his solutions, seems to have been, to favour heirs and next of kin; by limiting the power of a testator, during illness, to bequeath property, or to emancipate slaves; and by requiring payment of heavy ransom for slaves whom a testator might, during illness, have directed to be emancipated.}}{Computation of returns}{Computation of returns}
\ShHead{H31}{On Marriage in Illness}{On Marriage in Illness}{On Marriage in Illness}
“A man, in his last illness, marries a wife, paying (a marriage settlement of) one hundred dirhems, besides which he has no property, her dowry being \PgE{134}ten dirhems. Then the wife dies, bequeathing one-third of her property. After this the husband dies.”\Note{\NLead Let $s$ be the sum, including the dowry, paid by the man, as a marriage settlement; $d$ the dowry; $x$ the gift to the wife, which she is empowered to bequeath if she pleases.\NPar She may bequeath, if she pleases, $d+x$; she actually does bequeath $\tfrac{1}{3}[d+x]$; the residue is $\tfrac{2}{3}[d+x]$, of which one half, \emph{viz.} $\tfrac{1}{3}[d+x]$ goes to her heirs, and the other half reverts to the husband $\therefore$ the husband's heirs have $s-[d+x]+\tfrac{1}{3}[d+x]$ or $s-\tfrac{2}{3}[d+x]$; and since what the wife has disposed of, exclusive of the dowry, is $x$, twice which sum the husband is to receive, $s-\tfrac{2}{3}[d+x]=2x$ $\therefore \tfrac{1}{8}[3s-2d]=x$. But $s=100$; $d=10$ $\therefore x=35$; $d+x=45$; $\tfrac{1}{3}[d+x]=15$. Therefore the legacy which she bequeaths is 15, her husband receives 15, and her other heirs, 15. The husband's heirs receive $2x=70$.\NPar But had the husband also bequeathed a legacy, then, as we shall see presently, the law would have defeated, in part, the woman's intentions.} Computation: You take from the one hundred that which belongs entirely to her, on account of the dowry, namely, ten dirhems; there remain ninety dirhems, out of which she has bequeathed a legacy. Call the sum given to her (by her husband, exclusive of her dowry) thing; subtracting it, there remain ninety dirhems less thing. Ten dirhems and thing are already in her hands; she has disposed of one third of her property, which is three dirhems and one-third, and one-third of thing; there remain six dirhems and \PgE{135}two-thirds plus two-thirds of thing, the moiety of which, namely, three dirhems and one-third plus one-third of thing, returns as his portion to the husband.\Note{In other cases, as appears from pages 92 and 93, a husband inherits one-fourth of the residue of his wife's estate, after deducting the legacies which she may have bequeathed. But in this instance he inherits half the residue. If she die in debt, the debt is first to be deducted from her property, at least to the extent of her dowry (see the next problem.)} Thus the heirs of the husband obtain (as his share) ninety-three dirhems and one-third, less two-thirds of \Fol{99}thing; and this is twice as much as the sum given to the woman, which was thing, since the woman had power to bequeath one-third of all which the husband left;\Note{When the husband makes a bequest to a stranger, the third is reduced to one-sixth. Vide p. 137.} and twice as much as the gift to her is two things. Remove now the ninety-three and one-third, from two-thirds of thing, and add these to the two things. Then you have ninety-three dirhems and one-third equal to two things and two-thirds. One thing is three-eighths of it, namely, as much as three-eighths of the ninety-three and one-third, that is, thirty-five dirhems.

If the question is the same, with this exception only, that the wife has ten dirhems of debts, and that she bequeaths one-third of her capital; then the Computa\PgE{136}tion is as follows:\Note{\NLead The same things being assumed as in the last example, $s-[d+x]$ remains with the husband; $d$ goes to pay the debts of the wife; and $\tfrac{x}{3}$ reverts from the wife to the husband.\[\therefore s-d-\tfrac{2}{3}x=2x \qquad \therefore \tfrac{3}{8}[s-d]=x\]\NPar $\therefore$ if $s=100$, and $d=10$, $x=33\tfrac{3}{4}$; she bequeaths $11\tfrac{1}{4}$; $11\tfrac{1}{4}$ reverts to her husband; and her other heirs receive $11\tfrac{1}{4}$. The husband's heirs receive $2x=67\tfrac{1}{2}$.} Give to the wife the ten dirhems of her dowry, so that there remain ninety dirhems, out of which she bequeaths a legacy. Call the gift to her thing; there remain ninety less thing. At the disposal of the woman is therefore ten plus thing. From this her debts must be subtracted, which are ten dirhems. She retains then only thing. Of this she bequeaths one-third, namely, one-third of thing: there remains two-thirds of thing. Of this the husband receives by inheritance the moiety, namely, one-third of thing. The heirs of the husband obtain, therefore, ninety dirhems, less two-thirds of thing; and this is twice as much as the gift to her, which was thing; that is, two things. Reduce this, by removing the two-thirds of thing from ninety, and adding them to two things. Then you have ninety dirhems, equal to two things and two-thirds. One thing is three-eighths of this; that is to say, thirty-three dirhems and three-fourths, which is the gift (to the wife).

If he has married her, paying (a marriage settle\PgE{137}\Fol{100}ment of) one hundred dirhems, her dowry being ten dirhems, and he bequeaths to some person one-third of his property; then the computation is this:\Note{\NLead This case is distinguished from that in page 133 by two circumstances; first, that the woman does not make any bequest; second, that the husband bequeaths one-third of his property.\NPar Suppose the husband not to make any bequest. Then, since the woman had at her disposal $d+x$, but did not make any bequest, $\tfrac{1}{2}[d+x]$ reverts to her husband; and the like amount goes to her other heirs.\[\therefore s-[d+x]+\tfrac{1}{2}[d+x]=2x \qquad \therefore x=\tfrac{1}{5}[2s-d]\]\NPar and since $s=100$, and $d=10$; $x=38$; $d+x=48$; $\tfrac{1}{2}[d+x]=24$ reverts to the husband, and the like sum goes to her other heirs; and $2x=76$, belongs to the husband's heirs.\NPar Now suppose the husband to bequeath one-third of his property. The law here interferes with the testator's right of bequeathing; and provides that whatever sum is at the disposal of the wife, the same sum shall be at the disposal of the husband; and that the sum to be retained by the husband's heirs shall be twice the sum which the husband and wife together may dispose of.\[\therefore s-\tfrac{1}{2}[d+x]-x=4x\]\NPar $\therefore \tfrac{1}{11}[2s-d]=x$; if $s=100$, and $d=10$; $x=\tfrac{190}{11}=17\tfrac{3}{11}$; $d+x=27\tfrac{3}{11}$; $\tfrac{1}{2}[d+x]=13\tfrac{7}{11}$ reverts to the husband, and the like sum goes to the other heirs of the woman; $17\tfrac{3}{11}$ is what the husband bequeaths; and $69\tfrac{1}{11}=4x$ goes to the husband's heirs.} Pay to the woman her dowry, that is, ten dirhems; there remain ninety dirhems. Herefrom pay the gift to her, thing; then pay likewise to the legatee who is to receive one-third, thing: for the one-third is divided \PgE{138}into two moieties between them, since the wife cannot take any thing, unless the husband takes the same. Therefore give, likewise, to the legatee who is to have one-third, thing. Then return to the heirs of the husband. His inheritance from the woman is five dirhems and half a thing. There remains for the heirs of the husband ninety-five less one thing and a half, which is equal to four things. Reduce this, by removing one thing and a half, and adding it to the four things. There remain ninety-five, equal to five things and a half. Make them all moieties; there will be eleven moieties; and one thing will be equal to seventeen dirhems and three-elevenths, and this will be the legacy.

“A man has married a wife paying (a marriage settlement of) one hundred dirhems, her dowry being ten dirhems; and she dies before him, leaving ten dirhems, and bequeathing one-third of her capital; afterwards the husband dies, leaving one hundred and twenty dirhems, and bequeathing to some person one-third of his capital.” Computation:\Note{\NLead Let $c$ be the property which the wife leaves, besides $d$ the dowry, and $x$ the gift from the husband. She bequeaths $\tfrac{1}{3}[c+d+x]$; $\tfrac{1}{3}[c+d+x]$ goes to her husband; and $\tfrac{1}{3}[c+d+x]$ to her other heirs. The husband leaves property $s$, out of which must be paid the dowry, $d$; the gift to the wife, $x$; and the bequest he makes to the stranger, $x$; and his heirs receive from the wife's heirs $\tfrac{1}{3}[c+d+x]$\NPar $s-d-2x+\tfrac{1}{3}[c+d+x]=4x$, according to the law of inheritance.\[\begin{gathered}\therefore 3s+c-2d=17x,\text{ and }x=\frac{3s+c-2d}{17}\\ \text{If }s=120,\ c=10,\text{ and }d=10,\ x=\tfrac{350}{17}=20\tfrac{10}{17}\\ c+d+x=40\tfrac{10}{17};\quad \tfrac{1}{3}[c+d+x]=13\tfrac{9}{17}\end{gathered}\]\NPar The wife bequeaths $13\tfrac{9}{17}$; $13\tfrac{9}{17}$ go to her husband, and $13\tfrac{9}{17}$ to her other heirs.\NPar The husband bequeaths to the stranger $20\tfrac{10}{17}$; he gives the same sum to the wife; and $4x=82\tfrac{6}{17}$ go to his heirs.} Give to the wife her dowry, \PgE{139}namely, ten dirhems; then one hundred and ten dirhems \Fol{101}remain for the heirs of the husband. From these the gift to the wife is thing, so that there remain one hundred and ten dirhems less thing; and the heirs of the woman obtain twenty dirhems plus thing. She bequeaths one-third of this, namely, six dirhems and two-thirds, and one-third of thing. The moiety of the residue, namely, six dirhems and two-thirds plus one-third of thing, returns to the heirs of the husband: so that one hundred and sixteen and two-thirds, less two-thirds of thing, come into their hands. He has bequeathed one-third of this, which is thing. There remain, therefore, one hundred and sixteen dirhems and two-thirds less one thing and two-thirds, and this is twice as much as the husband’s gift to the wife added to his legacy to the stranger, namely, four things. Reduce this, and you find one hundred and sixteen dirhems and two-thirds, equal to five things and two-thirds. Consequently one thing is equal to \PgE{140}twenty dirhems and ten-seventeenths; and this is the legacy.

\ShHead{H32}{On Emancipation in Illness}{On Emancipation in Illness}{On Emancipation in Illness}
“Suppose that a man on his death-bed were to emancipate two slaves; the master himself leaving a son and a daughter. Then one of the two slaves dies, leaving a daughter and property to a greater amount than his price.”\Note{\NLead From the property of the slave, who dies, is to be deducted and paid to the master's heirs, first, two-thirds of the original cost of that slave, and secondly what is wanting to complete the ransom of the other slave. Call the amount of these two sums $p$; and the property which the slave leaves $\alpha$.\NPar Next, as to the residue of the slaves' property:\NPar First. If the slave dies before the master, the master's son takes $\tfrac{1}{2}[\alpha-p]$; the master's daughter $\tfrac{1}{4}[\alpha-p]$, and the slave's daughter $\tfrac{1}{4}[\alpha-p]$.\NPar Second. If the slave dies after the master; the master's son is to receive $\tfrac{2}{3}p$, and the master's daughter $\tfrac{1}{3}p$; and then the master's son takes $\tfrac{1}{2}[\alpha-p]$, and the slave's daughter $\tfrac{1}{2}[\alpha-p]$.} You take two-thirds of his price, and what the other slave has to return (in order to complete his \Fol{102}ransom). If the slave die before the master, then the son and the daughter of the latter partake of the heritage, in such proportion, that the son receives as much as the two daughters together. But if the slave die after the master, then you take two-thirds of his value and what is returned by the other slave, and distribute \PgE{141}it between the son and the daughter (of the master), in such a manner, that the son receives twice as much as the daughter; and what then remains (from the heritage of the slave) is for the son alone, exclusive of the daughter; for the moiety of the heritage of the slave descends to the daughter of the slave, and the other moiety, according to the law of succession, to the son of the master, and there is nothing for the daughter (of the master).

It is the same, if a man on his death-bed emancipates a slave, besides whom he has no capital, and then the slave dies before his master.

If a man in his illness emancipates a slave, besides whom he possesses nothing, then that slave must ransom himself by two-thirds of his price. If the master has anticipated these two-thirds of his price and has spent them, then, upon the death of the master, the slave must pay two-thirds of what he retains.\Note{\NLead The slave retains one-third of his price; and this he must redeem at two-thirds of its value; namely at $\tfrac{2}{3}\times\tfrac{1}{3}=\tfrac{2}{9}$ of his original price.} But if the master has anticipated from him his whole price and spent it, then there is no claim against the slave, since he has already paid his entire price.

“Suppose that a man on his death-bed emancipates a slave, whose price is three hundred dirhems, not having any property besides; then the slave dies, leaving three hundred dirhems and a daughter.” The \PgE{142}computation is this:\Note{\NLead Let the slave's original cost be $a$; the property which he dies possessed of, $\alpha$; what the master bequeaths to the slave, in emancipating him, $x$. Then the net property which the slave dies possessed of is $\alpha+x-a$. $\tfrac{1}{2}[\alpha+x-a]$ belongs, by law, to the master; and $\tfrac{1}{2}[\alpha+x-a]$ to the slave's daughter. The master's heirs, therefore, receive the ransom, $a-x$, and the inheritance, $\tfrac{1}{2}[\alpha+x-a]$; that is, $\tfrac{1}{2}[\alpha+a-x]$; and on the same principle as the slave, when emancipated, is allowed to ransom himself at two-thirds of his cost, the law of the case is that 2 are to be taken, where 1 is given.\[\begin{gathered}\therefore \tfrac{1}{2}[\alpha+a-x]=2x \qquad \therefore x=\tfrac{1}{5}[\alpha+a]\\ \text{The daughter's share of the inheritance}=\tfrac{1}{5}[3\alpha-2a]\\ \text{The master's heirs receive …… }\tfrac{2}{5}[\alpha+a]\end{gathered}\]\NPar If, as in the example, $\alpha=a$, $x=\tfrac{2}{5}a$; the daughter's share $=\tfrac{1}{5}a$; the heirs of the master receive $\tfrac{4}{5}a$.} Call the legacy to the slave thing. He has to return the remainder of his price, after the deduction of the legacy, or three hundred less thing. This ransom, of three hundred less thing, belongs to the master. Now the slave dies, and leaves thing and a \Fol{103}daughter. She must receive the moiety of this, namely, one half of thing; and the master receives as much. Therefore the heirs of the master receive three hundred less half a thing, and this is twice as much as the legacy, which is thing, namely, two things. Reduce this by removing half a thing from the three hundred, and adding it to the two things. Then you have three hundred, equal to two things and a half. One thing is, therefore, as much as two-fifths of three hundred, \PgE{143}namely, one hundred and twenty. This is the legacy (to the slave,) and the ransom is one hundred and eighty.

“Some person on his sick-bed has emancipated a slave, whose price is three hundred dirhems; the slave then dies, leaving four hundred dirhems and ten dirhems of debt, and two daughters, and bequeathing to a person one-third of his capital; the master has twenty dirhems debts.” The computation of this case is the following:\Note{\NLead Let the slave's original cost $=a$; the property he dies possessed of $=\alpha$; the debt he owes $=\varepsilon$\NPar He leaves two daughters, and bequeaths to a stranger one-third of his capital.\NPar The master owes debts to the amount $\mu$; where $a=300$; $\alpha=400$; $\varepsilon=10$; $\mu=20$.\NPar Let what the master gives to the slave, in emancipating him $=x$.\NPar Slave's ransom $=a-x$; slave's property $-$ slave's ransom $=\alpha+x-a$\[\begin{aligned}\text{Slave's property}-\text{ransom}-\text{debt}&=\alpha+x-a-\varepsilon\\ \text{Legacy to stranger}&=\tfrac{1}{3}[\alpha+x-a-\varepsilon]\\ \text{Residue ……}&=\tfrac{2}{3}[\alpha+x-a-\varepsilon]\end{aligned}\]\NPar The master, and each daughter, are, by law, severally entitled to $\tfrac{1}{3}\times\tfrac{2}{3}[\alpha+x-a-\varepsilon]$\NPar The master's heirs receive altogether $a-x+\tfrac{2}{9}[\alpha+x-a-\varepsilon]$ or $\tfrac{7}{9}[a-x]+\tfrac{2}{9}[\alpha-\varepsilon]$, which, on the principle that 2 are to be taken for 1 given, ought to be made equal to $2x$.\NPar But the author directs that the equation for determining $x$ be\[\begin{aligned}\tfrac{7}{9}[a-x]+\tfrac{2}{9}[\alpha-\varepsilon]-\mu&=2x\\ \therefore x=\tfrac{1}{25}[7a+2[\alpha-\varepsilon]-9\mu]&=108\end{aligned}\]\par\smallskip\noindent\hskip1.35em{\renewcommand{\arraystretch}{1.3}\begin{tabular}{@{}lr@{}}Hence the slave receives, the debts which he owes, $\varepsilon$ & $=10$\\ $+$ the legacy to the stranger $=\tfrac{1}{25}[9[\alpha-\varepsilon]-6a-3\mu]$ & $=66$\\ $+$ the inheritance of 1st daughter $=\tfrac{1}{25}[6[\alpha-\varepsilon]-4a-2\mu]$ & $=44$\\ $+$ the inheritance of 2d daughter $=\tfrac{1}{25}[6[\alpha-\varepsilon]-4a-2\mu]$ & $=44$\\ Total $=\tfrac{1}{25}[21\alpha+4\varepsilon-14a-7\mu]$ & $=164$\\ And the master takes $\mu+2x=\tfrac{1}{25}[4\alpha-4\varepsilon+14a+7\mu]$ & $=236$\strut\end{tabular}}\par\smallskip \NPar Had the slave died possessed of no property whatever, his ransom would have been 200.\NPar His ransom, here stated, exclusive of the sum which the master inherits from him, or $a-x$, $=192$.} Call the legacy to the slave thing; his ransom is the remainder of his price, namely, three hundred less thing. But the slave, when dying, left four hundred dirhems; and out of this sum, his ransom, namely, three hundred less thing, is paid to the \PgE{144}master, so that one hundred dirhems and thing remain in the hands of the slave’s heirs. Herefrom are (first) subtracted the debts, namely, ten dirhems; there remain then ninety dirhems and thing. Of this he has bequeathed one-third, that is, thirty dirhems and one-third of thing; so that there remain for the heirs sixty dirhems and two-thirds of thing. Of this the two daughters receive two-thirds, namely, forty dirhems and four-ninths of thing, and the master \Fol{104}receives twenty dirhems and two-ninths of thing, so that the heirs of the master obtain three hundred and twenty dirhems less seven-ninths of thing. Of this the debts of the master must be deducted, namely, twenty dirhems; there remain then three hundred dirhems less \PgE{145}seven-ninths of thing; and this sum is twice as much as the legacy of the slave, which was thing; or, it is equal to two things. Reduce this, by removing the seven-ninths of thing, and adding them to two things; there remain three hundred, equal to two things and seven-ninths. One thing is as much as nine twenty-fifths of three hundred, which is one hundred and eight; and so much is the legacy to the slave.

If, on his sick-bed, he emancipates two slaves, besides whom he has no property, the price of each of them being three hundred dirhems; the master having anticipated and spent two-thirds of the price of one of them before he dies;\Note{\NLead Were there the first slave only, who has paid off two-thirds of his original cost, the master having spent the money, that slave would have to complete his ransom by paying two-ninths of his original cost, that is $66\tfrac{2}{3}$ (see page 141).\NPar Were there the second slave only, who has paid off none of his original cost, he would have to ransom himself at two-thirds of his cost; that is by paying 200 (see also page 141).\NPar The master's heirs, in the case described in the text, are entitled to receive the same amount from the two slaves jointly, \emph{viz.} $266\tfrac{2}{3}$, as they would be entitled to receive, according to the rule of page 141, from the two slaves, separately; but the payment of the sum is differently distributed; the slave who has paid two-thirds of his ransom being required to pay one-ninth only of his original cost; and the slave who has paid no ransom, being required to pay two-thirds of his own cost, and one-ninth of the cost of the first slave.} then only one-third of the price \PgE{146}of this slave, who has already paid off a part of his ransom, belongs to the master; and thus the master’s capital is the entire price of the one who has paid off nothing of his ransom, and one-third of the price of the other who has paid part of it; the latter is one hundred dirhems; the other three hundred dirhems: one-third of the amount, namely, one hundred and thirty-three dirhems and one third, is divided into two moieties among them; so that each of them receives sixty-six dirhems and two-thirds. The first slave, who has already paid two-thirds of his ransom, pays thirty-three dirhems and one-third; for \Fol{105}sixty-six dirhems and two-thirds out of the hundred belong to himself as a legacy, and what remains of the hundred he must return. The second slave has to return two hundred and thirty-three dirhems and one-third.

“Suppose that a man, in his illness, emancipates two slaves, the price of one of them being three hundred dirhems, and that of the other five hundred dirhems; the one for three hundred dirhems dies, leaving a daughter; then the master dies, leaving a daughter likewise; and the slave leaves property to the amount of four hundred dirhems. With how much must every one ransom himself?”\Note{\NLead Let A. be the first slave; his original cost $a$; the property he dies possessed of $\alpha$; and let B. be the second slave; and his cost $b$.\NPar Let $x$ be that which the master gives to A. in emancipating him.\NPar A.'s ransom is $a-x$; and his property, minus his ransom, is $\alpha-a+x$.\NPar A.'s daughter receives $\tfrac{1}{2}[\alpha-a+x]$, and the master's heirs receive $\tfrac{1}{2}[\alpha-a+x]$\NPar Hence the master receives altogether from A.,\[a-x+\tfrac{1}{2}[\alpha-a+x]=\tfrac{1}{2}[\alpha+a-x.]\]\NPar B.'s ransom is $b-\tfrac{b}{a}x$\NPar The master's heirs receive from A. and B. together $\tfrac{1}{2}[\alpha+a+2b]-\tfrac{1}{2a}[a+2b]x$; and this is to be made equal to twice the amount of the legacies to A. and B., that is, $\tfrac{1}{2}[\alpha+a+2b]-\tfrac{1}{2a}[a+2b]x=2\tfrac{a+b}{a}x$\[\therefore x=a\frac{\alpha+a+2b}{5a+6b}=\tfrac{1700}{15}=113\tfrac{1}{3}\]\NPar The master's heirs receive from A., $\tfrac{2a[\alpha+a+b]+3\alpha b}{5a+6b}=293\tfrac{1}{3}$\NPar A.'s daughter receives $[a+b]\tfrac{3\alpha-2a}{5a+6b}=800\times\tfrac{600}{4500}=106\tfrac{2}{3}$\NPar The legacy to B. is $b\tfrac{\alpha+a+2b}{5a+6b}=188\tfrac{8}{9}$; his ransom is $b\tfrac{4a+4b-\alpha}{5a+6b}=311\tfrac{1}{9}$\NPar The master's heirs receive from A. and B. together $2[a+b]\tfrac{\alpha+a+2b}{5a+6b}=604\tfrac{4}{9}$.} The computation is this: Call \PgE{147}the legacy to the first slave, whose price is three hundred dirhems, thing. His ransom is three hundred dirhems less thing. The legacy to the second slave of a price of five hundred dirhems is one thing and two-thirds, and his ransom five hundred dirhems less one thing and two-thirds (\emph{viz.} his price being one and two-thirds times the price of the first slave, whose ransom was thing, he must pay one thing and two-thirds for \PgE{148}his ransom). Now the slave for three hundred dirhems dies, and leaves four hundred dirhems. Out of this his ransom is paid, namely, three hundred dirhems less thing; and in the hands of his heirs remain one hundred dirhems plus thing: his daughter receives the moiety of this, namely, fifty dirhems and half a thing; and what remains belongs to the heirs of the master, namely, fifty dirhems and half a thing. This is added to the three hundred less thing; the sum is three hundred and fifty less half a thing. Add thereto the ransom of the other, which is five hundred dirhems less one thing and two-thirds; thus, the heirs \Fol{106}of the master have obtained eight hundred and fifty dirhems less two things and one-sixth; and this is twice as much as the two legacies together, which were two things and two-thirds. Reduce this, and you have eight hundred and fifty dirhems, equal to seven things and a half. Make the equation; one thing will be equal to one hundred and thirteen dirhems and one-third. This is the legacy to the slave, whose price is three hundred dirhems. The legacy to the other slave is one and two-thirds times as much, namely, one hundred and eighty-eight dirhems and eight-ninths, and his ransom three hundred and eleven dirhems and one-ninth.

“Suppose that a man in his illness emancipates two slaves, the price of each of whom is three hundred dirhems; then one of them dies, leaving five hundred dirhems and a daughter; the master having left a son.” \PgE{149}Computation:\Note{\NLead The first slave is A.; his cost $a$; his property $\alpha$; he leaves a daughter.\NPar The second slave is B.; his cost $b$.\NPar Then (as in page 147) $\tfrac{1}{2}[\alpha-a+x]$ goes to the daughter; and $x=a\tfrac{\alpha+a+2b}{5a+6b}$\NPar The daughter receives $[a+b]\tfrac{3\alpha-2a}{5a+6b}$\NPar The master receives from A. $\tfrac{2a[a+\alpha+b]+3\alpha b}{5a+6b}$ and the master receives from A. and B. together $2[a+b]\tfrac{\alpha+a+2b}{5a+6b}$\par\smallskip\noindent\hskip1.35em{\renewcommand{\arraystretch}{1.3}\begin{tabular}{@{}ll@{}}But if $b=a$ …… & $x=\tfrac{1}{11}[\alpha+3a]=127\tfrac{3}{11}$\\ The daughter receives …… & $\tfrac{2}{11}[3\alpha-2a]=163\tfrac{7}{11}$\\ The master receives from A. …… & $\tfrac{1}{11}[5\alpha+4a]=336\tfrac{4}{11}$\\ The master receives from B. …… & $\tfrac{1}{11}[8a-\alpha]=172\tfrac{8}{11}$\\ The master receives from A and B. …… & $\tfrac{4}{11}[\alpha+3a]=509\tfrac{1}{11}$\strut\end{tabular}}\par\smallskip \NPar If $b=0$, |\NPar The daughter receives | $\tfrac{1}{5}[3\alpha-2a]$\NPar The master …… | $\tfrac{2}{5}[\alpha+a]$, as in page 142.} Call the legacy to each of them thing; the ransom of each will be three hundred less thing; then take the inheritance of the deceased slave, which is five hundred dirhems, and subtract his ransom, which is three hundred less thing; the remainder of his inheritance will be two hundred plus thing. Of this, one hundred dirhems and half a thing return to the master by the law of succession, so that now altogether four hundred dirhems less a half thing are in the hands of the master’s heirs. Take also the ransom of the other slave, namely, three hundred dirhems less thing; then the heirs of the master obtain seven hundred dir\PgE{150}hems less one thing and a half, and this is twice as much as the sum of the two legacies of both, namely \Fol{107}two things, consequently as much as four things. Remove from this the one thing and a half: you find seven hundred dirhems, equal to five things and a half. Make the equation. One thing will be one hundred and twenty-seven dirhems and three-elevenths.

“Suppose that a man in his illness emancipate a slave, whose price is three hundred dirhems, but who has already paid off to his master two hundred dirhems, which the latter has spent; then the slave dies before the death of the master, leaving a daughter and three hundred dirhems.”\Note{\NLead The slave A. dies before his master, and leaves a daughter. His cost is $a$, of which he has redeemed $\acute a$, which the master has spent; and he leaves property $\alpha$.\par\smallskip\noindent\hskip1.35em{\renewcommand{\arraystretch}{1.3}\begin{tabular}{@{}ll@{}}Then the daughter receives …… & $\tfrac{1}{2}[\alpha+\acute a-a+x]$\\ The master receives altogether & $\tfrac{1}{2}[\alpha+\acute a+a-x]$\\ The master's heirs receive …… & $\tfrac{1}{2}[\alpha-\acute a+a-x]$\strut\end{tabular}}\par\smallskip \[\text{And }\tfrac{1}{2}[\alpha-\acute a+a-x]=2x \qquad \therefore x=\tfrac{1}{5}[\alpha-\acute a+a]\]\par\smallskip\noindent\hskip1.35em{\renewcommand{\arraystretch}{1.3}\begin{tabular}{@{}ll@{}}Hence the daughter receives & $\tfrac{1}{5}[3\alpha+2\acute a-2a]=140$\\ The master's heirs …… & $\tfrac{1}{5}[2\alpha-2\acute a+2a]=160$\\ The master receives, in toto, & $\tfrac{1}{5}[2\alpha+3\acute a+2a]=360$\strut\end{tabular}}\par\smallskip \NPar If the slave had not advanced, or the master had not spent $\acute a$, the daughter would have received $\tfrac{1}{5}[3\alpha+3\acute a-2a]=180$ and the master would have received $\tfrac{1}{5}[2\alpha+2\acute a+2a]=320$.} Computation: Take the property left by the slave, namely, the three hundred, and add thereto the two hundred, which the master has spent; this together makes five hundred dirhems. Subtract from this the ransom, which is three hundred less thing \PgE{151}(since his legacy is thing); there remain two hundred dirhems plus thing. The daughter receives the moiety of this, namely, one hundred dirhems plus half a thing; the other moiety, according to the laws of inheritance, returns to the heirs of the master, being likewise one hundred dirhems and half a thing. Of the three hundred dirhems less thing there remain only one hundred dirhems less thing for the heirs of the master, since two hundred are spent already. After the deduction of these two hundred which are spent, there remain with the heirs two hundred dirhems less half thing, and this is equal to the legacy of the slave taken twice; or the moiety of it, one hundred less one-fourth of thing, is equal to the legacy of the slave, which is thing. Remove from this the one-fourth of thing; then you have one hundred dirhems, equal to one thing and one-fourth. One thing is four-fifths of it, namely, eighty dirhems. This is the legacy; and the ransom is two hundred and twenty dirhems. Add the inheritance of the \Fol{108}slave, which is three hundred, to two hundred, which are spent by the master. The sum is five hundred dirhems. The master has received the ransom of two hundred and twenty dirhems; and the moiety of the remaining two hundred and eighty, namely, one hundred and forty, is for the daughter. Take these from the inheritance of the slave, which is three hundred; there remain for the heirs one hundred and sixty dirhems, and this is twice as much as the legacy of the slave, which was thing.

\PgE{152}“Suppose that a man in his illness emancipates a slave, whose price is three hundred dirhems, but who has already advanced to the master five hundred dirhems; then the slave dies before the death of his master, and leaves one thousand dirhems and a daughter. The master has two hundred dirhems debts.”\Note{\NLead A.'s price is $a$; he has advanced to his master $\acute a$; he leaves property $\alpha$. He dies before his master, and leaves a daughter.\NPar The master's debts are $\mu$; $x$ is what A. receives, in being emancipated; $a-x$ is the ransom; $\tfrac{1}{2}[\alpha+\acute a-a+x]$ is what the daughter receives.\NPar Then $\alpha-\tfrac{1}{2}[\alpha+\acute a-a+x]$ is what remains to the master; and $\alpha-\tfrac{1}{2}[\alpha+\acute a-a+x]-\mu$ is what remains to him, after paying his debts; and this is to be made equal to $2x$.\[\text{Whence }x=\tfrac{1}{5}[\alpha+a-\acute a-2\mu]\]\par\smallskip\noindent\hskip1.35em{\renewcommand{\arraystretch}{1.3}\begin{tabular}{@{}ll@{}}Hence the daughter receives …… & $\tfrac{1}{5}[3\alpha-2a+2\acute a-\mu]=640$\\ The master receives, inclusive of the debt …… & $\tfrac{1}{5}[2\alpha+2a-2\acute a+\mu]=360$\\ The master receives, exclusive of the debt …… & $\tfrac{1}{5}[2\alpha+2a-2\acute a-4\mu]=160$\strut\end{tabular}}\par\smallskip \NPar If the mode given in page 142 had been followed, it would have given $x=\tfrac{1}{5}[\alpha+a+\acute a-2\mu]$ and the daughter's portion $=\tfrac{1}{5}[3\alpha-2a+3\acute a-\mu]=740$.} Computation:

Take the inheritance of the slave, which is one thousand dirhems, and the five hundred, which the master has spent. The ransom from this is three hundred less thing. There remain therefore twelve hundred plus thing. The moiety of this belongs to the daughter: it is six hundred dirhems plus half a thing. Subtract it from the property left by the slave, which was one \PgE{153}thousand dirhems: there remain four hundred dirhems, less half thing. Subtract herefrom the debts of the master, namely, two hundred dirhems; there remain two hundred dirhems less half thing, which are equal to the legacy taken twice, which is thing; or equal to two things. Reduce this, by means of the half thing. Then you have two hundred dirhems, equal to two things and a half. Make the equation. You find one thing, equal to eighty dirhems; this is the legacy. Add now \Fol{109}the property left by the slave to the sum which he has advanced to the master: this is fifteen hundred dirhems. Subtract the ransom, which is two hundred and twenty dirhems; there remain twelve hundred and eighty dirhems, of which the daughter receives the moiety, namely, six hundred and forty dirhems. Subtract this from the inheritance of the slave, which is one thousand dirhems: there remain three hundred and sixty dirhems. Subtract from this the debts of the master, namely, two hundred dirhems; there remain then one hundred and sixty dirhems for the heirs of the master, and this is twice as much as the legacy of the slave, which was thing.

“Suppose that a man on his sick-bed emancipates a slave, whose price is five hundred dirhems, but who has already paid off to him six hundred dirhems. The master has spent this sum, and has moreover three hundred dirhems of debts. Now the slave dies, leaving his mother and his master, and property to the amount of seventeen hundred and fifty dirhems, with two hundred \PgE{154}dirhems debts.” Computation:\Note{\NLead A. dies before his master, and leaves a mother. His price was $a$; he has redeemed $\acute a$, which the master has spent. The property he leaves is $\alpha$. He owes debts $\varepsilon$. The master owes debts $\mu$.\[\begin{gathered}\tfrac{1}{3}[\alpha+\acute a-a+x-\varepsilon]\text{ is the mother's.}\\ \alpha-\tfrac{1}{3}[\alpha+\acute a-a+x-\varepsilon]-\varepsilon\text{ is the master's.}\end{gathered}\]\NPar $\alpha-\tfrac{1}{3}[\alpha+\acute a-a+x-\varepsilon]-\varepsilon-\mu=2x=$ the master's, after paying his debts.\par\smallskip\noindent\hskip1.35em{\renewcommand{\arraystretch}{1.3}\begin{tabular}{@{}ll@{}}Hence …… & $x=\tfrac{1}{7}[2\alpha+a-\acute a-2\varepsilon-3\mu]=300$\\ Mother's …… & $=\tfrac{1}{7}[3\alpha-2a+2\acute a-3\varepsilon-\mu]=650$\\ Master's, without $\mu$ …… & $=\tfrac{1}{7}[4\alpha+2a-2\acute a-4\varepsilon-6\mu]=600$\\ Master's, with $\mu$ …… & $=\tfrac{1}{7}[4\alpha+2a-2\acute a-4\varepsilon+\mu]=900$\\ A. receives, inclusive of $\varepsilon$ & $=\tfrac{1}{7}[3\alpha-2a+2\acute a+4\varepsilon-\mu]=850$.\strut\end{tabular}}} Take the property left by the slave, namely, seventeen hundred and fifty dirhems, and add to it what he has advanced to the master, namely, six hundred dirhems; the sum is two thousand three hundred and fifty dirhems. Subtract from this the debts, which are two hundred dirhems, and the ransom, which is five hundred dirhems less thing, since the legacy is thing; there remain then sixteen hundred and fifty dirhems plus thing. The mother receives herefrom one-third, namely, five hundred and fifty plus one-third of thing. Subtract now this and the debts, which are two hundred dirhems, from the actual inheritance of the slave, which is seventeen hundred and fifty; there remain one thou\Fol{110}sand dirhems less one-third of thing. Subtract from this the debts of the master, namely, three hundred \PgE{155}dirhems; there remain seven hundred dirhems less one-third of thing. This is twice as much as the legacy of the slave, which is thing. Take the moiety: then three hundred and fifty less one-sixth of thing are equal to one thing. Reduce this, by means of the one-sixth of thing; then you have three hundred and fifty, equal to one thing and one-sixth. One thing will then be equal to six-sevenths of the three hundred and fifty, namely, three hundred dirhems; this is the legacy. Add now the property left by the slave to what the master has spent already; the sum is two thousand three hundred and fifty dirhems. Subtract herefrom the debts, namely, two hundred dirhems, and subtract also the ransom, which is as much as the price of the slave less the legacy, that is, two hundred dirhems; there remain nineteen hundred and fifty dirhems. The mother receives one-third of this, namely, six hundred and fifty dirhems. Subtract this and the debts, which are two hundred dirhems, from the property actually left by the slave, which was seventeen hundred and fifty dirhems; there remain nine hundred dirhems.

Subtract from this the debts of the master, which are three hundred dirhems; there remain six hundred dirhems, which is twice as much as the legacy.

“Suppose that some one in his illness emancipates a slave, whose price is three hundred dirhems: then the slave dies, leaving a daughter and three hundred dirhems; then the daughter dies, leaving her husband and \PgE{156}three hundred dirhems; then the master dies.” Computation:\Note{\NLead A. is emancipated by his master, and then dies, leaving a daughter, who dies, leaving a husband. Then the master dies.\NPar A.'s price $=a$; his property $\alpha$. What he receives from the master $=x$.\NPar The daughter's property $=\delta$\NPar A.'s ransom $=a-x$. The daughter inherits $\tfrac{1}{2}[\alpha-a+x]$, and $\tfrac{1}{2}[\alpha-a+x]$ goes to the master.\[\begin{gathered}\tfrac{1}{2}[\delta+\tfrac{1}{2}[\alpha-a+x]]\text{ goes to the daughter's husband}\\ \text{and }\tfrac{1}{2}[\delta+\tfrac{1}{2}[\alpha-a+x]]\text{ to the master.}\end{gathered}\]\NPar Hence, according to the author, we are to make\[\begin{aligned}a-x+\tfrac{1}{2}[\alpha-a+x]+\tfrac{1}{2}[\delta+\tfrac{1}{2}[\alpha-a+x]]&=2x\\ \therefore x=\tfrac{1}{9}[3\alpha+a+2\delta]&=200\end{aligned}\]\par\smallskip\noindent\hskip1.35em{\renewcommand{\arraystretch}{1.3}\begin{tabular}{@{}ll@{}}Daughter's share & $=\tfrac{1}{9}[6\alpha-4a+\delta]=100$\\ Husband's …. & $=\tfrac{1}{9}[3\alpha-2a+5\delta]=200$\\ Master's …… & $=\tfrac{1}{9}[6\alpha+2a+4\delta]=400$.\strut\end{tabular}}} Take the property left by the slave, which is three hundred dirhems, and subtract the ransom, which \Fol{111}is three hundred less thing; there remains thing, one half of which belongs to the daughter, while the other half returns to the master. Add the portion of the daughter, which is half one thing, to her inheritance, which is three hundred; the sum is three hundred dirhems plus half a thing. The husband receives the moiety of this; the other moiety returns to the master, namely one hundred and fifty dirhems plus one-fourth of thing. All that the master has received is therefore four hundred and fifty less one-fourth of thing; and this is twice as much as the legacy; or the moiety of it is as much as \PgE{157}the legacy itself, namely, two hundred and twenty-five dirhems less one-eighth thing are equal to thing. Reduce this by means of one-eighth of thing, which you add to thing; then you have two hundred and twenty-five dirhems, equal to one thing and one-eighth. Make the equation: one thing is as much as eight-ninths of two hundred and twenty-five, namely, two hundred dirhems.

“Suppose that some one in his illness emancipates a slave, of the price of three hundred dirhems; the slave dies, leaving five hundred dirhems and a daughter, and bequeathing one-third of his property; then the daughter dies, leaving her mother, and bequeathing one-third of her property, and leaving three hundred dirhems.” Computation:\Note{\NLead A. is emancipated, and dies, leaving a daughter, and bequeathing one-third of his property to a stranger.\NPar The daughter dies, leaving a mother, and bequeathing one-third of her property to a stranger.\NPar A.'s price is $a$; his property is $\alpha$\NPar The daughter's property is $\delta$.\NPar A.'s ransom is $a-x$; $\alpha-a+x$ is his property, clear of ransom.\NPar $\tfrac{1}{3}[\alpha-a+x]$ goes to the stranger; and the like amount to A.'s daughter, and to the master.\NPar $\tfrac{1}{3}[3\delta+\alpha-a+x]$ is the property left by the daughter.\NPar $\tfrac{1}{9}[3\delta+\alpha-a+x]$ is the bequest of the daughter to a stranger.\NPar $\tfrac{2}{9}[3\delta+\alpha-a+x]$ is the residue, of which $\tfrac{1}{3}$d,\[\begin{gathered}\text{\emph{viz.} }\tfrac{2}{27}[3\delta+\alpha-a+x]\text{ is the mother's,}\\ \text{and }\tfrac{4}{27}[3\delta+\alpha-a+x]\text{ is the master's;}\end{gathered}\]\NPar Hence, according to the author, we are to make\[a-x+\tfrac{1}{3}[\alpha-a+x]+\tfrac{4}{27}[3\delta+\alpha-a+x]=2x\]\par\smallskip\noindent\hskip1.35em{\renewcommand{\arraystretch}{1.3}\begin{tabular}{@{}ll@{}}Therefore …… & $x=\tfrac{1}{68}[13\alpha+14a+12\delta]=210\tfrac{5}{17}$\\ The daughter's share … & $=\tfrac{1}{68}[27\alpha-18a+4\delta]=136\tfrac{13}{17}$\\ The daughter's bequest & $=\tfrac{1}{68}[9\alpha-6a+24\delta]=145\tfrac{10}{17}$\\ The mother's share …. & $=\tfrac{2}{68}[3\alpha-2a+8\delta]=97\tfrac{1}{17}$\\ The master's …… & $=\tfrac{2}{68}[13\alpha+14a+12\delta]=420\tfrac{10}{17}$.\strut\end{tabular}}}

Subtract from the property left \PgE{158}by the slave his ransom, which is three hundred dirhems less thing; there remain two hundred dirhems plus thing. He has bequeathed one-third of his property, that is, sixty-six dirhems and two-thirds plus one-third of thing. According to the law of succession, \Fol{112}sixty-six dirhems and two-thirds and one-third of thing belong to the master, and as much to the daughter. Add this to the property left by her, which is three hundred dirhems: the sum is three hundred and sixty-six dirhems and two-thirds and one-third of thing. She has bequeathed one-third of her property, that is, one hundred and twenty-two dirhems and two-ninths and one-ninth of thing; and there remain two hundred and forty-four dirhems and four-ninths and two-ninths of thing. The mother receives one-third of this, namely, eighty-one dirhems and four-ninths and one-third of one-ninth of a dirhem plus two-thirds of one-ninth of thing. The remainder returns to the master; it is a hundred and sixty-two dirhems and eight-ninths and two-thirds of one-ninth of a dirhem plus one-ninth and one-third of one-ninth of thing, as his share of the heritage.

\PgE{159}Thus the master’s heirs have obtained five hundred and twenty-nine dirhems and seventeen twenty-sevenths of a dirhem less four-ninths and one-third of one-ninth of thing; and this is twice as much as the legacy, which is thing. Halve it: You have two hundred and sixty-four dirhems and twenty-two twenty-sevenths of a dirhem, less \Fol{113}seven twenty-sevenths of thing. Reduce it by means of the seven twenty-sevenths which you add to the one thing. This gives two hundred and sixty-four dirhems and twenty-two twenty-sevenths, equal to one thing and seven twenty-sevenths of thing. Make the equation, and adjust it to one single thing, by subtracting from it as much as seven thirty-fourths of the same. Then one thing is equal to two hundred and ten dirhems and five-seventeenths; and this is the legacy.

“Suppose that a man in his illness emancipates a slave, whose price is one hundred dirhems, and makes to some one a present of a slave-girl, whose price is five hundred dirhems, her dowry being one hundred dirhems, and the receiver cohabits with her.” Abu Hanifah says: The emancipation is the more important act, and must first be attended to.

Computation:\Note{\NLead The price of the slave-girl being $a$; and what she receives on being emancipated $x$, her ransom is $a-x$.\NPar If her dowry is $\alpha$, he that receives her, takes $\alpha+x$.\NPar Hence, according to the author, we are to make\[a-x=2[\alpha+x];\quad\text{whence }x=\frac{a-2\alpha}{3}\]\NPar And her ransom is $\tfrac{2}{3}[a+\alpha]$\NPar But if a male slave be at the same time emancipated by the master, the donee must pay the ransom of that slave. If his price was $b$, $b-\tfrac{b}{a}x$ is his ransom.\NPar Hence, according to the author, we are to make the sum of the two ransoms, \emph{viz.} $a-x+b-\tfrac{b}{a}x=2[\alpha+x]$\[\therefore a+b-2\alpha=\left[3+\tfrac{b}{a}\right]x \qquad \therefore x=a\frac{a+b-2\alpha}{3a+b}=125\]\par\smallskip\noindent\hskip1.35em{\renewcommand{\arraystretch}{1.3}\begin{tabular}{@{}ll@{}}The donee pays ransom, in respect of the slave-girl & $(a-x)=375$\\ and he pays ransom for the male slave …… & $b-\tfrac{b}{a}x=75$.\strut\end{tabular}}} Take the price of the girl, which is \PgE{160}five hundred dirhems; and remember that the price of the slave is one hundred dirhems. Call the legacy of the donee thing. The emancipation of the slave, whose price is one hundred dirhems, has already taken place. He has bequeathed one thing to the donee. Add the dowry, which is one hundred dirhems less one-fifth thing. Then in the hands of the heirs are six hundred dirhems less one thing and one-fifth of thing. This is twice as much as one hundred dirhems and thing; the moiety of it is equal to the legacy of the two, namely, three hundred less three-fifths of thing. Reduce this by removing the three-fifths of thing from three hundred, and add the same to one thing. This gives three hundred dirhems, equal to one thing and three-fifths and one hundred dirhems. Subtract now from three hun\PgE{161}dred the one hundred, on account of the other one hundred. There remain two hundred dirhems, equal to one thing and three-fifths. Make the equation with \Fol{114}this. One thing will be five-eighths of what you have; take therefore five-eighths of two hundred. It is one hundred and twenty-five. This is thing; it is the legacy to the person to whom he had presented the girl.

“Suppose that a man emancipates a slave of a price of one hundred dirhems, and makes to some person a present of a slave girl of the price of five hundred dirhems, her dowry being one hundred dirhems; the donee cohabits with her, and the donor bequeaths to some other person one-third of his property.” According to the decision of Abu Hanifah, no more than one-third can be taken from the first owner of the slave-girl; and this one-third is to be divided into two equal parts between the legatee and the donee. Computation:\Note{\NLead The same notation being used as in the last example, the equation for determining $x$, according to the author, is to be\[\begin{gathered}a-x+b-\tfrac{b}{a}x-x=2[\alpha+2x]\\ \therefore x=\frac{a}{6a+b}[a+b-2\alpha]=64\tfrac{16}{31}.\end{gathered}\]} Take the price of the girl, which is five hundred dirhems. The legacy out of this is thing; so that the heirs obtain five hundred dirhems less thing; and the dowry is one hundred less one-fifth of thing; consequently they \PgE{162}obtain six hundred dirhems less one thing and one-fifth of thing. He bequeaths to some person one third of his capital, which is as much as the legacy of the person who has received the girl, namely, thing. Consequently there remain for the heirs six hundred less two things and one-fifth, and this is twice as much as both their legacies taken together, namely, the price of the slave plus the two things bequeathed as legacies. Halve it, and it will by itself be equal to these legacies: it is then three hundred less one and one-tenth of thing. Reduce this by means of the one and one-tenth of thing. Then you have three hundred, equal to three things and one-tenth, plus one hundred dirhems. Remove one hundred on account of (the opposite) one hundred; there remain two hundred, equal to three things and one-tenth. Make now the reduction. One thing will be as much as ten thirty-one \Fol{115}parts of the sum of dirhems which you have; and just so much will be the legacy out of the two hundred; it is sixty-four dirhems and sixteen thirty-one parts.

“Suppose that some one emancipates a slave girl of the price of one hundred dirhems, and makes to some person a present of a slave girl, which is five hundred dirhems worth; the receiver cohabits with her, and her dowry is one hundred dirhems; the donor bequeaths to some other person as much as one-fourth of his capital.” Abu Hanifah says: The master of the girl cannot be required to give up more than one-third, and the legatee, who is to receive one-fourth, must give up \PgE{163}one-fourth. Computation:\Note{\NLead The same notation being used as in the two former examples, the equation for determining $x$, according to the author, is\[\begin{gathered}a-x+b-\tfrac{b}{a}x-\tfrac{3}{4}x=2[\alpha+1\tfrac{3}{4}x]\\ \text{Whence }x=\frac{4a}{21a+4b}[a+b-2\alpha]=73\tfrac{43}{109}.\end{gathered}\]} The price of the girl is five hundred dirhems. The legacy out of this is thing; there remain five hundred dirhems less thing. The dowry is one hundred dirhems less one-fifth of thing; thus the heirs obtain six hundred dirhems less one and one-fifth of thing. Subtract now the legacy of the person to whom one-fourth has been bequeathed, namely, three-fourths of thing; for if one-third is thing then one-fourth is as much as three-fourths of the same.

There remain then six hundred dirhems less one thing and thirty-eight fortieths. This is equal to the legacy taken twice. The moiety of it is equal to the legacies by themselves, namely, three hundred dirhems less thirty-nine fortieths of thing. Reduce this by \Fol{116}means of the latter fraction. Then you have three hundred dirhems, equal to one hundred dirhems and two things and twenty-nine fortieths. Remove one hundred on account of the other one hundred. There remain two hundred dirhems, equal to two things and twenty-nine-fortieths. Make the equation. You will then find one thing to be equal to seventy-three dirhems and forty-three one-hundred-and-ninths dirhems.

\ShHead{H33}{\PgE{164}On return of the Dowry}{On return of the Dowry}{On return of the Dowry}
“A man, in the illness before his death, makes to some one a present of a slave girl, besides whom he has no property. Then he dies. The slave girl is worth three hundred dirhems, and her dowry is one hundred dirhems. The man to whom she has been presented, cohabits with her.” Computation:\Note{\NLead Let $a$ be the slave-girl's price $-$ $\alpha$ her dowry.\NPar Then, according to the author, we are to make\[\begin{gathered}a-x+\alpha-\tfrac{\alpha}{a}x=2x\\ \text{Therefore }x=\frac{a}{3a+\alpha}[a+\alpha]=\tfrac{3}{10}\times400=120\end{gathered}\]\NPar The donee is to receive the girl's dowry, worth 400, for 280.} Call the legacy of the person to whom the girl is presented, thing.

Subtract this from the donation: there remain three hundred less thing. One-third of this difference returns to the donor on account of dowry (since the dowry is one-third of the price): this is one hundred dirhems less one-third of thing. The donor’s heirs obtain, therefore, four hundred less one and one-third of thing, which is equal to twice the legacy, which is thing, or to two things. Transpose the one and one-third thing from the four hundred, and add it to the two things; then you have four hundred, equal to three things and one-third. One thing is, therefore, equal to three-tenths of it, or to one hundred and twenty dirhems, and this is the legacy. \PgE{165}“Or, suppose that he, in his illness, has made a present of the slave girl, her price being three hundred, her dowry one hundred dirhems; and the donor dies, after having cohabited with her.” Computation:\Note{\NLead If the donor has cohabited with the slave-girl, the donor's heirs are to retain the dowry, but must allow the donee, in addition to the legacy $x$, the further sum of $\tfrac{\alpha}{a}x$;\NPar The ransom is then $a-x-\tfrac{\alpha}{a}x$, which according to the author is to be made equal to $2x$.\[\text{Whence }x=\frac{a^2}{3a+\alpha}=90\]\NPar The donee is to receive the girl, worth 300, for 210.} Call the legacy thing: the remainder is three hundred less thing. The donor having cohabited with her, the dowry remains with him, which is one-third of the legacy, since the dowry is one-third of the price, or one-third \Fol{117}of thing. Thus the donor’s heirs obtain three hundred less one and one-third of thing, and this is twice as much as the legacy, which is thing, or equal to two things. Remove the one and one-third of thing, and add the same to the two things. Then you have three hundred, equal to three things and one-third. One thing is, therefore, three-tenths of it, namely ninety dirhems. This is the legacy.

If the case be the same, and both the donor and donee have cohabited with her; then the Computation \PgE{166}is this:\Note{\NLead If the donor has previously cohabited with the slave-girl, it appears from the last example, that the donee is entitled to ransom her for $a-x-\tfrac{\alpha}{a}x$.\NPar If the donee cohabits with the slave-girl, it appears from the last example but one, that he is entitled to redeem the dowry, $\alpha$, for $\alpha-\tfrac{\alpha}{a}x$\NPar The redemption of the girl and dowry is\[a-x-\tfrac{\alpha}{a}x+\alpha-\tfrac{\alpha}{a}x,\]\NPar which, according to the author, is to be made equal to $2x$.\[\begin{gathered}\text{That is }a+\alpha-\frac{a+2\alpha}{a}x=2x\\ \text{Whence }x=\frac{a}{3a+2\alpha}\times[a+\alpha]=109\tfrac{1}{11}\end{gathered}\]\NPar The donee is to receive the girl and dowry, worth 400, for $290\tfrac{10}{11}$.} Call the legacy thing; the deduction is three hundred dirhems less thing. The donor has ceded the dowry to the donee by (the donee’s) having cohabited with her: this amounts to one-third of thing: and the donee cedes one-third of the deduction, which is one hundred less one-third of thing. Thus, the donor’s heirs obtain four hundred less one and two-thirds of thing, which is twice as much as the legacy. Reduce this, by separating the one and two-thirds of thing from four hundred, and add them to the two things. Then you have four hundred dirhems, equal to three things and two-thirds. One thing of these is three-elevenths of four hundred; namely, one hundred and \PgE{167}nine dirhems and one-eleventh. This is the legacy. The deduction is one hundred and ninety dirhems and ten-elevenths. According to Abu Hanifah, you call the thing a legacy, and what is obtained on account of the dowry is likewise a legacy.

If the case be the same, but that the donor, having \Fol{118}cohabited with her, has bequeathed one-third of his capital, then Abu Hanifah says, that the one-third is halved between the donee and the legatee. Computation:\Note{\NLead The second case is here solved in a different way.\[\begin{aligned}a-x-\tfrac{\alpha}{a}x&=2\left[x+\tfrac{\alpha}{a}x\right]\\ \therefore x&=\frac{a^2}{3[\alpha+a]}\end{aligned}\]\NPar This being halved between the legatee and donee becomes\[\frac{a^2}{6[\alpha+a]}=37\tfrac{1}{2}\]\NPar The donee receives the girl, worth 300, for $262\tfrac{1}{2}$.}

Call the legacy of the person to whom the slave-girl has been given, thing. After the deduction of it, there remain three hundred, less thing. Then take the dowry, which is one-third of thing; so that the donor retains three hundred less one and one-third of thing: the donee’s legacy being, according to Abu Hanifah, one and one-third of thing; according to other lawyers, only thing. The legatee, to whom one-third is bequeathed, receives as much as the legacy of the donee, namely, one and one-third of thing. The donor thus retains three hundred, less two things and \PgE{168}two-thirds—equal to twice the two legacies, which are two things and two-thirds. The moiety of this, namely, one hundred and fifty less one and one-third of thing, must, therefore, be equal to the two legacies. Reduce it, by removing one and one-third of thing, and adding the same to the two legacies (things). Then you find one hundred and fifty, equal to four things. One thing is one-fourth of this, namely, thirty-seven and a half.

If the case be, that both the receiver and the donor have cohabited with her, and the latter has disposed of one-third of his capital by way of legacy; then the computation,\Note{\NLead According to the author's rule, which is purely arbitrary,\[\begin{gathered}a-2x+\alpha-\tfrac{3\alpha}{a}x=4\left[1+\tfrac{\alpha}{a}\right]x\\ \text{Whence }x=a\frac{a+\alpha}{6a+7\alpha}=48\end{gathered}\]\NPar The donee will have to redeem the girl and dowry, worth 400, for 352.} according to Abu Hanifah, is, that you call the legacy thing. After the deduction of it, there remain three hundred less thing. Then the dowry is taken, which is one hundred less one-third of thing; so that there are four hundred dirhems less one and one-third of thing. The sum returned from the dowry is one-third of thing; and the legatee, who is to receive one-third, obtains as much as the legacy of the first, namely, thing and one-third of thing. Thus there \PgE{169}remain four hundred dirhems less three things, equal \Fol{119}to twice the legacy, namely, two things and two-thirds. Reduce this, by means of the three things, and you find four hundred, equal to eight things and one-third. Make the equation with this: one thing will be forty-eight dirhems.

“Suppose that a man on his sick-bed makes to another a present of a slave-girl, worth three hundred dirhems, her dowry being one hundred dirhems; the donee cohabits with her, and afterwards, being also on his sick-bed, makes a present of her to the donor, and the latter cohabits with her. How much does he acquire by her, and how much is deducted?”\Note{\NLead We have here the only instance in the treatise of a simple equation, involving two unknown quantities. For what the donee receives is one unknown quantity; and what the donor receives back again from the donee, called by the author “part of thing,” is the other unknown quantity.\NPar Let what the donee receives $=x$, and what the donor receives $=y$.\NPar Then, retaining the same notation as before, according to the author, the donee receives, on the whole\[x-y-\left[\alpha-\tfrac{\alpha}{a}x\right]+\tfrac{\alpha}{a}[x-y]=2y\]\NPar and the donor receives, on the whole\[\begin{aligned}a-x+y+\left[\alpha-\tfrac{\alpha}{a}x\right]-\tfrac{\alpha}{a}[x-y]=2\left[x+\tfrac{\alpha}{a}[x-y]\right]\\ \text{Whence }x&=\tfrac{1}{2}\,\frac{a}{4a^2+5a\alpha-\alpha^2}[3a^2+3a\alpha-2\alpha^2]=102\\ y&=\tfrac{1}{2}\,\frac{a}{4a^2+5a\alpha-\alpha^2}[a^2-2\alpha^2]=21\end{aligned}\]\NPar But the reasons for reducing the question to these two equations are not given by the author, and seem to depend on the dicta of the sages of the Arabian law.} Com\PgE{170}putation: Take the price, which is three hundred dirhems; the legacy from this is thing; there remain with the donor’s heirs three hundred less thing; and the donee obtains thing. Now the donee gives to the donor part of thing: consequently, there remains only thing less part of thing for the donee. He returns to the donor one hundred less one-third of thing; but takes the dowry, which is one-third of thing, less one-third of part of thing. Thus he obtains one and two-thirds thing less one hundred dirhems and less one and one-third of part of thing. This is twice as much as part of thing; and the moiety of it is as much as part of thing, namely, five-sixths of thing less fifty dirhems and less two-thirds of part of thing. Reduce this by removing two-thirds of part of thing and fifty dirhems. Then you have five-sixths of thing, equal to one and two-thirds of part of thing plus fifty dirhems. Reduce this to one single part of thing, in order to know what the amount of it is. You effect this by taking three-fifths \Fol{120}of what you have. Then one part of thing plus thirty dirhems is equal to half a thing; and one-half thing less thirty dirhems is equal to part of thing, which is the legacy returning from the donee to the donor. Keep this in memory.

Then return to what has remained with the donor; \PgE{171}this was three hundred less thing: hereto is now added the part of thing, or one-half thing less thirty dirhems. Thus he obtains two hundred and seventy less half one thing. He further takes the dowry, which is one hundred dirhems less one-third thing, but has to return a dowry, which is one-third of what remains of thing after the subtraction of part of thing, namely, one-sixth of thing and ten dirhems. Thus he retains three hundred and sixty less thing, which is twice as much as thing and the dowry, which he has returned. Halve it: then one hundred and eighty less one-half thing are equal to thing and that dowry. Reduce this, by removing one-half thing and adding it to the thing and the dowry: you find one hundred and eighty dirhems, equal to one thing and a half plus the dowry which he has returned, and which is one-sixth thing and ten dirhems. Remove these ten dirhems; there remain one hundred and seventy dirhems, equal to one and two-thirds things. Reduce this, in order to ascertain what the amount of one thing is, by taking three-fifths of what you have; you find that one hundred and two are equal to thing, which is the legacy from the donor to the donee: and the legacy from the donee to the donor is the moiety of this, less thirty dirhems, namely, twenty-one.

\ShHead{H34}{\PgE{172}On Surrender in Illness}{On Surrender in Illness}{On Surrender in Illness}
\Fol{121}“Suppose that a man, on his sick-bed, deliver to some one thirty dirhems in a measure of victuals, worth ten dirhems; he afterwards dies in his illness; then the receiver returns the measure and returns besides ten dirhems to the heirs of the deceased.” Computation: He returns the measure, the value of which is ten dirhems, and places to the account of the deceased twenty dirhems; and the legacy out of the sum so placed is thing; thus the heirs obtain twenty less thing, and the measure. All this together is thirty dirhems less thing, equal to two things, or equal to twice the legacy. Reduce it by separating the thing from the thirty, and adding it to the two things. Then, thirty are equal to three things. Consequently, one thing must be one-third of it, namely, ten, and this is the sum which he obtains out of what he places to the account of the deceased.

“Suppose that some one on his sick-bed delivers to a person twenty dirhems in a measure worth fifty dirhems; he then repeals it while still on his sick bed, and dies after this. The receiver must, in this case, return four-ninths of the measure, and eleven dirhems and one-ninth.”\Note{\NLead Let $a$ be the gift of money; and the value of the measure $m\times a$.\NPar It appears from the context that the donee is to pay the heirs $\tfrac{2}{3}ma$.\NPar It is arbitrary how he shall apportion this sum between the money capital and the measure.\NPar If he pays on the money capital $p.\,a$ and on the measure …… $q.\,ma$ we have the equation\[\begin{aligned}p.\,a+q.\,ma&=\tfrac{2}{3}ma\\ \text{or }p+q\,m&=\tfrac{2}{3}m\\ \text{The author assumes }p&=\tfrac{m}{2}\cdot q\end{aligned}\]\NPar Whence $q=\tfrac{4}{9}$, and $p=\tfrac{5}{9}$, and therefore the donee pays\par\smallskip\noindent\hskip1.35em{\renewcommand{\arraystretch}{1.3}\begin{tabular}{@{}lr@{}}on the money capital …. $\tfrac{5}{9}a$ & $=11\tfrac{1}{9}$\\ and on the measure …. $\tfrac{4}{9}ma$ & $=22\tfrac{2}{9}$\\ Total …… & $33\tfrac{1}{3}$.\strut\end{tabular}}} Computation: You know that the \PgE{173}price of the measure is two and a half times as much as the sum which the donor has given the donee in money; and whenever the donee returns anything from the money capital, he returns from the measure as much as two and a half times that amount. Take now from the measure as much as corresponds to one thing, that is, two things and a half, and add this to what remains from the twenty, namely, twenty less thing. Thus the \Fol{122}heirs of the deceased obtain twenty dirhems and one thing and a half. The moiety of this is the legacy, namely, ten dirhems and three-fourths of thing; and this is one-third of the capital, namely, sixteen dirhems and two-thirds. Remove now ten dirhems on account of the opposite ten; there remain six dirhems and two-thirds, equal to three-fourths of thing. Complete the thing, by adding to it as much as one-third of the same; and add to the six dirhems and two-thirds \PgE{174}likewise one-third of the same, namely, two dirhems and two-ninths; this yields eight dirhems and eight-ninths, equal to thing. Observe now how much the eight dirhems and eight-ninths are of the money capital, which is twenty dirhems. You will find them to be four-ninths of the same. Take now four-ninths of the measure and also five-ninths of twenty. The value of four-ninths of the measure is twenty-two dirhems and two-ninths; and the five-ninths of the twenty are eleven dirhems and one-ninth. Thus the heirs obtain thirty-three dirhems and one-third, which is as much as two-thirds of the fifty dirhems.—God is the Most Wise!

\ChHead{H35}{\PgE{175}Notes}{Notes}{Notes}
\Place{\emph{Page} 1, \emph{line} 2-5}
The neglected state of the manuscript, in which most diacritical points are wanting, makes me very doubtful whether I have correctly understood the author’s meaning in several passages of his preface.

In the introductory lines, I have considered the words \AR{التي باداء ما افترض منها علي من يعبده من خلقه} as an amplification of what might briefly have been expressed by \AR{التي بادائها} “through the performance of which.” I conceive the author to mean, that God has prescribed to man certain duties, \AR{ان الله قد افترض علي الناس شيئا من المحامد}, and that by performing these (\&c. \AR{باداء ما افترض}) we express our thankfulness (\AR{نقع اسم الشكر}) \&c.

Since my translation was made, I have had the advantage of consulting Mr. \textsc{Shakespear} about this passage. He prefers to read \AR{تقع}, \AR{تستوجب}, and \AR{تومن} instead of \AR{نقع}, \AR{نستوجب}, and \AR{نومن}, and proposes to translate as follows: “Praise to God for his favours in that which is proper for him from among his laudable deeds, which in the performance of what he has rendered indis\PgE{176}pensible from (or by reason of) them on (the part of) whoever of his creatures worships him, gives the name of thanksgiving, and secures the increase, and preserves from deterioration.”

The construction here assumed is evidently easier than that adopted by myself, in as far as the relative pronoun \AR{التي} representing \AR{محامده}, is made the subject of the three subsequent verbs \AR{تقع}, \&c., whilst my translation presumes a transition from the third person (as in \AR{ما هو اهله}, and in \AR{من يعبده}) to the first (as in \AR{نقع}, \&c.).

A marginal note in the manuscript explains the words \AR{ونومن من الغير} by \AR{لعل تقديره ونومن صاحبه من الغير} “The meaning may be: we preserve from change him who enjoys it,” (\emph{viz.} the divine bounty, taking \AR{صاحبه} for \AR{صاحب نعم الله}). The \emph{change} here spoken of is the forfeiture of the divine mercy by bad actions; for “God does not \emph{change} the mercy which he bestows on men, as long as they do not \emph{change} that which is within themselves.” \AR{بان الله لم يك مغيّرا نعمة انعمها علي قوم حتي يغيروا ما بانفسهم} (\emph{Coran, Sur.} \textsc{viii}. v. 55, \emph{ed. Hinck.}).

\Place{\emph{Page} 1, \emph{line} 7}
\AR{علي حين فترة من الرسل}] See \emph{Coran, Sur.} \textsc{v}. v. 22. \emph{ed. Hinck.}

\Place{\emph{Page} 1, \emph{line} 14, 15}
I am particularly doubtful whether I have correctly read and translated the words of the text from \AR{واحتسابا} to \AR{وذكره}. Instead of \AR{احتسابا للاجر} I should have preferred \AR{احسانا \PgE{177}للاخر} “benefitting others,” if the verb \AR{احسن} could be construed with the preposition \AR{ل}.

\Place{\emph{Page} 2, \emph{line} 1}
To the words \AR{رجل سبق} a marginal note is given in the manuscript, which is too much mutilated to be here transcribed, but which mentions the names of several authors who first wrote on certain branches of science, and concludes with asserting, that the author of the present treatise was the first that ever composed a book on Algebra.

\Place{\emph{Page} 2, \emph{line} 4}
An interlinear note in the manuscript explains \AR{فلم شعثه} by \AR{جمع مفترقه}.

\Place{\emph{Page} 2, \emph{line} 10}
\textsc{Mohammed} gives no definition of the science which he intends to treat of, nor does he explain the words \AR{جبر} \emph{jebr,} and \AR{مقابلة} \emph{mokābalah,} by which he designates certain operations peculiar to the solution of equations, and which, combined, he repeatedly employs as an expression for this entire branch of mathematics. As the former of these words has, under various shapes, been introduced into the several languages of Europe, and is now universally used as the designation of an important division of mathematical science, I shall here subjoin a few remarks on its original sense, and on its use in Arabic mathematical works.

The verb \AR{جبر} \emph{jabar} of which the substantive \AR{جَبْرٌ} \emph{jebr} is derived, properly signifies to restore something broken, \PgE{178}especially to cure a fractured bone. It is thus used in the following passage from \textsc{Motanabbi} (p. 143, 144, \emph{ed. Calcutt.})

\ArVerse{}{يا من الوذ به فيما اومله}{ومن اعوذ به مما احاذره}
\ArVerse{}{ومن توهمت ان البحر راحته}{جودا وان عطاياه جواهره}
\ArVerse{}{ارحم شباب فتي اودت بجدته}{يد البلا وذوي في السجن ناضره}
\ArVerse{}{لا يجبر الناس عظما انت كاسره}{ولا يهيضون عظما انت جابره}
“O thou on whom I rely in whatever I hope, with whom I seek refuge from all that I dread; whose bounteous hand seems to me like the sea, as thy gifts are like its pearls: pity the youthfulness of one, whose prime has been wasted by the hand of adversity, and whose bloom has been stifled in the prison. Men will not heal a bone which thou hast broken, nor will they break one which thou hast healed.”

Hence the Spanish and Portuguese expression \emph{algebrista} for a person who heals fractures, or sets right a dislocated limb.

In mathematical language, the verb \AR{جبر} means, to make perfect, or to complete any quantity that is incomplete or liable to a diminution; \emph{i. e.} when applied to equations, to transpose negative quantities to the opposite side by changing their signs. The negative quantity thus removed is construed with the particle \AR{ب}: thus, if $x^2-6=23$ shall be changed into $x^2=29$, the direction is \AR{اجبر المال بالستة وزدها علي الثلثة والعشرين} i. e. literally “Restore the square from (the deficiency occasioned to it by) the six, and add these to the twenty-three.”

\PgE{179}The verb \AR{جبر} is not likewise used, when in an equation an integer is substituted for a fractional power of the unknown quantity: the proper expression for this is either the second or fourth conjugation of \AR{كمل}, or the second of \AR{تمّ}.

The word \AR{مقابلة} \emph{mokābalah} is a noun of action of the verb \AR{قبل} to be in front of a thing, which in the third conjugation is used in a reciprocal sense of two objects being opposite one another or standing face to face; and in the transitive sense of putting two things face to face, of confronting or comparing two things with one another.

In mathematical language it is employed to express the comparison between positive and negative terms in a compound quantity, and the reduction subsequent to such comparison. Thus $100+10x-10x+x^2$ is reduced to $100+x^2$ \AR{بعد ان قابلنا به} “after we have made a comparison.”

When applied to equations, it signifies, to take away such quantities as are the same and equal on both sides. Thus the direction for reducing $x^2+x=x^2+4$ to $x=4$ will be expressed by \AR{قابل}.

In either application the verb requires the preposition \AR{ب} before a pronoun implying the entire equation or compound quantity, within which the comparison and subsequent reduction is to take place.

The verb \AR{قابل} is not likewise used, when the reduction of an equation is to be performed by means of a division: the proper term for this operation being \AR{ردّ}.

\PgE{180}The mathematical application of the substantives \AR{جبر} and \AR{مقابلة} will appear from the following extracts.

1. A marginal note on one of the first leaves of the Oxford manuscript lays down the following distinction:

\ArPar{اما الجبر وهو اتمام كل شيء ناقص بما يتم من غير جنسه والمقابلة من المفاعلة وهو المواجهة ولهذا يقال للمصلي القبلة اذا واجهها فلما صار لهذا الحساب جزيل عمله جبر الناقص ]بما[ نقص منه وزيادة مثل ما جبر به الناقص علي الجنس المقابل لتقابل الزيادة مثلما جبر به الناقص وكثر الاستعمال في ذلك فسمي جبرا ومقابلة لانه يجبر كل شيء بما نقص منه وتقابل الاجناس بعضها الي بعض . . . . . . وقد صارت المقابلة ايضا تعرف ]عند[ اهل الحساب حذف المقادير المتشابهة}
“\emph{Jebr} is the restoration of anything defective by means of what is complete of another kind. \emph{Mokābalah,} a noun of action of the third conjugation, is the facing a thing: whence it is applied to one praying, who turns his face towards the \emph{kiblah.} In this branch of calculation, the method commonly employed is the restoring of something defective in its deficiency, and the adding of an amount equal to this restoration to the other side, so as to make the completion (on the one side) and this addition (on the other side) to face (or to balance) one another. As this method is frequently resorted to, it has been named \emph{jebr} and \emph{mokābalah} (or Restoring and Balancing), since here every thing is made complete if it is deficient, and the opposite sides are made to balance one another. . . . . . . Mathematicians also take \PgE{181}the word \emph{mokābalah} in the sense of the removal of equal quantities (from both sides of an equation).”

According to the first part of this gloss, in reducing $x-5a=10a$ to $x=15a$, the substitution of $x$ in place of $x-5a$ would afford an instance of \emph{jebr} or restoration, and the corresponding addition of $5a$ to $10a$, would be an example of \emph{mokābalah} or balancing. From the following extracts it will be seen, that \emph{mokābalah} is more generally taken in the sense stated last by the gloss.

2. \textsc{Haji Khalfa}, in his bibliographical work (MS. of the British Museum, fol. 167, \emph{recto}\Note{This manuscript is apparently only an abridgement of \textsc{Haji Khalfa’s} work.}.) gives the following explanation: \AR{ومعني الجبر زيادة قدر ما نقص في الجملة المعادلة بالاستثناء في الجملة الاخري ليتعادلا ومعني المقابلة اسقاط الزايد من احدي الجملتين للتعادل} “\emph{Jebr} is the adding to one side what is negative on the other side of an equation, owing to a subtraction, so as to equalize them. \emph{Mokābalah} is the removal of what is positive from either sum, so as to make them equal.”

A little farther on \textsc{Haji Khalfa} gives further illustration of this by an example: \AR{كما في قولنا عشرة الا شيئا يعدل اربعة اشيآء فالجبر رفع الاستثناء بان يزاد مثل المستثني علي المستثني منه فيجعل العشرة كاملة كانه يجبر نقصانه ويزاد مثل المستثني علي عديله كزيادة الشيء في المثال بعد جبر العشرة علي اربعة اشيآء حتي تصير خمسة فالمقابلة ان تنقص \PgE{182}الاجناس من الطرفين بعدّة واحدة قيل هي تقابل بعض الاشيآء ببعض علي المساوات كما في مثال المذكور اذا قوبلت العشرة بالخمسة علي المساوات وسمي العلم بهذين العلمين . . . . . علم الجبر والمقابلة لكثرة وقوعها فيه} “For instance if we say: ‘Ten less one thing equal to four things;’ then \emph{jebr} is the removal of the subtraction, which is performed by adding to the minuend an amount equal to the subtrahend: hereby the ten are made complete, that which was defective in them being restored. An amount equal to the subtrahend is then added to the other side of the equation: as in the above instance, after the ten have been made complete, one thing must be added to the four things, which thus become five things. \emph{Mokābalah} consists in withdrawing the same amount from quantities of the same kind on both sides of the equation; or as others say, it is the balancing of certain things against others, so as to equalize them. Thus, in the above example, the ten are balanced against the five with a view to equalize them. This science has therefore been called by the name of these two rules, namely, the rule of \emph{jebr} or restoration, and of \emph{mokābalah} or reduction, on account of the frequent use that is made of them.”

3. The following is an extract from a treatise by \textsc{Abu Abdallah al-Hosain ben Ahmed},\Note{I have not been able to find any information about this writer. The copy of the work to which I refer is comprized in the same volume with \textsc{Mohammed ben Musa’s} work in the Bodleian library. It bears no date.} entitled, \AR{المقدمة \PgE{183}الكافية في اصول الجبر والمقابلة} or “A complete introduction to the elements of algebra.”

\ArPar{باب تفسير الجبر والمقابلة ۞ اعلم ان الحساب انما سموا هذا النوع جبرا لانهم وضعوه علي معادلة . . . . . . . فلما كانوا وضعوه علي المعادلة اداهم العمل في اكثر مسائلة الي معادلة الناقص بغير الناقص فلم يكن بد من جبر ذلك الناقص بما ينقص وزيادة مثل ذلك علي ما عدله فلما كثر ذلك فيه سموه جبرا فهذا معني الجبر وعلة تسميتهم به هذا النوع ۞ فاما المقابلة فهو حذف المقادير المتشابهة من الجهتين ۞}
“On the original meaning of the words \emph{jebr} and \emph{mokābalah.} This species of calculation is called \emph{jebr} (or completion) because the question is first brought to an equation . . . . . . And as, after the equation has been formed, the practice leads in most instances to equalize something defective with what is not defective, that defective quantity must be completed where it is defective; and an addition of the same amount must be made to what is equalized to it. As this operation is frequently employed (in this kind of calculation), it has been called \emph{jebr:} such is the original meaning of this word, and such the reason why it has been applied to this kind of calculation. \emph{Mokābalah} is the removal of equal magnitudes on both sides (of the equation).”

4. In the \emph{Kholāset al Hisāb,} a compendium of arithmetic and geometry by \textsc{Baha-eddin Mohammed ben al Hosain} (died \textsc{a.h}. 1031, i. e. 1575 \textsc{a.d}.) the Arabic \PgE{184}text of which, together with a Persian commentary by \textsc{Roshan Ali}, was printed at Calcutta\Note{A full account of this work by Mr. \textsc{Strachey} will be found in the twelfth volume of the Asiatic Researches, and in \textsc{Hutton’s} Tracts on mathematical and philosophical subjects, vol. \textsc{ii}. pp. 179-193. See also \textsc{Hutton’s} Mathematical Dictionary, art. \emph{Algebra.}} (1812. 8vo.) the following explanation is given (pp. 334. 335.) \AR{والطرف ذو الاستثناء يكمل ويزاد مثل ذلك علي الاخر وهو الجبر والاجناس المتجانسة المستوية في الطرفين تسقط منهما وهو المقابلة} “The side (of the equation) on which something is to be subtracted, is made complete, and as much is added to the other side: this is \emph{jebr;} again those cognate quantities which are equal on both sides are removed, and this is \emph{mokābalah.}” The examples which soon follow, and the solution of which \textsc{Baha-eddin} shows at full length, afford ample illustration of these definitions. In page 338, $1500-\tfrac{1}{4}x=x$ is reduced to $1500=1\tfrac{1}{4}x$; this he says is effected by \emph{jebr.} In page 341, $7x=\tfrac{1}{2}x^2+\tfrac{1}{2}x$ is reduced to $13x=x^2$, and this he states to be the result of both \emph{jebr} and \emph{mokābalah.}

The Persians have borrowed the words \emph{jebr} and \emph{mokābalah,} together with the greater part of their mathematical terminology, from the Arabs. The following extract from a short treatise on Algebra in Persian verse, by \textsc{Mohammed Nadjm-eddin Khan}, appended to the Calcutta edition of the \emph{Kholāset al Hisāb,} will serve as an illustration of this remark.

\ArVerse{\PgE{185}}{طرفي كه دروست حرف الّا}{تكميل كن و مثل آن را}
\ArVerse{}{بر طرف دگر فزون كن اي حبر}{در مصطلح است نام اين جبر}
\ArVerse{}{هنگام معادله تو بشناس}{افتد اگر اين كه بعض اجناس}
\ArVerse{}{با وصف تجانس از سويت}{در هر طرف اند بي مزيت}
\ArVerse{}{بايد كه زهر دو سو براني}{نامش تو مقابله بخواني}
“Complete the side in which the expression \emph{illā} (less, minus) occurs, and add as much to the other side, O learned man: this is in correct language called \emph{jebr.} In making the equation mark this: it may happen that some terms are cognate and equal on each side, without distinction; these you must on both sides remove, and this you call \emph{mokābalah.}”

With the knowledge of Algebra, its Arabic name was introduced into Europe. \textsc{Leonardo Bonacci} of Pisa, when beginning to treat of it in the third part of his treatise of arithmetic, says: \emph{Incipit pars tertia de solutione quarundam quæstionum secundum modum Algebræ et Almucabalæ, scilicet oppositionis et restaurationis.} That the sense of the Arabic terms is here given in the inverted order, has been remarked by \textsc{Cossali}. The definitions of \emph{jebr} and \emph{mokābalah} given by another early Italian \PgE{186}writer, \textsc{Lucas Paciolus}, or \textsc{Lucas de Burgo}, are thus reported by \textsc{Cossali}: \emph{Il commune oggetto dell’ operar loro è recare la equazione alla sua maggior unità. Gli uffizj loro per questo commune intento sono contrarj: quello dell’} Algebra \emph{è di restorare li extremi dei diminuti; e quello di} Almucabala \emph{di levare da li extremi i superflui. Intende Fra Luca per} extremi \emph{i membri dell’ equazione.}

Since the commencement of the sixteenth century, the word \emph{mokābalah} does no longer appear in the title of Algebraic works. \textsc{Hieronymus Cardan’s} Latin treatise, first published in 1545, is inscribed: \emph{Artis magnæ sive de regulis algebraicis liber unus.} A work by \textsc{John Scheubelius}, printed at Paris in 1552, is entitled: \emph{Algebræ compendiosa facilisque descriptio, qua depromuntur magna Arithmetices miracula.} (See \textsc{Hutton’s} Tracts, \&c. \textsc{ii}. pp. 241-243.) \textsc{Pelletier’s} Algebra appeared at Paris in 1558, under the title: \emph{De occulta parte numerorum quam Algebram vocant, libri duo.} (\textsc{Hutton}, l. c. p. 245. \textsc{Montucla}, \emph{hist. des math.} \textsc{i}. p. 613.) A Portuguese treatise, by \textsc{Pedro Nuñez} or \textsc{Nonius}, printed at Amberez in 1567, is entitled: \emph{Libro de Algebra y Arithmetica y Geometria.} (\textsc{Montucla}, l. c. p. 615.)

In \textsc{Feizi’s} Persian translation of the \emph{Lilavati} (written in 1587, printed for the first time at Calcutta in 1827, 8vo.) I do not recollect ever to have met with the word \AR{جبر}; but \AR{مقابله} is several times used in the same sense as in the above Persian extract.

\Place{\PgE{187}\emph{Page} 3, \emph{line} 3, \emph{seqq.}}
In the formation of the numerals, the thousand is not, like the ten and the hundred, multiplied by the units only, but likewise by any number of a higher order, such as tens and hundreds: there being no special words in Arabic (as is the case in Sanscrit) for ten-thousand, hundred-thousand, \&c.

From this passage, and another on page 10, it would appear that our author uses the word \AR{عقد}, \emph{plur.} \AR{عقود}, knot or tie, as a general expression for \emph{all} numerals of a higher order than that of the units. Baron \textsc{S. de Sacy}, in his Arabic Grammar, (vol. \textsc{i}. § 741) when explaining the terms of Arabic grammar relative to numerals, translates \AR{عقود} by \emph{nœuds,} and remarks: \emph{Ce sont les noms des dixaines, depuis} vingt \emph{jusqu’à} quatre-vingt-dix.

\Place{\emph{Page} 3, \emph{line} 9-11}
The forms of algebraic expression employed by \textsc{Leonardo} are thus reported by \textsc{Cossali} (\emph{Origine, \&c. dell’ Algebra,} \textsc{i}. p. 1.): \emph{Tre considerazioni distingue Leonardo nel numero: una assoluta, o semplice, ed è quella del numero in se stesso; le altre due relative, e sono quelle di radice e di quadrato. Nominando il quadrato soggiugne} \textsc{qui videlicet census dicitur}, \emph{ed il nome di censo è quello di cui in seguito si serve.} That \textsc{Leonardo} seems to have chosen the expression \emph{census} on account of its acceptation, which is correspondent to that of the \PgE{188}Arabic \AR{مال}, has already been remarked by Mr. \textsc{Colebrooke} (Algebra, \&c., Dissertation, p. liv.)

\textsc{Paciolo}, who wrote in Italian, used the words \emph{numero, cosa,} and \emph{censo;} and this notation was retained by \textsc{Tartaglia}. From the term \emph{cosa} for the unknown number, exactly corresponding in its acceptation to the Arabic \AR{شيء} thing, are derived the expressions \emph{Ars cossica} and the German \emph{die Coss,} both ancient names of the science of Algebra. \textsc{Cardan’s} Latin terminology is \emph{numerus, quadratum,} and \emph{res,} for the latter also \emph{positio} or \emph{quantitas ignota.}

\Place{\emph{Page} 3, \emph{line} 17}
I have added from conjecture the words \AR{وجذور تعدل عددا} which are not in the manuscript. There occur several instances of such omissions in the work.

The order in which our author treats of the simple equations is, 1st. $x^2=px$; 2d. $x^2=n$; 3d. $px=n$. \textsc{Leonardo} had them in the same order. (See \textsc{Cossali}, l. c. p. 2.) In the \emph{Kholāset al Hisāb} the arrangement is, 1st. $n=px$; 2d. $px=x^2$; 3d. $n=x^2$.

\Place{\emph{Page} 5, \emph{line} 9}
In the \emph{Lilavati,} the rule for the solution of the case $cx^2+bx=a$ is expressed in the following stanza.

\SkVerse{}{{\Wd{SA}{गुणघ्नमूलोनयुतस्य} \Wd{SA}{राशे}}}{{\Wd{SA}{र्दृष्टस्य} \Wd{SA}{युक्तस्य} \Wd{SA}{गुणार्धकृत्या} \Wd{SA}{।}}}
\SkVerse{\PgE{189}}{{\Wd{SA}{मूलं} \Wd{SA}{गुणार्धेन} \Wd{SA}{युतं} \Wd{SA}{विहीनं}}}{{\Wd{SA}{वर्गीकृतं} \Wd{SA}{प्रष्टुरभीष्टराशिः} \Wd{SA}{॥}}}
i. e. rendered literally into Latin:

\Disp{\emph{Per multiplicatam radicem diminutæ} [\emph{vel}] \emph{auctæ quantitatis}}
\Disp{\emph{Manifestæ, additæ ad dimidiati multiplicatoris quadratum}}
\Disp{\emph{Radix, dimidiato multiplicatore addito} [\emph{vel}] \emph{subtracto,}}
\Disp{\emph{In quadratum ducta—est interrogantis desiderata quantitas.}}
The same is afterwards explained in prose: {\Wd{SA}{यो} \Wd{SA}{राशिः} \Wd{SA}{स्वमूलेन} \Wd{SA}{केनचित्} \Wd{SA}{गुणितेन} \Wd{SA}{उनो} \Wd{SA}{युतो} \Wd{SA}{वा} \Wd{SA}{दृष्टस्तस्य} \Wd{SA}{मूलस्य} \Wd{SA}{गुणार्धकृत्या} \Wd{SA}{युक्तस्य} \Wd{SA}{दृष्टस्य} \Wd{SA}{यत्} \Wd{SA}{पदं} \Wd{SA}{तद्गुणार्धेन} \Wd{SA}{युतं} \Wd{SA}{यदि} \Wd{SA}{मूलोनो} \Wd{SA}{दृष्टो} \Wd{SA}{राशिर्भवति} \Wd{SA}{यदि} \Wd{SA}{गुणघ्नमूलयुतो} \Wd{SA}{दृष्टस्तर्हि} \Wd{SA}{विहीनं} \Wd{SA}{कार्यं} \Wd{SA}{तस्य} \Wd{SA}{वर्गो} \Wd{SA}{राशिः} \Wd{SA}{स्यात्} \Wd{SA}{॥}} i. e. “A quantity, increased or diminished by its square-root multiplied by some number, is given. Then add the square of half the multiplier of the root to the given number: and extract the square-root of the sum. Add half the multiplier, if the difference were given; or subtract it, if the sum were so. The square of the result will be the quantity sought.” (Mr. \textsc{Colebrooke’s} translation.)

\textsc{Feizi’s} Persian translation of this passage runs thus:

\ArPar{هرگاه شخصي عدديرا مضمر كرد وجذر اورا يا كسري \PgE{190}از جذر اورا در عددي ضرب كرد ونام مضروب فيه بيان كرد وحاصل ضربرا با عدد مضمر جمع كرد يا ازوي نقصان كرد آنچه بعد از جمع يا نقصان حاصل شده است آنرا نيز ظاهر كرد طريق دانستن آن عدد چنان است كه مضروب فيه مذكوررا تنصيف كرده مجذور او بگيرند وبا حاصل جمع يا باقي نقصان كه ظاهر كرده بود جمع كرده جذرش بگيرند بعد از آن نصف مضروب فيه مذكوررا با جذر مذكور جمع كنند اگر سائل نقصان كرده باشد ونقصان كنند اگر او جمع كرده است بعد ازآن مجمع يا باقيرا مجذور بگيرند بعينه همان عدد مضمر خواهد بود ۞}
With the above Sanskrit stanza from the \emph{Lilavati} some readers will perhaps be interested to compare the following Latin verses, which \textsc{Montucla} (\textsc{i}. p. 590) quotes from \textsc{Lucas Paciolus}:

\Disp{\emph{Si res et census numero coæquantur, a rebus}}
\Disp{\emph{Dimidio sumpto, censum producere debes,}}
\Disp{\emph{Addereque numero, cujus a radice totiens}}
\Disp{\emph{Tolle semis rerum, census latusque redibit.}}
\Place{\emph{Page} 6, \emph{line} 16}
\AR{فنصّف الاجذار تكون خمسة}] Such instances of the common instead of the apocopate future, after the imperative, are too frequent in this work, than that they could be ascribed to a mere mistake of the copyist: I have accordingly given them as I found them in the manuscript.

\Place{\PgE{191}\emph{Page} 7, \emph{line} 1}
\AR{وكذلك فافعل}] The same structure occurs page 21, line 15.

\Place{\emph{Page} 8, \emph{line} 11}
\AR{فهذه الستة الضروب}] \textsc{Hadji Khalfa}, in his article on Algebra, quotes the following observation from \textsc{Ibn Khaldun}. \AR{قال ابن خلدون وقد بلغنا ان بعض ائمة التعاليم من اهل المشرق انتهي المعادلات الي اكثر من هذه الستة وبلغها الي فوق العشرين واستخرج لها كلها اعمالا وثيقة ببراهين هندسية} “\textsc{Ibn Khaldun} remarks: A report has reached us, that some great scholars of the east have increased the number of cases beyond six, and have brought them to upwards of twenty, producing their accurate solutions together with geometrical demonstrations.”

\Place{\emph{Page} 8, \emph{line} 17}
See \textsc{Leonardo’s} geometrical illustration of the three cases involving an affected square, as reported by \textsc{Cossali} (\textsc{i}. p. 2.), and hence by \textsc{Hutton} (Tracts, \&c., \textsc{ii}. p. 198.)

\textsc{Cardan}, in the introduction of his \emph{Ars magna,} distinctly refers to the demonstrations of the three cases given by our author, and distinguishes them from others which are his own. \emph{At etiam demonstrationes, præter tres} \textsc{Mahometis} \emph{et duas} \textsc{Lodovici} (\textsc{Lewis Ferrari, Cardan’s} pupil), \emph{omnes nostræ sunt.}—In another passage (page 20) he blames our author for having given the demonstration of only one solution of the case $cx^2+a=bx$. \emph{Nec admireris,} \PgE{192}says he, \emph{hanc secundam demonstrationem aliter quam a} \textsc{Mahumete} \emph{explicatam, nam ille immutata figura magis ex re ostendit, sed tamen obscurius, nec nisi unam partem eamque pluribus.}

\Place{\emph{Page} 17, \emph{line} 11-13}
The words from \AR{والا سدسا في} to \AR{وسدس السدس} are written twice over in the manuscript.

\Place{\emph{Page} 19, \emph{line} 12}
\AR{جذر مال معلوم او اصم}] “The root of a rational or irrational number.” In the \emph{Kholāset al Hisāb,} p. 128. 137. 369, the expression \AR{منطق} (lit. audible) is used instead of \AR{معلوم}, which stands in a more distinct opposition to \AR{اصم} (lit. inaudible, surd). \textsc{Baha-eddin} applies the same expressions also to fractions, calling \AR{منطق} those for which there are peculiar expressions in Arabic, \emph{e. g.} \AR{ثلث} one-third, and \AR{اصم} those which must be expressed periphrastically by means of the word \AR{جزء} a part, \emph{e. g.} \AR{ثلثة اجزاء من خمسة وعشرين} three twenty-fifths. See \emph{Kholāset al Hisāb,} p. 150.

\Place{\emph{Page} 19, \emph{line} 15}
The manuscript has \AR{مثلي ذلك المال}. The context requires the insertion of \AR{جذر} after \AR{مثلي}, which I have added from conjecture.

\Place{\emph{Page} 20, \emph{line} 15. 17}
\AR{ما يصيب الواحد}] “What is proportionate to the unit,” \PgE{193}\emph{i. e.} the quotient. This expression will be explained by \textsc{Baha-eddin’s} definition of division (\emph{Kholāset al Hisāb,} p. 105). \AR{القسمة طلب عدد نسبته الي الواحد كنسبة المقسوم الي المقسوم عليه} “Division is the finding a number which bears the same proportion to the unit, as the dividend bears to the divisor.”

\Place{\emph{Page} 21, \emph{line} 17}
\AR{جذري}] The MS. has \AR{جذر}.

\Place{\emph{Page} 24, \emph{line} 6}
\AR{تمكننا لها صورة لا تحسن}] An attempt at constructing a figure to illustrate the case of $[100+x^2-20x]+[50+10x-2x^2]$ has been made on the margin of the manuscript.

\Place{\emph{Page} 30, \emph{line} 10}
\AR{فخذ ما شئت}] A marginal note in the manuscript defines this in the following manner. \AR{يعني اقسم العشرة كيف شئت اربعة حنطة وستة شعيرا او ستة حنطة واربعة شعيرا او ثلثة حنطة وسبعة شعيرا او عكس ذلك او كيف ما شئت فانه يصح العمل فيه حاشية من شرح المزيحفي} “He means to say: divide the ten in any manner you like, taking four of wheat and six of barley, or four of barley and six of wheat, or three of wheat and seven of barley, or \emph{vice versa,} or in any other way: for the solution will hold good in all these cases. (\emph{Note from Al Mozaihafi’s Commentary}).”

\Place{\emph{Page} 42, \emph{line} 8}
The manuscript has a marginal note to this passage, \PgE{194}from which it appears that the inconvenience attending the solution of this problem has already been felt by Arabic readers of the work.

\Place{\emph{Page} 45, \emph{line} 16}
This instance from \textsc{Mohammed’s} work is quoted by \textsc{Cardan} (\emph{Ars Magna,} p. 22, edit. Basil.) As the passage is of some interest in ascertaining the identity of the present work with that considered as \textsc{Mohammed’s} production by the early propagators of Algebra in Europe, I will here insert part of it. \emph{Nunc autem,} says \textsc{Cardan}, \emph{subjungemus aliquas quæstiones, duas ex} \textsc{Mahumete}, \emph{reliquas nostras.} Then follows \emph{Quæstio I. Est numerus a cujus quadrato si abjeceris} $\tfrac{1}{3}$ \emph{et} $\tfrac{1}{4}$ \emph{ipsius quadrati, atque insuper} 4, \emph{residuum autem in se duxeris, fiet productum æquale quadrato illius numeri et etiam} 12. \emph{Pones itaque quadratum numeri incogniti quem quæris esse} 1 \emph{rem, abjice} $\tfrac{1}{3}$ \emph{et} $\tfrac{1}{4}$ \emph{ejus, et insuper} 4, \emph{fiet} $\frac5{12}$ \emph{rei} m: 4, \emph{duc in se, fit} $\frac{25}{144}$ \emph{quadrati} p: 16 m: $3\tfrac{1}{3}$ \emph{rebus, et hoc est æquali uni rei et} 12; \emph{abjice similia, fiet} 1 \emph{res æqualis} $\frac{25}{144}$ \emph{quadrati} p: 4 m: $3\tfrac{1}{3}$ \emph{rebus,} \&c.

The problem of the \emph{Quæstio II.} is in the following terms, \emph{Fuerunt duo duces quorum unusquisque divisit militibus suis aureos} 48. \emph{Porro unus ex his habuit milites duos plus altero, et illi qui milites habuit duos minus contigit ut aureos quatuor plus singulis militibus daret; quæritur quot unicuique milites fuerint.} In the present copy of \textsc{Mohammed’s} algebra, no such instance occurs. Yet \PgE{195}\textsc{Cardan} distinctly intimates that he derived it from our author, by introducing the problem which immediately follows it, with the words: \emph{Nunc autem proponamus quæstiones nostras.}

\Place{\emph{Page} 46, \emph{line} 18}
The manuscript has the following marginal note to this passage: \AR{هذه المسئلة تعمل بالكعب وطريقه ان تاخذ مالا وتلقي ثلثه يبقي ثلثا مال تضرب ذلك في ثلثة اجذار فيكون كعبين يعدلان مالا فزده مرتين علي قدر المال يكون جذرين يعدلان درهما والجذر نصف المال والمال ربع اذا القيت ثلثه بقي سدس اذا ضربت ذلك في ثلثة اجذاره وهي درهم ونصف بلغ ذلك ربع درهم مثل المال كما ذكر} “This instance may also be solved by means of a cube. The computation then is, that you take the square, and remove one-third from it; there remain two-thirds of a square. Multiply this by three roots; you find two cubes equal to one square. Extracting twice the square-root of this, it will be two roots equal to a dirhem. Accordingly one root is one-half, and the square one-fourth.\Note{\NLead $\begin{aligned}[t]&[x^2-\tfrac{1}{3}x^2]\times3x=x^2\\ &2x^3=x^2\\ &2x=1\\ &x=\tfrac{1}{2}.\end{aligned}$} If you remove one-third of this, there remains one-sixth, and if you multiply this by three roots, that is by one dirhem and a half, it amounts to one-fourth of a dirhem, which is the square as he had stated.”

\Place{\PgE{196}\emph{Page} 50, \emph{line} 2}
I am uncertain whether my translation of the definition which \textsc{Mohammed} gives of mensuration be correct. Though the diacritical points are partly wanting in the manuscript, there can, I believe, be no doubt as to the reading of the passage.

\Place{\emph{Page} 51, \emph{line} 12}
I have simply translated the words \AR{اهل الهندسة} by “geometricians,” though from the manner in which \textsc{Mohammed} here uses that expression it would appear that he took it in a more specific sense.

\textsc{Firuzabadi} (Kamus, p. 814, ed. Calcutt.) says that the word \emph{handasah} (\AR{الهَنْدَسَةُ}) is originally Persian, and that it signifies “the determining by measurement where canals for water shall be dug.”

The Persians themselves assign yet another meaning to the word \AR{هندسه} \emph{hindisah,} as they pronounce it: they use it in the sense of decimal notation of numerals.\Note{\AR{هندسه بكسر اول و ثالث و فتح سين بي نقطه بمعني اندازه و شكل باشد و ارقامي را نيز گويند كه در زير حروف كلمات نويسند همچو ابجد هوز حطي ۱ ۲ ۳ ۴ ۵ ۶ ۷ ۸ ۹ ۱۰} “\emph{Hindisah} is used in the sense of measurement and size; the same word is also applied to the signs which are written instead of the words (for numbers) as 1, 2, 3, 4, 5, 6, 7, 8, 9, 10.” \emph{Burhani Kati.}}

It is a fact well known, and admitted by the Arabs \PgE{197}themselves, that the decimal notation is a discovery for which they are indebted to the Hindus.\Note{It is almost unnecessary to adduce further evidence in support of this remark. \textsc{Baha-eddin}, after a few preliminary remarks on numbers, says \AR{وقد وضع لها حكماء الهند الارقام التسعة المشهورة} “Learned Hindus have invented the well known nine figures for them.” (\emph{Kholāset al-Hisāb,} p. 16.) In a treatise on arithmetic, entitled \AR{متن النزهة في علم الحساب} which forms part of Sir W. \textsc{Ouseley’s} most valuable collection of Oriental manuscripts, the nine figures are simply called \AR{الاشكال الهندية}. See, on the subject generally, Professor \textsc{von Bohlen’s} work, \emph{Das alte Indien,} (Königsberg, 1830. 1831. 8.) vol. \textsc{ii}. p. 224, and \textsc{Alexander von Humboldt’s} most interesting dissertation: \emph{Ueber die bei verschiedenen Völkern üblichen Systeme von Zahlzeichen,} \&c. (Berlin, 1829. 4.) page 24.} At what time the communication took place, has, I believe, never yet been ascertained. But it seems natural to suppose that it was at the same period, when, after the accession of the Abbaside dynasty to the caliphat, a most lively interest for mathematical and astronomical science first arose among the Arabs. Not only the most important foreign works on these sciences were then translated into Arabic, but learned foreigners even lived at the court of Bagdad, and held conspicuous situations in those scientific establishments which the noble ardour of the caliphs had called forth. History has transmitted to us the names of several distinguished scholars, neither Arabs by birth nor Mohammedans by their profession, who were thus attached to the court of \textsc{Almansur} and \textsc{Almamun}; and we know from \PgE{198}good authority, that Hindu mathematicians and astronomers were among their number.

If we presume that the Arabic word \emph{handasah} might, as the Persian \emph{hindisah,} be taken in the sense of decimal notation, the passage now before us will appear in an entirely new light. The \AR{اهل الهندسة}, to whom our author ascribes two particular formulas for finding the circumference of a circle from its diameter, will then appear to be the Hindu Mathematicians who had brought the decimal notation with them;—and the \AR{اهل النجوم منهم}, to whom the second and most accurate of these methods is attributed, will be the Astronomers among these Hindu Mathematicians.

This conjecture is singularly supported by the curious fact, that the two methods here ascribed by Mohammed to the \AR{اهل الهندسة} actually do occur in ancient Sanskrit mathematical works. The first formula, $p=\sqrt{10d^2}$, occurs in the \emph{Vijaganita} (\textsc{Colebrooke’s} translation, p. 308, 309.); the second, $p=\frac{d\times62832}{20000}$, is reducible to $\frac{d\times3927}{1250}$, the proportion given in the following stanza of \textsc{Bhaskara’s} \emph{Lilavati:}

\SkVerse{}{{\Wd{SA}{व्यासे} \Wd{SA}{भनन्दाग्निहते} \Wd{SA}{विभक्ते}}}{{\Wd{SA}{खवाणसूर्यैः} \Wd{SA}{परिधिस्तु} \Wd{SA}{सूक्ष्मः} \Wd{SA}{।}}}
\SkVerse{}{{\Wd{SA}{द्वाविंशतिघ्ने} \Wd{SA}{विहृते} \Wd{SA}{च} \Wd{SA}{शैलैः}}}{{\Wd{SA}{स्थूलो} \Wd{SA}{ऽथ} \Wd{SA}{वा} \Wd{SA}{स्याद्व्यवहारयोग्यः} \Wd{SA}{॥}}}
“When the diameter of a circle is multiplied by three \PgE{199}thousand nine hundred and twenty-seven, and divided by twelve hundred and fifty, the quotient is the near circumference: or multiplied by twenty-two and divided by seven, it is the gross circumference adapted to practice.”\Note{The Sanskrit original of this passage affords an instance of the figurative method of the Hindus of expressing numbers by the names of objects of which a certain number is known: the expressions for the units and the lower ranks of numbers always preceding those for the higher ones. {\Wd{SA}{भ}} (lunar mansion) stands for 27; {\Wd{SA}{नन्द}} (treasure of Kuvera) for 9; and {\Wd{SA}{अग्नि}} (sacred fire) for 3: therefore {\Wd{SA}{भनन्दाग्नि}} = 3927. Again, {\Wd{SA}{ख}} (cypher) is 0; {\Wd{SA}{वाण}} (arrow of Kamadeva) stands for 5; {\Wd{SA}{सूर्य}} (the sun in the several months of the year), for 12: therefore {\Wd{SA}{खवाणसूर्य}} = 1250. For further examples, see \emph{As. Res.} vol. \textsc{xii}. p. 281, ed. Calc., and the title-pages or conclusions of several of the Sanskrit works printed at Calcutta;—e. g. the \emph{Sutras} of \emph{Panini} and the \emph{Siddhantakaumudi.}} (\textsc{Colebrooke’s} translation, page 87. See \textsc{Feizi’s} Persian translation, p. 126, 127.)

The coincidence of $\frac{d\times62832}{20000}$ with $\frac{d\times3927}{1250}$ is so striking, and the formula is at the same time so accurate, that it seems extremely improbable that the Arabs should by mere accident have discovered the same proportion as the Hindus: particularly if we bear in mind, that the Arabs themselves do not seem to have troubled themselves much about finding an exact method.\Note{This would appear from the very manner in which our author introduces the several methods; but still more from the following marginal note of the manuscript to the present passage: \AR{وهو تقريب \PgN{200}لا تحقيق ولا يقف احد علي حقيقة ذلك ولا يعلم دورها الا الله لان الخط ليس بمستقيم فيوقف علي حقيقته وانما قيل ذلك تقريب كما قيل في جذر الاصم انه تقريب لا تحقيق لان جذره لا يعلمه الا الله واحسن ما في هذه الاقوال ان تضرب القطر في ثلثة وسبع لانه اخف واسرع والله اعلم ۞} “This is an approximation, not the exact truth itself: nobody can ascertain the exact truth of this, and find the real circumference, except the Omniscient: for the line is not straight so that its exact length might be found. This is called an approximation, in the same manner as it is said of the square-roots of irrational numbers that they are an approximation, and not the exact truth: for God alone knows what the exact root is. The best method here given is, that you multiply the diameter by three and one-seventh: for it is the easiest and quickest. God knows best!”}

\Place{\PgE{200}\emph{Page} 57, \emph{line} 5-8}
The words between brackets are not in the manuscript: I have supplied the apparent hiatus from conjecture.

\Place{\emph{Page} 61, \emph{line} 4}
A triangle of the same proportion is used to illustrate this case in the \emph{Lilavati} (\textsc{Feizi’s} Persian transl. p. 121. \textsc{Colebrooke’s} transl. of the \emph{Lilavati,} p. 71. and of the \emph{Vijaganita,} p. 203.)

\Place{\emph{Page} 65, \emph{line} 12-14}
The words between brackets are in the manuscript written on the margin. I think that the context warrants me sufficiently for having received them into the text.

\Place{\emph{Page} 66, \emph{line} 5}
The words between brackets are not in the text, I give them merely from my own conjecture.

\Place{\PgE{201}\emph{Page} 71, \emph{line} 8, 9}
The author says, that the capital must be divided into 219320 parts: this I considered faulty, and altered it in my translation into 964080, to make it agree with the computation furnished in the note. But having recently had an opportunity of re-examining the Oxford manuscript, I perceive from the copious marginal notes appended to this passage, that even among the Arabian readers considerable variety of opinion must have existed as to the common denominator, by means of which the several shares of the capital in this case may be expressed.

One says: \AR{انظر لمال يكون لسدسه ربع والربعه ثلث وما بقي يتقسم علي ماية وخمسة وتسعين ولا يوجد ذلك في اقل من اربعة وعشرين فاضرب اربعة وعشرين في ماية وخمسة وتسعين يصح من ذلك اربعة الاف وستماية وثمانون ومنه يصح} “Find a number, one-sixth of which may be divided into fourths, and one-fourth of which may be divided into thirds; and what thus comes forth let be divisible by hundred and ninety-five. This you cannot accomplish with any number less than twenty-four. Multiply twenty-four by one hundred and ninety-five: you obtain four thousand six hundred and eighty, and this will answer the purpose.”

Another:\Note{The numbers in this and in part of the following scholium are in the MS. expressed by figures, which are never used in the text of the work.} \AR{وفي وجه اخر انك تجعل ماية وستة وخمسين \PgE{202}سدس المال وتضربها في ٦ فيكون ٩٣٦ واذا استخرجت نصيب الابن وهو الثلث والربع وجدته ٥٤٦ ولا خمس لها فاضربها في ٥ يكون ٤٦٨٠ للام من ذلك ٤٢٥ وللزوج ٧٨٠ وللابن ٢٨٨ ولصاحب الخمسين ١٤٩٢ والصاحب الربع ٦٩٥} “According to another method, you may take one hundred and fifty-six for the one-sixth of the capital. Multiply this by six; you find nine hundred and thirty-six. Taking from this the share of the son, which is one-third and one-fourth, you find it five hundred and forty-six. This is not divisible by five: therefore multiply the whole number of parts by five: it will then be four thousand six hundred and eighty. Of this the mother receives four hundred and twenty-five, the husband seven hundred and eighty, the son two hundred and eighty-eight (twelve hundred and eighty-eight?), the legatee, who is to receive the two-fifths, fourteen hundred and ninety-two, and the legatee to whom the one-fourth is bequeathed, six hundred and ninety-five.”

Another: \AR{وفي ]وجه[ اخر يصح من تسعة الاف وثلثماية وستين ووجه العمل في ذلك ان ]تقسم[ الفريضة في اثني عشر للام سهمان وللزوج ثلثة وللابن سبعة فتضربها في ٢٠ لذكر الخمسي والربع فيكون مايتين واربعين فتاخذها سدسها اربعين للام والثلث جائز عليها وليس للاربعين ثلث فتضرب اصل المسئلة في ثلثة لذلك فيكون سبعماية وعشرين فتاخذ سدسها للام ماية وعشرين فيخرج من ذلك الثلث لاصحاب الوصايا وهو اربعون مقسوم علي ثلثة عشر لا يصح فاضرب المسئلة في \PgE{203}١٣ يكون ٩٣٦٠ ]\LR{MS.} ٩٠٦٣[ لما ذكرنا للام من ذلك ثماني ماية وخمسون وللابن الفان وخمسماية وستة وسبعون وللزوج الف وخمسماية وستون ولصاحب الخمسين الفان وتسعماية واربعة وثمانون ولصاحب الربع الف وثلثماية وتسعون والله اعلم} “According to another method, the number of parts is nine thousand three hundred and sixty. The computation then is, that you divide the property left into twelve shares; of these the mother receives two, the husband three, and the son seven. This (number of parts) you multiply by twenty, since two-fifths and one-fourth are required by the statement. Thus you find two hundred and forty. Take the sixth of this, namely forty, for the mother. One-third out of this she must give up. Now, forty is not divisible by three. You accordingly multiply the whole number of parts by three, which makes them seven hundred and twenty. The one-sixth of this for the mother is one hundred and twenty. One-third of this, namely forty, goes to the legatees, and should be divided by thirteen; but as this is impossible, you multiply the whole number of parts by thirteen, which makes them nine thousand three hundred and sixty, as we said above. Of this the mother receives eight hundred and fifty, the son two thousand five hundred and seventy-six, the husband one thousand five hundred and sixty, the legatee to whom the two-fifths are bequeathed, two thousand nine hundred and eighty-four, and the legatee who is to receive one-fourth, one thousand three hundred and ninety.”

\PgE{204}Another scholium briefly says: \AR{من ماية الف واحد وعشرين الف وستماية وثمانين في لفظ شرح المزيحفي فاذا اردت اختصارها فارجعها الي نصف جزء من ثلثة عشر} “With one hundred and twenty-one thousand six hundred and eighty, according to \textsc{Mozaihafi’s} commentary. If you want to express it briefly, you may reduce it by taking moieties of thirteenths.”

\Place{\emph{Page} 85, \emph{line} 8}
The manuscript has the following marginal note to this passage: \AR{وان شئت في عمل هذه المسئلة فاجعل الوصية الاولي نصيبا لانه اوصي له بنصيب ولم يستثن عليه شيئا واجعل الوصيتين الاخرين شيئا وزد ذلك علي انصباء الورثة يكون الجميع سبعة انصباء وشيئا واعمل علي ما تقدم تخرج النصيب ٤٩ والشيء ٥٣} “If you prefer, you may also, in solving this problem, make the first legacy a share, since the testator has bequeathed a whole share without any deduction; and call the two other legacies thing. Add this to the shares of the heirs: the total amount will be seven shares and thing. Then proceed as above: you will find the share to be forty-nine, and the thing fifty-three.”

\Place{\emph{Page} 93, \emph{line} 1}
The following is a marginal note of the manuscript: \AR{معني السؤال في هذه التكملة ان قوله بتكملة خمس المال بنصيب بنت اي اوصت له بخمس المال الا نصيب بنت وذلك قوله بتكملة ربع المال بنصيب الام اي اوصت له بربع المال الا نصيب الام} “The purpose of the question about \PgE{205}such a completement is this. If the author says: \emph{as much as must be added to the share of a daughter to make it equal to one-fifth of the capital,} he means to say, that the testatrix bequeathed to the legatee one-fifth of the capital, less the share of the daughter; again, if he says: \emph{as much as must be added to the share of the mother to make it one-fourth of the capital,} he intends, that the testatrix bequeathed to the legatee one-fourth of the capital, less the share of the mother.”

\Place{\emph{Page} 95, \emph{line} 14, 19}
The manuscript has here the following note. \AR{قال الفقيه احمد بن عباس \LR{(*)} اقول ان التكملة في هذه المسئلة ١٣ سهما والاستثناء من التكملة هو ربع ما يبقي من المال بعد رفع التكملة من المال والذي يبقي من المال بعد رفع التكملة منه ٥٦ وربعها ١٤ اذا نزعت منها نصيب بنت وهو ٥ بقي منها ٩ وهي الاستثناء من التكملة اذا رفعتها من التكملة وهي ١٣ بقي منها اربعة وهو الوصية كما ذكر والله اعلم} “The Fakih \textsc{Ahmed Ben Abbas}\Note{The name is written very indistinctly in the manuscript.} says: I hold, that the completement in this instance is thirteen parts, and the deduction from the completement is one-fourth of what remains of the capital after the completement has been taken from the capital. This remainder of the capital, after subtracting the completement, is fifty-six, and its fourth is fourteen. If you subtract from this the portion of a daughter, which is five, \PgE{206}there remains nine of it, and this is the deduction from the completement. Subtracting it from the completement, which is thirteen, there remains four, and this is the legacy, as the author has said.”

\Place{\emph{Page} 98, \emph{line} 8}
The word \AR{مثلها} which I have omitted in my translation of this and of two following passages, is in the manuscript explained by the following scholium: \AR{مثلها متساوية لها في الحسن والسن والنسب والمال والبلد والعصر . . . . . والبكارة} “Adequate, \emph{i. e.} corresponding to her beauty, her age, her family, her fortune, her country, the state of the times, . . . . and her virginity.” (Part of the gloss is to me illegible.) The dowry varies according to any difference in all the circumstances referred to by the scholium. See \textsc{Hamilton’s} Hedaya, vol. \textsc{i}. page 148.

\Place{\emph{Page} 113, \emph{line} 7}
The manuscript has the following marginal note (?). \AR{العقر في الامة بمنزلة مهر المثل في الحرة وهو ما تتزوج عليه مثلها في الاوصاف المعتبرة في المماثلة} “The \emph{Okr} of a slave girl corresponds to the adequate dowry of a free-born woman; it is a sum of money on payment of which one of distinguished qualities corresponding to her would be married.” See \textsc{Hamilton’s} Hedaya, vol. \textsc{ii}. page 71.

I am very doubtful whether I have well understood the words in which our author quotes \textsc{Abu Hanifah’s} opinion.

\textsc{Abu Hanifah al No’man ben Thabet} is well known \PgE{207}as an old Mohammedan lawyer of high authority. He was born at Kufa, A.H. 80 (A.D. 699), and died A.H. 150 (A.D. 767). \textsc{Ebn Khallikan} has given a full account of his life, and relates some interesting anecdotes of him which bear testimony to the integrity and independence of his character.

\Place{\emph{Page} 113, \emph{line} 16}
The marginal notes on this chapter of the manuscript give an account of what the computation of the cases here related would be according to the precepts of different Arabian lawyers, e. g. \textsc{Shafei, Abu Yussuf}, \&c. The following extract of a note on the second case will be sufficient as a specimen:\Note{(*) These names are very indistinctly written in the manuscript.} \AR{الجواب الذي ذكره الخوارزمي في هذه المسئلة انما هو علي مذهب ابي يوسف وزفر \LR{(*)} واحد الوجوه لاصحاب الشافعي فاما ابو حنيفة فانه يجعل ما لزم الواهب بسبب وطئه وصية ايضا فتكون الوصية علي قوله شيئا وثلثا وهو احد الوجوه علي مذهب الشافعي وعند محمد بن الجيس \LR{(*)} تجعل وطء الواهب لما وهب منه والا يلزمه شيء بسبب ذلك وهو احد الوجوه علي مذهب الشافعي فعلي هذا الوجه تصح الهبة في ثلثها وتبطل في ثلثيها ولا دور لان التركة علي حالها وعلي قول ابن حنيفة تعمل لما فعلت علي مذهب ابي يوسف وزفر \LR{(*)} فاذا صار بايدي الورثة ثلثماية الا شيئا وثلث شيء يعدل شيئين وثلثي شيء لان الذي لزمه بالعقر وصية ايضا فاذا جبرت وقابلت عدل الشيء خمسة وسبعين درهما وهو ربع الجارية فتصح الهبة في ربعها وتبطل \PgE{208}في ثلثة ارباعها} “The solution of this question given by the Khowarezmian is according to the school of \textsc{Abu Yussuf Wazfar}, and one of the methods of \textsc{Shafei’s} followers. \textsc{Abu Hanifah} calls the sum which the donor has to pay on account of having cohabited with the slave-girl likewise a legacy; thus, according to him, the legacy is one and one-third of thing: this is another method of \textsc{Shafei’s} school. According to \textsc{Mohammed ben al Jaish}, the donor has nothing to pay on account of having cohabited with the slave girl:\Note{I doubt whether this is the meaning of the original, the words from \AR{محمد} till \AR{يلزمه} being very indistinctly written in the MS.} and this is again a method adopted by the school of \textsc{Shafei}. After this method, one-third of the donation is really paid, whilst two-thirds become extinct: and there is no return, as the heritage has remained unchanged. According to \textsc{Abu Hanifah}, you proceed in the same manner as after the precepts of \textsc{Abu Yussuf Wazfar}. Thus the heirs obtain three hundred less one and one-third of thing, which is equal to two things and two-thirds: for what he (the donor) has to pay on behalf of the dowry, is likewise a legacy. Completing and reducing this, one thing is equal to seventy-five dirhems: this is one-fourth for the slave-girl; one-fourth of the donation is actually paid, and three-fourths become extinct.”

\renewcommand{\BkPre}{Gerard of Cremona: }
\OpenWork{ge}{Gerard of Cremona}{la,en}\Enter{la}{en}\pagestyle{text}\thispagestyle{textfirst}\LatinHyphens
\LangTitle{LATIN TEXT}{Liber Maumeti filii Moysi alchoarismi de algebra et almuchabala}{translated from the Arabic by Gerard of Cremona; the text of Guillaume Libri, 1838}{Latin text}
\Un{1}\Pg{253}Hic post laudem dei et ipsius exaltationem inquit: postquam illud quod ad computationem est necessarium consideravi, repperi totum illud numerum fore. Omnemque numerum ab uno compositum esse inveni. Unus itaque inter omnes consistit numerum.

\Un{2}Et inveni omne quod ex numeris verbis exprimitur esse quod unus usque ad decem pertransit. Decem quoque ab uno progreditur, qui postea duplicatus et triplicatus et cetera quemadmodum fit de uno, fiunt ex eo vigenti et trigenta et ceteri usque quo compleatur centum. Deinde duplicatur centum et triplicatur quem\Pg{254}admodum ex decem, et fiunt ex eo ducenta et trecenta, et sic usque ad mille. Post hoc similiter reiteratur mille apud unumquemque articulum usque ad id quod comprehendi potest de numeris ultime.

\Un{3}Deinde repperi numeros qui sunt necessarii in computatione algebre et almuchabale secundum tres modos fore. Qui sunt radicum et census, et numeri simplicis non relati ad radicem nec ad censum. Radix vero que est unus eorum, est quicquid in se multiplicatur ab uno, et quod est super ipsum ex numeris, et quod est preter eum ex fractionibus. Census autem est quicquid aggregatur ex radice in se multiplicata. Sic numerus simplex est quicquid ex numeris verbis exprimitur absque proportione ejus ad radicem et ad censum.

\Un{4}Ex his igitur tribus modis, sunt qui se ad invicem equantur. Quod est sicut si dicas: census equatur radicibus, et census equatur numero, et radices equantur numero.

\Un{5}Census autem qui radicibus equatur est ac si dicas: census equatur quinque radicibus. Radix ergo census est quinque. Et census est viginti quinque. Ipse namque quinque suis radicibus equalis existit. Et sicut si dicas: tercia census equatur quattuor radicibus. Totus igitur census est duodecim radices qui est centum quadraginta quattuor. Et sicut si dicas, quinque census equantur decem radicibus. Unus igitur census duabus equatur radicibus. Ergo radix census est duo, et census est quattuor: similiter quoque quod fuerit majus censu aut minus ad unum reducetur censum. Et eodem modo fit ex eo quod ipsi equatur ex radicibus.

\Un{6}Census autem qui numero equatur, est sicut cum dicitur census equatur novem. Ipse igitur est \Pg{255}census et radix ejus est tres. Et sicut si dicas: quinque census equantur octoginta. Unus igitur census est quinta octoginta qui est sedecim. Et sicut si dicas: medietas census equatur decem octo. Ergo census equatur triginta sex et similiter omnis census augmentatus et diminutus ad unum reducitur censum. Et eodem modo fit de eo, quod ei equatur ex numeris.

\Un{7}Radices vero que numeris equantur sunt sicut si dicas, radix equatur tribus, radix est tres. Et census qui est ex ea est novem. Et sicut si dicas quattuor radices equantur viginti. Una igitur radix equatur quinque: et similiter si dicas, medietas radicis equatur decem. Ergo radix est viginti. Et census qui est ex ea est quadringenta.

\Un{8}Hos preterea tres modos qui sunt radices et census et numerus inveni componi. Et sicut ex eis tria genera composita. Que sunt hec: census namque et radices equantur numero, et census et numerus equantur radicibus, et radices et numerus equantur censui.

\Un{9}Census autem et radices que numero equantur sunt sicut si dicas: census et decem radices equantur triginta novem dragmis, cujus hec est significatio, ex quo censu cui additur equale decem radicum ejus aggregatur totum quod est trigenta novem. Cujus regula est ut medies radices que in hac questione sunt quinque. Multiplica igitur eas in se et fiunt ex eis viginti quinque: quos triginta novem adde, et erunt sexaginta quattuor. Cujus radicem accipias que est octo. Deinde minue ex ea medietatem radicum que est quinque. Remanet igitur tres qui est radix census. Et census est novem.

\Un{10}Et si duo census aut tres aut plures aut pauciores nominentur, similiter reduc \Pg{256}eos ad censum unum. Et quod ex radicibus aut numeris et cum eis reduc ad similitudinem ejus ad quod reduxisti censum. Quod est ut dicas: duo census et decem radices equantur quadraginta octo. Cujus est significatio quod cum quibuslibet duobus censibus additur equale decem radicum unius eorum, aggregantur inter quadraginta octo. Oportet itaque ut duo census ad unum reducantur censum. Novimus autem jam quod unus census duorum censuum est medietas. Reduc itaque quicquid est in questione ad medietatem sui. Et est sicut si dicatur census et quinque radices equales sunt viginti quattuor. Cujus est intentio quod cum cuilibet censui quinque ipsius radices adduntur, aggregantur in viginti quattuor. Media igitur radices et sunt duo et semis. Multiplica ergo eas in se et fient sex et quarta, adde his viginti quattuor et erunt trigenta et quarta. Cujus accipias radicem que est quinque et semis, ex qua minue radicum medietatem que est duo et semis. Remanet ergo tres qui est radix census et census est novem.

\Un{11}Et si dicatur medietas census et quinque radices equantur viginti octo. Cujus quidem intentio est quod cum cujuslibet census medietati additur equale quinque radicibus ipsius, perveniunt inde viginti octo. Tu autem vis ut rem tuam reintegres donec ex ea unus perveniat census. Quod est ut ipsam duplices. Duplica ergo ipsam et duplica quod est cum ea ex eo quod equatur ei. Erit itaque, quod census et decem radices equantur quinquaginta sex. Media ergo radices, et erunt quinque, et multiplica eas in se et pervenient viginti quinque. Adde autem eas quinquaginta sex et fient octoginta unum. \Pg{257}Cujus accipias radicem que est novem, et minuas ex ea medietatem radicum que est quinque, et remanent quattuor qui est radix census quem voluisti. Et census est sedecim cujus medietas est octo. Et similiter facias de unoquoque censuum, et de eo quod equat ipsum ex radicibus et numeris.

\Un{12}Census vero et numerus qui radicibus equantur, sunt sicut si dicas: census et viginti una dragma equantur decem radicibus, cujus significatio est quod cum cuilibet censui addideris viginti unum, erit quod aggregabitur equale decem radicibus illius census. Cujus regula est ut medies radices; et erunt quinque. Quas in se multiplica et perveniet viginti quinque: ex eo itaque minue viginti unum quem cum censu nominasti et remanebit quattuor, cujus accipies radicem, que est duo, quem ex radicum medietate, que est quinque, minue. Remanebit ergo tres qui est radix census quem voluisti, et census est novem. Quod si volueris addes ipsam medietati radicum et erit septem qui est radix census, et census est quadragenta novem. Cum ergo questio evenerit tibi deducens te ad hoc capitulum, ipsius veritatem cum additione experire. Quod si non fuerit, tunc procul dubio erit cum diminutione. Et hoc quidem unum trium capitulorum in quibus radicum mediatio est necessaria progreditur cum additione et diminutione. Scias autem quod cum medias radices in hoc capitulo et multiplicas eas in se, et fit illud quod aggregatur minus dragmis que sunt cum censu, tunc questio est impossibilis. Quod si fuerit eisdem dragmis equalis, tunc radix census est equalis medietati radicum absque augmento et diminutione. Et omne quod tibi eveniet \Pg{258}ex duobus censibus aut pluribus aut paucioribus uno censu, reduc ipsum ad censum unum sicut est illud quod in primo ostendimus capitulo.

\Un{13}Radices vero et numerus que censui equantur, sunt sicut si dicas: tres radices et quattuor ex numeris equantur censui uni. Cujus regula est ut medies radices que erunt unus et semis. Multiplica ergo ipsas in se, et pervenient ex eis duo et quarta. Ipsum itaque quattuor dragmis adde et fiunt sex et quarta. Cujus radicem que est duo et semis assume: quam medietati radicum que est unus et semis adde; et erit quattuor qui est radix census. Et census est sedecim. Omne autem quod fuerit majus censu uno aut minus reduc ad censum unum.

\Un{14}Hii ergo sunt sex modi, quos in hujus nostri libri principio nominavimus. Et nos quidem jam explanavimus eos et diximus quod eorum tres modi sunt in quibus radices non mediantur; quorum regulas et necessitates in precedentibus ostendimus. Illud vero quod ex mediatione radicum in tribus aliis capitulis est necessarium cum capitulis verificatis posuimus. Deinceps vero unicuique capitulo formam faciemus, per quam pervenitur ad causam mediationis.

\Un{15}Causa autem est ut hic census et decem radices equantur triginta novem dragmis. Fit ergo illi superficies quadrata ignotorum laterum que est census quem et cujus radices scire volumus: que sit superficies \emph{a. b.} unumquodque autem laterum ipsius est radix ejus. Et unumquodque latus ejus cum in aliquo numerorum multiplicatur tunc numerus qui inde aggregatur est numerus radicum quarum queque est sicut radix illius superficiei. Postquam igitur dictum est quod cum censu sunt decem \Pg{259}radices, accipiam quartam decem, que est duo et semis. Et faciam unicuique quarte cum uno laterum superficiei superficies: fuerint ergo cum superficie prima que est superficies \emph{a. b.} quattuor superficies equales cujusque quarum longitudo est equalis radici \emph{a. b.} et latitudo est duo et semis. Que sunt superficies \emph{g. h. t. k.} Radici igitur superficiei equalium laterum est ignotorum, deest quod ex angulis quattuor est diminutum. Scilicet unicuique angulorum deest multiplicatio duorum et semis in duo et semis. Quod igitur ex numeris necessarium est adhuc ut superficiei quadratura compleatur, est multiplicatio duorum et semis in se quattuor. Et aggregatur ex summa illius totius viginti quinque. Jam autem scivimus quod prima superficies que est superficies census, et quattuor superficies que ipsam circumdant, que sunt decem radices, sunt ex numeris triginta novem. Cum ergo addiderimus ei viginti quinque, qui sunt ex quattuor quadratis qui sunt super angulos superficiei \emph{a. b.} complebitur quadratura majoris superficiei que est superficies \emph{d. e.} Nos autem jam novimus quod totum illud est sexaginta quattuor. Unum igitur laterum ejus est ipsius radix que est octo. Minuas itaque quod est equale quarte decem bis ab extremitatibus duabus lateris superficiei majoris que est superficies \emph{d. e.} Et remanebit latus ejus tres: qui est equalis lateri superficiei prime que est \emph{a. b.} et est radix illius census. Nos autem mediamus radices decem; et multiplicamus eas in se; et addimus eas numero qui est triginta novem; nisi ut compleatur nobis figure majoris quadratura cum eo quod deest quattuor angulis. Cum eo cujusque numeri quarta in se multiplicatur; et deinceps \Pg{260}quod inde pervenit in quattuor, erit quod perveniet multiplicationi medietati ejus in se equale. Sufficit igitur nobis multiplicatio medietatis radicum in se, loco multiplicandi quartam in se quattuor.

\Fig{\GFa{census}{quinque}}
\Un{16}Est ejus preterea forma altera ad hoc idem perducens: que est superficies \emph{a. b.} que est census. Volumus autem ut addamus ei equale decem radicibus ejus. Mediabimus igitur decem et erunt quinque. Et faciemus eas duas superficies super duas partes \emph{a. b.} que sint due superficies \emph{g.} et \emph{d.} quarum cujusque longitudo sit equalis lateri superficiei \emph{a. b.}, et latitudo ejus sit quinque, qui est medietas decem. Remanebit ergo nobis super superficiem \emph{a. b.} quadratura quod fit ex quinque in quinque, qui est medietas decem radicum quas addidimus super duas partes superficiei prime. Scimus autem quod superficies prima est census et quod due superficies que sunt super duas ipsius partes, sunt decem radices ejus. Et hoc totum est triginta novem. Adhuc igitur ut majoris superficiei quadratura compleatur erit totum illud quod aggregatur sexaginta quattuor. Accipe ergo radicem ejus que est quattuor, \Pg{261}unum laterum superficiei majoris quod est octo. Cum ergo minuerimus ex ea equale ei quod super ipsam addidimus quod est quinque, remanebit tres qui est latus superficiei \emph{a. b.} que est census. Ipse namque est radix ejus, et census est novem.

\Fig{\GFb{census}{quinque}}
\Un{17}Census autem et viginti unum equantur decem radicibus. Ponam itaque censum superficiem quadratam ignotorum laterum que sit superficies \emph{a.} b, deinde adjungam ei superficiem equidistantium laterum cujus latitudo sit equalis uni lateri superficiei \emph{a. b.} quod sit latus \emph{g. d.} et superficies sit \emph{g. a.} et ponam ipsam esse viginti unum; ergo longitudo duarum superficierum simul latus \emph{e. d.} Nos autem jam novimus quod longitudo ejus est decem ex numeris. Omnis namque superficiei quadrate equalium laterum et angulorum, si unum latus multiplicatur in unum, est radix illius superficiei, et si in duo est due radices ejus. Postquam igitur jam dictum est quod \Pg{262}census et viginti una dragma equantur decem radicibus, et scimus quod longitudo lateris \emph{e. d.} est decem, quoniam latus \emph{b. e.} est radix census, ergo dividam latus \emph{e. d.} in duo media super punctum \emph{h.}, et erigam super ipsum lineam \emph{h. t.} Manifestum est itaque quod \emph{h. d.} est equalis \emph{h. e.} sic jam fuit nobis manifestum quod linea \emph{h. t.} est equalis \emph{b.} e; addam itaque linee \emph{h. t.} quod sit equale superfluo \emph{d. h.} super \emph{h. t.} ut quadretur superficies quod sit linea \emph{h. k.} Fit ergo \emph{t. k.} equalis \emph{t. g.} quoniam \emph{d. h.} fuit equalis \emph{t. g.} et pervenit superficies quadrata que est superficies \emph{l. t.} Et ipsa est quod aggregatur ex multiplicatione medietatis radicum in se, que est quinque in quinque. Et illud est viginti quinque. Superficies vero \emph{a. g.} fuit jam viginti unum qui jam fuit adjunctum ad censum. Post hoc faciamus super \emph{h. k.} superficiem quadratam equalium laterum et angulorum, que sit superficies \emph{m. h.} Et jam scivimus quod \emph{h. t.} est equalis \emph{e.} b: sic \emph{e. b.} est equalis \emph{a. e.} Ergo \emph{h. t.} est equalis \emph{a. e.} Sic \emph{t. k.} jam fuit equalis \emph{h. e.} Ergo \emph{h. a.} reliqua est equalis relique \emph{h. k.} Sic \emph{h. k.} est equalis \emph{m. n.} ergo \emph{m. n.} est equalis \emph{h. a.} Sic \emph{k. t.} fuit equalis \emph{k. l.} et \emph{h. k.} est equalis \emph{m. k.} Ergo \emph{m. l.} reliqua est equalis \emph{h. t.} relique. Ergo superficies \emph{l. n.} est equalis superficiei \emph{t. a.} Jam autem novimus quod superficies \emph{l. t.} est viginti quinque. Nobis itaque patet quod superficies \emph{g. h.} addita sibi superficie \emph{l. n.} est equalis superficiei \emph{g. a.} que est viginti unum. Postquam ergo minuerimus ex superficie \emph{l. t.} superficiem \emph{g. h.} et superficiem \emph{n. l.} que est viginti unum, remanebit nobis superficies parva que est superficies \emph{n. k.} Et ipsa est superfluum quod est inter viginti unum et viginti \Pg{263}quinque. Et ipsa est quattuor, cujus radix est \emph{h. k.} Sic ipsa est equalis \emph{h. a.} et illud est duo. Sic \emph{h. e.} est medietas radicum que est quinque. Cum ergo minuerimus ex ea \emph{h. a.} que est duo remanebit tres qui est linea \emph{a. e.} que est radix census. Et census est novem. Et illud est quod demonstrare voluimus.

\Fig{\GFc{census}{quinque}}
\Un{18}Dictum est autem tres radices et quattuor dragme equantur censui. Ponam ergo censum superficiem qua\Pg{264}dratam ignotorum laterum scilicet equalium, et equalium angulorum que sit superficies \emph{a. d.} Tota igitur hec superficies congregat tres radices et quattuor quos tibi nominavi. Omnis autem quadrate superficiei unum latus in unum multiplicatum est radix ejus. Ex superficie igitur \emph{a. d.} secabo superficiem \emph{e. d.} et ponam unum latus ejus quod est \emph{e. g.} tres, qui est numerus radicum. Ipsum vero est equale \emph{z. d.} Nobis itaque patet quod superficies \emph{e. b.} est quattuor qui radicibus est additus. Dividam ergo latus \emph{e. g.} quod est tres radices in duo media super punctum \emph{h.} Deinde faciam ex eo superficiem quadratam que sit superficies \emph{e. t.} Et ipsa est quod fit ex multiplicatione medietatis radicum que est unum et semis in se, et est duo et quarta. Post hoc addam linee \emph{h. t.} quod fit equale \emph{a. e.} que sit linea \emph{t. l.} Fit ergo linea \emph{h. l.} equalis \emph{a. h.} et pervenit superficies quadrata que est superficies \emph{h. m.} Jam autem manifestum fuit nobis quod linea \emph{a. g.} est equalis \emph{e. z.} et \emph{a. h.} est equalis \emph{e. n.} Remanet ergo \emph{g. h.} equalis \emph{n. z.} Sic \emph{g. h.} est equalis \emph{k. t.} Ergo \emph{k. t.} est equalis \emph{n. z.} Sic \emph{m. n.} est equalis \emph{t. l.} Superficies igitur \emph{m. z.} fit equalis superficiei \emph{k. l.} Jam autem scivimus quod superficies \emph{a. z.} est quattuor qui est additus tribus radicibus. Fiunt ergo superficies \emph{a. n.} et superficies \emph{k. l.} simul equales superficiei \emph{a. z.} que est quattuor. Manifestum est igitur quod superficies \emph{h. m.} est medietas radicum que est unum et semis in se, quod est duo et quarta et quattuor additi qui sunt superficies \emph{a. n.} et superficies \emph{k. l.} Quod vero ex eo aggregatur est sex et quarta, cujus radix est duo et semis, que est latus \emph{h. a.} Jam autem remansit nobis ex latere qua\Pg{265}drati primi quod est superficies \emph{a. d.} que est totus census, medietas radicum que est unum et semis, et est linea \emph{g. h.} Cum addiderimus super lineam \emph{a. h.} que est radix superficiei \emph{h. m.} quod est duo et semis lineam \emph{h. g.} que est medietas radicum trium que est unum et semis, pervenit illud totum quattuor, quod est linea \emph{a. g.} Et ipsa est radix census qui est superficies \emph{a. d.} Et ipse est sedecim. Et illud est quod demonstrare voluimus.

\Fig{\GFd{census}{quinque}}
\Un{19}Inveni autem omne quod fit ex computatione in algebra et almuchabala impossibile esse quin perveniat ad unum sex capitulorum que retuli tibi in principio hujus libri.

\ChHead{H20}{Capitulum multiplicationis}{Capitulum multiplicationis}{Multiplicatio}
\Un{20}Nunc quidem referam tibi qualiter res multiplicentur que sunt radices alie in alias cum fuerint singulares, et cum numerus fuerit cum eis, aut fuerit exceptus ex eis numerus, aut ipse fuerint excepte ex numero, et qualiter alie aliis aggregentur, et qualiter alie ex aliis minuantur. Scias itaque impossibile esse quin unus omnium duorum numerorum quorum unus in alterum multiplicatur, duplicetur secundum quantitatem unitatum que est in altero. Si ergo fuerit articulus, et cum eo fuerint unitates, aut fuerint unitates excepte ex eo, impossibile erit quin ejus multiplicatio quattuor fiat. Videlicet articuli in articulum et unitatum in unitates, et unitatum in articulum, et articuli in unitates. Quod si omnes unitates que sunt cum articulo fuerint addite aut diminute omnes, tunc quarta multiplicatio erit addita. \Pg{266}Sin autem une earum fuerint addite et alie diminute, tunc quarta multiplicatio minuetur.

\Un{21}Quod est sicut decem et unum in decem et duo. Ex multiplicatione ergo decem in decem fiunt centum. Et ex multiplicatione unius in decem fiunt decem addita. Et ex multiplicatione duorum in decem fiunt viginti addita. Et ex multiplicatione duorum in unum fiunt duo addita. Totum ergo illud est centum et triginta duo.

\Un{22}Et cum fuerint decem uno diminuto in decem uno diminuto multiplicabis decem in decem et fient centum, et unum diminutum in decem et fient decem diminuta. Et unum diminutum iterum in decem, et fient decem diminuta. Unum quoque diminutum multiplicabis in unum diminutum, et fiet unum additum. Erit ergo totum illud octoginta unum.

\Un{23}Quod si fuerint decem et duo in decem uno diminuto, multiplicabis decem in decem et fient centum, et unum diminutum in decem et erunt decem diminuta. Et duo addita in decem et erunt viginti addita, quod erit centum et decem. Et duo addita in unum diminutum, et erunt duo diminuta. Totum ergo illud erit centum et octo.

\Un{24}Hoc autem non ostendi tibi, nisi ut per ipsum perducaris ad multiplicationem rerum aliarum scilicet in alias, quin cum eis fuerit numerus aut cum ipse excipiuntur ex numero, aut cum numerus excipitur ex eis.

\Un{25}Cumque tibi dictum fuerit, decem dragme re diminuta, est enim rei significatio radix multiplicate in decem, multiplicabis decem in decem et fient centum, et rem diminutam in decem, et erunt decem res diminute, dico ergo quod sunt centum, decem rebus diminutis.

\Un{26}Si autem \Pg{267}dixerit aliquis, decem et res in decem, multiplica decem in decem et erunt centum, et rem additam in decem, et erunt decem res addite. Erit ergo totum centum et decem res.

\Un{27}Quod si dixerit, decem et res in decem et rem: dic decem in decem faciunt centum. Et res addita in decem facit decem res additas, et res addita in rem additam, facit censum additum. Erit ergo totum centum et viginti res et census additus.

\Un{28}Quod si quis dixerit decem re diminuta in decem re diminuta, dices decem in decem fiunt centum. Et res diminuta in rem diminutam fit census additus. Est ergo illud centum et census additus diminutis viginti rebus.

\Un{29}Et similiter si dixerit dragma minus sexta in dragmam minus sexta, erit illud quinque sexte multiplicate in se, quod est viginti quinque partes triginta sex partium unius dragme. Regula vero ejus est ut multiplices dragmam in dragmam, et erit dragma, et sextam dragme diminutam in dragmam, et erit sexta dragme diminuta: et sextam diminutam in dragmam, res erit sexta diminuta. Fit ergo illud tertia dragme diminuta, et sextam diminutam in sextam diminutam, et erit sexta sexte addita. Totum ergo illud erit due tertie et sexta sexte.

\Un{30}Si vero aliquis dixerit, decem, re diminuta, in decem et rem: dices decem in decem centum fiunt, et res diminuta in decem fit decem res diminute, et res in decem fit decem res addite. Et res diminuta in rem fit census diminutus. Est ergo illud centum dragme, censu diminuto.

\Un{31}Si autem dixerit, decem re diminuta in rem, dices decem in rem, fiunt decem res. Et res diminuta in rem, fit census diminutus. Sunt ergo decem res, censu diminuto.

\Un{32}Et si \Pg{268}dixerit decem et res in rem decem diminutis, dices. Res in decem fit decem res, et res in rem fit census, et decem diminuta in decem, fiunt centum dragme diminute. Dico igitur quod est census centum diminutis, postquam cum eo oppositum fuerit. Quod ideo est quia projiciemus decem res diminutas cum decem rebus additis, et remanebit census centum dragmis diminutis.

\Un{33}Si autem dixerit quis, decem dragme et medietas rei in medietatem dragme quinque rebus diminutis, dices: medietas dragme in decem dragmas facit dragmas quinque: et medietas dragme in medietatem rei facit quartam rei addite, et quinque res diminute in decem dragmas, fiunt quinquaginta res diminute. Et quinque res diminute in medietatem rei fiunt duo census et semis diminuti. Est ergo illud quinque dragme diminutis duobus censibus et semis, et diminutis quadraginta novem radicibus et tribus quartis radicis.

\Un{34}Quod si aliquis dixerit, tibi decem et res in rem diminutis decem et est quasi dicat: res et decem in rem decem diminutis, dic ergo res in rem facit censum, et decem in rem fiunt decem res addite, et decem diminuta in rem fiunt decem res diminute pretermittantur itaque, addita cum diminutis, et remanebit census. Et decem diminuta in decem fiunt centum diminuta ex censu. Totum ergo illud est census diminutis centum dragmis.

\Un{35}Et omne quod est ex multiplicatione additi et diminuti, sunt res diminute in additam rem, in postrema multiplicatione semper minuitur.

\ChHead{H36}{Capitulum aggregationis et diminutionis}{Capitulum aggregationis et diminutionis}{Aggregatio et diminutio}
\Un{36}\Pg{269}Radix ducentorum diminutis decem adjuncta ad viginti diminuta radice ducentorum est decem equaliter. Et radix ducentorum exceptis decem diminuta ex viginti excepta radice ducentorum, est triginta diminutis duobus radicibus ducentorum. Et due radices ducentorum sunt radix octingintorum: sic centum et census diminutis viginti radicibus, ad quem adjuncta sunt quinquaginta et decem radices diminutis duobus censibus, sunt centum et quinquaginta diminutis censu et decem radicibus. Ego vero illius causam in forma ostendam, si Deus voluerit.

\Un{37}Scias itaque quod cum quamlibet census radicem notam sive surdam duplicare volueris, cujus duplicationis significatio est ut multiplices eam in duo, oportet ut multiplices duo in duo, et deinde quod inde pervenerit, in censum. Radix igitur ejus quod aggregatur est duplum radicis illius census. Et cum volueris triplum ejus, multiplicabis tres in tres, et postea quod inde pervenerit in censum. Erit ergo radix ejus quod aggregatur triplum radicis census primi. Et similiter quod additur ex duplicationibus, aut minuitur erit secundum hoc exemplum.

\Un{38}Scias ergo ipsum quod si radicis census medietatem accipere volueris, oportet ut multiplices medietatem in medietatem, deinde quod pervenerit in censum. Erit ergo radix ejus quod aggregatur medietas radicis census. Et similiter si volueris tertiam aut quartam ejus aut minus aut plus, usquequo possibile est consequi, secundum diminutionem et duplicatio\Pg{270}nem, verbi gratia: si enim volueris ut duplices radicem novem, multiplica duo in duo, postea in novem, et aggrega triginta sex, cujus radix est sex, qui est duplum radicis novem. Quod si ipsam volueris triplicare, multiplica tres in tres, postea in novem, et erunt octoginta unum, cujus radix est novem, qui est radix novem triplicata. Sin autem radicis novem medietatem accipere volueris, multiplicabis medietatem in medietatem et perveniet quarta, quam postea multiplicabis in novem, et erunt duo et quarta, cujus radix est unus et semis, qui est medietas radicis novem. Et similiter quod additur aut minuitur ex noto et surdo erit, et hic est ejus modus.

\Un{39}Quod si volueris dividere radicem novem per radicem quattuor, divides novem per quattuor, et ⟨erunt⟩ duo et quarta, cujus radix est id quod pervenit uni. Quod est unus et semis. Quod si radicem quattuor per radicem novem volueris dividere, divide quattuor per novem et erunt quattuor none, cujus radix est id quod pervenit uni, que est due tertie unius. Sin vero duas radices novem per radicem quattuor dividere volueris, et absque hoc aliorum censuum, dupla ergo radicem novem secundum quod te feci noscere in operatione multiplicium, et quod aggregatur deinde per quattuor aut per quod volueris. Et quod ex censibus fuerit minus aut majus, secundum hoc exemplum operaberis per ipsum, si Deus voluerit.

\Un{40}Quod si radicem novem in radicem quattuor multiplicare volueris, multiplica novem in quattuor, et erunt triginta sex. Accipe igitur radicem ejus que est sex, ipse namque est radix novem in radicem quattuor. Et similiter si velles multiplicare \Pg{271}radicem quinque in radicem decem, multiplica quinque in decem, et acciperes radicem ejus, et quod inde aggregaretur esset radix quinque in radicem decem. Quod si volueris multiplicare radicem tertie in radicem medietatis, multiplica tertiam in medietatem, et erit sexta. Radix ergo sexte est radix tertie in medietatem.

\Un{41}Sin autem duas radices novem in tres radices quattuor multiplicare volueris, perducas duas radices novem secundum quod tibi retuli, donec scias cujus census sit. Et similiter facias de tribus radicibus quattuor, donec scias cujus census sit. Deinde multiplica unum duorum censuum in alterum et accipe radicem ejus quod aggregatur. Ipsa namque est due radices novem in tres radices quattuor. Et similiter de eo quod ex radicibus additur aut minuitur secundum hoc exemplum facias.

\Un{42}Cause autem radicis ducentorum diminutis decem, adjuncte ad viginti diminuta radice ducentorum, forma est linea \emph{a. b.} Ipsa namque est radix ducentorum. Ab \emph{a.} ergo ad punctum \emph{g.} est decem, et residuum radicis ducentorum est residuum linee \emph{a. b.} quod est linea \emph{g. b.} Deinde protrahas a puncto \emph{b.} ad punctum \emph{d.} lineam que sit linea vigenti. Ipsa namque est dupla linee \emph{a. g.} que est decem. A puncto \emph{b.} usque ad punctum \emph{e.} quod sit equale linee \emph{a. b.} que est radix ducentorum. Et residuum de vigenti sit a puncto \emph{e.} usque ad punctum \emph{d.} Et quia volumus aggregare quod remanet ex radice ducentorum post projectionem decem, quod est linea \emph{g. b.} ad lineam \emph{e. d.} que est vigenti diminuta radice ducentorum, et jam fuit nobis manifestum quod linea \emph{a. b.} que est radix ducentorum est equalis \Pg{272}linee \emph{b. e.}; et quod linea \emph{a. g.} que est decem est equalis linee \emph{b. z.} et residuum linee \emph{a. b.} que est linea \emph{g. b.} est equale residuo linee \emph{b. e.} quod est \emph{z. e.} et addidimus super lineam \emph{e. d.} lineam \emph{z. e.} ergo manifestum est nobis quod jam minuitur ex linea \emph{b. d.} que est viginti, equale linee \emph{g. a.} qui est decem que est linea \emph{b. z.} et remanet nobis linea \emph{z. d.} que est decem. Et illud est quod demonstrare voluimus.

\Fig{\GFe{census}{quinque}}
\Un{43}Causa vero radicis ducentorum exceptis decem diminute ex viginti excepta radice ducentorum, est alia cujus forma est linea \emph{a. b.} que est radix ducentorum. Sic ab \emph{a.} usque ad punctum \emph{g.} sit decem, qui est notus. Protraham autem a puncto b lineam usque ad punctum \emph{d.} quam ponam viginti, et ponam ut quod est a \emph{b.} usque ad punctum \emph{e.} sit equale radici ducentorum, que est equalis linee \emph{a. b.} Nobis vero jam fuit manifestum quod linea \emph{g. b.} est id quod remanet ex radice ducentorum post projectionem decem, \Pg{273}et linea \emph{e. d.} est id quod remanet ex viginti post rejectionem radicis ducentorum. Volumus itaque ut linea \emph{g. b.} minuatur ex linea \emph{e. d.} protraham ergo a puncto \emph{b.} lineam ad punctum \emph{z.} que sit equalis linee \emph{a. g.} que est decem, fit ergo linea \emph{z. d.} equalis linee \emph{z. b.} et linee \emph{b. d.} Sic jam fuit nobis manifestum totum illud fore triginta. Secabo itaque ex linea \emph{e. d.} quod sit equale linee \emph{g. b.} quod est linea \emph{h. e.} Patet igitur nobis quod linea \emph{h. d.} est id quod remanet ex tota linea \emph{z. d.} que est triginta. Ostensum vero est quod linea \emph{b. e.} est radix ducentorum et linea \emph{z. b.} et \emph{b. g.} est radix ducentorum. Et quia linea \emph{e. h.} est equalis linee \emph{g. b.} ergo manifestum est quod illud quod minuitur ex linea \emph{z. d.} quod est triginta et due radices ducentorum. Et due radices ducentorum sunt radix octingintorum, Et illud est quod demonstrare voluimus.

\Fig{\GFf{census}{quinque}}
\Un{44}Centum ergo atque census exceptis viginti radicibus, quibus conjunguntur quinquaginta et decem radices exceptis duobus censibus non convenienti subjicitur forma, tribus generibus divisis, scilicet censibus radicibus et numero, neque cum eis quod eis equetur ut formentur. Nos tamen fecimus eis formam suam non \Pg{274}sensibilem. Eorum vero necessitas verbis manifesta est, quod est quod jam scivimus quod apud te sunt centum et census exceptis viginti radicibus. Postquam ergo addidisti eis quinquaginta et decem radices facta sunt centum et quinquaginta et census exceptis decem radicibus; hac namque decem radices addite restaurant viginti radicum diminutarum decem radices. Remanent ergo centum et quinquaginta et census, exceptis decem radicibus. Sic cum centum fuit jam census. Postquam ergo minueris duos census exceptos de quinquaginta, preteribit census cum censu, et remanebit tibi census ⟨diminutus⟩, fiet ergo centum et quinquaginta excepto censu, et excepto decem radicibus. Et illud est quod demonstrare voluimus.

\ChHead{H45}{Capitulum questionum}{Capitulum questionum}{Questiones}
\Un{45}Jam processerunt antea capitula numerationis et eorum modos sex questiones quas posui exempla sex capitulis precedentibus in principio hujus libri de quibus tibi dixi, quoniam impossibile est quin computatio algebre et almuchabale eveniat tibi ad aliquod capitulum eorum. Postea secutus sum illud ex questionibus cum eo quod intellectui propinquius fuit, per quod difficultas alleviabitur, et significatio facilior fiet si Deus voluerit.

\Un{46}Questio earum prima est: sicut si diceres, divide decem in duas partes, et multiplica unam duarum partium in alteram, deinde multiplica unam earum in se et sit multiplicatio ejus in se equalis, multiplicationi uni duarum sectionum in alteram quattuor. \Pg{275}Ejus vero regula est ut ponas unam duarum sectionum rem, et alteram sectionem ponas decem excepta re. Multiplica igitur rem in decem excepta re, et erunt decem res excepto censu. Deinde multiplicabis totum in quattuor quem dixisti. Erit ergo quod perveniet quadruplum multiplicationis unius duarum sectionum in alteram, erunt itaque quadraginta res, exceptis quattuor censibus. Postea multiplica rem in rem que est una duarum sectionum in se, et erit census qui est equalis quadraginta rebus exceptis quattuor censibus; deinde restaurabis quadraginta per quattuor census. Post hoc addes census censui, et erit quod quadraginta res erunt equales quinque censibus. Ergo unus census erit octo radices qui est sexaginta quattuor. Radix ergo sexaginta quattuor est una duarum sectionum multiplicata in se, et residuum ex decem est duo, qui est sectio altera. Jam ergo produxi hanc questionem ad unum sex capitulorum, quod est quod census equatur radicibus.

\Un{47}Questio secunda: divide decem in duas partes et multiplica decem in se, et sit quod aggregatur ex multiplicatione decem in se equale uni duarum sectionum multiplicate in se bis, et septem nonis vicis unius. Computationis vero hec regula est ut ponas unam duarum sectionum rem. Multiplica ergo eam in se, et fiet census, deinde in duo et septem nonas. Erunt ergo duo census et septem none census unius, deinde multiplica decem in se, et erunt centum. Est ergo ut centum sit equale duobus censibus, et septem nonis census unius. Reduc ergo totum illud ad censum unicum, qui est novem partes viginti quinque, quod est \Pg{276}quinta et quattuor quintas quinte unius. Accipe ergo quintam centum et quattuor quintas quinte ipsius, que sunt triginta sex. Et ipsa equantur censui, cujus radix est sex, qui est una duarum sectionum. Jam ergo produximus hanc questionem ad unum sex capitulorum. Quod est quod census equatur numero.

\Un{48}Questio tertia: divide decem in duas sectiones et divide unam duarum partium per alteram et pervenient quattuor. Cujus regula est ut ponas unam duarum sectionum rem, et alteram decem excepta re. Deinde dividas decem excepta re per rem ut perveniant quattuor. Jam autem scivisti quod cum multiplicaveris quod pervenit ex divisione in idem per quod divisum fuit, redibit census tuus quem divisisti. Sic perveniens ex divisione in hac questione, fuit quattuor, et id per quod divisum fuit, fuit res. Multiplica igitur quattuor in rem, et erunt quattuor res. Ergo quattuor res equantur censui quem divisisti, qui est decem excepta re. Restaura itaque decem per rem, et adde ipsam quattuor. Erit ergo quod decem equatur quinque rebus. Ergo res est duo. Jam ergo produxi hanc questionem ad unum sex capitulorum, quod est quod radices equantur numero.

\Un{49}Questio quarta: multiplica tertiam census et dragmam in quartam ejus et dragmam, et sit quod pervenit viginti. Cujus regula est ut tu multiplices tertiam in quartam, et erit quod perveniet medietas sexte census et dragmam in dragmam, et erit dragma addita, et tertiam rei in dragmam, et erit tertia radicis, et quartam rei in dragmam, et erit quarta radicis. Erit ergo illud medietas sexte census et tertia rei, et quarta \Pg{277}rei, et dragma que equatur viginti dragmis. Projice ergo dragmam unam ex viginti dragmis et remanebunt decem et novem dragme, que equantur medietati sexte census et tertie et quarte radicis. Reintegra ergo censum tuum. Ejus vero reintegratio est ut multiplices totum quod habes in duodecim, et pervenient tibi census et septem radices, que erunt equales ducentis et viginti octo. Media ergo radices et multiplica eas in se, que erunt duodecim et quarta et adde eas ducentis et viginti octo. Erit ergo illud ducenta et quadraginta et quarta. Deinde accipe radicem ejus que est quindecim et semis, ex qua minue medietatem radicum que est tres et semis. Remanet ergo duodecim qui est census. Jam ergo produximus hanc questionem ad unum sex capitulorum, quod est quod census et radices equantur numero.

\Un{50}Questio quinta: divide decem in duas partes, et multiplica unamquamque earum in se et aggrega eas, et perveniat in quinquaginta octo. Cujus regula est ut multiplices decem excepta re in se, et pervenient centum et census exceptis viginti rebus. Deinde multiplica rem in se et erit census. Postea aggrega ea et erunt centum nota et duo census exceptis viginti rebus, que equantur quinquaginta octo. Restaura ergo centum et duos census per res que fuerunt diminute, et adde eas quinquaginta octo, et dices centum et duo census equantur quinquaginta octo et viginti rebus. Reduc ergo ea ad censum unum, dices ergo quinquaginta et census equantur viginti novem et decem rebus. Oppone ergo per ea. Quod est ut tu projicias ex quinquaginta viginti novem. Remanet ergo viginti \Pg{278}unum et census, que equantur decem rebus. Media ergo radices, et pervenient quinque, eas igitur in se multiplica, et erunt viginti quinque, projice itaque ex eis viginti unum, et remanebunt quattuor. Cujus radicem accipias que est duo. Minue ergo ipsam ex quinque rebus que sunt medietas radicum et remanet tres, qui est una duarum sectionum. Jam ergo produximus hanc questionem ad unum sex capitulorum, quod est census et numerus equantur radicibus.

\Un{51}Questio sexta: tertia census multiplicetur in quartam ejus et perveniat inde census, et sit augmentum ejus viginti quattuor. Cujus regula est quam tu nosti quod cum tu multiplicas tertiam rei in quartam rei pervenit medietas sexte census que est equalis rei et viginti quattuor dragmis. Multiplica ergo medietatem sexte census in duodecim ut census reintegretur et fiat census perfectus. Et multiplica et rem et viginti quattuor in duodecim et pervenient tibi ducenta et octoginta octo, et duodecim radices que sunt equales censui. Media ergo radices, et multiplica eas in se, quas adde ducentis et octoginta octo, et erunt omnia trecenta et viginti quattuor. Deinde accipe radicem ejus que est decem et octo, cui adde medietatem radicum, et fiet census viginti quattuor. Jam igitur produximus hanc questionem ad unum sex capitulorum, quod est numerus et radices equantur censui.

\Un{52}Quod si aliquis interrogans quesiverit et dixerit: divisi decem in duas partes, deinde multiplicavi unam earum in alteram et pervenerunt viginti unum. Tu ergo jam scivisti quod una duarum sectionum decem est res. Ipsam igitur in decem, re excepta, \Pg{279}multiplica, et dicas: decem excepta re in rem sunt decem res, censu diminuto, que equantur viginti uno. Restaura igitur decem res per censum, et adde censum viginti uni, et dic: decem res equantur viginti uni et censui. Radices ergo mediabis; et erunt quinque, quos in se multiplicabis, et perveniet viginti quinque. Ex eo itaque projice viginti unum, et remanet quattuor. Cujus accipe radicem que est duo, et minue eam ex medietate rerum. Remanet tres qui est una duarum partium.

\Un{53}Quod si dixerit: divisi decem in duas partes et multiplicavi unamquamque earum in se, et minui minorem ex majore, et remanserunt quadraginta erit ejus regula ut multiplices decem excepta re in se, et pervenient centum et census, viginti rebus diminutis. Et multiplica rem in rem, et erit census. Ipsum ergo minue ex centum et censu exceptis vigenti rebus, ⟨et remanent centum exceptis viginti rebus⟩ que equantur quadraginta. Restaura ergo centum per viginti, et adde ipsum quadraginta. Habebis ergo quadraginta et viginti res que erunt equales centum. Oppone ergo per eas, projice quadraginta ex centum, remanent sexaginta que equantur viginti rebus. Ergo res equatur tribus, qui est una duarum partium.

\Un{54}Si autem dixerit: divisi decem in duas partes, et multiplicavi unamquamque partem in se, et aggregavi eas, et insuper addidi eis superfluum quod fuit inter utrasque sectiones antequam in se multiplicarentur, et pervenit illud totum quinquaginta quattuor. Regula itaque ejus est ut multiplices decem excepta re in se, et erit quod perveniet centum et census exceptis viginti \Pg{280}rebus. Ex decem vero remansit res. Multiplica ergo ipsam in se, et erit quod perveniet census, deinde aggrega ea, et erit illud quod perveniet centum et duo census exceptis viginti rebus. Adde igitur superfluum quod fuit inter eas aggregato, quod est decem exceptis duabus rebus. Totum ergo illud est centum et decem et duo census exceptis duabus rebus, et exceptis viginti rebus que equantur quinquaginta quattuor dragmis. Cum ergo restaurabis, dices: centum et decem dragme et duo census equantur quinquaginta quattuor et viginti duabus rebus. Reduc ergo ad censum unum. Et dic: census et quinquaginta quinque equantur viginti septem dragmis et undecim rebus. Projice ergo viginti septem et remanebunt census et viginti octo qui equantur undecim rebus. Media igitur res et erunt quinque et semis. Et multiplica eas in se, et erunt triginta et quarta. Ex eis igitur minue viginti octo, et residui radicem sume, quod est duo et quarta. Est ergo unum et semis. Et minue eam ex medietate radicum, et remanebunt quattuor, qui est una duarum partium.

\Un{55}Quod si dixerit: divisi decem in duas partes et divisi hanc per illam, et illam per istam, et pervenerunt due dragme et sexta, hujus autem regula est, quam cum tu multiplicabis unamquamque partem in se, et postea aggregabis eas erit sicut cum una duarum partium multiplicatur in alteram, et deinde quod pervenit, multiplicatur in id, quod aggregatur ex divisione, quod est duo et sexta. Multiplica igitur decem excepta re in se et erunt centum et census, exceptis viginti rebus. et multiplica rem in rem et erit census. \Pg{281}Aggrega ergo illud, et habebis centum et duo census exceptis viginti rebus, que equantur rei multiplicate in decem minus re, que est decem res excepto censu multiplicato in id quod pervenit ex duabus divisionibus que est duo et sexta. Erit ergo illud viginti et una res, et due tertie radicis, exceptis duobus censibus et sexta que equantur centum et duobus censibus, exceptis viginti rebus. Restaura ergo illud et adde duos census et sextam centum et duobus censibus, exceptis viginti rebus. Et adde viginti res diminutas ex centum, viginti uni, et duabus tertiis radicis. Habebis ergo centum et quattuor census et sextam census qui equantur quadraginta uni rei et duabus tertiis rei. Reduc ergo illud ad censum unum. Tu autem jam scivisti quod unus census quattuor censuum et sexte est ⟨quinta et⟩ quinta quinte. Totius igitur quod habes accipe quintam et quintam quinte, et habebis censum et viginti quattuor dragmas que equantur decem radicibus. Media ergo radices et multiplica eas in se, et erunt viginti quinque ex quibus minue viginti quattuor qui sunt cum censu, et remanebunt unum. Cujus assume radicem que est unus. Ipsam ergo minue ex medietate radicum que est quinque, et remanet quattuor, qui est una duarum sectionum. Et pervenit ex hoc ut cum illud quod pervenit ex divisione quarumlibet duarum rerum, quarum una per alteram dividitur, multiplicatur inde quod pervenit ex divisione alterius per primum, erit semper quod perveniet unum.

\Un{56}Sin vero dixerit: divisi decem in duas partes et multiplicavi unam duarum partium in quinque et \Pg{282}divisi quod aggregatum fuit per alteram, deinde projexi medietatem ejus quod pervenit, et addidi ipsam multiplicato in quinque, et fuit quod aggregatum est quinquaginta dragme. Erit hec regula ut ex decem accipias rem, et multiplices eam in quinque. Erunt ergo quinque res divise per secundam que est decem excepta re, accepta ejus medietate. Cum ergo acceperis medietatem quinque rerum que est duo et semis, erit illud quod vis dividere per decem excepta re. He ergo due res et semis divise per decem, excepta re, equantur quinquaginta exceptis quinque rebus, quoniam dixit adde ipsam uni duarum sectionum multiplicate in quinque. Est ergo totum illud quinquaginta. Jam autem scivisti quod cum multiplicas quod pervenit tibi ex divisione in id per quod dividitur redit census tuus. Tuus autem census est due res et semis. Multiplica ergo decem, excepta re, in quinquaginta exceptis quinque rebus, erit itaque quod perveniet quingenti et quinque census exceptis centum rebus, que equantur duabus rebus et semis. Reduc ergo illud ad censum unum. Erit ergo quod centum dragme et census exceptis viginti rebus equantur medietati rei. Restaura ergo centum et adde viginti res medietati rei, habebis ergo centum dragmas et censum que equantur viginti rebus et medietati rei. Ergo media radices et multiplica eas in se, et minue ex eis centum, et accipe residui radicem, et minue eam ex medietate radicum que est decem et quarta. Et remanebit octo que est una duarum sectionum.

\Un{57}Quod si aliquis dixerit tibi: divisi decem in duas \Pg{283}partes et multiplicavi unam duarum partium in se, et fuit quod pervenit equale alteri parti octuagies et semel, erit hec regula ut dicas: decem excepta re in se fiunt centum et census exceptis viginti rebus, que equantur octoginta uni rei. Restaura ergo centum, et adde viginti radices octoginta uni. Erit ergo quod centum et census erunt equales centum radicibus et uni radici. Media ergo radices et erunt quinquaginta et semis. Multiplica eas in se et erunt bis mille et quingente et quinquaginta et quarta. Ex eis itaque minue centum et remanebunt bis mille et quadringente et quinquaginta et quarta. Accipe igitur ejus radicem que est quadraginta novem et semis et minue eam ex medietate radicum que est quinquaginta et semis, et remanebit unus qui est una duarum sectionum.

\Un{58}Et si aliquis dixerit: duo census sunt inter quos sunt due dragme, quorum minorem per majorem divisi, et pervenit ex divisione medietas, dic ergo res. Et due dragme in medietatem que est id quod pervenit ex divisione, est medietas rei et dragme, que sunt equales rei. Projice ergo medietatem rei cum medietate et remanet dragma que est equalis medietati rei. Dupla ergo et dic ergo quod res est due dragme, et altera est quattuor.

\Un{59}Quod si dixerit tibi: divisi decem in duas partes, deinde multiplicavi unam earum in alteram et post divisi quod aggregatum fuit ex multiplicatione per superfluum quod fuit inter duas sectiones antequam una in alteram multiplicaretur, et pervenerunt quinque et quarta. Erit ejus regula ut accipias ex decem \Pg{284}rem, et remanebunt decem, excepta re. Unum igitur multiplica in alterum et erunt decem radices excepto censu. Et hoc est quod pervenit ex multiplicatione unius eorum in alterum, deinde divide illud per superfluum, quod est inter ea, quod est decem exceptis duabus rebus. Pervenit ergo quinque et quarta. Cum ergo multiplicaveris quinque, et quartam in decem, exceptis duabus rebus, perveniet inde census multiplicatus qui est decem res excepto censu. Multiplica ergo quinque et quartam in decem exceptis duabus rebus, et erit quod perveniet quinquaginta due dragme et semis exceptis decem radicibus et semis, que equantur decem radicibus, excepto censu. Restaura ergo quinquaginta duo et semis per decem radices et semis, et adde eas decem radicibus excepto censu, deinde restaura eas per censum et adde censum quinquaginta duobus et semis, et habebis viginti radices et semis que equantur quinquaginta duabus dragmis et semis et censui. Operaberis ergo per eas secundum quod posuimus in principio libri, si Deus voluerit.

\Un{60}Si quis vero tibi dixerit, est census cujus quattuor radices multiplicate in quinque radices ipsius, reddunt duplum census, et augent super hoc triginta sex dragmas; hec regula est, quoniam cum tu multiplicas quattuor radices ⟨in quinque radices⟩, fiunt viginti census qui equantur duobus censibus et triginta sex dragmis. Projice ergo ex viginti censibus duos census cum duobus censibus, ergo remanent decem et octo census qui equantur triginta sex. Divide igitur triginta sex per decem et octo, et perveniet duo qui est census.

\Un{61}Quod si dixerit: est census cujus tertia et tres \Pg{285}dragme si auferantur, et postea multiplicetur, quod remanet in se, redibit census; erit ejus regula quoniam cum tu projeceris tertiam et tres dragmas, remanebunt ejus due tertie exceptis tribus dragmis, que est radix. Multiplica igitur duas tertias rei (id est census ) exceptis tribus dragmis in se, due ergo tertie multiplicate in duas tertias fiunt quattuor none census. Et tres dragme diminute in duas tertias rei due radices sunt. Et tres diminute in duas tertias faciunt duas radices, et tres in tres fiunt novem dragme. Sunt ergo quattuor none census et novem dragme exceptis quattuor radicibus que equantur radici. Adde ergo quattuor radices radici et erunt quinque radices que erunt equales quattuor nonis census et novem dragmis. Cum ergo vis ut multiplices quattuor nonas donec reintegres censum tuum, multiplica igitur omne quattuor in duo et quartam et multiplica novem in duo et quartam, et erunt viginti dragme et quarta. Et multiplica quinque radices in duo et quartam et erunt undecim res et quarta. Fac ergo per ea sicut est illud quod retuli tibi de mediatione radicum, si Deus voluerit.

\Un{62}Et si dixerit: dragma et semis fuit divisa per hominem et partem hominis, et evenit homini duplum ejus quod accedit parti; erit ejus regula ut dicas: homo et pars est unum et res. Est ergo quasi dicat dragma et semis dividitur per dragmam et rem, et perveniunt dragme due res. Multiplica ergo duas res in dragmam et rem, et pervenient duo census et due res que equantur dragme et semis. Reduc ea ad censum unum. Quod est ut accipias ex unaquaque re \Pg{286}ipsius medietatem, et dicas: census et res equantur tribus quartis dragme. Oppone ergo per ea secundum quod ostendi tibi.

\Un{63}Quod si dixerit tibi: divisi dragmam per homines, et pervenit eis res, deinde addidi eis hominem, et postea divisi dragmam per eos, et pervenit eis minus quam ex divisione prima secundum quantitatem sexte dragme unius. Erit ejus consideratio, ut multiplices homines primos in diminutum quod est inter eos, deinde multiplices quod aggregatur per illud quod est inter homines primos et postremos, perveniet ergo census tuus. Multiplica igitur numerum primorum hominum qui est res in sextam que est inter eos, et erit sexta radicis. Deinde multiplica illud in numerum hominum posteriorum qui est res et unum. Erit ergo quod sexta census et sexta radicis divisa per dragmam equatur dragme. Ergo reintegra illud, multiplica ipsum in sex, et erit quod habebis census et radix, et multiplica dragmam in sex, et erunt sex dragme. Census ergo et radix equantur sex dragmis. Media ergo radices, et multiplica eas in se, et adde eas super sex, et accipe radicem ejus quod aggregatur et minue ex ea medietatem radicis. Quod ergo remanet est numerus hominum primorum, qui sunt duo homines.

\ChHead{H64}{Capitulum conventionum negociatorum}{Capitulum conventionum negociatorum}{Conventiones negociatorum}
\Un{64}Scias quod conventiones negotiationis hominum, que sunt de emptione et venditione et cambitione et conductione et ceteris rebus, sunt secundum duos \Pg{287}modos, cum quattuor numeris quibus interrogator loquitur. Qui sunt pretium et appretiatum secundum positionem, et pretium et appretiatum secundum querentem. Numerus vero qui est appretiatum secundum positionem, opponitur numero qui est pretium secundum querentem. Et numerus qui est pretium secundum positionem opponitur numero qui est appretiatum, secundum querentem. Horum vero quattuor numerorum tres semper manifesti et noti, et unus est ignotus, qui est ille qui verbo loquentis notatur per quantum, et de quo interrogator querit. Regula ergo hec est ut consideres tres numeros manifestos. Impossibile est enim quin duo eorum sint quorum unusquisque suo compari est oppositus. Multiplica ergo unumquemque duorum numerorum apparentium oppositorum in alterum et quod perveniet divide per alterum numerum, cui numerus ignotus opponitur. Quod ergo perveniet est numerus ignotus pro quo querens interrogat, qui etiam est oppositus numero per quem dividitur.

\Un{65}Cujus exemplum secundum primum modum eorum, est ut querens interroget et dicat: decem cafficii sunt pro sex dragmis: quot ergo perveniet tibi pro quattuor dragmis? Sermo itaque ejus qui est decem cafficii, est numerus appretiati secundum positionem, et ejus sermo qui est sex dragme, est numerus ejus quod est pretium secundum positionem. Et ipsius sermo quo dicitur quantum te contigit, est numerus ignotus appretiati secundum querentem. Et ipsius sermo qui est per quattuor dragmas est numerus qui est pretium secundum querentem. Numerus ergo appretiati qui \Pg{288}⟨est decem secundum positionem opponitur numero pretii⟩ secundum querentem, quod est quattuor dragme. Multiplica ergo decem in quattuor qui sunt oppositi et manifesti, et erunt quadraginta; ipsum itaque per alium numerum manifestum divide, qui est pretium secundum positionem, quod est sex dragme. Erit ergo sex et due tertie qui est numerus ignotus, qui est sermo dicentis quantum. Ipse namque est appretiatum secundum querentem, et opponitur sex qui est pretium secundum positionem.

\Un{66}Modus autem secundus est sermo dicentis: decem sunt pro octo; quantum est pretium quattuor? aut forsitan dic, quattuor eorum quanti pretii sunt. Decem ergo est numerus appretiati secundum positionem. Et ipse opponitur numero qui est pretii ignoti, qui notatur per verbum illius quantum, et octo est numerus qui est pretium secundum positionem. Ipse namque opponitur numero manifesto qui est appretiati qui est quattuor. Multiplica ergo duorum numerorum manifestorum et oppositorum unum in alterum, sic quattuor in octo, et erunt triginta duo. Et divide quod perveniet per alium numerum manifestum, qui est appretiati et est decem. Erit ergo quod perveniet tres et quinta, qui est numerus qui est pretium. Et ipse est oppositus decem per quem divisus fuit, et similiter erunt omnes conventiones negotiationis et earum regule.

\Un{67}Quod si aliquis querens interrogaverit et dixerit quemdam operarium conduxi in mense pro decem dragmis, qui sex diebus operatus est. Quantum ergo contigit eum? Tu autem jam scivisti quod sex dies \Pg{289}sunt quinta mensis, et quod illud quod ipsum contingit ex dragmis est secundum quantitatem ejus quod operatus est ex mense. Ejus vero regula est, quod mensis est triginta dies quod est appretiatum secundum positionem, et sermo ejus qui est decem est pretium secundum positionem. Ejus vero sermo qui est sex dies, est appretiatum secundum querentem, Et sermo ejus quantum contigit, est pretium secundum querentem. Multiplica ergo pretium secundum positionem, quod est decem, in appretiatum secundum querentem, quod est ei oppositum et est sex, et pervenient sexaginta. Ipsum ergo divide per triginta, qui est numerus qui est appretiatum secundum positionem. Erit ergo illud ⟨due⟩ dragme, quod est pretium secundum querentem. Et similiter sunt omnia quibus homines inter se conveniunt in negotiatione, secundum cambium et mensurationem et ponderationem.

\ShHead{H68}{Liber hic finitur. In alio tamen repperi hec interposita suprascriptis.}{Liber hic finitur. In alio tamen repperi hec interposita suprascriptis.}{Ex alio exemplari}
\Un{68}Quod si quis dixerit tibi: divisi decem in duas partes, et multiplicavi unam duarum sectionum in se, et fuit quod pervenit equale alteri octuagies et semel, erit ejus regula ut dicas: decem excepta ⟨re⟩ in se fiunt centum et census exceptis viginti rebus que equantur octoginta uni rei. Restaura ergo centum et adde viginti radices octuaginta uni et erunt centum et census, que erunt equales centum et uni radici. Radices ergo mediabis et erunt quinquaginta et semis. \Pg{290}Multiplica ergo eas in se, et erunt bis mille et quingente et quinquaginta et quarta. Ex quibus minue centum, et remanebunt bis mille et quadringente et quinquaginta et quarta. Hujus itaque accipe radicem, que est quadraginta novem et semis, quam minuas ex medietate radicum, que est quinquaginta et semis, et remanebit unum, qui est una duarum sectionum.

\Un{69}Si autem aliquis dixerit: divisi decem in duas partes et multiplicavi unam duarum partium in decem et alteram in se, et fuerunt equales, erit hec regula ut multiplices rem in decem, et erunt decem radices, deinde multiplica decem excepta re in se, et erunt centum et census exceptis viginti rebus que equantur decem radicibus. Oppone ergo per eas.

\Un{70}Quod si dixerit: due tertie quinte census septime radicis ipsius sunt equales, tota radix equatur quattuor quintis census et duabus tertiis quinte ipsius, que est quattuordecim partes de quindecim, erit hujus regula ut multiplices duas tertias quinte in septem ut radix compleatur, due vero tertie quinte sunt due partes de quindecim. Multiplica igitur quindecim in se et erunt ducenta et viginti quinque, et quattuordecim in se et erunt centum et nonaginta sex. Minue igitur ex ducentis viginti quinque duas tertias quinte ipsius que est triginta, et erit pars de quindecim, quam dividas per septimam diminutam ex centum nonaginta sex que est viginti octo, et perveniet unum et quarta decima unius que est media septima, sic est radix census.

\Un{71}Si autem dixerit: multiplicavi censum in quadruplum ipsius, et pervenerunt viginti: erit ejus regula \Pg{291}ut multiplices ipsum in se pervenit quinque. Ipse namque est radix quinque.

\Un{72}Quod si dixerit: est census quem in sui tertiam multiplicavi, et pervenit decem; erit ejus consideratio, quoniam cum tu multiplicas ipsum in se pervenit triginta: dic ergo quod census est radix triginta.

\Un{73}Si dixerit: est census quem in quadruplum ipsius multiplicavi, et pervenit tertia census primi, erit ejus regula, quoniam si tu multiplicaveris ipsum in duodecuplum ipsius, perveniet quod erit equale censui: quod est medietas sexte in tertiam.

\Un{74}Quod si dixerit: est census quem multiplicavi in radicem ipsius, et pervenit triplum census primi, erit ejus consideratio, quoniam cum tu multiplicas radicem census in tertiam ipsius, pervenit census: dic igitur quod istius census tertia est radix ejus. Et ipse est novem.

\Un{75}Si vero dixerit: est census cujus tres radices in ipsius quattuor radices multiplicavi et pervenit census et augmentum quadraginta quattuor, erit regula hujus: quoniam cum tu multiplicas quattuor radices in tres radices fiunt duodecim census, qui sunt equales censui, et quadraginta quattuor dragmis. Ex duodecim igitur censibus, projice censum unum; remanet ergo undecim census equales quadraginta quattuor: divide itaque quadraginta quattuor per undecim, et perveniet unus census qui est quattuor.

\Un{76}Et similiter si dixerit: est census cujus radix in quattuor radices ejus multiplicata reddit triplum census et augmentum quinquaginta dragmarum; erit ejus \Pg{292}regula, quoniam radix una in quattuor radices multiplicata facit quattuor census qui equantur triplo censui illius radicis, et quinquaginta dragmis. Ergo projice tres census ex quattuor censibus, et remanebit census qui erit equalis quinquaginta dragmis. Ipse enim est census; cum ergo multiplicabis radices quinquaginta in radices quattuor, quinquaginta perveniet triplum census, et augmentum quinquaginta dragmarum.

\Un{77}Quod si dixerit: tibi est census cui addidi viginti dragmas, et fuit quod pervenit equale duodecim radicibus census, erit ejus regula, quoniam dicis quod census et viginti equantur duodecim radicibus: ergo media radices et multiplica eas in se, et minue ex eis viginti dragmas, et assume radicem ejus quod remanet. Ipsam ergo ex medietate radicum que est sex minue. Quod igitur remanet est radix census, quod est duo, et census est quattuor.

\Un{78}Si vero dixerit: multiplicavi tertiam census in quartam ipsius, et rediit census: erit ejus regula: quoniam cum multiplicas tertiam rei in quartam rei, pervenit medietas sexte census que equatur rei. Ergo census est duodecim res, et ipse est census.

\Un{79}Quod si tibi dixerit: est census cujus tertiam et dragmam multiplicavi in quartam ipsius et duas dragmas et rediit census, et augmentum tredecim dragmarum erit ejus consideratio ut multiplices tertiam rei in quartam rei, et perveniet medietas sexte census, et dragmam in quartam rei, et perveniet quarta rei, et duas dragmas ⟨in⟩ tertiam rei, et pervenient due tertie rei, et dragmam in duas dragmas et erunt due \Pg{293}dragme. Erit ergo totum illud medietas sexte census et due dragme; et undecim partes duodecim ex radice, que equantur radici et tredecim dragmis. Projice ergo duas dragmas ex tredecim et remanebunt undecim. Et projice undecim partes ex radice, et remanebit medietas sexte radicis, et undecim dragme qui equantur medietati sexte census. Ipsum ergo reintegra quod est ut ipsum in duodecim multiplices et multiplices omne quod est cum eo in duodecim. Perveniet ergo quod census equatur centum et triginta duabus dragmis et radici. Oppone ergo per ea.

\Un{80}Quod si dixerit est census cujus tertiam et quartam projeci, et insuper quattuor dragmas, et multiplicavi quod remansit in se, et quod pervenit fuit equale censui, et augmento duodecim dragmarum. Hujus regula erit, ut accipias rem et auferas tertiam et quartam ex eo, et remanebunt quinque duodecim partes rei. Et minue ex eis quattuor dragmas, et remanebunt quinque duodecime partes rei exceptis quattuor dragmis. Eas igitur in se multiplica; erunt ergo quinque partes in se multiplicate, viginti quinque partes centesime quadragesime quarte census. Postea multiplica quattuor dragmas exceptas in quinque partes duodecimas rei duabus vicibus, et erunt quadraginta partes, quarum queque duodecim sunt res una, et quattuor dragme diminute in quattuor fiunt sedecim dragme addite, fiunt ergo quadraginta partes tres radices et tertia radicis diminute. Pervenient ergo tibi viginti quinque partes centesime quadragesime quarte census, et sedecim dragme, exceptis tribus radicibus, et tertia que equantur radici, \Pg{294}et duodecim dragmis. Per eas ergo oppone, projice igitur duodecim ex sedecim, et remanent quattuor dragme, et adde tres radices et tertiam radicis, et pervenient tibi quattuor radices et tertia radicis, que equantur viginti quinque partibus centesimis quadragesimis quartis census, et quattuor dragmis. Oportet igitur ut censum tuum reintegres. Ipsum ergo multiplica in quinque et decem, et novem partes vigesimas quintas donec reintegretur, et multiplica quattuor dragmas in quinque et decem et novem partes. Erunt ergo viginti ⟨tres⟩ dragme et ⟨pars⟩ una vigesima quinta. Et multiplica quattuor radices et tertiam in quinque et decem et novem partes vigesimas quintas. Erunt ergo viginti quattuor radices et viginti quattuor partes vigesime quinte radicis. Media ergo radices. Erunt ergo duodecim radices, et duodecim partes vigesime quinte. Multiplica ergo eas in se, et erunt centum et quinquaginta quinque et quadringente et sexaginta novem partes sexcentesime et vigesime quinte. Minue ergo ex eis viginti tres et partem vigesimam quintam que est cum censu, et remanebunt centum et triginta duo et quadringente et quadraginta quattuor partes sexcentesime et vigesime quinte. Ejus itaque accipe radicem que est undecim et tredecim partes vigesime quinte. Ipsam ergo medietati radicum que est duodecim et duodecim partes vigesime quinte adde. Erit ergo illud viginti quattuor, qui est census quem queris.

\Un{81}Si vero dixerit: est census quem in duas tertias multiplicavi et pervenit quinque: erit ejus consideratio ut multiplices rem aliquam in duas tertias rei \Pg{295}et sint due tertie census equales quinque. Ipsam ergo reintegra per equalitatem medietatis ipsius, et adde supra quinque ipsius medietatem, et habebis censum equalem septem et semis. Radix ergo ejus est res quam multiplicabis in duas tertias et perveniet quinque.

\Un{82}Quod si dixerit tibi: duo census sunt inter quos sunt due dragme, quorum minorem per majorem divisi, et evenit ex divisione medietas. Erit ejus regula ut multiplices rem et duas dragmas in id quod ex divisione pervenit quod est medietas, et erit quod perveniet medietas rei et dragma que equantur rei. Projice ergo medietatem cum medietate, remanet dragma que equatur medietati rei. Duplica eas. Ergo habebis rem que equatur duabus dragmis, et ipsa est unus duorum censuum. Et alter census est quattuor.

\Un{83}Si autem dixerit: multiplicavi censum in tres radices, et pervenit quintuplum census; quod est quasi dixisset multiplicavi censum in radicem suam, et fuit quod pervenit equale censui et duabus tertiis. Ergo radix ⟨est dragma et due tertie⟩ et census est due dragme et septem none.

\Un{84}Quod si dixerit tibi: est census cujus projeci tertiam, deinde multiplicavi residuum in tres radices census primi, et rediit census primus. Erit ejus regula: quoniam cum tu multiplices totum censum ante projectionem sue tertie in tres radices ejus, pervenit census et semis, quoniam due tertie ejus multiplicate in tres radices ejus faciunt censum. Ergo ipse totus multiplicatus in tres radices ejus, est census et semis. \Pg{296}Ipse ergo totus multiplicatus in radicem unam reddit census medietatem. Ergo radix census est medietas. Et census est quarta. Tertie ergo census due sunt sexta. Et tres radices census est dragma et semis. Quotiescumque igitur multiplicas sextam in dragmam et semis, pervenit quarta que est census tuus.

\Un{85}Sin autem dixerit, est census cui abstuli quattuor radices, deinde accepi tertiam residui, que fuit equalis quattuor radicibus: census igitur est ducenta et quinquaginta sex: erit ejus regula. Quia enim scis quod tertia ejus quod remanet est equale quattuor radicibus ejus, et sic illud quod remanet est equale duodecim radicibus. Ergo adde quattuor radices quas prius abstulisti, et erit sedecim radices. Ipse enim est radix census.

\Un{86}Quod si dixerit est census de quo radicem suam projeci et addidi radici, radicem ejus quod remansit, et quod pervenit fuit due dragme. Ergo hec radix census et radix ejus quod remansit, fuit equale duabus dragmis. Projice ergo ex duabus dragmis radicem census. Erunt itaque due dragme, excepta radice, in se multiplicate. Quattuor dragme et census, exceptis quattuor radicibus, que equantur censui radice diminuta. Oppone ergo per eas. Et ergo census et quattuor dragme que equantur censui et tribus radicibus. Projice itaque censum cum censu, et remanebunt tres radices equales quattuor dragmis. Ergo radix equatur dragme et tertie, et census est dragma et septem none dragme unius.

\Un{87}Et si dixerit: est census ex quo projeci tres radices suas, deinde residuum in se multiplicavi et pervenit \Pg{297}census. Jam ergo scis quod illud quod remanet est et radix, et quod census est quattuor radices, et ipse est sedecim dragme.

\Un{88}Si quis autem tibi dixerit: multiplicavi censum in duas tertias ipsius et pervenit quinque: erit ejus regula, quoniam cum multiplicas ipsum in se, pervenit septem et semis. Multiplica igitur duas tertias radicis septem et semis, quod est ut multiplices duas tertias in duas tertias, perveniet ergo quattuor none. Quattuor ergo none multiplicate in septem et semis sunt tres et tertia. Ergo radix trium et tertia, est due tertie radicis septem et semis. Multiplica igitur tres et tertiam in septem et semis, et pervenient viginti quinque dragme, cujus radix est quinque.

\EnglishHyphens

\Enter{en}{la}\pagestyle{text}\thispagestyle{textfirst}
\LangTitle{ENGLISH TRANSLATION}{The Book of Muhammad, Son of Moses, al-Khwarizmi, on Algebra and Almuchabala}{translated from the Latin of Gerard of Cremona}{English translation}
\Un{1}\Pg{253}After praising and exalting God he says here: When I had considered what is needed for computation, I found that all of it is number; and I found that every number is composed of units. The unit, then, is present in every number.\Note{The Latin reads \emph{unus itaque inter omnes consistit numerum}, perhaps for \emph{in omni consistit numero}.}

\Un{2}And I found that every number that is expressed in words is what the unit runs through up to ten. Ten too proceeds from the unit, and when it is afterwards doubled and tripled and so on, as is done with the unit, there arise from it twenty and thirty and the rest, until a hundred is completed. Then the hundred is doubled and tripled in the same \Pg{254}way as the ten, and there arise from it two hundred and three hundred, and so on up to a thousand. After this the thousand is likewise repeated at every article,\Note{\emph{Articulus}: a number of tens, of hundreds and so on.} up to the last of the numbers that can be grasped.

\Un{3}Then I found that the numbers which are needed in the computation of algebra and almuchabala are of three kinds: roots, squares, and simple number related neither to a root nor to a square. A root, which is one of them, is anything that is multiplied by itself, from the unit on, both the numbers above it and the fractions besides it. A square is whatever arises from a root multiplied by itself. A simple number is any number expressed in words without relation to a root or to a square.

\Un{4}Of these three kinds there are some that are equal to one another, as when you say: a square is equal to roots, a square is equal to a number, and roots are equal to a number.

\Un{5}The square that is equal to roots is as if you said: a square is equal to five roots. Then the root of the square is five, and the square is twenty-five, for it is equal to five of its roots. Or as if you said: a third of a square is equal to four roots. Then the whole square is twelve roots, which is a hundred and forty-four. Or as if you said: five squares are equal to ten roots. Then one square is equal to two roots; so the root of the square is two, and the square is four. In the same way whatever is more or less than a square is to be reduced to one square, and the same is done with the roots that are equal to it.

\Un{6}The square that is equal to a number is as when it is said: a square is equal to nine. That, then, is the \Pg{255}square, and its root is three. Or as if you said: five squares are equal to eighty. Then one square is a fifth of eighty, which is sixteen. Or as if you said: half a square is equal to eighteen. Then the square is equal to thirty-six. In the same way every square that is increased or diminished is reduced to one square, and the same is done with the number that is equal to it.

\Un{7}The roots that are equal to numbers are as if you said: a root is equal to three; the root is three, and the square that comes from it is nine. Or as if you said: four roots are equal to twenty; then one root is equal to five. Likewise if you say: half a root is equal to ten; then the root is twenty, and the square that comes from it is four hundred.

\Un{8}I found besides that these three kinds, roots, squares and number, are combined, and that three composite kinds arise from them. They are these: a square and roots are equal to a number; a square and a number are equal to roots; and roots and a number are equal to a square.

\Un{9}A square and roots that are equal to a number are as if you said: a square and ten roots are equal to thirty-nine dragmas. The meaning of this is: from what square, when the equal of ten of its roots is added to it, does there arise a total of thirty-nine? The rule for it is that you halve the roots, which in this question makes five. Multiply this by itself, and twenty-five comes of it. Add this to thirty-nine, and it will be sixty-four. Take its root, which is eight. Then subtract from it half of the roots, which is five. There remains three, which is the root of the square; and the square is nine.

\Un{10}If two squares, or three, or more or fewer, are named, reduce \Pg{256}them likewise to one square; and whatever roots or numbers there are with them, reduce in the same proportion in which you reduced the square. That is, if you say: two squares and ten roots are equal to forty-eight. The meaning of this is that, when to any two squares the equal of ten roots of one of them is added, forty-eight arises. The two squares must therefore be reduced to one square. Now we know already that one square is half of two squares. Reduce, then, everything in the question to its half. It is as if it were said: a square and five roots are equal to twenty-four. The meaning of this is that, when to any square five of its roots are added, twenty-four arises. Halve the roots, then, and they are two and a half. Multiply this by itself, and it becomes six and a quarter; add twenty-four to this, and it will be thirty and a quarter. Take its root, which is five and a half, and subtract from it half of the roots, which is two and a half. There remains three, which is the root of the square; and the square is nine.

\Un{11}If it is said: half a square and five roots are equal to twenty-eight, the meaning is that, when to half of any square the equal of five of its roots is added, twenty-eight comes of it. Here you want to complete your thing, until one whole square comes of it; that is, to double it. Double it, then, and double also what is with it and what is equal to it. So a square and ten roots will be equal to fifty-six. Halve the roots, and they will be five; multiply this by itself, and twenty-five comes of it. Add this to fifty-six, and it becomes eighty-one. \Pg{257}Take its root, which is nine, and subtract from it half of the roots, which is five. There remains four, which is the root of the square you wanted; and the square is sixteen, half of which is eight. Do the same with every square, and with the roots and numbers that are equal to it.

\Un{12}A square and a number that are equal to roots are as if you said: a square and twenty-one dragmas are equal to ten roots. The meaning is that, when you add twenty-one to a square, what arises will be equal to ten roots of that square. The rule is that you halve the roots, and they will be five. Multiply this by itself, and twenty-five comes of it. From this subtract the twenty-one that you named with the square, and there will remain four. Take its root, which is two, and subtract it from half of the roots, which is five. There will remain three, which is the root of the square you wanted; and the square is nine. Or, if you wish, add it to half of the roots, and it will be seven, which is the root of the square; and the square is forty-nine. When, then, a question comes to you that leads you to this chapter, try its truth by addition; if that does not serve, it will without doubt be by subtraction. Of the three chapters in which the halving of the roots is necessary, this one proceeds both by addition and by subtraction. Know also that, when you halve the roots in this chapter and multiply them by themselves, and what arises is less than the dragmas that are with the square, the question is impossible. If it is equal to those dragmas, the root of the square is equal to half of the roots, with nothing added or subtracted. And whatever comes to you \Pg{258}with two squares, or more, or less than one square, reduce it to one square, as we showed in the first chapter.

\Un{13}Roots and a number that are equal to a square are as if you said: three roots and four in number are equal to one square. The rule is that you halve the roots, which will be one and a half. Multiply this by itself, and two and a quarter comes of it. Add this to the four dragmas, and it becomes six and a quarter. Take its root, which is two and a half, and add it to half of the roots, which is one and a half; it will be four, which is the root of the square; and the square is sixteen. And whatever is more or less than one square, reduce it to one square.

\Un{14}These, then, are the six kinds that we named at the beginning of this book of ours. We have now explained them, and we have said that there are three of them in which the roots are not halved; their rules and what they require we have shown above. What is necessary about the halving of the roots in the three other chapters we have set down with the chapters, which have been verified. Next we shall make for each chapter a figure, by which one arrives at the reason for the halving.

\Un{15}The reason, for the case that a square and ten roots are equal to thirty-nine dragmas, is this. Make for it a square surface of unknown sides, which is the square that we want to know, together with its roots; let it be the surface \emph{a. b.} Each of its sides is its root; and when any one of its sides is multiplied by a number, the number that arises is the number of the roots, each of which is like the root of that surface. Since, then, it was said that there are ten \Pg{259}roots with the square, I shall take a quarter of ten, which is two and a half, and make for each quarter a surface along one of the sides of the surface. So there will be, with the first surface, which is the surface \emph{a. b.}, four equal surfaces, the length of each of which is equal to the root of \emph{a. b.}, and the breadth two and a half. These are the surfaces \emph{g. h. t. k.} The surface with equal unknown sides, then, lacks what is missing at its four corners:\Note{The Latin of this clause (\emph{Radici igitur superficiei equalium laterum est ignotorum}) is corrupt; the sense is taken from the Arabic.} at each of the corners there is wanting the product of two and a half by two and a half. What is still needed in number, so that the square form of the surface may be completed, is therefore the product of two and a half by itself, four times; and the sum of all this is twenty-five. Now we know already that the first surface, which is the surface of the square, and the four surfaces that surround it, which are the ten roots, are thirty-nine in number. When, then, we add to it the twenty-five, which come from the four squares at the corners of the surface \emph{a. b.}, the square form of the larger surface, which is the surface \emph{d. e.}, will be completed. And we know already that all this is sixty-four. One of its sides, then, is its root, which is eight. Subtract from it, at the two ends of the side of the larger surface \emph{d. e.}, the equal of a quarter of ten twice, and there will remain three as its side; this is equal to the side of the first surface \emph{a. b.}, and it is the root of that square. If we halve the ten roots, multiply them by themselves and add them to the number thirty-nine, it is only so that the square form of the larger figure may be completed for us with what is wanting at the four corners. For when a quarter of any number is multiplied by itself, and then \Pg{260}what comes of it by four, what results will be equal to the product of its half by itself. The multiplication of half of the roots by itself, then, suffices us, in place of multiplying the quarter by itself and then by four.

\Fig{\GFa{square}{five}}
\Un{16}There is besides another figure for it that leads to the same. It is the surface \emph{a. b.}, which is the square. We want to add to it the equal of ten of its roots. We shall halve the ten, then, and they will be five; and we shall make of them two surfaces on two sides of \emph{a. b.} Let these be the two surfaces \emph{g.} and \emph{d.}, the length of each of which is equal to the side of the surface \emph{a. b.}, and the breadth five, which is half of ten. There will then remain for us, at the surface \emph{a. b.}, a square that is made of five by five, which is half of the ten roots that we added on two sides of the first surface. Now we know that the first surface is the square, and that the two surfaces on two of its sides are ten of its roots, and that all this is thirty-nine. When the square form of the larger surface is completed, then, the whole that arises will be sixty-four. Take its root, which is \Pg{261}one of the sides of the larger surface, that is, eight.\Note{The print reads \emph{radicem ejus que est quattuor, unum laterum superficiei majoris quod est octo}; the \emph{quattuor}, “four”, is a slip.} When we subtract from it the equal of what we added to it, which is five, there will remain three, which is the side of the surface \emph{a. b.}, that is, of the square; for it is its root, and the square is nine.

\Fig{\GFb{square}{five}}
\Un{17}A square and twenty-one are equal to ten roots. Let me put the square, then, as a square surface of unknown sides, the surface \emph{a. b.} Next I shall join to it a surface with parallel sides, whose breadth is equal to one side of the surface \emph{a. b.}; let this be the side \emph{g. d.}, and let the surface be \emph{g. a.} I put it that this is twenty-one. The length of the two surfaces together, then, is the side \emph{e. d.} Now we know already that its length is ten in number. For in every square surface of equal sides and angles, one side multiplied by one is the root of that surface, and multiplied by two is two of its roots. Since, then, it has been said that \Pg{262}a square and twenty-one dragmas are equal to ten roots, and we know that the length of the side \emph{e. d.} is ten, because the side \emph{b. e.} is the root of the square, I shall divide the side \emph{e. d.} into two halves at the point \emph{h.}, and erect on it the line \emph{h. t.} It is plain, then, that \emph{h. d.} is equal to \emph{h. e.}; and it was already plain to us that the line \emph{h. t.} is equal to \emph{b. e.} So I shall add to the line \emph{h. t.} what is equal to the excess of \emph{d. h.} over \emph{h. t.}, so that the surface may become square; let this be the line \emph{h. k.} Then \emph{t. k.} becomes equal to \emph{t. g.}, since \emph{d. h.} was equal to \emph{t. g.}, and there comes a square surface, which is the surface \emph{l. t.} This is what arises from the multiplication of half of the roots by itself, five by five, and it is twenty-five. The surface \emph{a. g.} was already twenty-one, which was joined to the square. After this let us make on \emph{h. k.} a square surface of equal sides and angles, the surface \emph{m. h.} We know already that \emph{h. t.} is equal to \emph{e. b.}, and \emph{e. b.} is equal to \emph{a. e.}; so \emph{h. t.} is equal to \emph{a. e.} And \emph{t. k.} was already equal to \emph{h. e.}; so the remainder \emph{h. a.} is equal to the remainder \emph{h. k.} And \emph{h. k.} is equal to \emph{m. n.}; so \emph{m. n.} is equal to \emph{h. a.} And \emph{k. t.} was equal to \emph{k. l.}, and \emph{h. k.} is equal to \emph{m. k.}; so the remainder \emph{m. l.} is equal to the remainder \emph{h. t.} The surface \emph{l. n.} is therefore equal to the surface \emph{t. a.} Now we know already that the surface \emph{l. t.} is twenty-five. It is clear to us, then, that the surface \emph{g. h.}, with the surface \emph{l. n.} added to it, is equal to the surface \emph{g. a.}, which is twenty-one. When, then, we subtract from the surface \emph{l. t.} the surface \emph{g. h.} and the surface \emph{n. l.}, which are twenty-one, there will remain for us a small surface, the surface \emph{n. k.} It is the excess that is between twenty-one and twenty-\Pg{263}five, and it is four, whose root is \emph{h. k.} And this is equal to \emph{h. a.}, and it is two. And \emph{h. e.} is half of the roots, which is five. When, then, we subtract from it \emph{h. a.}, which is two, there will remain three, which is the line \emph{a. e.}, the root of the square; and the square is nine. And this is what we wanted to prove.

\Fig{\GFc{square}{five}}
\Un{18}It was said: three roots and four dragmas are equal to a square. I shall put the square, then, as a square \Pg{264}surface of unknown but equal sides and of equal angles, the surface \emph{a. d.} This whole surface, then, holds together the three roots and the four that I named to you. In every square surface one side multiplied by one is its root. From the surface \emph{a. d.}, then, I shall cut off the surface \emph{e. d.}, and put one of its sides, \emph{e. g.}, as three, which is the number of the roots; it is equal to \emph{z. d.} It is clear to us, then, that the surface \emph{e. b.} is the four that is added to the roots. Now I shall divide the side \emph{e. g.}, which is three roots, into two halves at the point \emph{h.}, and make from it a square surface, the surface \emph{e. t.} This is what comes from the multiplication of half of the roots, one and a half, by itself, and it is two and a quarter. After this I shall add to the line \emph{h. t.} what is equal to \emph{a. e.}, the line \emph{t. l.} Then the line \emph{h. l.} becomes equal to \emph{a. h.}, and there comes a square surface, the surface \emph{h. m.} It was already plain to us that the line \emph{a. g.} is equal to \emph{e. z.}, and that \emph{a. h.} is equal to \emph{e. n.} There remains, then, \emph{g. h.} equal to \emph{n. z.} And \emph{g. h.} is equal to \emph{k. t.}; so \emph{k. t.} is equal to \emph{n. z.} And \emph{m. n.} is equal to \emph{t. l.} The surface \emph{m. z.} therefore becomes equal to the surface \emph{k. l.} Now we know already that the surface \emph{a. z.} is the four that is added to the three roots. So the surface \emph{a. n.} and the surface \emph{k. l.} together become equal to the surface \emph{a. z.}, which is four. It is plain, then, that the surface \emph{h. m.} is half of the roots, one and a half, by itself, which is two and a quarter, and the four that was added, which are the surface \emph{a. n.} and the surface \emph{k. l.} What arises from this is six and a quarter, whose root is two and a half, and this is the side \emph{h. a.} Now there was left to us, of the side of the first \Pg{265}square, the surface \emph{a. d.}, which is the whole square, half of the roots, which is one and a half, the line \emph{g. h.} When we add to the line \emph{a. h.}, which is the root of the surface \emph{h. m.}, that is, two and a half, the line \emph{h. g.}, which is half of the three roots, that is, one and a half, the whole comes to four, which is the line \emph{a. g.} And this is the root of the square, the surface \emph{a. d.}; and the square is sixteen. And this is what we wanted to prove.

\Fig{\GFd{square}{five}}
\Un{19}I have found that whatever is done by computation in algebra and almuchabala cannot but come to one of the six chapters that I told you of at the beginning of this book.

\ChHead{H20}{Chapter on Multiplication}{Chapter on Multiplication}{Multiplication}
\Un{20}Now I shall tell you how the things, that is, the roots, are multiplied by one another, when they stand alone, and when there is a number with them, or a number is taken away from them, or they are taken away from a number; and how they are added to one another, and how they are subtracted from one another. Know, then, that of any two numbers of which one is multiplied by the other, the one must be repeated as many times as there are units in the other. If, then, there is an article, and there are units with it, or units are taken away from it, its multiplication must be done four times: article by article, units by units, units by article, and article by units. If all the units that are with the article are added, or all subtracted, the fourth multiplication will be added. \Pg{266}But if some of them are added and others subtracted, the fourth multiplication will be subtracted.

\Un{21}It is like ten and one by ten and two. From the multiplication of ten by ten comes a hundred; from the multiplication of one by ten, ten added; from the multiplication of two by ten, twenty added; and from the multiplication of two by one, two added. The whole, then, is a hundred and thirty-two.

\Un{22}When it is ten less one by ten less one, you will multiply ten by ten, and it becomes a hundred; and the one subtracted by ten, and it becomes ten subtracted; and again the one subtracted by ten, and it becomes ten subtracted; and you will also multiply the one subtracted by the one subtracted, and it becomes one added. The whole, then, will be eighty-one.

\Un{23}If it is ten and two by ten less one, you will multiply ten by ten, and it becomes a hundred; and the one subtracted by ten, and it will be ten subtracted; and the two added by ten, and it will be twenty added, which makes a hundred and ten; and the two added by the one subtracted, and it will be two subtracted. The whole, then, will be a hundred and eight.

\Un{24}I have shown you this only so that it may lead you to the multiplication of things by one another, when there is a number with them, or when they are taken away from a number, or when a number is taken away from them.

\Un{25}When you are told: ten dragmas less a thing (for the meaning of thing is root), multiplied by ten, you will multiply ten by ten, and it becomes a hundred; and the thing subtracted by ten, and it will be ten things subtracted. I say, then, that it is a hundred less ten things.

\Un{26}If \Pg{267}someone says: ten and a thing by ten, multiply ten by ten, and it will be a hundred, and the thing added by ten, and it will be ten things added. The whole, then, will be a hundred, and ten things.

\Un{27}If he says: ten and a thing by ten and a thing, say: ten by ten makes a hundred; and a thing added by ten makes ten things added; and a thing added by a thing added makes a square added. The whole, then, will be a hundred, and twenty things, and a square added.\Note{The product of a thing and ten is to be taken twice: 100 + 20\emph{x} + \emph{x}².}

\Un{28}If someone says: ten less a thing by ten less a thing, you will say: ten by ten becomes a hundred, and a thing subtracted by a thing subtracted becomes a square added. It is, then, a hundred and a square added, less twenty things.

\Un{29}Likewise if he says: a dragma less a sixth by a dragma less a sixth, it will be five sixths multiplied by itself, which is twenty-five parts of the thirty-six parts of one dragma. The rule is that you multiply a dragma by a dragma, and it will be a dragma; and a sixth of a dragma subtracted by a dragma, and it will be a sixth of a dragma subtracted; and a sixth subtracted by a dragma, and it will again be a sixth subtracted. This makes, then, a third of a dragma subtracted. And a sixth subtracted by a sixth subtracted, and it will be a sixth of a sixth added. The whole, then, will be two thirds and a sixth of a sixth.

\Un{30}If someone says: ten less a thing by ten and a thing, you will say: ten by ten becomes a hundred; and a thing subtracted by ten becomes ten things subtracted; and a thing by ten becomes ten things added; and a thing subtracted by a thing becomes a square subtracted. It is, then, a hundred dragmas less a square.

\Un{31}If he says: ten less a thing by a thing, you will say: ten by a thing becomes ten things, and a thing subtracted by a thing becomes a square subtracted. They are, then, ten things less a square.

\Un{32}If \Pg{268}he says: ten and a thing by a thing less ten, you will say: a thing by ten becomes ten things; and a thing by a thing becomes a square; and ten subtracted by ten becomes a hundred dragmas subtracted. I say, then, that it is a square less a hundred, after the opposition has been made. This is because we shall cast out the ten things subtracted with the ten things added, and there will remain a square less a hundred dragmas.

\Un{33}If someone says: ten dragmas and half a thing by half a dragma less five things, you will say: half a dragma by ten dragmas makes five dragmas; and half a dragma by half a thing makes a quarter of a thing added; and five things subtracted by ten dragmas become fifty things subtracted; and five things subtracted by half a thing become two squares and a half subtracted. It is, then, five dragmas less two squares and a half, and less forty-nine roots and three quarters of a root.

\Un{34}If someone says to you: ten and a thing by a thing less ten, it is as if he said: a thing and ten by a thing less ten. Say, then: a thing by a thing makes a square; and ten by a thing becomes ten things added; and ten subtracted by a thing becomes ten things subtracted. Let them be dropped, then, the added with the subtracted, and there will remain a square. And ten subtracted by ten becomes a hundred subtracted from the square. The whole, then, is a square less a hundred dragmas.

\Un{35}And whatever comes from the multiplication of something added and something subtracted, as a thing subtracted by a thing added, is always subtracted in the last multiplication.

\ChHead{H36}{Chapter on Addition and Subtraction}{Chapter on Addition and Subtraction}{Addition and subtraction}
\Un{36}\Pg{269}The root of two hundred less ten, joined to twenty less the root of two hundred, is ten exactly. And the root of two hundred less ten, subtracted from twenty less the root of two hundred, is thirty less two roots of two hundred; and two roots of two hundred are the root of eight hundred. And a hundred and a square less twenty roots, to which fifty and ten roots less two squares are joined, are a hundred and fifty less a square and ten roots. I shall show the reason for this in a figure, if God wills.

\Un{37}Know, then, that when you want to double the root of any square, whether known or surd (and the meaning of doubling it is that you multiply it by two), you must multiply two by two, and then what comes of it by the square. The root of what arises is twice the root of that square. When you want three times it, you will multiply three by three, and afterwards what comes of it by the square; the root of what arises will be three times the root of the first square. And what is added to the doublings, or taken from them, will be done after the same example.

\Un{38}Know this too, that if you want to take half of the root of a square, you must multiply a half by a half, and then what comes of it by the square; the root of what arises will be half of the root of the square. And likewise if you want its third or its quarter, or less or more, as far as one can go, by diminution and by \Pg{270}doubling. For example: if you want to double the root of nine, multiply two by two, and afterwards by nine, and thirty-six arises, whose root is six, which is twice the root of nine. If you want to triple it, multiply three by three, and afterwards by nine, and it will be eighty-one, whose root is nine, which is the root of nine tripled. But if you want to take half of the root of nine, you will multiply a half by a half, and a quarter comes of it, which you will afterwards multiply by nine; it will be two and a quarter, whose root is one and a half, which is half of the root of nine. And so it will be with whatever is more or less, known or surd; this is the way of it.

\Un{39}If you want to divide the root of nine by the root of four, you will divide nine by four, and it will be two and a quarter, whose root is what comes to the one, that is, one and a half. If you want to divide the root of four by the root of nine, divide four by nine, and it will be four ninths, whose root is what comes to the one, that is, two thirds of one. But if you want to divide two roots of nine by the root of four, or of some other square than this, double the root of nine, as I taught you in the working of multiples, and then divide what arises by four, or by whatever you wish. And with squares that are less or more you will work by it after this example, if God wills.

\Un{40}If you want to multiply the root of nine by the root of four, multiply nine by four, and it will be thirty-six. Take its root, which is six; this is the root of nine by the root of four. Likewise, if you wished to multiply the \Pg{271}root of five by the root of ten, you would multiply five by ten and take its root, and what arose would be the root of five by the root of ten. If you want to multiply the root of a third by the root of a half, multiply a third by a half, and it will be a sixth. The root of a sixth, then, is the root of a third by that of a half.

\Un{41}But if you want to multiply two roots of nine by three roots of four, bring the two roots of nine, as I told you, to the point where you know of what square it is the root; and do the same with the three roots of four, until you know of what square it is the root. Then multiply one of the two squares by the other, and take the root of what arises; this is two roots of nine by three roots of four. Do likewise, after this example, with roots that are more or fewer.

\Un{42}The figure for the reason of the root of two hundred less ten, joined to twenty less the root of two hundred, is the line \emph{a. b.}; this is the root of two hundred. From \emph{a.} to the point \emph{g.} is ten, and the rest of the root of two hundred is the rest of the line \emph{a. b.}, which is the line \emph{g. b.} Then draw from the point \emph{b.} to the point \emph{d.} a line that is to be twenty; it is twice the line \emph{a. g.}, which is ten. From the point \emph{b.} to the point \emph{e.} let there be the equal of the line \emph{a. b.}, which is the root of two hundred; and let the rest of the twenty be from the point \emph{e.} to the point \emph{d.} We want to add what remains of the root of two hundred after ten has been cast off, which is the line \emph{g. b.}, to the line \emph{e. d.}, which is twenty less the root of two hundred. Now it was already plain to us that the line \emph{a. b.}, which is the root of two hundred, is equal to the \Pg{272}line \emph{b. e.}, and that the line \emph{a. g.}, which is ten, is equal to the line \emph{b. z.}, and that the rest of the line \emph{a. b.}, which is the line \emph{g. b.}, is equal to the rest of the line \emph{b. e.}, which is \emph{z. e.}; and we have added the line \emph{z. e.} to the line \emph{e. d.} It is plain to us, then, that from the line \emph{b. d.}, which is twenty, there is now subtracted the equal of the line \emph{g. a.}, which is ten, that is, the line \emph{b. z.}; and there remains for us the line \emph{z. d.}, which is ten. And this is what we wanted to prove.

\Fig{\GFe{square}{five}}
\Un{43}The reason of the root of two hundred less ten, subtracted from twenty less the root of two hundred, is another, whose figure is the line \emph{a. b.}, which is the root of two hundred. From \emph{a.} to the point \emph{g.} let there be ten, which is known. I shall draw from the point \emph{b.} a line to the point \emph{d.}, which I put as twenty, and I put it that the part from \emph{b.} to the point \emph{e.} is equal to the root of two hundred, which is equal to the line \emph{a. b.} It was already plain to us that the line \emph{g. b.} is what remains of the root of two hundred after ten has been cast off, \Pg{273}and that the line \emph{e. d.} is what remains of twenty after the root of two hundred has been cast off. We want the line \emph{g. b.} to be subtracted from the line \emph{e. d.} I shall draw, then, from the point \emph{b.} a line to the point \emph{z.}, equal to the line \emph{a. g.}, which is ten. Then the line \emph{z. d.} becomes equal to the line \emph{z. b.} and the line \emph{b. d.}, and it was already plain to us that all this is thirty. I shall cut off from the line \emph{e. d.}, then, the equal of the line \emph{g. b.}, which is the line \emph{h. e.} It is clear to us, then, that the line \emph{h. d.} is what remains of the whole line \emph{z. d.}, which is thirty. It has been shown that the line \emph{b. e.} is the root of two hundred, and that the lines \emph{z. b.} and \emph{b. g.} are the root of two hundred. And since the line \emph{e. h.} is equal to the line \emph{g. b.}, it is plain that what is subtracted from the line \emph{z. d.}, which is thirty, is two roots of two hundred; and two roots of two hundred are the root of eight hundred. And this is what we wanted to prove.

\Fig{\GFf{square}{five}}
\Un{44}A hundred and a square less twenty roots, to which fifty and ten roots less two squares are joined, have no fitting figure, since they are divided into three kinds, squares, roots and number, and there is nothing with them that is equal to them, so that they might be given a figure. We did make a figure of its own for them, but not \Pg{274}one that the senses can grasp. What they require, however, is plain in words. We know that you have a hundred and a square less twenty roots. When you have added to them fifty and ten roots, they become a hundred and fifty and a square less ten roots; for these ten roots added restore ten roots of the twenty roots subtracted. There remain, then, a hundred and fifty and a square less ten roots. And with the hundred there was already a square. When, then, you subtract the two squares that are taken away from the fifty, square goes with square, and there will remain to you a square ⟨subtracted⟩; so it becomes a hundred and fifty less a square and less ten roots. And this is what we wanted to prove.

\ChHead{H45}{Chapter of the Questions}{Chapter of the Questions}{The questions}
\Un{45}The chapters on reckoning and their kinds have now gone before: six questions, which I have set as examples for the six chapters that precede them at the beginning of this book, of which I told you that the computation of algebra and almuchabala cannot but come to one of those chapters. Afterwards I have followed this up with questions of the kind that is nearest to the understanding, by which the difficulty will be eased and the meaning made easier, if God wills.

\Un{46}The first of the questions is as if you said: divide ten into two parts, and multiply one of the two parts by the other; then multiply one of them by itself, and let its product by itself be equal to the product of one of the two parts by the other, four times. \Pg{275}The rule for it is that you put one of the two parts as a thing, and the other part as ten less a thing. Multiply, then, a thing by ten less a thing, and they will be ten things less a square. Then you will multiply the whole by the four that you named. What comes, then, will be four times the product of one of the two parts by the other; so they will be forty things less four squares. After this multiply a thing by a thing, that is, one of the two parts by itself, and it will be a square, which is equal to forty things less four squares. Then you will restore the forty by the four squares. After this you will add the squares to the square, and forty things will be equal to five squares. One square, then, will be eight roots, which is sixty-four. The root of sixty-four, then, is the one of the two parts that was multiplied by itself; and what remains of ten is two, which is the other part. Now I have brought this question to one of the six chapters, namely that a square is equal to roots.

\Un{47}The second question: divide ten into two parts and multiply ten by itself, and let what arises from the multiplication of ten by itself be equal to one of the two parts multiplied by itself, twice and seven ninths of once. The rule of the computation is this, that you put one of the two parts as a thing. Multiply it by itself, then, and it becomes a square; then by two and seven ninths. They will be, then, two squares and seven ninths of one square. Then multiply ten by itself, and it will be a hundred. A hundred is to be equal, then, to two squares and seven ninths of one square. Reduce all of it, then, to a single square, which is nine parts of twenty-five, that is, \Pg{276}a fifth and four fifths of a fifth of one. Take, then, a fifth of a hundred and four fifths of a fifth of it, which are thirty-six. And they are equal to the square, whose root is six, which is one of the two parts. Now we have brought this question to one of the six chapters, namely that a square is equal to a number.

\Un{48}The third question: divide ten into two parts, and divide one of the two parts by the other, and four comes of it. The rule for it is that you put one of the two parts as a thing, and the other as ten less a thing. Then you divide ten less a thing by a thing, so that four comes. Now you know already that, when you multiply what comes from a division by that by which the division was made, the amount that you divided will come back.\Note{Gerard uses \emph{census}, like the Arabic \emph{māl}, in two senses: the square of the root, and an amount in general, the sum or quantity that a question is about. It is translated “square” in the first sense and “amount” in the second.} What comes from the division in this question was four, and that by which it was divided was a thing. Multiply four, then, by a thing, and they will be four things. Four things, then, are equal to the amount that you divided, which is ten less a thing. Restore the ten, therefore, by the thing, and add it to the four. Ten, then, will be equal to five things. The thing, then, is two. Now I have brought this question to one of the six chapters, namely that roots are equal to a number.

\Un{49}The fourth question: multiply a third of an amount and a dragma by a quarter of it and a dragma, and let what comes be twenty. The rule for it is that you multiply a third by a quarter, and what comes will be half a sixth of a square; and a dragma by a dragma, and it will be a dragma added; and a third of a thing by a dragma, and it will be a third of a root; and a quarter of a thing by a dragma, and it will be a quarter of a root. That will be, then, half a sixth of a square and a third of a thing and a quarter \Pg{277}of a thing and a dragma, which is equal to twenty dragmas. Cast off, then, one dragma from the twenty dragmas, and there will remain nineteen dragmas, which are equal to half a sixth of a square and a third and a quarter of a root. Make your square whole again, then. It is made whole when you multiply all that you have by twelve; and there will come to you a square and seven roots, which will be equal to two hundred and twenty-eight. Halve the roots, then, and multiply them by themselves; they will be twelve and a quarter; and add them to the two hundred and twenty-eight. It will be, then, two hundred and forty and a quarter. Then take its root, which is fifteen and a half, and subtract from it half of the roots, which is three and a half. There remains, then, twelve, which is the amount. Now we have brought this question to one of the six chapters, namely that a square and roots are equal to a number.

\Un{50}The fifth question: divide ten into two parts, and multiply each of them by itself, and add them together, and let it come to fifty-eight. The rule for it is that you multiply ten less a thing by itself, and there will come a hundred and a square less twenty things. Then multiply a thing by itself, and it will be a square. After this add them together, and they will be a hundred, known, and two squares less twenty things, which are equal to fifty-eight. Restore, then, the hundred and the two squares by the things that were taken away, and add these to the fifty-eight; and you will say: a hundred and two squares are equal to fifty-eight and twenty things. Reduce them, then, to one square; so you will say: fifty and a square are equal to twenty-nine and ten things. Make the opposition with them, then. That is, you cast off twenty-nine from fifty. There remain, then, twenty-\Pg{278}one and a square, which are equal to ten things. Halve the roots, then, and five will come; multiply this by itself, and it will be twenty-five; cast off twenty-one from it, and there will remain four. Take its root, which is two. Subtract it, then, from the five things that are half of the roots, and there remains three, which is one of the two parts. Now we have brought this question to one of the six chapters, namely that a square and a number are equal to roots.

\Un{51}The sixth question: let a third of an amount be multiplied by a quarter of it, and let the amount come of it, with an increase of twenty-four. The rule for it is this: you know that, when you multiply a third of a thing by a quarter of a thing, half a sixth of a square comes, which is equal to a thing and twenty-four dragmas. Multiply, then, half a sixth of a square by twelve, so that the square may be made whole and become a complete square. And multiply also the thing and the twenty-four by twelve, and there will come to you two hundred and eighty-eight and twelve roots, which are equal to the square. Halve the roots, then, and multiply them by themselves; add this to the two hundred and eighty-eight, and all together will be three hundred and twenty-four. Then take its root, which is eighteen, and add half of the roots to it; and the amount becomes twenty-four. Now, then, we have brought this question to one of the six chapters, namely that a number and roots are equal to a square.

\Un{52}If someone asks and says: I have divided ten into two parts, and then multiplied one of them by the other, and twenty-one came; then you know already that one of the two parts of ten is a thing. Multiply it, then, by ten less a thing, \Pg{279}and say: ten less a thing by a thing are ten things less a square, which are equal to twenty-one. Restore, then, the ten things\Note{The print has \emph{decem excepta re}, “ten less a thing”; the Arabic has “the ten things”.} by the square, and add the square to the twenty-one, and say: ten things are equal to twenty-one and a square. You will halve the roots, then, and they will be five; multiply this by itself, and twenty-five will come. From this cast off twenty-one, and there remains four. Take its root, which is two, and subtract it from half of the things. There remains three, which is one of the two parts.

\Un{53}If he says: I have divided ten into two parts and multiplied each of them by itself, and I subtracted the smaller from the larger, and there remained forty; its rule will be that you multiply ten less a thing by itself, and there will come a hundred and a square less twenty things. And multiply a thing by a thing, and it will be a square. Subtract this, then, from a hundred and a square less twenty things, ⟨and there remain a hundred less twenty things,⟩ which are equal to forty. Restore, then, the hundred by the twenty, and add this to the forty. You will have, then, forty and twenty things, which will be equal to a hundred. Make the opposition with them, then: cast off forty from the hundred, and there remain sixty, which are equal to twenty things. The thing, then, is equal to three, which is one of the two parts.

\Un{54}If he says: I have divided ten into two parts, and multiplied each part by itself, and added them together, and added to them besides the difference that was between the two parts before they were multiplied by themselves, and the whole came to fifty-four; its rule is that you multiply ten less a thing by itself, and what comes will be a hundred and a square less twenty \Pg{280}things. And of the ten there remained a thing. Multiply it, then, by itself, and what comes will be a square; then add them together, and what comes will be a hundred and two squares less twenty things. Add, then, to the sum the difference that was between them, which is ten less two things. The whole of that, then, is a hundred and ten and two squares, less two things and less twenty things, which are equal to fifty-four dragmas. When, then, you restore, you will say: a hundred and ten dragmas and two squares are equal to fifty-four and twenty-two things. Reduce it, then, to one square, and say: a square and fifty-five are equal to twenty-seven dragmas and eleven things. Cast off twenty-seven, then, and there will remain a square and twenty-eight, which are equal to eleven things. Halve the things, then, and they will be five and a half. And multiply them by themselves, and they will be thirty and a quarter. From these, then, subtract twenty-eight, and take the root of what is left, which is two and a quarter; it is, then, one and a half. And subtract it from half of the roots, and there will remain four, which is one of the two parts.

\Un{55}If he says: I have divided ten into two parts, and I have divided this by that and that by this, and there came two dragmas and a sixth; the rule for this is that, when you multiply each part by itself and afterwards add them together, it will be as when one of the two parts is multiplied by the other, and then what comes is multiplied by what arises from the divisions, which is two and a sixth. Multiply, then, ten less a thing by itself, and they will be a hundred and a square less twenty things; and multiply a thing by a thing, and it will be a square. \Pg{281}Add that together, then, and you will have a hundred and two squares less twenty things. These are equal to a thing multiplied by ten less a thing, which is ten things less a square, multiplied by what comes from the two divisions, which is two and a sixth. That will be, then, twenty-one things and two thirds of a root, less two squares and a sixth, which are equal to a hundred and two squares less twenty things. Restore it, then, and add the two squares and a sixth to the hundred and two squares less twenty things. And add the twenty things that were taken away from the hundred to the twenty-one and two thirds of a root. You will have, then, a hundred and four squares and a sixth of a square, which are equal to forty-one things and two thirds of a thing. Reduce that, then, to one square. Now you know already that one square of four squares and a sixth is ⟨a fifth and⟩ a fifth of a fifth. Of all that you have, then, take a fifth and a fifth of a fifth, and you will have a square and twenty-four dragmas, which are equal to ten roots. Halve the roots, then, and multiply them by themselves, and they will be twenty-five; subtract from these the twenty-four that are with the square, and there will remain one. Take its root, which is one. Subtract this, then, from half of the roots, which is five, and there remains four, which is one of the two parts. And from this it follows that, when what comes from the division of any two things, one of which is divided by the other, is multiplied by what comes from the division of the second by the first, what comes will always be one.

\Un{56}But if he says: I have divided ten into two parts, and multiplied one of the two parts by five, and \Pg{282}divided what arose by the other; then I cast off half of what came, and added this to the part multiplied by five, and what arose is fifty dragmas; this will be the rule: that you take a thing from ten and multiply it by five. There will be, then, five things, divided by the second part, which is ten less a thing, and half of it taken. When, then, you take half of the five things, which is two and a half, that will be what you want to divide by ten less a thing. These two things and a half, then, divided by ten less a thing, are equal to fifty less five things, because he said: add this to the one of the two parts multiplied by five; the whole of it, then, is fifty. Now you know already that, when you multiply what comes to you from a division by that by which it is divided, your amount comes back. And your amount is two things and a half. Multiply, then, ten less a thing by fifty less five things, and what comes will be five hundred\Note{The print has \emph{quinquaginta}, “fifty”.} and five squares less a hundred things, which are equal to two things and a half. Reduce that, then, to one square. It will be, then, that a hundred dragmas and a square less twenty things are equal to half a thing. Restore the hundred, then, and add the twenty things to the half thing; you will have, then, a hundred dragmas and a square, which are equal to twenty things and half a thing. Halve the roots, then, and multiply them by themselves, and subtract from them a hundred, and take the root of what is left, and subtract it from half of the roots, which is ten and a quarter. And there will remain eight, which is one of the two parts.

\Un{57}If someone says to you: I have divided ten into two \Pg{283}parts and multiplied one of the two parts by itself, and what came was equal to the other part eighty-one times; this will be the rule: that you say: ten less a thing by itself becomes a hundred and a square less twenty things, which are equal to eighty-one things. Restore the hundred, then, and add the twenty roots to the eighty-one. It will be, then, that a hundred and a square will be equal to a hundred roots and one root. Halve the roots, then, and they will be fifty and a half. Multiply them by themselves, and they will be two thousand five hundred and fifty and a quarter. Subtract a hundred from these, and there will remain two thousand four hundred and fifty and a quarter. Take its root, then, which is forty-nine and a half, and subtract it from half of the roots, which is fifty and a half; and there will remain one, which is one of the two parts.

\Un{58}If someone says: there are two amounts between which there are two dragmas; I divided the smaller of them by the larger, and there came from the division a half; say, then: a thing and two dragmas by a half, which is what comes from the division, is half a thing and a dragma, which are equal to a thing. Cast off, then, half a thing with the half, and there remains a dragma, which is equal to half a thing. Double it, then, and say that the thing is two dragmas, and the other amount is four.

\Un{59}If he says to you: I have divided ten into two parts, then multiplied one of them by the other, and after that divided what arose from the multiplication by the difference that was between the two parts before the one was multiplied by the other, and there came five and a quarter; its rule will be that you take a thing from ten, \Pg{284}and there will remain ten less a thing. Multiply the one, then, by the other, and they will be ten roots less a square. And this is what comes from the multiplication of one of them by the other. Then divide it by the difference that is between them, which is ten less two things. There comes, then, five and a quarter. When, then, you multiply five and a quarter by ten less two things, there will come of it the amount that was multiplied, which is ten things less a square. Multiply, then, five and a quarter by ten less two things, and what comes will be fifty-two dragmas and a half less ten roots and a half, which are equal to ten roots less a square. Restore, then, the fifty-two and a half by the ten roots and a half, and add these to the ten roots less a square; then restore these by the square, and add the square to the fifty-two and a half; and you will have twenty roots and a half, which are equal to fifty-two dragmas and a half and a square. You will work with them, then, according to what we laid down at the beginning of the book, if God wills.

\Un{60}If someone says to you: there is a square of which four roots, multiplied by five of its roots, give back twice the square, and increase on this by thirty-six dragmas; this is the rule: that, when you multiply four roots ⟨by five roots⟩, they become twenty squares, which are equal to two squares and thirty-six dragmas. Cast off, then, from the twenty squares two squares with the two squares; so there remain eighteen squares, which are equal to thirty-six. Divide, then, thirty-six by eighteen, and there will come two, which is the square.

\Un{61}If he says: there is an amount from which, if a third and three \Pg{285}dragmas are taken away, and afterwards what remains is multiplied by itself, the amount will come back; its rule will be that, when you have cast off the third and the three dragmas, there will remain two thirds of it less three dragmas, which is the root. Multiply, then, two thirds of a thing (that is, of the amount) less three dragmas by itself. Two thirds multiplied by two thirds become four ninths of a square. And three dragmas taken away, by two thirds of a thing, are two roots; and again three taken away, by two thirds, make two roots; and three by three become nine dragmas. They are, then, four ninths of a square and nine dragmas less four roots, which are equal to a root. Add the four roots, then, to the root, and they will be five roots, which will be equal to four ninths of a square and nine dragmas. When, then, you want to multiply the four ninths until you make your square whole again, multiply all the four ⟨ninths⟩ by two and a quarter, and multiply the nine by two and a quarter, and they will be twenty dragmas and a quarter. And multiply the five roots by two and a quarter, and they will be eleven things and a quarter. Do with them, then, as in what I told you of the halving of the roots, if God wills.

\Un{62}If he says: a dragma and a half was divided between a man and part of a man, and twice as much came to the man as falls to the part; its rule will be that you say: a man and a part is one and a thing. It is, then, as if he said: a dragma and a half is divided by a dragma and a thing, and there come to the dragma two things. Multiply, then, two things by a dragma and a thing, and there will come two squares and two things, which are equal to a dragma and a half. Reduce them to one square. That is, take from every thing its \Pg{286}half, and say: a square and a thing are equal to three quarters of a dragma. Make the opposition with them, then, according to what I have shown you.

\Un{63}If he says to you: I divided a dragma among men, and a thing came to them; then I added a man to them, and afterwards divided the dragma among them, and there came to them less than from the first division, by a sixth of one dragma; its consideration will be that you multiply the first men by the diminution that is between them, then multiply what arises by what is between the first men and the last; and so your amount will come.\Note{The Latin is shortened here. The Arabic says: multiply the number of the first men by the diminution between them, then what arises by the number of the later men, then divide what arises by the difference between the first men and the later; the sum that you divided comes out.} Multiply, then, the number of the first men, which is a thing, by the sixth that is between them, and it will be a sixth of a root. Then multiply that by the number of the later men, which is a thing and one. It will be, then, that a sixth of a square and a sixth of a root, divided by a dragma, is equal to a dragma. Make that whole again, then: multiply it by six, and what you will have will be a square and a root; and multiply the dragma by six, and they will be six dragmas. A square and a root, then, are equal to six dragmas. Halve the roots, then, and multiply them by themselves, and add them to the six, and take the root of what arises, and subtract from it half of the root. What remains, then, is the number of the first men, who are two men.

\ChHead{H64}{Chapter on the Agreements of Merchants}{Chapter on the Agreements of Merchants}{Agreements of merchants}
\Un{64}Know that the agreements that men make in business, in buying and selling, in exchange, in hire and in the rest, go in two \Pg{287}ways, with four numbers that the asker names. These are the price and the thing priced as laid down, and the price and the thing priced of the one who asks. The number that is the thing priced as laid down is opposed to the number that is the price of the one who asks. And the number that is the price as laid down is opposed to the number that is the thing priced of the one who asks. Of these four numbers three are always manifest and known, and one is unknown; it is the one that is marked in the speaker's words by “how much”, and about which the asker asks. The rule is this, that you consider the three manifest numbers. For it cannot be but that there are two of them each of which is opposed to its fellow. Multiply, then, the two apparent opposed numbers, the one by the other, and divide what comes by the remaining number, to which the unknown number is opposed. What comes, then, is the unknown number for which the asker asks; and it is opposed to the number by which the division is made.

\Un{65}An example of this, according to the first of their ways, is that the asker asks and says: ten cafizes\Note{\emph{Cafficii}: the Arabic \emph{qafīz}, a measure of capacity.} are for six dragmas; how many, then, will come to you for four dragmas? His words “ten cafizes” are the number of the thing priced as laid down; and his words “six dragmas” are the number of the price as laid down. And his words “how much falls to you” are the unknown number of the thing priced of the one who asks. And his words “for four dragmas” are the number that is the price of the one who asks. The number of the thing priced, then, which \Pg{288}⟨is ten as laid down, is opposed to the number of the price⟩ of the one who asks, which is four dragmas. Multiply ten by four, then, which are opposed and manifest, and they will be forty; divide this by the other manifest number, which is the price as laid down, that is, six dragmas. It will be, then, six and two thirds, which is the unknown number, the speaker's “how much”. For this is the thing priced of the one who asks, and it is opposed to six, which is the price as laid down.

\Un{66}The second way is when someone says: ten are for eight; how much is the price of four? or perhaps he says: four of them, of what price are they? Ten, then, is the number of the thing priced as laid down. And it is opposed to the number of the unknown price, which is marked by his word “how much”; and eight is the number that is the price as laid down. For it is opposed to the manifest number of the thing priced, which is four. Multiply, then, the two manifest and opposed numbers, the one by the other, that is, four by eight, and they will be thirty-two. And divide what comes by the other manifest number, which is that of the thing priced, and is ten. What comes, then, will be three and a fifth, which is the number that is the price.\Note{The print has \emph{appretiatum}, “the thing priced”; what is found is the price.} And it is opposed to the ten by which the division was made. And in the same way will go all agreements of business and their rules.

\Un{67}If someone inquiring asks and says: I hired a workman by the month for ten dragmas, and he worked six days; how much, then, fell to him? Now you know already that six days \Pg{289}are a fifth of the month, and that what falls to him of the dragmas is according to the quantity of the month that he worked. The rule for it is that the month is thirty days, which is the thing priced as laid down, and his word “ten” is the price as laid down. His words “six days” are the thing priced of the one who asks, and his words “how much fell to him” are the price of the one who asks. Multiply, then, the price as laid down, which is ten, by the thing priced of the one who asks, which is opposed to it and is six, and there will come sixty. Divide this, then, by thirty, which is the number that is the thing priced as laid down. It will be, then, two dragmas, which is the price of the one who asks. And so is everything in which men agree with one another in business, in exchange, in measuring and in weighing.

\ShHead{H68}{This Book Is Finished Here. In Another, However, I Found the Following Placed Among What Is Written Above.}{This Book Is Finished Here. In Another, However, I Found the Following Placed Among What Is Written Above.}{Further questions}
\Un{68}If someone says to you: I have divided ten into two parts, and multiplied one of the two parts by itself, and what came was equal to the other eighty-one times; its rule will be that you say: ten less a thing by itself becomes a hundred and a square less twenty things, which are equal to eighty-one things. Restore the hundred, then, and add the twenty roots to the eighty-one, and there will be a hundred and a square, which will be equal to a hundred and one roots. You will halve the roots, then, and they will be fifty and a half. \Pg{290}Multiply them, then, by themselves, and they will be two thousand five hundred and fifty and a quarter. Subtract a hundred from these, and there will remain two thousand four hundred and fifty and a quarter. Take the root of this, which is forty-nine and a half, and subtract it from half of the roots, which is fifty and a half; and there will remain one, which is one of the two parts.

\Un{69}If someone says: I have divided ten into two parts, and multiplied one of the two parts by ten and the other by itself, and they were equal; this will be the rule: that you multiply a thing by ten, and it will be ten roots; then multiply ten less a thing by itself, and they will be a hundred and a square less twenty things, which are equal to ten roots. Make the opposition with them, then.

\Un{70}If he says: two thirds of a fifth of a square are equal to a seventh of its root; the whole root is equal to four fifths of the square and two thirds of its fifth, which is fourteen parts of fifteen; the rule for this will be that you multiply two thirds of a fifth by seven, so that the root may be completed; and two thirds of a fifth are two parts of fifteen. Multiply, then, fifteen by itself, and they will be two hundred and twenty-five; and fourteen by itself, and they will be a hundred and ninety-six. Take, then, from the two hundred and twenty-five two thirds of its fifth, which is thirty, the part of fifteen; divide this by the seventh taken from the hundred and ninety-six, which is twenty-eight; and there will come one and a fourteenth of one, which is half a seventh. So much is the root of the square.

\Un{71}If he says: I multiplied an amount by four times itself, and there came twenty; its rule will be \Pg{291}that, when you multiply it by itself, five comes. For it is the root of five.

\Un{72}If he says: there is an amount that I multiplied by its third, and ten came; its consideration will be that, when you multiply it by itself, thirty comes. Say, then, that the amount is the root of thirty.

\Un{73}If he says: there is an amount that I multiplied by four times itself, and a third of the first amount came; its rule will be that, if you multiply it by twelve times itself, what comes will be equal to the amount; that is, half a sixth by a third.\Note{The amount is a twelfth, and four times it a third; a twelfth by a third is a thirty-sixth, the third of the amount. The Arabic has the same words.}

\Un{74}If he says: there is a square that I multiplied by its root, and three times the first square came; its consideration will be that, when you multiply the root of the square by a third of it, the square comes. Say, then, that a third of this square is its root. And it is nine.

\Un{75}If he says: there is a square of which I multiplied three roots by four of its roots, and there came the square and an increase of forty-four; the rule for this will be: when you multiply four roots by three roots, they become twelve squares, which are equal to the square and forty-four dragmas. From the twelve squares, then, cast off one square; there remain, then, eleven squares, equal to forty-four. Divide forty-four, therefore, by eleven, and there will come one square, which is four.

\Un{76}And likewise if he says: there is a square whose root, multiplied by four of its roots, gives back three times the square and an increase of fifty dragmas; its \Pg{292}rule will be that one root multiplied by four roots makes four squares, which are equal to three times the square of that root and fifty dragmas. Cast off, then, three squares from the four squares, and there will remain a square, which will be equal to fifty dragmas. For this is the square. When, then, you multiply the root of fifty by four roots of fifty, there will come three times the square and an increase of fifty dragmas.

\Un{77}If he says to you: there is a square to which I added twenty dragmas, and what came was equal to twelve roots of the square; its rule will be that you say that a square and twenty are equal to twelve roots. Halve the roots, then, and multiply them by themselves, and subtract from them the twenty dragmas, and take the root of what remains. Subtract this, then, from half of the roots, which is six. What remains, then, is the root of the square, which is two; and the square is four.

\Un{78}If he says: I multiplied a third of an amount by a quarter of it, and the amount came back; its rule will be: when you multiply a third of a thing by a quarter of a thing, there comes half a sixth of a square, which is equal to a thing. The square, then, is twelve things, and this is the amount.\Note{The amount is twelve: a twelfth of the square of the thing is equal to the thing.}

\Un{79}If he says to you: there is an amount of which I multiplied a third and a dragma by a quarter of it and two dragmas, and there came back the amount and an increase of thirteen dragmas; its consideration will be that you multiply a third of a thing by a quarter of a thing, and there will come half a sixth of a square; and a dragma by a quarter of a thing, and there will come a quarter of a thing; and two dragmas by a third of a thing, and there will come two thirds of a thing; and a dragma by two dragmas, and they will be two \Pg{293}dragmas. All that, then, will be half a sixth of a square and two dragmas and eleven twelfths of a root, which are equal to a root and thirteen dragmas. Cast off, then, two dragmas from the thirteen, and there will remain eleven. And cast off the eleven parts from the root, and there will remain half a sixth of a root and eleven dragmas, which are equal to half a sixth of a square. Make this whole again, then; that is, multiply it by twelve, and multiply all that is with it by twelve. It will come, then, that a square is equal to a hundred and thirty-two dragmas and a root. Make the opposition with them, then.

\Un{80}If he says: there is an amount of which I cast off a third and a quarter, and four dragmas besides, and I multiplied what remained by itself, and what came was equal to the amount with an increase of twelve dragmas; the rule for this will be that you take a thing and take away a third and a quarter from it, and there will remain five twelfths of a thing. And subtract four dragmas from them, and there will remain five twelfths of a thing less four dragmas. Multiply these, then, by themselves. The five parts multiplied by themselves will be, then, twenty-five hundred-and-forty-fourths of a square. After this multiply the four dragmas taken away by the five twelfths of a thing, twice, and they will be forty parts, of which every twelve are one thing; and the four dragmas taken away by the four become sixteen dragmas added; and the forty parts become three roots and a third of a root taken away. There will come to you, then, twenty-five hundred-and-forty-fourths of a square and sixteen dragmas, less three roots and a third, which are equal to a root \Pg{294}and twelve dragmas. Make the opposition with them, then: cast off twelve from sixteen, and there remain four dragmas; and add the three roots and a third of a root, and there will come to you four roots and a third of a root, which are equal to twenty-five hundred-and-forty-fourths of a square and four dragmas. You must, then, make your square whole again. Multiply it, therefore, by five and nineteen twenty-fifths, until it is made whole; and multiply the four dragmas by five and nineteen twenty-fifths. They will be, then, twenty-three dragmas and a twenty-fifth part. And multiply the four roots and a third by five and nineteen twenty-fifths. They will be, then, twenty-four roots and twenty-four twenty-fifths of a root. Halve the roots, then. They will be, then, twelve roots and twelve twenty-fifths. Multiply them, then, by themselves, and they will be a hundred and fifty-five and four hundred and sixty-nine six-hundred-and-twenty-fifths. Subtract from them, then, the twenty-three and a twenty-fifth part that is with the square, and there will remain a hundred and thirty-two and four hundred and forty-four six-hundred-and-twenty-fifths. Take the root of this, which is eleven and thirteen twenty-fifths. Add this, then, to half of the roots, which is twelve and twelve twenty-fifths. That will be, then, twenty-four, which is the amount that you seek.

\Un{81}If he says: there is an amount that I multiplied by its two thirds, and five came; its consideration will be that you multiply some thing by two thirds of the thing, \Pg{295}and two thirds of a square are equal to five. Make this whole again, then, by the equal of its half, and add to the five its half, and you will have a square equal to seven and a half. Its root, then, is the thing that you will multiply by its two thirds, and five will come.

\Un{82}If he says to you: there are two amounts between which there are two dragmas; I divided the smaller of them by the larger, and there came from the division a half; its rule will be that you multiply a thing and two dragmas by what came from the division, which is a half, and what comes will be half a thing and a dragma, which are equal to a thing. Cast off, then, the half with the half, and there remains a dragma, which is equal to half a thing. Double them. You will have, then, a thing that is equal to two dragmas, and it is one of the two amounts. And the other amount is four.

\Un{83}If he says: I multiplied a square by three ⟨of its⟩ roots, and there came five times the square; this is as if he had said: I multiplied a square by its root, and what came was equal to the square and two thirds of it. The root, then, ⟨is a dragma and two thirds,⟩ and the square is two dragmas and seven ninths.

\Un{84}If he says to you: there is a square of which I cast off a third, and then multiplied what was left by three roots of the first square, and the first square came back; its rule will be: when you multiply the whole square, before its third is cast off, by its three roots, there comes a square and a half, because two thirds of it multiplied by its three roots make the square. The whole of it, then, multiplied by its three roots, is a square and a half. \Pg{296}The whole of it, then, multiplied by one root, gives back half of the square. The root of the square, then, is a half. And the square is a quarter. Two thirds of the square, then, are a sixth. And three roots of the square are a dragma and a half. Whenever, then, you multiply a sixth by a dragma and a half, there comes a quarter, which is your square.

\Un{85}But if he says: there is a square from which I took away four roots, and then I took a third of what was left, and it was equal to the four roots; the square, then, is two hundred and fifty-six; its rule will be this. Since you know that a third of what remains is equal to its four roots, what remains is likewise equal to twelve roots. Add, then, the four roots that you took away before, and it will be sixteen roots. For this is the root of the square.

\Un{86}If he says: there is a square from which I cast off its root, and I added to the root the root of what remained, and what came was two dragmas; then this root of the square and the root of what remained were equal to two dragmas. Cast off, then, the root of the square from the two dragmas. There will be, therefore, two dragmas less a root, multiplied by itself: four dragmas and a square less four roots, which are equal to the square less a root. Make the opposition with them, then. And so there are a square and four dragmas, which are equal to a square and three roots. Cast off, then, square with square, and there will remain three roots equal to four dragmas. The root, then, is equal to a dragma and a third, and the square is a dragma and seven ninths of one dragma.

\Un{87}If he says: there is a square from which I cast off three of its roots, and then multiplied what was left by itself, and \Pg{297}the square came. Now you know, then, that what remains is a root too, and that the square is four roots; and it is sixteen dragmas.

\Un{88}If someone says to you: I multiplied an amount by its two thirds, and five came; its rule will be: when you multiply it by itself, seven and a half comes. Multiply, then, by two thirds of the root of seven and a half; that is, you multiply two thirds by two thirds, and there will come four ninths. Four ninths, then, multiplied by seven and a half are three and a third. The root of three and a third, then, is two thirds of the root of seven and a half. Multiply, then, three and a third by seven and a half, and there will come twenty-five dragmas, whose root is five.

\renewcommand{\BkPre}{}
\OpenWork{rk}{Ruska 1917}{de,en}\Enter{de}{en}\pagestyle{text}\thispagestyle{textfirst}
\GermanHyphens
\LangTitle{DEUTSCHER TEXT}{Zur ältesten arabischen Algebra und Rechenkunst}{von Julius Ruska in Heidelberg. Eingegangen am 14.\ Juli 1916, vorgelegt von C.~Bezold}{Ruska: Zur \80\344ltesten arabischen Algebra, German}
{\small\noindent Sitzungsberichte der Heidelberger Akademie der Wissenschaften, Stiftung Heinrich Lanz, Philosophisch-historische Klasse, Jahrgang 1917, 2.\ Abhandlung. Heidelberg, Carl Winter’s Universitätsbuchhandlung, 1917.\par}\medskip
\Pg{3}Daß die Mathematik bei den \emph{Arabern} aus indischen und griechischen Quellen zusammengeflossen ist und vielfach durch Perser, Syrer und Juden in den Strom des geistigen Lebens eingeführt wurde, ist eine Tatsache, die sich ebenso deutlich aus dem Inhalt der arabischen Schriften und der literarischen Überlieferung ergibt, wie sie der geschichtlichen Lagerung der islamischen Gesamtkultur entspricht. Schwierigeren Fragen stehen wir aber alsbald gegenüber, wenn wir diese allgemein anerkannte Abhängigkeit auf bestimmte Quellen zurückführen wollen, wenn wir die auf lange Strecken verschütteten Rinnsale aufzudecken versuchen, in denen die Zufuhr des fremden Stoffes sich vollzog, und wenn wir eine Entscheidung darüber treffen sollen, ob ein bestimmtes Wissen seine Form schon auf dem Weg zur Sammelstelle erhalten hat oder erst dem arabischen Einfluß seine Gestaltung verdankt. Die Schwierigkeiten wachsen, wenn sich Urteile über solche Dinge nicht auf die Quellen erster Hand, sondern auf Übersetzungen und Bearbeitungen stützen, die den Charakter des Originalwerks verwischt haben und vielfach schon von persönlicher Stellungnahme bestimmt sind. Die Versuchung, moderne Ausdrucksweisen und Auffassungen in ältere Werke hineinzutragen oder ihren Inhalt nach modernen Maßstäben zu beurteilen, liegt auf mathematischem Gebiet besonders nahe, da ungewohnte Form und Umständlichkeit der Darstellung Hindernisse raschen Verständnisses sind und es dem Mathematiker gewöhnlich mehr auf den Inhalt, als auf die Form der Erkenntnisse ankommt.

Für alle Untersuchungen, die die \emph{Form} der Darstellung betreffen, also für die ganze Geschichte der Terminologie, wird man daher immer wieder auf die Originalquellen zurückgehen müssen, um zu neuen oder gesicherteren Ergebnissen zu gelangen.

Eine erneute Untersuchung der ältesten arabischen Algebra schien besonders aussichtsvoll, nachdem sich bei einem flüchtigen Vergleich herausgestellt hatte, daß die von \textsc{Fr. Rosen} 1831 dem \Pg{4}Text der Algebra des Muḥammad b. Mūsā al-Ḫwārazmī\Note{Man kann eine ganze Musterkarte von Umschreibungen dieses Namens zusammenstellen; so schreibt \textsc{Colebrooke} (1817) Khuwárezmí, \textsc{Rosen} (1831) of Khowarezm, \textsc{Woepcke} (1863) Alkhârizmî, \textsc{Marre} (1865) Al Khârezm, \textsc{Rodet} (1878) Al-Khârizmi, \textsc{Hankel} (1874) al Ḫovârezmî, \textsc{Cantor} (1880) Alchwarizmî, \textsc{van Vloten} (1895) Al-Khowarezmi, \textsc{Suter} (1900) el-Chowâresmî oder Chwâresmî, \textsc{Björnbo} (1905) Alkwarizmi, \textsc{Wiedemann} (1906) al Chârizmî, \textsc{Bosmans} (1906) El-Chowārizmī, \textsc{Karpinski} (1910) Al-Khowarizmi, \textsc{Smith} (1911) Al-Khowārazmī, \textsc{Eneström} Alkhwarizmi und Alkwarismi. Dazu kommen die alten Formen Alchoarismi in der Übersetzung des Gerhard von Cremona, Alghuarizim, Alguarizin, Algaurizm, Algaurizin in den Handschriften der Übersetzung des Robert Castrensis (Bibl. Math. 3. F., Bd. 11, 1910/11, S. 130; die Formen mit \emph{in} und \emph{im} sind offenbar aus den Formen mit \emph{m} und \emph{mi} entstanden, die mit \emph{au} aus \emph{ua}), Alghoarismi, Algoarismi, Algorismi in der Pratica Arismetrice des Johannes Hispalensis, Algoritmi im Traktat de numero Indorum. Volkstümliche Weiterbildung führt von Algorismus zu \emph{augorisme} und \emph{augrim} (\textsc{Smith-Karpinski}, The hindu-arabic numerals, Boston 1911, S. 120, 121).\NPar Alle Formen mit Khwa- und Chwa- beruhen auf buchstäblicher Umschreibung der Zeichengruppe \AR{خوا}, die der persischen Sprache eigentümlich ist und etwa \emph{khō} gesprochen wird (vgl. \Gr{Χωρασμία}, \Gr{Χοράσμιοι}). Da der zweite Vokal von \AR{خوارزم} Ḫwārazm nach \textsc{Vullers} (S. 736) ein Fatḥa ist, lautet die genaue Umschreibung der Nisbe al-Ḫwārazmī oder Alḫwārazmī. Die Wiedergabe von \AR{خ} durch k, von \AR{ز} durch s ist falsch, die Umschreibung von \AR{خ} durch ch oder kh ist nicht eindeutig genug, der allgemeinen Verwendung von Ḫ und ḫ stehen typographische Schwierigkeiten gegenüber. Man vermeidet diese und andere Klippen, wenn man \textsc{Rosen} folgend den Verfasser Muḥammad b. Mūsā nennt. Will man die geschichtlichen Zusammenhänge betonen, so wird man besser Algoritmi oder Algorithmus schreiben, wie man auch Averroes statt Ibn Rušd sagt. So wenig wir das Wort Averroismus durch Ibnrušdismus ersetzen können, so wenig ist die moderne Umschreibung Alḫwārazmī geeignet, die Erinnerung an die Algorithmiker lebendig zu erhalten.} beigefügte Übersetzung nicht den Wortlaut wiedergibt, sondern sich ziemlich große Freiheiten gestattet. Sie schien auch darum erwünscht, weil über die Grundlagen der arabischen Algebra so viele entgegengesetzte und sich ausschließende Ansichten geäußert worden sind, daß von einer Erschöpfung des Gegenstandes noch immer nicht gesprochen werden kann. Im weiteren Verlauf der Arbeit stellte sich dann die Notwendigkeit heraus, auch andere Texte und Übersetzungen in den Bereich der Untersuchung zu ziehen, und so ist schließlich eine Reihe von mehr oder minder zusammenhängenden Einzelbeiträgen zur Geschichte der älteren arabischen Mathematik entstanden. Das beigegebene Register wird die Aufsuchung bestimmter Gegenstände der Untersuchungen erleichtern.

\ChHead{H1}{I. Der Titel der Algebra des Muḥammad b. Mūsā}{I. Der Titel der Algebra des Mu\9036\045ammad b. M\81\153s\81\001}{I. Titel der Algebra}
\Pg{5}Erwähnte Muḥammad b. Mūsā nicht selbst in der Einleitung zu seiner „Algebra“ die Gegenstände, von denen er zu handeln beabsichtigt, so könnte man versucht sein, das uns erhaltene Werk als willkürliche Zusammenfügung von zwei oder drei ursprünglich getrennten Schriften anzusehen. Sein Inhalt entspricht aber durchaus dem, was der Verfasser als seine Absicht bezeichnet:

\ArPar{على ان الّفت من حساب الجبر والمقابلة كتابا مختصرا حاصرا للطيف الحساب وجليله لما يلزم الناس من الحاجة اليه فى موارثتهم ووصاتهم وفى مقاسماتهم )مقاسمتهم \LR{\textsc{Rosen}}( واحكامهم وتجاراتهم وفى جميع ما يتعاملون به بينهم من مساحة الارضين وكرى الانهار والهندسة وغير ذلك من وجوهه وفنونه}
\noindent „ein kurzgefaßtes Buch zu schreiben von dem Rechenverfahren der Ergänzung und Ausgleichung (\emph{ḥisāb alǵabr walmuḳābalah}) mit Beschränkung auf das Anmutige und Hochgeschätzte\Note{\textsc{Rosen} \GoX{ro-en-3}{S. 3}: confining it to what is \emph{easiest} and \emph{most useful} in arithmetic; \AR{لطيف} heißt aber weder „leicht“, noch \AR{جليل} „nützlich“. Es ist merkwürdig, wie sehr die deutsche Algebra des \textsc{Chr. Rudolff} von Jauer (1525) in ihrem Titel an diese Empfehlung anklingt: „Behend vnnd hübsch Rechnung durch die kunstreichen regeln Algebre, so gemeincklich die Coß genannt werden. Darinnen alles so treülich an tag gegeben, das auch allein auß vleißigem Lesen on allen mündtlichē unterricht mag begriffen werden... Einem jeden liebhaber dieser Kunst lustig und ergeßlich...“} des Rechenverfahrens für das, was die Leute fortwährend notwendig brauchen bei ihren Erbschaften und ihren Vermächtnissen und bei ihren Teilungen und ihren Prozeßbescheiden und ihren Handelsgeschäften und bei allem, womit sie sich gegenseitig befassen\Note{\textsc{Rosen} zieht diesen Satzteil zum Vorausgehenden und fährt mit „\emph{or where the measuring} ...“ weiter.} von der Ausmessung der Ländereien und der Herstellung der Kanäle und der Geometrie und anderm dergleichen nach seinen Gesichtspunkten und Arten.“

Wollten wir den Ausdruck \AR{الّفت} pressen, der ursprünglich die Sammlung und Vereinigung mehrerer Teile eines Dings, ja sogar „the putting many things into such a state \emph{that one name becomes applicable to them}, whether there be to some of the parts a relation to others by precedence and sequence, or not“ bedeutet (\textsc{Lane} Bd. I, S. 80), so könnten wir darin den Hinweis erblicken, daß das Werk ein Auszug aus verschiedenen Quellen ist. Der Verfasser gibt selbst nirgends eine Andeutung, woher er seinen Stoff hat, und \Pg{6}wieweit ihm persönlich ein Verdienst an der Prägung zukommt. Halten wir uns gegenwärtig, daß er sich als Astronom anerkanntermaßen auf indische Wissenschaft stützte und auch ein Buch über das indische Rechnen verfaßte, so ist die Richtung angegeben, in der man \emph{zunächst} zu suchen hat. Bevor wir uns aber den Untersuchungen zuwenden, die seit \textsc{Colebrooke} darüber veröffentlicht sind, muß der Titel und die Gesamtanlage des Buches etwas genauer betrachtet werden.

Man hat immer wieder dem Erstaunen Ausdruck gegeben, daß Muḥammad b. Mūsā seinem Werk einen Titel gegeben habe, den er nicht erklärt, und daß er dafür zwei Operationen ausgewählt habe, die in dem „eigentlich theoretischen Teile“ seines Buches gar nicht vorkommen.\Note{\textsc{M. Cantor}, Vorlesungen über Gesch. d. Math. I³, 1907, S. 719.} Ich glaube, man hat sich das Verständnis dieser Tatsachen ganz unnötig erschwert, indem man das Buch nicht historisch mit den „Augen des Verfassers“ (\textsc{Cantor} a. a. O. S. 728), sondern ohne Rücksicht auf den Gesamtinhalt nur nach den wenigen theoretischen Kapiteln am Anfang beurteilte, die den Geschichtschreiber der Mathematik besonders interessieren.

Schon \textsc{H. Hankel} hat mit dieser Verschiebung des Tatbestandes den Anfang gemacht, indem er zwar den Inhalt des ersten Teils der Algebra ganz zutreffend kennzeichnet, die geometrischen Kapitel aber davon loslöst und von dem Rest des Werkes bemerkt, daß die dort behandelten Aufgaben über Erbteilungen von keinem wissenschaftlichen Interesse seien, wenn sie auch für Mohammedaner praktisch von größtem Werte waren.\Note{\textsc{H. Hankel}, Zur Geschichte der Mathematik in Alterthum und Mittelalter, Leipzig 1874, S. 260.} Was weiter darüber gesagt wird, geht auf zwei Fußnoten \textsc{Rosens} (a. a. O. S. \GoX{ro-en-91}{91}, \GoX{ro-en-133}{133}) zurück. \textsc{Cantor} hat dann nach \textsc{A. v. Kremers} Culturgeschichte des Orients noch einige Sätze hinzugefügt und auch auf die Ausführungen von Ibn Ḫaldūn und Ḥāǵǵī Ḫalīfa über Erbteilungswissenschaft hingewiesen.\Note{Es sollte S. 729 nicht \emph{al farāʾiḍ}, sondern \emph{ʿilm alfarāʾiḍ} heißen; der Ausdruck wäre nicht mit „gesetzlich festgestellte Bedingung“, sondern, wie in Ḥāǵǵī Ḫalīfa IV, S. 393, mit „doctrina hereditates dividendi“, noch kürzer mit „Erbrecht“ zu übersetzen.} Dieser Abschnitt der Algebra ist nach \textsc{Cantor} „arabisch durch und durch“ und als Grundlage zahlreicher späterer Schriften zu betrachten, die von den Erbteilungen und den dabei vorkommenden Rechnungen ausschließlich handeln. Proben dieser Rechenpraxis \Pg{7}sind leider nicht mitgeteilt, und so ist es nicht verwunderlich, daß die jüngste Darstellung dieser Dinge auf eine Häufung von Mißverständnissen hinausläuft.\Note{\textsc{S. Günther}, Geschichte der Mathematik, Leipzig 1908, S. 204: „Die sehr in Einzelheiten sich verlierenden \emph{Erörterungen} Mohammeds über juristische Arithmetik, bei denen zumal die Erbteilung eine Rolle spielt, müssen sich hier mit bloßer Erwähnung begnügen. Sie waren zweifelsohne für den Kadi und Anwalt von großem Werte und dienen noch im XIV. Jahrhundert dem Ibn Chaldûn, im XVII. dem Hadschî Chalfa als Anhaltspunkt für \emph{eigene Betätigung} auf dem Felde der Mathesis forensis.“}

Es wird weiter unten auf Einzelheiten zurückzukommen sein. Auf dieser Stufe der Untersuchung genügt es, die Tatsache festzuhalten, daß Muḥammad b. Mūsā eine „Algebra“ in unserem Sinne nicht schreiben wollte, noch geschrieben hat. Sein Buch will weiter nichts sein als eine auf zahlreiche ausgeführte Musterbeispiele gestützte \emph{Einführung in das angewandte Rechnen}. Ob es diesen in der Einleitung ausgesprochenen Zweck, zur Lösung von Aufgaben aus dem Gebiet des bürgerlichen Rechnens und der Flächen- und Körperberechnung anzuleiten, nach unseren Ansprüchen ganz erreicht, ist hier nicht zu erörtern; wohl aber sind wir die Antwort auf die Frage schuldig, wie der Verfasser dazu kam, seinem Werk einen angeblich so unverständlichen Titel zu geben.

Wenn wir \textsc{Günther} glauben sollen, wüßte man erst „späteren Berichten zufolge“, daß eine Gleichung für \emph{eingerichtet} galt, wenn auf beiden Seiten ausschließlich positive Glieder standen, während das Wort \emph{Gegenüberstellung} dem Weglassen gleicher Größen links und rechts entsprach. Auch \textsc{Cantor} (I³, S. 719) und \textsc{Hankel} (S. 260, Note ∗∗) berufen sich auf die Erklärungen späterer arabischer Schriftsteller, und wer will, kann bei \textsc{Rosen} (\GoX{ro-en-180}{S. 180 ff.}) oder \textsc{Nesselmann} (Die Algebra der Griechen, S. 40 ff.) Text und Übersetzung von Originalstellen nachlesen, in denen eine Erklärung der Ausdrücke \emph{alǵabr} und \emph{almuḳābalah} gegeben wird. Kein Zweifel kann darüber bestehen, daß die verschiedenen \emph{Übersetzungen} der beiden Termini eine klare Vorstellung von ihrem mathematischen Sinn nicht zu geben vermögen. \emph{Restauratio et oppositio} ist ein ebenso unklares Begriffspaar wie \emph{restoring and comparing} (\textsc{Colebrooke}) oder \emph{completion and reduction} (\textsc{Rosen}), \emph{Wiederherstellung und Gegenüberstellung} (\textsc{Cantor}) oder \emph{Ergänzung und Ausgleichung}, wie ich oben übersetzt habe. Gestehen wir aber dem Autor zu, daß wir ihn ganz gelesen haben müssen, ehe wir ihn kritisieren, so bekommen wir ein wesentlich anderes Bild. Wir begegnen den beiden Ausdrücken \Pg{8}zuerst wieder da, wo der Verfasser ausführt, daß bei dem \emph{ḥisāb alǵabr walmuḳābalah} \emph{drei Arten von Zahlen} vorkommen, die als \AR{جذور} \emph{ǵuḏūr} d. i. \emph{Wurzeln}, \AR{اموال} \emph{amwāl} d. i. \emph{Vermögen}, und \AR{عدد مفرد} \emph{ʿadad mufrad} d. i. \emph{alleinstehende Zahl} bezeichnet werden.\Note{Ich gebe die Termini auch in Umschrift, weil die Leser, die sich für Geschichte der Mathematik interessieren, mit der arabischen Schrift und Sprache nur ausnahmsweise Bescheid wissen. In den arabischen Zitaten beschränke ich mich auf den Konsonantentext, soweit nicht besondere Gründe die Beifügung der Vokale oder anderer Lesezeichen notwendig machen. — Das Wort \emph{ǵuḏūr} ist der Plural von \emph{ǵiḏr}, \emph{amwāl} der Plural von \emph{māl}, \emph{mufrad} kommt von \emph{farada}, \emph{farida}, abgesondert sein, allein sein, einzig sein, einfach sein. Aus der letzten Bedeutung erklärt sich der numerus \emph{simplex} der lateinischen Übersetzung (\textsc{Libri}, Histoire des Sciences Mathématiques en Italie, 1838, \GoX{ge-la-254}{S. 254}); besser wäre numerus \emph{absolutus} gewesen.} Hieraus ist noch nichts zu entnehmen. Aber schon \GoA{15}{Seite 15}, am Schluß des theoretischen Teils, der die sechs Normalformen der Gleichungen behandelt, wird dem Leser gesagt, \emph{daß jede andere Gleichung durch das Verfahren der Ergänzung und Ausgleichung auf eine der sechs Normalformen gebracht werden kann}:

\ArPar{ووجدنا كل ما يعمل به من حساب الجبر والمقابلة لا بد ان يخرجك الى احد الابواب الستة التى وصفت فى كتابى}
\noindent Der Hinweis wird \GoA{25}{S. 25} in der Einleitung zu dem „Kapitel von den sechs Fragen“ wiederholt, an der Stelle also, wo der Verfasser zu den „Textaufgaben“ übergeht, deren Ansatz erst noch auf die eine oder andere der Normalformen gebracht werden muß. Im ersten Beispiel, das in unserer Schreibweise zum Ansatz $x^2=40x-4x^2$ führt, kommt nur «Ergänzung» vor. Nachdem der Ansatz abgeleitet ist, wird das Ergebnis ausdrücklich zusammengefaßt: „Es ist also ein Vermögen gleich vierzig Etwas weniger vier Vermögen“ und fortgefahren: „Ergänze es nun durch die vier Vermögen, und \emph{füge sie} dem einen Vermögen \emph{hinzu} (\AR{فاجبره بالاربعة الاموال وزدها على المال}), so werden vierzig Etwas gleich fünf Vermögen; dann ist das einzelne Vermögen gleich acht Wurzeln“ usw. Es gehört gewiß nur ein mäßiger Schülerverstand dazu, hiernach zu begreifen, was mit «Ergänzung» gemeint ist. Der gleiche Ausdruck mit derselben umständlichen Erläuterung kehrt im dritten Beispiel wieder. Da aber \textsc{Rosen} an beiden Stellen \emph{reduce it} statt \emph{complete it} übersetzt und auch das \AR{فاردده} \emph{faʾrdudhu}, das für die Reduktion des Koeffizienten der Unbekannten auf 1 verwendet wird, mit \emph{reduce it} wiedergibt, ist schon hier Verwirrung \Pg{9}in die Terminologie gebracht. Sie wird vollends unheilbar, wenn nachher das richtige \emph{reduce by it}, \AR{قابل به} \emph{ḳābil bihi}, wofür besser \emph{compare} oder \emph{balance by it} gesagt worden wäre, hinzukommt und mit \emph{complete it} auch noch die Operation des \AR{اكمال} \emph{ikmāl} oder \AR{اتمام} \emph{itmām} übersetzt wird. Auch die Hinweise \GoX{ro-en-179}{S. 179} (erster und letzter Absatz) können daran für Leser der Übersetzung nichts ändern.

Wie in der zweiten Aufgabe der Sinn des \AR{فاردده الى مال واحد} „und führe es zurück auf ein einziges Vermögen“ sich ganz natürlich aus dem Zusammenhang ergibt,\Note{Das Beispiel ist $100=2\tfrac{7}{9}v$, woraus durch Division $v=36$.} so liefert die vierte ein Beispiel für die Anwendung des \emph{ikmāl}, d. h. der «Vervollständigung» durch Multiplikation, also der Wegschaffung eines Koeffizienten, der ein echter Bruch ist: „So vervollständige dein Vermögen, und seine Vervollständigung geschieht dadurch, daß du alles, was du hast, mit zwölf vervielfachst“.\Note{Das Beispiel ist $\tfrac{v}{12}=x+24$, woraus $v=12x+288$. Ich schreibe $v$ statt $x^2$, um die sprachliche Selbständigkeit der beiden Termini \emph{māl} und \emph{schaiʾ} auch in den Zeichen auszudrücken.} In der fünften Aufgabe kommt endlich auch «Ausgleichung» vor: „Es sind also fünfzig Dirhem und ein Vermögen gleich neunundzwanzig Dirhem und zehn Etwas; \emph{gleiche nun damit aus} (\AR{فقابل به}), \emph{und dies besteht darin, daß du wegwirfst} von den fünfzig neunundzwanzig, so daß bleibt einundzwanzig Dirhem und ein Vermögen gleich zehn Etwas“. \emph{In dieser Weise wird durch das ganze Buch hindurch Aufgabe für Aufgabe erläutert}, d. h. es wird der Ansatz abgeleitet und jeder Schritt bis zur Lösung der Aufgabe vorgemacht und eingeprägt. Nur im geometrischen Abschnitt ist keine Gelegenheit, das zur Auflösung von Gleichungen dienende Rechenverfahren mit seinen besonderen Ausdrücken anzuwenden.

Man wird hiernach gewiß nicht mehr behaupten können, daß Muḥammad b. Mūsā diese Ausdrücke nirgends erklärt hat, wie schon bei \textsc{Rosen} \GoX{ro-en-177}{S. 177} zu lesen ist, zumal die verschiedenen Definitionen aus späterer Zeit auch nur darauf hinauskommen, die „Ergänzung“ durch „Hinzufügung“ und die „Ausgleichung“ durch „Wegnahme gleicher Größen“ zu ersetzen.\Note{Daß mit solchen Erklärungen häufig nur das Gegenteil von Klarheit erzielt wird, sieht man aus der von \textsc{Rosen} an erster Stelle angeführten Randnote der Handschrift, deren wesentliche Teile ich wenigstens in Übersetzung anführen will: „In this branch of calculation, the method commonly employed is the restoring of something defective in its deficiency, and the adding of an \Pg{10}amount equal to this restoration to the other side, so as to make the completion (on the one side) and this addition (on the other side) to face (or to balance) one another.“\NPar Da ich darauf aufmerksam gemacht werde, daß auch die Erklärungen bei \textsc{Cantor} (I³, S. 719) unklar seien, und \textsc{Tropfke} (Geschichte der Elementarmathematik I, S. 152) modernisierend \emph{dschebr} als „Hinüberschaffen negativer Glieder auf die andere Seite der Gleichung“, \emph{muḳābala} fälschlich als „Vereinigen gleichartiger Glieder auf beiden Seiten zu einem Gliede“ bezeichnet, will ich versuchen, die \emph{vier} Operationen, durch die jede Gleichung ersten Grades gelöst wird, aus der Anschauung der Araber heraus an einem Zahlenbeispiel zu erläutern. In der Gleichung $13x-5=7x+4$ ist die linke Seite „unvollständig“, da sie ein „subtraktives“ oder „fehlendes“ Glied enthält. Sie muß also eingerichtet, vervollständigt, ergänzt werden, wie ein gebrochenes Glied eingerichtet, ein fehlendes ergänzt wird. Der Araber weiß nichts vom „Hinüberschaffen“ eines negativen Glieds oder vom „Ordnen“ der Gleichung; er sagt „ergänze mit fünf“. Die „Vergleichung“ der beiden Seiten $13x=7x+9$ ergibt dann einen Überschuß von $7x$, der weggelassen werden kann; also „gleiche mit dem Überschuß $7x$ aus“. Die resultierende Gleichung $6x=9$ muß jetzt noch auf $1x=1\tfrac{1}{2}$ „zurückgeführt“, in Fällen wie $\tfrac{3}{4}x=6$ zu $1x=8$ „vervollständigt“ werden, damit man den Wert der Unbekannten erhält.} Kein Araber wird den \Pg{10}Ausdruck „Ergänzungs- und Ausgleichungsrechnung“ mißverstanden haben, wenn er sich in das Buch eingelesen hatte und im Text den Imperativen „ergänze“ oder „gleiche aus“ mit den Anweisungen zur Ausführung der Rechnung begegnete. Daß der Verfasser die Operationen erst da erläutert, wo er sie zum erstenmal \emph{anwendet}, ist ebenso vernünftig und didaktisch richtig, als es zwecklos gewesen wäre, sie schon in dem „eigentlich theoretischen Teile“ zu erwähnen, wo gar kein Gebrauch davon gemacht wird.

Die Frage, ob Muḥammad b. Mūsā die beiden Ausdrücke \emph{alǵabr} und \emph{almuḳābalah} als \emph{erster} angewandt und in die Praxis der Gleichungen eingeführt hat, oder ob er damit schon einer festen Tradition und alten Übung folgte, wird nur im Zusammenhang mit der Prüfung der gesamten Terminologie und literarischen Form seines Werkes der Lösung näher gebracht werden können. So viel kann jetzt schon gesagt werden, daß wenn bereits eine Tradition bestand, sie auf arabischem Sprachgebiet \emph{nur innerhalb der Praxis des Geschäftsrechnens} gesucht werden kann. Zeugnisse, die älter wären als die Algebra des Muḥammad b. Mūsā, sind aber bis jetzt nicht bekannt, und so werden wir vorläufig wenigstens mit der Möglichkeit rechnen, daß er selbst bei der Bearbeitung seiner Quellen jene anschaulichen Wendungen an die Stelle der abstrakteren Terminologie der Griechen und Inder gesetzt hat.

\Pg{11}Der allgemeinste aus einer Textaufgabe zu gewinnende Ansatz führt zur Gleichsetzung zweier Ausdrücke, die durch Addition, Subtraktion, Multiplikation und Division bekannter und unbekannter Größen entstehen. Durch eine hinreichende Anzahl von Umformungen erhält man schließlich zwei Ausdrücke, die die bekannten und unbekannten Glieder nur noch \emph{in additiver und subtraktiver Verbindung} enthalten. Von dieser Form geht Diophant aus, wenn er an einer oft genannten Stelle des ersten Buches der \Gr{Ἀριθμητικά} sagt: \Gr{ἐὰν δέ πως ἐν ὁποτέρῳ ἐνυπάρχῃ ἢ ἐν ἀμφοτέροις ἐν ἐλλείψεσί τινα εἴδη}, \Gr{δεήσει} (¹) \emph{\Gr{προσθεῖναι τὰ λείποντα εἴδη ἐν ἀμφοτέροις τοῖς μέρεσιν}}, \Gr{ἕως ἂν ἑκατέρων τῶν μερῶν τὰ εἴδη ἐνυπάρχοντα γένηται}, \Gr{καὶ πάλιν} (²) \emph{\Gr{ἀφελεῖν τὰ ὅμοια ἀπὸ τῶν ὁμοίων}}, \Gr{ἕως ἂν ἑκατέρῳ τῶν μερῶν ἓν εἶδος καταλειφθῇ} (ed. \textsc{Tannery} I, S. 14). Die erste Umformung würde arabisch \AR{زيادة الاجناس الناقصة على الجملتين )الطرفين(} heißen; sie wird kurz und bündig mit dem Wort \AR{الجبر} \emph{al-ǵabr}, die „Ergänzung“, bezeichnet, das sonst das Einrichten von Knochenbrüchen bedeutet. Die andere Operation ist \AR{حذف )اسقاط( المقادير المتشابهة}; sie heißt ebenso anschaulich \emph{al-muḳābalah}, d. h. die „Kompensation“ oder „Ausgleichung“.\Note{Auch das Kollationieren von Handschriften und die Opposition, also das Gegenübertreten von Sternen wird durch diesen Ausdruck bezeichnet. Nur das Arabische besitzt unter den in Frage kommenden Sprachen die Fähigkeit, das Verhältnis der Wechselseitigkeit durch besondere Verbalformen auszudrücken; die Terminologie erlangt dadurch und in Verbindung mit dem Gebrauch der Duale in vielen Fällen eine unübertreffliche Klarheit und Kürze. So wird z. B. der Satz „Je zwei Gerade schneiden einander, so daß die beiden an ihnen einander gegenüberliegenden Winkel einander gleich sind“, durch die 7 Worte \AR{كل خطين متقاطعين فالزاويتان المتقابلتان منهما متساويتان} ausgedrückt, von denen \emph{almutaḳābilatān} „die beiden einander gegenüberliegenden“ die reziproke Form von \emph{ḳābala} darstellt.} Zu diesen beiden wichtigsten Operationen kommt dann noch \AR{الردّ} \emph{al-radd}, die „Zurückführung“ des Koeffizienten der Unbekannten auf 1, wenn er größer als 1 ist, und \AR{الاكمال} \emph{al-ikmāl}, die „Vervollständigung“, wenn der Koeffizient ein echter Bruch ist.

Dies ist der Tatbestand, den wir in der ältesten Algebra vorfinden. Wenn \textsc{Carra de Vaux} in seiner Notiz Sur le sens exact du mot „al-djebr“ (Bibl. Math., 2. Folge, Bd. 11, 1897, S. 1, 2) darauf aufmerksam gemacht hat, daß \emph{al-djebr} „n'est pas toujours opposé au mot \emph{al-mukâbalah}, comme on pourrait le croire d'après le titre de l'ouvrage d'Al-Khârizmi“, sondern daß man es auch im Gegensatz \Pg{12}zu dem Wort \emph{el-hatt} (\AR{الحطّ}) angewandt finde, so beweisen die aus Autoren des 14. Jahrhunderts beigebrachten Belege nichts für die ursprüngliche Anwendung der Termini.

Bei jenen Autoren — es handelt sich um die Arithmetik des Taḳī eddīn el-Ḥanbalī, über den nach \textsc{H. Suter} (Die Mathematiker und Astronomen der Araber und ihre Werke, Abhandlungen z. Gesch. d. math. Wiss., Heft X, S. 199) nur feststeht, daß er vor 1410 lebte, und um eine Schrift des Ibn el-Hāʾim, der 1355–1412 gelebt hat (\textsc{Suter} a. a. O., S. 171) — ist von einem Verfahren zur Auflösung von Gleichungen überhaupt nicht die Rede. Es werden die beiden Operationen der Addition und der Multiplikation den beiden Operationen der Subtraktion und der Division gegenübergestellt und jene, da ihre Ausführung zu einer \emph{größeren} Zahl führt, als \emph{ǵabr}, hier also wohl „Auffüllung“ oder „Vermehrung“, diese, da eine \emph{kleinere} Zahl herauskommt, als \emph{ḥaṭṭ}, d. i. „Erniedrigung“ oder „Nachlaß“ bezeichnet. ‚Es ist \emph{ǵabr}, wenn man sagt, um wieviel mußt du 10 vergrößern, um 17 zu erhalten, oder womit mußt du 10 vervielfachen, um 17 zu erhalten; es ist \emph{ḥaṭṭ}, wenn man sagt, durch wieviel mußt du 10 teilen, oder um wieviel mußt du 10 verkleinern, um 7 zu erhalten.‘ Wenn \textsc{Carra de Vaux} diese in der älteren Literatur unbekannten Zusammenfassungen mit den modern gedachten Sätzen wiedergibt: „Il est donc clair que le \emph{djebr} c'est l'opération exprimée par \emph{les deux équations} $a+x=b$, $a.x=b$ et que le \emph{hatt}, c'est l'opération qu'expriment ces deux ci: $a-x=b$, $a:x=b$“, und daran den Schluß knüpft, „comme ces quatre opérations sont les plus simples possible de l'algèbre, on doit croire que tel est bien le \emph{sens primitif} des deux mots“, so vermengt er nicht nur ganz verschiedene Dinge, sondern stellt die geschichtliche Entwicklung geradezu auf den Kopf, indem er weiterhin behauptet: „Le mot \emph{djebr} dont nous venons d'indiquer le sens primitif, \emph{a ensuite} servi à désigner un nombre indeterminé de questions diverses, parmi lesquelles \emph{six} sont fondamentales, selon Al-Khârizmi...; le mot \emph{hatt}, \emph{devenu impropre à} cause de la complication des problèmes, a disparu devant le mot \emph{mukâbalah}.“ Mit den sechs Normalformen der Gleichungen, auf die \textsc{Carra de Vaux} anspielt, und mit dem angeblichen Verschwinden des Wortes \emph{muḳābalah} haben die Gegensätze \emph{ǵabr} und \emph{ḥaṭṭ} schlechterdings nichts zu tun.

\Pg{13}Auch der Versuch \textsc{Rodets}, das Wort \AR{جبر} \emph{ǵabara} im Sinne von «bereichern» zu deuten (J. As., 7. S., Bd. XI, 1878, S. 38), dürfte kaum Anklang finden, zumal die aus \textsc{Freytag} angezogene Bedeutung \emph{post paupertatem ditavit (amicum)} nach den arabischen Lexikographen ebenfalls auf das Wiederherstellen eines gebrochenen Arms zurückgeht. Näher läge die Bedeutung «auffüllen, nachfüllen, \emph{ersetzen}», die bei \textsc{Dozy} belegt ist (\AR{يجبر هذا من بيت المال} er ersetzte dies aus der Schatzkammer); doch ist auch das eine abgeleitete Bedeutung, und es liegt kein Grund vor, die von sprach- und sachkundigen Arabern selbst gegebene Deutung des Wortes \emph{alǵabr} durch eine andere zu ersetzen.

Für die weitere Geschichte des Wortes „Algebra“ ist es von Interesse, daß es schon bei den Iḫwān aṣ-ṣafā, also um das Jahr 1000, ohne den Begriff \emph{muḳābalah} zur Bildung des Wortes „Algebraiker“ gebraucht wird; denn die Abhandlung über die Zahl, die erste der 56 philosophischen Abhandlungen der Brüder, enthält (ed. Bombay I, S. 37) einen Abschnitt \AR{فى الضرب والجذر والمكعبات وما يستعمله الجبريون والمهندسون من الالفاظ ومعانيها} „Über die Multiplikation und die Wurzel(n) und die Kuben und was \emph{die Algebraiker} und die Geometer anwenden von den Ausdrücken und ihren Bedeutungen.“ Sollte der Abschnitt aber eine jüngere Interpolation sein — ich kann meine Bedenken allerdings nicht mit zwingenden Gründen verfechten —, so ist der rein technische Gebrauch des Wortes jedenfalls spätestens bei ʿOmar al-Ḫajjām (gest. 1123) sichergestellt. Denn nachdem er in der Einleitung die \emph{ṣanāʿat alǵabr walmuḳābalah}, die „Kunst“ oder Technik der Ergänzung und Ausgleichung definiert hat (ed. \textsc{Woepcke}, S. 4), spricht er weiterhin schlechtweg von den „Lösungen der Algebra“, \emph{istiḫrāǵāt alǵabr}, und von den Büchern und den Gepflogenheiten der \emph{Algebraiker} (S. 4, 5, 7).

Endlich ist einer \emph{Erweiterung} des Begriffs \emph{alǵabr} zu gedenken, die sich bereits im Rechenbuch des Alkarḫī (gest. um 1030) vorfindet. Sie besteht darin, daß Alkarḫī auch die Wegschaffung von Brüchen, also das, was Muḥammad b. Mūsā als \emph{ikmāl} bezeichnet, unter den Begriff \emph{ǵabr} subsumiert (Cod. Gotha 1474, Bl. 54ᵃ; \textsc{Hochheim}, Al Kâfî fîl Hisâb, III. Teil, S. 10): Wenn sich auf einer der beiden Seiten der Gleichung eine «Ausnahme» \emph{istiṯnā}, d. h. eine subtraktive Größe befindet, muß man auf dieser Seite die gleiche Größe hinzufügen, damit das negative Glied (\AR{لفظ الاستثنا} \emph{lafẓ al-istiṯnā}, der Ausdruck der Ausnahme) verschwindet, und auf der \Pg{14}andern Seite muß man ebensoviel hinzufügen, damit die Gleichheit erhalten bleibt (\AR{لتبقى المعادلة}); dies ist Ergänzung \emph{alǵabr}. \emph{Aber sie findet auch noch in anderer Weise statt.} Wenn nämlich eine der beiden Seiten durch eine Zahl (\AR{مقدار} \emph{miḳdār}, Betrag) \emph{dividiert} ist, so wird der Ausdruck der Division unter Wahrung der Gleichheit dadurch zum Verschwinden gebracht, daß man alles, was man hat, mit dieser Zahl multipliziert. Dies alles geschieht, um das Unbekannte dem Bereich des Bekannten zu nähern und seinem eigenen Bereich fernzurücken. \emph{Alle diese Operationen gehören zur Ergänzung}, bis die Aufgabe in den Bereich der Ausgleichung \emph{muḳābalah} gelangt, d. h. zur Beseitigung der (der Unbekannten) beigesellten Größen.

Man erkennt aus dem Wortlaut deutlich die ursprüngliche Anwendung und die sekundäre Erweiterung des Begriffs. Wenn daher Ibn Ḫaldūn (1332–1406) in seiner Muḳaddama bei der Erklärung von \emph{alǵabr walmuḳābalah} (ed. Beirut 1886, S. 422) den Satz schreibt \AR{ويجبرون ما فيها من الكسر حتى تصير صحيحا} „und sie richten ein, was darin von Gebrochenem ist, so daß es ganz wird“, so hat er die Hauptsache übersehen und sich vom nächstliegenden Wortsinn, also dem „Einrichten“ eines gebrochenen Glieds, zu einer mangelhaften Definition verleiten lassen.

\ChHead{H2}{II. Das Liber augmenti et diminutionis und das kitāb alǵamʿ waltafrīḳ}{II. Das Liber augmenti et diminutionis und das kit\81\001b al\81\365am\82\277 waltafr\81\053\9036\063}{II. Liber augmenti et diminutionis}
Es wäre nicht notwendig gewesen, so lange bei dem Titel der Algebra zu verweilen, wenn nicht von der Deutung der Termini das Verständnis der ganzen Entwicklung der Mathematik abhinge, und wenn nicht schon in den Titeln der mathematischen Schriften ein Stück Geschichte enthalten wäre. Ich denke hierbei natürlich auch an das von \textsc{Libri} 1838 im ersten Band seiner Histoire des Sciences Mathématiques en Italie S. 304 ff. veröffentlichte \emph{Liber augmenti et diminutionis} und die Vermutungen, die über den Inhalt einer Schrift des Muḥammad b. Mūsā geäußert worden sind, von der uns nur der Titel \AR{كتاب الجمع والتفريق} \emph{kitāb alǵamʿ waltafrīḳ} überliefert ist (\textsc{Cantor} I¹ S. 627, I² S. 687, I³ S. 730). Hier liegen Schwierigkeiten, um deren Klärung und Beseitigung man seit Jahrzehnten bemüht ist. \textsc{Woepcke} scheint der erste gewesen zu sein, \Pg{15}der den arabischen Titel \emph{fīʾlǵamʿ waltafrīḳ} dem liber \emph{augmenti et diminutionis} gleichsetzte (J. As., 6. S., Bd. I, 1863, S. 514): „J'ajouterai que je trouve dans le Fihrist la mention de deux traités «de l'augmentation et de la diminution» (\AR{فى الجمع والتفريق}), \emph{c'est à dire} de la règle des deux fausses positions, par Send Ben Alî et par Sinân Ibn Alfath, précisément les mêmes qui avaient écrit aussi ... des traités de calcul indien ...“ Es ist jedoch höchst zweifelhaft, ob man diese beiden Titel miteinander identifizieren darf, denn „Vermehrung“ heißt arabisch nicht \AR{جمع} \emph{ǵamʿ}, und „Verminderung“ heißt nicht \AR{تفريق} \emph{tafrīḳ}. Liber augmenti et \emph{diminutionis} würde arabisch \AR{كتاب الزيادة والنقصان} \emph{kitāb alzijādah walnuḳṣān} heißen, während ein \emph{kitāb fīʾlǵamʿ waltafrīḳ} etwa mit ‚liber de \emph{aggregatione et dispersione}‘ zu übersetzen wäre. Das Verfahren der Vermehrung und Verminderung ist bekannter unter dem Namen der Regel der „zwei Fehler“ (reg. elchatayn = \AR{الخطاين} \emph{alḫaṭāʾain}) oder des doppelten falschen Ansatzes, auch als „Regel der zwei Wagschalen“. \textsc{Cantor} hat in seinen Vorlesungen (I³, S. 731) das erste Beispiel aus dem Liber augmenti et diminutionis, worin der Sinn der Bezeichnung erläutert wird, in deutscher Übersetzung mitgeteilt; den Wortlaut des arabischen Textes kann man leichter nach der alten lateinischen Übersetzung verfolgen. In einem späteren Kapitel dieser Übersetzung (\textsc{Libri} a. a. O., S. 324) wird die Methode ausdrücklich Capitulum numerationis ejus \emph{secundum augmentum et diminutionem}, d. i. \AR{باب حسابه بالزيادة والنقصان} genannt, in der Überschrift und am Anfang des Buches heißt sie auch \emph{numeratio divinationis}, also „Rechenverfahren des Erratens“, was eine freie Wiedergabe der indischen Bezeichnung „Verfahren mit der angenommenen Zahl“ zu sein scheint. Die stets wiederkehrenden Wendungen \emph{errasti per ... addita} oder \emph{cum ... additis}, \emph{errasti per ... diminuta} oder \emph{cum ... diminutis} (ich habe an die Stelle des Zahlworts Punkte gesetzt) entsprechen arabischem \AR{خطات بزائدة} bezw. \AR{خطات بناقصة} und können nicht durch \AR{بجامعة} oder \AR{بمجموعة} bezw. \AR{بمفرقة} ausgedrückt werden. Voll bestätigt werden diese Rückübersetzungen und kritischen Bedenken durch Behā eddīns „Essenz der Rechenkunst“ (ed. \textsc{Nesselmann}, Text S. 26), in der sich bei der Erläuterung der Methode der zwei Fehler der Ausdruck findet \AR{وان اخطأ بزيادة او نقصان} \emph{waʾin aḫṭaʾa bizijādatin au nuḳṣānin}, was \textsc{Nesselmann} etwas frei mit „wenn es aber abweicht nach einer oder der anderen Seite (um plus oder minus)“ übersetzt: lateinisch \Pg{16}wäre es \emph{et si erravit per augmentum aut diminutionem} gewesen. Auch die in letzter Zeit von \textsc{Suter} in Übersetzung mitgeteilten arabischen Abhandlungen über die „Regel der zwei Fehler“ (Bibl. Math., 3. Folge, Bd. 8, 1907/8, S. 24 und Bd. 9, 1908/9, S. 111 ff.) geben keinen Anhalt dafür, daß das Verfahren mit den Worten \emph{alǵamʿ waltafrīḳ} bezeichnet worden wäre.

Einen letzten Beweis für die Verschiedenheit der beiden Titel kann man daraus ableiten, daß der Mathematiker Abū Kāmil Šuǵāʿ b. Aslam sowohl ein Buch „über die zwei Fehler“, als eines über \emph{ǵamʿ} und \emph{tafrīḳ} verfaßte. Allerdings hat \textsc{Suter} (Zeitschr. f. Math. u. Physik, Suppl. z. 37. Jahrg., 1892, S. 70) mit Hilfe einer Konjektur — Einschiebung von \AR{ويقال له} „es wird auch genannt“ — beide zu einem einzigen zusammenschweißen wollen, aber das geschieht doch nur \textsc{Woepckes} Übersetzung zuliebe und hat darum keine Beweiskraft. Solange nicht aus dem Inhalt noch zu entdeckender Werke oder mit anderen zwingenden Gründen nachgewiesen ist, daß die beiden Titel gleichbedeutend sind, wird man das Gegenteil als richtig oder wahrscheinlich annehmen müssen.

Was kann aber nun in einem Werke über \emph{ǵamʿ} und \emph{tafrīḳ} enthalten gewesen sein? Daß es sich um irgendwelche Kapitel der \emph{Rechenkunst} oder der \emph{Algebra} handelt, ergibt sich zweifellos daraus, daß der Titel stets in Verbindung mit Schriften arithmetischen Inhalts erwähnt wird. Nun ist die nächste Bedeutung von \emph{ǵamʿ} die der „Vereinigung“ oder „Summation“. In diesem Sinne wird \emph{ǵamaʿa} nicht weniger als viermal in dem obenerwähnten ersten Beispiel angewandt: \emph{Aggrega} ergo ..., postquam ergo \emph{aggregasti} ..., quod \emph{aggregatum est} ..., deinde \emph{aggrega} ... Es wird also sprachlich ein Unterschied gemacht zwischen dem „Hinzufügen“ und „Vermehren“ und der „Vereinigung“ gegebener Zahlen zu einer Summe. Nun ist in der Algebra des Muḥammad b. Mūsā der Addition und Subtraktion verschiedener Arten von Größen, die in den Gleichungen vorkommen, ein besonderes Kapitel gewidmet, das im Original mit \AR{باب الجمع والنقصان} \emph{bāb alǵamʿ walnuḳṣān}, in der alten lateinischen Übersetzung mit \emph{Capitulum aggregationis et diminutionis} überschrieben ist. \textsc{Eneström} vermutet daher (Bibl. Math., 3. Folge, Bd. 8, 1907/8, S. 184) in der Schrift oder den Schriften, die den Titel \emph{fīʾlǵamʿ waltafrīḳ} führen, Erweiterungen des Capitulum aggregationis et diminutionis. Die Möglichkeit ist nicht von der Hand zu weisen, daß es sich um solche Additionen und Subtraktionen handelt. Unsicher bliebe die Vermutung aber auch dann, wenn der Nachweis \Pg{17}geführt würde, daß \emph{tafrīḳ} und \emph{nuḳṣān} schon in \emph{älterer} Zeit gleichbedeutend für einander gebraucht werden. Denn wir haben keinerlei Anhaltspunkte dafür, daß dieses Kapitel von irgendwem, geschweige schon von Muḥammad b. Mūsā in erweiterter Form außerhalb des Rahmens der Algebra behandelt worden wäre.

Die alten Lexika der Araber wissen nichts von \emph{tafrīḳ} im Sinne von «Wegnahme» oder Subtraktion. Der zweite Stamm des Verbums \AR{فرق} \emph{faraḳa}, von dem das Verbalnomen \emph{tafrīḳ} gebildet ist, hat stets nur die Bedeutung „in Stücke zerlegen, trennen, zerstreuen, in Unordnung bringen“, niemals die von „wegnehmen“ oder „vermindern“. Die Verbindung von \emph{ǵamʿ} und \emph{tafrīḳ} wird also eher den Gegensatz von \emph{Sammlung — Zerstreuung} oder von \emph{Vereinigung — Trennung} ausdrücken. Einen solchen Gegensatz finde ich auf dem Gebiet der \emph{Algebra} nur in dem Kapitel von der \emph{Klammerrechnung}. Auch diese ist von Muḥammad b. Mūsā in seinen Elementen behandelt, wenn er zeigt, wie Summen und Differenzen zu multiplizieren sind, und es wäre möglich, daß man daraus ein besonderes Kapitel gemacht hat. Die Ausdrücke \emph{dissolutio} und \emph{compositio} allerdings, die in der lateinischen Übersetzung des Euklidkommentars von Annairīzī auftreten (\textsc{M. Curtze}, Anaritii Comm. ad Eucl. S. 89, \textsc{Cantor} I³ S. 387) und als \emph{Klammerauflösung} und \emph{Absonderung} in unserem Sinne gedeutet werden könnten, lauten im arabischen Original\Note{\textsc{Besthorn} et \textsc{Heiberg}, Euclidis Elementa ex interpretatione al-Hadschdschadschii cum commentariis al-Narizii, Pars II, fasc. 1, 1905, S. 8, 10 u. ö.} \AR{طريق التحليل} \emph{ṭarīḳ altaḥlīl} und \AR{طريق التركيب} \emph{ṭarīḳ altarkīb}, d. i. \Gr{μέθοδος ἀναλυτική} und \Gr{μέθοδος συνθετική}. Da jedoch in dem Zahlenbeispiel, das Annairīzī zur Stelle gibt, Summation mit \AR{اجتمع} und Summe mit \AR{مجموع} \emph{maǵmūʿ}, das Vereinigte, wiedergegeben wird, so könnte als Ausdruck der „Zerlegung“ neben dem \AR{قسم} \emph{ḳasama} des Textes, das sich auf die Teilung in zwei Teile bezieht, auch \AR{فرّق} und \AR{تفريق} \emph{tafrīḳ} (für eine Zerlegung in zahlreiche Teile) in Frage kommen. Rein sprachlich besteht für diesen Erklärungsversuch jedenfalls keine Schwierigkeit; sachlich spricht aber wie bei der \textsc{Eneströmschen} Hypothese der Umstand gegen ihn, daß es nicht möglich ist, eine selbständige Behandlung der Klammerrechnungen in der mathematischen Literatur der Araber nachzuweisen.

\Pg{18}Die beiden Fragen der Bedeutung des Titels und der Identifikation des Werks mit anderweit bekannten Schriften Muḥammad b. Mūsās, die bis zu diesem Punkte hatten unentschieden bleiben müssen, finden nun durch Beiziehung der von \textsc{Boncompagni} 1857 herausgegebenen Abhandlung „Algoritmi de numero Indorum“ eine ebenso überraschende wie einfache Lösung.\Note{Ich mußte mir die Trattati d'aritmetica, deren erstes Heft von der genannten Abhandlung gebildet wird, einer ganz anderen Frage wegen hierher kommen lassen, nachdem die voranstehenden, mit einem ‘non liquet’ endigenden Untersuchungen schon abgeschlossen waren. Es schien mir zweckmäßig, sie unverändert aufzunehmen, weil nichts deutlicher die Unsicherheit allgemeiner Erwägungen und die Schlüssigkeit literarischer Beweisführung zeigen kann als dieses Beispiel.} Man braucht nur den ersten Absatz der Schrift zu Ende zu lesen, um sie zu finden. Der Text lautet:

\Quot{\emph{Dixit algoritmi}: laudes deo rectori nostro atque defensori dicamus dignas, que et debitum ei reddant, et augendo, multiplicent laudem, deprecemurque eum ut nos dirigat in semita rectitudinis et ducat in uiam ueritatis, et ut auxilietur nobis super bona uoluntate in his que decreuimus exponere ac patefacere \emph{de numero indorum} per .IX. literas, quibus exposuerunt uniuersum numerum suum causa leuitatis atque abreuiationis, ut hoc opus scilicet redderetur leuius querenti arithmeticam, id est numerum tam maximum quam exiguum, et quicquid in eo est \emph{ex multiplicatione et diuisione, collectione quoque ac dispersione} et cetera.}
Hier bezeugen die Worte \emph{ex collectione ac dispersione} mit voller Sicherheit arabisches \AR{من الجمع والتفريق} \emph{min alǵamʿ waltafrīḳ}, der Zusammenhang mit \emph{ex multiplicatione et divisione} zeigt, daß die Worte \emph{im Sinne von Addition und Subtraktion gewöhnlicher Zahlen} zu verstehen sind, und das Auftreten der beiden Termini am Anfang der Abhandlung beweist, daß das geheimnisvolle \emph{kitāb alǵamʿ waltafrīḳ} des Muḥammad b. Mūsā al-Ḫwārazmī nichts anderes ist als die Abhandlung \emph{de numero Indorum}, d. i. \emph{sein Buch über das Rechnen mit indischen Zahlzeichen}. Der ursprüngliche Titel der Schrift kann \emph{kitāb alǵamʿ waltafrīḳ biḥisāb alhind} gewesen sein, Muḥammad b. Mūsā hätte danach in gleicher Weise die zwei grundlegenden Rechenoperationen zur Kennzeichnung seiner Rechenanleitung benützt, wie er von den bei der Auflösung der Gleichungen auftretenden vier Operationen die beiden wichtigsten für den Titel seines zweiten \Pg{19}Werkes verwandte. Aus dem vollständigen Titel können dann schon in arabischen Handschriften durch naheliegende Vereinfachung die Titel \emph{kitāb alǵamʿ waltafrīḳ} und \emph{kitāb alḥisāb alhindī} entstanden sein, die der Fihrist nebeneinander erwähnt, und von denen der letztere in \emph{Algoritmi de numero Indorum} fortlebt. Das gleichzeitige Vorkommen der Titel bei späteren Mathematikern erklärt sich aber ganz einfach daraus, daß die Schrift Muḥammad b. Mūsās in zwei natürliche Abschnitte zerfällt, einen ersten Teil, der die Darstellung des indischen \emph{Ziffersystems} gibt — das ist \emph{alḥisāb alhindī} oder \emph{ḥisāb alhind} — und einen zweiten Teil, der das \emph{Rechnen} mit den indischen Ziffern behandelt — das ist \emph{alǵamʿ waltafrīḳ}. In der Ausgabe von \textsc{Boncompagni} beginnt der zweite, praktische Teil der Abhandlung auf \GoX{ar-la-8}{S. 8} mit den Worten: Cum uolueris \emph{addere} numerum super numerum, uel \emph{minuere} numerum de numero, pone utrosque numeros in duobus ordinibus. Es ist leicht zu verstehen, daß spätere Autoren aus diesen zwei Abschnitten zwei besondere Bücher gemacht haben; andere werden Muḥammad b. Mūsā gefolgt sein und das Ganze des Rechnens bald unter dem einen, bald unter dem anderen Titel behandelt haben.

Nachdem nunmehr auf Grund der lateinischen Übersetzung des \emph{Rechenbuchs} von Muḥammad b. Mūsā einwandfrei feststeht, daß das Begriffspaar \emph{ǵamʿ — tafrīḳ} Addition und Subtraktion bedeuten \emph{kann}, haben wir uns darüber Rechenschaft zu geben, wie diese spezialisierte, aber überraschend früh auftretende technische Bedeutung von \emph{tafrīḳ} aus dem Gegensatz \emph{collectio — dispersio} heraus entstanden ist. Wir finden zunächst einen Fingerzeig für die Entwicklung des Begriffs an einer Stelle der ersten Abhandlung der Iḫwān aṣ-ṣafā, in der das \emph{Rechnen} schlechthin als \emph{Vereinigung} und \emph{Trennung} der Zahl definiert wird: \AR{واما الحساب فهو جمع العدد وتفريقه} (ed. Bombay I, S. 23). Hier haben wir noch die ganz allgemeine Bedeutung der beiden Termini. Wie sich daraus weiterhin die technische Bedeutung entwickeln mußte, verraten uns die Ausführungen Ibn Ḫaldūns über die Rechenkunst, die wir nach der Beiruter Ausgabe von 1886 (S. 421) folgen lassen:

\ArPar{ومن فروع علم العدد صناعة الحساب وهى صناعة علمية فى حساب الاعداد بالضم والتفريق فالضم يكون فى الاعداد بالافراد وهو الجمع وبالتضعيف تضاعف عددا باحاد عدد اخر وهذا هو الضرب والتفريق ايضا يكون فى الاعداد اما بالافراد مثل ازالة عدد من عدد ومعرفة الباقى \Pg{20}وهو الطرح او تفصيل عدد باجزاء متساوية تكون عدتها محصلة وهو القسمة وسواء كان هذا الضم والتفريق فى الصحيح من العدد او الكسر .... وكذلك يكون بالضم والتفريق فى الجذور ....}
„Und zu den Zweigen der Wissenschaft von der Zahl gehört die \emph{Kunst des Rechnens}, und zwar ist sie eine wissenschaftliche\Note{\textsc{Quatremère} liest (Not. et extr. XVIII 1, S. 95) \AR{صناعة عملية}, \textsc{De Slane} übersetzt daher \emph{art pratique}. Der Beiruter Text ist richtig.} Kunst im Zahlenrechnen durch die \emph{Vereinigung} \emph{alḍamm} und die \emph{Trennung} \emph{altafrīḳ}. Die Vereinigung \emph{alḍamm} findet statt an den Zahlen in der Vereinzelung,\Note{Ich übersetze \emph{biʾlifrād} wegen des nachfolgenden \emph{biʾltaḍʿīf}; man könnte auch \emph{biʾlafrād} «mit den einzelnen» lesen.} und das ist die \emph{Addition} \emph{alǵamʿ}, und mittels der \emph{Verdoppelung} (Wiederholung), indem man eine Zahl gemäß den Einheiten einer andern Zahl verdoppelt (wiederholt), und das ist die \emph{Multiplikation} \emph{alḍarb}. Und die Trennung \emph{altafrīḳ} findet ebenfalls statt entweder in der Vereinzelung\NoteAgain{16} wie bei der \emph{Entfernung} \emph{izālah} einer Zahl von einer Zahl und der Kenntnis der (des) Bleibenden \emph{albāḳī}, und das ist die \emph{Subtraktion} \emph{alṭarḥ}, oder der \emph{Zerlegung} \emph{tafṣīl} einer Zahl in gleiche Teile, deren Zahl bestimmt ist, und das ist die \emph{Division} \emph{alḳismah}. Und in gleicher Weise geschieht diese Vereinigung und Trennung an ganzen Zahlen oder Brüchen ... und ebenso geschieht es mit der Vereinigung und Trennung an den Wurzeln ...“

Hiermit liegt die terminologische Begriffsentwicklung zutage. Der Begriff der Zerlegung umfaßt sowohl die Wegnahme eines beliebigen Teils wie die Zerfällung einer Zahl in gleiche Teile. Das Wort \emph{tafrīḳ} wurde aber schon frühe im engeren Sinne verwandt, ohne daß diese Spezialisierung auf das Verbum \emph{farraḳa} selbst übergriff. Auch Alkarḫī gebraucht das Wort \emph{tafrīḳ} nur zweimal in seinem Rechenbuch, einmal als Kapitelüberschrift bei der Subtraktion algebraischer Ausdrücke, ein anderes Mal in der Verbindung \emph{alǵamʿ waltafrīḳ walzijādah walnuḳṣān} (a. a. O. Bl. 54ᵃ); für das Subtrahieren selbst bedient er sich des Wortes \AR{القى} \emph{alḳa} (Cod. Gotha 1474, Bl. 52ᵃ: \AR{التفريق اذا اردت ان تلقى مقدارا من مقدار القيت كل جنس من جنسه}). Dasselbe gilt von Behā eddīns Rechenbuch, in dem \emph{altafrīḳ} in der Überschrift S. 7 und S. 20 auftritt, während im Text allenthalben \AR{نقص} \emph{naḳaṣa} angewandt wird.

Mit unnachahmlicher Kürze drückt der Kommentar zu Ibn al-Hāʾims \AR{اللمع فى علم الحساب} \emph{allumaʿ fī ʿilm alḥisāb} (Cod. \Pg{21}Gotha 1483, Bl. 2ᵇ) den von Ibn Ḫaldūn erläuterten Gedanken aus, wenn er sagt: \AR{فالتحليل كالطرح والقسمة والتركيب كالجمع والضرب} „Die \emph{Auflösung} \emph{altaḥlīl} ist wie die Subtraktion und die Division, und die \emph{Zusammensetzung} \emph{attarkīb} ist wie die Addition und die Multiplikation.“ Hier haben wir die Ausdrücke, die Annairīzī zur Übersetzung von \Gr{ἀνάλυσις} und \Gr{σύνθεσις} verwandte. Es bedarf kaum des Hinweises, daß auch die von \textsc{Carra de Vaux} nach Ibn al-Hāʾim angeführten Termini \emph{alǵabr — alḥaṭṭ} als Synonyme zu \emph{alǵamʿ — altafrīḳ} zu betrachten sind.\Note{Vgl. oben \GoX{rk-de-12}{S. 12}. Aus dem Zitat bei \textsc{Carra de Vaux} geht nicht hervor, welches der Werke von Ibn al-Hāʾim unter «Arithmétique» gemeint ist.}

Einer weiteren Anwendung des Terminus \emph{taḥlīl} begegnen wir bei den Iḫwān aṣ-ṣafā, wo vom Wachsen und \emph{Abnehmen} der Zahlen die Rede ist. Wenn es hier (ed. Bombay I, S. 23) heißt:

\ArPar{واما تحليل العدد الى الواحد فعلى هذا المثال الذى اقول انه اذا اخذ من العشرة واحد تبقى تسعة واذا القى من التسعة واحد تبقى ثمانية}
\noindent .... „Und was das Auflösen \emph{taḥlīl} der Zahl nach der Eins hin betrifft, so geschieht es nach diesen Beispielen, indem ich sage, daß, wenn von 10 eins \emph{weggenommen} wird, 9 bleibt, und wenn von 9 eins \emph{abgeworfen} wird, 8 bleibt“ usw. — so sieht man leicht, daß das Verbum \emph{ḥalla} in einer Weise Anwendung findet, die den Keim zu der gleichen Einengung des Begriffs wie bei \emph{tafrīḳ} in sich trug. Der Sprachgebrauch hat aber nur für \emph{tafrīḳ}, nicht für \emph{taḥlīl} die Bedeutung «Subtraktion» zu allgemeiner Geltung erhoben.

\ChHead{H3}{III. Die Regula Sermonis}{III. Die Regula Sermonis}{III. Regula sermonis}
Ich schließe an diese Erörterungen noch eine Bemerkung über das in dem Liber augmenti et diminutionis gelehrte \emph{Umkehrungsverfahren}, das durch \textsc{Cantor} (I³, S. 732) „unter dem sonderbaren Namen der Wortrechnung, \emph{regula sermonis}“ in die Geschichte der Mathematik eingeführt worden ist. Die Textstelle, auf die es ankommt, lautet (\textsc{Libri} S. 312): „Quedam vero harum questionum investigantur secundum regulam que vocatur \emph{infusa}. Et ipsa est \emph{regula Job filii Salomonis divisoris} ... Ex eis vero est \emph{eius sermo qui dixit} ... Incipe igitur cum questione ab eius postremitate, et dic ....“ Und weiterhin S. 313: „Et modus \emph{regule sermonis eius} est ....“ Zunächst ist klar, daß man das sinnlose \emph{infusa} durch \emph{inversa} zu ersetzen hat. Von höchstem Interesse ist \Pg{22}weiter, daß das Verfahren auch die Regel des Erbrichters oder Testamentsvollstreckers Ajjūb b. Sulaimān genannt wird — denn so ist das Wort \emph{divisor} nach einer Randnote der Handschrift „Dicitur divisor qui res a defuncto relicta(s) partitur, [et] hoc apud Arabes“ zweifellos zu übersetzen. Wir erblicken darin eine Bestätigung der Vermutung, daß die Rechenkunst und die Kunst der Gleichungsauflösung nicht nur bei den Astronomen, sondern ganz besonders auch bei den Notaren und Rechtsgelehrten eine Pflegestätte gefunden hat. Wären uns von Ḥāǵǵī Ḫalīfa (Bd. IV, S. 398) mehr als die drei Worte \AR{فرائض ايوب البصرى} \emph{farāʾiḍ Ajjūb al-Baṣrī} überliefert, so könnte die Annahme, daß dieser Ajjūb der Job filius Salomonis ist, auf ihre Berechtigung geprüft werden. \textsc{Suter} sucht (Bibl. Math., 3. Folge, Bd. 3, 1903, S. 350) den Job wie den Verfasser des Liber augmenti et diminutionis unter den spanischen Gelehrten des 10. und 11. Jahrhunderts. Nach ihm können zwei Eijūb b. Soleimān in Betracht kommen, die sich mit Erbteilungen befaßten; die größere Wahrscheinlichkeit spreche für Abū Ṣāliḥ Eijūb b. Soleimān aus Cordova, der 914 starb. Eine Entscheidung zwischen beiden Vermutungen wird erst möglich sein, wenn der vollständige Name des Baṣrensers oder \emph{der Autor Abraham} selbst feststeht, der das Buch „compilavit et secundum librum qui Indorum dictus est composuit“. Auch wenn sich, wie \textsc{Suter} später in einem Vortrag auf dem III. Internationalen Mathematikerkongreß zu Heidelberg 1904 (vgl. Verhandlungen S. 558) nachzuweisen versuchte, der Ägypter Abū Kāmil Šuǵāʿ b. Aslam hinter dem Namen Ibrāhīm verbergen sollte — eine Vermutung, die mit guten Gründen gestützt wird und noch dadurch an Interesse gewinnt, daß es gerade dieser Autor ist, der im Fihrist als Verfasser eines \emph{kitāb alǵamʿ waltafrīḳ} wie eines \emph{kitāb alḫaṭāʾain} bezeichnet wird (\textsc{Flügel}, Kitāb al-Fihrist, Bd. I, S. 281) — wäre der Baṣrenser als erster arabischer Schriftsteller, der das indische Umkehrungsverfahren in die Technik der Gleichungen eingeführt hätte, in Erwägung zu ziehen.

Wenn aber nun \textsc{Cantor} a. a. O. behauptet, daß dieses Verfahren bei den Arabern den sonderbaren Namen der \emph{Wortrechnung} geführt habe, so zeigt ein Blick in den lateinischen Text und die Rückübersetzung ins Arabische, daß diese Behauptung auf einem Mißverständnis beruht. Es heißt im Text nicht \emph{regula sermonis}, sondern regula sermonis \emph{eius}, und das ist weiter nichts als die \Pg{23}wörtliche Wiedergabe des arabischen \AR{قياس قوله} \emph{ḳijāsu ḳaulihi}, eines Ausdruckes, der nichts anderes besagt als „die Regel, die er angibt“, wie es schon vorher heißt \emph{eius sermo qui dixit} d. i. \AR{قول قائل} \emph{ḳaulu ḳāʾilin}. Die „Wortrechnung“ wird also künftig aus der Liste der mathematischen Termini verschwinden müssen.

\ChHead{H4}{IV. Inhaltsübersicht der Algebra Muḥammad b. Mūsās und Beurteilung ihrer Quellen von \textsc{Cossali} bis \textsc{Cantor}}{IV. Inhalts\80\374bersicht der Algebra Mu\9036\045ammad b. M\81\153s\81\001s und Beurteilung ihrer Quellen von Cossali bis Cantor}{IV. Inhalt und Quellen}
Wir kehren zur Algebra des Muḥammad b. Mūsā zurück und verschaffen uns durch Zusammenstellung der Kapitelüberschriften eine erste Übersicht des Inhalts. Es ist bekannt, daß der Text des Buches auf der einzigen Oxforder Handschrift CMXVIII Hunt. 214 ruht, die im Jahre 743 d. H., also um 1342 vollendet wurde (\textsc{Rosen}, \GoX{ro-en-xiii}{S. XIII}). Ihr Zustand — it is written in a plain and legible hand, but unfortunately destitute of most of the diacritical points — ließe einen Vergleich mit den lateinischen Handschriften, die als Übersetzungen oder Bearbeitungen des arabischen Werkes gelten, sehr wünschenswert erscheinen, zumal auch hier noch manches genauerer Feststellung bedarf. Daß die von \textsc{Libri} im ersten Band seiner Geschichte \GoX{ge-la-253}{S. 253 ff.} veröffentlichte \emph{Übersetzung des Gerhard von Cremona nur die ersten 50 Seiten des Originals, also nur die Algebra im engeren Sinne} ohne die Geometrie und Erbteilungsrechnung umfaßt, war z. B. bis vor kurzem nirgends in geschichtlichen Werken vermerkt. \textsc{Libri} selbst weist allerdings in einer ausführlichen Fußnote zu S. 121 (La préface manque dans toutes les trois, et elles se terminent par le chapitre \emph{Conventionum negociatorum}) und in der Vorbemerkung zur Note XII, \GoX{ge-la-253}{S. 253} darauf hin, daß die lateinische Übersetzung der drei Pariser Handschriften unvollständig ist. Aber bei \textsc{Cantor} (I³ S. 719, I² S. 675) heißt es einfach „eine alte lateinische Übersetzung“, und auch in der dieser Übersetzung gewidmeten Arbeit von \textsc{Björnbo} (Gerhard von Cremonas Übersetzung von Alkwarizmis Algebra usw., Bibl. Math., 3. Folge, Bd. 6, 1905, S. 239) ist eine Erinnerung an diesen weder selbstverständlichen noch gleichgültigen Umstand unterblieben. Es ist klar, daß durch Unterdrückung der Einleitung, die ausdrücklich auch auf den geometrischen und erbrechtlichen Teil des Werkes hinwies, der Anschein erweckt wird, als sei das übersetzte Bruchstück das ganze Buch. Auffallenderweise reicht auch \Pg{24}die um 1145 vollendete Übersetzung des Robert Castrensis nicht weiter, wie aus den von \textsc{Steinschneider} (Bibl. Math., 3. Folge, Bd. 1, 1900, S. 273) gemachten Angaben hervorgeht, da sie mit den Worten \emph{que his attinent agendum est} = \AR{وهذا ما يتعامل الناس بينهم} abschließt. Erst \textsc{L. C. Karpinski} hat in seiner Abhandlung „Robert of Chester's translation of the algebra of Al-Khowarizmi“ (Bibl. Math., 3. Folge, Bd. 11, 1910/11, S. 128) auf das Fehlen der Einleitung und der geometrischen und erbrechtlichen Abschnitte in sämtlichen alten Übersetzungen wieder hingewiesen.

Folgen wir der Kapiteleinteilung des arabischen Textes, so ergibt sich folgender Aufbau des Ganzen:

(\emph{Einleitung}, S. \GoA{1}{1}, \GoA{2}{2}.) Anrufung Gottes, Preis des Propheten, Schilderung der mühevollen Arbeit der Gelehrten, Bericht über die Veranlassung zur Abfassung und über den Zweck des Buches.

\DispC{[fehlt bei \textsc{Libri}]}
[\emph{Erster Hauptteil} — ohne Überschrift; S. \GoA{3}{3} bis \GoA{50}{50}.] // Aufbau des Zahlensystems; Definition der in dem Rechenverfahren der Ergänzung und Ausgleichung auftretenden Arten (\AR{ضروب} \emph{ḍurūb}) von Zahlen; Aufzählung der drei \emph{einfachen} Fälle von Gleichungen; sodann Beispiele:

\ListItem{„Was anlangt die Vermögen, die gleich sind den Wurzeln ...“ (Drei Beispiele.)}
\ListItem{„Was anlangt die Vermögen, die gleich sind der Zahl ...“ (Drei Beispiele.)}
\ListItem{„Was anlangt die Wurzeln, die gleich sind einer Zahl ...“ (Drei Beispiele.)}
Kurze Zwischenbemerkung über die drei \emph{zusammengesetzten} Fälle der Gleichungen; sodann Beispiele:

\ListItem{„Was anlangt die Vermögen und die Wurzeln, die gleich sind der Zahl ...“ (Drei Beispiele.)}
\ListItem{„Was anlangt die Vermögen und die Zahl, die gleich sind den Wurzeln ...“ (Ein Beispiel.)}
\ListItem{„Was anlangt die Wurzeln und die Zahl, die gleich sind dem Vermögen ...“ (Ein Beispiel.)}
Eine Schlußbemerkung leitet über zu den \emph{geometrischen Beweisen} der Auflösungen: „Und ich habe für jedes Kapitel von ihnen eine Zeichnung gezeichnet, durch die auf den Grund der Halbierung hingewiesen wird.“ Drei Beispiele:

\ListItem{\Pg{25}„Was den \emph{Grund} anlangt, daß ein Vermögen und zehn Wurzeln gleich sind neununddreißig Dirhem ...“ (Zwei verschiedene geometrische Beweise mit Zeichnungen.)}
\ListItem{„Was anlangt ein einziges Vermögen und zwanzig Dirhem, die gleich sind zehn seiner Wurzeln ...“ (Eine Zeichnung.)}
\ListItem{„Was anlangt drei Wurzeln und vier von der Zahl, die gleich sind einem Vermögen ...“ (Eine Zeichnung.)}
\emph{Das Kapitel von der Multiplikation} (\AR{باب الضرب} \emph{bāb alḍarb}; S. \GoA{15}{15} bis \GoA{19}{19} oben).

\emph{Das Kapitel von der Addition (Aggregation) und Subtraktion} (\AR{باب الجمع والنقصان} \emph{bāb alǵamʿ walnuḳṣān}; S. \GoA{19}{19}, \GoA{20}{20}).

\emph{Die Teilung} (\AR{القسم} \emph{alḳasm}, S. \GoA{20}{20}, \GoA{21}{21})\Note{\textsc{Rosen} hat durch seine Überschriften On multiplication, On addition and subtraction, On division den charakteristischen Befund im arabischen Text verwischt, daß bei der \emph{Teilung} das Wort «Kapitel» fehlt. Geht man der auffallenden Tatsache nach, daß das „Kapitel der Teilung“ von dem der Multiplikation getrennt ist und daß nicht nur hier, sondern auch in dem Kapitel von der Addition und Subtraktion Beispiele über Multiplikation und Division von Wurzeln enthalten sind, so entdeckt man eine \emph{vollständige Verwirrung des Textes}. Der ganze Abschnitt in dem \emph{bāb alǵamʿ walnuḳṣān} von \GoA{19}{S. 19}, Z. 12 (Übers. \GoX{ro-en-27}{S. 27}, Z. 2 v. u.) bis \GoA{21}{S. 21} unten (Übers. \GoX{ro-en-31}{S. 31} bei \emph{Demonstrations}) gehört in ein „Kapitel von der Multiplikation und \emph{Division}“. Löst man ihn aus seiner jetzigen Stelle heraus, so schließen sich an die wenigen Sätze über Addition und Subtraktion von Aggregaten sofort die \emph{geometrischen Beweise}, deren Anfänge oben mitgeteilt sind. \emph{In der lateinischen Übersetzung} (\textsc{Libri} \GoX{ge-la-269}{S. 269 ff.}) \emph{liegt die gleiche Textverderbnis vor}, sie ist sogar durch Wegfall der Worte \emph{de divisione} noch um eine Stufe weiter fortgeschritten.} ........

\ListItem{„Was anlangt den \emph{Grund} für die Wurzel von zweihundert ohne zehn, addiert zu (vereinigt mit) zwanzig ohne die Wurzel von zweihundert ...“ (Zeichnung.)}
\ListItem{„Was anlangt den \emph{Grund} für die Wurzel von zweihundert ohne zehn, subtrahiert von zwanzig ohne die Wurzel von zweihundert ...“ (Zeichnung.)}
\ListItem{„Was anlangt einhundert und ein Vermögen ohne zwanzig Wurzeln, dazu addiert (damit vereinigt) fünfzig und zehn Wurzeln ohne zwei Vermögen ...“ (Ohne Zeichnung.)}
\emph{Das Kapitel der sechs Fragen} (S. \GoA{25}{25} bis \GoA{29}{29}). Die erste von den sechs ... Die zweite Frage ... Die dritte Frage ... Die vierte Frage ... Die fünfte Frage ... Die sechste Frage ...

\Pg{26}\emph{Das Kapitel der vermischten Fragen.} (Überschrift in besonderer Zeile; 33 mehr oder minder ausführlich behandelte Beispiele; S. \GoA{30}{30} bis \GoA{48}{48} oben).

\emph{Das Kapitel der kaufmännischen Geschäfte} (\AR{باب المعاملات}, als Überschrift; drei Beispiele. S. \GoA{48}{48} bis \GoA{50}{50}).

\DispC{[\emph{Zweiter Hauptteil} — ohne besondere Hervorhebung:]\\[4pt] \emph{Kapitel der Messung} (S. \GoA{50}{50} bis \GoA{64}{64}).}
Das Kapitel ist eine lose Aneinanderreihung von geometrischen Definitionen, Eigenschaften von Figuren und Formeln mit Hervorhebung durch Stichworte.

\DispC{[\emph{Dritter Hauptteil} — mit Hervorhebung der Überschrift:]\\[4pt] \emph{Das Buch der Testamente} (S. \GoA{65}{65}–\GoA{122}{122}).}
\emph{Ein Kapitel davon über das Kapital und die Schuld} (S. \GoA{65}{65} bis \GoA{67}{67}; drei durchgerechnete Beispiele).

\emph{Ein anderes Kapitel von den Testamenten} (S. \GoA{67}{67}, \GoA{68}{68}; zwei erläuterte Beispiele).

\emph{Ein anderes Kapitel von den Testamenten} (S. \GoA{68}{68} bis \GoA{71}{71}; zwei Beispiele).

\emph{In einer anderen Art} (\AR{وجه}) \emph{von Testamenten} ... (S. \GoA{71}{71} bis \GoA{86}{86}. Dieser Anfang kehrt dreimal wieder, und zwar zweimal mit 4, einmal mit 8 Beispielen).

\emph{Das Kapitel vom Testament mit dem Dirhem} (S. \GoA{86}{86} bis \GoA{92}{92}; vier Beispiele).

\emph{Das Kapitel von der Vervollständigung} (\AR{باب التكملة} \emph{bāb altakmilah}, S. \GoA{93}{93} bis \GoA{98}{98}; sieben Beispiele).

\emph{Das Rechenverfahren bei Schicksalswechsel} (\AR{حساب الدور} \emph{ḥisāb aldaur}, computation of returns\Note{Die Übersetzung von \textsc{Rosen} ist falsch. Das Wort \emph{daur} bezeichnet die \emph{wechselseitige Vertauschung} (A gegen B, B gegen A), in unserm Falle Vertauschung von Erblasser und Erben, wenn der Erbe vorher stirbt. Es kann aber auch allgemeiner mit «Schicksalswechsel» wiedergegeben werden, im Sinne eines unvorhergesehenen Ereignisses, das die testamentarische Verfügung aufhebt oder einschränkt.}).

\emph{Ein Kapitel davon über die Verheiratung in der} (letzten) \emph{Krankheit} (S. \GoA{98}{98} bis \GoA{101}{101}; vier Beispiele).

\emph{Das Kapitel von der Freilassung} (von Sklaven) \emph{in der Krankheit} (S. \GoA{101}{101} bis \GoA{116}{116}; fünfzehn Beispiele, darunter einige unter Berufung auf Abū Ḥanīfah, dessen Todesjahr 767 war).

\Pg{27}\emph{Das Kapitel von der Entschädigung bei Schicksalswechsel.} (\AR{العقر فى الدور} \emph{alʿaḳr fīʾldaur}, return of the dowry,\Note{\textsc{Rosens} Übersetzung ist falsch. Es handelt sich um \emph{Entschädigung} für die Verminderung des Werts einer Sklavin infolge Beiwohnung.} S. \GoA{116}{116} bis \GoA{120}{120}; sechs Beispiele, darunter wieder einige unter Berufung auf Abū Ḥanīfah).

\emph{Das Kapitel von der Vorausbezahlung in der Krankheit} (\AR{السلم فى المرض} \emph{alsálam fīʾl maraḍ}, surrender\Note{Das Wort \emph{sălăm} bedeutet gewöhnlich \emph{Vorausbezahlung} vor Empfang der Ware; es scheint sich aber bei den beiden Beispielen um Vorauslieferung oder Verpfändung von Waren zu handeln. Das zugehörige Verbum \emph{áslama} wird von \textsc{Rosen} mit deliver übersetzt.} in illness, S. \GoA{121}{121}, \GoA{122}{122}; zwei Beispiele).

Schon diese Inhaltsübersicht kann zum Nachdenken über die Gründe anregen, die den Verfasser veranlaßt haben, drei nach unserer Auffassung ganz heterogene Gegenstände unter dem Sammeltitel \emph{kitāb alǵabr walmuḳābalah} zu vereinigen. Es wäre auch leicht, zu zeigen, wie sich im 10. und 11. Jahrhundert eine Scheidung vollzieht, so daß die Algebra, das Geschäftsrechnen, die praktische Geometrie und die einzelnen Teile der Erbteilungspraxis in besonderen Schriften behandelt werden. Da uns aber vorerst die Quellen und Vorbilder von Muḥammad b. Mūsās Algebra und die Frage nach dem Grade seiner Selbständigkeit beschäftigen sollen, wird eine kurze Darstellung der bisher über diese Dinge geäußerten Urteile dem neuen Versuch, zu einer Entscheidung zu gelangen, vorausgeschickt werden müssen.

Kurz und bündig faßt \textsc{Cossali} 1797 in seiner Geschichte der Algebra\Note{\textsc{Cossali}, Origine, trasporto in Italia, primi progressi in essa dell'algebra, Parma 1797. Da mir das Werk zur Zeit nicht zugänglich ist, muß ich die unsern Autor betreffende Stelle nach der Übersetzung von \textsc{Colebrooke} (Dissertation, S. LXXIX) wiedergeben.} seine Überzeugung zusammen. Nichts von geschichtlichen Tatsachen spricht für die Ansicht, daß Muḥammad b. Mūsā die Algebra, die er die Muhammedaner lehrte, den Griechen entlehnte. Er entstammte einem Lande, das weit von Griechenland entfernt war und an Indien grenzt, er war bewandert in der Sprache der Inder, beschäftigte sich eingehend mit indischen Schriften, die er übersetzte, verbesserte, auszog und vervollkommnete, und er war der erste Lehrer der Algebra bei den Muhammedanern. Wenn er \Pg{28}sie also nicht den Griechen entnommen hat, so muß er sie entweder selbst erfunden oder von den Indern entlehnt haben; das letztere aber ist das Wahrscheinlichere.

Auf Grund ausgedehnter Studien in den Quellen der indischen Mathematik und ihrer Vergleichung mit dem Originaltext der Algebra Muḥammad b. Mūsās einerseits, der Arithmetik Diophants andererseits kommt \textsc{Colebrooke} 1817 in seiner \emph{Dissertation} zu dem gleichen Ergebnis: „Neither that comparison, nor the exclusive consideration of the \emph{Khuwárezmí's} performance, leads to any other conclusion, than, as before intimated, that, being conversant with the sciences of the Hindus, especially with their astronomy and their method of numerical calculation, and being the author of the earliest Arabic treatise on Algebra, he must be deemed to have learnt from the Hindus the resolution of \emph{simple and quadratic equations}, or, in short, Algebra, a branch of their art of computation.“

Auch der Umstand, daß die Darstellungsform der arabischen Algebra von der indischen abweicht und in manchem mehr der diophantischen Behandlungsweise gleicht, ist nach \textsc{Colebrooke} von keinem Belang gegenüber der Tatsache, daß die Araber den Diophant erst gegen Ende des 10. Jahrhunderts kennen lernten und die erste Schrift über Algebra von einem Astronomen herrührt, der die indische Mathematik in allen ihren Zweigen studiert hatte und die indische Rechenkunst seinen Landsleuten zugänglich machte (Diss. S. XXI.). Indische und griechische Algebra seien hinreichend verschieden, um die Annahme unabhängiger Entstehung zu rechtfertigen. Wolle man aber annehmen, daß in Verbindung mit der Astronomie und Astrologie auch Keime der Algebra aus dem griechischen Kulturkreis nach Indien gelangt seien, so habe sich dieser zarte Keim jedenfalls auf dem günstigen Boden Indiens schnell und fruchtbar entwickelt (Diss. S. XXII.).

\textsc{Colebrooke} war der erste, der den arabischen Text der Algebra des Muḥammad b. Mūsā wieder ans Licht zog und die Kapitel über Auflösung der quadratischen Gleichungen durch Übersetzung zugänglich machte. Die \emph{vollständige Ausgabe des Textes} durch \textsc{F. Rosen} (1831) bot dann die Möglichkeit, die Gesamtleistung des Verfassers kritisch zu untersuchen. \textsc{Rosen} selbst äußert sich nicht über das Werk als Ganzes und stellt sich in der Quellenfrage durchaus auf den Standpunkt von \textsc{Colebrooke} (vgl. \textsc{Rosen}, Preface S. \GoX{ro-en-ix}{IX}, \GoX{ro-en-x}{X}). Er setzt aber sehr eingehend die Unterschiede zwischen der Form, in der die indischen Astronomen ihre Regeln geben, und der Darstellung \Pg{29}Muḥammad b. Mūsās auseinander: „Bhaskara and Brahmagupta give dogmatical precepts, unsupported by argument, which, even by the metrical form in which they are expressed, seem to address themselves rather to the memory than to the reasoning faculty of the learner: Mohammed gives his rules in simple prose, and establishes their accuracy by geometrical illustrations. The Hindus give comparatively few examples ...: the Arab, on the contrary, is remarkably rich in examples, but he introduces them with the same perspicuous simplicity of style which distinguishes his rules. In solving their problems, the Hindus are satisfied with pointing at the result ...: the Arab shows the working of each example at full length, keeping his view constantly fixed upon the two sides of the equation, as upon the two scales of a balance ...“

\textsc{Rosen} ist der erste, der den \emph{elementaren Charakter} der ersten arabischen Algebra betont, indem er auf die eigenen Worte des Verfassers hinweist, „that the caliph Al Mamun encouraged him to write a \emph{popular} work on Algebra“. Diesem Hinweis begegnen wir auch bei \textsc{Libri} (a. a. O., S. 121 „un traité d'algèbre populaire“), der den Satz „Quant à l'algèbre, tout concourt à prouver que les Arabes l'ont reçue des \emph{Indiens}“ S. 118 ff. durch die Betonung des ganz verschiedenen Charakters der von Diophant behandelten algebraischen Aufgaben zu stützen sucht.

Aus der Angabe Muḥammad b. Mūsās, daß ihn das Interesse des Khalifen für die Wissenschaften zur Abfassung seines Werkes ermutigt habe, wird bei \textsc{Sédillot} ein Auftrag Almaʾmūns, „de composer un traité d'algèbre populaire“ (Matériaux pour servir à l'hist., 1845–49, S. 447), oder „de rédiger des éléments d'algèbre“ (J. As., 5. Serie, II, 1853, S. 325). Die Doppelbezeichnung \emph{Gebr et Mokabalah} habe allem Anschein nach den Arabern zur Bezeichnung des Werkes von Diophant gedient,\Note{Diese Ansicht scheint sich darauf zu stützen, daß im Fihrist (S. 283, ed. \textsc{Flügel}) das Werk des Abu ’lwafā den Titel \AR{تفسير كتاب ديوفنطس فى الجبر} führt. Es ist aber ganz natürlich, daß Abu ’lwafā am Ende des 10. Jahrhunderts den landläufigen Terminus wählte, um die „Algebra“ von der theoretischen „Arithmetik“ \AR{ارثماطيقى} zu unterscheiden.} der stets mit Recht als der Erfinder, „le véritable inventeur“ (J. As., a. a. O., S. 326) der Algebra gegolten habe. Aus dem Umstand, daß Abu ’lwafā (gest. 998) den Diophant übersetzt oder kommentiert habe, dürfe man nicht schließen, daß erst er die Araber mit diesem Autor bekannt gemacht habe; er habe auch den Euklid übersetzt, und \Pg{30}doch seien die Elemente des Euklid seit den Zeiten von Hārūn al-Raschīd in den Schulen von Bagdad gelehrt worden. Auch \textsc{Rosen} gebe zu, daß Muḥammad b. Mūsā seine Aufgaben nach denselben Regeln löse, die Diophant befolgt habe, und die nur weniger leicht verständlich von den indischen Mathematikern gelehrt worden seien. Wenn der Araber nicht die unbestimmten Aufgaben zweiten und ersten Grades behandle, so finde man die Erklärung dafür in der Vorrede des Buches; es war „un livre élémentaire, un manuel pratique à l'usage du peuple“, und die Kenntnisse der Araber umfaßten sicherlich ein viel weiteres Gebiet (un horizon plus vaste), da sie sich sogar mit Gleichungen dritten Grades beschäftigten. Die von \textsc{Rosen} beigebrachten Gründe für den indischen Ursprung der arabischen Algebra seien also wenig überzeugend; auch auf den Ausdruck „qui Indorum dictus est“ im Liber augmenti et diminutionis könne nichts gegeben werden. Wenn \textsc{Chasles} bewiesen habe, daß selbst unsere zehn Ziffern dem christlichen Westen schon zur Zeit des Boëtius bekannt waren, was bleibe da noch für die Inder übrig? Man dürfe nicht vergessen, daß das Werk des Diophant nur unvollständig auf uns gekommen sei, und daß wir auch keinen der Kommentare besitzen, die die Gelehrten der alexandrinischen Schule und die berühmte Hypatia selbst hinzugefügt haben. Konnten die sieben verlorenen Bücher nicht höhere Theorien enthalten? Konnte nicht ein Grieche jener Zeit die Algebra seines Zeitgenossen vervollkommnet haben? Können nicht Aryabhatta und Brahmegupta einfach Abschreiber der alexandrinischen Gelehrten gewesen sein? Alles spreche dafür, daß Bhaskara aus arabischen, Brahmegupta aus griechischen Quellen geschöpft habe. Die Priorität der Griechen könne auf dem Gebiet der Algebra ebensowenig bestritten werden als auf anderen Gebieten der Wissenschaft, und weder die Griechen noch die Araber hätten von den Indern wissenschaftlich etwas zu lernen gehabt (S. 461).

Es war notwendig, diesen scharfen Protest gegen die Überschätzung der Inder in einiger Ausführlichkeit wiederzugeben, da er sowohl \textsc{Hankel} wie \textsc{Cantor} entgangen zu sein scheint. Ob sich \textsc{Woepcke} mit der Quellenfrage eingehender beschäftigt hat, ist mir nicht bekannt; er scheint ganz auf dem Boden der herkömmlichen Überlieferung zu stehen, da er Alkhârizmî den Autor nennt, „que nous pouvons considérer comme l'introducteur par excellence de l'astronomie, de l'algèbre et de l'arithmétique indiennes parmi les Arabes de l'orient“ (J. As., 6. Sér., Bd. I, 1863, S. 514).

\Pg{31}Die erste aus einer kritischen Betrachtung der Mathematikgeschichte hervorgegangene Würdigung der vollständigen Algebra Muḥammad b. Mūsās verdanken wir \textsc{Hankel} (Zur Geschichte der Mathematik in Alterthum und Mittelalter, 1874, S. 259 bis 264 und S. 271). Was die indische Mathematik anlangt, so kann nach ihm kein Zweifel darüber sein, daß die Männer, die sie in ihrer originalen Weise entwickelten, selbständige wissenschaftliche Forscher waren (S. 181). Sie seien zwar, was die materielle Seite der Algebra betrifft, nicht eben viel über das hinausgekommen, was auch Diophant bereits geleistet habe, aber wenn man unter Algebra die Anwendung arithmetischer Operationen auf zusammengesetzte Größen aller Art, mögen sie rationale oder irrationale Zahl- oder Raumgrößen sein, versteht, so seien \emph{die gelehrten Brahmanen Hindustans die wahren Erfinder} der Disziplin. Ihre größte Leistung liege auf dem Gebiete der unbestimmten Analytik. Seit Āryabhaṭṭa kennen die Inder eine Methode, um die Gleichung ersten Grades $ax+by=c$ in ganzen Zahlen aufzulösen; die Methode der Auflösung der unbestimmten Gleichung zweiten Grades nennt \textsc{Hankel} das Feinste, was in der Zahlenlehre vor \textsc{Lagrange} geleistet worden sei. Da nun am Ende aller griechischen Wissenschaft ohne Vermittlung mit dem, was diese bis dahin geleistet hatte, plötzlich auch auf griechischem Boden die Algebra in einer Form, wie sie niemals am Anfang einer selbständigen Entwicklung statthaben kann, und in einem zwar vorgeschrittenen, doch unfertigen, hastigen Zustande erscheine, in Indien aber eine organisch reiche Entwicklung der Wissenschaft vorliege, welche die Algebra Diophants beinahe vollständig umschließe, so sei es wahrscheinlich genug, daß diese nur ein abgerissener Zweig von dem Baume indischer Wissenschaft sei, der, nach Alexandrien verpflanzt zwar neu zu treiben begonnen habe, doch, ohne Wurzeln schlagen zu können, bald spurlos untergegangen sei (S. 204). Das Verhältnis Diophants zu den Indern sei so zu denken, daß er bereits eine bunte Mannigfaltigkeit von Aufgaben vorfand, die er dann, mit eigenen scharfsinnigen Entwicklungen versehen, in einer dem griechischen Geiste entsprechenderen Form zusammenstellte (S. 205).

Auch der erste, rein mathematische Teil von Muḥammad b. Mūsās Algebra errege bei seiner Dürftigkeit wenig sachliches Interesse. Die Abweichungen von der Algebra der Inder seien indessen erheblich genug, um der Annahme indischer Entlehnung Schwierigkeiten zu bereiten. Besonders auffallend findet \textsc{Hankel}, \Pg{32}daß Muḥammad b. Mūsā die Zeichensprache seiner indischen Vorbilder gänzlich ignorierte. Da aber auch erhebliche Unterschiede gegen Diophant vorhanden sind, so bleibe nur die Annahme, daß er nach einer Tradition arbeitete und mit jenen Operationen \emph{al ǵebr wʾal muḳabala} seine Landsleute nichts durchaus Neues und Fremdes lehrte. Diese Tradition müsse bei den \emph{Syrern} und den \emph{Persern} vorausgesetzt werden. Bei ihnen möge sich unter dem doppelten Einflusse griechischer und indischer Wissenschaft diese vermittelnde Algebra, die Züge der einen und der andern trage, aber hinter beiden an wissenschaftlichem Werte zurückstehe, herausgebildet haben.

Die höchste Einschätzung der indischen Algebra und die entschiedenste Leugnung irgendwelchen Zusammenhangs zwischen der arabischen und indischen Algebra finden wir bei \textsc{L. Rodet} (L'algèbre d'Alkhârizmi, J. As., 7. Sér., Bd. 11, 1878, S. 5 bis 98). Auf Grund eines erneuten Studiums der Originaltexte kommt dieser Gelehrte zu folgenden Ergebnissen:

1) Es gab in \emph{Indien} spätestens seit Ende des 5. Jahrh. eine Schule von Algebraikern, die in diesem Zweige der mathematischen Wissenschaft erstaunliche Fortschritte erzielt hatte. Diese Schule, vielleicht befruchtet durch eine erste Grundlage griechischen Wissens, vielleicht auch im Besitz von wissenschaftlichen Kenntnissen, die auf babylonische Quellen zurückgehen, ist der griechischen Schule sowohl in Hinsicht auf Allgemeinheit der Ideen als auf Eleganz der Rechnung unendlich überlegen.

2) Die \emph{Araber} haben entgegen ihren eigenen Versicherungen die indische Wissenschaft \emph{nicht} nach dem Westen gebracht. Muḥammad b. Mūsā insbesondere hat in seiner Algebra nichts gelehrt, was an seinen um beinahe ein Jahrhundert älteren Vorgänger Brahmagupta oder selbst an den drei Jahrhunderte älteren Āryabhāṭṭa erinnert. Seine Ideen, seine Methode, sein Rechenverfahren sind rein griechisch und in vielen Fällen absolut identisch mit dem, was wir in dem Werke Diophants geübt sehen.

\textsc{Rodets} Untersuchung beginnt jeweils mit einem Passus aus Muḥammad b. Mūsās Algebra und stellt seinen Methoden die Originalstellen aus Bhāskara und Āryabhāṭṭa mit Übersetzung sowie Zitate nach \textsc{Colebrookes} Übersetzung von Brahmagupta einerseits, den griechischen Diophant mit Übersetzung andererseits gegenüber; sie erstreckt sich auf die Behandlung der positiven und negativen \Pg{33}Größen in algebraischen Ausdrücken, auf das Verfahren, die Endgleichung herzustellen, auf die Methode der Auflösung der vollständigen Gleichung zweiten Grades und auf die Interpretation der doppelten Lösung für den Fall zweier positiver Wurzeln. Auch die Wichtigkeit der Terminologie wird gebührend hervorgehoben: les expressions choisies par un écrivain créateur, comme Al-Khârizmi, d'un vocabulaire scientifique, permettent souvent d'appercevoir quelle est au fond l'idée qui l'a conduit au choix de ces expressions, et, par conséquent, de se rendre compte, jusque dans les plus intimes détails, de ses notions scientifiques. Weniger glücklich sind Bemerkungen wie die, daß Muḥammad b. Mūsā den Diophant in einer syrischen oder Pehleviübersetzung oder gar im Urtext gelesen haben könne, und daß den baktrischen Persern, unter denen Al-Khârizmi aufwuchs, die \emph{principes de l'algèbre grecque} bekannt gewesen seien. Es beweist gewiß auch nichts für eine Bekanntschaft des Muḥammad b. Mūsā mit Diophant, wenn ein Autor des 16./17. Jahrhunderts wie Behā eddīn eine Definition von \emph{alǵabr walmuḳābalah} gibt, die nach \textsc{Rodet} die buchstäbliche Übersetzung einer Diophantstelle sein soll (S. 38, 39, 43). Besonders aber dürfte nicht Bhāskara, der dem 12. Jahrhundert angehört, durchweg an erster Stelle als Zeuge für den höheren Stand indischer Algebra gegen Muḥammad b. Mūsā ins Feld geführt werden.

Seit \textsc{Rodet} hat kein Sanskritist oder Arabist mehr den Text des Muḥammad b. Mūsā genauer untersucht. Wohl aber hat in allerneuester Zeit ein englischer Gelehrter in Simla, \textsc{G. R. Kaye}, den mathematischen Schriften und Methoden der Inder ein erneutes Studium gewidmet und ist dabei zu wenig schmeichelhaften, der \textsc{Rodetschen} Verhimmelung der Inder direkt entgegengesetzten Ergebnissen gekommen. Für unseren Zweck dürfte es genügen, einige Stellen aus der Abhandlung ‘Some notes on Hindu mathematical methods’ (Bibl. Math., 3. Folge, Bd. 11, 1910/11, S. 289 ff.) in Übersetzung wiederzugeben.

S. 289: „In Indien war die Mathematik stets nur die Magd des religiösen Rituals, das gewisse Seiten der Astronomie und Astrologie umfaßte, und der Handelsgeschäfte; es ist fraglich, ob reine Mathematik jemals um ihrer selbst willen in diesem Lande gepflegt wurde. Die Regeln wurden mehr oder weniger als handwerksmäßige Regeln (\emph{rules of thumb}) gelehrt, die man kennen mußte, um Rechnungen zu erledigen, die zur richtigen Ausführung gewisser \Pg{34}religiöser oder halbreligiöser Zeremonien gehörten, oder deren man sich für Zwecke des Handels bedienen mußte. Das Gebiet der Mathematik ist nie als wesentlich für eine höhere Erziehung betrachtet worden und bildet heute höchst selten einen Teil des Lehrgangs der Sanskritschulen in Indien. ...“

S. 298: „Die Hindu sind niemals zuverlässige Beurteiler ihrer eigenen Methoden gewesen, und wir dürfen die Meinungen von zeitgenössischen Fremden nicht vernachlässigen, wenn sie zugänglich sind. Glücklicherweise können wir die Ansichten Alberunis anführen, eines tüchtigen Mathematikers und besonnenen Kritikers, der Indien in der Zeit zwischen Brahmagupta und Bhaskara besuchte. Die Ansichten Alberunis sind den Hindu nicht besonders günstig, was ihre mathematischen Fähigkeiten anlangt, aber das nimmt seiner Kritik nichts an Wert, wie manche Hindu meinen. Er schreibt wie folgt (Alberuni's India ed. \textsc{E. C. Sachau} I, p. 25): ‚Man findet meist, daß selbst die sogenannten wissenschaftlichen Sätze der Inder sich in einem Zustand äußerster Verwirrung befinden, bar jeder logischen Ordnung ..., da sie sich nicht zu den Methoden streng wissenschaftlicher Deduktion erheben können‘. Und weiter: ‚Ich begann ihnen die Elemente darzulegen, auf welchen diese Wissenschaft ruht, und ihnen einige Regeln der logischen Deduktion und die wissenschaftliche Methode aller Mathematik auseinanderzusetzen; da scharten sie sich um mich zusammen von allen Seiten‘. Die Belege, die wir gegeben haben, sind geeignet, die Ansicht Alberunis zu bestätigen; wir müssen schließen, daß die indischen Mathematiker kein Interesse an dem hatten, was wir mathematische \emph{Methode} nennen. Sie gaben keine Definitionen, sie bewahrten wenig logische Ordnung, sie kümmerten sich nicht darum, ob die Regeln, deren sie sich bedienten, gehörig bewiesen waren oder nicht, und waren im allgemeinen gleichgültig gegen grundlegende Prinzipien. Sie schätzten Mathematik nie als einen Gegenstand des Studiums, und in der Tat kann ihr Verhältnis zur Wissenschaft als entschieden \emph{unmathematisch} gekennzeichnet werden.“

Die Darstellung, die \textsc{M. Cantor} in den drei Auflagen seiner Vorlesungen von der ältesten Geschichte der arabischen Mathematik und insbesondere von den Beziehungen zwischen der arabischen und griechischen bzw. indischen Mathematik gegeben hat, stützt sich im wesentlichen auf die von \textsc{Colebrooke} und \textsc{Rosen} beigesteuerten Übersetzungen und auf die Vorarbeit \textsc{Hankels}; \textsc{Rodets} Untersuchungen \Pg{35}sind nur bei der Besprechung der indischen Algebra einigemal zitiert. Das Verhältnis Muḥammad b. Mūsās zu seinen Quellen wird im ganzen zweifellos richtig dahin bestimmt, „daß als indisch vornehmlich die Rechenkunst, als griechisch dagegen, wenn auch nicht unter Ausschließung jeglicher aus Indien stammender \emph{Veränderung}, die Algebra sowie die Geometrie, mit anderen Worten die eigentliche wissenschaftliche Mathematik sich erweist“. Auf das Urteil über die letzte Hälfte der Algebra, in der „in den Augen des Verfassers wohl der Schwerpunkt seiner Aufgabe liegen mochte“, ist schon oben hingewiesen worden. Die \emph{Messungen} werden als griechisch, die „nur uneigentlich der Algebra zugeteilte \emph{Regel de tri}, welche in der Fortsetzung von Alchwarizmîs Werke auftritt und ähnlich bei griechischen Schriftstellern uns nicht bekannt ist“, wird als indisch angesprochen. Mindestens die geometrischen Beweise für die Auflösung unrein quadratischer Gleichungen sind griechisch; wahrscheinlich hat die griechische Algebra von Euklid über Heron zu Diophant eine vollkommen selbständige Entwicklung erfahren; anderthalb Jahrhunderte nach Diophant erschienen griechische Gelehrte am persischen Hofe; von ihnen kann manches, was uns griechisch nur bei Diophant erhalten ist, mitgeführt worden sein; mag Alchwarizmî auch der erste arabische Schriftsteller über seinen Gegenstand gewesen sein, so hat er doch keinenfalls einen für seine Landsleute neuen Gegenstand behandelt, vielmehr mußte durch mündliche Lehre, entnommen aus persönlichen Übertragungen fremdländischen Wissens oder aus Schriften, die in nicht-arabischer Sprache verfaßt waren, schon bekannt gewesen sein, was Herstellung und was Gegenüberstellung sei. Griechische Elemente wiegen in der Algebra weitaus vor; der Name des Quadrats der Unbekannten kann keinesfalls aus dem indischen \emph{varga}, wohl aber aus dem griechischen \Gr{δύναμις} abgeleitet werden, der Name „Wurzel“ für die Unbekannte könnte auf verschiedenen Umwegen aus \Gr{ῥίζη} entstanden sein, der Name \emph{schai}, Sache, erinnert an das ägyptische \emph{hau}, die Buchstabenfolge der Figuren ist griechisch. Wer den Satz schrieb, daß die Einheit Wurzel jeder Zahl und außerhalb der Zahl ist, mußte auch in der Zahlenlehre der Neupythagoräer wohl geschult sein und Kenntnisse in der spekulativen Arithmetik besitzen, die unmittelbar oder mittelbar auf Nikomachus und Theon von Smyrna zurückweisen. Die Einführung der Algebra muß aber schon hinlänglich lange Zeit vor Alchwarizmî stattgefunden haben, um die Möglichkeit zu gewähren, \Pg{36}daß jene Begriffe und die für dieselben erfundenen Kunstausdrücke unter den \emph{Fachleuten} — denn für solche schrieb Alchwarizmî — schon landläufig geworden sein konnten.

Nach \textsc{Cantor} ist noch \textsc{S. Günthers} Geschichte der Mathematik (I, Leipzig 1908) zu nennen; das Werk kann aber, soweit unsere Fragen in Betracht kommen, keinen Anspruch auf Selbständigkeit machen, und so sei nur das Urteil verzeichnet, daß Muḥammad b. Mūsā der erste „wirklich hervorragend produktive“ Mathematiker des Ostens war, und daß sein algebraischer Auflösungsmodus „original“ ist (a. a. O., S. 201, 204).

Die Übersicht zeigt, daß es kaum eine denkbare Lösung der Quellenfrage gibt, die nicht versucht worden wäre, und keine Ansicht, die nicht durch ein entgegengesetztes Urteil wieder aufgehoben würde. \emph{Fortschritte in der Klärung der Streitpunkte werden nur möglich sein durch Zuziehung neuer handschriftlicher Quellen, durch Diskussion der äußeren Vorbedingungen für die Entstehung einer mathematischen Literatur bei den Arabern, durch wirkliches Eingehen auf die Absichten und Ziele des Autors und durch genauere Analyse der Terminologie.}

\ChHead{H5}{V. Zur Geschichte der arabischen Zahlbezeichnungen}{V. Zur Geschichte der arabischen Zahlbezeichnungen}{V. Zahlbezeichnungen}
Es kann nicht oft und nachdrücklich genug gesagt werden, daß die Araber, die die persischen und römischen Provinzen überfluteten, weder Rechtswissenschaft noch Staatsverwaltung fertig mitbrachten, sondern gezwungen waren, die Verwaltungsmethoden und Rechtsformen der eroberten Länder im wesentlichen unverändert zu übernehmen. Daß es ihnen mit erstaunlicher Schnelligkeit gelang, sich in die größeren Verhältnisse hineinzufinden und nicht nur die staatlichen Einrichtungen, sondern auch alle andern Früchte einer alten, ausgereiften Kultur sich zu eigen zu machen, ist bekannt. Das wäre aber gewiß unmöglich gewesen, wenn der geistige Abstand zwischen dem Eroberervolk und den zeitgenössischen Persern, Griechen und Ägyptern so groß gewesen wäre, wie man bis in die neueste Zeit anzunehmen pflegte. Insbesondere darf man sich die städtischen Araber, die Träger der geistigen und politischen Bewegung, nicht als halbe Wilde vorstellen, die vor dem Auftreten Muhammeds jedem Kultureinflusse von seiten der Nachbarvölker unzugänglich gewesen wären (\textsc{Cantor} \Pg{37}I³, S. 693) oder gar in der Zeit, zu der sie für die Geschichte der Mathematik wichtig werden, kaum hätten schreiben können. \textsc{Woepcke} durfte sich 1863 mit seinem Satze „lorsque les Arabes sortirent du désert..., ils possédaient à peine l'écriture“ noch auf \textsc{Silvestre de Sacys} Mémoire vom Jahre 1831 berufen,\Note{\textsc{F. Woepcke}, Mémoire sur la propagation des chiffres indiens, Journ. As., 6. Sér., Bd. 1, S. 236.} heute aber können \textsc{Silvestre de Sacys} Grammaire arabe von 1810 und die Abhandlungen von \textsc{Gesenius} in der Enzyklopädie von \textsc{Ersch} und \textsc{Gruber} aus dem Jahre 1820 nicht mehr als Quellen für unsere Kenntnis des arabischen Schriftwesens benützt werden (\textsc{Cantor} I³, S. 707). Authentische Urkunden und Schriftdenkmäler, die bis in die erste Zeit des Islam zurückreichen, enthüllen die überraschende Tatsache, „daß die arabische Schrift schon damals eine Form besaß, die von der gewöhnlichen, später Neskhī \AR{نسخى} genannten Schrift kaum verschieden ist, desto mehr aber von der eckig steifen «kufischen» Schrift, die man für die Mutter der Kursivschrift gehalten hatte“. Es steht jetzt fest, daß sich die arabische Schrift im 4. und 5. nachchristlichen Jahrhundert aus der nabatäischen Kursive entwickelt hat; aus ihrem Alphabet entstand durch Hinzufügung der arabischen Laute \AR{ث}, \AR{خ}, \AR{ذ}, \AR{ض}, \AR{ظ}, \AR{غ} das alte arabische Alphabet, dessen Buchstabenfolge in den diesen Zeichen erteilten Zahlwerten \AR{ث} = 500, \AR{خ} = 600, \AR{ذ} = 700, \AR{ض} = 800, \AR{ظ} = 900, \AR{غ} = 1000 erhalten geblieben ist.\Note{Vgl. die Abhandlung von \textsc{B. Moritz} in der Enzyklopädie des Islām, 7. Lief., 1910, S. 399 und die dazu gehörigen Schrifttafeln.} Von ihrem Ursprungsort aus, der vielleicht in Petra, vielleicht in dem damals aufblühenden Ghassanidenreiche zu suchen ist, hat sich die Schrift mit dem Handelsverkehr nach Norden und Süden verbreitet. Sie war im 6. Jahrhundert wohl schon im ganzen nordarabischen Sprachgebiet bekannt und dürfte besonders in den beiden Städten, die den Ausgangspunkt der religiös-nationalen Bewegung bildeten, in Mekka und Medina, in Gebrauch gewesen sein.

Ganz unschätzbare Quellen für die Geschichte der Übertragung griechisch-ägyptischer Verwaltungs- und Rechenpraxis in die Sprache und Schrift der arabischen Herren stehen uns seit längerer Zeit in den \emph{Papyri von el-Faijūm} und andern Fundorten (Sammlung Erzherzog \textsc{Rainer}), seit einigen Jahren in denen des \emph{Aphroditofundes} zu Gebote. Eine auch dem Nichtarabisten zugängliche \Pg{38}Übersicht über die Schätze der erstgenannten Sammlung enthält der „Führer durch die Ausstellung“ in seiner von \textsc{J. von Karabacek} bearbeiteten „Arabischen Abtheilung“ (Wien 1894); die wichtigsten arabisch-griechischen Urkunden des Aphroditofundes sind von \textsc{C. H. Becker} veröffentlicht und bearbeitet worden.\Note{\textsc{C. H. Becker}, Veröffentlichungen aus der Heidelberger Papyrus-Sammlung III. 1, Papyri \textsc{Schott-Reinhardt} I, 1906. Derselbe, Neue arabische Papyri des Aphroditofundes, Der Islam, Bd. 2, 1911, S. 245.} Sie vermitteln in ihrer Gesamtheit ein fast lückenloses Bild von der fortschreitenden Arabisierung des Schrift- und Rechnungswesens, zugleich auch den Beweis eines überraschend langen und zähen Festhaltens der Araber an den \emph{griechischen Zahlzeichen}. Viele Urkunden von Behörden, selbst Erlasse arabischer Heerführer aus der Eroberungszeit sind nur griechisch geschrieben; man wird aber annehmen dürfen, daß die Eroberer auch ihrer eigenen Sprache sofort Geltung zu verschaffen wußten, und daß \emph{zweisprachige Erlasse} wie jene „im 22. Jahre d. H. am 25. April 643 n. Chr. ausgefertigte ebenso prächtige, wie unschätzbare Urkunde des Unterfeldherrn ʿAbd allâh ibn Ǵâbir, die in der Papyrussammlung Erzherzog \textsc{Rainer} als das älteste Schriftdenkmal des Islâm bewahrt wird“,\Note{\textsc{J. v. Karabacek}, Zur orientalischen Altertumskunde, Sitzungsber. der ph.-hist. Kl. d. Kais. Ak. d. W., Bd. 161, 1909, S. 62. Der griechische Teil ist geschrieben von dem Notar und Diakon Johannes, der arabische von Ibn Ḥadīd.} durchaus keine Ausnahme darstellen. Während sich die eingesessene Bauernbevölkerung noch der koptischen, die handel- und gewerbtreibende Bevölkerung der Städte und die Beamtenschaft vorwiegend der griechischen Sprache im Geschäftsverkehr bedienten, haben die im Lande heimisch gewordenen Araber ebenso selbstverständlich ihre Briefe und Mitteilungen arabisch geschrieben. Die obersten Regierungsbehörden konnten am frühesten daran denken, ihre amtlichen Verfügungen \emph{nur} arabisch abzufassen; ihre Verbreitung in der fremdsprachigen Provinz konnte nach wie vor nur durch Ausfertigung zweisprachiger Urkunden oder durch Herstellung griechischer und koptischer Übersetzungen erfolgen. In dem oben erwähnten Erlasse steht das Arabische an zweiter Stelle, später ist das Umgekehrte häufiger; noch aus dem Jahre 80 d. H. ist ein rein griechischer Erlaß bekannt. In den zweisprachigen Urkunden aus der Zeit des Statthalters Qorra b. Šarīk (im Amte 90–96 d. H. = 708–714 n. Chr.), die \textsc{C. H. Becker} a. a. O. veröffentlicht hat, erscheinen die Zahlen des griechischen, an zweiter Stelle stehenden \Pg{39}Textes, der für die Empfänger jedenfalls der wichtigere war, stets zuerst „in Ziffern“, dann „in Worten“, die Jahreszahl in Ziffern; im arabischen Text sind alle Zahlenangaben in Worten ausgeschrieben. Ein Beispiel (\textsc{C. H. Becker}, Papyri \textsc{Schott-Reinhardt}, S. 82/83; vgl. die Abbildung der Urkunde auf Taf. VI) mag als Beleg dienen:

\par\addvspace{5pt}\needspace{6\baselineskip}\NumAr{3}{..... انّه اصابكم من}
\nobreak\NumAr{4}{جزية سنة ثمان وثمنين اربع مائة دينٰر واحد وستّين}
\nobreak\NumAr{5}{ونصف دينٰر عددا ومن ضريبة الطعام مئتين إردبّ}
\nobreak\NumAr{6}{قمح وسبعين إردبّا وثلث إردبّ ونصف ويبة}
\nobreak\NumAr{7}{وكتب راشد فى صفر من سنة احدى وتسعين}
\ShortRule
\NumLine{9}{... \Gr{Ἔλαχεν ὑμῖν} (\Gr{ὑπὲρ}) \Gr{δημοσίω}(\Gr{ν}) \Gr{ἰνδ}(\Gr{ικτι})\Gr{ό}(\Gr{νος}) \Gr{ϛ κ}(\Gr{α})\Gr{τὰ Ἀρ}(\Gr{αβας})}
\NumLine{10}{\Gr{ἔτου}(\Gr{ς}) \Gr{πη αρ}(\Gr{ί})\Gr{θ}(\Gr{μια}) \Gr{ν}(\Gr{ομισμάτια}) \Gr{υξα}𐅵 \Gr{τετρακοσίω}(\Gr{ν}) \Gr{ἑξήκοντα ἓν ἥμισυ}}
\NumLine{11}{(\Gr{ὑπὲρ}) \Gr{ἐμβολῆ}(\Gr{ς}) \Gr{σί}(\Gr{του}) \Gr{ἀρτ}(\Gr{άβας}) \Gr{σο }\Strk{\Gr{γ}}\Gr{ }\Strk{\Gr{ι}}\Gr{β διακοσία}(\Gr{ς}) \Gr{ἑυδομήκοντα τρίτον}}
\NumLine{12}{\Gr{δωδέκατο}[\Gr{ν}] [\Gr{μόνα}. \Gr{Ἐ}]\Gr{γρά}(\Gr{φη}) \Gr{μη}(\Gr{νὸς}) \Gr{Θω}(\Gr{θ}) \Gr{ἰνδ}(\Gr{ικτι})\Gr{ό}(\Gr{νος}) \Gr{ὀγδόης}}
\NumLine{13}{... \Gr{σίτου ἀρτ}(\Gr{ά})\Gr{βας σο }\Strk{\Gr{γ}}\Gr{ }\Strk{\Gr{ι}}\Gr{β}.}
\emph{Arabischer Text:}

\NumLine{3}{„..... Es hat euch getroffen von}
\NumLine{4}{der Geldsteuer des Jahres achtundachtzig\Note{griech. 88} vierhunderteinundsechzig}
\NumLine{5}{und ein halber Dinar\Note{griech. „461$\tfrac{1}{2}$, vierhundert, sechzig, eins, ein halb.“} gezählter Münze und von der Naturalauflage zweihundert}
\NumLine{6}{und siebzig Irdabb Weizen und ein Drittel Irdabb und ein halbes Waiba\Note{griech. „Artaben Getreide 270 $\tfrac{1}{3}$ $\tfrac{1}{12}$ zweihundert, siebzig, ein drittel, ein zwölftel, je eines.“}}
\NumLine{7}{Und es hat (dies) geschrieben Rāšid im Ṣafar des Jahres einundneunzig.“}
Im Jahre 87 d. H. (706 n. Chr.) führte nach den Berichten der arabischen Historiker ʿAbdallāh, der Sohn des Kalifen ʿAbdalmelik, die arabische Verwaltung in Ägypten ein. Um dieselbe Zeit hatte der Kalif Alwalīd zu Damaskus den Gebrauch der griechischen Sprache bei der Führung der Steuerregister verboten, \emph{aber für die Zahlzeichen eine Ausnahme zulassen müssen}, „parce qu'il était impossible d'écrire en arabe un, ou \Pg{40}deux, ou trois, ou huit et demi, etc.“\Note{\textsc{Woepcke}, a. a. O., S. 237; nach Theophanis Chronographia, Paris 1655. Von \textsc{Cantor} I³, S. 709 wiederholt.} Daß die Neuerung der rein arabischen Verwaltung noch nicht durchführbar war, beweisen jetzt unsere Texte; vor allem aber wird die von \textsc{Woepcke} beigezogene Stelle durch die zahlreichen über das ganze achte und neunte Jahrhundert, in abnehmender Häufigkeit aber noch bis ins zehnte Jahrhundert reichenden, in einem Beispiel sogar vom Jahre 513 d. H., also 1120 n. Chr. datierten Urkunden belegt und bestätigt, die mitten im arabischen Text griechische Zahlzeichen enthalten und darum im „Führer“ von \textsc{Karabacek} als „arabisch-griechisch“ bezeichnet werden. Auch die \emph{koptischen} Zahlzeichen, die nur eine leichte Modifikation der griechischen sind, mögen in Ägypten angewandt worden sein (\textsc{Woepcke}, a. a. O., S. 238), doch scheinen solche arabische Urkunden aus alter Zeit noch nicht bekannt zu sein. Besonders interessant ist in unserem Zusammenhange ein Palimpsest aus dem Anfang des 9. Jahrhunderts, der schon im 7. Jahrhundert, wie die alten Schriftzüge zeigen, von einem Araber benützt worden war, der sich in der Schreibung der griechischen Zahlbuchstaben übte. Er enthält in zwei Reihen die griechischen Zahlbuchstaben von \Gr{α} bis \Gr{ι} und über den beiden ersten die arabischen Zahlwörter (Führer N. 649).

Gegenüber diesen Urkunden treten solche mit \emph{arabischen} Zahlbuchstaben ganz auffallend zurück. Eine Schreibvorlage aus dem 9. Jahrhundert, die die arabischen und griechischen Zahlbuchstaben in Gegenüberstellung enthält, zeigt die Übertragung und gleichzeitige Anwendung der Zeichen. Das älteste bisher bekannt gewordene urkundliche Beispiel ist eine doppelsprachige Steuerurkunde aus dem 8. Jahrhundert, die in dem an zweiter Stelle stehenden arabischen Text die Steuersumme auch in arabischen Zahlbuchstaben bietet (Führer N. 605). Das nächste, zugleich genau datierte Beispiel aus dem Jahre 851 ist eine Bilanz des Schatzhauses von el-Faijūm (Führer N. 761). \textsc{Karabacek} vermutet einen für die große Menge mehr sekreten Charakter dieser Rechnungsweise, zumal sie der Differenzierung der einzelnen Buchstabenwerte durch die diakritischen Punkte entbehre; ich sehe ein Hindernis ihrer Verbreitung im Rechnungswesen auch darin, daß sich diese Buchstabenzusammenstellungen nicht deutlich genug vom Worttext abhoben und leicht zu Verwechslungen und Fehlern Veranlassung geben konnten. Hatte man erst die Zahlen durch die arabischen Worte wiedergegeben, so konnte man die Zeichen auch weglassen, \Pg{41}und so blieb in allen zusammenhängenden Texten, die nicht gerade tabellarische Zusammenstellungen oder sonst gehäufte Zahlen enthalten, bis heute die Wortschrift der Zahlen in Übung, die vom Standpunkt des Mathematikers ein Rückschritt sein mag, aber den Vorzug der größeren Sicherheit besitzt.\Note{Aus Abkürzungen der Wortschrift sind die Dīwānī- oder Kanzleizahlen hervorgegangen, die \textsc{S. de Sacy} auf Tab. VIII seiner Grammaire arabe abgebildet hat; auch die kaufmännischen Zahlen, die \textsc{W. St. Clair-Tisdall} unter dem Namen \emph{Siyāq} Method of Reckoning in seiner Modern Persian Conversation-Grammar (Heidelberg 1902) S. 220 abbildet, sind nichts anderes als stark verkürzte Wortschrift.} Wenn es richtig ist, daß die Benutzung der Buchstaben als Zahlzeichen auf Milet und das 8. Jahrh. v. Chr. zurückzuführen ist,\Note{\textsc{W. Larfeld}, Handbuch der griech. Epigraphik, Bd. I, 1907, S. 419 ff.} so müssen die auf Anwendung des Alphabets gegründeten Zahlbezeichnungen der Hebräer und Syrer griechischem Vorbild nacherfunden worden sein. Das normale semitische Alphabet von 22 Buchstaben führte zunächst glatt durch Einer und Zehner. Dann waren noch 4 Zeichen übrig, die für die Zahlen 100 bis 400 verwendet werden konnten, aber es fragte sich, wie nun die übrigen 5 Hunderter darzustellen waren. Die ältere hebräische und die syrische Zahlenbezeichnung benützen den nächstliegenden Ausweg, indem sie die höheren Hunderter additiv aus Zeichen für die niederen bilden, also 500 = \RtoL{\Wd{HE}{תק}} = 400 + 100 usw. bis 900 = \RtoL{\Wd{HE}{תתק}} = 400 + 400 + 100 setzen. Das gleiche Verfahren ist nach \textsc{S. de Sacy} auch in arabischen Handschriften zu finden. Interessanter ist ein zweites syrisches Verfahren, das für die Hunderter einfach die Zehnerbuchstaben unter Hinzufügung eines diakritischen Punktes einsetzt, denn damit wird die Zahl der Zifferbuchstaben auf zwei Enneaden reduziert. Es ist von hier aus verständlich, wie arabische Schriftsteller — ich erwähne neben An-nadīm, dem Verfasser des Fihrist, auf den kürzlich \textsc{L. C. Karpinski} wieder aufmerksam machte,\Note{\textsc{L. C. Karpinski}, Hindu numerals in the Fihrist, Bibl. Math., 3. Folge, Bd. 11, 1910/11, S. 121, mit einer verkleinerten Reproduktion der Zeichen nach dem Fihrist, S. 120.} noch die in \emph{meinen} Ḳazwīnīstudien behandelte Handschrift\Note{\textsc{J. Ruska}, Ḳazwīnīstudien, Der Islam, Bd. 4, 1913, S. 258.} — die indischen Ziffern für neun Grundzeichen halten konnten, die durch Hinzufügung eines bzw. zweier diakritischen Punkte die Zahlenwerte der Buchstabengruppen \AR{ى} bis \AR{ص} und \AR{ق} bis \AR{ظ} wiedergeben. Hier sind die punktförmigen Nullen der Zehner \Pg{42}und Hunderter und die von 1000 einfach als diakritische Punkte genommen (Fihrist S. 18/19):

\ArPar{وذكر هذا الرجل المقدّم ذكره انّهم فى الاكثر يكتبون بالتسعة الاحرف على هذا المثال ١ ٢ ٣ ۴ ٥ ٦ ٧ ٨ ٩ فاذا بلغ الى ط اعاد الحرف الاوّل ونقّطه تحته على هذا المثال \Dd{1}{١} \Dd{1}{٢} \Dd{1}{٣} \Dd{1}{۴} \Dd{1}{٥} \Dd{1}{٦} \Dd{1}{٧} \Dd{1}{٨} \Dd{1}{٩}\LR{\EndRtl \Note{Die im Ms. stellenweise fehlenden Punkte und die Ziffer 8 bzw. \AR{ض} der zweiten Reihe sind sinngemäß ergänzt.}} فيكون ى ك ل م ن س ع ف ص يزاد عشرة عشرة فاذا بلغ الى صاد يكتب على هذا المثال وينقط تحت كل حرف نقطتين هكذا \Dd{2}{١} \Dd{2}{٢} \Dd{2}{٣} \Dd{2}{۴} \Dd{2}{٥} \Dd{2}{٦} \Dd{2}{٧} \Dd{2}{٨} \Dd{2}{٩} فيكون ق ر ش ت ث خ ذ )ض( ظ\LR{\EndRtl \NoteAgain{36}} فاذا بلغ ظ كتب الحرف الاوّل من الاصل وهو هذا \Dd{3}{آ} )\LR{lies} ا( ونقط تحته ثلث نقط هكذا )\LR{ergänze} \Dd{3}{ا}( فيكون قد اتى على جميع حروف المعجم ويكتب ما شاء ۞}
Ich füge wieder die \emph{wörtliche} Übersetzung bei, da die von \textsc{L. C. Karpinski} mitgeteilte, von Dr. \textsc{A. Yohannan} herrührende „freie“ Übersetzung wie alle sogenannten freien Übersetzungen für kritische geschichtliche Untersuchungen nicht zu gebrauchen ist.

„Und es erwähnte dieser Mann, dessen Erwähnung vorausgeschickt wurde, daß sie meistens mit den neun Schriftzeichen schreiben, gemäß diesen Beispielen: 1 2 3 4 5 6 7 8 9; wenn er dann bis zum ṭ gelangt ist, wiederholt er das erste Zeichen und versieht es mit einem Punkt darunter gemäß diesen Beispielen: \Dd{1}{1} \Dd{1}{2} \Dd{1}{3} \Dd{1}{4} \Dd{1}{5} \Dd{1}{6} \Dd{1}{7} \Dd{1}{8} \Dd{1}{9}, so daß es j k l m n s ʿ f ṣ wird, indem es von zehn zu zehn vermehrt wird; wenn er dann zum ṣ gelangt ist, schreibt er gemäß diesen Beispielen und setzt unter jedes Zeichen zwei Punkte wie folgt: \Dd{2}{1} \Dd{2}{2} \Dd{2}{3} \Dd{2}{4} \Dd{2}{5} \Dd{2}{6} \Dd{2}{7} \Dd{2}{8} \Dd{2}{9}, so daß es ḳ r š t ṯ ḫ ḏ ḍ ẓ wird; und wenn er dann das ẓ erreicht hat, schreibt er das erste Zeichen von Anfang an, nämlich dieses: 1, und setzt darunter drei Punkte wie folgt: \Dd{3}{1}, und es geschieht so, daß er zur Gesamtheit der Zeichen des (arabischen) Alphabets kommt und schreibt, was er will.“

Die beiden Textänderungen zu \AR{\Dd{3}{آ}} ergeben sich von selbst aus dem Zusammenhang. Daß „these subscript dots are used here only as we use Roman numerals“ (\textsc{Karpinski} S. 123, Z. 3 v. u.), ist eine unhaltbare Annahme; in der zweiten Buchstabenreihe ist nicht „\AR{ض} or \AR{غ} omitted“, wie genau nach \textsc{Flügel} (Kitâb al-Fihrist II, S. 10 zu I, S. 19) bemerkt ist, sondern zweifellos nur \AR{ض}; die letzte \Pg{43}Buchstabenreihe ist nicht die der „Persian letters“ — das Wort \emph{muʿǵam} bezeichnet das ganze arabische Alphabet — und stellt nicht „the higher hundreds and 1000“, sondern alle Hunderter ohne Tausend dar. Der Verfasser vergißt im folgenden Satz den Zahlbuchstaben \AR{غ} ausdrücklich zu erwähnen, wie er ja auch das Fortschreiten von 100 zu 100 nicht mehr besonders hervorhebt.

Die Echtheit der Fihriststelle anzuzweifeln (\textsc{Eneström} in Jahrb. über d. Fortschr. d. M., Bd. 41, 1910, S. 53), liegt durchaus kein Grund vor; sie bezieht sich ohne Frage auf die indischen Zahlzeichen — diese sind für den Araber ebensogut „Schriftzeichen“ wie sein eigenes Alphabet — und findet ihr Analogon in andern arabischen Abhandlungen über die Schriften der Völker.\Note{Der Text ließe am Schluß auch die Deutung zu, daß der Inder mit Hilfe seiner mit diakritischen Punkten ausgestatteten 9 Zeichen alle Buchstaben des arabischen Alphabets schreiben kann. Ohne Zweifel besaßen manche Araber, die in fremde Länder kamen, auch Kenntnis fremder Schrift und Sprache. Man muß sich aber hüten, aus dem Interesse einzelner Autoren und ihren vorhandenen positiven Kenntnissen auf eine allgemeine Verbreitung dieses Wissens zu schließen. Was jene etwa beibrachten, ist sehr bald in den Händen unwissender Abschreiber zur vollständigen Unkenntlichkeit entstellt worden. Dies sieht man ebenso aus den im Fihrist S. 13 bis 20 mitgeteilten Schriftproben wie aus denen des Berliner Cod. \textsc{Pertsch} 345 (Ḳazwīnīstudien S. 17, 257). Am häufigsten scheint noch eine gewisse Kenntnis der hebräischen Schrift vorzukommen; was sonst als fremde Schrift ausgegeben wird, ist meist nichts als ein Gemenge arabischer Schriftzeichen und Ligaturen mit indischen Ziffern oder ganz sinnlosen Schnörkeln. Was die Handschriften bieten, ist typographisch nachgebildet in der Bombayer Ausgabe der Iḫwān aṣ-ṣafā I S. 110; wie weit der Unsinn getrieben wird, zeigt eine Angabe über die \emph{persische} Schrift, wonach die neun Zeichen \AR{يك دو سه چهار پنج شش هفت هشت نه}, das sind die ausgeschriebenen persischen Zahlwörter von 1 bis 9, \emph{persische Buchstaben} sein sollen!}

Die den Ġobārziffern bei \textsc{de Sacy} (Gramm. arabe I, Tab. VIII) zur Bezeichnung der Zehner und Hunderter \emph{über}gesetzten Punkte sind natürlich auch nichts anderes als Nullen; man gewinnt aber aus der Anordnung der 3 Punkte für die Zahl 1000 (\AR{\Dd{a}{ا}}) den Eindruck, daß der Ursprung der Punkte in der von \textsc{de Sacy} benutzten Quelle vollständig vergessen ist oder wenigstens dem Abschreiber unbekannt war. \textsc{Karpinski} erwähnt übergesetzte Punkte nach Ibn Waḥšija (Bibl. Math., 3. Folge, Bd. 13, 1913, S. 98).

Eine Auffüllung der dritten Enneade bewirkt die spätere \emph{hebräische} Zahlschreibung — nun vielleicht nach Analogie der arabischen — durch Hinzufügung der Finalbuchstaben, die arabische \Pg{44}durch die sechs dem gemeinsemitischen Alphabet zugefügten neuen Buchstaben \mbox{\AR{ث خ ذ ض ظ غ}}.\Note{Das \AR{ث} ist aus dem \AR{ت} wie die vorhergehenden Zeichen durch Zusetzung eines oberen Punktes entstanden.} Daß diese arabische Schreibung nicht erst im 5. Jahrhundert der Hiǵra aufkam, wie \textsc{de Sacy} (Gr. arabe, I, S. 74, Note 6) vermutet, beweisen sowohl die von \textsc{Karabacek} veröffentlichten Proben — nach dem Führer S. 201 kommt schon im Jahre 851 \AR{ط} (für \AR{ظ}) mit dem Zahlwert 900 vor — wie die aus dem 10. Jahrhundert stammenden Schriften der Iḫwān aṣ-ṣafā. Wo und wielange neben dieser spezifisch arabischen noch die von \textsc{de Sacy} a. a. O. S. 74 erwähnte gemeinsemitische Bezeichnung bestanden hat, müßte genau untersucht werden.

Durch den überschießenden sechsten Buchstaben gewinnt die arabische Zahlenschrift die Möglichkeit, die Tausender und alle Potenzen von Tausend in beliebiger Höhe ohne Accente und andere Hilfszeichen bequem darzustellen. Eine Tabelle dieser Art findet sich in der Bombayer Ausgabe der Schriften der Iḫwān aṣ-ṣafā, Bd. I, S. 25; in vereinfachter Form zeigt die nachstehende Übersicht den von ihr dargestellten Zahlenraum:

\RkTab{\renewcommand{\arraystretch}{1.25}\begin{tabular}{|r@{\enspace}r|r@{\enspace}r|r@{\enspace}r|r@{\enspace}r|r@{\enspace}r|r@{\enspace}r|}\hline 1 & \AR{ا} & 10 & \AR{ى} & 100 & \AR{ق} & 1000 & \AR{غ} & 10\,000 & \AR{يغ} & 100\,000 & \AR{قغ}\\ 2 & \AR{ب} & 20 & \AR{ك} & 200 & \AR{ر} & 2000 & \AR{بغ} & 20\,000 & \AR{كغ} & 200\,000 & \AR{رغ}\\ 3 & \AR{ج} & 30 & \AR{ل} & 300 & \AR{ش} & 3000 & \AR{جغ} & 30\,000 & \AR{لغ} & 300\,000 & \AR{شغ}\\ 4 & \AR{د} & 40 & \AR{م} & 400 & \AR{ت} & 4000 & \AR{دغ} & 40\,000 & \AR{مغ} & 400\,000 & \AR{تغ}\\ 5 & \AR{ه} & 50 & \AR{ن} & 500 & \AR{ث} & 5000 & \AR{هغ} & 50\,000 & \AR{نغ} & 500\,000 & \AR{ثغ}\\ 6 & \AR{و} & 60 & \AR{س} & 600 & \AR{خ} & 6000 & \AR{وغ} & 60\,000 & \AR{سغ} & 600\,000 & \AR{خغ}\\ 7 & \AR{ز} & 70 & \AR{ع} & 700 & \AR{ذ} & 7000 & \AR{زغ} & 70\,000 & \AR{عغ} & 700\,000 & \AR{ذغ}\\ 8 & \AR{ح} & 80 & \AR{ف} & 800 & \AR{ض} & 8000 & \AR{حغ} & 80\,000 & \AR{فغ} & 800\,000 & \AR{ضغ}\\ 9 & \AR{ط} & 90 & \AR{ص} & 900 & \AR{ظ} & 9000 & \AR{طغ} & 90\,000 & \AR{صغ} & 900\,000 & \AR{ظغ}\\\hline\end{tabular}}
Die Schreibung beliebig großer Zahlen vollzieht sich nach diesem Schema ohne alle Schwierigkeit; die Wiederholung des Zeichens \AR{غ} liefert die Million \AR{غغ} und die höheren Potenzen von 1000, wie durch die Wiederholung von Mu bei den Griechen die Potenzen von 10 000 dargestellt werden.\Note{Was über die Schreibung großer Zahlen bei den Syrern in \textsc{A. Th. Hofmanns} Grammatica Syriaca vom Jahre 1827, S. 82, in der Bearbeitung von \textsc{A. Merx} 1867, S. 15/16 mitgeteilt ist (vgl. auch \textsc{R. Duval}, Traité de gramm. syr., 1881, S. 15/16), macht den Eindruck gelehrter Erfindung der Grammatiker und ist kaum irgendwo wirklich angewandt worden.}

\Pg{45}Nur von den indischen Ziffern aus konnte man auf die von Albērūnī (973–1048) in seiner Chronologie und in Anlehnung an ihn von Alḫāzinī (gest. um 1130) in seiner „Wage der Weisheit“ mitgeteilte Methode\Note{Vgl. \textsc{E. Wiedemann}, Beiträge zur Gesch. d. Naturw. XIV, in Sitzungsber. d. Phys.-med. Sozietät in Erlangen, Bd. 40, 1908, S. 19, Note ³ und S. 50.} verfallen, die arabischen Zahlbuchstaben zur Sicherung großer, mit Ziffern geschriebener Zahlen derart zu verwenden, daß z. B. 37045 durch \mbox{\AR{ج ع د ه}} oder 50086 durch \mbox{\AR{و ح ث}} dargestellt wurde. Ich weiß nicht, ob davon häufiger Gebrauch gemacht wurde, oder ob das an der Schachbrettaufgabe entwickelte Beispiel nur einen Einfall Albērūnīs bedeutet.

Die \emph{hebräischen} Zahlbuchstaben \RtoL{\Wd{HE}{א}} bis \RtoL{\Wd{HE}{ט}} an Stelle der Ziffern und einen Kreis für die Null benützt Abraham ibn Ezra (1092–1167) in seinem Rechenbuch.\Note{\textsc{M. Silberberg}, Sefer ha-Mispar, Das Buch der Zahl, ein hebräisch-arithmetisches Werk des R. Abraham ibn Esra, 1895, S. 2 und 95.} Byzantinische Beispiele einer Verwendung der \emph{griechischen} Buchstaben \Gr{α} bis \Gr{θ} mit einem besonderen Zeichen \Uni{03DF}{\Kop} für Null und von Ziffern mit punktförmigen Nullen hat \textsc{J. L. Heiberg} in der Festschrift für \textsc{Cantor} (Abhandlungen zur Gesch. d. Math., 9. Heft, 1899, S. 165 und S. 173 oben; vgl. noch S. 174) mitgeteilt. Sie gehören Handschriften des 15. Jahrhunderts an\Note{Etwas älter ist Maximus Planudes, vgl. \textsc{Cantor} I³, S. 510.} und verraten in vielen Teilen nach Anordnung und Stoff arabische Quelle. So fehlt auch nicht der \Gr{διπλασιασμὸς τοῦ ζατρικίου} (= \emph{šaṭranǵ}) mit der falschen Zahl

\DispC{\Gr{θ γ η ζ β α β }\Uni{03DF}{\Kop}\Gr{ γ ϛ η ε δ ζ ζ ε η }\Uni{03DF}{\Kop}\Gr{ η}, also\\[4pt] 9. 3 8 7. 2 1 2. 0 3 6. 8 5 4. 7 7 5. 8 0 8, die\\[4pt] 9. \emph{2 2 3. 3 7} 2. 0 3 6. 8 5 4. 7 7 5. 8 0 8 heißen müßte;}
\noindent die indischen Ziffern heißen \Gr{ἀριθμοὶ Περσικοί}, die Regel de tri wird \Gr{ὁ τῆς λογιστικῆς μάντις} genannt.

Für die Geschichte der Ausbreitung der indischen Ziffern nach dem Westen ist es notwendig, literarische Nachrichten über das \emph{System} der neun Zeichen und urkundliche oder literarische Beweise für ihren tatsächlichen \emph{Gebrauch} in Wissenschaft oder Praxis streng auseinanderzuhalten. Was über die Neupythagoreer in älterer und neuerer Zeit behauptet oder vermutungsweise ausgesprochen worden ist, muß hier ebenso aus dem Spiel bleiben wie der gefälschte Boetius. Die älteste einwandfreie Nachricht über das indische Rechnen hat \textsc{F. Nau} in einer Schrift des Syrers Severus Sabokht aus dem Jahre 662 entdeckt (Journ. As., 10. Série, Bd. 16, \Pg{46}1910, S. 225). Der Verfasser\Note{\textsc{Karpinski} gibt in seinem Aufsatz Hindu numerals among the Arabs (Bibl. Math., 3. Folge, Bd. 11, 1910/11, S. 98) irrtümlich die Zahl 622 A. D. an. Severus Sabokht ist auch nicht „ein gewisser S. S.“, sondern eine Größe der syrischen Literatur, wie \textsc{Nau} selbst noch in der genannten Abhandlung andeutet: „homme de grande valeur qui a influé beaucoup sur la littérature syriaque — il a été évèque de son monastère, il en a fait un \emph{centre d'études grecques} ... Nous pouvons être certains que la connaissance des chiffres indiens, constatée en 662 au bord de l'Euphrate (d. i. am oberen Euphrat im Kloster Qennešrīn bei Niṣibis) chez Sévère, a été transmise par lui à des nombreux disciples“. Weniger kann ich mich mit der Folgerung \textsc{Naus} einverstanden erklären, daß es die Syrer gewesen seien, die die indischen Ziffern den Arabern und den modernen Griechen vermittelten. Es fehlt doch jede Spur eines Zusammenhangs zwischen dem Kloster des Severus und dem Hofe Almaʾmūns, und Severus Sabokht selbst ist mit seinen mathematischen Interessen eine ganz vereinzelte Erscheinung bei den Syrern (vgl. \textsc{J. Ruska}, Studien zu Severus bar Šakkū's Buch der Dialoge, Zeitschr. f. Assyriol., Bd. 12, 1896, S. 10).} wendet sich darin gegen die Anmaßung der Griechen, die behaupteten, alle Wissenschaft erfunden zu haben, und führt neben Babyloniern und Syrern, d. h. Assyrern, als Begründern der Astronomie auch die Inder als Astronomen und Mathematiker an, indem er u. a. sagt: „Ich will nicht sprechen von der geschickten Art ihres Rechnens und ihrem Rechenverfahren, das alle Beschreibung übersteigt, nämlich dem mit neun Zeichen ...“. Aus dem Wortlaut des Textes könnte man den Schluß ziehen, daß damals die Null noch nicht erfunden gewesen sei; dies wäre aber insofern voreilig, als auch in weit späteren Schriften nur von den „neun Zeichen“ und dem besonderen Zeichen für das Leerbleiben von Stellen die Rede ist.\Note{Vgl. z. B. die von \textsc{E. Wiedemann} übersetzte Stelle aus Jaʿḳūbī, in den Sitzungsber. d. Phys.-med. Sozietät Erlangen, Bd. 40, 1908, S. 38. Die Unterscheidung zwischen der Null und den Ziffern hat sich bei uns bis ins 16. Jahrhundert erhalten (\textsc{Fr. Unger}, Die Methodik der praktischen Arithmetik, Leipzig 1888, S. 70).} Die älteste urkundlich auf indischem Boden nachgewiesene \emph{Null} datiert aus dem Jahre 738 (\textsc{Cantor} I³, S. 603, nach \textsc{E. Clive Bayley}, Journ. R. As. Soc., New Ser., Bd. XV, 1883, S. 27); die älteste arabische Null, in arabischen Urkunden das älteste Beispiel der indischen Ziffern überhaupt, findet sich in der Jahrzahl 260 einer Papyrusurkunde (Führer N. 798, S. 216/7; entspricht dem Jahre 873/4 n. Chr.). Dazwischen liegt das Buch \emph{de numero Indorum} des Muḥammad b. Mūsā, das die Null als einen \emph{circulum parvulum} (mit dem vom Übersetzer oder Bearbeiter der Schrift herrührenden Zusatz \emph{in similitudine .o. literae}) \Pg{47}beschreibt. Man wird also annehmen dürfen, daß das indische Ziffer- und Rechensystem, wenn es bei den Arabern am Anfang des 9. Jahrhunderts wissenschaftlich gelehrt wurde, im Laufe dieses und der folgenden Jahrhunderte in der islamischen Welt sich auszubreiten begann. Wenn es die griechischen und arabischen Zahlbezeichnungen nur langsam verdrängte, da selbst Astronomen und Geographen für ihre Tafeln an den gewohnten Zeichen festhielten, so steht dem genau die gleiche Erscheinung im Abendland gegenüber. Die ältesten dokumentarischen Spuren der Ziffern reichen hier bis ins 10. Jahrh.\Note{Hierzu sind die Nachweise in \textsc{Smith} und \textsc{Karpinski}, The Hindu-Arabic Numerals, Boston and London 1911, S. 137 ff. zu vergleichen.} Ungeachtet der Bemühungen des Pisaners Leonardo (Liber abbaci 1202) und anderer Meister bediente man sich aber in Wissenschaft und Praxis noch Jahrhunderte lang der römischen Zahlzeichen, so daß diese in Deutschland um 1500 geradezu „deutsche Zahlen“ im Gegensatz zu den „Ziffern“ heißen.\Note{\textsc{Fr. Unger}, a. a. O., S. 14.}

\ChHead{H6}{VI. Über die Erbteilungsaufgaben in der Algebra des Muḥammad b. Mūsā und die ursprüngliche Anwendung der Termini \emph{māl} und \emph{schaiʾ}}{VI. \80\334ber die Erbteilungsaufgaben in der Algebra des Mu\9036\045ammad b. M\81\153s\81\001 und die urspr\80\374ngliche Anwendung der Termini m\81\001l und schai\82\276}{VI. Erbteilungsaufgaben}
Als weitere Quellen für die Geschichte des Rechnens und der Algebra kommen die arabischen Abhandlungen über \emph{Erbteilung} in Betracht. Bisher ist von ihnen in der Geschichte der Mathematik noch nirgends Gebrauch gemacht worden, obgleich sich vom Erstling dieser Verbindung von Mathematik und Rechtswissenschaft, der uns in Muḥammad b. Mūsās „Algebra“ vorliegt, durch Jahrhunderte hindurch eine gewohnheitsmäßige und sachlich begründete Vereinigung von Rechenkunst und Erbteilungswissenschaft verfolgen läßt. Ich erinnere an den 895 gestorbenen Historiker, Astronomen und Mathematiker al-Dīnawarī, der das ganze von Muḥammad b. Mūsā behandelte Gebiet in besonderen Schriften darstellte,\Note{Der Fihrist erwähnt von ihm S. 78 ein Buch über \emph{ḥisāb alhind}, ein Buch \emph{alǵamʿ waltafrīḳ}, ein Buch \emph{alǵabr walmuḳābalah}, ein Buch \emph{nawādir alǵabr}, ein Buch \emph{alwaṣājā} und ein Buch \emph{ḥisāb aldaur}. Vgl. \textsc{Suter}, Die Math. und Astr. d. Araber, S. 31, N. 60. Al-Dīnawarī starb 895.} an den Ḳāḍī ʿAbd al-Ḥamīd aus Baṣra, „sehr gelehrt in Rechenkunst, Algebra, Ausmessungslehre und Erbteilung“,\Note{\textsc{Suter}, a. a. O., S. 38, N. 72.} sodann an Abū \Pg{48}Kāmil Šuǵāʿ b. Aslam,\Note{\textsc{Suter} S. 43, N. 81. Nach Ḥāǵǵī Ḫalīfa schrieb Abū Kāmil ein Werk \emph{alwaṣājā bilǵabr walmuḳābalah}.} ferner an die zahlreichen von Ibn al-Faraḍī (Bibl. arabico-hisp., Bd. VIII) erwähnten Kenner der Erbteilung und Rechenkunst,\Note{\textsc{Suter} N. 61. 84. 86. 87. 91. 92. 100. 101. 106. 121. 128. 134 usw.} an den Rechner al-Miṣṣīṣī,\Note{\textsc{Suter} S. 66, N. 145; \emph{kitāb alwaṣājā} und \emph{kitāb ḥisāb aldaur}; Fihr. 281.} an Sinān b. al-Fatḥ,\Note{\textsc{Suter} S. 66, N. 149; \emph{kitāb alwaṣājā}.} an ʿAbd al-Ḳāhir b. Ṭāhir aus Bagdad,\Note{\textsc{Suter} S. 90, N. 199. Er war nach Ibn Ḫallikān I, 298 in der Arithmetik und Erbteilung sehr bewandert und schrieb über letztere — nicht über die Arithmetik, wie bei \textsc{Suter} vermerkt ist — mehrere Werke, worunter eins den Titel \emph{kitāb altakmilah} führt, also wohl eine Weiterführung des entsprechenden Kapitels bei Muḥammad b. Mūsā darstellt.} an al-Wannī und seinen Schüler ʿAbdallāh b. Ibrāhīm al-Ḫabrī\Note{\textsc{Suter} S. 103, N. 229 und S. 108, N. 250. Das Hauptwerk des um 1083 gestorbenen al-Ḫabrī, das \emph{Kitāb altalḫīṣ fī ʿilm alfarāʾiḍ}, befindet sich im Besitz der Königl. Bibliothek zu Berlin. Es wäre in erster Linie einer Untersuchung wert, da es zahlreiche mathematische Kapitel enthält. (Vgl. \textsc{W. Ahlwardt}, Verzeichn. d. arab. Hss., IV. Bd., S. 186 ff.)} und, um noch einen Mathematiker der Spätzeit zu nennen, an al-Kalaṣādī, der außer einer Reihe von Schriften über Arithmetik und Algebra auch ein Werk über das Ganze der Erbteilung verfaßte.\Note{\textsc{Suter} S. 180, N. 444; der Titel des Werkes S. 182.} Man wird gewiß keine bedeutenden mathematischen Sätze in diesen Schriften entdecken, aber man wird auf alle Fälle den Wurzeln der Rechenkunst der Araber und den \emph{praktischen} Grundlagen ihres Interesses an der Mathematik näher kommen, wenn man dem bürgerlichen Rechnen mehr Aufmerksamkeit schenkt. Die Bedürfnisse des Lebens in Handel und Verkehr, beim Kauf und Verkauf von Waren aller Art, von Häusern und Grundstücken, Tieren und Sklaven, beim bankmäßigen Geldverkehr, bei der Vollstreckung von Testamenten und der Verteilung von Hinterlassenschaften, bei der Erhebung von Zöllen, Ertrags- und Vermögenssteuern usw. mußten unter allen Umständen rechnungsmäßig behandelt werden und wurden auf Grund von Geldwert, Maß und Gewicht nach praktischen Regeln erledigt. Von diesen Aufgaben und Erfordernissen muß man überall ausgehen, wenn man den natürlichen Entwicklungsgang der Rechenkunst beschreiben und nicht ein zu schattenhaftes Bild von der Entstehung mathematischer Methoden und Aufgaben geben will.

\Pg{49}Wenn die Erbteilungsrechnungen wirklich durch und durch arabisch wären und ganz und gar auf dem Koran beruhten, so müßte man den Gang der Entwicklung von den zu Muḥammad b. Mūsās Zeit begründeten Rechtsschulen (Abū Ḥanīfah starb im Jahr 767, Mālik b. Anas um 795, Muḥammad al-Šāfiʿī um 820, Aḥmad b. Ḥanbal 855) zu den Aufgaben der Algebra verfolgen können. In Wahrheit liefert das \emph{Erbrecht} nur den Rohstoff für die Aufgaben, und ob die Technik der Rechnung arabisch ist oder nicht, muß erst untersucht werden. Wenn wir uns erinnern, daß auch die römischen Juristen schon ihre Freude an verzwickten Erbfällen hatten und sie durch praktische Rechenkunst oder salomonische Weisheit zu entscheiden suchten (\textsc{Cantor} I³, S. 561), so werden uns berechtigte Zweifel an der Originalität der arabischen Behandlung der Aufgaben aufsteigen, und wenn wir finden, daß es sich vielfach um Auflösungen von Gleichungen ersten Grades mit Hilfe von Ausgleichung und Ergänzung handelt, so können wir jetzt ohne Zaudern griechische Vorbilder annehmen.

Man wird nicht daran zweifeln können, daß in den Kreisen der Steuerbeamten, der Notare, der Vermessungsbeamten, der Kaufleute und Bankiers für alle in den regelrechten Geschäftsgang einschlagenden Aufgaben eine feste Überlieferung bestand, die den Anwärtern und Schreibern ebenso beigebracht wurde, wie es heutzutage in den Amtsstuben und Kontoren geschieht. Aus diesen Kreisen mögen die ersten Anregungen zur Aufzeichnung und Ausarbeitung von Musterbeispielen gekommen sein, und nichts anderes als eine solche Sammlung von Vorschriften und Beispielen für den allgemeinen Gebrauch, mit genauer Anweisung für die Durchführung der Rechnungen, will Muḥammad b. Mūsās Buch vorstellen. Das Fehlen wirklich aus dem Leben gegriffener Aufgaben im ersten Teil der Algebra, also im Bereich der quadratischen Gleichungen, die Armseligkeit der Beispiele in dem Kapitel von den Geschäften, der schematische Charakter vieler Beispiele in andern Teilen des Buches deutet auf den Mangel einer durchgebildeten Übungs- und Schulliteratur, wie wir sie heute in den Werken und Aufgabensammlungen über kaufmännische Arithmetik, über die Regeldetri u. dergl. besitzen; die quadratischen Gleichungen, die bisher als Hauptstück und Hauptzweck der „Algebra“ galten, erscheinen jetzt mehr als prunkvolle Fassade und gelehrte Zutat, oder wenn man will auch als Beginn des Übergangs zu den rein wissenschaftlichen, spekulativen Fragen und Interessen der Mathematik.

\Pg{50}Ist die hier vorgetragene Auffassung richtig, so müssen wir auch von dem gemeinen Sprachgebrauch und den \emph{praktischen Aufgaben}, also von den Aufgaben ersten Grades, nicht von den quadratischen Gleichungen aus zum Verständnis der Terminologie vorzudringen suchen. Es ist dann klar, daß \emph{der in allen Aufgaben wiederkehrende, grundlegende Begriff} kein anderer sein kann als der einer \emph{Geldsumme}, eines \emph{Vermögens}, sei es bekannt oder unbekannt, Kapital, Erbmasse oder Wert einer Ware. Alles dies und noch mehr wird durch das Wort \AR{مال} \emph{māl} bezeichnet. Im Koran, den wir als älteste Quelle anführen, finden wir das Wort \emph{māl} und den Plural \emph{amwāl} in der Bedeutung Vermögen, Besitz, Geld und Gut, Reichtum, häufig auch in der Verbindung „Güter und Kinder“ \AR{اموال واولاد} oder „mit ihrem Gut und Blut“ \AR{باموالهم وبانفسهم}; es ist vom Aufzehren des Gutes der Waisen, vom Ausgeben der Reichtümer auf dem Wege Gottes die Rede, „Kapitalien“ heißen \AR{رووس الاموال} d. i. capita bonorum, und „er häuft Gut auf“ \AR{جمع مالا} \emph{ǵamaʿa mālan} (Sure CIV, 2). In den Aphroditopapyri kann man \AR{مال} mit Geld oder Steuerertrag, Steuersumme übersetzen (\AR{عاجل عاجل بما اجتمع من المال}: hurtig, hurtig mit dem, was von der Steuer zusammenkommt), gutes, d. h. vollwertiges Geld ist \AR{مال طيب} \emph{māl ṭajjib}, das Schatzhaus heißt \AR{بيت المال} \emph{bait almāl}, das Einsammeln der Steuerbeträge \AR{جمع المال} \emph{ǵamʿ almāl}.

In seiner ganz allgemeinen Bedeutung, als vorhandenes oder angenommenes \emph{Vermögen}, wird das Wort in den \emph{Erbteilungsaufgaben} gebraucht. Zwei Beispiele mit wortgetreuer Übersetzung mögen zugleich die Art der Aufgaben erläutern:

\ArPar{)\LR{\hbox{\textsc{Rosen} S. \GoA{67}{67}/\GoA{68}{68}}}( \OvR{فان قال} امراة هلكت وتركت زوجها وابنها وثلث بنات واوصت لرجل بثمن مالها وسبعه \OvR{فاقم} سهام الفريضة فتاخذها من عشرين فخذ مالا فالق ثمنه وسبعه فيبقى مال الا ثمنا وسبعا فتمم مالك وهو ان تزيد عليه خمسة عشر جزءا من احد واربعين جزءا فاضرب سهام الفريضة وهى عشرون فى احد واربعين فيكون ثمانى مائة وعشرين فتزيد على ذلك خمسة عشر جزءا من احد واربعين وهو ثلثمائة جزء فيصير ذلك كله الفا ومائة وعشرين سهما للموصى له من ذلك بالثمن والسبع سبع ذلك وثمنه وهو ثلثمائة السبع مائة وستون والثمن مائة واربعون فيبقى ثمانى مائة وعشرون سهما بين الورثة على سهامهم ۞}
\Pg{51}Nach \textsc{Rosen} S. \GoX{ro-en-89}{89}/\GoX{ro-en-90}{90}: \emph{If the instance be}: „A woman dies, leaving her husband, \emph{a} son, and three daughters, and bequeathing \emph{to a stranger} one-eighth and one-seventh of her capital“; then you constitute the shares of the \emph{heirs}, by taking them out of twenty. Take a capital, and subtract from it one-eighth and one-seventh \emph{of the same}. The remainder is, a capital less one-eighth and one-seventh. \emph{Complete} your capital by adding to that which you have already, fifteen forty-one parts. Multiply the parts of the \emph{capital}, which are twenty, by forty-one; the product is eight hundred and twenty. Add to it fifteen forty-one parts of the same, which are three hundred: the sum is one thousand one hundred and twenty \emph{parts}. The person to whom one-eighth and one-seventh were bequeathed, receives one-eighth and one-seventh of this. One seventh of it is one hundred and sixty, and one-eighth one hundred and forty. Subtracting this, there remain eight hundred and twenty \emph{parts} for the heirs, proportionably to their legal shares.

In wörtlicher Übertragung nach dem Arabischen: „Und wenn \emph{er} (oder jemand, erg. \AR{قائل}) \emph{sagt}: Eine Frau starb und hinterließ ihren Gatten und \emph{ihren} Sohn und drei Töchter und vermachte einem \emph{Manne} ein Achtel ihres \emph{Vermögens} und sein Siebentel; so stelle die Anteile der (gesetzlichen) \emph{Erbschaft} auf, indem du sie von zwanzig nimmst. Nimm also ein \emph{Vermögen} und wirf weg sein Achtel und Siebentel, so bleibt ein Vermögen weniger ein Achtel und ein Siebentel. Vervollständige nun (\AR{فتمم}) dein Vermögen, und das ist (oder besteht darin), daß du zu ihm hinzufügst fünfzehn Teile von einundvierzig Teilen; schlag dann (d. i. multipliziere) die Anteile der \emph{Erbschaft}, nämlich zwanzig, in einundvierzig, so wird das achthundert und zwanzig; füge dann diesem hinzu fünfzehn Teile von einundvierzig, und das sind dreihundert Teile, so gibt dies alles tausend und hundert und zwanzig \emph{Anteile}; für den, dem davon das Achtel und das Siebentel vermacht wurde, ein Siebentel davon und sein Achtel, und das ist dreihundert, das Siebentel hundert und sechzig und das Achtel hundert und vierzig; somit bleiben achthundert und zwanzig \emph{Anteile} zwischen den Erben gemäß ihren Anteilen.“

Einige der auffallenderen Abweichungen der \textsc{Rosenschen} Übersetzung sind durch Kursivdruck hervorgehoben; sie bestätigen die Beobachtung, daß die Wiedergabe der Kunstausdrücke unzuverlässig ist. Das ändert nicht immer viel am Sinn, macht aber eine \Pg{52}Wiederherstellung der Ausdrücke aus der Übersetzung unmöglich und alle darauf gebauten Schlüsse unsicher.

Muḥammad b. Mūsā sagt seinen Lesern nicht, wie er zu den zwanzig Anteilen für die Erben kommt. Sie wissen als Muslime, daß dem Koran gemäß (Sure IV, 13) der Gatte nach Abzug der Legate auf ein Viertel des Nachlasses Anspruch hat, wenn Kinder miterben, und daß ein Knabe doppeltsoviel vom Rest erhält als ein Mädchen (Sure IV, 12); auch ist für das Legat die Vorschrift eingehalten, daß der Erblasser höchstens über ein Drittel seines reinen Vermögens frei verfügen darf.\Note{Vgl. \textsc{Th. W. Juynboll}, Handbuch d. islam. Gesetzes, Leiden 1910, S. 255.} Die Töchter erhalten also je $\tfrac{1}{5}$, der Sohn $\tfrac{2}{5}$ von $\tfrac{3}{4}$ des Vermögens, d. i. $\tfrac{3}{20}$, $\tfrac{3}{20}$, $\tfrac{3}{20}$, $\tfrac{6}{20}$, der Vater $\tfrac{5}{20}$ von dem, was nach Abzug des Legates noch übrig bleibt. Um ganz klar zu sein, hätte Muḥammad b. Mūsā weiter hinzufügen müssen, daß $\tfrac{1}{8}$ und $\tfrac{1}{7}$ zusammen $\tfrac{15}{56}$ des Vermögens sind, daß man also für die gesetzlichen Erben 41 von 56 Teilen übrig behält und darum $\tfrac{15}{41}$ des Restes zu diesem hinzufügen muß, um das vollständige Vermögen zu erhalten. Damit er ganze Zahlen erhält, multipliziert er 20 mit 41 und gewinnt so die Zahl 820. Diese 820 sind um 15 weitere Teile, d. h. um $15\cdot 20=300$ zu vermehren. Die Schlußrechnung können wir dann in Form einer „Abrechnung mit den Erben“ wie folgt darstellen:

\RkTab{\renewcommand{\arraystretch}{1.15}\begin{tabular}{@{}l@{\qquad}r@{${}={}$}r@{}r@{}}&$41\cdot20+15\cdot20$&&$1120$\\&$1120:7$&$160$&\\&$1120:8$&$140$&\\\cline{2-3}Für das Legat&\multicolumn{1}{r@{}}{}&$300$&${}={}\phantom{1}300$\\\cline{3-4}Bleiben für die Erben&\multicolumn{1}{r@{}}{}&&$820$\end{tabular}}
Es ist wohl möglich, daß wir in diesem Verfahren ein Beispiel der älteren Technik vor uns haben, und daß die Aufgabe mit ihren einfachen Bedingungen zu dem Bestand von Musterbeispielen gehört, die schon \emph{vor} Einführung der Gleichungen bei den Erbrichtern und Notaren zur Einübung der Teilungsregeln gehörten. Eine Stufe weiter führt ein Beispiel, das ich nach dem Text S. \GoA{86}{86} mit Anwendung von Ziffern und von Abkürzungen für die Worte \emph{Vermögen}, \emph{Dirhem} und \emph{Anteil} — dieser heißt hier \AR{نصيب} \emph{naṣīb} statt \AR{سهم} \emph{sahm}, ein Fingerzeig dafür, daß die Aufgabe \emph{einer andern Quelle} entstammt — genau wiedergebe:

„Ein Mann starb und hinterließ vier Söhne, und vermachte einem Manne, was soviel ist als der Anteil eines von ihnen und \Pg{53}das Viertel dessen, was bleibt von dem Drittel [des Vermögens nach Abzug des Anteils — von \textsc{Rosen} ergänzt], und einen Dirhem. Dann ist die Vorschrift hierfür, daß du nimmst $\tfrac{1}{3}$ eines Vm., dann wegnimmst (wegwirfst) von ihm einen Ant., so daß bleibt $\tfrac{1}{3}$ weniger ein Ant. Hierauf nimmst du weg $\tfrac{1}{4}$ von dem, was dir geblieben ist, d. h. $\tfrac{1}{4}$ von $\tfrac{1}{3}$ weniger $\tfrac{1}{4}$ eines Ant., und nimmst auch weg 1 Dhm., so bleibt dir $\tfrac{3}{4}$ von $\tfrac{1}{3}$ eines Vm., das ist $\tfrac{1}{4}$ des Vm., weniger $\tfrac{3}{4}$ eines Ant. und weniger 1 Dhm. Dies füge nun zu (den noch vorhandenen) $\tfrac{2}{3}$ des Vm. hinzu, dann hast du 11 Teile von 12 (Teilen) eines Vm. weniger $\tfrac{3}{4}$ eines Ant. und weniger 1 Dhm., die gleichkommen 4 Ant. \emph{Ergänze} dies nun (\AR{فاجبر ذلك}) mit $\tfrac{3}{4}$ eines Ant. und mit 1 Dhm., so werden 11 Teile von 12 eines Vm. gleich 4 Ant. und $\tfrac{3}{4}$ eines Ant. und 1 Dhm. \emph{Vervollständige} nun (\AR{فكمل}) dein Vm. und zwar dadurch, daß du zu den Ant. und dem Dhm. hinzufügst 1 Teil von 11 Teilen von ihnen, so bekommst du 1 Vm., das gleich ist 5 Ant. und 2 Teilen von 11 Teilen eines Ant., und 1 Dhm. und 1 Teil von 11 Teilen eines Dhm.“

Drücken wir den Text in unsern gewohnten Zeichen aus, indem wir das Legat = $x$, das Kapitalvermögen = $k$, den Anteil eines Sohnes = $t$, den Dirhem = $\Delta$ setzen, so kommen wir durch die Ausführung der vorgeschriebenen Operationen zunächst zu der Beziehung

\DispC{$\displaystyle \tfrac{1}{3}k-x=\tfrac{1}{3}k-t-\tfrac{1}{4}(\tfrac{1}{3}k-t)-\Delta=\tfrac{3}{4}\cdot\tfrac{1}{3}k-\tfrac{3}{4}t-\Delta,$}
\noindent dann zu der Gleichung

\DispC{$\displaystyle \tfrac{2}{3}k+\tfrac{1}{4}k-\tfrac{3}{4}t-\Delta=\tfrac{11}{12}k-\tfrac{3}{4}t-\Delta=4t,$}
\noindent woraus durch \emph{alǵabr} $\tfrac{11}{12}k=4\tfrac{3}{4}t+\Delta$ und durch \emph{ikmāl}

\DispC{$\displaystyle k=4\tfrac{3}{4}t+\tfrac{1}{11}\cdot 4\tfrac{3}{4}t+1\tfrac{1}{11}\Delta=5\tfrac{2}{11}t+1\tfrac{1}{11}\Delta.$}
Muḥammad b. Mūsā fährt nun weiter fort: „Willst du aber den \emph{Dirhem} als ganze Zahl (\AR{صحيحا}) herausbekommen, so vervollständige dein Vermögen nicht, sondern wirf fort (\AR{اطرح}) von den 11 Teilen des Vm. einen mit dem Dhm. (d. h. gegen den Dhm. der andern Seite) und teile die 10 bleibenden gemäß den Anteilen in 4 Ant.; dann sind sie 4 und $\tfrac{3}{4}$ eines Ant., folglich ist der Quotient 2 und 2 Teile von 19 Teilen eines Dirhem. Mache also das Vermögen gleich 12 (erg. Dirhem), so ist der Anteil zwei\Note{Im Text steht irrtümlich \AR{سهمين} statt \AR{اثنين}.} und 2 Teile von 19 Teilen. — Und wenn du willst, daß der \emph{Anteil} ganz(zahlig) herauskommt, so vervollständige dein Vm. und ergänze es, dann ist der Dhm. 11 vom Vermögen.“ Das heißt in \Pg{54}unsere Ausdrucksweise übertragen: wenn man in der Gleichung $\tfrac{11}{12}k=4\tfrac{3}{4}t+\Delta$ das Kapital = $12\Delta$ setzt und beiderseits $\Delta$ wegnimmt, so bleibt $10\Delta=4\tfrac{3}{4}t$, folglich

\DispC{$\displaystyle t=10\Delta:\tfrac{19}{4}=\tfrac{40}{19}\Delta=2\tfrac{2}{19}\Delta.$}
Den letzten Satz \AR{وان اردت ان تخرج النصيب صحيحا فتمم مالك واجبره فيكون الدرهم احد عشر من المال} übersetzt \textsc{Rosen} mit “Or if you wish to exhibit the share distinctly, complete your \emph{square} and reduce it, when the dirhem will be eleven of the \emph{capital}”. Man sieht, daß die Gewohnheit, \emph{māl} mit \emph{Quadrat} wiederzugeben, hier zu einem ganz widersinnigen Ausdruck führt.

Die Übersetzung gibt noch zu einer Bemerkung über die arabischen \emph{Bruchzahlen} Anlaß. Bei \textsc{S. Günther} findet sich darüber S. 200 folgende Schilderung: „Von dem späteren Alkhârkî (lies Alkarḫī) und dem noch viel späteren Behā Eddīn wird uns übrigens berichtet, daß man auch \emph{mit gewöhnlichen Brüchen} rechnete. Doch ließ man als \emph{aussprechbar} nur solche zu, deren Nenner Einer waren; wuchs der Nenner über 9 hinaus, so war der Bruch \emph{stumm}, und dann gab es für ihn nur eine umschreibende Bezeichnung.“ Ungefähr dasselbe lesen wir auch bei \textsc{Cantor} I³, S. 718, nur daß eine im ganzen zutreffende, von \textsc{Günther} übergangene Erklärung des Sachverhalts hinzugefügt wird. \textsc{Rodet} hat sogar eine Ähnlichkeit mit dem „Aussprechbarmachen“ der Brüche durch Verwandlung in eine Summe von Stammbrüchen bei den Ägyptern finden wollen; \textsc{Cantor} zweifelt, ob die Unterscheidung bereits für Muḥammad b. Mūsās Zeiten Geltung gehabt habe. Es wäre an der Zeit, daß diese rein philologische Diskussion aus der mathematischen Literatur verschwände. Es handelt sich darum, daß das Arabische von den Grundzahlen 3 bis 10 besondere Bruchzahlen bildet, wie \emph{ṯulṯ} Drittel, \emph{ḫums} Fünftel, \emph{ʿušr} Zehntel;\Note{Neben der Hauptreihe \emph{ṯulṯ}, \emph{rubʿ}, \emph{ḫums}, \emph{suds} usw. bildet das Arabische auch einzelne Formen nach dem Schema \emph{ḳatīl}, wie \emph{ṯalīṯ}, \emph{ḫamīs}, \emph{ʿašīr}. Beide Arten von Bruchzahlen nebst Bildungen mit dem Suffix \emph{-ūt} und Umschreibungen kommen im Aramäischen vor (\textsc{Dalman}, Gramm. d. jüdisch-paläst. Aramäisch, Leipzig 1894, S. 101, 102); vereinzelte Beispiele von Bruchzahlen wie \emph{tūltā}, \emph{ḥūmšā}, \Pg{55}\emph{rōbaʿ}, \emph{ḥōmeš} auch im Syrischen und Hebräischen. Im Übrigen werden die Brüche wie in den idg. Sprachen durch die Ordinalzahlen oder durch Umschreibung „drei von sieben Teilen“ ausgedrückt.} das sind die „aussprechbaren“ Brüche. Für die Zehner, die als Plurale der Einer erscheinen, sind entsprechende Bildungen sprachlich unmöglich, für zusammengesetzte Zahlen nur dann, wenn sie in Faktoren bis 10 zerlegt werden können, so daß z. B. ein Achtundvierzigstel „ein Sechstel des Achtels“ heißt. Selbstverständlich bestand dieser Unterschied, solang es eine arabische Sprache gibt.

\Pg{55}Schon Muḥammad b. Mūsā äußert sich über den Tatbestand in seinem Rechenbuch; die Stelle findet sich \GoX{ar-la-17}{S. 17} der lateinischen Bearbeitung\Note{\textsc{B. Boncompagni}, Trattati d'Aritmetica I. Algoritmi de numero Indorum. Andere Bearbeiter, wie Joannes Hispalensis, haben die Stelle gekürzt, weil sie nichts damit anzufangen wußten (a. a. O., S. 49).} und lautet: Scito quod fraciones [so] appellentur multis nominibus in numerabilibus atque infinitis, ut medietas, tercia, quarta, nona et decima, et una pars ex .XIII., et pars ex .XVIII., et cetera. Wie man später darüber philosophierte, zeigt eine Stelle der Iḫwān aṣ-ṣafā (ed. Bombay, Bd. I, S. 28): „Und wisse, o Bruder .., daß die \emph{gebrochene Zahl} viele Rangordnungen (\emph{marātib}) besitzt, weil es keine ganze Zahl gibt, die nicht einen Teil hätte oder zwei Teile oder eine Anzahl von Teilen wie die Zwölf: denn ihr (kommt zu) eine Hälfte und ein Drittel und ein Viertel und ein Sechstel und die Hälfte eines Sechstels, und ebenso die Achtundzwanzig und andere als diese beiden von den Zahlen ... Und es umfaßt sie alle eine Zehnzahl von Worten: \emph{ein} Wort von ihnen ist allgemein und unbestimmt (\AR{مبهمة} \emph{mubhamah}) und \emph{neun} sind speziell und bestimmt (\AR{مفهومة} \emph{mafhūmah}); von den neun Worten ist \emph{ein} Wort ursprünglich (\AR{موضوعة} \emph{mauḍūʿah}), nämlich die „Hälfte“, und \emph{acht}\Note{Bei \textsc{Dieterici}, Die Propädeutik der Araber, Berlin 1865, S. 6, infolge Verlesens des Setzers „nicht“ statt acht.} sind abgeleitet (\AR{مشتقة} \emph{muštaḳḳah}), nämlich das „Drittel“ von drei und das „Viertel“ von vier und das „Fünftel“ von fünf und das „Sechstel“ von sechs und das „Siebentel“ von sieben und das „Achtel“ von acht und das „Neuntel“ von neun und das „Zehntel“ von zehn; und was das allgemeine, unbestimmte Wort anlangt, so ist es der „Teil“, weil das „Eins von Elf“ ein „Teil“ von elf genannt wird, und ebenso von dreizehn und von siebzehn und was ihm gleicht; und was die (dann noch) verbleibenden von den Wörtern für die Brüche anlangt, so sind sie angehängt (\AR{مضافة} \emph{muḍāfah}) an jene zehn Wörter, wie man statt Eins von Zwölf die Hälfte des Sechstels sagt und statt Eins von Fünfzehn ein Fünftel des Drittels und statt Eins von Zwanzig die Hälfte des Zehntels“ usw. Später heißt die Elf „die erste \emph{stumme} Zahl“, was dann weiter unten (S. 29, Z. 6 v. u.) damit erklärt wird, daß sie keinen aussprechbaren Teil besitzt: \Pg{56}\AR{واما ما قيل ان الاحد عشر اول عدد اصم فلانه ليس له جزء ينطق به}. Ich habe bei der Übersetzung der Aufgabe dem Unterschied im sprachlichen Ausdruck durch Anwendung von Ziffern für die „aussprechbaren“ Brüche und durch wörtliche Wiedergabe der „stummen“ Brüche Rechnung getragen; es liegt aber, wie man sieht, nicht der geringste sachliche Grund für Unterscheidungen vor, und es sind keinerlei Geheimnisse hinter den Bezeichnungen verborgen.

\par\addvspace{11pt plus 3pt}
Wieder einen Schritt weiter gelangen wir bei Aufgaben, in denen an Stelle der individualisierten Unbekannten ein allgemeingültiger, für jede Art gesuchter Größen verwendbarer technischer Ausdruck tritt. Zwar kann auch \emph{māl} als solcher gelten, \emph{sofern es sich um Bestimmung von Geldsummen handelt}. Aber erst mit Einführung des Ausdrucks \AR{شىء} \emph{schaiʾ} kommen wir wirklich zu dieser Verallgemeinerung, und es ist zu untersuchen, welche Bedeutung dem Wort, das als \emph{cosa} „Sache, Ding“ in der Geschichte der Algebra fortlebt, eigentlich zukommt.

Daß \emph{schaiʾ} ein „Ding“, eine „Sache“ bedeutet, ist ganz richtig. Aber warum wurde gerade dieses Wort zur Bezeichnung der Unbekannten gewählt? Man könnte zunächst an philosophische Allgemeinheiten denken. So beginnen die Iḫwān aṣ-ṣafā ihre zahlentheoretischen Betrachtungen (a. a. O., Bd. I, S. 23) mit der Bemerkung: Das allgemeinste der Worte und Namen (nomina) ist, wenn wir sagen „das Ding“, und das „Ding“ ist entweder eines oder mehr als eines usw. Aber von solchen Abstraktionen kann hier nicht die Rede sein. Näher kommen wir den Gründen für die Wahl des Ausdrucks schon, wenn wir beachten, daß das Wort in vielen Fällen geradezu im Sinne von \emph{māl} „Besitz“ gebraucht wird; so wenn es im Koran Sure VII, 83 (ähnlich XI, 86, XXVI, 183) heißt: \AR{فاوفوا الكيل والميزان ولا تبخسوا الناس اشياءهم} „gebt volles Maß und Gewicht und schädigt die Leute nicht an ihren Sachen“. Das Wort bezeichnet aber in zahllosen Wendungen nicht ein \emph{Ding}, sondern „\emph{irgend} ein Ding“, \emph{irgend} eine Größe, \emph{etwas}, z. B.: \AR{من المال شاى} etwas von dem Steuerertrag (\AR{شاى} alte Schreibung für \AR{شىء}; Der Islam, Bd. 2, S. 248), \AR{بشىء من علمه} „mit etwas von seinem Wissen“, \AR{شىء من الخوف} „etwas von der Furcht“; daher in Verbindung mit Negationen \emph{nichts}, z. B. \AR{لم تك شيئا} „du bist nichts“, \AR{ما تنفقوا بشىء} „gebt nichts aus“; in Verbindung mit \AR{كل} \emph{alles}, z. B. \AR{دبر كل شىء} „er lenkt alles“, \AR{هو بكل شىء عليم} „er ist allwissend“, \Pg{57}\AR{على كل شىء قدير} „allmächtig“; mit dem Fragewort \AR{اى} „was“, z. B. \AR{اى شىء اكبر من} „was ist größer als ...?“

Mit „Etwas“ im Sinne einer beliebigen noch zu bestimmenden Zahl oder Größe ist daher \emph{schaiʾ} \emph{in allen} mathematischen Aufgaben, wo es zur Bezeichnung der Unbekannten dient, zu übersetzen. Ein drittes Beispiel aus den Erbteilungsrechnungen mag zugleich den Fortschritt in der Bezeichnung veranschaulichen:

\ArPar{)\LR{\hbox{S. \GoA{65}{65}/\GoA{66}{66}}}( فان ترك ابنين وترك عشرة دراهم عينا وعشرة دراهم دينا على احد الابنين واوصى لرجل بخمس ماله ودرهم \OvR{فقياسه} ان تجعل ما يستخرج من الدين شيئا فتزيده على العين فيكون شيئا وعشرة دراهم فتعزل خمسها لانه اوصى بخمس ماله وهو درهمان وخمس شىء فيبقى ثمانية دراهم واربعة اخماس شىء ثم تعزل الدرهم الذى اوصى به فيبقى سبعة دراهم واربعة اخماس شىء فتقسمه بين الابنين فيكون لكل واحد ثلثة دراهم ونصف درهم وخمسا شىء ]وهو يعدل الشىء فقابل به فتلقى خمس شىء[\LR{\EndRtl \Note{Zusatz von \textsc{Rosen}.}} من شىء فيبقى ثلثة اخماس شىء تعدل ثلثة دراهم ونصف فكمل الشىء وهو ان تزيد عليه مثل ثلثيه وتزيد على الثلثة والنصف مثل ثلثيه وهو درهمان وثلث فيكون خمسة وخمسة اسداس وهو الشىء الذى استخرج من الدين ۞}
„Und wenn er hinterlassen hat zwei Söhne und hinterlassen hat zehn Dirhem an Kapital und zehn Dirhem einer Schuldforderung gegen einen der Söhne und vermacht hat einem Manne ein Fünftel seines Vermögens und einen Dirhem, so ist die Rechenvorschrift,\Note{Die Lösung der Aufgabe wird erst verständlich durch die von \textsc{Rosen} gegebene Erläuterung zum ersten Beispiel dieses Abschnitts: If a father dies, leaving \emph{n} sons, one of whom owes the father a sum exceeding the \emph{n}th part of the residue of the father's estate; after paying legacies, then such son retains the whole sum which he owes the father: part, as a set-off against his share of the residue, the surplus as a gift from the father.} daß du, was von der Schuld herkommt (herausgebracht wird), «Etwas» nennst, und es zum Kapital hinzufügst, so gibt es Etwas und zehn Dirhem. Dann ziehst du ein Fünftel davon ab, weil er ein Fünftel seines Vermögens vermacht hat, und das sind zwei Dirhem und ein Fünftel Etwas, so bleiben acht Dirhem und vier Fünftel Etwas. Dann ziehst du den Dirhem ab, den er vermacht \Pg{58}hat, so bleiben sieben Dirhem und vier Fünftel Etwas; dann teilst du es zwischen den beiden Söhnen, so bekommt ein jeder drei Dirhem und die Hälfte eines Dirhem und zwei Fünftel Etwas [und das ist gleich dem Etwas. Gleiche nun damit aus, indem du zwei Fünftel Etwas] von Etwas wegnimmst, so bleiben drei Fünftel Etwas gleich drei Dirhem und einem halben. Vervollständige nun das Etwas, und das besteht darin, daß du ihm zufügst zwei Drittel desselben und zufügst den Dreiundeinhalb zwei Drittel desselben, und das sind zwei Dirhem und ein Drittel, so gibt das fünf und fünf Sechstel und das ist \emph{das Etwas}, was von der Schuld herkommt.“

Das ist in unsere Zeichen übertragen:

\DispC{$\displaystyle (x+10)-\tfrac{1}{5}(x+10)=8+\tfrac{4}{5}x;$\\[4pt] $\displaystyle 8+\tfrac{4}{5}x-1=7+\tfrac{4}{5}x;$\\[4pt] $\displaystyle 3\tfrac{1}{2}+\tfrac{2}{5}x=x;\quad 3\tfrac{1}{2}=\tfrac{3}{5}x.$}
\noindent Zur Vervollständigung werden $\tfrac{2}{3}$ jeder Seite addiert, also ist

\DispC{$\displaystyle x=3\tfrac{1}{2}+\tfrac{2}{3}\cdot\tfrac{7}{2}=3\tfrac{1}{2}+2\tfrac{1}{3}=5\tfrac{5}{6}.$}
Es ist bemerkenswert, daß in dem Buch von der Erbteilung nur in dem Kapitel „Von der Rückerstattung“ und in den drei Aufgaben, die zu dem Kapitel „Von dem Kapital und der Schuld“ gehören, von der Bezeichnung der Unbekannten durch das Wort \AR{شىء} \emph{schaiʾ} Gebrauch gemacht wird. In dem Kapitel „Von der Vervollständigung“ wird dafür regelmäßig gesagt \AR{خذ مالا} „nimm irgend ein \emph{Vermögen} an“, in andern Fällen wird sofort eine Zahl, die einfache Ergebnisse liefert, vorgeschlagen. Es ist nicht zu verkennen, daß bei den verschiedenen Aufgabengruppen verschiedene Schultraditionen oder literarische Quellen vorliegen, und es wäre gewiß auch für die Geschichte der Mathematik nicht ohne Bedeutung, wenn man sich dieser Erbteilungsaufgaben mit mehr Eifer als bisher annehmen würde.\Note{Herr \textsc{H. Wieleitner} (Speyer), dem ich für Verbesserungen in diesem Kapitel zu Dank verpflichtet bin, hat die Aufgaben aufs Neue durchgearbeitet und wird seine zum Teil von \textsc{Rosen} abweichende, dem Original mehr angepaßte Darstellung in der Zeitschrift f. d. math. u. nat. Unterr. veröffentlichen.}

Fassen wir das Ergebnis zusammen, so fanden wir als natürlichen und ursprünglichen Ausdruck für die Unbekannte das Wort \emph{māl} „\emph{Vermögen}“, als Maßeinheit gegebener Geldsummen den \emph{Dirhem}. Neben dem Vermögen oder dem Nachlaß kann eine Anzahl anderer Begriffe als Unbekannte auftreten, die entweder auf Grund der gegebenen Beziehungen zum Vermögen oder durch willkürliche \Pg{59}Annahmen beseitigt werden. Die Einführung des Wortes \emph{schaiʾ} verleiht der Ausdrucksweise einen allgemeineren Charakter, ist aber für die behandelten Aufgaben ziemlich gleichgültig.

Deutlicher erscheint das Verhältnis der beiden Ausdrücke in dem ‘Liber augmenti et diminutionis’. Diese Schrift umfaßt im Ganzen neun Kapitel; das erste handelt von dem Vermögen, das zweite von dem Geschäft, das dritte von den Schenkungen, das vierte von den Äpfeln usw. Damit sind jeweils bestimmte Aufgabengruppen bezeichnet, die denselben Grundgedanken mit Variationen wiederholen. So lautet die erste Aufgabe bei \textsc{Libri} (Bd. I, S. 305): Est \emph{census} de quo ejus tertia dempta, et quarta, fuit octo quod remansit; daß 8 Dirhem gemeint sind, ist selbstverständlich. Vollständiger ist die zweite Aufgabe: Est \emph{census} de quo dempte fuerunt ejus tertia et quattuor \emph{dragme}, et quarta ejus quod remansit, et residuum fuit viginti \emph{dragme}. Hier kann von einem „Quadrat“ schlechterdings nicht die Rede sein; gleichwohl hat man geglaubt, die sekundäre Bedeutung des Wortes \emph{māl}, die es bei den quadratischen Gleichungen haben \emph{kann}, überall einsetzen zu müssen, und hat sich dadurch den Weg zum Verständnis einer ganz natürlichen Entwicklung erschwert. So schreibt \textsc{Libri} in der Anmerkung S. 304: „On sait qu'anciennement le mot \emph{census} signifiait l'inconnue à la seconde puissance, et que la \emph{res}, c'était l'inconnue elle-même. On verra quelquefois ici ces deux dénominations confondues dans des équations qui, ne contenant que la seconde puissance de l'inconnue et point de premières puissances, peuvent être considerées comme étant du premier ou du second degré, lorsque on ne tient pas compte du nombre des racines“, und er glaubt demgemäß den Ansatz der Aufgaben, in denen das Wort \emph{census} vorkommt, mit $x^2$ bilden zu müssen, also mit

\DispC{$\displaystyle x^2-\tfrac{1}{3}x^2-4-\tfrac{1}{4}\left(x^2-\tfrac{1}{3}x^2-4\right)=20$}
\noindent für die oben zitierte Aufgabe, ohne zu bedenken, welches Maß von Unverstand er damit seinen Arabern zumutet. Gleiches gilt für das Kapitel „Von dem Geschäft“. Hier lautet die erste Aufgabe: Cum \emph{censu} negociatus est et duplatus est census ex quo donavit \emph{dragmam} unam. Deinde negociatus est cum residuo et duplatus est. Et donavit ex eo duas dragmas. Postea negociatus est cum residuo et duplatus est. Et donavit ex eo tres dragmas. Et quod remansit fuit decem. Quantus ergo fuit primus census? Hier bringt es \textsc{Libri} fertig, den Ansatz einmal mit $x^2$ und dann mit $y$ zu \Pg{60}schreiben, weil bei der Anwendung der Methode der zwei Fehler das Wort \emph{māl}, bei der gewöhnlichen Methode der Gleichungsauflösung das Wort \emph{schaiʾ} angewandt ist. In Wahrheit liegt die Sache so, daß die doppelten Lösungen der Aufgaben mit ihrer doppelten Terminologie wieder auf zwei verschiedene Schulen hinweisen. Wenn es richtig sein sollte, daß die Methode der zwei Fehler aus Indien stammt, wie der Verfasser im Text\Note{S. 305: Compilavi hunc librum secundum quod sapientes Indorum adinvenerunt de numeratione divisionis etc. Die Erwähnung der Inder in der Überschrift geht auf Rechnung des Übersetzers.} versichert, so wäre in Übereinstimmung mit der Überlieferung \emph{zunächst die indische Terminologie} zur Erklärung der Ausdrücke \emph{māl}, \emph{dirham} und \emph{schaiʾ} heranzuziehen. Wir kämen damit ohne jede Schwierigkeit auf die Gleichsetzung von

\ListItem{\emph{māl} = \emph{dhānam} „un bien, une propriété, une richesse, un profit“ (\textsc{Rodet}, S. 23),}
\ListItem{\emph{schaiʾ} = \emph{yāvat tāvat}, irgend eine Größe (gegen \textsc{Hankel}, S. 264, und \textsc{Cantor} I³, S. 723),}
\ListItem{\emph{dirham} = \emph{rūpa} = \emph{rūpaka} (\textsc{Cantor} I³, S. 620; vgl. \textsc{Rodet}, S. 44¹).}
\noindent Daß das indische \emph{yāvat tāvat} = \emph{quantum tantum} arabisch kaum anders und jedenfalls nicht einfacher als durch das Wort \emph{schaiʾ} zu übersetzen ist, ergibt sich aus den oben angeführten Belegen. Es kann daher nur noch zwei Fragen geben: stimmen auch die für die \emph{quadratischen} Gleichungen hinzukommenden Kunstausdrücke zu den indischen, und können wir ohne die Annahme \emph{direkter} Entlehnungen aus griechischen Quellen auskommen?

Es ist zweifellos möglich, ja wahrscheinlich, daß ein Teil der indischen Termini auf \emph{griechische} zurückgeht. So wird ohne weiteres \emph{rūpaka} mit \Gr{δραχμή} gleichgesetzt werden können, und \emph{dhānam} kann als Bezeichnung einer positiven Größe mit \Gr{τὰ ὑπάρχοντα} = Besitz, Vermögen, substantia, oder \Gr{εἶδος ὑπάρχον} = valor positivus identisch sein. Nur für die Unbekannte fehlt ein gleichwertiger Ausdruck. Das würde den Schluß rechtfertigen, daß wenigstens hier eine indische Neuerung vorliegt. Die Aufgabengruppen selbst können von sehr verschiedener Herkunft und verschiedenem Alter sein. Die Aufgabe „Von dem Geschäft“ stimmt mit der bekannten Aufgabe von der Griechin überein, die in den Jupitertempel ging und nach Verdoppelung ihres Geldes zwei Drachmen opferte (vgl. \textsc{Heis}, Samml. v. Beisp., 1889, S. 134); Aufgaben über Äpfel und Nüsse, wie in dem Capitulum \emph{de pomis}, über \Pg{61}Austausch des Geldes, wie in dem Capitulum \emph{obviationis},\Note{\textsc{Libri}, Bd. I, S. 345: Duo viri \emph{obviaverunt} sibi quorum quisque \emph{censum} habebat, et dixit unus eorum alteri. Da mihi ex hoc quod habes \emph{dragmam}, et habebo quantum tibi remanebit etc.} und Erbteilungsaufgaben finden sich auch in der griechischen Anthologie; selbst die indische Bezeichnung der verschiedenen Unbekannten durch verschiedene \emph{Farben} kann in der Aufgabe, die unter dem Namen des Rinderproblems bekannt ist, ihr Vorbild haben. Nicht der geringste Anlaß liegt aber vor, in dem Worte \emph{māl} die Übersetzung von \Gr{δύναμις} zu sehen, wie dies zuerst \textsc{Hankel} (a. a. O. S. 264, Note ∗) behauptet und \textsc{Cantor} zustimmend wiederholt hat. Weder bedeutet \Gr{δύναμις} einen „Besitz“ oder ein „Vermögen“, noch könnte ein Araber die richtige Bedeutung „Macht“, \emph{potentia}, aus der sich unser „Potenz“ ableitet, mit \emph{māl} wiedergeben. Nur der \emph{Doppelsinn} unseres deutschen Wortes „Vermögen“ konnte zu der Vermengung der Begriffe führen, die sich seit \textsc{Hankel} in den Darstellungen der Mathematikgeschichte eingenistet hat.

\ChHead{H7}{VII. Die Terminologie der quadratischen Gleichungen}{VII. Die Terminologie der quadratischen Gleichungen}{VII. Quadratische Gleichungen}
Geometrische Aufgaben über Zusammensetzung und Verwandlung von Flächen werden den Griechen den ersten Anstoß zur Behandlung und Lösung \emph{quadratischer} Gleichungen gegeben haben. Bei Muḥammad b. Mūsā finden wir die geometrische Konstruktion nur als Mittel der Veranschaulichung, als Beweis für die Richtigkeit der gegebenen Regeln. Die ganze übrige Darstellung aber und der Charakter der Aufgaben ist rein \emph{arithmetisch}. Wir begegnen am Anfang der Algebra den berühmten Definitionen:

\ArPar{ووجدت الاعداد التى يحتاج اليها فى حساب الجبر والمقابلة على ثلثة ضروب وهى جذور واموال وعدد مفرد لا ينسب الى جذر ولا الى مال ۞ فالجذر منها كل شىء مضروب فى نفسه من الواحد وما فوقه من الاعداد وما دونه من الكسور ۞ والمال كلما اجتمع من الجذر المضروب فى نفسه ۞ والعدد المفرد كل ملفوظ به من العدد بلا نسبة الى جذر ولا الى مال ۞ فمن هذه الضروب الثلثة ما يعدل بعضه بعضا وهو كقولك اموال تعدل جذورا ۞ واموال تعدل عددا ۞ وجذور تعدل عددا ۞}
\Pg{62}Nach \textsc{Rosen}: I observed that the numbers which are required in calculating by Completion and Reduction are of three kinds, namely, \emph{roots}, \emph{squares}, and \emph{simple numbers} relative to neither root nor square. — A \emph{root} is any quantity which is to be multiplied by itself, consisting of units, or numbers ascending, or fractions descending. — A \emph{square} is the whole amount of the root multiplied by itself. — A \emph{simple number} is any number which may be pronounced without reference to root or square. — A number belonging to one of these three classes may be equal to a number of another class; you may say, for instance, “squares are equal to roots”, or “squares are equal to numbers”, or “roots are equal to numbers”.

Wörtlich: Und ich fand die Zahlen, deren man beim Rechenverfahren der Ergänzung und Ausgleichung bedarf, gemäß drei Arten, und zwar sind es \emph{Wurzeln} (\emph{ǵuḏūr}) und \emph{Vermögen} (\emph{amwāl}) und \emph{absolute Zahl} (\emph{ʿadad mufrad}), die nicht bezogen wird auf eine Wurzel und nicht auf ein Vermögen. Die \emph{Wurzel} (\emph{alǵiḏr}) nun, zu ihr (gehört) alles, was mit sich selbst multipliziert ist von der Eins, und was über ihr (der Eins) ist von den Zahlen, und was unter ihr ist von den Brüchen. Und das \emph{Vermögen} (\emph{almāl}) ist alles, was sich ergibt (ansammelt, \emph{iǵtamaʿa}) aus der mit sich selbst multiplizierten Wurzel. Und die \emph{absolute Zahl} ist alles von der Zahl, was ausgesprochen wird ohne Beziehung auf eine Wurzel und ein Vermögen. Unter diesen drei Arten (gibt es) nun, was einander \emph{gleich} ist, nämlich wie wenn du sagst „Vermögen sind gleich Wurzeln“, und „Vermögen sind gleich einer Zahl“, und „Wurzeln sind gleich einer Zahl“.

Eine Anmerkung \textsc{Rosens} sagt uns noch, daß unter dem Wort \emph{root} die \emph{erste Potenz der Unbekannten} zu verstehen sei. Das Wort \emph{square}, lesen wir anderwärts (\GoX{ro-en-50}{S. 50}, Note ∗), is used in the text to signify either, 1st, a square, properly so called, fractional or integral; 2d, a rational integer, not being a square number; 3d, a rational fraction, not being a square; 4th, a quadratic surd, fractional or integral. Mit diesen von ihm selbst aufgetürmten Schwierigkeiten ist \textsc{Rosen} daher genötigt, sich jedesmal in einer Fußnote zu entschuldigen, wenn er vernünftigerweise \emph{māl} mit \emph{number} übersetzt (S. \GoX{ro-en-51}{51}, \GoX{ro-en-54}{54}, \GoX{ro-en-58}{58}, \GoX{ro-en-60}{60}, \GoX{ro-en-61}{61}, \GoX{ro-en-62}{62}, \GoX{ro-en-63}{63}) oder gar \emph{square-root} an die Stelle von \emph{square} setzen muß (S. \GoX{ro-en-53}{53}, \GoX{ro-en-62}{62}, \GoX{ro-en-64}{64}).

Sollen wir nun wirklich glauben, daß der Schöpfer der arabischen Terminologie einen solchen Wirrwarr von Begriffen auf \Pg{63}das Wort \emph{māl} gehäuft hätte? Sollte es nicht möglich sein, aus dem Labyrinth einen Ausweg zu finden?

\par\addvspace{11pt plus 3pt}
Wir werden methodisch richtig verfahren, wenn wir zunächst die Bedeutung des neu hinzugekommenen Terminus \AR{جذر} \emph{ǵiḏr} klarstellen. Bis zum Beweis des Gegenteils werden wir annehmen dürfen, daß das Wort einen klaren und eindeutigen Sinn hat. Dieser Sinn muß derart sein, daß er widerspruchslos durch den ganzen Text hindurch bestätigt wird. Nun ist gewiß, daß der Zusammenhang zwischen \emph{māl} und \emph{ǵiḏr} ebensogut durch $y\cdot y=x^2$ als durch $\sqrt{y}\cdot\sqrt{y}=x$ in unsern algebraischen Zeichen ausgedrückt werden kann; von der Definition aus ist also keine Entscheidung zu gewinnen. Wer trotz aller Schwierigkeiten nicht davon abläßt, \emph{māl} mit \emph{Quadrat} zu übersetzen, wird mit \textsc{Rosen} entgegen dem Wortsinn \emph{ǵiḏr} als \emph{erste Potenz} deuten müssen; er kommt aber dann zu einer terminologischen Schwierigkeit, denn eine „erste“ Potenz ist für Altertum und Mittelalter ein Unding. Wer aber \emph{māl} in seinem natürlichen Sinne, den es überall hat, weiter anwendet, hat auch für \emph{ǵiḏr} keine Umdeutung notwendig. Nun wird \emph{ǵiḏr} im Sinne von \emph{Quadratwurzel aus einer Zahl} unzweifelhaft angewandt und festgelegt durch die Beispiele des Kapitels über Addition und Subtraktion (\GoA{19}{S. 19}). Die Wurzel aus 200 kann auch \textsc{Rosen} nicht in die „erste Potenz einer Unbekannten“ umdeuten, und wenn er das Beispiel \AR{ماية ومال الا عشرين جذرا مجموع اليه خمسون وعشرة اجذار الا مالين} mit “A hundred and a \emph{square} minus twenty \emph{roots}, added to fifty and ten \emph{roots} minus two \emph{squares}” wiedergibt, so hat er entweder \emph{māl} oder \emph{ǵiḏr} falsch übersetzt. Ebenso verfehlt ist die Übersetzung von \AR{واعلم ان كل جذر مال معلوم او اصم تريد ان تضعفه ومعنى اضعافك اياه ان تضربه فى اثنين فينبغى ان تضرب اثنين فى اثنين ثم فى المال} mit “If you require to double \emph{the root of any known or unknown square} (the meaning of its duplication being that you multiply it by two) then it will suffice to multiply two by two and then by the square”; denn es muß heißen „jede rationale oder irrationale Wurzel aus einer Zahl“.\Note{Warum \textsc{Rosen} seine Übersetzung \GoX{ro-en-27}{S. 27} in einer Note \GoX{ro-en-192}{S. 192} verbessert, ohne darauf aufmerksam zu machen, daß er jetzt mit “\emph{the root of a rational or irrational number}” etwas ganz \emph{anderes} sagt, ist mir nicht klar geworden; noch weniger, warum er trotz solcher sich aufdrängenden Erfahrungen hartnäckig dabei bleibt, \emph{māl} mit \emph{square} wiederzugeben. Richtig wird die Übersetzung erst, wenn man die Worte \AR{معلوم او اصم} auf \AR{جذر} \emph{ǵiḏr} statt auf \AR{مال} bezieht; ein „Quadrat“ \Pg{64}kann doch für den Araber nicht „irrational“ sein! — Die Stelle beweist übrigens, daß die Begriffe rational (\Gr{ῥητός}) und irrational (\Gr{ἄλογος}) schon Muḥammad b. Mūsā geläufig waren und nicht erst von Alkarḫī ins Arabische übergeführt wurden (\textsc{Cantor} I³, S. 764, \textsc{Günther} I, S. 207). Das ist bei ihrer Herkunft aus dem längst bekannten Euklid auch nicht wunderbar. Natürlich ist das \emph{surdus} des Leonardo von Pisa Übersetzung von \AR{اصمّ} \emph{asamm}.} Alle \Pg{64}Schwierigkeiten verschwinden mit einem Schlage, wenn wir \emph{māl}, das Vermögen, mit \emph{Zahl}, oder, um einer Verwechslung mit der „absoluten Zahl“ auszuweichen, mit \emph{Zahlgröße}, und \emph{ǵiḏr} mit \emph{Wurzel} (im eigentlichen Sinne) übersetzen. So und nicht anders sind die Ausdrücke in der Algebra des Muḥammad b. Mūsā zu verstehen; ob und wie sich an sie eine Weiterentwicklung anschließt, wird noch zu untersuchen sein. Gehen wir auf die Beispiele zurück, die auf die oben angeführten Definitionen folgen, so zeigt sich sofort die größere Zwanglosigkeit der neuen Übersetzung. Wir sagen nicht „ein \emph{Quadrat} ist gleich fünf seiner Wurzeln“, sondern „eine \emph{Zahl} ist gleich fünf ihrer Wurzeln“; wir sagen nicht „ein \emph{Quadrat}, multipliziert mit seinem Vierfachen, gibt ein Drittel des ursprünglichen Quadrats“, sondern „eine \emph{Zahl}“ usw. — hier gebraucht auch \textsc{Rosen} den Ausdruck \emph{a quantity} —; wir übersetzen das Beispiel \GoA{38}{S. 38} \AR{فان قال مال تضربه فى ثلثه فيكون عشرة فقياسه انك اذا ضربته فى مثله كان ثلثين فتقول المال جذر ثلثين} nicht mit “If somebody ask you for the amount of a \emph{square-root}, which when multiplied by its third amounts to ten, the solution is, that when multiplied by itself it will amount to thirty; and it is consequently the root of thirty”, sondern mit „wenn einer sagt, eine \emph{Zahl}, mit ihrem Drittel multipliziert, gibt zehn — so ist die Methode dafür, daß, wenn du sie mit sich selbst multiplizierst, es 30 gibt, so daß du die Zahl \emph{Wurzel aus 30} nennst“.

Sehen wir uns die Beispiele an, in denen ein absolutes Glied neben Wurzeln und Vermögen vorkommt, so tritt der ursprüngliche und ungekünstelte Sinn von \emph{māl} und \emph{ǵiḏr} noch klarer hervor. Denn ein Araber, dem der Sinn seiner Sprache lebendig ist, für den also \emph{māl} „Vermögen“ und \emph{ǵiḏr} „Wurzel aus einer Zahl“ heißt, konnte ein Beispiel wie \AR{مال تضرب اربعة اجذاره فى خمسة اجذاره فيعود مثلى المال وزيادة ستة وثلثين درهما} nicht anders lesen und verstehen als „ein \emph{Vermögen}, vervielfachst du vier seiner Wurzeln mit fünf seiner Wurzeln, so werden daraus \emph{zwei gleiche Vermögen und eine Zunahme von 36 Dirhem}“. Läßt man „Dirhem“ weg und schreibt „Quadrat“ für Vermögen, weil \emph{wir} an $x^2$ gewöhnt \Pg{65}sind und das Prädikat „Dirhem“ für uns überflüssig ist (\textsc{Günther}, a. a. O. S. 202), so tut man dem Sinn des Textes Zwang an und versündigt sich an dem Geist der geschichtlichen Überlieferung; die sprachkundigen Mathematiker des ausgehenden Mittelalters, die wortgetreu \emph{māl} mit \emph{census} oder \emph{substantia} wiedergaben, haben jedenfalls besser und angemessener übersetzt.

Ich kann das vielleicht am besten durch das Beispiel belegen, das \textsc{Tropfke} in seiner Geschichte der Elementarmathematik, Bd. I, S. 313, aus der Deutschen Algebra von 1461 im Wortlaut mitteilt. Es ist mit einer Aufgabe bei Muḥammad b. Mūsā identisch, deren Text nach \textsc{Rosen}, \GoA{47}{S. 47}, wie folgt lautet: \AR{مال عزلت جذره وزدت على جذره جذر ما بقى فكان درهمين} „Ein Vermögen; du nimmst weg seine Wurzel und fügst zu seiner Wurzel die Wurzel dessen was bleibt, so sind es zwei Dirhem“. Der Ansatz ist in unsern Zeichen und in genauer Übereinstimmung mit dem arabischen Text $\sqrt{x}+\sqrt{x-\sqrt{x}}=2\Delta$; wir haben nach dem Wortlaut kein Recht, $x+\sqrt{x^2-x}=2\Delta$ zu setzen, denn wenn wir \emph{ǵiḏr} bei der Differenz $x^2-x$ als „Quadratwurzel“ anerkennen, müssen wir \emph{ǵiḏru mālin} als „Wurzel eines Vermögens“ mit $\sqrt{x}$ wiedergeben. Und so sagt denn auch die Deutsche Algebra — ob nach einem älteren lateinischen oder italienischen Vorbild, mag dahingestellt bleiben — wie folgt:

\Quot{„Gib mir ain zensus vnd zuech darvon sin wurtz vnd von dem daz vberbelyb an dem zensus zuech och auß dye wurtz, die zwo wurtz tue zusammen daz 2 zal daraus werden.“}
Dieser Text wird durch $\sqrt{x}+\sqrt{x-\sqrt{x}}=2\Delta$ dargestellt. Die Reduktion geht dann nach dem arabischen Text so vor sich, daß von beiden Seiten $\sqrt{x}$ weggenommen und jede Seite mit sich selbst multipliziert wird, so daß $4\Delta+x-4\sqrt{x}=x-\sqrt{x}$. Durch \emph{muḳābalah} und \emph{ǵabr} folgt $4\Delta+x=x+3\sqrt{x}$; das ist die \emph{zweite} Gleichung, die \textsc{Tropfke} a. a. O. mitteilt — man vermißt einen Hinweis auf ihre Abhängigkeit von der ersten —, und aus ihr folgt durch „Wegnahme von Vermögen gegen Vermögen“, also nochmals durch \emph{muḳābalah} $3\sqrt{x}=4\Delta$: „die Wurzel ist daher gleich einem Dirhem und einem Drittel, und das ist die Wurzel des Vermögens, und das \emph{Vermögen} ist ein Dirhem und sieben Neuntel eines Dirhem“.

Eine ganz strenge Wiedergabe der Form der arabischen Gleichungen müßte sich der Zeichen $v$ (Vermögen) und $w$ (Wurzel) und des Zeichens $\Delta$ (für Dirhem) bedienen; die Beziehung $w=\sqrt{v}$ \Pg{66}würde die Gleichungen mit drei „Arten“ von Größen auf solche mit zwei Arten zurückführen. Man hätte also nicht $x^2+20=12x$ zu schreiben, sondern $v+20\Delta=12w$ oder $v+20\Delta=12\sqrt{v}$.

Die „Unbekannte“, der Ausdruck \emph{schaiʾ}, dient fast nur als Hilfsgröße bei der Ableitung des Ansatzes. So wenn es z. B. (\GoA{28}{S. 28}) heißt: „Zehn; ich teile es in zwei Teile, dann multipliziere ich jeden Teil mit sich selbst und addiere beide, so gibt es achtundfünfzig Dirhem“ und wenn dann fortgefahren wird: „Die Methode ist, daß du einen der beiden Teile «Etwas» nennst und den andern «Zehn ohne Etwas»; multipliziere dann Zehn ohne Etwas mit sich selbst, so gibt es hundert und ein Vermögen ohne zwanzig Etwas; dann multipliziere Etwas mit Etwas, so gibt es ein Vermögen; hierauf addiere beide, so gibt das hundert und zwei Vermögen ohne zwanzig Etwas gleich achtundfünfzig“ usw. Wir können hier das „Etwas“ durch $x$ bezeichnen und erhalten

\DispC{$\displaystyle (10-x)\cdot(10-x)+x\cdot x=58\Delta$ oder\\[4pt] $\displaystyle 100-20x+x\cdot x+x\cdot x=58\Delta$ und wegen $x\cdot x=v$\\[4pt] $\displaystyle 100-20x+2v=58\,(\Delta).$}
So nahe es uns liegt, hier nun \emph{māl} mit „Quadrat“ wiederzugeben, der Text nötigt nicht dazu, denn die Schlußgleichung $v+21=10x$ wird nachher so erläutert, daß die Hälfte der \emph{Wurzeln} gleich 5 ist, es wird also \emph{schaiʾ} durch \emph{ǵiḏr} ersetzt und \emph{māl} behält seinen Sinn. Ebensowenig sind wir genötigt oder berechtigt, „Wurzel“ im modernen Sinne als Gleichungsunbekannte oder als „Lösung einer Gleichung“ zu deuten. Das sind Entwickelungen, an die Muḥammad b. Mūsā nicht gedacht hat.

Erst \emph{mit dem Übergang von der arithmetischen zur geometrischen Form} der Auflösung der gemischt quadratischen Gleichungen kommt jene Bezeichnungsweise zur Geltung, in der der Begriff \emph{ǵiḏr} durch eine \emph{Quadratseite} dargestellt wird. Der Übergang ist von Muḥammad b. Mūsā so klar und deutlich gekennzeichnet, daß nichts hinzuzufügen ist. Die Stelle lautet (S. \GoA{8}{8} und \GoA{9}{9} des Textes):

\ArPar{فاما ما يحتاج فيه الى تنصيف الاجذار من الثلثة الابواب الباقية فقد وصفته بابواب صحيحة وصيرت لكل باب منها صورة يستدل بها على العلة التنصيف ۞ فاما علة مال وعشرة اجذار يعدل تسعة وثلثين درهما فصورة ذلك سطح مربع مجهول الاضلاع وهو المال الذى تريد \Pg{67}ان تعرفه وتعرف جذره وهو سطح اب وكل ضلع من اضلاعه فهو جذره وكل ضلع من اضلاعه اذا ضربته فى عدد من الاعداد فما بلغت الاعداد فهى اعداد جذور ۞ كل جذر مثل جذر ]\LR{lies} ضلع[ ذلك السطح فلما قيل ان مع المال عشرة اجذاره اخذنا ربع العشرة آلخ}
Wörtlich: „Und was nun das anlangt, wobei die Halbierung der Wurzeln nötig ist von den drei übrigen Fällen, so habe ich es in vollständigen Kapiteln beschrieben \emph{und habe für jeden Fall davon eine Zeichnung gezeichnet}, durch welche hingewiesen wird auf den Grund der Halbierung. — Was nun den Grund anlangt für «ein Vermögen und zehn Wurzeln sind gleich neununddreißig Dirhem» — so ist die Zeichnung dafür eine viereckige Fläche, unbekannt in bezug auf die \emph{Seiten} (\emph{aḍlāʿ} Plural von \emph{ḍilʿ}, wörtlich \emph{Rippen}, vgl. \Gr{πλευραί}), und das ist das Vermögen, das du wissen willst, und dessen Wurzel du wissen willst, nämlich die Fläche AB, und jede Seite von ihren Seiten, das ist seine Wurzel; und jede Seite von ihren Seiten, wenn du sie schlägst in eine Zahl von den Zahlen (d. i. wenn du sie mit irgendeiner Zahl multiplizierst), so sind die Zahlen, die herauskommen, Zahlen von Wurzeln. Jede Wurzel ist gleich der \emph{Seite} dieser Fläche. Wenn daher gesagt wird, daß zum Vermögen noch zehn seiner Wurzeln kommen, so nehmen wir das Viertel von zehn“ usw.

Dieser ganz klare Text wird natürlich wieder vollkommen entstellt, wenn \textsc{Rosen} übersetzt, daß die Figur „represents the \emph{square} (statt \emph{the quantity}), the which, or the root of which, you wish to know“, und ebensowenig ist aus den modernisierten Darstellungen bei \textsc{Cantor} u. a. der Sachverhalt zu erkennen. Wenn wir heute von „quadratischen“ Gleichungen und vom „Quadrat der Unbekannten“ reden, so kommt uns der geometrische Sinn der Bezeichnung kaum noch zum Bewußtsein; der Araber weiß aber ebensowenig etwas von viereckigen Gleichungen wie von einem Wort \emph{māl} für ein Viereck. Wenn übrigens Johannes von Sevilla das Quadrat der Unbekannten \emph{res} nennt (\textsc{Cantor} I³, S. 802), so ist das natürlich nicht „eine schlechte Übersetzung von \emph{mâl}“, sondern die Übersetzung von \emph{schaiʾ}. Wir haben gesehen, daß \emph{māl} ebensogut wie \emph{ǵiḏr} mit dem Hilfsausdruck \emph{schaiʾ} bezeichnet wird.

Nunmehr können wir der Frage näher treten, ob auch die Terminologie der \emph{quadratischen} Gleichungen bei den Arabern zu der indischen stimmt. Sie kann, was den Ausdruck \emph{Wurzel} anlangt, \Pg{68}nur \emph{bejaht} werden. Denn mag die Herkunft des indischen \emph{mūla} sein, welche sie wolle, der Araber wußte sicherlich nichts von der \emph{radix} des Boetius (\textsc{Cantor} I³, S. 724) noch von der \Gr{ῥίζη}, die bei Nikomachus vorkommen soll.\Note{\textsc{Cantor} I³, S. 724. \textsc{Tropfke} bemerkt (Bd. I, S. 214, Anm. 864), daß er das Wort \Gr{ῥίζη} bei Nikomachus nicht habe finden können.} Das Wort ist und bleibt eine \emph{Entlehnung aus Indien} und würde eine gewisse Abhängigkeit der arabischen Algebra von indischen Vorbildern beweisen, auch wenn nicht noch andere Ausdrücke dafür sprächen.

Daß Muḥammad b. Mūsā noch nichts von Diophant weiß, daß insbesondere der Ausdruck \emph{māl} nicht von \Gr{δύναμις} abgeleitet werden kann, ergibt sich auch aus der Vergleichung von Diophants Definitionen mit dem Eingang der arabischen Algebra. Diophant beginnt (ed. \textsc{Tannery}, S. 2) mit dem \emph{geometrischen Bild} der mit sich selbst multiplizierten Zahl, indem er unter den Zahlenarten, die auftreten können, zunächst die \emph{Quadrate} nennt und der Zahl, durch deren Multiplikation das Quadrat entsteht, den Namen \emph{Quadratseite} gibt: \Gr{τυγχανόντων δὴ οὖν ἐν τούτοις ὧν μὲν} \emph{\Gr{τετραγώνων}}, \Gr{οἵ εἰσιν ἐξ ἀριθμοῦ τινος ἐφ}' \Gr{ἑαυτὸν πολυπλασιασθέντος}· \Gr{οὗτος δὲ ὁ ἀριθμὸς καλεῖται} \emph{\Gr{πλευρὰ τοῦ τετραγώνου}}, hierauf die \emph{Würfel}, die vierten, fünften und sechsten Potenzen mit den Worten definiert:

\ListItem{\Gr{ὧν δὲ} \emph{\Gr{κύβων}}, \Gr{οἵ εἰσιν ἐκ τετραγώνων ἐπὶ τὰς αὐτῶν πλευρὰς πολυπλασιασθέντων},}
\ListItem{\Gr{ὧν δὲ} [\Gr{δυναμοδυνάμεων},] \Gr{οἵ εἰσιν ἐκ τετραγώνων ἐφ}' \Gr{ἑαυτοὺς πολυπλασιασθέντων},}
\ListItem{\Gr{ὧν δὲ} [\Gr{δυναμοκύβων},] \Gr{οἵ εἰσιν ἐκ τετραγώνων ἐπὶ τοὺς ἀπὸ τῆς αὐτῆς αὐτοῖς πλευρᾶς κύβους πολυπλασιασθέντων},}
\ListItem{\Gr{ὧν δὲ} [\Gr{κυβοκύβων},] \Gr{οἵ εἰσιν ἐκ κύβων ἐφ}' \Gr{ἑαυτοὺς πολυπλασιασθέντων κτλ} ...}
Ich habe die drei Termini eingeklammert, weil ich sie für Zusätze von Abschreibern halte; denn nur wenn sie hier \emph{fehlen}, gibt die Fortsetzung des Textes einen klaren Sinn: \Gr{Ἐδοκιμάσθη οὖν ἕκαστος τούτων τῶν ἀριθμῶν} \emph{\Gr{συντομωτέραν ἐπωνυμίαν}} \Gr{κτησάμενος στοιχεῖον τῆς ἀριθμητικῆς θεωρίας εἶναι}· \emph{\Gr{καλεῖται οὖν}} \Gr{ὁ μὲν τετράγωνος} \emph{\Gr{δύναμις}} \Gr{καὶ ἔστιν αὐτῆς σημεῖον τὸ Δ ἐπίσημον ἔχον Υ}, \Gr{Δ δύναμις}· \Gr{ὁ δὲ κύβος} ... \Gr{ὁ δὲ ἐκ τετραγώνου ἐφ}' \Gr{ἑαυτὸν πολυπλασιασθέντος} \emph{\Gr{δυναμοδύναμις}} ... \Gr{ὁ δὲ ἐκ τετραγώνου ἐπὶ} \Pg{69}\Gr{τὸν ἀπὸ τῆς αὐτῷ πλευρᾶς κύβον πολυπλασιασθέντος} \emph{\Gr{δυναμόκυβος}} ... \Gr{ὁ δὲ ἐκ κύβου ἑαυτὸν πολυπλασιάσαντος} \emph{\Gr{κυβόκυβος}} ...

Wenn Diophant erst hier den Ausdruck \Gr{δύναμις} d. i. „Potenz“ (Steigerung?) für \Gr{τετράγωνος} einführt und von einer „kürzeren Bezeichnung“ der durch wiederholte Multiplikation mit sich selbst entstehenden Zahlenarten spricht, kann er nicht schon vorher die sonst unverständlichen Worte gebraucht haben.

Fast noch deutlicher als aus diesem Aufbau der Zahlenbegriffe ersehen wir aus der Fortsetzung des Diophantischen Textes, der die Erweiterung der Definitionen auf Potenzen von Brüchen (\Gr{ἀριθμοστόν}, \Gr{δυναμοστόν}, \Gr{κυβοστόν} usw.) und die Multiplikation von Potenzen und Bruchpotenzen bringt, daß Muḥammad b. Mūsā keinerlei Kenntnis von diesem Werke gehabt hat. Eine tatsächliche und gründliche Bekanntschaft mit Diophant ist erst für die Mitte des 10. Jahrhunderts bei den Arabern nachweisbar. Sie zeigt sich, was unsere Frage anlangt, in der Weiterentwicklung der Namen für die Potenzen bei Alkarḫī. Hier wird \emph{māl} endgültig zum mathematischen \emph{Äquivalent} von \Gr{δύναμις}, aber nicht als „Übersetzung“ des Wortes, sondern auf Grund der Definition. Es muß betont werden, daß auch die ursprüngliche, natürliche Bedeutung des Ausdrucks neben der technischen ungeschmälert erhalten bleibt (vgl. \textsc{Cantor} I³, S. 767, 768 und 621).\Note{Es ist von großem Interesse, daß man in den Schriften der Iḫwān aṣ-ṣafā (ed. Bombay I, S. 37, 38) einer Terminologie begegnet, die den Ausdruck \emph{māl}, der von den Gleichungen herkommt, überhaupt nicht kennt, sondern die Wurzel \emph{ǵiḏr} und das Quadrat \emph{ʿadad maǵḏūr} = \emph{numerus radicatus} nennt. Die Definitionen stehen in einem Abschnitt „über die Multiplikation (\emph{alḍarb}) und die Wurzel (\emph{alǵiḏr}, wohl besser wie später „die Viereckszahlen“ \emph{almurabbaʿāt}) und die Würfelzahlen (\emph{almukaʿʿabāt}), und das, was die Algebraiker und Geometer von Ausdrücken und ihren Bedeutungen gebrauchen“. Das Produkt aus irgend zwei Zahlen heißt eine Viereckszahl \emph{ʿadad murabbaʿ}, und wenn die Zahlen \emph{gleich} sind, eine „gewurzelte“ Viereckszahl \emph{ʿadad maǵḏūr}; die beiden gleichen Zahlen heißen die Wurzeln. Bei einer nicht quadratischen Viereckszahl heißen die verschiedenen Faktoren die beiden „Teile“ (\Gr{μέρη}?) oder „Seiten“ \AR{ضلعان} (\emph{ḍilʿān}), das ist die Ausdrucksweise der Geometer. An anderer Stelle (S. 30) heißt es: \AR{وكل عدد اذا ضرب فى نفسه يصير ]سمى \LR{D.}[ جذرا والمجتمع من ذلك مجذورا} „und jede Zahl, die mit sich selbst multipliziert wird, wird zur Wurzel [heißt \emph{ǵiḏr}], und das davon angesammelte (das Produkt) wird [oder heißt] \emph{maǵḏūr}“.}

Können wir nun auf Grund dieser Untersuchungen einfach sagen, die Algebra des Muḥammad b. Mūsā ist indischen, nicht griechischen Ursprungs? Das würde zum mindesten voreilig, ja verkehrt sein. Denn die geometrischen Beweise für die Auflösung \Pg{70}der gemischt quadratischen Gleichungen verraten durch die beigesetzten, dem griechischen Alphabet entsprechenden Buchstaben (\textsc{Cantor} I³, S. 724) ebenso sicher griechischen Einfluß. Wir dürfen also von einer \emph{Zusammenarbeitung indischer und griechischer Mathematik} sprechen und stehen vor der Frage, welchen Grad von Selbständigkeit wir dem Araber zugestehen können.

Die Quellen lassen uns auf beiden Seiten im Stich. Wir haben also die Wahl zwischen verschiedenen Möglichkeiten. Es ist nicht gerade wahrscheinlich, daß die \emph{indische} Algebra, wie sie in den bisher übersetzten Schriften der Astronomen dargestellt ist, \emph{nur} in dieser abstrakten oder konzentrierten Form gelehrt wurde. Es muß Brücken gegeben haben, die vom elementaren Rechnen zu den Höhen der wissenschaftlichen Mathematik führten. Auch den indischen Lernbeflissenen wird der Begriff der negativen Zahl erst an Vermögen und Schulden klar gemacht; die Elementarmathematiker werden also wohl bei dieser Stufe stehen geblieben sein, während Astronomen sich in abstrakteren Gedankenreihen bewegten. Wollte Muḥammad b. Mūsā, wie er selbst ankündigt, eine \emph{Einführung} in die Algebra schreiben, so mußte er sich auf der mittleren Linie bewegen. Daß er sich an uns unbekannte \emph{elementare Schriften} hielt, ist an sich ebensogut möglich, als daß er aus eigenem Antrieb von der Darstellung der indischen Astronomen abwich. Welches Maß von schriftstellerischer Selbständigkeit wir ihm zutrauen, bleibt solange eine Sache persönlichen Geschmacks, als wir nicht in der Lage sind, ältere Schriften, die ihm unzweifelhaft als Grundlagen gedient haben, mit seinen eigenen literarischen Leistungen zu vergleichen. Bis zu welchem Grade dies möglich ist, kann erst die Schlußbetrachtung zeigen, in der die Ergebnisse der Untersuchung der astronomischen Schriften unseres Autors der Algebra gegenübergestellt werden sollen.

\ChHead{H8}{VIII. Zum Aufbau des Zahlensystems}{VIII. Zum Aufbau des Zahlensystems}{VIII. Das Zahlensystem}
Die Sätze, die Muḥammad b. Mūsā als Einleitung den \GoX{rk-de-61}{S. 61} zitierten Definitionen voranschickt, haben verschiedene Deutung erfahren. Ich wiederhole sie im Urtext und wörtlicher Übersetzung, um daran einige Bemerkungen zu knüpfen:

\ArPar{)\LR{\hbox{\GoA{3}{S. 3}}}( وانى لما نظرت فيما يحتاج اليه الناس من الحساب وجدت جميع ذلك عدد ]\LR{lies} اعداد[ ووجدت جميع الاعداد انما تركبت من \Pg{71}الواحد والواحد داخل فى جميع الاعداد ۞ ووجدت جميع ما يلفظ به من الاعداد ما جاوز الواحد الى العشرة يخرج مخرج الواحد ثم تثنى العشرة وتثلث كما فعل بالواحد فيكون منها العشرون والثلثون الى تمام المائة ثم تثنى الماية وتثلث كما فعل بالواحد وبالعشرة الى الالف ثم كذلك يردد الالف عند كل عقد الى غاية المدرك من العدد ۞}
Wörtlich: „Und siehe, nachdem ich betrachtet hatte, wessen die Leute beim Rechnen bedürfen, fand ich als Gesamtheit davon die \emph{Zahlen}, und ich fand, daß die Gesamtheit der Zahlen nur zusammengesetzt ist aus der Eins, und \emph{die Eins eintretend in die Gesamtheit der Zahlen}“.\Note{\textsc{Rosen}: When I considered what people generally want in calculating, I found that it always is a number. I also observed that every number is composed of units, and that \emph{any number may be divided into units}.}

„Und ich fand die Gesamtheit dessen, was von den Zahlen ausgesprochen wird (d. i. wofür es besondere \emph{Zahlwörter} gibt), was über die \emph{Eins} hinausgeht bis zur \emph{Zehn}, fortschreitend um den Betrag der Eins; dann wird die Zehn verdoppelt und verdreifacht, wie es getan wurde mit der Eins, so daß daraus die Zwanzig und Dreißig entstehen bis zur Vollendung der \emph{Hundert}; hierauf wird die Hundert verdoppelt und verdreifacht, wie es getan wurde mit der Eins und mit der Zehn bis zu \emph{Tausend} usw.; dann wird ebenso wiederholt die Tausend bei jedem \emph{ʿaḳd} (\AR{عقد}) bis zum Äußersten des Bereichs der Zahl.“

In den Sätzen über die \emph{Eins} ist nichts zu finden, was über die elementarste Schulweisheit hinausgeht. Sie werden bekanntlich in der durch \textsc{B. Boncompagni} (Roma 1857) herausgegebenen lateinischen Übersetzung von Muḥammad b. Mūsās Rechenbuch\Note{\textsc{B. Boncompagni}, Trattati d'Aritmetica, I, \GoX{ar-la-2}{S. 2}.} in Verbindung mit einer weiteren Bemerkung über die Einheit zitiert. \textsc{Cantor} hat (I³, S. 715 u. 16) die Stelle wie folgt deutsch wiedergegeben:

„Und ich habe schon in dem Buche Aldschebr und Almukâbala, d. h. der Wiederherstellung und Gegenüberstellung eröffnet, daß jede Zahl zusammengesetzt sei, und daß jede Zahl sich über eins zusammensetze. Die Einheit also wird in jeder Zahl gefunden, \emph{und} das ist es, was \emph{in einem andern Buche der Arithmetik} ausgesprochen ist. \emph{Weil} die Einheit Wurzel jeder Zahl und außerhalb der Zahl ist. ...“

\Pg{72}Man muß aber, um den Sinn richtig zu erhalten, folgendermaßen lesen: „... daß jede Zahl sich über eins zusammensetze, \emph{die} Einheit also in jeder Zahl gefunden werde. — Und das ist es, was in einem andern Buche der Arithmetik ausgesprochen ist: \emph{daß} die Einheit Wurzel jeder Zahl und außerhalb der Zahl ist ...“ Das Zitat aus der „Algebra“ geht nur bis „gefunden werde“. \textsc{Eneström} hat sich durch die freie Übersetzung \textsc{Rosens} irre leiten lassen, wenn er\Note{Bibl. Math., 3. Folge, Bd. 8, 1907/08. S. 70.} das Äquivalent der Stelle weiter unten in „every number which may be expressed from one to ten, surpasses the preceding by one unit“ usw. sucht. Das folgende Stück aber ist ein klares und unzweideutiges Zitat aus einem „\emph{andern} Buche über Arithmetik“. Was für ein Buch dies ist und ob Muḥammad b. Mūsā damit auf ein von ihm selbst verfaßtes Buch über spekulative Arithmetik anspielt, ist die Frage.

Nach \textsc{Eneström} (a. a. O. S. 71) müßte man annehmen, daß \textsc{Cantor} den Muḥammad b. Mūsā zum Verfasser eines solchen Buches gemacht hätte. Davon ist aber doch nirgends die Rede; \textsc{Cantor} schließt nur, daß, wer so schrieb, „in der Zahlenlehre der Neupythagoräer wohl geschult sein mußte“, und „daß dem Verfasser darüber Kenntnisse zu Gebote standen, welche unmittelbar oder mittelbar auf Nikomachus, vielleicht auch auf Theon von Smyrna, der am deutlichsten betont hat, die Einheit sei keine Zahl, zurückgehen“. Welche Bewandtnis es in Wahrheit mit der Stelle hat, erkennt man aber sofort, wenn man sie in ihrem gesamten Umfang beizieht. Sie lautet:

\Quot{Et iam patefeci \emph{in libro algebre et almucabalah}, id est restaurationis et oppositionis, quod uniuersus numerus sit compositus, et quod uniuersus numerus componatur super unum. Vnum ergo inuenitur in uniuerso numero.}
\Quot{\emph{Et hoc est quod in alio libro arithmetice dicitur}: Quia unum est radix uniuersi numeri, et est extra numerum. Radix numeri est, quare per eum inuenitur omnis numerus. Extra numerum uero est, quare inuenitur per se, idest absque alio aliquo numero. Reliquus autem numerus sine uno inueniri non potest. Cum enim unum dicis, inuentione sui non indiget alio numero. Reliquus autem numerus indiget [indiget] uno: quare non potes dicere duo uel tria, nisi precedat unum. Nichil aliud est ergo numerus, nisi unitatum collectio; et hoc quod diximus non potes dicere duo uel \Pg{73}tria, nisi precedat unum: non de uoce diximus, ut ita dicam, set de re. Non enim possunt esse duo uel tria, si unum auferatur. Vnum uero potest esse absque secundo uel tercio. Igitur nichil aliud sunt duo, nisi unius duplicitas uel geminatio: et similiter tria nichil aliud sunt, nisi eiusdem unitatis triplicatio: sic de reliquo numero intellige. \emph{Set nunc redeamus ad librum.}}
\Quot{Inueni, \emph{inquid algorizmi}, omne quod potest dici ex numero, et esse quicquid excedit unum usque in .IX. etc. ...}
Hier ist doch mit Händen zu greifen, daß die ganze Stelle \emph{ein Einschub des Übersetzers}, oder wie wir jetzt richtiger sagen werden, des \emph{Bearbeiters} des Rechenbuchs ist, und daß wir Muḥammad b. Mūsā für diese scholastische Haarspalterei nicht verantwortlich machen dürfen. So deutlich sich der Zusatz als solcher durch Inhalt und sprachliche Form verrät, so deutlich ist das folgende wieder ein Zitat aus Muḥammad b. Mūsās eigener Algebra, das sich zu einer umständlicheren Behandlung des Gegenstandes erweitert. Man braucht nur Text und Übersetzung der zweiten Hälfte des \GoX{rk-de-71}{S. 71} mitgeteilten Zitats neben den Text des Rechenbuchs zu stellen, um sich davon zu überzeugen:

\Quot{„\emph{Inueni omne quod potest dici ex numero}, et esse \emph{quicquid excedit unum usque in .IX.} [lies X], idest quod est inter .IX. [lies X] et unum, idest duplicatur unum et fiunt duo; et triplicatur idem unum, fiuntque tria, et sic in ceteris usque in .IX. \emph{De inde} ponuntur .X. in loco unius, et \emph{duplicantur .X. ac triplicantur, quemadmodum factum est de uno, fiuntque} ex eorum duplicatione .XX., ex triplicatione .XXX., et ita \emph{usque ad .XC. Post hec} redeunt .C. in loco unius, et \emph{duplicantur} ibi \emph{atque triplicantur quemadmodum factum est de uno et .X.}; efficiunturque ex eis .CC. et .CCC. et cetera \emph{usque in .DCCCC. Rursum ponuntur mille} in loco unius; et duplicando et triplicando, ut diximus, fiunt ex eis .II. milia, et .III. et cetera \emph{usque in infinitum numerum, secundum hunc modum.} — Et inueni quod operati sunt yndi ex his differentiis. Quarum prima est differentia unitatum etc.“}
Die übereinstimmenden Stellen sind, soweit möglich, durch Kursivdruck herausgehoben. Vergleichung im einzelnen zeigt, daß zwei verschiedene Betrachtungsweisen zusammengearbeitet sind. In der älteren Algebra betont der Verfasser den \emph{sprachlichen Aufbau} des Zahlensystems, nennt also die zehn Grundzahlen und die Grenzzahlen 100 und 1000; die „Rechenkunst der Inder“ sieht mehr auf die \emph{Klassen} der Zahlen, gruppiert also nach Einern, \Pg{74}Zehnern, Hunderten, Tausendern usw. Richtiger wäre es, wenn es hieße: \emph{usque in} X, C, M; denn nur dann kann man sagen \emph{deinde ponuntur} X, \emph{post hec redeunt} C, \emph{rursum ponuntur} M. Am Schluß vermißt man die Übersetzung von \AR{عند كل عقد} „bei jeder Gliedzahl“. Mit dem folgenden Satz wird das Thema des Rechenbuchs, wie es von Muḥammad b. Mūsā zu Anfang durch \emph{Cum uidissem yndos constituisse .IX. literas in uniuerso numero suo} angeschlagen ist, wieder aufgenommen.

Auch am Schluß des langen Abschnitts S. \GoX{ar-la-3}{3}/\GoX{ar-la-4}{4} stehen die Worte \emph{Nos autem redeamus ad librum}. Wir haben also nach Anzeichen zu suchen, wo wir die Grenze zwischen dem echten Text des Rechenbuchs und der Erläuterung des Bearbeiters zu setzen haben. Es wurde schon oben \GoX{rk-de-46}{S. 46} darauf hingewiesen, daß der Ausdruck \emph{in similitudine .o. litere} die Hand eines Bearbeiters verrät. Jetzt können wir den größten Teil von \GoX{ar-la-3}{S. 3} als Kommentar kennzeichnen. Denn wenn nach den eben angeführten Schlußworten der nächste Absatz weiterfährt „Post differentiam decenorum sequitur \emph{differentia centenorum, in qua duplicatur ac triplicatur quicquid est a .C. in .DCCCC.}“ usw., so muß die Unterbrechung des Textes da stattgefunden haben, wo von den Zehnern die Rede war. Das ist aber wenige Zeilen nach der Erwähnung der Inder an der zwischen die Zeichen ‖ eingeschlossenen Stelle der Fall:

\Quot{... Quarum prima est differentia unitatum, in qua duplicatur et triplicatur quicquid est inter unum et .IX. Secunda differentia decenorum, in qua duplicatur uel triplicatur quicquid est a .X. in nonaginta. ‖ Tercia differentia centenorum, in qua duplicatur uel triplicatur quicquid est a .C. in .DCCCC. ‖ Quarta uero est differentia milium, in qua duplicatur ac triplicatur quicquid est a mille in .IX. M. Quinta differentia est .X. hoc modo: quocienscumque ascenderit numerus, adduntur differentie.}
Hieran schließt sich die Erläuterung für die Einer und Zehner mit den Worten: erit dispositio numeri ita: omne unum quod fuerit etc., wie später dem Satz über die Hunderter die Erläuterung folgt: et eius figura est sicut figura unius etc. Die sorgfältige Durchsicht und Vergleichung der vorhandenen Bearbeitungen des Rechenbuchs würde gewiß zu weiteren Ergebnissen führen, doch liegt eine solche Untersuchung außerhalb des Rahmens dieser Arbeit. Daß die Handschrift \emph{verstümmelt} ist, da sie keineswegs die ganze indische Rechenkunst umfaßt, sondern mit der Multiplikation von Ganzen und Brüchen abbricht, scheint noch nirgends Beachtung gefunden \Pg{75}zu haben.\Note{Ich finde wenigstens keinen Hinweis darauf bei \textsc{Cantor} I³, S. 718.} Auch eine andere Eigentümlichkeit der lateinischen Handschrift ist noch kaum beachtet worden: daß sie \emph{die Ziffern der Inder}, die sie doch samt ihrem Rechenverfahren lehren will, \emph{nur an ganz wenigen Stellen anwendet}, statt ihrer also römische Zahlzeichen und ausgeschriebene Worte setzt oder einfach Lücken läßt, wo die Ziffern stehen sollten. Es sei den Kennern der mittelalterlichen Mathematikhandschriften überlassen, ihre Schlüsse daraus zu ziehen.

Ich kehre zu der oben wiedergegebenen Stelle aus der Algebra zurück, um den zweiten Teil des Zitats zu erläutern. Der Anfang ist weder nach dem lateinischen „omne quod potest \emph{dici} ex numero“ noch nach dem Englischen von \textsc{Rosen} „which may be \emph{expressed} from one to ten“ ohne weiteres verständlich. Der Sinn des Ganzen ist, daß man, um alle Zahlen bis ins Unendliche auszudrücken, nicht mehr als zwölf \emph{Grundwörter} nötig hat, die Zahlwörter von 1–10, das Zahlwort 100 und das Zahlwort 1000; eine Beobachtung, die häufig in arabischen Rechenbüchern wiederkehrt, in besonderer Breite aber wieder von den Iḫwān aṣ-ṣafā erörtert wird, deren Ausführungen ich nach der Ausgabe von Bombay\Note{Die Ausgabe von \textsc{Dieterici} hat S. 257 einen stark gekürzten Text, dessen Varianten man dort vergleichen mag. Auch unser Text ist nicht frei von Fehlern und Unklarheiten; sie sind von mir sinngemäß beseitigt.} (Bd. I, S. 24) wiedergebe:

\ArPar{واعلم يا اخى بان العدد الصحيح رتب اربع مراتب احاد وعشرات ومئات والوف فالاحاد من واحد الى تسعة والعشرات من عشرة الى تسعين والمئات من مائة الى تسع مائة والالوف من الف الى تسعة الف ويشتملها كلها اثنتا عشر لفظة بسيطة وذلك من واحد الى عشرة عشرة الفاظ ولفظة مائة ولفظة الف فصار الجميع اثنتا عشرة لفظة بسيطة واما سائر الالفاظ فمشتقة منها او مركبة او مكررة فالمكررة ]\LR{lies} فالمشتقة[ كالعشرين من العشر والثلثين من الثلثة والاربعين من الاربعة وامثال ذلك واما المركبة ]كالماءتين[ وثلثمائة واربعمائة وخمسمائة فانها مركبة من لفظة المائة مع سائر الاحاد وكذلك ]الفان[ وثلثة الف واربعة الف فانها مركبة من لفظة الالف مع سائر الالفاظ من الاحاد \Pg{76}والعشرات والماءت كما يقال خمسة الاف وسبعة الاف وعشرون الفا ومائة الف وسائر ذلك وهذه صورتها ۞}
„Und wisse, o Bruder, daß die ganze Zahl abgestuft wird in vier Stufen (Rangordnungen, \emph{marātib}) nach Einern, Zehnern, Hundertern und Tausendern; die Einer (reichen) von 1 bis 9 und die Zehner von 10 bis 90 und die Hunderter von 100 bis 900 und die Tausender von 1000 bis 9000; sie alle umfassen \emph{zwölf einfache Wörter}, nämlich von 1 bis 10 zehn Wörter und das Wort Hundert und das Wort Tausend, so daß es im ganzen zwölf einfache Wörter sind. Was aber die übrigen Wörter betrifft, so sind sie etymologisch abgeleitet (\emph{muštaḳḳah}) aus ihnen oder zusammengesetzt (\emph{murakkabah}) oder wiederholt (\emph{mukarrarah}). Die \emph{etymologisch abgeleiteten} sind wie \emph{ʿišrūna} (20) von \emph{ʿašrun} (10) und \emph{ṯalāṯūna} (30) von \emph{ṯalāṯatun} (3) und \emph{arbaʿūna} (40) von \emph{arbaʿatun} (4) und dergleichen; was die \emph{zusammengesetzten} anlangt, wie [200\Note{Die Zahlwörter 200 und 2000 sind im Arabischen als Duale etymologisch abgeleitet, stehen also zu Unrecht hier.} und] 300 und 400 und 500, so sind sie zusammengesetzt aus dem Wort Hundert mit den übrigen Einheiten, und ebenso [2000\NoteAgain{74} und] 3000 und 4000, denn sie sind zusammengesetzt aus dem Wort Tausend mit den übrigen Wörtern von den Einern und Zehnern und Hundertern, wie man sagt 5000 und 7000 und 20 000 und 100 000 usw.; und dies ist ihre Darstellung:“

Auf diese Worte folgt die bereits oben \GoX{rk-de-44}{S. 44} mitgeteilte Tabelle. Wir vermissen im Text und in der Tabelle Beispiele für die „wiederholten“ Zahlen und hätten den Text etwa wie folgt zu ergänzen: „Und was die \emph{wiederholten} Zahlen anlangt, wie drei tausendtausend und fünf tausendtausendtausend und dergleichen, so sind sie wiederholt aus dem Wort tausend mit den übrigen Wörtern von den Einern und Zehnern und Hundertern“.

Was hier in breiter Ausführlichkeit entwickelt wird, sagt Muḥammad b. Mūsā in unnachahmlicher Kürze, ja er geht mathematisch noch einen Schritt weiter, indem er sagt, daß das Zahlwort 1000 bei jedem „Gliede“ \emph{bis ins Unendliche} (bis zum äußersten Bereich der Zahl) \emph{wiederholt} wird. Dies ist der Sinn der von \textsc{Rosen} mit den Worten: „then the thousand \emph{can be thus repeated at any complex number}“ schief wiedergegebenen Stelle.\Note{Der entsprechende lateinische Text bei \textsc{Libri} (a. a. O., \GoX{ge-la-254}{S. 254}) ist nicht, wie \textsc{Eneström} (Bibl. Math., 3. Folge, Bd. 8, 1907/08, S. 151⁴) meint, verstümmelt, \Pg{77}sondern buchstäblich richtig, wenn man nur vor \emph{reiteratur} einen Punkt setzt, so daß zu lesen wäre: „... post hoc similiter. Reiteratur mille apud unumquemque articulum usque ad id quod comprehendi potest de numeris ultime“.}

\Pg{77}Wir haben oben gesehen, daß die Iḫwān aṣ-ṣafā vier Rangordnungen der ganzen Zahlen unterscheiden. Sie führen das Thema S. 26 noch weiter aus, indem sie bemerken, daß dies keine naturnotwendige (\emph{ḍarūrijj}), im Wesen der Zahl begründete Sache sei, wie die Unterscheidung von geraden und ungeraden, ganzen und gebrochenen Zahlen, sondern lediglich eine durch den Gebrauch festgesetzte (\emph{waḍʿijj}), indem die Philosophen diese Auswahl\Note{Die Worte \emph{biʾiḫtijārin minhum} bedeuten nicht „willkürlich einführten“, wie \textsc{Dieterici}, Propädeutik der Araber, S. 4 übersetzt.} getroffen haben. Der Grund liege darin, daß der Schöpfer die meisten grundlegenden Dinge der Natur zu je vieren geschaffen habe, wie die vier Grundeigenschaften des Heißen und Kalten, Feuchten und Trockenen, die vier Elemente Feuer, Luft, Wasser, Erde, die vier Körpersäfte, die vier Jahreszeiten, die vier Weltgegenden, die vier astronomischen Kardinalpunkte und die vier Stufen der geschaffenen Wesen, Steine, Pflanzen, Tiere, Menschen.\Note{Eine ähnliche Stelle aus dem Kommentar des Alkalaṣādī zum \emph{Talḫīṣ} des Ibn Albannā hat \textsc{Woepcke} im Journ. As., 6. Sér., Bd. 1, 1863, S. 58 mitgeteilt. Dort werden den Pythagoreern aber nur \emph{sechs} Rangstufen zugeschrieben.} \emph{Mehr als vier Rangstufen unterscheiden nur die „Pythagoreer“}, und zwar sind es gemäß der Tabelle S. 28 die folgenden von $10^4$ bis $10^{15}$:

\RkTab{\renewcommand{\arraystretch}{1.2}\begin{tabular}{@{}l@{\enspace}c@{\quad}r@{\enspace}l@{\quad}c@{\enspace}l@{}}$10^{4}$ & = & \AR{دبوات} & \emph{dabawāt} & = & Zehntausender\\ $10^{5}$ & = & \AR{نوعات} & \emph{nauʿāt} & = & Hunderttausender\\ $10^{6}$ & = & \AR{غايات} & \emph{ġājāt} & = & Tausendtausender\\ $10^{7}$ & = & \AR{سورات} & \emph{sūrāt} & = & Zehntausendtausender\\ $10^{8}$ & = & \AR{حلبات} & \emph{ḥalabāt} & = & Hunderttausendtausender\\ $10^{9}$ & = & \AR{البطات} & \emph{albaṭāt} & = & Tausendtausendtausender\\ $10^{10}$ & = & \AR{هنيات} & \emph{hanijāt} & = & Zehntausend t. t.\\ $10^{11}$ & = & \AR{دعورات} & \emph{daʿwarāt} & = & Hunderttausend t. t.\\ $10^{12}$ & = & \AR{وهوات} & \emph{wahuwāt} & = & Tausendtausend t. t.\\ $10^{13}$ & = & \AR{مجوات} & \emph{maǵawāt} & = & Zehntausend t. t. t.\\ $10^{14}$ & = & \AR{ومور)ات\LR{?}(} & \emph{wamūr(āt)} & = & Hunderttausend t. t. t.\\ $10^{15}$ & = & \AR{مارو)ات\LR{?}(} & \emph{māruw(āt)} & = & Tausendtausend t. t. t.\end{tabular}}
Dies ist die Stelle, die bei \textsc{Cantor} (I³, S. 739) in der Form erwähnt wird: „aber die Pythagoräer, die Männer der Zahlen, kannten 16 Stufen derselben $1000\cdot1000\cdot1000\cdot1000\cdot1000$“, und die er so versteht, daß, während im Arabischen die selbständigen Zahlwörter \Pg{78}sich nicht auf andere Rangeinheiten als auf 1, 10, 100, 1000 erstrecken, die Pythagoreer solche Namen bis $10^{15}$ besaßen. Wenn diese Auffassung richtig und die Aussage wahrheitsgetreu sei, so sei der Zusammenhang zwischen Indern und Neupythagoreern in Dingen, die auf das Zahlensystem Bezug haben, um einen neuen Beleg reicher, und die Hypothese des Eindringens indischer Zahlzeichen in jene griechische Schule werde immer wahrscheinlicher.

Die Auffassung der Stelle ist richtig; für ihre unsinnige Form ist nicht \textsc{Cantor}, sondern \textsc{Dieterici} verantwortlich zu machen, der weder seinen eigenen arabischen Text vollständig übersetzt, noch diesen selbst, wie es scheint, vollständig aus der Handschrift mitgeteilt hat.\Note{\textsc{Fr. Dieterici}, Die Abhandlungen der Ichwân es-safâ in Auswahl, S. 279 unten. Die Seitenzählung springt hier von 258 auf 279 ff. — Während der Bombayer Text vor der Tabelle nur sagt „und dies (ist) ihr Bild“, bietet die Ausgabe von \textsc{Dieterici} „und dies (ist) ihr Bild \emph{und ihre Wörter und Rangstufen}“, wie es die Tabelle im Bombayer Text zeigt; sie bringt aber nur die arabischen Zahlwörter von den Einern bis $1000\cdot1000\cdot1000\cdot1000\cdot1000$. Es läßt sich ohne Einsicht in die von \textsc{Dieterici} benützten Handschriften nicht entscheiden, wer die Tabelle unterdrückt hat, wohl aber muß mit der größten Schärfe gesagt werden, daß die üblen Urteile über den Inhalt der Schriften der Iḫwān aṣ-ṣafā, die sich auf \textsc{Dietericis} Übersetzerarbeit gründen, oft genug auf diesen selbst zurückfallen.} Ob die Aussage aber wahrheitsgetreu ist, fordert eine besondere Untersuchung. Die Form der Wörter, die die Bombayer Ausgabe mitteilt, ist meist dem Arabischen angepaßt; ihre Umschreibung mit lateinischen Buchstaben ist unverbindlich, soweit die kurzen Vokale in Frage kommen; die beiden letzten Wörter scheinen verstümmelt, möglich sind aber Verderbnisse jeder Art bei jedem Wort, und solange nicht zahlreiche Handschriften zum Vergleich herangezogen sind, läßt sich über die wahrscheinliche oder gar ursprüngliche Form dieser Ausdrücke gar nichts sagen. Sachlich stimmt die Mitteilung mit der bekannten Tatsache, daß die Inder besondere Wörter für die höheren Potenzen von Zehn besitzen; irgendeine sichere Übereinstimmung mit in der mir zugänglichen Literatur angegebenen Namen zu finden, ist mir jedoch nicht gelungen und war von vornherein unwahrscheinlich.\Note{Man könnte allenfalls \AR{دبوات} in \AR{عيوات} \emph{ʿajuwāt} ändern und = \emph{ayuta} setzen, ebenso \AR{نوعات} = \emph{nijuta}, \AR{غايات} = \emph{prayuta}; \emph{maǵawāt} mag an \emph{madhya} erinnern. Stoff zu weiteren Vergleichungen nach indischen Autoren und nach Alberūnī findet sich bei \textsc{Woepcke}, Journ. As., 6. Sér., Bd. 1, 1863, S. 251–285.} Am allerwenigsten darf man glauben, daß sich hinter dem Namen „Pythagoreer“ irgend welche greifbaren Nachrichten verbergen. \emph{Man legt solchen} \Pg{79}\emph{pseudowissenschaftlichen Angaben immer noch viel zu viel Gewicht bei}; das einzige, was sich mit einiger Wahrscheinlichkeit festhalten läßt, ist dies, daß die Iḫwān aṣ-ṣafā auf irgendeinem Wege Kenntnis von indischen Zahlbezeichnungen für die höheren Potenzen von 10 erhalten haben. Daß sie diese den „Männern der Zahl“ (\AR{اصحاب العدد} — der Ausdruck fehlt in der Bombayer Ausgabe) zuschrieben, und daß diese ihnen mit den Pythagoreern zusammenfielen, ist weiter nicht verwunderlich und beweist nichts für alte Beziehungen.

Der Ausdruck \AR{عقد} \emph{ʿaḳd} „Glied“ oder Gliedzahl am Schlusse der oben zitierten Stelle kehrt auch in dem «Kapitel von der Multiplikation» wieder. Muḥammad b. Mūsā spricht hier (\textsc{Rosen}, \GoA{15}{S. 15}) von „Gliedzahlen mit oder ohne Einer“, um daran die Multiplikation zweier Binome zu erläutern:

\ArPar{فاذا كانت عقود ومعها احاد او مستثنا منها احاد فلا بد من ضربها اربع مرّات العقود فى العقود والعقود فى الاحاد والاحاد فى العقود والاحاد فى الاحاد ۞ فاذا كانت الاحاد التى مع العقود زائدة \LR{\ensuremath{\ast}} جميعها فالضرب الرابع زائد ايضا ۞ واذا كان احدهما زائد والاخر ناقصا فالضرب الرابع ناقص ۞}
„Und wenn Gliedzahlen vorhanden sind und mit ihnen (d. h. zu ihnen addiert) Einheiten oder ausgenommen von ihnen (d. h. subtrahiert) Einheiten, so ist unvermeidlich ihr viermaliges Multiplizieren: die Gliedzahlen mit den Gliedzahlen und die Gliedzahlen mit den Einern und die Einer mit den Gliedzahlen und die Einer mit den Einern. Und wenn die Einheiten, die mit den Gliedzahlen (verbunden) sind, additiv ∗ \emph{oder subtraktiv} sind insgesamt, so ist die vierte Multiplikation ebenfalls additiv. Wenn aber eine von beiden (Einheiten) additiv und die andere subtraktiv ist, so ist die vierte Multiplikation subtraktiv.“

An der mit ∗ bezeichneten Stelle fehlen, wie man leicht sieht, die Worte \AR{او ناقصة}. Den vollständigen Text hat hier nur die lateinische Übersetzung (\textsc{Libri}, \GoX{ge-la-265}{S. 265}): ... quod si omnes \emph{unitates} que sunt cum \emph{articulo} fuerint addite \emph{aut diminute} omnes, tunc quarta multiplicatio erit addita. \textsc{Rosen} aber fügt statt dieser einfachen Worte am Schluß den Satz hinzu: „if they are both negative, then the fourth multiplication is likewise positive“, ohne den Leser auf seinen Eingriff aufmerksam zu machen.

\Pg{80}Die von Muḥammad b. Mūsā gegebenen Beispiele bewegen sich alle um die Zahlen $10\pm1$, $10\pm2$, so daß man \emph{aus ihnen allein} schließen könnte, daß das Wort \emph{ʿaḳd} die engere Bedeutung „Zehner“ hat (vgl. \textsc{de Sacy}, Gramm. arabe I, § 741). Man könnte also von Alḫwārazmī wiederholen, was (\textsc{Cantor} I³, S. 909) mit nicht soviel Recht vom „Algorithmiker“ sagt: „ihm hieß ... \emph{articulus} Zehner genau mit der gleichen Unbefangenheit wie \emph{septem} sieben, \emph{viginti} zwanzig ... er fühlte sich weder verpflichtet noch berechtigt, neue Wörter einzuführen, wo es nur um \emph{alte Begriffe} sich handelte ...“ Dagegen kann \textsc{Rosens} ‘\emph{greater} number’ oder ‘\emph{complex} number’ nicht durch die Bemerkung \GoX{ro-en-187}{S. 187} begründet werden: „from this passage, and another on page 10 [lies 15], it \emph{would appear}, that our author uses the word \AR{عقد}, plur. \AR{عقود}, knot or tie, as a general expression for \emph{all} numerals of a higher order than that of the units“. Denn nur in der ersten Stelle, wo es heißt: „jede Gliedzahl bis in den äußersten Bereich der Zahl“, liegt zweifellos die erweiterte Bedeutung von \emph{ʿaḳd} vor.

Die frei umschreibende Übersetzung von \textsc{Rosen} versagt an beiden Stellen, wenn man sie zu textkritischen Untersuchungen benützen will: niemand kann ahnen, daß, was er \emph{greater number} und \emph{complex number} nennt, arabisch \AR{عقد} d. i. nach \textsc{Rosen} „Knoten“ oder „Band“ heißt. Die \emph{wortgetreue} lateinische Übersetzung läßt uns darüber nicht im Zweifel; wer \emph{articuli} (oder wie Robert von Chester \emph{nodi}) schrieb, hatte das arabische Wort \AR{عقود} vor sich, wer \emph{unitates} schrieb, übersetzte das Wort \AR{احاد}.

Es handelt sich keineswegs um Trugschlüsse, wie \textsc{Cantor} sagt, wenn man lateinische \emph{Übersetzungen} zur Wiederherstellung des Urtextes benützt, sondern um ein methodisch durchaus einwandfreies, in der gesamten Philologie befolgtes Verfahren, sofern es nur mit der jederzeit nötigen Kritik angewandt wird. Die Ausführungen, die er S. 802\Note{Im Anschluß an die Bemerkung, daß Johannes von Sevilla die Wörter \emph{digitus} und \emph{articulus} gebraucht, heißt es: „Jene Übersetzer des XII. Jahrhunderts, die anderen so gut wie Johannes von Sevilla, benutzten eben die Wörter, welche in ihrer Zeit die weiteste Verbreitung hatten, sofern sie mit dem Sinne des Arabischen, hier z. B. mit \emph{Einern} und \emph{Zehnern}, sich deckten. Sie wollten ja nicht historische Untersuchungen anstellen und darum den \emph{Wortlaut} des Gegebenen so genau wie möglich festhalten. Sie beabsichtigten vielmehr, den verbreitungswerten \emph{Inhalt} zur Kenntnis ihrer des Arabischen nicht mächtigen Landsleute zu bringen und mußten darum danach streben, \emph{bereits bekannter} leicht verstandener Ausdrücke sich zu bedienen. \emph{Nur wo etwas dem Begriffe} \Pg{81}\emph{nach ganz Neues vorkam, wurde mit mehr oder weniger Geschick dem Wortlaute nach übersetzt.}“} und anderwärts über die Übersetzer des \Pg{81}XII. Jahrhunderts zum besten gibt, sind ebenso anfechtbar wie die Bemerkung S. 705, daß die arabischen Abschreiber ein besonderes Geschick an den Tag gelegt hätten, Namen unkenntlich zu machen. Die lateinischen Abschreiber haben ihnen in diesem Punkt sicher nichts vorzuwerfen.\Note{Vgl. hierzu auch \textsc{H. Suter}, Bibl. Math., 3. Folge, Bd. 3, 1903, S. 408.} Ein Widerspruch gegen die jeder sachlichen Begründung entbehrende Herabsetzung und schiefe Charakterisierung der Leistungen eines Robert von Chester, eines Athelhard von Bath, eines Gerhard von Cremona, eines Plato von Tivoli usw. scheint mir aber um so notwendiger, als sich gerade solche unkontrollierbaren Gesamturteile mit Vorliebe durch alle möglichen literarischen Kanäle in die Welt verbreiten und gläubig hingenommen werden.

\textsc{Cantor} spricht von „Gelenkzahl im antiken Sinne“ und von „alten Begriffen“, die das Lateinische den Abacisten an die Hand gegeben habe. Nachdem er aber infolge von \textsc{Heibergs} scharfer Kritik\Note{Im Philologus, Bd. 43, 1884, S. 507–19; vgl. \textsc{Cantor} I³, S. 588.} in der dritten Auflage seiner Geschichte der Mathematik die Stelle der „gefälschten Geometrie des Boethius“ aufgegeben hat, findet sich die älteste im Sinne des arabischen \emph{ʿaḳd} deutbare Anwendung des Ausdrucks \emph{articulus} erst bei Alcuin (gest. 804) in dem Satze: „Item progressionem numerorum \emph{articulis}, quasi quibusdam \emph{unitatibus}, ad infinita crescere per quasdam finitas formas videmus“ (\textsc{Cantor} I³, S. 840²). Weder das klassische Griechisch noch das antike Latein wissen etwas von der technischen Bedeutung des Wortes; die einzige Stelle, die \textsc{Bannier} im Thesaurus Linguae Latinae (Bd. II, 1900–1906, Sp. 696, 5) dafür anzuführen weiß, ist die aus dem — „gefälschten Boethius“. Sollen wir nun annehmen, daß Alcuin den Ausdruck selbst erfunden hat, oder ist es denkbar, daß schon zu seiner Zeit von Spanien her Funken arabischer Wissenschaft nach dem Frankenreich flogen?

Die von \textsc{Eneström} (Bibl. Math., 3. Folge, Bd. 9, 1908/9, S. 350) gewünschte nähere Untersuchung über das Auftreten der Bezeichnung \emph{articulus} kann zu keinem Ergebnis führen, solange nicht die Geschichte des Ausdrucks auf \emph{arabischem} Gebiet festgestellt ist. Könnte man hier eine natürliche Entwicklung nachweisen, die alle in den Schriften der Abacisten und Algorithmiker auftretenden Bezeichnungen umfaßt, so wäre auch die Hauptfrage nach der Herkunft \Pg{82}der lateinischen Terminologie erledigt. Bekanntlich hat \textsc{N. Bubnow} 1914 in seinem Werke „Arithmetische Selbständigkeit der europäischen Kultur“ auf Grund seiner Forschungen über Gerbert und dessen Vorgänger die These verfochten, daß sich das Rechenwesen in Europa unabhängig von den Arabern entwickelt habe. Eine Auseinandersetzung mit seinen einseitig auf lateinische Texte gestützten Untersuchungen auf Grund arabischer Quellen wird notwendig sein, bevor ein endgültiges Urteil gefällt werden kann.

\ChHead{H9}{IX. Die Namen der arabischen Ziffern}{IX. Die Namen der arabischen Ziffern}{IX. Namen der Ziffern}
In einer seiner Anfragen\Note{Bibl. Math., 3. Folge, Bd. 8, 1907/08, S. 416.} macht \textsc{Eneström} darauf aufmerksam, daß in der \emph{Pratica d'arithmetica} von \textsc{Ghaligai} (Ausgabe von 1548) die Übersetzung einer arabischen Algebra erwähnt werde, in welcher „die 7 Terme Geber, Elmechel, Elchal, Elchelif, Elfazial, Buram und Eltermen“ vorkämen. Nach einer Mitteilung von \textsc{Suter} enthalte die Algebra des Alkhwarizmi jedenfalls nicht die Terme Elchelif, Buram und Eltermen; es sei daher wünschenswert, die jetzt bekannten arabischen Traktate über Algebra daraufhin zu untersuchen, ob sie die 7 Terme enthielten.

\textsc{Eneström} sagt leider nicht, wie \textsc{Suter} die übrigen 4 Terme auflöst. Man sieht aber leicht, daß außer dem selbstverständlichen \emph{geber} noch \emph{elmechel} = \emph{almuḳābalah} ist und daß \emph{elfazial} aus \emph{alfaṣl} (der Unterschied), \emph{elchal} durch Verlesen aus \emph{almāl} (das Vermögen) entstanden sein kann. Ich würde vielleicht noch wagen, \emph{eltermen} mit \emph{alitmām} (die Vervollständigung) zusammenzustellen, in \emph{elchelif} könnte \emph{alḥaḏf} (die Wegnahme) verborgen sein, aber \emph{buram} ist hoffnungslos verderbt und trotzt jedem Versuch der Wiederherstellung, solange nicht die Übersetzung selbst vorliegt und der Zusammenhang Rückschlüsse auf das arabische Wort ermöglicht. Das Ganze ist ein lehrreiches Beispiel für das, was man an Verstümmelungen zu erwarten hat, wenn arabische Wörter in lateinische Schrift umgesetzt und unverstanden weiter und weiter überliefert wurden.

Wesentlich einfacher liegt die Aufgabe der Wiederherstellung des arabischen Ausdrucks, wenn die verstümmelten Wörter in lateinischen Texten erscheinen. Wenn uns z. B. in einer Beschreibung des Astrolabs, die Gerbert zugeschrieben wird,\Note{\textsc{N. Bubnow}, Gerberti postea Silvestri II papae Opera Mathematica. Berlin 1899, S. 119. Dem Wunsche des Herausgebers, daß Arabisten die verstümmelten \Pg{83}arabischen Wörter des Liber de Astrolabio in Ordnung bringen möchten, hoffe ich bald vollständig entsprechen zu können.} das Wort Hototalzagad \Pg{83}mit den Varianten hotetalgazat, hottottaltagath, hotaltagab, hotetalsagat, noto taltagad begegnet, so würden wir ohne den lateinischen Text schwerlich imstande sein, den zugrundeliegenden arabischen Ausdruck zu finden. Lesen wir aber danach: id est breves lineae horarum, so ergibt sich ohne weiteres die Auflösung \AR{خطوط الساعات} \emph{ḫuṭūṭ alsāʿāt} = \emph{Stundenlinien}.

Wenn uns an der gleichen Stelle die Wortgruppen Ethehiaser (ethehiafer) und Elewiul (elevil, elaul), Aldimataser (aldimatafer, alhimata) und Athenia, Alhamsira (alhansira) und Atheliza (atheziza), Ethezzea und Arrabea, Ethemina (ethemima) und Alchamiza, Escebeha und Escendeliza (esscedezza) begegnen, so wären wir wieder ratlos ohne die Bemerkung, daß diese Wörter die arabischen \emph{Namen der Stunden} auf dem Stundenkreis bedeuten.

Die den Wörtern beigesetzten römischen Ziffern leiten auf die einfache Lösung hin, daß die Namen die Feminina der arabischen \emph{Ordinalzahlen} sein müssen; wer würde aber ohne diesen Leitgedanken in Escendeliza das Wort \emph{alsādisah} (\emph{essādisa}, westarabisch \emph{essēdisa}), in Alhamsira das Wort \emph{alʿāširah}, in Aldimatafer oder Alhimata das Wort \emph{alḥādijat ʿašra(ta)}, in Ethehiafer das Wort \emph{alṯānijat ʿašra(ta)} vermuten? Man erkennt nun die Verschreibung \emph{h} statt \emph{n} und \emph{f} statt langem \emph{s} in Ethe\emph{h}ia\emph{f}er, den Ausfall von \emph{ha} oder \emph{he} in Al\emph{(hā)}dimata\emph{f}er und den Wegfall von \emph{ser} in Alhimata, man kann sich auch die erweiterte Form Escend-\emph{eliza} aus dem vorangehenden Ath-eliza erklären, und die Verwechslung von \emph{m} und \emph{n} in Ethemi\emph{m}a begreifen, aber wodurch die Einschiebung des \emph{m} in Alha\emph{m}sira und Aldi\emph{m}atafer zustande kam, wird schwerlich jemand sagen können.

Ich glaubte diese Beispiele vorausschicken zu sollen, wenn ich mich einer erneuten Untersuchung der rätselhaften Namen \emph{igin}, \emph{andras}, \emph{ormis}, \emph{arbas}, \emph{quimas}, \emph{calcis}, \emph{zenis}, \emph{temenias}, \emph{celentis} für die Ziffern zuwende, die uns von Radulph von Laon (gest. 1131) und auch in etwas älteren Quellen überliefert sind und in der Geschichte des Rechnens eine zweifelhafte Berühmtheit erlangt haben. Anlaß zur Wiederaufnahme des Verfahrens gibt nicht so sehr die Bemerkung \textsc{Cantors} (I² S. 842, I³ S. 896), daß er das Rätsel als immer noch nicht mit Gewißheit aufgelöst betrachte und gern bereit sei, eine zuverlässigere Deutung jener Wörter freudig zu begrüßen, \Pg{84}welche auch die Frage nach der Zeit der Entstehung endgültig beantworten würde, oder die von \textsc{Cantor} übersehene Behandlung des Gegenstands durch \textsc{E. Clive Bayley}\Note{Vgl. Journ. Roy. As. Soc., New Series, Bd. 15, 1883, S. 61 ff.} und die jüngste Erörterung der Frage durch \textsc{N. Bubnow},\Note{\textsc{N. Bubnow}, Arithmetische Selbständigkeit der europäischen Kultur, Berlin 1914, S. 63 ff. Auf den übrigen Inhalt dieses wichtigen Buches hoffe ich in anderem Zusammenhang eingehen zu können.} als die Überzeugung, daß alle Versuche als \emph{methodisch verfehlt} zu betrachten sind, die die Lösung des Rätsels außerhalb der geschichtlich allein möglichen Verbindung des Arabischen und Lateinischen suchen.

Wir lächeln über \textsc{Helmreich} (1595), der in der Vorrede zu seinem Rechenbuch den großen Geometer Algebras in Ägypten zur Zeit des Alexandri Magni, der da war ein Präzeptor oder Vorfahrer Euklidis, des Fürsten zu Megarien, die Algebra erfinden läßt;\Note{\textsc{Nesselmann}, Algebra der Griechen, S. 46.} aber sollen wir annehmen, daß ein Radulph von Laon am Anfang des 12. Jahrhunderts mehr von Chaldäern und Assyrern wußte und „chaldäische“ Namen für die Zahlzeichen einschließlich der Null mitteilen konnte, die bei den Chaldäern in dieser Weise gar nicht existierten? Es ist doch geradezu eine Ungeheuerlichkeit, auf Grund dieser im 12. Jahrh. auftauchenden Notiz mit \textsc{E. Clive Bayley} anzunehmen, „that some reminiscence, at least, of the \emph{names} of the Chaldaean units may have survived also, though in a more or less corrupted form, to Neo-Pythagorian times“, dann auf Grund einer angeblichen Abstammung(!) des Arabischen und Hebräischen vom Altassyrischen mit Hilfe von „Härtung“ und „Euphonie“ aus ‘eštin’ \emph{igin} und aus ‘tisu’ \emph{celentis} herzustellen, und wenn dies alles noch nicht zur Erklärung der von Radulph gegebenen Wörter ausreicht, das „neupythagoreische“ \emph{andras} und \emph{ormis} aus tamulischem \emph{iraṇḍu} und \emph{muṇru} abzuleiten!\Note{\textsc{E. Clive Bayley} a. a. O., S. 61–64: The resemblance is here so close(!) that it is hardly to be doubted that the Neo-Pythagoreans did adopt these terms from a Southern Indian source.}

Auch über die phantastischen Versuche, \emph{igin} = \Gr{ἡ γυνή}, \emph{andras} = \Gr{ἀνδρ}(\Gr{ός}?), \emph{ormis} = \Gr{ὁρμή} zu setzen und \emph{caltis} mit \Gr{καλότης}, \emph{celentis} mit \Gr{ἀθήλυντος} oder \Gr{σελήνη} in Zusammenhang zu bringen,\Note{\textsc{Woepcke}, Journ. As., 6. Sér., Bd. 1, 1863, S. 50 nach \textsc{Vincent} und \textsc{Bienaymé}; vgl. \textsc{Cantor} I³, S. 895; \textsc{Bubnow} a. a. O., S. 66.} kann ich wohl hinweggehen. Soll bei der ganzen Untersuchung überhaupt etwas herauskommen, so dürfen wir nicht, wie es bisher \Pg{85}meist geschah, die Überlieferung als unantastbar und einwandfrei betrachten; wir dürfen auch an den überlieferten Ausdrücken nicht herum korrigieren, bis sie sich irgendeiner Theorie fügen; vielmehr können wir die Frage nur so stellen: Wenn die genannten Wörter die Namen der Ziffern sein sollen, wie konnte es kommen, daß einige dieser Namen mit denen der arabischen Zahlwörter stimmen, \emph{andere aber nicht die geringste Ähnlichkeit mit den arabischen Zahlwörtern aufweisen, denen sie angeblich entsprechen sollen}?

Zunächst haben wir die Annahme zu prüfen, daß die Wörter tatsächlich die \emph{arabischen} Namen für die Ziffern darstellen. Wir können uns gegen Radulphs Chaldäer auf zwei annähernd gleichaltrige Zeugnisse berufen, die die Namen ausdrücklich als arabisch bezeichnen. Das eine wird von \textsc{Smith-Karpinski} in The Hindu-Arabic-Numerals S. 118 erwähnt; ein gewisser Turchill schreibt um 1200: „has autem figuras ... a pytagoricis habemus, \emph{nomina uero ab arabibus}“. Das andere ist von \textsc{Eneström} nach einer Handschrift des 11./12. Jahrhunderts mitgeteilt\Note{Bibl. Math., 3. Folge, 8. Bd., 1907/8, S. 78.} und lautet: „Versus \emph{de nominibus caracterum arabicorum} ad abacum pertinentium“. Aber solche Bestätigungen sind überflüssig geworden, nachdem die von \textsc{A. Björnbo} unternommene, durch \textsc{H. Suter} vollendete Ausgabe der astronomischen Tafeln des Muḥammad b. Mūsā\Note{\textsc{H. Suter}, Die astronomischen Tafeln des Muḥammad ibn Mūsā al-Khwārizmī in der Bearbeitung des Maslama ibn Aḥmed al-Madjrīṭī und der latein. Übersetzung des Athelhard von Bath auf Grund der Vorarbeiten von \textsc{A. Björnbo} und \textsc{R. Besthorn} herausgegeben und kommentiert. D. Kgl. Danske Vidensk. Selsks. Skrifter, 7. Raekke, Hist. og Filos. Afd. III, 1. Kopenhagen 1914.} den direkten Beweis erbracht hat, daß in den lateinischen Übersetzungen jener Zeit mit den Chaldäern nicht die alten Babylonier, sondern die Araber gemeint sind. Zum erstenmal werden die Chaldäer bei Athelhard im 7. Kapitel \emph{De alwacat id est medio planetarum} etc. erwähnt, wo es (a. a. O. \GoX{zi-la-9}{S. 9}) heißt: Item nota, quod secundum \emph{Caldeos} IIII milia passus cameli miliare faciunt, atque XXXIII miliaria et tertia, id est \emph{thuld}, in terra gradus, in coelo dimidius, unde totus terrae circulus XXIIII milia miliaria continet etc. Diese Meile, von der $66\tfrac{2}{3}$ auf einen Grad gehen sollen, ist nach \textsc{Suter} (\GoX{zi-de-43}{S. 43}) die von den arabischen Geographen und Astronomen in ihren Angaben gewöhnlich gebrauchte Meile zu 4000 Ellen, und \emph{thuld} natürlich das arabische Wort für Drittel (s. o. \GoX{rk-de-54}{S. 54}). Noch \Pg{86}klarer tritt der Sachverhalt im 10. Kapitel \emph{De inventione loci Saturni, Jovis et Martis} hervor, wo der Bearbeiter (\GoX{zi-la-11}{S. 11}) den Zusatz macht: ... quodque inde surget, a \emph{Caldeis} \emph{elhacil}, a nobis obtentum vel centrum ultimum potest dici. Es handelt sich um das Wort \AR{الحاصل} \emph{alḥāṣil}, das Ergebnis, wir sehen also, daß diese Chaldäer arabisch sprechen; zum Überfluß hat die Handschrift O auch für a \emph{Caldeis} das Wort \emph{arabice} eingesetzt.

Auch aus dem vorhin beigezogenen, von \textsc{Bubnow} herausgegebenen Liber de astrolabio in den Opera Gerberti läßt sich der Gebrauch des Wortes Chaldäer für Araber belegen. Wir finden S. 127 als Übergang zu Kap. IV \emph{Ad inveniendum Nadair solis} die Worte: Nam \emph{Chaldaica} astutia seu calculando seu scribendo ita progreditur; am Schluß des Kap. XVII \emph{De vocabulis Latinis et Arabibus stellarum et formationibus earundem} S. 138 steht die Bemerkung: Sunt praeter has duae Ganamalgurab, Alcasal vel Alhimech\Note{Ganamalgurab ist offenbar \AR{جناح الغراب} \emph{ǵanāḥ alġurāb} Flügel des Raben; zu Alcasal bieten die Handschriften noch Alhazal, Albazal; zu Alhimech: Alcumech, Alchimelech. Beide Worte ergeben in richtiger Folge zusammengestellt \AR{السماك العزل} \emph{alsimāk alʿazal}, der unbewaffnete Simāk, d. i. die Spica.} in Centauro, quibus \emph{Chaldaei} satis ad discernendas horas utuntur; in dem Bruchstück einer andern arabischen Schrift über das Astrolab (Appendix V) erwähnt der Bearbeiter S. 372 \emph{Chaldaicas} gentilogias, qui omnem humanam vitam astrologicis attribuunt ratiocinationibus.

Daß auch \emph{siriace} für \emph{arabice} steht, erhellt aus einer Note bei \textsc{Bubnow}, Opera Gerberti S. 125, wo die latina sollertia die arabischen Namen der 28 Mondstationen in unglaublicher Weise übersetzt hat.\Note{„Haec de XII signorum mansionibus \emph{siriace} temulenta(!) nomina sic transtulit latina sollertia: Alnait (supra lin.: cornu) Albotaim (s. l.: venter). Aldoraia (cervix). Aldabran (cor). Almiscen (cauda)“ etc. Es ist Alnait = \AR{الناطح} \emph{alnāṭiḥ}, der Stoßende; Albotaim = \AR{البطين} \emph{albuṭain}; Aldoraia = \AR{الثريا} \emph{alṯurajjā} die Plejaden; Aldabran = \AR{الدبران} \emph{aldebarān}, der Folgende; Almiscen wahrscheinlich = \AR{الميسان} \emph{almaisān}, der stolz Einherschreitende, ein Stern der 6. Mondstation.} Um so verwunderlicher ist es, daß \textsc{Bubnow} S. 72 seines Werkes über die arithmetische Selbständigkeit der europäischen Kultur über die Ziffern schreibt: „Kein Abacist des X.–XI. Jahrhunderts deutet irgendwo an, daß diese Zeichen etwas Neues \emph{oder gar Arabisches} wären. Radulf lebte zu einer Zeit, wo der arabische Einfluß immer stärker wurde, und dennoch ergeht er sich in Vermutungen über ihre Herkunft aus Assyrien, \emph{ganz wie wir, und nennt sie chaldäisch}“.

\Pg{87}Mit dem Nachweis, daß die Chaldäer der mittelalterlichen Übersetzer \emph{die zeitgenössischen Araber} sind, ist wilder Spekulation ein für allemal der Boden entzogen. Die Namen \emph{müssen} aus dem Arabischen erklärt werden, und wir haben uns nur den Hergang ihrer Aufnahme und Verstümmelung in lateinischen Handschriften zurechtzulegen.

Es ist leicht zu sehen, daß nicht nur für die Lateiner, sondern auch für die Araber in der Anfangszeit die Notwendigkeit bestand, den Zahlwert der 9 oder 10 Zeichen durch beigeschriebene Worte auszudrücken. Wir werden also überall da, wo die indische Rechenkunst gelehrt wurde, Zusammenstellungen erwarten dürfen, wie sie z. B. in der wiederholt erwähnten Tabelle der Iḫwān aṣ-ṣafā auftreten und hier in Originalschrift wiederholt werden:

\RkTab{\setlength{\tabcolsep}{5.5pt}\renewcommand{\arraystretch}{1.35}\begin{tabular}{@{}cccccccccc@{}}\AR{ى} & \AR{ط} & \AR{ح} & \AR{ز} & \AR{و} & \AR{ه} & \AR{د} & \AR{ج} & \AR{ب} & \AR{ا}\\ \AR{عشرة} & \AR{تسعة} & \AR{ثمانية} & \AR{سبعة} & \AR{ستة} & \AR{خمسة} & \AR{اربعة} & \AR{ثلثة} & \AR{اثنان} & \AR{واحد}\\ \AR{١٠} & \AR{٩} & \AR{٨} & \AR{٧} & \AR{٦} & \AR{٥} & \AR{۴} & \AR{٣} & \AR{٢} & \AR{١}\end{tabular}}
Einer ähnlichen Zusammenstellung\Note{Es sei noch an das Beispiel oben \GoX{rk-de-44}{S. 44} erinnert. Man könnte auch an mündliche Mitteilung denken, dann wären die gehörten Worte neben die Zeichen geschrieben worden. Das würde das Endergebnis der Untersuchung nicht wesentlich beeinträchtigen. Wie sich die arabischen Zahlwörter dem Ohr eines Reisenden am Ausgang des 15. Jahrhunderts darstellten, sei aus einer Liste von Wörtern, die \textsc{B. von Breydenbach}, Kämmerer des Hohen Stifts zu Mainz, am Ende seiner Reisebeschreibung gibt, nach dem Druck von Augsburg 1488, zugleich mit den Lautwerten des heutigen Vulgärarabisch (syrisch nach \textsc{Hartmann} und ägyptisch nach \textsc{Probst}) mitgeteilt:\par\vskip 3pt{\setlength{\tabcolsep}{5pt}\noindent\hbox to\linewidth{\hfil \begin{tabular}{@{}cccccccc@{}}Wohejt & Etneyn & Telate & Arba & Campß & Sithy & Sada & Themani\\ ains & zwai & drey & vier & fünff & sechs & siben & acht\\ \emph{wāḥid} & \emph{tnain} & \emph{tlǟti} & \emph{arbaʿ} & \emph{chamsi} & \emph{sitti} & \emph{sabʿa} & \emph{tmǟni}\\ \emph{wâḥed} & \emph{etnên} & \emph{telât(e)} & \emph{árbaʿ} & \emph{ḫámas} & \emph{sitt(e)} & \emph{sabʿa} & \emph{taman(je)}\end{tabular}\hfil}\par\vskip 4pt\noindent\hbox to\linewidth{\hfil \begin{tabular}{@{}ccccccc@{}}Tyßza & Eyschara & Woheyttasch & Tementasch & Telatasch & .... & Acharin\\ neün & zehe & ailff & zwelf & XIII & .... & XX\\ \emph{tisʿa} & \emph{ʿašra} & \emph{ḥdaʿš} & \emph{ṭnaʿš} & \emph{tlaṯtaʿš} & .... & \emph{ʿišrîn}\\ \emph{tísʿa} & \emph{ʿ\'{\"a}šara} & \emph{ḥadāšär} & \emph{etnāšär} & \emph{telatâsär} & .... & \emph{ʿäšrîn.}\end{tabular}\hfil}\par}\vskip 3pt\NPar Sada ist verhört oder verdruckt aus Saba, Tementasch aus Tenentasch, Acharin aus Ascharin. Die Zehner stimmen mehr zu den syrisch-palästinensischen Formen, die Einer zu den ägyptischen (2, 3, 8). \textsc{Breydenbach} hatte auf seiner Reise Gelegenheit, beide Dialekte zu hören.} müssen unsere Wörter entstammen, und wir haben nun, indem wir von den unanfechtbaren \Pg{88}Entsprechungen ausgehen, zu untersuchen, ob \emph{eine gewisse Gesetzmäßigkeit in der Umschreibung der Wörter wahrzunehmen ist}. Wenn ich die arabischen Wörter in der heute üblichen Umschrift unter die mittelalterlichen Wörter setze, so scheint sich zunächst wenig Aussicht auf Erfolg zu eröffnen:

\RkTab{\setlength{\tabcolsep}{11pt}\renewcommand{\arraystretch}{1.1}\begin{tabular}{@{}ccccc@{}}igin & andras & ormis & arbas & quimas\\ \emph{wāḥid} & \emph{iṯnān} & \emph{ṯalāṯat} & \emph{arbaʿat} & \emph{ḫamsat}\\[5pt] calcis & zenis & temenias & celentis & sipos\\ \emph{sittat} & \emph{sabʿat} & \emph{ṯamānijat} & \emph{tisʿat} & \emph{ṣifr.}\end{tabular}}
Es ist aber \emph{erstens} zu beachten, daß die kurzen Vokale bedeutungslos sind und von dem, der die Umschrift erstmals herstellte, schon nach Gutdünken gesetzt werden konnten, \emph{zweitens}, daß für die Umschrift der arabischen Konsonanten keinerlei Norm bestand, also gleiche Konsonanten mit verschiedenen, verschiedene Konsonanten mit gleichen lateinischen Buchstaben geschrieben werden konnten, wenn nur das Lautbild ungefähr stimmte, und \emph{drittens}, daß nur das vokallose Buchstabengerippe der Wörter, und selbst dieses mit der Möglichkeit von falschen oder mangelhaft gesetzten diakritischen Punkten und Verwechslung ähnlicher Zeichen in das Vergleichungsverfahren eingestellt werden darf. Kommt noch dazu, daß bei der weiteren Übertragung der lateinischen Urschrift unzählige Fehler und Varianten entstehen konnten und entstanden sind, so scheint jeder Willkür Tür und Tor geöffnet zu sein. Dennoch ist jedem Arabisten bekannt und muß jedem Mathematiker, der sich an derartige Rätselfragen macht, bekannt sein, daß hier kein Wort zuviel gesagt ist und mit all diesen Möglichkeiten gerechnet werden muß, wenn man bei dem Versuch einer Lösung des Rätsels zum Ziel kommen will.

Hiernach hätten wir unter Zuziehung der bekannt gewordenen Varianten\Note{Nach \textsc{Smith-Karpinski}, The Hindu-Arabic Numerals, S. 118 und der Tafel bei \textsc{Friedlein}, Boetius, gegenüber S. 396. Die Liste der Lesarten bedarf dringend der Nachprüfung an den Originalhandschriften.} und mit Hervorhebung einiger Gesetzmäßigkeiten folgende Reihe von Entsprechungen:

\ListItem{(1) \emph{igin, ingnin} — \AR{واحد}, \AR{احں} oder \AR{اثنين}?}
\ListItem{(2) \emph{andras} — \AR{اربعة}?}
\ListItem{(3) \emph{ormis, hormis, armis} — \AR{ارمعة}?}
\ListItem{(4) \emph{arbas} — \AR{اربعة}}
\ListItem{\Pg{89}(5) \emph{quimas, quinas} — \AR{خمس}, \AR{خمسة}}
\ListItem{(6) \emph{calcis, caletis, calctis, caltis} — \AR{ثلثة}}
\ListItem{(7) \emph{zenis, zencis} — \AR{سبعة} oder \AR{ستة}}
\ListItem{(8) \emph{temenias, temeinas, zemenias} — \AR{ثمانية}}
\ListItem{(9) \emph{celentis, scelentis, zcelentis} — \AR{ثلثة}, \AR{ثلنتة}?}
Man sieht bei einer Vergleichung mit unserer modernen Umschrift sofort, daß das Wort \emph{wāḥid} fehlt, daß in beiden Reihen nur \emph{ein} Wort vorkommt, das auf \emph{n} endigt: \emph{igin} — \emph{iṯnān} (oder \emph{iṯnēn}), und daß die Endung \emph{-at} überall durch \emph{as} oder \emph{is}, also \emph{t} durch \emph{s} wiedergegeben ist.

Aus den Formen unter (8) \emph{temenias, zemenias} = \emph{ṯamānijat} geht hervor, daß der dem englischen \emph{th} entsprechende Laut \emph{ṯ} durch \emph{t} und \emph{z} wiedergegeben wird. Die Form (5) \emph{quimas} (\emph{quinas}) ist wohl (mit spanisch-französischem \emph{qu}) als \emph{kimas} zu lesen und entspricht dem \emph{ḫams(at)} unserer Liste. Die Formen unter (6) und (9) liegen alle innerhalb der Variationsbreite von \emph{ṯalāṯat}: am nächsten kommt ihm (mit \emph{c} = \emph{z}) \emph{caletis}, daran schließen sich einerseits \emph{calctis}, \emph{calcis} und \emph{caltis}, anderseits \emph{celentis} und \emph{zcelentis}. Zur Sippe von \emph{arbas} (4) scheint auch die Reihe \emph{ormis}, \emph{hormis}, \emph{armis}, ja vielleicht selbst \emph{andras} zu gehören. Die erste Gleichung könnte aus dem Arabischen durch Verlesen entstanden sein (\AR{اربعة} = \AR{ارٮعة} oder \AR{ارمعة}), die Form \emph{andras} würde ein \emph{amras} als Zwischenglied vermuten lassen. Wir kommen so zu der Auffassung, \emph{daß die überlieferte Reihe nicht mehr vollständig ist}, sondern nur die Zahlwörter 2, 3, 4, 5, 7, 8 wiedergibt, und \emph{daß sie Doppelungen enthält, durch die sie in Verwirrung gekommen ist}, so daß sie das Wort für 3 an falscher Stelle bei 6 und 9, das Wort für 4 bei 3 und 4, für 2 bei 1 darbietet. Das Wort für 7 ergibt sich graphisch unmittelbar aus \AR{سنعة} für \AR{سبعة} (\emph{zenis} für \emph{zebis}), \emph{zencis} ist nach \emph{calcis} verschrieben. Es kann aber ebensogut \AR{سنة} für \AR{ستة} 6 zugrund liegen. Das Wort \emph{igin} könnte auch aus \AR{احن} (für \AR{احد} \emph{igid}, eigentlich \emph{aḥad}) entstanden sein, das für \AR{واحد} stünde, doch wäre dann der Ausfall der 2 zu erklären.

Das Wort für die \emph{Null} lautet in den Handschriften \emph{sipos}. Man hat längst darauf hingewiesen, daß dies aus \emph{ṣifr} verdorben sei. Die graphische Möglichkeit liegt auf der Hand; es braucht nur \AR{صفز} oder \AR{صعز} statt \AR{صفر}, also Verdoppelung oder Verschiebung des diakritischen Punktes in der Handschrift angenommen zu werden, um das Schluß-\emph{s} zu erklären. Ob es nicht trotz alledem von \Gr{ψῆφος} \Pg{90}abgeleitet werden muß und erst später durch \emph{cifra} = \AR{صفر} ersetzt wurde, ist eine Frage, die hier nicht im Vorbeigehen erledigt werden kann.

Auf alle Fälle scheint es angemessener, Umstellungen und Verwechslungen der unverstandenen Wörter zuzulassen oder Dubletten anzunehmen, wenn sich der Lautbestand ohne Schwierigkeit einfügt, als durch Gewaltmittel Wörter, die sich nun einmal nicht mit den ihnen zugeschriebenen Zahlwerten zur Deckung bringen lassen, solang umzuformen, bis sie nicht mehr wiederzuerkennen sind. Wie leicht solche Verwechslungen und falschen Eintragungen zustande kommen, lehrt ein Blick auf die von \textsc{Friedlein} der Boetiusausgabe beigegebene \emph{Faksimiletafel}. Nur die Codd. \emph{e}, \emph{n} und \emph{n₂} zeigen die 9 Wörter richtig über den 9 Kolumnen, nur bei \emph{n₂} sind sie in \emph{einer} Zeile geschrieben; bei \emph{e} sind sie von \emph{arbas} bis \emph{sipos} in 2, bei \emph{n} sämtlich in 2 oder 3 Stücke zerlegt und untereinander gesetzt, bei \emph{n₃} ist \emph{igin}(?) über 2 Kolumnen weggeschrieben, während zugleich \emph{sipo} über \emph{scele(n)tis}\Note{Nach einer Vorlage, die sipos über celentis hatte.} in der Neunerkolumne steht. \emph{Die älteste Handschrift} \emph{n₁} (cod. Vatican. 3123, saec. X, \textsc{Friedlein} S. 372) \emph{scheint überhaupt noch Niemand näherer Betrachtung wert gehalten zu haben}, und doch zeigt sie am besten, wie die Verwirrung entstanden sein kann. Hier sind die Wörter wie in arabischen Handschriften \emph{vertikal} gestellt. Das Wort \emph{an-dras} steht über 2 und 3, \emph{ormis} über 4, \emph{arbas} über 5, \emph{quimas} über 6, \emph{calcis}(?) über 7, \emph{zenis}(?) über 8, \emph{zeme-nias} über 9 und 0, \emph{sce-len-tis} über drei leeren Fächern; das Wort \emph{sipos} fehlt, während das Zeichen für die Null am richtigen Platze steht. Welche kühnen Hypothesen könnte und würde man aufstellen, wenn nur diese eine Handschrift bekannt wäre! Und wie mag die Vorlage beschaffen gewesen sein, aus der sie hervorging?

Man mag sich zu der ganzen Sache stellen, wie man will, es ist und bleibt schwer zu begreifen, daß in einer Zeit, in der doch wahrlich Gelegenheit vorhanden war, sich über die richtigen Formen der arabischen Zahlwörter zu verlässigen, dieser Rattenkönig von Verwechslungen und Unformen weitergegeben werden konnte. Man kann sich bei so allgemeinen Dingen wie \emph{Zahlwörtern} nicht wie bei medizinischen oder astronomischen Begriffen auf sachliche Schwierigkeiten berufen. Es bleibt fast nur die Annahme, daß eine an sich schlechte handschriftliche Überlieferung schon frühe an \Pg{91}einen Ort verschleppt wurde, wo keine Spur von arabischen Kenntnissen vorhanden war, wo man also die Worte nicht als arabische Zahlwörter erkannte, sondern für die fremden Namen der \emph{Zahlzeichen} hielt. Von jenem Urtext aus muß sich dann das literarische Kuriosum weiter verbreitet haben; ein literarisches Kuriosum ohne alle sachliche Bedeutung bleibt diese ganze Einführung \emph{arabischer} Namen für Zahlzeichen, die ebensogut lateinisch benannt werden konnten und benannt wurden.\Note{So in dem von \textsc{V. Mortet} in seinem Aufsatz „Le plus ancien traité français d'algorisme“ (Bibl. Math., 3. Folge, Bd. 9, 1908/9, S. 55) mitgeteilten \emph{Carmen de algorismo}, wo es heißt:\NPar VERSE Haec algorismus ars praesens dicitur, in qua / Talibus Indorum fruimur bis quinque figuris: / 0 . 9 . 8 . 7 . 6 . 5 . 4 . 3 . 2 . 1. / Primaque significat unum; duo vero secunda; / Tertia significat tria; sic procede sinistra, / Donec ad extremum venias, quae \emph{cifra} vocatur, / Quae nil significat: dat significare sequenti.}

Es wäre auch an die Analogie der Übertragung der semitischen \emph{Buchstabennamen} zu den Griechen zu erinnern. Wie dort die fremden Zeichen mit ihren unverstandenen Namen übertragen wurden, so werden in der Übergangszeit die arabischen Zahlwörter als „Namen“ für die Ziffern gebraucht worden sein.

Von dem Verfasser der bekannten Merkverse (\textsc{Cantor} I³, S. 893) kann man sagen, daß er weder arabisch verstand noch von der arabischen Herkunft der Worte etwas wußte; er hätte sie doch sonst unmöglich unbesehen beibehalten können. Gleichwohl glaube ich selbst in diesen Versen, wo sie nicht reines Wortgeklingel sind, Anklänge an arabische Zusammenstellungen über die „Eigenschaften der Zahlen“ nachweisen zu können, möchte sie also nicht wie \textsc{Cantor} nur als Gedächtnisverse zur Einprägung der fremdartigen Wörter betrachten. Man findet z. B. bei den Iḫwān aṣ-ṣafā (ed. Bombay I, 29–31) einen solchen Abschnitt \AR{فى خواص العدد}, über die Eigenschaften der Zahl; darin heißt die 1 \emph{Wurzel} (\AR{اصل} \emph{aṣl}) und Ursprung der Zahlen, die 2 ist die erste \emph{eigentliche} Zahl, die 3 die erste \emph{unpaarige} Zahl, die 4 die erste \emph{Quadratzahl} (\AR{عدد مجذور} \emph{ʿadad maǵḏūr}), die 5 die erste \emph{Kreiszahl} (wegen $5\cdot 5=25$, $5\cdot 25=125$), die 6 die erste \emph{vollständige} Zahl (\AR{عدد تام} \emph{ʿadad tāmm}), die 7 die erste \emph{vollkommene} Zahl (\AR{عدد كامل} \emph{ʿadad kāmil}), die 8 die erste \emph{Würfel}- oder Körperzahl, die 9 das \Pg{92}erste Quadrat einer \emph{unpaarigen} Zahl usw. Stellen wir dieser Aufzählung die Verse gegenüber:

\VerseBlock{Ordine \emph{primigeno} sibi nomen possidet Igin.\VL Andras ecce locum previndicat ipse secundum.\VL Ormis post \emph{numerus non compositus} sibi \emph{primus}.\VL Denique \emph{bis binos} succedens indicat Arbas.\VL Significat quinos \emph{ficto de nomine} Quimas.\VL Sexta tenet calcis \emph{perfecto} munere gaudens.\VL Zenis enim \emph{digne} septeno \emph{fulget honore}.\VL Octo \emph{beatificos} Temenias exprimit unus\VL \emph{Terque} notat \emph{trinum} Celentis nomine rithmum —,}
\noindent so erkennt man aus den kursiv gedruckten Worten sofort die vorhandenen Parallelen. Unverständlich sind mir nur die seligmachenden Acht und das \emph{ficto de nomine} bei Fünf; doch könnte dies noch ein Anklang an die arabische Einteilung der Zahlwortformen sein (\AR{من الاسم الموضوع}? s. o. \GoX{rk-de-77}{S. 77}), jenes an die 8 Seligpreisungen erinnern (s. Nachtrag \GoX{rk-de-114}{S. 114}). Vielleicht lassen sich näherliegende lateinische Vorbilder auffinden; daß alle diese Dinge auf den Gedankenkreis der Theologumena Arithmeticae zurückgehen, ist selbstverständlich.

Ich bin mit dieser Untersuchung zu Ende. Ob das nüchterne Ergebnis allgemein befriedigen wird, weiß ich nicht; daß es methodisch auf festen Füßen steht, wird kaum zu bestreiten sein. Hätte man philologisch-kritische Grundsätze stets vor Augen gehabt, so wäre das ganze Aufgebot von Gelehrtheit und Scharfsinn zur Aufdeckung alter chaldäischer oder pythagoreischer Weisheit überflüssig gewesen. Der Zweck dieser Untersuchung wäre erreicht, wenn dadurch wenigstens weiteren Phantastereien für künftig ein Ziel gesetzt würde.

\ChHead{H10}{X. Das Kapitel von den Geschäften}{X. Das Kapitel von den Gesch\80\344ften}{X. Geschäfte}
Die Aufgaben zweiten Grades, die Muḥammad b. Mūsā im ersten Abschnitt seiner Algebra behandelt, sind rein formaler Natur und tragen nichts zu dem Zwecke bei, dem nach dem Vorwort (vgl. oben \GoX{rk-de-5}{S. 5}) das Werk dienen soll. Auf die eigentlichen Geschäftsaufgaben, auf das Geschäftsrechnen, kommt der Verfasser erst in dem \AR{باب المعاملات} \emph{bāb almuʿāmalāt}, dem Kapitel von den Geschäften, zu sprechen. Es hat ob seines dürftigen mathematischen Inhalts bisher kaum Beachtung gefunden und wird bei \textsc{Cantor} I³, \Pg{93}S. 726 mit den Worten gekennzeichnet: „Indisch ist auch wohl die nur uneigentlich der Algebra zugeteilte \emph{Regeldetri}, welche in der Fortsetzung von Alchwarizmîs Werke auftritt und ähnlich bei griechischen Schriftstellern uns nicht bekannt ist“. Die geschichtliche Bedeutung des Abschnitts wird sofort eine wesentlich andere, wenn man diesem Satze die bestimmtere Form gibt: „Durchaus indisch ist \emph{nach Inhalt und Form} das Kapitel von den Geschäften“, und wenn man sich vergegenwärtigt, daß hier die Möglichkeit vorliegt, Muḥammad b. Mūsās Arbeitsweise und persönliches Verdienst um die Popularisierung des indischen Rechnens an einem einwandfreien Beispiel zu prüfen.

Griechische Herkunft des Kapitels ist ausgeschlossen: die ganze mathematische Überlieferung weiß nichts von Aufgaben nach einer Regeldetri trotz hoher Ausbildung der Lehre von den Proportionen.\Note{Vgl. auch \textsc{Tropfke}, Gesch. d. Elementarmath. I, Leipzig 1902, S. 97.} Erst spät, um die Mitte des 14. Jahrhunderts, tauchen bei Nikolaus Rhabdas von Smyrna Aufgaben über „politische Arithmetik“, d. i. bürgerliches Rechnen auf, die mittels Regeldetri gelöst sind.\Note{\textsc{P. Tannery}, Notice sur les deux lettres arithmétiques de Nicolas Rhabdas, Notices et extraits des Manuscr. de la Bibl. nat. XXXII¹, Paris 1886, S. 121 ff.; \textsc{Cantor}, I³, S. 514.} Noch später — in das 15. Jahrhundert — sind die von \textsc{J. L. Heiberg}\Note{\textsc{J. L. Heiberg}, Byzantinische Analekten, in Abhandl. z. Gesch. d. Math., 9. Heft, 1899, S. 167.} veröffentlichten byzantinischen Texte zu setzen, in denen wir den Ausspruch finden: \Gr{ἡ δὲ τῶν τριῶν μέθοδος ὁ τῆς λογιστικῆς μάντις ἐστί}, \Gr{καθώς φησιν ὁ παλαιὸς λόγος}. Wie alt dieses „Wort“ auch sein mag, es ist sicherlich eher arabischen oder italienischen als griechischen Ursprungs. Auch das von \textsc{Hultsch}\Note{\textsc{Pauly-Wissowa}, Realenzyklopädie, Bd. V, Sp. 1054; vgl. auch \textsc{P. Tannery}, a. a. O., S. 123.} beigebrachte Scholion zu Platons Charmides 165 E, in dem „schließlich“ als Zweck der \emph{Logistik} angegeben wird, daß sie den Bedürfnissen des Alltagslebens diene, um brauchbare Verträge über Mein und Dein, über Soll und Haben, über Erbschaftsteilungen usw. abzuschließen, schlägt der im Charmides selbst gegebenen rein theoretischen Definition \Gr{οἷον ἡ λογιστική ἐστίν που τοῦ ἀρτίου καὶ τοῦ περιττοῦ πλήθους ὅπως ἔχει πρὸς αὑτὰ καὶ πρὸς ἄλληλα} (ed. \textsc{Schanz}, VI², S. 17) ins Gesicht, und beweist nichts für Anwendung der Regeldetri.

Im Gegensatz zu dem Versagen griechischer Überlieferung hinsichtlich der Regeldetri können wir bei den \emph{Indern} eine nicht abbrechende, \Pg{94}nach Form und Bezeichnungsweise feste Überlieferungskette von Āryabhatta im 5. bis zu Bhāskara im 12. Jahrhundert verfolgen. Unter den äußerst knapp gehaltenen Regeln, die \textsc{Rodet} in seinen Leçons de calcul d'Âryabhata\Note{Journ. asiat., 7. Série, Bd. 13, 1879, S. 402.} übersetzt hat, findet sich die folgende:

\Quot{XXVI. Dans la «règle de trois», le «résultat» (ou «fruit» \emph{phalam}) multiplié par la «demande» et divisé par le «type» donne le «résultat de la demande».}
Die Sanskritworte umschreibt und übersetzt \textsc{Rodet} mit \emph{trairâçikam} = règle de trois; \emph{phalam} = fruit, résultat, revenu; \emph{icchâ} = demande, quantité pour laquelle on demande, \emph{pramâna} = type, quantité type;\Note{\textsc{Rodet}, L'algèbre d'Al-Khârizmi, Journ. as., 7. Série, Bd. 11, S. 47.} dazu kommt \emph{icchâpala} = résultat de la demande.\Note{Dies nach \textsc{Colebrooke}, Algebra with Arithmetic and Mensuration, S. 33.}

Ganz denselben Ausdrücken begegnen wir bei Brahmagupta in der ersten Hälfte des 7. Jahrhunderts; der Wortlaut der Regel ist nach \textsc{Colebrooke} a. a. O., S. 283:

\Quot{10. In the \emph{rule of three}, argument, fruit and requisition [Zusatz des Übersetzers „are names of the terms“]: the first and last terms must be similar. \emph{Requisition}, multiplied by the \emph{fruit}, and divided by the \emph{argument}, is the \emph{produce}.}
Ein Kommentator fügt hinzu, daß der mittlere Term anders (dissimilar) benannt ist und daß die Regel sich auf ganze Zahlen bezieht; wenn Brüche vorkommen, sollen sie alle auf denselben Nenner gebracht werden. Als Beispiel wird von ihm gegeben: Jemand gibt weg 108 Kühe in 3 Tagen; wieviel Kühe bringt er fort in einem Jahr und einem Monat?

\DispC{Feststellung: Tage 3. Kühe 108. Tage 390.\\[4pt] Antwort: Kühe 14 040.}
Hieran schließt sich S. 284 die Regel für umgekehrtes Verhältnis und für mehr als 3 gegebene Größen:

\Quot{11. In the \emph{inverse rule of three terms}, the product of argument and fruit, being divided by the demand, is the answer.\par\noindent 11–12. In the case of [three or] more uneven terms, up to eleven, transition of the fruit takes place on both sides.}
\Pg{95}Der Kommentator bemerkt, daß der Fall mit 3 Termen auszuschließen sei, weil er schon in der Hauptregel behandelt ist, und daß die Regel die Fälle mit 5, 7, 9, 11 Termen ins Auge fasse; auch gibt er weitere Beispiele.

Aus der Mitte des 9. Jahrhunderts ist ein mathematisches Werk von Mahāvīra erhalten, das im fünften Kapitel von der einfachen und zusammengesetzten, direkten und inversen Regeldetri handelt und Anwendungen auf Zinsrechnung, Handel und Messungen (mensuration) enthält.\Note{\textsc{D. E. Smith}, Bibl. Math., 3. Folge, Bd. 9, 1908/09, S. 108.}

Die ausgiebigste Behandlung der Regel finden wir bei Bhāskara und seinen Kommentatoren; ich teile auch hier den Text nach der Übersetzung von \textsc{Colebrooke} (a. a. O., S. 33) mit:

\Quot{70. \emph{Rule of three terms.} The first and last terms, which are the \emph{argument} and \emph{requisition}, must be of like denomination; the \emph{fruit}, which is of a different species, stands between them: and that, being multiplied by the demand (d. i. \emph{requisition}) and divided by the first term, gives the \emph{fruit of the demand}. In the \emph{inverse} method, the operation is reversed.}
In den Beispielen werden die gegebenen Zahlen einfach nebeneinander gesetzt; die beiden ersten lauten in deutscher Übersetzung:

\Quot{71. Wenn man $2\tfrac{1}{2}$ \emph{palas} Safran für $\tfrac{3}{7}$ \emph{nishca} erhält: sage sofort, trefflichster Kaufmann, wieviel Safran man für 9 \emph{nishcas} erhält?\par\noindent Feststellung: $\tfrac{3}{7}\cdot\tfrac{5}{2}\cdot\tfrac{9}{1}$. Antwort: 52 \emph{palas} und 2 \emph{carshas}.}
\Quot{72. Wenn man 104 \emph{nishcas} für 63 \emph{palas} besten Kampfers erhält, so überlege und sage mir, mein Freund, was man für $12\tfrac{1}{4}$ \emph{palas} bekommt?\par\noindent Feststellung: $63\cdot104\cdot\tfrac{49}{4}$. Antwort: 20 \emph{nishcas}, 3 \emph{drammas}, 8 \emph{pańas}, 3 \emph{cácinís}, 11 Kaurischalen und $\tfrac{1}{9}$ Teil.}
Die Regeln über die umgekehrte und zusammengesetzte Regeldetri lauten nach \textsc{Colebrooke}:

\Quot{74. \emph{Rule of three inverse}: If the fruit diminish as the requisition increases, or augment as that decreases, they, who are skilled in accounts, consider the rule of three terms to be inverted.}
\Quot{\Pg{96}79. \emph{Rule of compound proportion.} In the method of five, seven, nine or more terms, transpose the fruit and divisors; and the product of multiplication of the larger set of terms, being divided by the product of the less set of terms, the quotient is the produce.}
Es erübrigt sich, auf die manchmal schon recht verwickelten Beispiele bei dem drei Jahrhunderte nach Muḥammad b. Mūsā schreibenden Bhāskara einzugehen. Die Regeln selbst werden zwar etwas ausführlicher, bleiben aber wie immer bei den Indern reine Rechenrezepte. Die Fachausdrücke bedürfen besonders deshalb einer näheren Erläuterung, \emph{weil nach ihnen die arabischen gebildet worden sind}.

Die Ausdrucksweise wird sich für das Deutsche ändern, je nachdem wir eine Zins- oder eine Warenrechnung zugrunde legen. Bei einer Zinsrechnung heißt es z. B.: „Was trägt ein Kapital von 3500 Mk., wenn 100 Mk. 4 Mk. Zins tragen?“ Hier ist die Zahl 100 = \emph{prâmana}, \emph{le type}, \emph{the argument}, also die \emph{Norm}, das \emph{Grundkapital}; die Zahl 4 = \emph{phalam}, \emph{le résultat}, \emph{le revenu}, \emph{the fruit}, also sein \emph{Erträgnis} — wir sagen genau wie vom Baume oder Acker, daß das Kapital Zinsen „trägt“. Die Zahl 3500 ist \emph{icchâ}, \emph{la demande}, \emph{the requisition}, für uns das \emph{Kapital}; die gesuchte Zahl ist also \emph{icchâpala}, \emph{le résultat de la demande}, für uns der \emph{Zins}, das \emph{Erträgnis des Kapitals}. Bei Warenrechnungen werden wir \emph{prâmana} mit \emph{Grundmenge} oder Grundmaß, \emph{phalam} mit \emph{Grundpreis} oder Grundwert, \emph{icchâ} mit Angebot oder \emph{Gesamtmenge}, \emph{icchâpala} mit \emph{Gesamtpreis} oder Gesamtwert übersetzen können, da es sich meist darum handeln wird, aus dem für eine kleinere Menge gegebenen Marktpreis den Betrag für eine größere Menge zu berechnen.

Nach diesen Vorbereitungen können wir uns dem Kapitel von den Geschäften in Muḥammad b. Mūsās Algebra zuwenden. Es ist notwendig, Text und Übersetzung \textsc{Rosens} wiederzugeben, um über die darin enthaltenen Versehen zur Klarheit zu kommen. Der theoretische Teil des Kapitels lautet wie folgt (\textsc{Rosen}, \GoA{48}{S. 48}):

\ArPar{باب المعاملات ۞ اعلم ان معاملات الناس كلها فمن البيع والشرى والصرف والاجارة وغير ذلك على وجهين باربعة اعداد يلفظ بها السائل وهى المسعر والسعر والثمن والمثمن\LR{\EndRtl \Note{Lies \AR{والمثمن والثمن}. Natürlich könnte man auch vorher \AR{السعر والمسعر} umstellen.}} فالعدد الذى هو المسعر مبائن \Pg{97}للعدد الذى هو المثمن\LR{\EndRtl \Note{Lies \AR{الثمن}.}} والعدد الذى هو السعر مبائن للعدد الذى هو الثمن\LR{\EndRtl \Note{Lies \AR{المثمن}.}} وهذه الاربعة الاعداد ثلثة منها ابدا ظاهرة معلومة وواحد منها مجهول وهو الذى فى قول القائل كم وعنه يسأل السائل ۞ والقياس فى ذلك ان تنظر الى الثلثة الاعداد الظاهرة فلا بد ان يكون منها اثنان كل واحد منهما مبائن لصاحبه فتضرب العددين الظاهرين المتبائنين كل واحد منهما فى صاحبه فما بلغ فاقسمه على العدد الاخر الظاهر الذى مبائنه مجهول فما خرج لك فهو العدد المجهول الذى يسأل عنه السائل فهو مبائن للعدد الذى قسمت عليه ۞}
Nach der Übersetzung von \textsc{Rosen} (\GoX{ro-en-68}{S. 68}): „\emph{On mercantile transactions.} You know that all mercantile transactions of people, such as buying and selling, exchange and hire, comprehend always two notions and four numbers, which are stated by the enquirer; namely, \emph{measure} and \emph{price}, and \emph{quantity} and \emph{sum}. The number which expresses the measure, is \emph{inversely proportionate} to the number which expresses the sum, and the number of the price inversely proportionate to that of the quantity. Three of these four numbers are always known, one is unknown, and this is implied when the person inquiring says «how much?» and it is the object of the question. — The computation in such instances is this, that you try the three given numbers; two of them must necessarily be inversely proportionate the one to the other. Then you multiply these two proportionate numbers by each other, and you divide the product by the third given number, the proportionate of which is unknown. The quotient of this division is the unknown number, which the inquirer asked for; and it is inversely proportionate to the divisor.“

Die Worte des Textes, die den ersten vier kursivgedruckten Worten der Übersetzung entsprechen, sind:

\ListItem{1. \AR{المسعر}, \emph{almusaʿʿar} = \emph{the measure}}
\ListItem{2. \AR{السعر}, \emph{alsiʿr} = \emph{the price}}
\ListItem{3. \AR{الثمن}, \emph{alṯáman} = \emph{the quantity}}
\ListItem{4. \AR{المثمن}, \emph{almuṯamman} = \emph{the sum}.}
Auch wer des Arabischen unkundig ist, erkennt aus der Umschreibung, daß im Arabischen Wortpaare vorliegen, die von der \Pg{98}gleichen Wurzel gebildet sind, während \textsc{Rosen} vier verschiedene und dabei recht unbestimmte Ausdrücke zur Übersetzung verwendet. Das ist schon ein methodischer Mißgriff; dazu kommt aber noch, daß die Ausdrücke 3. und 4. im arabischen Text falsch gestellt sind, wenn wir die Übersetzung anerkennen, oder umgekehrt, daß \textsc{Rosens} Übersetzung falsch ist, wenn wir den Text gelten lassen.

Um zum Verständnis der Ausdrücke zu gelangen, müssen wir von \emph{siʿr} und \emph{ṯaman} ausgehen. Wenn wir \emph{alsiʿr} mit „die \emph{Schätzung}“ übersetzen, so ist \emph{almusaʿʿar} „das \emph{Geschätzte}“, die geschätzte Ware;\Note{Der \AR{مسعّر} \emph{musaʿʿir} ist der „inspecteur des poids et mesures“ und \AR{تسعير)ة(} \emph{tasʿīr} oder \emph{tasʿīrah} ist das „règlement pour le prix des denrées“ (\textsc{Dozy} s. v.).} in gleicher Weise ist nach \emph{alṯáman} „der \emph{Wert}“ das Partizipium \emph{almuṯamman} „das \emph{Gewertete}“ gebildet. Wir müssen also \emph{alṯaman} = \emph{the sum}, \emph{almuṯamman} = \emph{the quantity} setzen. Die Worte \emph{musaʿʿar} und \emph{siʿr} geben in freier, dem arabischen Sprachgeist angepaßter Weise das indische \emph{prâmana} (argument) und \emph{phalam} (fruit) wieder, während in \emph{muṯamman} und \emph{ṯaman} die Äquivalente von \emph{icchá} (demand) und \emph{icchápala} (fruit of the demand) vorliegen. Vom mathematischen Standpunkt ist darin, daß die arabische Bezeichnung schon \emph{grammatisch} die Gleichartigkeit der Größen in \emph{musaʿʿar} und \emph{muṯamman} einerseits, \emph{siʿr} und \emph{ṯaman} andererseits zum Ausdruck bringt — wir würden die Worte „Ware“ und „Preis“ über den Ansatz stellen —, ein terminologischer Fortschritt zu erblicken; der Inder muß ausdrücklich bemerken, daß «\emph{argument} and \emph{requisition} must be of \emph{like denomination}; the fruit, which is of a different species, \emph{stands between them}».

Von irgendeiner Anspielung auf die griechische Lehre von den Proportionen ist bei Muḥammad b. Mūsā weder im Kapitel von den Geschäften noch sonstwo das geringste zu lesen. Damit wird auch \textsc{Rosens} kühner Versuch hinfällig, das Wort \AR{مبائن} \emph{mubāʾin} mit \emph{inversely proportionate} zu übersetzen. Wir müssen bei der Grundbedeutung „abgesondert, getrennt“ oder der sich daraus leicht ergebenden Bedeutung „sich gegenüberstehend“ stehenbleiben, also wie es bei dem soeben angeführten indischen Zitat der Fall ist, nur den rein äußerlichen Gesichtspunkt der Anordnung der vier Zahlen im Rechenschema bei der Übersetzung im Auge haben. Das Wort ist weiter nichts als ein Synonym zu dem Partizip \AR{مقابل} \emph{muḳābil} „entgegengesetzt“, das uns an die \AR{مقابلة} \emph{muḳābalah}, oppositio erinnert. Auch der Ausdruck \emph{two notions} am Anfang der Übersetzung \Pg{99}ist irreführend. Muḥammad b. Mūsā spricht nicht von zwei Begriffen, sondern von \AR{وجهين} d. i. zwei „Gesichtspunkten“ und meint damit — wie aus einem der Beispiele klar hervorgeht —, daß entweder nach dem „Wert“ oder nach dem „Gewerteten“ gefragt sein kann.

Legt man bei der Wiedergabe des Arabischen mehr Gewicht auf photographische Treue, als auf elegantes Umschiffen von Klippen und Schwierigkeiten, so wäre der Text etwa wie folgt zu übersetzen: —

\Quot{„Wisse, daß die Geschäfte der Menschen — sie (gehören) alle zu dem Kauf und dem Verkauf und dem Austausch und der Miete und anderem dergleichen nach zwei Gesichtspunkten mit vier Zahlen, welche der Fragende ausspricht, nämlich dem \emph{Geschätzten} und der \emph{Schätzung} und dem \emph{Gewerteten} und dem \emph{Wert}. Die Zahl, die das Geschätzte ist, steht gegenüber der Zahl, die der Wert ist, und die Zahl, die die Schätzung ist, steht gegenüber der Zahl, die das Gewertete ist. Und diese vier Zahlen, \emph{drei} von ihnen sind stets offenkundig, bekannt, und \emph{eine} von ihnen verborgen, und das ist die, welche in der Rede des Redenden\Note{Auch hier ist \AR{فى قول القائل} „in loquela loquentis“ keine \emph{regula sermonis}.} \emph{wieviel} (heißt) und nach welcher der Fragende fragt.\par\noindent Und die Regel in diesem (ist), daß du schaust auf die drei offenkundigen Zahlen, so ist kein Ausweg, als daß zwei von ihnen, eine jede von beiden gegenüberstehend (sind) ihrem Gefährten; so multipliziere die beiden offenkundigen gegenüberstehenden Zahlen, eine jede von ihnen beiden mit ihrem Gefährten, und was sich ergibt, das teile mit der letzten offenkundigen Zahl, deren Gegenüber unbekannt (ist); und was dir herauskommt, das ist die unbekannte Zahl, nach welcher der Fragende fragt, und sie steht gegenüber der Zahl, mit der du geteilt hast.“}
Die Verwechslung von \AR{ثمن} und \AR{مثمّن} findet sich nur im einleitenden Teil; es wird daher genügen, die nun folgenden Aufgaben ohne Wiederholung des arabischen Textes in genauer deutscher Übersetzung mitzuteilen. Es sind die folgenden:

\Quot{\emph{I. Und Beispiele dafür unter einem Gesichtspunkt davon sind:} Wenn gesagt wird ‘Dir 10 um 6, wieviel dir um 4?’ so ist sein Wort 10 die geschätzte Zahl, und sein Wort ‘um 6’ \Pg{100}ist die Schätzung und sein Wort ‘wieviel dir’ ist die unbekannte gewertete Zahl und sein Wort ‘um 4’ ist die Zahl, die der Wert ist. Nun steht die geschätzte Zahl, nämlich 10, gegenüber der Zahl, die der Wert ist, nämlich 4; multipliziere also die 10 in die 4, und beide sind die gegenüberstehenden offenkundigen, dann gibt es 40; teile sie nun durch die letzte offenkundige Zahl, die die Schätzung ist, nämlich 6, so gibt es $6\tfrac{2}{3}$, und das ist die unbekannte Zahl, die in dem Worte „wieviel“ steckt, und das ist das Gewertete, und sein Gegenüber ist die 6, die die Schätzung ist.}
\Quot{\emph{II. Und der zweite Gesichtspunkt} ist das Wort dessen, der sagt ‘10 um 8, um wieviel des Werts 4?’ und manchmal sagt einer ‘vier von ihnen, wieviel ihr Wert?’ Die 10 nun sind die geschätzte Zahl und die steht gegenüber der Zahl, die der unbekannte Wert ist, der in seinem Wort ‘wieviel’, und die 8 ist die Zahl, die die Schätzung ist, und diese steht gegenüber der offenkundigen, die das Gewertete ist, nämlich 4; so multipliziere die beiden gegenüberstehenden offenkundigen Zahlen eine in die andere, nämlich 4 in 8, so gibt es 32, und teile sie in die letzte offenkundige Zahl, die die geschätzte ist, nämlich 10, so gibt es $3\tfrac{1}{5}$, und das ist die Zahl, die der Wert ist, und sie steht gegenüber den 10, durch (über!) die du geteilt hast. Und so (sind) alle Geschäfte der Leute und ihre Regel, so Gott d. E. will.}
\Quot{\emph{III. Und wenn ein Fragender fragt und sagt:} Ein Taglöhner, den ich gemietet im Monat für 10 Dirhem, arbeitet 6 Tage, wieviel ist sein Anteil? so weißt du, daß 6 Tage $\tfrac{1}{5}$ des Monats und daß, was sein Anteil von den Dirhem ist, (sich berechnet) gemäß dem, was er von einem Monat gearbeitet hat. Und die Regel dafür ist, daß sein Wort ‘Monat’ 30 Tage (ausmacht), und das ist das Geschätzte, und sein Wort ‘10 Dirhem’ ist die Schätzung und sein Wort ‘6 Tage’ ist das Gewertete und sein Wort ‘wieviel ist sein Anteil’ ist der Wert. So multipliziere die Schätzung, nämlich 10, in das Gewertete, das ihm gegenübersteht, nämlich 6, das gibt 60, und teile es durch die 30, die die (letzte) offenkundige Zahl sind, so ist das das Geschätzte; das gibt 2 Dirhem, und das ist der Wert. Und das ist, was die Leute untereinander verhandeln vom Austausch und vom Maß und vom Gewicht.}
Es verlohnt sich, noch einen Blick in die lateinische Übersetzung des Kapitels (\textsc{Libri} a. a. O., \GoX{ge-la-286}{S. 286}) zu werfen. Wir finden die kritischen Sätze am Anfang vollkommen einwandfrei mit folgenden Worten wiedergegeben: Scias quod conventiones negationis hominum sunt secundum \emph{duos modos} cum quattuor numeris quibus interrogator loquitur. Qui sunt \emph{pretium et appretiatum secundum positionem}, et \emph{pretium et appretiatum secundum querentem}. Numerus vero qui est appretiatum secundum positionem \emph{opponitur} numero qui est pretium secundum querentem ... Ebenso später: ‘Horum \Pg{101}vero quattuor numerorum tres semper \emph{manifesti et noti}, et unus est \emph{ignotus} ...’ und ‘Impossible est enim quin duo eorum sint quorum unusquisque suo compari est \emph{oppositus}’ ... etc.

Wir sehen die frühere Beobachtung bestätigt, daß diese lateinische Übersetzung besser ist als \textsc{Rosens} Wiedergabe, ja wir können sogar wieder nachweisen, daß sie einen besseren Text wiedergibt, als ihn \textsc{Rosen} zur Verfügung hatte. Nicht nur, daß jene kritisch beanstandeten Stellen hier in ganz richtiger Folge wiedergegeben sind, auch der Text des ersten Beispiels zeigt eine Variante, die den Sinn der Aufgabe klarer wiedergibt. Denn es heißt hier nicht ‘10 um 6, wieviel um 4’, sondern ‘decem \emph{cafficii} (\AR{قفيز} \emph{ḳafīz}, ein bekanntes Hohlmaß) sunt pro sex \emph{dragmis}: quot ergo perveniet tibi pro quattuor \emph{dragmis}?’.

Eine Vergleichung der indischen Regeln und Beispiele mit der Darstellung des Gegenstandes durch Muḥammad b. Mūsā zeigt neben aller Abhängigkeit — diese ist ganz besonders auch in dem Fehlen eines Beweises für das Verfahren zu erblicken — doch genug von persönlicher Eigenart. Der Araber faßt gleich alle vier Zahlen ins Auge und gruppiert sie paarweise, während die Inder die Regel nach den drei bekannten Zahlen benennen und die Stellung der mittleren zwischen zwei gleichbenannten besonders hervorheben; der Araber ahmt die indische Terminologie nicht sklavisch nach, sondern verbessert sie, indem er zwei Grundwörtern zwei abgeleitete gegenüberstellt. Aber er beschränkt sich in seinen drei breit ausgeführten, für den elementarsten Verstand faßbar gemachten Beispielen auf die einfache und direkte Regeldetri und bleibt dadurch wesentlich hinter den Indern zurück.

Unter den Abhandlungen der Iḫwān aṣ-ṣafā ist die sechste vollständig der Behandlung der arithmetischen und geometrischen Verhältnisse gewidmet. Eine gewisse Übersicht ihres Inhalts gewinnt man aus der Übersetzung von \textsc{Dieterici} (a. a. O., S. 154–168); nur darf man sie nicht als Quellenschrift benützen. Der mathematische Inhalt ist wesentlich griechisch; von der Berechnung unbekannter Größen im Handel ist mehrfach die Rede (ed. Bombay I, S. 6, 11; \textsc{Dieterici} S. 159, 167), doch wird nur \AR{ثمن} und \AR{مثمن} unterschieden; der kennzeichnendste Satz lautet (a. a. O. S. 11):

\ArPar{كل سائل اذا سال عن ثمن شىء ما فلا بد له ان يلفظ باربعة مقادير ثلثة منها معلومة وواحدة مجهولة وبين كل قدرين منها نسبتان مستوية ومعكوسة ۞}
\Pg{102}„Jeder, der nach dem Preis irgend einer Sache frägt, muß notwendig vier Größen aussprechen, von denen drei bekannt sind und eine unbekannt ist; und zwischen je zwei Größen bestehen zwei Verhältnisse, ein direktes und ein umgekehrtes.“

Von der formalen Behandlung der Aufgaben, wie sie Muḥammad b. Mūsā nach indischem Vorbild in die arabische Mathematik einführte, sind bei Behā eddīn nur noch wenige Reste geblieben. Er steht in seinem Kapitel \AR{فى استخراج المجهولات بالاربعة المتناسبة} „Über die Elimination der Unbekannten durch die vier proportionalen (Zahlen)“ ganz auf dem Boden der Lehre von den Proportionen. Nur in dem Beispiel, das offenbar der ersten Aufgabe bei Muḥammad b. Mūsā nachgebildet ist, begegnet uns auch noch dessen Terminologie:

\ArPar{لو قيل خمسة ارطال بثلثة دراهم رطلان بكم فخمسة ارطال المسعر\LR{\EndRtl \Note{\textsc{Nesselmann} vokalisiert \AR{المُسعَر} und \AR{المُثمَن}; das erste ist falsch, das zweite mindestens ungewöhnlich. Er gibt die Termini durch das \emph{Geschätzte}, der \emph{Wert}, das \emph{Gekaufte}, der \emph{Preis} wieder.}} والثلثة السعر والرطلان المثمن\LR{\EndRtl \NoteAgain{111}} والمسئول عنه الثمن ونسبة المسعر الى السعر كنسبة المثمن الى الثمن فالمجهول الرابع فاقسم مسطح الوسطين وهو ستة على الاول وهو خمسة ۞}
„Würde gesagt: ‘fünf Pfund um drei Dirhem, zwei Pfund um wieviel?’ so ist 5 Pfund das Geschätzte und 3 die Schätzung und die 2 Pfund das Gewertete, und das Gefragte ist der Wert, und das Verhältnis (\emph{nisbah}) des Geschätzten zur Schätzung ist wie das Verhältnis des Gewerteten zum Wert; die Unbekannte ist die vierte (Zahl), teile also das Produkt (die Fläche) der beiden mittleren (Zahlen), nämlich 6, durch die erste, nämlich 5.“

Es überschreitet die mir gezogenen Grenzen, auch die Abhandlung \Gr{Μέθοδος πολιτικῶν λογαριασμῶν} des Nikolaus Rhabdas nach ihrer Herkunft genauer zu untersuchen. \textsc{P. Tannery} nennt sie (a. a. O. S. 136) „un morceau unique en grec“, ohne sich auf die Ursprungsfrage einzulassen. Die Unterscheidung der drei Fälle (S. 196/7) ist die indische, die Grundlagen der Schrift sind also entweder indisch oder arabisch-persisch (s. o. \GoX{rk-de-40}{S. 40}); wie weit der Verfasser in den Beispielen eine selbständige Leistung bietet, ist zur Zeit nicht zu entscheiden.

\ChHead{H11}{\Pg{103}XI. Aus dem Kapitel über die Messung}{XI. Aus dem Kapitel \80\374ber die Messung}{XI. Messung}
Das Kapitel über die \emph{Messung} hat \textsc{Aristide Marre} zuerst 1846 in den Nouvelles Annales de Mathématiques, Bd. 5, S. 557–570 nach \textsc{Rosens} Übersetzung, dann 1865 in den Annali di Matematica pura ed applicata Bd. 7, S. 269 «littéralement sur le texte arabe lui-même» ins Französische übersetzt. Ich beabsichtige nicht, diese drei Übersetzungen mit dem Original zu vergleichen,\Note{Der erste Satz \AR{اعلم ان معنى واحد فى واحد انما هى مساحة ومعناه ذراع فى ذراع} lautet wörtlich: „Wisse, daß der Sinn von ‘eins in eins’ nur (eine) Messung (ist), und sein Sinn ist ‘eine Elle in eine Elle’“. \textsc{Marre} beanstandet \textsc{Rosens} Übersetzung \emph{one by one is mensuration}, glaubt aber \AR{انما الى مساحة} lesen zu müssen, um ‘un par un \emph{appartient} au Messâhat’ übersetzen zu können. Die Änderung des Textes ist auf alle Fälle verfehlt, denn man kann arabisch nicht \AR{معنى واحد الى مساحة} sagen; wohl aber kann man nach Bedarf auch „betrifft“ als Kopula einfügen.} sondern beschränke mich auf terminologische Bemerkungen, die mir das Original selbst nahe legt. Vorher aber ist eine grundsätzliche Frage zu erledigen.

\textsc{Cantor} hat I³, S. 726 ff. über das Kapitel von den Messungen berichtet und bemerkt, daß es „unzweifelhaft wieder griechischen Quellen“ entstammt. Auch \textsc{Hankel} hat schon (a. a. O., S. 271) die Behauptung aufgestellt, daß in dem Kapitel nichts Indisches zu finden sei als der Wert $\sqrt{10}$ für \Gr{π}. Mit solchen Versicherungen ist aber nichts bewiesen. Es kommt doch vor allem auf die Frage an: Hat sich Muḥammad b. Mūsā bei der Ausarbeitung seiner Algebra griechischer oder indischer Quellen bedient? Müssen wir an schriftliche Darstellungen des Gegenstands denken, so daß also Muḥammad b. Mūsā entweder Sanskrit oder Griechisch zu lesen imstande war, oder ist an eine Vermittlung des Stoffs in lebendigem Gedankenaustausch zwischen ihm und gelehrten Indern oder Griechen am Hofe des Kalifen zu denken? Dürfen wir die nächste Quelle, die der Überlieferung nach doch \emph{indisch} gewesen ist, einfach ausschalten, weil die elementaren Dinge, um die es sich in der Geometrie handelt, selbstverständlich auch griechisch sind?

Den Beweis für die griechische Herkunft des Kapitels sucht \textsc{Cantor} mit Hilfe einer quadratischen Figur zum pythagoreischen Lehrsatz zu führen, die als \emph{einzige} Buchstaben an den Ecken und Schnittpunkten hat, und zwar „solche, die ... ins Griechische übertragen eine richtige Reihenfolge der gewählten Buchstaben geben“. Die Korrektur \AR{ز} für \AR{ر} ist jedenfalls richtig, das Fehlen des \AR{و} zeigt, daß es sich um Übertragung der Buchstaben des griechischen \Pg{104}Alphabets handelt. Aber was beweist das für die übrigen Figuren? Diese müssen, da sie überall Längenbezeichnungen in indischen Ziffern tragen, \emph{nach demselben Grundsatz ebenso unzweifelhaft als indisch gelten}. \emph{Denn das ist, wie ein Blick in} \textsc{Colebrookes} \emph{Werk zeigt, spezifisch indische Methode.} Es ist unverständlich, wie man diese Tatsache, die bis auf das genannte Quadrat für \emph{alle}\Note{Daß \GoA{62}{S. 62} der Kreis mit dem Durchmesser keine Zahl trägt, ist sicher Zufall; es müßte dort 7 und 22 stehen, wie in den entsprechenden Figuren bei Bhāskara (\textsc{Colebrooke} S. 88. 89).} Figuren gilt, als unerheblich bei Seite schieben konnte.

Wenn Muḥammad b. Mūsās Zahlenbeispiele fast durchweg einfacher sind als die der indischen Kommentatoren, so entspricht das unseren Beobachtungen bei dem Kapitel über die Regeldetri und stimmt mit dem Zweck der Popularisierung.\Note{Ganz richtig bemerkt \textsc{Marre} (Annali di Matem. 1865, S. 274, Note ∗∗∗∗) von Muḥammad b. Mūsā: il n'oublie pas qu'il écrit \emph{pour le vulgaire} et non pour des mathématiciens.} Manche Zahlenbeispiele sind identisch oder proportional mit indischen, obwohl kein Grund dagegen vorlag, beliebige andere Zahlen zu wählen; so das Rechteck mit den Seiten 6 und 8 (\textsc{Rosen} \GoX{ro-en-76}{S. 76} = \textsc{Colebrooke} S. 75), der Rhombus mit den Diagonalen 6, 8 bzw. 30, 40 (\textsc{Rosen} \GoX{ro-en-77}{S. 77} = \textsc{Colebrooke} S. 74).

Daß man bei Muḥammad b. Mūsā auch Dinge findet, die aus Heron und andern griechischen Quellen zu stammen scheinen, leugne ich natürlich nicht: aber der Beweis wird schwer zu führen sein, daß diese Teile \emph{nur} direkt aus griechischer Quelle genommen werden konnten. Das wäre erst möglich, wenn wir über die indische Mathematik ebenso genau unterrichtet wären, als wir es über die griechische sind. Beobachtungen, die sich mir aus der Durchsicht des Textes der Messungen ergaben, bestätigen die aus äußeren Anzeichen gewonnene Überzeugung, daß das Kapitel mit seiner Auswahl von Berechnungsaufgaben in stärkerem Maße unter indischem Einfluß stand, als bisher geglaubt wurde. Ich betone aber auch diejenigen Momente, die Anklänge an Herons «Vermessungen» zu bieten scheinen.

Griechisch, nicht indisch, mutet außer dem Titel \emph{bāb almisāḥah} die Einleitung an, in der von der \emph{Maßeinheit} der Fläche gesprochen wird. Der Zweck des Satzes: \AR{وكل سطح مربع متساوى الاضلاع فان احد اضلاعه فى واحد جذره وفى اثنين جذراه صغر ذلك السطح او كثر} \Pg{105}«und jede viereckige Fläche gleich an Seiten (erg.: und Winkeln), siehe, eine ihrer \emph{Seiten} in eins ist ihre \emph{Wurzel}, und in zwei sind zwei ihrer Wurzeln, gleichviel ob diese Fläche klein oder groß ist» ist mir nicht klar geworden, es sei denn, daß hier der indische mit dem griechischen Ausdruck in Verbindung gesetzt werden sollte.

Das Wort \AR{معينة} \emph{muʿajjanah} oder \AR{معين} \emph{muʿajjan} für den \emph{Rhombus} ist spezifisch arabisch und wird entweder von der Form des Auges oder der des Buchstabens \AR{‍ع‍} abgeleitet.\Note{Der Satz \AR{اشتق اسمه من العين} (\textsc{van Vloten}, Mafātīḥ al-olūm S. 206) kann beides heißen. Ich halte die zweite Übersetzung für zutreffender; da aber das ʿAin doch ursprünglich ein Umriß des Auges ist, steht auch der andern Auffassung nichts im Wege. Nach \textsc{Wahrmund} soll das Wort auch die ‘Raute’ im botanischen Sinne bezeichnen, die sonst \AR{حرمل} \emph{ḥarmal} heißt (Peganum harmala L.); da ich weder bei \textsc{Löw} noch sonst eine Bestätigung finde, stehe ich der Angabe sehr skeptisch gegenüber.}

Über die drei Werte von \Gr{π} habe ich nichts zu dem hinzuzufügen, was bereits \textsc{Rosen} (Algebra, S. \GoX{ro-en-198}{198}. \GoX{ro-en-199}{199}), \textsc{Marre} (a. a. O., S. 272 Note ∗), \textsc{Hankel} (a. a. O., S. 216) und \textsc{Cantor} (I³, S. 728) gesagt haben. Dagegen möchte ich einer andern Stelle, die indischer Abkunft sein muß, einige Worte widmen. Sie lautet (\GoA{52}{S. 52}):

\ArPar{وكل قطعة من مدورة مشبهة بقوس فلا بد ان يكون مثل نصف مدورة او اقل من نصف مدورة او اكثر من نصف مدورة والدليل على ذلك ان سهم القوس اذا كان مثل نصف الوتر فهى نصف مدورة سوا واذا كان اقل من نصف الوتر فهى اقل من نصف مدورة واذا كان السهم اكثر من نصف الوتر فهى اكثر من نصف مدورة ۞ واذا اردت ان تعرف من اى دائرة هى فاضرب نصف الوتر فى مثله واقسمه على السهم وزد ما خرج على السهم فما بلغ فهو قطر المدورة التى تلك القوس منها ۞ فان اردت ان تعرف تكسير القوس فاضرب نصف قطر المدورة فى نصف القوس واحفظ ما خرج ثم انقص سهم القوس من نصف قطر المدورة ان كانت القوس اقل من نصف مدورة وان كانت اكثر من نصف مدورة فانقص نصف قطر المدورة من سهم القوس ثم اضرب ما بقى فى نصف وتر القوس وانقصه مما حفظت ان كانت القوس اقل من نصف مدورة او زده عليه ان كانت القوس اكثر من نصف مدورة فما بلغ بعد الزيادة او النقصان فهو تكسير القوس ۞}
\Pg{106}„Und jedes Stück einer Kreislinie ist ähnlich einem \emph{Bogen} (\AR{قوس} \emph{ḳaus}), und es ist notwendig entweder gleich der Hälfte einer Kreislinie oder weniger als die Hälfte einer Kreislinie oder mehr als die Hälfte einer Kreislinie; und der Hinweis auf dies ist, daß der \emph{Pfeil} (\AR{سهم} \emph{sahm}) des Bogens, wenn er gleich der Hälfte der \emph{Sehne} (\AR{وتر} \emph{watar}) ist, dann ist es (das Stück) ebenfalls die Hälfte der Kreislinie; und wenn er weniger ist als die Hälfte der Sehne, so ist es weniger als die Hälfte der Kreislinie, und wenn der Pfeil mehr ist als die Hälfte der Sehne, so ist es mehr als die Hälfte der Kreislinie. — Und wenn du zu wissen wünschest, von welchem Kreis es ist, so multipliziere die Hälfte der Sehne mit sich selbst und teile es durch den Pfeil und vermehre, was herauskommt, um den Pfeil, so ist, was sich ergibt, der \emph{Durchmesser} der Kreislinie, von der dieser Bogen ist. — Und wenn du zu wissen wünschest die \emph{Fläche} (\AR{تكسير} \emph{taksīr}) des Bogens, so multipliziere die Hälfte des Durchmessers der Kreislinie in die Hälfte des Bogens und behalte, was herauskommt; dann zieh den Pfeil des Bogens von der Hälfte des Durchmessers der Kreislinie ab, wenn der Bogen weniger ist als die Hälfte einer Kreislinie, und wenn er mehr ist als die Hälfte einer Kreislinie, so ziehe die Hälfte des Durchmessers der Kreislinie von dem Pfeil des Bogens ab. Hierauf multipliziere, was bleibt, mit der Hälfte der Sehne des Bogens und zieh es ab von dem, was du behalten hast, wenn der Bogen weniger ist als die Hälfte einer Kreislinie, oder füge es ihm hinzu, wenn der Bogen mehr ist als die Hälfte einer Kreislinie. Was nach der Hinzufügung oder Wegnahme (\AR{بعد الزيادة او النقصان} \emph{baʿda ’lzijādati awi ’lnuḳṣāni} vgl. \GoX{rk-de-15}{S. 15}) sich ergibt, das ist die \emph{Fläche} des Bogens.“

Die \emph{griechische} Geometrie weiß nichts von Bogen, Pfeil und Sehne. Der «Bogen» heißt \Gr{περιφέρεια}, die «Sehne» \Gr{ἡ ἐν τῷ κύκλῳ εὐθεῖα} oder \Gr{εὐθεῖα ἐλάττων τοῦ διαμέτρου}, der «Pfeil» \Gr{κάθετος τμήματος κύκλου}. Wohl aber begegnen wir den drei zusammengehörigen Begriffen in engster Verbindung mit der ersten Regel sowohl bei Brāhmagupta (\textsc{Colebrooke} S. 309) wie bei Bhāskara (ebenda S. 89). Die Kommentare zu Bhāskara erklären (S. 89 N. 4): A portion of the circumference is a \emph{bow}. The right line between its extremities, like the string of a bow, is its \emph{chord}. The line between them is the \emph{arrow}, as resembling one set on a bow. Für «Bogen» werden \emph{dhanush}, \emph{chápa} und andere Synonyma gebraucht, für «Sehne» \emph{jívá}, \emph{jyá}, \emph{jyacá}, \emph{guńa}, \emph{maurví} und andere Synonyma der Bogensehne, für «Pfeil» \emph{śara}, \emph{ishu} usw. Die von Muḥammad \Pg{107}b. Mūsā für den Kreisdurchmesser gegebene Formel würde in unserer Schreibweise, wenn $s$ die Sehne, $p$ den Pfeil und $d$ den Durchmesser bezeichnet, die Gestalt

\DispC{(I)$\quad\dfrac{s^2}{4p}+p=d$}
\noindent erhalten. Sie findet sich bei Brāhmagupta\Note{\textsc{Colebrooke} S. 309/10: „In a circle the \emph{chord} is the square-root of the diameter less the arrow taken into the arrow and multiplied by four. The square of the chord divided by four times the arrow, and added to the arrow, is the \emph{diameter}. Half the difference of the diameter and the root extracted from the difference of the squares of the diameter and the chord is \emph{the smaller arrow}.“ Bei Bhāskara S. 89 ist die Regel III in der zweiten Form an den Anfang gestellt.} und Bhāskara auch nach $s$ und $p$ aufgelöst in den Formen

\DispC{(II)$\quad s=\sqrt{(d-p)\,4p}$\\[4pt] (III)$\quad p=\dfrac{d}{2}-\dfrac{1}{2}\sqrt{d^2-s^2}$ oder $p=\dfrac{d}{2}-\dfrac{1}{2}\sqrt{(d+s)(d-s)}.$}
Einen Beweis finden wir weder bei den Indern noch bei Muḥammad b. Mūsā; er ergibt sich leicht aus dem Ansatz

\DispC{$\displaystyle \left(\dfrac{s}{2}\right)^2+p^2=pd$}
\noindent mit Hilfe des Quadrats der Sehne des halben Winkels.

Die zweite Regel (für die Fläche des Kreisabschnitts) lautet in unsere Zeichen übertragen (mit $b$ für den Bogen):

\DispC{$\displaystyle F=\dfrac{d}{2}\cdot\dfrac{b}{2}-\left(\dfrac{d}{2}-p\right)\dfrac{s}{2}$ oder $\dfrac{d}{2}\cdot\dfrac{b}{2}+\left(p-\dfrac{d}{2}\right)\dfrac{s}{2}.$}
Man könnte sich verleiten lassen, aus dem Fehlen dieser Formeln bei Brāhmagupta und Bhāskara und der umständlichen Unterscheidung der zwei Fälle auf eine griechische Quelle zu schließen. Aber ich möchte nicht zu behaupten wagen, daß die Inder, die die Trigonometrie ausbauten, nicht auch gewußt haben sollten, wie man einen Kreisabschnitt als Differenz oder Summe des Sektors und des aus der Sehne und zwei Radien gebildeten Dreiecks findet.

Ein seltsamer Widerspruch besteht zwischen Text und Figur für die Berechnung des Parallelogramms. Der Text sagt, daß das rautenähnliche Viereck wie die Raute, also aus den 2 Diagonalen, \Pg{108}berechnet wird; die zugehörige Figur\Note{Sie ist samt dem Satz \AR{وهذه صورة المشبهة بالمعينة} an eine falsche Stelle geraten, doch mögen typographische Gründe dazu Anlaß gegeben haben. In der englischen Übersetzung ist die Anordnung richtig.} ist ein Parallelogramm, das durch zwei Höhenlinien aus den stumpfen Winkeln in ein Rechteck und 2 Dreiecke zerlegt wird. Diese Dreiteilung findet sich für den allgemeineren Fall eines Paralleltrapezes auch bei Bhāskara (\textsc{Colebrooke} S. 75, Figur 3); im übrigen entspricht die Einteilung der Vierecke durchaus der griechischen, nicht der indischen Art der Unterscheidung, wie schon \textsc{Cantor} (I³, S. 727) hervorhebt.

Das sogenannte heronische Dreieck mit den Seiten 15, 14, 13 (Text \GoA{59}{S. 59}, Übersetzung \GoX{ro-en-80}{S. 80 ff.}) ist mathematisches Gemeingut. Es wird sich also nie mit Bestimmtheit sagen lassen, ob es Muḥammad b. Mūsā indischer oder griechischer Quelle entnommen hat. Die ausführliche Berechnung der Höhe und des Inhalts ist weder griechisch noch indisch, sondern \emph{ganz und gar die Art des arabischen Verfassers}. Wer die Fläche des Dreiecks berechnen will, muß zuerst seine Höhe (\AR{عمود} \emph{ʿamūd}) und den „Fallort seines Steines“ (\AR{مسقط حجرها} \emph{masḳiṭu ḥaǵarihā}) kennen. Dieser Punkt, den \textsc{Rosen} als „the point from which the line representing the height does arise“ bezeichnet, liegt auf der Basis (\AR{القاعدة} \emph{alḳāʿidah}) in einer gewissen Entfernung (\emph{ʿalā šaiʾin} gemäß einem ‘Etwas’) von einer der beiden (andern) Seiten (\AR{ضلعين} \emph{ḍilʿain}) des Dreiecks. Nimmt man 14 als Basis und 13 als benachbarte Seite, so wird das ‘Etwas’ mit sich selbst multipliziert ein Quadrat (\emph{māl}). Ziehen wir es von $13\cdot13=169$ ab, so wissen wir, daß die Wurzel aus $169-x^2$ die Höhe ist. Nun sind uns von der Basis $14-x$ geblieben. Dies gibt mit sich selbst multipliziert $196+x^2-28x$; das subtrahieren wir von $15\cdot15$, so bleiben 29 [Dirhem] und $28x-x^2$, und die Wurzel daraus ist ebenfalls die Höhe. Da wir also wissen, daß die beiden Wurzeln einander gleich sind, so gleiche beide aus, indem du die Quadrate wegläßt, weil sie beide subtraktiv sind; dann bleiben $29+28x=169$, und wenn man 29 (beiderseits) weg nimmt, bleibt $28x=140$, also ist $x=5$. \emph{Das ist der masḳiṭ alḥaǵar} (\textsc{Rosen}: the distance of the said point), \emph{der der Seite 13 benachbart ist}, und die Vervollständigung (\AR{تمام} \emph{tamām}) der Basis nach der andern Seite hin ist 9. Um die Höhe zu berechnen, multipliziert man 5 mit sich selbst und subtrahiert es von dem Quadrat der benachbarten Seite, nämlich 13, dann ist die Wurzel aus 144, also 12, die Höhe. Sie heißt \emph{ʿamūd} (Säule), weil sie stets \Pg{109}senkrecht auf der Basis steht; das Produkt der halben Basis 7 in die Höhe 12 gibt den Inhalt 84.

Ich habe den Ausdruck \emph{masḳiṭ alḥaǵar} zunächst ganz wörtlich mit „Fallort des Steines“ wiedergegeben. \textsc{Dieterici} übersetzt zutreffend „Fallort des Lotes“, wir würden „Fußpunkt des Lotes“ sagen. Wir sehen aber den Ausdruck auch für die Abschnitte der Basis (die \emph{segments} der indischen Texte) verwendet, also für die \emph{Projektionen} der Seiten auf die Basis. Das ist natürlich das Vorbild für das „eigentümlich auftretende Wort \emph{casus}“, das von \textsc{Cantor} II¹, S. 37 in zweierlei Anwendung erwähnt wird.

Über den Rest des Kapitels ist nichts weiter zu sagen, als daß die Berechnung der abgestumpften Pyramide insofern wieder „griechisch“ zu sein scheint, als sie in den bisher veröffentlichten indischen Texten, soweit mir bekannt, nicht behandelt wird, und daß die bei Heron vorkommende Aufgabe, ein Quadrat in das gleichschenklige Dreieck 10, 10, 12 einzulegen, von Muḥammad b. Mūsā mit ähnlicher elementarer Breite vorgerechnet wird, wie der Inhalt des heronischen Dreiecks.

\ChHead{H12}{XII. Muḥammad b. Mūsās Algebra als Teil seiner wissenschaftlichen Gesamtleistung}{XII. Mu\9036\045ammad b. M\81\153s\81\001s Algebra als Teil seiner wissenschaftlichen Gesamtleistung}{XII. Die Algebra im Gesamtwerk}
Unser kritischer Streifzug durch die verschiedenen Teile der Algebra hat im ganzen bestätigt, was Muḥammad b. Mūsā selbst über Inhalt und Zweck seines Werkes in der Einleitung angibt. Jedenfalls hat man kein Recht, sich über die dort ausgesprochenen Absichten des Verfassers wegzusetzen und nach unsern Maßstäben zu beurteilen, nach unserm Geschmack auszuwählen, was nur aus den Zeitumständen richtig eingeschätzt werden kann. Auch wird man künftig nicht mehr sagen dürfen, das Buch sei nur für Fachleute bestimmt gewesen, wenn der Verfasser selbst den gemeinverständlichen Charakter seiner Schrift betont.

Die terminologischen Untersuchungen in dem algebraischen Abschnitt des Werkes und die Vergleichung der Kapitel von den Geschäften und von der Messung mit indischen Quellen haben übereinstimmend zu dem Ergebnis geführt, daß der Beitrag, den die \emph{indische} Mathematik als nächste Quelle geliefert hat, doch \emph{erheblich größer} ist, als gemeinhin angenommen wird. Von \emph{griechischen} Vorbildern, sei es unmittelbar oder durch Vermittlung \Pg{110}des Syrischen, sind die mit Buchstaben bezeichneten Figuren abzuleiten, wobei ich unentschieden lassen muß, ob nur die Sitte, geometrische Figuren mit Buchstaben zu bezeichnen, oder auch wesentliche Teile des zugehörigen Textes griechischen Vorlagen entnommen sind. Es bleibt nur noch die Frage, ob \emph{die Anwendung der Algebra auf die Lösung von Erbteilungsaufgaben} vielleicht das besondere Verdienst Muḥammad b. Mūsās ist, oder ob er auch hierin schon gebahnten Wegen folgte. Wir wissen bereits, daß er sich wiederholt auf Abū Ḥanīfah beruft, und haben daher jene Stellen einer Prüfung zu unterziehen.

Die erste Gruppe findet sich in den Beispielen gegen Ende des Kapitels „Von der Freilassung in der Krankheit“. Hier werden offenbar nur Rechtsgrundsätze des Abū Ḥanīfah angezogen, so wenn es \GoA{113}{S. 113} heißt: \AR{فقول ابى حنيفة ان العتق اولى} „der Ausspruch des Abū Ḥanīfah lautet, daß die Freilassung näher liegt (in erster Linie zu berücksichtigen ist)“, oder \GoA{114}{S. 114}: \AR{فقياسه فى قول ابى حنيفة انه لا يضرب صاحب الجارية باكثر من الثلث فيكون الثلث بينهما نصفين} „Und seine Auflösung (beruht) auf dem Ausspruch Abū Ḥanīfah's daß der (erste) Besitzer der Sklavin nicht mit mehr als einem Drittel belastet werden darf, und das Drittel zwischen beiden in zwei Hälften geht“ und ähnlich \GoA{115}{S. 115}. Das Suffix in \AR{قياسه} ist natürlich auf das vorangehende Beispiel und nicht auf Abū Ḥanīfah zu beziehen.

Die zweite Gruppe von Zitaten ist in dem Kapitel „Von der Vervollständigung“ enthalten. Muḥammad b. Mūsā beginnt die Lösung der ersten Aufgabe \GoA{116}{S. 116} mit den Worten: „Mache das Erste dessen, dem die Sklavin geschenkt wurde, gleich \emph{Etwas}“. Diese Vorschrift wiederholt er bei den nächsten Aufgaben, bis es am Schluß einer solchen Rechnung in einer Nachschrift heißt (\GoA{117}{S. 117}, Z. 3 v. u.): \AR{وفى قول ابى حنيفة تجعل الشىء وصية وما صار اليه بالعقر ايضا وصية} „Und in (gemäß) dem Ausspruch des Abū Ḥanīfah machst du das \emph{Etwas} zu einer Erbschaft, und was mit der Freilassung\Note{\EdTag{Diese Ausgabe}Im Arabischen steht \AR{العقر} \emph{alʿaḳr}, das Ruska auf S. 27 mit „Entschädigung“ wiedergibt.} herauskommt, ebenfalls zu einer Erbschaft“. Gleich darauf lesen wir (\GoA{118}{S. 118}, Z. 1): \AR{فان قول ابى حنيفة الثلث بينهما نصفان وقياسه ان تجعل الوصية .... شيئا} „Es sagt Abū Ḥanīfah: Das Drittel (teile) zwischen beiden in zwei Hälften; und seine Auflösung ist, daß du die Erbschaft ... \emph{Etwas} nennst“ usw. Zuletzt (\GoA{118}{S. 118}, Z. 6 v. u.) finden wir den Satz \AR{فان القياس فى قول ابى حنيفة ان تجعل الوصية شيئا فيبقى الخ}, den man übersetzen kann: „Die Auflösung liegt im Ausspruch des Abū Ḥanīfah, daß du die Erbschaft \Pg{111}\emph{Etwas} nennst“, aber gewiß richtiger übersetzen wird: „Die Auflösung im \emph{Sinne des Ausspruchs des Abū Ḥanīfah} beruht darauf, daß du die Erbschaft \emph{Etwas} nennst“ usw. So kann auch diese Stelle nicht zur Begründung der Vermutung dienen, daß Muḥammad b. Mūsā für seine Auflösungsmethoden nennenswerte Vorgänger gehabt habe.

Unentschieden bleibt bei der Unmöglichkeit, direkte Quellenschriften nachzuweisen, die Frage nach dem persönlichen Anteil des Verfassers an der \emph{arabischen Prägung der Algebra}. Obgleich die Überlieferung in ihm einstimmig den ersten Verfasser einer arabischen Algebra sieht, ist doch auch die Möglichkeit erwogen worden, daß er die Terminologie schon fertig vorgefunden hätte. Insbesondere hat sich \textsc{Cantor} (I³, S. 722) auf Grund der Annahme, daß Muḥammad b. Mūsā die Ausdrücke \emph{ǵabr} und \emph{muḳābalah} nirgends erklärt habe, dafür eingesetzt, „daß Alchwarizmî, mag er auch der erste arabische Schriftsteller über seinen Gegenstand gewesen sein, doch keinesfalls einen für seine Landsleute \emph{neuen} Gegenstand behandelt, daß vielmehr durch mündliche Lehre \emph{schon bekannt gewesen sein muß}, was \emph{Herstellung} und was \emph{Gegenüberstellung} sei“. Nachdem sich aber durch die oben (S. \GoX{rk-de-7}{7}–\GoX{rk-de-10}{10}) durchgeführte Untersuchung die Irrtümlichkeit jener Annahme herausgestellt hat, läßt sich auch die Behauptung nicht mehr aufrecht erhalten, „die Einführung der Algebra müsse hinlänglich lange Zeit vor Alchwarizmî stattgefunden haben, um die Möglichkeit zu gewähren, daß jene Begriffe und die für dieselben erfundenen Kunstausdrücke unter den \emph{Fachleuten} — denn für solche schrieb Alchwarizmî — schon landläufig geworden sein konnten.“ Für die Geschichte der Mathematik bei den Arabern ist jedenfalls nicht viel gewonnen, wenn man an die Stelle eines Mannes von Fleisch und Blut einen Unbekannten setzt, der die Terminologie ein paar Jahrzehnte früher geschaffen haben soll.

Daß Muḥammad b. Mūsā eine wissenschaftliche Persönlichkeit von starker Eigenart war, beweisen seine wirklich für „Fachleute“ verfaßten \emph{astronomischen} und \emph{geographischen} Werke, soweit sie uns ein glücklicher Zufall erhalten hat. Über seine \emph{astronomischen} Tafeln sind wir jetzt durch das \GoX{rk-de-85}{S. 85} genannte große Werk \textsc{Suters} unterrichtet. Welchen der verschiedenen indischen Siddhāntas Muḥammad b. Mūsā bei seinen Tafeln benutzt hat, ist nicht mehr sicher zu entscheiden; wahrscheinlich hat er, der geborene Perser, auch die persischen „Tafeln \Pg{112}des Schah“ zu Rate gezogen, die schon im 2. Jahrh. der Hiǵra ins Arabische übersetzt wurden.\Note{\textsc{Suter}, Kommentar \GoX{zi-de-32}{S. 32}. Erst Maslama al-Maǵrīṭī (gest. 1007/8) hat die Ära Jezdegirds, die Muḥammad b. Mūsā seinen Tafeln zugrund gelegt hatte, durch die muhammedanische Ära ersetzt.} Neben diesen östlichen Quellen ist aber auch der Almagest des Ptolemaeus benützt, und damit sind die Nachrichten bestätigt, die Ibn al-Ḳifṭī in seiner Biographie Al-Fazārīs nach Ibn al-Adamī über die Grundlagen der Tafeln Al-Ḫwārazmīs gibt: „Er stützte sich in seinen Tafeln auf die mittleren Örter des \emph{Sindhind}, wich aber von ihm ab in den Gleichungen (der Planeten) und in der Schiefe (der Ekliptik); er setzte seine Gleichungen fest nach der Methode der \emph{Perser}, und die Deklination der Sonne nach der Methode des \emph{Ptolemaeus}.“\Note{\textsc{Suter}, Kommentar \GoX{zi-de-33}{S. 33}.}

Um die nähere Kenntnis eines von den arabischen Bibliographen nicht erwähnten, aber in der Literatur mehrfach nachweisbaren \emph{geographischen} Tabellenwerkes, das die Straßburger Universitätsbibliothek besitzt, haben sich \textsc{C. A. Nallino}\Note{\textsc{C. A. Nallino}, Al Ḫuwârizmî e il suo rifacimento della Geografia di Tolomeo. Atti della R. Accad. dei Lincei Anno CCXCI. Serie Quinta. Classe di Sc. Mor. Vol. II, Memorie, Roma 1896.} und neuerdings \textsc{H. v. Mžik}\Note{\textsc{Hans v. Mžik}, Ptolemaeus und die Karten der arabischen Geographen (Mitt. d. k. k. geogr. Ges. in Wien, Bd. 58, 1915, S. 152). Derselbe, Afrika nach der arabischen Bearbeitung der \Gr{γεωγραφικὴ ὑφήγησις} des Claudius Ptolemaeus von Muḥammad ibn Mūsā al-Ḫwārizmī (Denkschr. d. Akad. d. Wiss. in Wien, Philos.-hist. Klasse, Bd. 59, 1916, 4. Abh.).} besondere Verdienste erworben. Das \AR{كتاب صورة الارض} \emph{kitāb ṣūrat alarḍ} ist der Begleittext zu einer Erdkarte, und zwar höchst wahrscheinlich zu dem großen Kartenwerk, das Almaʾmūn durch eine Gesellschaft von Gelehrten herstellen ließ, die sich wohl aus allen Provinzen des Kalifats zusammenfanden. Es scheint die besondere Aufgabe des Astronomen Alḫwārazmī gewesen zu sein, den Inhalt des Kartenwerks in ähnlicher Weise in Buchform zu bringen, wie dies vorher Ptolemaeus für griechische Karten in der \Gr{γεωγραφικὴ ὑφήγησις} getan hatte. Das Werk bekundet eine Freiheit der Behandlung, wie man sie gegenüber dem Meister Ptolemaeus in jener Frühzeit der arabischen Wissenschaft zu finden nicht erwartet hätte.\Note{Einen Bericht über diese Untersuchungen habe ich in einem Aufsatz „Neue Bausteine zur Geschichte der arabischen Geographie“ gegeben, der in der Geogr. Zeitschrift Bd. 23, 1917, veröffentlicht werden sollte, aber beim Abschluß des Druckes dieser Arbeit noch nicht erschienen ist.}

\Pg{113}So gewinnt das Bild, das wir von Muḥammad b. Mūsās wissenschaftlichem Lebenswerk erhalten, mehr und mehr an Inhalt. Wir sehen unsern Autor inmitten einer hochstrebenden, von allen Seiten wissenschaftliche Anregung suchenden und empfangenden Gelehrtenwelt, als Mitglied einer Akademie, die in der von Hārūn al Rašīd begründeten, von Almaʾmūn freigebig geförderten Bibliothek zu Bagdad ihren geistigen Mittelpunkt hatte. In erster Linie Astronom und Astrolog, stützte sich der einem altpersischen Geschlecht\Note{Ein Hinweis hierauf ist der Beiname al-Maǵūsī, den ihm al-Ṭabarī gibt. Vgl. \textsc{Nallino}, a. a. O., S. 7. In dem Kapitel „Vita ed opere d'al-Ḫuwârizmî“ sind die spärlichen Nachrichten, die wir über unsern Autor besitzen, sorgfältig gesammelt.} entstammende Gelehrte zunächst wohl auf persische und indische Überlieferung. Indische Werke über die mathematischen Hilfswissenschaften und persönlicher Verkehr mit indischen Astronomen mögen ihm die Anregung zur Abfassung der beiden Schriften über die indische Rechenkunst und über die wichtigsten Kapitel des angewandten Rechnens gegeben haben. Griechische Vorlagen kommen, falls überhaupt vorhanden, für die Algebra erst in zweiter Linie; eine originale Leistung scheint in dem Kapitel über die Erbteilungsaufgaben vorzuliegen.

Dieses aus der Untersuchung der Algebra und der übrigen Schriften Muḥammad b. Mūsās gewonnene Ergebnis steht durchaus im Einklang mit der Tatsache, daß sich die griechischen Quellen den Arabern erst im Laufe des 9. und 10. Jahrhunderts durch umfassende Übersetzertätigkeit erschlossen. Es ist unabhängig von der Wertschätzung, die man der indischen Mathematik an sich oder in ihrem Verhältnis zur griechischen Wissenschaft entgegenbringt. Wenn sich also \textsc{G. R. Kaye} in seiner neuesten Schrift\Note{\textsc{G. R. Kaye}, Indian Mathematics, Calcutta und Simla 1915, S. 41. Herr \textsc{Wieleitner} erhielt die Schrift im Juli 1917 durch Herrn \textsc{Eneström} und stellte sie mir in freundlicher Weise zur Verfügung. Die Aufsätze \textsc{Kayes} in Journ. \& Proc. As. Soc. of Bengal 1907 und 1911 sind mir erst nach Abschluß der Korrektur zugänglich geworden; ich muß mir eine eingehendere Würdigung seiner Ergebnisse für eine spätere Gelegenheit vorbehalten.} zu der Ansicht von \textsc{Rodet} bekennt, wonach die älteste arabische Algebra \emph{keine Spur von indischem Einfluß zeige und so gut wie vollständig griechisch sei}, so dürfte diese Erneuerung älterer Ansichten durch die vorliegende Arbeit widerlegt sein. Wenn auch zugestanden werden kann, daß man im mittelalterlichen \emph{Europa} keine klaren Vorstellungen über Indien hatte und der Titel „de \Pg{114}numero Indorum“ nichts beweise, so wird man doch nicht im Ernste behaupten wollen, daß die Gelehrten in \emph{Bagdad}, die mit Indern und Griechen verkehrten und beiderlei Quellen benützten, nicht gewußt hätten, was indische, was griechische Rechenkunst und Zahlbezeichnung sei. Wie gewaltsam \textsc{Kaye} bisweilen mit unanfechtbaren geschichtlichen Tatsachen umgeht, zeigt seine Darstellung der oben S. \GoX{rk-de-39}{39} und \GoX{rk-de-40}{40} besprochenen Verwaltungsmaßregel des Kalifen Alwalīd in den Notes on Indian Mathematics (Journ. As. Soc. Bengal, Bd. 3, 1907, S. 491). Für ihn ist sie nur eine Anekdote; da die arabische Zahlbezeichnung mit Hilfe der Buchstaben des Alphabets genau dieselbe sei wie die griechische und nach \textsc{Bayley} unzweifelhaft ein hohes Alter besitze, könne sich das Edikt unmöglich auf die griechische alphabetische Ziffernschrift beziehen; es müsse entweder auf irgend eine besondere Zifferschrift, vielleicht auf die \emph{apices} der Neupythagoreer, Bezug haben, oder die ganze Geschichte sei eine Erfindung. Daß die Geschichte mit den Urkunden im Einklang steht, ist oben ausreichend klargestellt worden. Man wird also gegenüber dem Übermaß von Kritik und Skepsis bei \textsc{Kaye} ebenso viel Vorsicht walten lassen müssen, wie gegenüber der oft allzu großen Vertrauensseligkeit bei älteren Autoren.

\ShHead{HS}{Nachtrag zu \GoX{rk-de-91}{S. 91}}{Nachtrag zu S. 91}{Nachtrag}
Das zahlenmystische Schlußkapitel der Algorismusschrift, die \textsc{Cantor} in dem Aufsatz „Über einen Codex des Klosters Salem“ in der Z. f. Math. u. Physik, Bd. 10, 1865, veröffentlicht hat, enthält S. 12 folgende Stelle:

\Quot{Octavus propter \emph{octo beati(tu)dines} non immerito \emph{sacratus} judicatur, et quia Christus octava die resurrexisse creditur, et omnis resurrectio octava die a fidelibus futura expectatur etc.}
Damit findet die Vermutung über den Ursprung der Bezeichnung \emph{beatificus} octo eine einwandfreie Bestätigung.

\ChHead{I1}{\Pg{115}Index I. Wort- und Sachindex}{Index I. Wort- und Sachindex}{Index I}
{\small\noindent Konsonanten mit diakritischen Zeichen sind zwischen die unbezeichneten in alphabetischer Folge eingereiht. Arabische Wörter sind mit oder ohne Artikel so angeführt, wie sie im Text auftreten. Verweisungen sollen das Auffinden erleichtern, wenn beide Fälle vorkommen oder bei Zitaten verschiedene Umschrift angewandt ist.\par}\smallskip
\begin{IxCols}
\IxMain{Abacisten}{\Go{rk-de-81}{81}, \Go{rk-de-86}{86}}
\IxMain{Abschreiber}{\Go{rk-de-43}{43}, \Go{rk-de-80}{80}, \Go{rk-de-81}{81}}
\IxMain{ʿadad kāmil}{\Go{rk-de-91}{91}}
\IxMain{ʿadad maǵḏūr}{\Go{rk-de-69}{69}}
\IxMain{ʿadad mufrad}{\Go{rk-de-8}{8}, \Go{rk-de-62}{62}}
\IxMain{ʿadad murabbaʿ}{\Go{rk-de-69}{69}}
\IxMain{ʿadad tāmm}{\Go{rk-de-91}{91}}
\IxMain{Addition}{\Go{rk-de-12}{12}, \Go{rk-de-16}{16}, \Go{rk-de-18}{18}, \Go{rk-de-20}{20}, \Go{rk-de-25}{25}, \Go{rk-de-63}{63}}
\IxMain{aḍlāʿ}{\emph{s.} ḍilʿ}
\IxMain{Ägypten, Ägypter}{\Go{rk-de-36}{36}, \Go{rk-de-37}{37}, \Go{rk-de-40}{40}, \Go{rk-de-54}{54}}
\IxMain{aggregare, aggregatio}{\Go{rk-de-15}{15}, \Go{rk-de-16}{16}}
\IxMain{ʿaḳd, ʿuḳūd}{\Go{rk-de-71}{71}, \Go{rk-de-74}{74}, \Go{rk-de-79}{79}, \Go{rk-de-80}{80}, \Go{rk-de-81}{81}}
\IxMain{alʿaḳr}{\Go{rk-de-27}{27}}
\IxMain{albāḳī}{\Go{rk-de-20}{20}}
\IxMain{alcasal etc.}{\Go{rk-de-86}{86}}
\IxMain{alchamiza}{\Go{rk-de-83}{83}}
\IxMain{alḍarb}{\Go{rk-de-20}{20}, \Go{rk-de-25}{25}, \Go{rk-de-69}{69}}
\IxMain{aldimataser etc.}{\Go{rk-de-83}{83}}
\IxMain{Alexandria}{\Go{rk-de-31}{31}}
\IxMain{alfaṣl}{\Go{rk-de-82}{82}}
\IxMain{alǵabr, ǵabr}{\Go{rk-de-7}{7}, \Go{rk-de-10}{10}, \Go{rk-de-11}{11}, \Go{rk-de-12}{12}, \Go{rk-de-13}{13}, \Go{rk-de-14}{14}, \Go{rk-de-21}{21}, \Go{rk-de-53}{53}, \Go{rk-de-64}{64}}
\IxMain{alǵabr walmuḳābalah}{\Go{rk-de-5}{5}, \Go{rk-de-8}{8}, \Go{rk-de-10}{10}, \Go{rk-de-13}{13}, \Go{rk-de-14}{14}, \Go{rk-de-27}{27}, \Go{rk-de-32}{32}, \Go{rk-de-33}{33}, \Go{rk-de-47}{47}, \Go{rk-de-71}{71}, \Go{rk-de-72}{72}}
\IxMain{alǵamʿ}{\emph{s.} ǵamʿ}
\IxMain{Algebra}{\Go{rk-de-3}{3}–\Go{rk-de-7}{7}, \Go{rk-de-10}{10}, \Go{rk-de-13}{13}–\Go{rk-de-17}{17}, \Go{rk-de-23}{23}–\Go{rk-de-31}{31}, \Go{rk-de-35}{35}, \Go{rk-de-47}{47}, \Go{rk-de-49}{49}, \Go{rk-de-68}{68}, \Go{rk-de-69}{69}, \Go{rk-de-70}{70}, \Go{rk-de-72}{72}, \Go{rk-de-84}{84}, \Go{rk-de-111}{111}}
\IxMain{Algebraiker}{\Go{rk-de-13}{13}, \Go{rk-de-32}{32}}
\IxMain{Algorithmiker}{\Go{rk-de-4}{4}, \Go{rk-de-81}{81}}
\IxMain{Algoritmi de numero Indorum}{\Go{rk-de-4}{4}, \Go{rk-de-18}{18}, \Go{rk-de-19}{19}, \Go{rk-de-46}{46}, \Go{rk-de-55}{55}, \Go{rk-de-71}{71}}
\IxMain{alḥaḏf}{\Go{rk-de-82}{82}}
\IxMain{alhamsira etc.}{\Go{rk-de-83}{83}}
\IxMain{alhimech etc.}{\Go{rk-de-86}{86}}
\IxMain{alitmām}{\Go{rk-de-9}{9}, \Go{rk-de-82}{82}}
\IxMain{alḳā}{\Go{rk-de-20}{20}}
\IxMain{alḳismah}{\Go{rk-de-20}{20}}
\IxMain{Almagest}{\Go{rk-de-112}{112}}
\IxMain{almāl}{\emph{s.} māl}
\IxMain{almuḳābalah}{\Go{rk-de-7}{7}, \Go{rk-de-10}{10}–\Go{rk-de-14}{14}, \Go{rk-de-64}{64}, \Go{rk-de-82}{82}, \Go{rk-de-98}{98}}
\IxMain{almusaʿʿar}{\Go{rk-de-97}{97}, \Go{rk-de-98}{98}}
\IxMain{almuṯamman}{\Go{rk-de-97}{97}–\Go{rk-de-99}{99}, \Go{rk-de-101}{101}}
\IxMain{\Gr{ἄλογος}}{\Go{rk-de-64}{64}}
\IxMain{Alphabet}{\Go{rk-de-37}{37}, \Go{rk-de-41}{41}–\Go{rk-de-44}{44}}
\IxMain{alradd}{\Go{rk-de-11}{11}}
\IxMain{alsalam}{\Go{rk-de-27}{27}}
\IxMain{alsimāk alʿazal}{\Go{rk-de-86}{86}}
\IxMain{alsiʿr}{\Go{rk-de-97}{97}, \Go{rk-de-98}{98}}
\IxMain{altaḥlīl}{\Go{rk-de-21}{21}}
\IxMain{altakmilah}{\Go{rk-de-26}{26}}
\IxMain{alṯaman}{\Go{rk-de-97}{97}–\Go{rk-de-99}{99}, \Go{rk-de-101}{101}}
\IxMain{alṭarḥ}{\Go{rk-de-20}{20}}
\IxMain{altarkīb}{\Go{rk-de-21}{21}}
\IxMain{alwacat}{\Go{rk-de-85}{85}}
\IxMain{amwāl}{\emph{s.} māl}
\IxMain{\Gr{ἀνάλυσις}}{\Go{rk-de-21}{21}}
\IxMain{andras}{\Go{rk-de-83}{83}, \Go{rk-de-84}{84}, \Go{rk-de-88}{88}, \Go{rk-de-89}{89}, \Go{rk-de-90}{90}, \Go{rk-de-92}{92}}
\IxMain{\Gr{ἀνδρός}}{\Go{rk-de-84}{84}}
\IxMain{Anteil}{\Go{rk-de-51}{51}, \Go{rk-de-52}{52}}
\IxMain{\Gr{ἀφελεῖν}}{\Go{rk-de-11}{11}}
\IxMain{Aphroditofund}{\Go{rk-de-37}{37}, \Go{rk-de-38}{38}, \Go{rk-de-50}{50}}
\IxMain{Araber}{\Go{rk-de-3}{3}, \Go{rk-de-9}{9}, \Go{rk-de-12}{12}, \Go{rk-de-13}{13}, \Go{rk-de-29}{29}, \Go{rk-de-30}{30}, \Go{rk-de-32}{32}, \Go{rk-de-36}{36}, \Go{rk-de-37}{37}, \Go{rk-de-38}{38}, \Go{rk-de-47}{47}, \Go{rk-de-48}{48}, \Go{rk-de-59}{59}, \Go{rk-de-67}{67}, \Go{rk-de-69}{69}, \Go{rk-de-85}{85}, \Go{rk-de-86}{86}, \Go{rk-de-87}{87}}
\IxMain{arabice}{\Go{rk-de-86}{86}}
\IxMain{Arabische Algebra}{\emph{s.} Algebra}
\IxSub{— Bruchzahlen}{\Go{rk-de-54}{54}, \Go{rk-de-55}{55}, \Go{rk-de-56}{56}}
\IxSub{— Meile}{\Go{rk-de-85}{85}}
\IxSub{— Namen der Stunden}{\Go{rk-de-83}{83}}
\IxSub{— — der Ziffern}{\Go{rk-de-85}{85}, \Go{rk-de-87}{87}}
\IxSub{— Ordinalzahlen}{\Go{rk-de-83}{83}}
\IxSub{— Rechtsschulen}{\Go{rk-de-49}{49}}
\IxSub{— Schrift}{\Go{rk-de-8}{8}, \Go{rk-de-37}{37}, \Go{rk-de-43}{43}, \Go{rk-de-105}{105}}
\IxSub{— Sprache}{\Go{rk-de-8}{8}, \Go{rk-de-11}{11}}
\IxSub{— Sternnamen}{\Go{rk-de-86}{86}}
\IxSub{— Urkunden}{\Go{rk-de-37}{37} ff.}
\IxSub{— Zahlbuchstaben}{\Go{rk-de-40}{40}–\Go{rk-de-44}{44}, \Go{rk-de-114}{114}}
\IxSub{— Zahlwörter}{\Go{rk-de-40}{40}, \Go{rk-de-41}{41}, \Go{rk-de-75}{75}, \Go{rk-de-76}{76}, \Go{rk-de-85}{85}, \Go{rk-de-87}{87}, \Go{rk-de-90}{90}, \Go{rk-de-91}{91}}
\IxMain{Aramäische Bruchzahlen}{\Go{rk-de-54}{54}}
\IxMain{arbas}{\Go{rk-de-83}{83}, \Go{rk-de-88}{88}, \Go{rk-de-89}{89}, \Go{rk-de-90}{90}, \Go{rk-de-92}{92}}
\IxMain{Arithmetik}{\Go{rk-de-29}{29}, \Go{rk-de-35}{35}, \Go{rk-de-49}{49}, \Go{rk-de-71}{71}, \Go{rk-de-72}{72}}
\IxMain{\Gr{ἀριθμητικά}}{\Go{rk-de-11}{11}}
\IxMain{\Gr{ἀριθμοὶ Περσικοί}}{\Go{rk-de-45}{45}}
\IxMain{\Gr{ἀριθμοστόν}}{\Go{rk-de-69}{69}}
\IxMain{arrabea}{\Go{rk-de-83}{83}}
\IxMain{Arten von Zahlen}{\Go{rk-de-24}{24}}
\IxMain{articulus}{\Go{rk-de-79}{79}, \Go{rk-de-80}{80}, \Go{rk-de-81}{81}}
\IxMain{aṣamm}{\Go{rk-de-64}{64}}
\IxMain{aslama}{\Go{rk-de-27}{27}}
\IxMain{Assyrer}{\Go{rk-de-46}{46}, \Go{rk-de-84}{84}, \Go{rk-de-86}{86}}
\IxMain{Astrolab}{\Go{rk-de-82}{82}, \Go{rk-de-83}{83}, \Go{rk-de-86}{86}}
\IxMain{Astrologie}{\Go{rk-de-28}{28}, \Go{rk-de-33}{33}}
\IxMain{Astronomen, Astronomie}{\Go{rk-de-6}{6}, \Go{rk-de-12}{12}, \Go{rk-de-22}{22}, \Go{rk-de-28}{28}, \Go{rk-de-33}{33}, \Go{rk-de-46}{46}, \Go{rk-de-47}{47}, \Go{rk-de-70}{70}, \Go{rk-de-85}{85}, \Go{rk-de-111}{111}}
\IxMain{Astronomische Tafeln}{\Go{rk-de-47}{47}, \Go{rk-de-85}{85}, \Go{rk-de-111}{111}, \Go{rk-de-112}{112}}
\IxMain{atheliza etc.}{\Go{rk-de-83}{83}}
\IxMain{\Gr{ἀθήλυντος}}{\Go{rk-de-84}{84}}
\IxMain{athenia}{\Go{rk-de-83}{83}}
\IxMain{augorisme, augrim}{\Go{rk-de-4}{4}}
\IxMain{Ausgleichung}{\Go{rk-de-7}{7}, \Go{rk-de-9}{9}, \Go{rk-de-10}{10}, \Go{rk-de-11}{11}, \Go{rk-de-49}{49}}
\IxMain{Ausnahme}{\Go{rk-de-13}{13}}
\IxMain{Aussprechbare Brüche}{\Go{rk-de-54}{54}–\Go{rk-de-56}{56}}
\IxMain{Averroismus}{\Go{rk-de-4}{4}}
\IxGap
\IxMain{Bāb alḍarb}{\Go{rk-de-25}{25}}
\IxMain{bāb alǵamʿ walnuḳṣān}{\Go{rk-de-16}{16}, \Go{rk-de-25}{25}}
\IxMain{bāb almuʿāmalāt}{\Go{rk-de-26}{26}, \Go{rk-de-92}{92}}
\IxMain{bāb altakmilah}{\Go{rk-de-26}{26}, \Go{rk-de-48}{48}}
\IxMain{Babylonier}{\Go{rk-de-32}{32}, \Go{rk-de-46}{46}, \Go{rk-de-85}{85}}
\IxMain{Basis}{\Go{rk-de-108}{108}, \Go{rk-de-109}{109}}
\IxMain{Bearbeiter, Bearbeitung}{\Go{rk-de-3}{3}, \Go{rk-de-46}{46}, \Go{rk-de-74}{74}}
\IxMain{Besitz}{\Go{rk-de-50}{50}, \Go{rk-de-56}{56}, \Go{rk-de-60}{60}}
\IxMain{Bogen}{\Go{rk-de-106}{106}}
\IxMain{Brahmanen}{\Go{rk-de-31}{31}}
\IxMain{Brüche}{\Go{rk-de-54}{54} ff.}
\IxMain{Bruchpotenzen}{\Go{rk-de-69}{69}}
\IxMain{Buch der Arithmetik}{\Go{rk-de-71}{71}}
\IxMain{Buch der Testamente}{\Go{rk-de-26}{26}, \Go{rk-de-27}{27}}
\IxMain{Buch der Zahl}{\Go{rk-de-45}{45}}
\IxMain{Buchstaben als Zahlzeichen}{\Go{rk-de-37}{37}–\Go{rk-de-41}{41}, \Go{rk-de-43}{43}–\Go{rk-de-45}{45}}
\IxMain{Buchstabenfolge}{\Go{rk-de-35}{35}, \Go{rk-de-70}{70}, \Go{rk-de-103}{103}, \Go{rk-de-110}{110}}
\IxMain{Buchstabennamen}{\Go{rk-de-91}{91}}
\IxMain{Bürgerliches Rechnen}{\Go{rk-de-48}{48}, \Go{rk-de-93}{93}}
\IxMain{buram}{\Go{rk-de-82}{82}}
\IxMain{Byzantinische Zahlzeichen}{\Go{rk-de-45}{45}}
\IxGap
\IxMain{Cafficii}{\Go{rk-de-101}{101}}
\IxMain{calcis etc.}{\Go{rk-de-83}{83}, \Go{rk-de-88}{88}, \Go{rk-de-89}{89}, \Go{rk-de-90}{90}, \Go{rk-de-92}{92}}
\IxMain{capitulum de pomis}{\Go{rk-de-60}{60}}
\IxMain{capitulum obviationis}{\Go{rk-de-61}{61}}
\IxMain{casus}{\Go{rk-de-109}{109}}
\IxMain{celentis}{\Go{rk-de-83}{83}, \Go{rk-de-84}{84}, \Go{rk-de-88}{88}, \Go{rk-de-89}{89}, \Go{rk-de-90}{90}, \Go{rk-de-92}{92}}
\IxMain{census}{\Go{rk-de-59}{59}, \Go{rk-de-61}{61}, \Go{rk-de-65}{65}}
\IxMain{Chaldäer}{\Go{rk-de-84}{84}–\Go{rk-de-87}{87}}
\IxMain{\Gr{Χοράσμιοι}, \Gr{Χωρασμία}}{\Go{rk-de-4}{4}}
\IxMain{cifra}{\Go{rk-de-90}{90}, \Go{rk-de-91}{91}}
\IxMain{circulus}{\Go{rk-de-46}{46}}
\IxMain{collectio ac dispersio}{\Go{rk-de-18}{18}, \Go{rk-de-19}{19}}
\IxMain{completion and reduction}{\Go{rk-de-7}{7}}
\IxMain{complex number}{\Go{rk-de-76}{76}, \Go{rk-de-80}{80}}
\IxMain{compositio}{\Go{rk-de-17}{17}}
\IxMain{cosa, Coß}{\Go{rk-de-5}{5}, \Go{rk-de-56}{56}}
\IxGap
\IxMain{Ḍamm, alḍamm}{\Go{rk-de-20}{20}}
\IxMain{ḍarūrijj}{\Go{rk-de-77}{77}}
\IxMain{daur}{\Go{rk-de-26}{26}, \Go{rk-de-27}{27}, \Go{rk-de-47}{47}}
\IxMain{Deutsche Algebra}{\Go{rk-de-5}{5}, \Go{rk-de-65}{65}}
\IxSub{— Zahlen}{\Go{rk-de-47}{47}}
\IxMain{dhānam}{\Go{rk-de-60}{60}}
\IxMain{Diakritische Punkte}{\Go{rk-de-37}{37}, \Go{rk-de-41}{41}, \Go{rk-de-42}{42}, \Go{rk-de-44}{44}}
\IxMain{differentia}{\Go{rk-de-73}{73}, \Go{rk-de-74}{74}}
\IxMain{digitus}{\Go{rk-de-80}{80}}
\IxMain{ḍilʿ, aḍlāʿ}{\Go{rk-de-67}{67}, \Go{rk-de-69}{69}, \Go{rk-de-108}{108}}
\IxMain{Ding}{\Go{rk-de-56}{56}}
\IxMain{\Gr{διπλασιασμὸς τοῦ ζατρικίου}}{\Go{rk-de-45}{45}}
\IxMain{Dirhem, dirham}{\Go{rk-de-9}{9}, \Go{rk-de-52}{52}, \Go{rk-de-53}{53}, \Go{rk-de-58}{58}, \Go{rk-de-60}{60}, \Go{rk-de-65}{65}}
\IxMain{dispersio}{\Go{rk-de-15}{15}}
\IxMain{dissolutio}{\Go{rk-de-17}{17}}
\IxMain{Division}{\Go{rk-de-12}{12}, \Go{rk-de-20}{20}, \Go{rk-de-25}{25}}
\IxMain{divisor}{\Go{rk-de-22}{22}}
\IxMain{Dīwānīziffern}{\Go{rk-de-41}{41}}
\IxMain{djebr, aldjebr}{\Go{rk-de-11}{11}, \Go{rk-de-12}{12}}
\IxMain{\Gr{δραχμή}}{\Go{rk-de-60}{60}}
\IxMain{dragma}{\Go{rk-de-59}{59}, \Go{rk-de-61}{61}, \Go{rk-de-101}{101}}
\IxMain{dschebr (s. a. alǵabr)}{\Go{rk-de-10}{10}}
\IxMain{Dual}{\Go{rk-de-11}{11}, \Go{rk-de-76}{76}}
\IxMain{duo modi}{\Go{rk-de-100}{100}}
\IxMain{Durchmesser}{\Go{rk-de-106}{106}}
\IxMain{\Gr{δύναμις}}{\Go{rk-de-35}{35}, \Go{rk-de-61}{61}, \Go{rk-de-68}{68}, \Go{rk-de-69}{69}}
\IxMain{\Gr{δυναμοδύναμις}}{\Go{rk-de-68}{68}}
\IxMain{\Gr{δυναμόκυβος}}{\Go{rk-de-68}{68}, \Go{rk-de-69}{69}}
\IxMain{\Gr{δυναμοστόν}}{\Go{rk-de-69}{69}}
\IxGap
\IxMain{\Gr{Εἶδος}, \Gr{εἴδη}}{\Go{rk-de-11}{11}, \Go{rk-de-60}{60}}
\IxMain{Eigenschaften der Zahl}{\Go{rk-de-91}{91}}
\IxMain{Einheit, Eins}{\Go{rk-de-35}{35}, \Go{rk-de-71}{71}, \Go{rk-de-72}{72}}
\IxMain{Einrichten}{\Go{rk-de-10}{10}, \Go{rk-de-11}{11}, \Go{rk-de-14}{14}}
\IxMain{elchal}{\Go{rk-de-82}{82}}
\IxMain{elchelif}{\Go{rk-de-82}{82}}
\IxMain{Elementarer Charakter der Algebra des M. b. Mūsā}{\Go{rk-de-29}{29}, \Go{rk-de-30}{30}, \Go{rk-de-70}{70}, \Go{rk-de-104}{104}, \Go{rk-de-109}{109}}
\IxMain{elewiul etc.}{\Go{rk-de-83}{83}}
\IxMain{elfazial}{\Go{rk-de-82}{82}}
\IxMain{elmechel}{\Go{rk-de-82}{82}}
\IxMain{eltermen}{\Go{rk-de-82}{82}}
\IxMain{Entschädigung}{\Go{rk-de-27}{27}}
\IxMain{Erbrecht, Erbteilungswissenschaft}{\Go{rk-de-6}{6}, \Go{rk-de-7}{7}, \Go{rk-de-49}{49}, \Go{rk-de-52}{52}}
\IxMain{Erbteilungsaufgaben}{\Go{rk-de-5}{5}, \Go{rk-de-6}{6}, \Go{rk-de-7}{7}, \Go{rk-de-23}{23}, \Go{rk-de-26}{26}, \Go{rk-de-27}{27}, \Go{rk-de-47}{47}–\Go{rk-de-51}{51}, \Go{rk-de-57}{57}, \Go{rk-de-58}{58}, \Go{rk-de-61}{61}, \Go{rk-de-110}{110}}
\IxMain{Erdkarte}{\Go{rk-de-112}{112}}
\IxMain{Ergänzung und Ausgleichung}{\Go{rk-de-5}{5}, \Go{rk-de-7}{7}–\Go{rk-de-14}{14}, \Go{rk-de-49}{49}}
\IxMain{Erniedrigung}{\Go{rk-de-12}{12}}
\IxMain{escebeha}{\Go{rk-de-83}{83}}
\IxMain{escendeliza etc.}{\Go{rk-de-83}{83}}
\IxMain{Essenz der Rechenkunst}{\emph{s.} Behā eddīn}
\IxMain{ʿeštīn}{\Go{rk-de-84}{84}}
\IxMain{ethehiaser etc.}{\Go{rk-de-83}{83}}
\IxMain{ethemina}{\Go{rk-de-83}{83}}
\IxMain{ethezzea}{\Go{rk-de-83}{83}}
\IxMain{Etwas}{\Go{rk-de-8}{8}, \Go{rk-de-9}{9}, \Go{rk-de-56}{56}, \Go{rk-de-57}{57}, \Go{rk-de-58}{58}, \Go{rk-de-66}{66}, \Go{rk-de-108}{108}, \Go{rk-de-110}{110}}
\IxMain{Euklidkommentar}{\Go{rk-de-17}{17}}
\IxMain{\Gr{εὐθεῖα}}{\Go{rk-de-106}{106}}
\IxGap
\IxMain{Fachleute}{\Go{rk-de-36}{36}, \Go{rk-de-70}{70}, \Go{rk-de-111}{111}}
\IxMain{Faksimiletafel}{\Go{rk-de-90}{90}}
\IxMain{Fallort des Lotes etc.}{\Go{rk-de-108}{108}, \Go{rk-de-109}{109}}
\IxMain{farāʾiḍ}{\Go{rk-de-6}{6}, \Go{rk-de-22}{22}}
\IxMain{Farben}{\Go{rk-de-61}{61}}
\IxMain{Fihrist}{\Go{rk-de-15}{15}, \Go{rk-de-22}{22}, \Go{rk-de-29}{29}, \Go{rk-de-41}{41}, \Go{rk-de-42}{42}, \Go{rk-de-43}{43}, \Go{rk-de-47}{47}, \Go{rk-de-48}{48}}
\IxMain{Fläche des Bogens}{\Go{rk-de-106}{106}}
\IxMain{Flügel des Raben}{\Go{rk-de-86}{86}}
\IxMain{Frankenreich}{\Go{rk-de-81}{81}}
\IxMain{Freilassung i. d. Krankheit}{\Go{rk-de-26}{26}, \Go{rk-de-110}{110}}
\IxGap
\IxMain{Ǵabara}{\Go{rk-de-13}{13}}
\IxMain{ǵabr}{\emph{s.} alǵabr}
\IxMain{ǵamaʿa}{\Go{rk-de-16}{16}, \Go{rk-de-50}{50}}
\IxMain{ǵamʿ, alǵamʿ}{\Go{rk-de-15}{15}, \Go{rk-de-16}{16}, \Go{rk-de-17}{17}, \Go{rk-de-19}{19}, \Go{rk-de-20}{20}, \Go{rk-de-21}{21}, \Go{rk-de-25}{25}, \Go{rk-de-50}{50}}
\IxMain{ǵanāḥ alġurāb}{\Go{rk-de-86}{86}}
\IxMain{ganamalgurab}{\Go{rk-de-86}{86}}
\IxMain{geber}{\Go{rk-de-82}{82}}
\IxMain{ǵebr et mokabalah}{\Go{rk-de-29}{29}}
\IxMain{Gegenüberstellung}{\Go{rk-de-7}{7}, \Go{rk-de-35}{35}, \Go{rk-de-111}{111}}
\IxMain{Geld, Geldsumme}{\Go{rk-de-50}{50}, \Go{rk-de-56}{56}}
\IxMain{Geldsteuer}{\Go{rk-de-39}{39}}
\IxMain{Gelenkzahl}{\Go{rk-de-81}{81}}
\IxMain{Geographen}{\Go{rk-de-85}{85}, \Go{rk-de-111}{111}}
\IxMain{Geographische Tabellen}{\Go{rk-de-111}{111}, \Go{rk-de-112}{112}}
\IxMain{\Gr{γεωγραφικὴ ὑφήγησις}}{\Go{rk-de-112}{112}}
\IxMain{Geometer}{\Go{rk-de-13}{13}, \Go{rk-de-69}{69}}
\IxMain{Geometrische Beweise für Auflösung der quadr. Gl.}{\Go{rk-de-24}{24}, \Go{rk-de-25}{25}, \Go{rk-de-61}{61}, \Go{rk-de-67}{67}, \Go{rk-de-69}{69}}
\IxMain{Geometrischer Abschnitt der Algebra}{\Go{rk-de-6}{6}, \Go{rk-de-9}{9}, \Go{rk-de-23}{23}, \Go{rk-de-24}{24}, \Go{rk-de-26}{26}, \Go{rk-de-27}{27}, \Go{rk-de-35}{35}, \Go{rk-de-103}{103}–\Go{rk-de-109}{109}}
\IxMain{Geometrisches Bild der Potenz}{\Go{rk-de-68}{68}}
\IxMain{Geschäftsrechnungen}{\Go{rk-de-5}{5}, \Go{rk-de-7}{7}, \Go{rk-de-10}{10}, \Go{rk-de-25}{25}, \Go{rk-de-27}{27}, \Go{rk-de-48}{48}, \Go{rk-de-49}{49}}
\IxMain{Geschätztes, Gewertetes}{\Go{rk-de-99}{99}}
\IxMain{Ghassanidenreich}{\Go{rk-de-37}{37}}
\IxMain{ǵiḏr, ǵuḏūr}{\Go{rk-de-8}{8}, \Go{rk-de-62}{62}–\Go{rk-de-69}{69}}
\IxMain{Gleichungen}{\Go{rk-de-7}{7}–\Go{rk-de-13}{13}, \Go{rk-de-16}{16}, \Go{rk-de-22}{22}, \Go{rk-de-24}{24}, \Go{rk-de-28}{28}, \Go{rk-de-33}{33}, \Go{rk-de-49}{49}}
\IxMain{Gleichungen der Planeten}{\Go{rk-de-112}{112}}
\IxMain{Glied, Gliedzahl}{\Go{rk-de-74}{74}, \Go{rk-de-76}{76}, \Go{rk-de-79}{79}, \Go{rk-de-80}{80}}
\IxMain{Ġobārziffern}{\Go{rk-de-43}{43}}
\IxMain{Griechen}{\Go{rk-de-3}{3}, \Go{rk-de-10}{10}, \Go{rk-de-27}{27}, \Go{rk-de-28}{28}, \Go{rk-de-30}{30}, \Go{rk-de-35}{35}–\Go{rk-de-39}{39}, \Go{rk-de-41}{41}, \Go{rk-de-44}{44}, \Go{rk-de-60}{60}, \Go{rk-de-70}{70}, \Go{rk-de-103}{103}, \Go{rk-de-104}{104}, \Go{rk-de-113}{113}, \Go{rk-de-114}{114}}
\IxMain{Griechische Algebra}{\Go{rk-de-7}{7}, \Go{rk-de-11}{11}, \Go{rk-de-28}{28}, \Go{rk-de-29}{29}, \Go{rk-de-33}{33}, \Go{rk-de-70}{70}}
\IxSub{— Anthologie}{\Go{rk-de-61}{61}}
\IxSub{— Astrologie und Astronomie}{\Go{rk-de-28}{28}}
\IxSub{— Studien der Syrer}{\Go{rk-de-46}{46}}
\IxSub{— Terminologie}{\Go{rk-de-11}{11}, \Go{rk-de-60}{60}, \Go{rk-de-68}{68}, \Go{rk-de-69}{69}, \Go{rk-de-106}{106}}
\IxSub{— Zahlbuchstaben}{\Go{rk-de-38}{38}, \Go{rk-de-39}{39}, \Go{rk-de-40}{40}, \Go{rk-de-45}{45}}
\IxMain{Grundwörter}{\Go{rk-de-75}{75}, \Go{rk-de-76}{76}}
\IxMain{Gut, Güter}{\Go{rk-de-50}{50}}
\IxMain{\Gr{γυνή}}{\Go{rk-de-84}{84}}
\IxGap
\IxMain{Ḥaṭṭ, elḥaṭṭ}{\Go{rk-de-12}{12}, \Go{rk-de-21}{21}}
\IxMain{hau}{\Go{rk-de-35}{35}}
\IxMain{Hebräische Bruchzahlen}{\Go{rk-de-55}{55}}
\IxSub{— Schrift}{\Go{rk-de-43}{43}}
\IxSub{— Zahlbuchstaben}{\Go{rk-de-41}{41}, \Go{rk-de-43}{43}}
\IxMain{Heronisches Dreieck}{\Go{rk-de-108}{108}}
\IxMain{Hindu}{\emph{s.} Inder}
\IxMain{ḥisāb aldaur}{\Go{rk-de-26}{26}, \Go{rk-de-47}{47}, \Go{rk-de-48}{48}}
\IxMain{ḥisāb alǵabr etc.}{\Go{rk-de-5}{5}, \Go{rk-de-8}{8}}
\IxMain{ḥisāb alhind, alhisāb alhindī}{\Go{rk-de-19}{19}, \Go{rk-de-47}{47}}
\IxMain{Höhe des Dreiecks}{\Go{rk-de-108}{108}}
\IxMain{ḫums}{\Go{rk-de-44}{44}}
\IxMain{hototalzagad etc.}{\Go{rk-de-82}{82}, \Go{rk-de-83}{83}}
\IxMain{ḫuṭūṭ alsāʿāt}{\Go{rk-de-83}{83}}
\IxGap
\IxMain{Icchā}{\Go{rk-de-94}{94}, \Go{rk-de-96}{96}, \Go{rk-de-98}{98}}
\IxMain{icchāpala}{\Go{rk-de-94}{94}, \Go{rk-de-96}{96}, \Go{rk-de-98}{98}}
\IxMain{igin etc.}{\Go{rk-de-83}{83}, \Go{rk-de-84}{84}, \Go{rk-de-88}{88}, \Go{rk-de-89}{89}, \Go{rk-de-92}{92}}
\IxMain{ikmāl}{\Go{rk-de-9}{9}, \Go{rk-de-11}{11}, \Go{rk-de-13}{13}, \Go{rk-de-53}{53}}
\IxMain{ʿilm alfarāʾiḍ}{\Go{rk-de-6}{6}, \Go{rk-de-22}{22}, \Go{rk-de-48}{48}}
\IxMain{Inder}{\Go{rk-de-3}{3}, \Go{rk-de-10}{10}, \Go{rk-de-27}{27}–\Go{rk-de-30}{30}, \Go{rk-de-34}{34}, \Go{rk-de-43}{43}, \Go{rk-de-46}{46}, \Go{rk-de-47}{47}, \Go{rk-de-60}{60}, \Go{rk-de-68}{68}, \Go{rk-de-69}{69}, \Go{rk-de-70}{70}, \Go{rk-de-73}{73}, \Go{rk-de-93}{93}, \Go{rk-de-103}{103}}
\IxMain{Indische Astronomie}{\Go{rk-de-28}{28}, \Go{rk-de-111}{111}, \Go{rk-de-112}{112}}
\IxSub{— Mathematik, insbes. Algebra und Rechenkunst}{\Go{rk-de-6}{6}, \Go{rk-de-18}{18}, \Go{rk-de-19}{19}, \Go{rk-de-27}{27}–\Go{rk-de-35}{35}, \Go{rk-de-70}{70}, \Go{rk-de-74}{74}, \Go{rk-de-93}{93}, \Go{rk-de-109}{109}, \Go{rk-de-113}{113}}
\IxSub{— Zahlzeichen}{\Go{rk-de-18}{18}, \Go{rk-de-19}{19}, \Go{rk-de-30}{30}, \Go{rk-de-37}{37}, \Go{rk-de-41}{41}, \Go{rk-de-42}{42}, \Go{rk-de-43}{43}, \Go{rk-de-45}{45}, \Go{rk-de-47}{47}, \Go{rk-de-75}{75}, \Go{rk-de-78}{78}, \Go{rk-de-89}{89}, \Go{rk-de-91}{91}, \Go{rk-de-104}{104}}
\IxMain{inversely proportionate}{\Go{rk-de-97}{97}, \Go{rk-de-98}{98}}
\IxMain{irandu}{\Go{rk-de-84}{84}}
\IxMain{Irgend ein Ding}{\Go{rk-de-56}{56}}
\IxMain{Islam}{\Go{rk-de-36}{36}–\Go{rk-de-38}{38}, \Go{rk-de-47}{47}}
\IxMain{istiḫrāǵāt alǵabr}{\Go{rk-de-13}{13}}
\IxMain{istiṯnā}{\Go{rk-de-13}{13}}
\IxMain{itmām}{\Go{rk-de-9}{9}, \Go{rk-de-82}{82}}
\IxMain{izālah}{\Go{rk-de-20}{20}}
\IxGap
\IxMain{Jahreszahlen}{\Go{rk-de-39}{39}}
\IxMain{Juden}{\Go{rk-de-3}{3}, \Go{rk-de-45}{45}}
\IxMain{Juppitertempel}{\Go{rk-de-60}{60}}
\IxMain{Juristen}{\Go{rk-de-49}{49}}
\IxMain{Juristische Arithmetik}{\Go{rk-de-7}{7}}
\IxGap
\IxMain{Ḳābala}{\Go{rk-de-11}{11}}
\IxMain{ḳābil bihi}{\Go{rk-de-9}{9}}
\IxMain{ḳafīz}{\Go{rk-de-101}{101}}
\IxMain{Kalifen}{\Go{rk-de-29}{29}, \Go{rk-de-39}{39}, \Go{rk-de-103}{103}}
\IxMain{\Gr{καλότης}}{\Go{rk-de-84}{84}}
\IxMain{Kapital}{\Go{rk-de-50}{50}}
\IxMain{Kapitel der Algebra}{\Go{rk-de-24}{24} ff.}
\IxSub{— der Messung}{\Go{rk-de-26}{26}, \Go{rk-de-35}{35}, \Go{rk-de-103}{103} ff.}
\IxSub{— von den Geschäften}{\Go{rk-de-26}{26}, \Go{rk-de-92}{92} ff.}
\IxMain{ḳasama}{\Go{rk-de-17}{17}}
\IxMain{\Gr{κάθετος τμήματος κύκλου}}{\Go{rk-de-106}{106}}
\IxMain{ḳaus}{\Go{rk-de-106}{106}}
\IxMain{ḳijāsu ḳaulihi}{\Go{rk-de-23}{23}}
\IxMain{kitāb alfihrist}{\emph{s.} Fihrist}
\IxSub{— alǵabr walmuḳābalah}{\Go{rk-de-5}{5}, \Go{rk-de-27}{27}, \Go{rk-de-47}{47}, \Go{rk-de-48}{48}}
\IxSub{— alǵamʿ waltafrīḳ}{\Go{rk-de-14}{14}, \Go{rk-de-15}{15}, \Go{rk-de-16}{16}, \Go{rk-de-18}{18}, \Go{rk-de-19}{19}, \Go{rk-de-22}{22}, \Go{rk-de-47}{47}}
\IxSub{— alḫaṭāʾain}{\Go{rk-de-22}{22}}
\IxSub{— alḥisāb alhindī}{\Go{rk-de-19}{19}}
\IxSub{— altakmilah}{\Go{rk-de-48}{48}}
\IxSub{— altalḫīṣ fī ʿilm alfarāʾiḍ}{\Go{rk-de-48}{48}}
\IxSub{— alwaṣājā}{\Go{rk-de-47}{47}, \Go{rk-de-48}{48}}
\IxSub{— alzijādah walnuḳṣān}{\Go{rk-de-15}{15}}
\IxSub{— ḥisāb aldaur}{\Go{rk-de-47}{47}, \Go{rk-de-48}{48}}
\IxSub{— nawādir alǵabr}{\Go{rk-de-47}{47}}
\IxSub{— ṣūrat alarḍ}{\Go{rk-de-112}{112}}
\IxMain{Klammerrechnung}{\Go{rk-de-17}{17}}
\IxMain{Knoten}{\Go{rk-de-80}{80}}
\IxMain{Kollationieren}{\Go{rk-de-11}{11}}
\IxMain{Kompensation}{\Go{rk-de-11}{11}}
\IxMain{Koptische Zahlzeichen}{\Go{rk-de-40}{40}}
\IxMain{Koran}{\Go{rk-de-49}{49}, \Go{rk-de-50}{50}, \Go{rk-de-52}{52}, \Go{rk-de-56}{56}}
\IxMain{Kreisabschnitt}{\Go{rk-de-107}{107}}
\IxMain{Kreiszahl}{\Go{rk-de-91}{91}}
\IxMain{Kufische Schrift}{\Go{rk-de-37}{37}}
\IxMain{\Gr{κύβος}}{\Go{rk-de-68}{68}}
\IxMain{\Gr{κυβόκυβος}}{\Go{rk-de-68}{68}, \Go{rk-de-69}{69}}
\IxMain{\Gr{κυβοστόν}}{\Go{rk-de-69}{69}}
\IxGap
\IxMain{Längenbezeichnungen}{\Go{rk-de-104}{104}}
\IxMain{Lateinische Merkverse}{\Go{rk-de-91}{91}, \Go{rk-de-92}{92}}
\IxSub{— Übersetzungen}{\Go{rk-de-65}{65}, \Go{rk-de-80}{80}, \Go{rk-de-81}{81}}
\IxMain{liber abbaci}{\Go{rk-de-47}{47}}
\IxMain{liber augmenti et diminutionis}{\Go{rk-de-14}{14}, \Go{rk-de-15}{15}, \Go{rk-de-22}{22}, \Go{rk-de-30}{30}, \Go{rk-de-59}{59}}
\IxMain{\Gr{λογιστική}}{\Go{rk-de-45}{45}, \Go{rk-de-93}{93}}
\IxGap
\IxMain{Männer der Zahl}{\Go{rk-de-79}{79}}
\IxMain{mafhūmah}{\Go{rk-de-55}{55}}
\IxMain{maǵmūʿ}{\Go{rk-de-17}{17}}
\IxMain{māl, amwāl}{\Go{rk-de-8}{8}, \Go{rk-de-9}{9}, \Go{rk-de-47}{47}, \Go{rk-de-50}{50}, \Go{rk-de-54}{54}, \Go{rk-de-56}{56}, \Go{rk-de-58}{58}, \Go{rk-de-60}{60}–\Go{rk-de-67}{67}, \Go{rk-de-69}{69}, \Go{rk-de-82}{82}, \Go{rk-de-108}{108}}
\IxMain{\Gr{μάντις}}{\Go{rk-de-45}{45}, \Go{rk-de-93}{93}}
\IxMain{marātib}{\Go{rk-de-55}{55}, \Go{rk-de-76}{76}}
\IxMain{masḳiṭ alḥaǵar}{\Go{rk-de-108}{108}, \Go{rk-de-109}{109}}
\IxMain{Maßeinheit}{\Go{rk-de-104}{104}}
\IxMain{Mathematische Methode}{\Go{rk-de-34}{34}, \Go{rk-de-48}{48}}
\IxMain{mathesis forensis}{\Go{rk-de-7}{7}}
\IxMain{mauḍūʿah}{\Go{rk-de-55}{55}, \Go{rk-de-77}{77}}
\IxMain{Mekka und Medina}{\Go{rk-de-37}{37}}
\IxMain{\Gr{μέρη}}{\Go{rk-de-69}{69}}
\IxMain{\Gr{μέθοδος ἀναλυτική}}{\Go{rk-de-17}{17}}
\IxSub{— \Gr{πολιτικῶν λογαριασμῶν}}{\Go{rk-de-102}{102}}
\IxSub{— \Gr{συνθετική}}{\Go{rk-de-17}{17}}
\IxSub{— \Gr{τῶν τριῶν}}{\Go{rk-de-93}{93}}
\IxMain{miḳdār}{\Go{rk-de-14}{14}}
\IxMain{Milet}{\Go{rk-de-41}{41}}
\IxMain{Million}{\Go{rk-de-44}{44}}
\IxMain{Mondstationen}{\Go{rk-de-86}{86}}
\IxMain{mubhamah}{\Go{rk-de-55}{55}}
\IxMain{muḍāfah}{\Go{rk-de-55}{55}}
\IxMain{Muhammedaner}{\Go{rk-de-6}{6}, \Go{rk-de-27}{27}, \Go{rk-de-36}{36}, \Go{rk-de-52}{52}}
\IxMain{muḳābalah}{\emph{s.} almuḳābalah}
\IxMain{mūla}{\Go{rk-de-68}{68}}
\IxMain{Multiplikation}{\Go{rk-de-12}{12}, \Go{rk-de-13}{13}, \Go{rk-de-20}{20}, \Go{rk-de-25}{25}, \Go{rk-de-69}{69}}
\IxMain{muṇru}{\Go{rk-de-84}{84}}
\IxMain{murakkabah}{\Go{rk-de-76}{76}}
\IxMain{muštaḳḳah}{\Go{rk-de-55}{55}, \Go{rk-de-76}{76}}
\IxMain{Musterbeispiele}{\Go{rk-de-49}{49}, \Go{rk-de-52}{52}}
\IxGap
\IxMain{Naḳaṣa}{\Go{rk-de-20}{20}}
\IxMain{Namen der Einer}{\Go{rk-de-84}{84}}
\IxMain{naṣīb}{\Go{rk-de-52}{52}}
\IxMain{Negatives Glied}{\Go{rk-de-10}{10}, \Go{rk-de-13}{13}}
\IxMain{Neskhī}{\Go{rk-de-37}{37}}
\IxMain{Neun Zeichen}{\Go{rk-de-41}{41}–\Go{rk-de-46}{46}}
\IxMain{Neupythagoreer}{\Go{rk-de-35}{35}, \Go{rk-de-45}{45}, \Go{rk-de-72}{72}, \Go{rk-de-77}{77}, \Go{rk-de-78}{78}, \Go{rk-de-79}{79}, \Go{rk-de-84}{84}, \Go{rk-de-85}{85}, \Go{rk-de-114}{114}}
\IxMain{nisbah}{\Go{rk-de-102}{102}}
\IxMain{Nisbe}{\Go{rk-de-4}{4}}
\IxMain{nodi}{\Go{rk-de-80}{80}}
\IxMain{Normalformen}{\Go{rk-de-8}{8}, \Go{rk-de-12}{12}}
\IxMain{Notare}{\Go{rk-de-49}{49}, \Go{rk-de-52}{52}}
\IxMain{nuḳṣān}{\Go{rk-de-15}{15}, \Go{rk-de-17}{17}, \Go{rk-de-20}{20}, \Go{rk-de-25}{25}}
\IxMain{Null}{\Go{rk-de-41}{41}, \Go{rk-de-43}{43}, \Go{rk-de-45}{45}, \Go{rk-de-46}{46}, \Go{rk-de-84}{84}, \Go{rk-de-89}{89}, \Go{rk-de-90}{90}}
\IxMain{numeratio divinationis}{\Go{rk-de-15}{15}}
\IxMain{numerus absolutus}{\Go{rk-de-8}{8}}
\IxSub{— oppositus}{\Go{rk-de-100}{100}, \Go{rk-de-101}{101}}
\IxMain{numerus radicatus}{\Go{rk-de-69}{69}}
\IxSub{— simplex}{\Go{rk-de-8}{8}}
\IxSub{— beatificus}{\Go{rk-de-92}{92}, \Go{rk-de-114}{114}}
\IxGap
\IxMain{Operationen, algebraische}{\Go{rk-de-6}{6}, \Go{rk-de-8}{8}, \Go{rk-de-10}{10}, \Go{rk-de-11}{11}, \Go{rk-de-12}{12}, \Go{rk-de-14}{14}, \Go{rk-de-18}{18}, \Go{rk-de-32}{32}, \Go{rk-de-53}{53}}
\IxMain{Opposition}{\Go{rk-de-7}{7}, \Go{rk-de-11}{11}, \Go{rk-de-98}{98}}
\IxMain{\Gr{ὁρμή}}{\Go{rk-de-84}{84}}
\IxMain{ormis etc.}{\Go{rk-de-83}{83}, \Go{rk-de-84}{84}, \Go{rk-de-88}{88}, \Go{rk-de-89}{89}, \Go{rk-de-90}{90}, \Go{rk-de-92}{92}}
\IxGap
\IxMain{Palimpsest}{\Go{rk-de-40}{40}}
\IxMain{Papyri}{\Go{rk-de-37}{37}, \Go{rk-de-38}{38}, \Go{rk-de-40}{40}, \Go{rk-de-46}{46}}
\IxMain{Parallelogramm}{\Go{rk-de-107}{107}}
\IxMain{Pehlevi}{\Go{rk-de-33}{33}}
\IxMain{\Gr{περιφέρεια}}{\Go{rk-de-106}{106}}
\IxMain{Perser}{\Go{rk-de-3}{3}, \Go{rk-de-32}{32}, \Go{rk-de-33}{33}, \Go{rk-de-36}{36}, \Go{rk-de-111}{111}, \Go{rk-de-112}{112}}
\IxMain{Persische Schrift}{\Go{rk-de-43}{43}}
\IxSub{— Sprache}{\Go{rk-de-4}{4}}
\IxSub{— Zahlwörter}{\Go{rk-de-43}{43}}
\IxMain{Petra}{\Go{rk-de-37}{37}}
\IxMain{Pfeil}{\Go{rk-de-106}{106}}
\IxMain{phalam}{\Go{rk-de-94}{94}, \Go{rk-de-96}{96}, \Go{rk-de-98}{98}}
\IxMain{\Gr{πλευρά}}{\Go{rk-de-67}{67}, \Go{rk-de-68}{68}}
\IxMain{Politische Arithmetik}{\Go{rk-de-93}{93}}
\IxMain{potentia}{\Go{rk-de-61}{61}}
\IxMain{Potenz}{\Go{rk-de-61}{61}, \Go{rk-de-63}{63}, \Go{rk-de-69}{69}}
\IxMain{Potenzen von Tausend}{\Go{rk-de-44}{44}}
\IxSub{— von Zehntausend}{\Go{rk-de-44}{44}}
\IxMain{prāmana}{\Go{rk-de-94}{94}, \Go{rk-de-96}{96}, \Go{rk-de-98}{98}}
\IxMain{Projektionen}{\Go{rk-de-109}{109}}
\IxMain{Proportionen}{\Go{rk-de-101}{101}, \Go{rk-de-102}{102}}
\IxMain{\Gr{προσθεῖναι}}{\Go{rk-de-11}{11}}
\IxMain{\Gr{ψῆφος}}{\Go{rk-de-89}{89}}
\IxMain{Pyramidenstumpf}{\Go{rk-de-109}{109}}
\IxMain{Pythagoreer}{\emph{s.} Neupythagoreer}
\IxMain{Pythagoreischer Lehrsatz}{\Go{rk-de-103}{103}}
\IxGap
\IxMain{Qennešrīn}{\Go{rk-de-46}{46}}
\IxMain{Quadrat der Unbekannten}{\Go{rk-de-35}{35}, \Go{rk-de-54}{54}, \Go{rk-de-59}{59}, \Go{rk-de-63}{63}, \Go{rk-de-64}{64}, \Go{rk-de-67}{67}, \Go{rk-de-69}{69}}
\IxMain{Quadrat einer Zahl}{\Go{rk-de-64}{64}, \Go{rk-de-69}{69}, \Go{rk-de-91}{91}}
\IxMain{Quadratische Gleichungen}{\Go{rk-de-24}{24}, \Go{rk-de-28}{28}, \Go{rk-de-49}{49}, \Go{rk-de-60}{60}, \Go{rk-de-61}{61}, \Go{rk-de-67}{67}}
\IxMain{Quadratseite}{\Go{rk-de-66}{66}–\Go{rk-de-69}{69}}
\IxMain{Quadratwurzel}{\Go{rk-de-63}{63}, \Go{rk-de-65}{65}, \Go{rk-de-68}{68}}
\IxMain{quantity}{\Go{rk-de-67}{67}}
\IxMain{quantum tantum}{\Go{rk-de-60}{60}}
\IxMain{Quellen}{\Go{rk-de-3}{3}, \Go{rk-de-5}{5}, \Go{rk-de-7}{7}, \Go{rk-de-10}{10}, \Go{rk-de-23}{23}, \Go{rk-de-27}{27}, \Go{rk-de-28}{28}, \Go{rk-de-32}{32}, \Go{rk-de-35}{35}, \Go{rk-de-36}{36}, \Go{rk-de-52}{52}, \Go{rk-de-70}{70}, \Go{rk-de-103}{103}, \Go{rk-de-104}{104}, \Go{rk-de-112}{112}}
\IxMain{quimas}{\Go{rk-de-83}{83}, \Go{rk-de-88}{88}, \Go{rk-de-89}{89}, \Go{rk-de-90}{90}, \Go{rk-de-92}{92}}
\IxGap
\IxMain{Radix}{\Go{rk-de-68}{68}}
\IxMain{Rangstufen der Zahlen}{\Go{rk-de-55}{55}, \Go{rk-de-76}{76}, \Go{rk-de-77}{77}, \Go{rk-de-78}{78}}
\IxMain{Raute}{\Go{rk-de-105}{105}, \Go{rk-de-107}{107}}
\IxMain{Rechenkunst}{\Go{rk-de-16}{16}, \Go{rk-de-18}{18}, \Go{rk-de-19}{19}, \Go{rk-de-20}{20}, \Go{rk-de-22}{22}, \Go{rk-de-46}{46}, \Go{rk-de-47}{47}, \Go{rk-de-48}{48}, \Go{rk-de-73}{73}}
\IxMain{Rechtsgelehrte, Rechtswissenschaft}{\Go{rk-de-22}{22}, \Go{rk-de-47}{47}, \Go{rk-de-49}{49}}
\IxMain{Reduktion}{\Go{rk-de-7}{7}, \Go{rk-de-8}{8}, \Go{rk-de-9}{9}}
\IxMain{Regel de tri}{\Go{rk-de-35}{35}, \Go{rk-de-45}{45}, \Go{rk-de-49}{49}, \Go{rk-de-93}{93}–\Go{rk-de-102}{102}, \Go{rk-de-104}{104}}
\IxSub{— der zwei Fehler}{\Go{rk-de-15}{15}, \Go{rk-de-16}{16}, \Go{rk-de-22}{22}}
\IxSub{— der zwei Wagschalen}{\Go{rk-de-15}{15}}
\IxMain{regula elchatayn}{\Go{rk-de-15}{15}}
\IxSub{— infusa}{\Go{rk-de-21}{21}}
\IxSub{— inversa}{\Go{rk-de-21}{21}}
\IxSub{— sermonis}{\Go{rk-de-21}{21}, \Go{rk-de-22}{22}, \Go{rk-de-99}{99}}
\IxMain{res}{\Go{rk-de-59}{59}, \Go{rk-de-67}{67}}
\IxMain{restauratio et oppositio}{\Go{rk-de-7}{7}}
\IxMain{restoring and comparing}{\Go{rk-de-7}{7}}
\IxMain{\Gr{ῥητός}}{\Go{rk-de-64}{64}}
\IxMain{\Gr{ῥίζη}}{\Go{rk-de-35}{35}, \Go{rk-de-68}{68}}
\IxMain{Rhombus}{\Go{rk-de-105}{105}}
\IxMain{Rinderproblem}{\Go{rk-de-61}{61}}
\IxMain{Rippen}{\Go{rk-de-67}{67}}
\IxMain{Römische Zahlzeichen}{\Go{rk-de-42}{42}, \Go{rk-de-47}{47}, \Go{rk-de-75}{75}}
\IxMain{root}{\Go{rk-de-62}{62}, \Go{rk-de-63}{63}}
\IxMain{rules of thumb}{\Go{rk-de-33}{33}}
\IxMain{rūpaka, rūpa}{\Go{rk-de-60}{60}}
\IxGap
\IxMain{Sache}{\Go{rk-de-35}{35}}
\IxMain{sahm}{\Go{rk-de-52}{52}, \Go{rk-de-106}{106}}
\IxMain{Sammlung Erzherzog Rainer}{\Go{rk-de-37}{37}, \Go{rk-de-38}{38}}
\IxMain{Sammlung — Zerstreuung}{\Go{rk-de-17}{17}}
\IxMain{Schachaufgabe}{\Go{rk-de-45}{45}}
\IxMain{schaiʾ, šaiʾ}{\Go{rk-de-9}{9}, \Go{rk-de-35}{35}, \Go{rk-de-47}{47}, \Go{rk-de-56}{56}–\Go{rk-de-60}{60}, \Go{rk-de-66}{66}, \Go{rk-de-67}{67}, \Go{rk-de-108}{108}}
\IxMain{Schatzhaus, Schatzkammer}{\Go{rk-de-13}{13}, \Go{rk-de-40}{40}, \Go{rk-de-50}{50}}
\IxMain{Schätzung}{\Go{rk-de-99}{99}}
\IxMain{Schicksalswechsel}{\Go{rk-de-26}{26}, \Go{rk-de-27}{27}}
\IxMain{Sefer ha-mispar}{\Go{rk-de-45}{45}}
\IxMain{Sehne}{\Go{rk-de-106}{106}}
\IxMain{Seiten}{\Go{rk-de-67}{67}, \Go{rk-de-105}{105} (\Go{rk-de-108}{108})}
\IxMain{\Gr{σελήνη}}{\Go{rk-de-84}{84}}
\IxMain{Seligmachende Acht}{\Go{rk-de-92}{92}, \Go{rk-de-114}{114}}
\IxMain{Siddhānta}{\Go{rk-de-111}{111}, \Go{rk-de-112}{112}}
\IxMain{ṣifr}{\Go{rk-de-88}{88}, \Go{rk-de-89}{89}, \Go{rk-de-90}{90}}
\IxMain{Sindhind}{\Go{rk-de-112}{112}}
\IxMain{sipos}{\Go{rk-de-88}{88}, \Go{rk-de-90}{90}}
\IxMain{siriace}{\Go{rk-de-86}{86}}
\IxMain{Siyāq Method}{\Go{rk-de-41}{41}}
\IxMain{Spica}{\Go{rk-de-86}{86}}
\IxMain{square}{\Go{rk-de-54}{54}, \Go{rk-de-62}{62}, \Go{rk-de-63}{63}, \Go{rk-de-67}{67}}
\IxMain{square-root}{\Go{rk-de-62}{62}}
\IxMain{Steuerbeamte}{\Go{rk-de-49}{49}}
\IxMain{Steuerertrag}{\Go{rk-de-50}{50}, \Go{rk-de-56}{56}}
\IxMain{Steuerurkunden}{\Go{rk-de-40}{40}}
\IxMain{Stumme Brüche}{\Go{rk-de-54}{54}, \Go{rk-de-55}{55}, \Go{rk-de-56}{56}}
\IxMain{Stumme Zahl}{\Go{rk-de-55}{55}}
\IxMain{Stundenkreis}{\Go{rk-de-83}{83}}
\IxMain{Stundenlinien}{\Go{rk-de-83}{83}}
\IxMain{substantia}{\Go{rk-de-65}{65}}
\IxMain{Subtraktion}{\Go{rk-de-12}{12}, \Go{rk-de-20}{20}, \Go{rk-de-21}{21}, \Go{rk-de-25}{25}}
\IxMain{Summation}{\Go{rk-de-16}{16}}
\IxMain{surdus}{\Go{rk-de-64}{64}}
\IxMain{\Gr{σύνθεσις}}{\Go{rk-de-22}{22}}
\IxMain{Syrer}{\Go{rk-de-3}{3}, \Go{rk-de-32}{32}, \Go{rk-de-33}{33}, \Go{rk-de-41}{41}, \Go{rk-de-44}{44}, \Go{rk-de-45}{45}, \Go{rk-de-46}{46}, \Go{rk-de-110}{110}}
\IxMain{Syrische Bruchzahlen}{\Go{rk-de-54}{54}}
\IxSub{— Zahlbuchstaben}{\Go{rk-de-41}{41}}
\IxGap
\IxMain{Tabelle der arab. Zahlzeichen}{\Go{rk-de-44}{44}}
\IxMain{tafrīḳ, altafrīḳ}{\Go{rk-de-15}{15}–\Go{rk-de-21}{21}}
\IxMain{Tafeln des Schah}{\Go{rk-de-111}{111}}
\IxMain{tafṣīl}{\Go{rk-de-20}{20}}
\IxMain{taḥlīl}{\Go{rk-de-21}{21}}
\IxMain{taksīr}{\Go{rk-de-106}{106}}
\IxMain{tamām}{\Go{rk-de-108}{108}}
\IxMain{ṭarīḳ altaḥlīl}{\Go{rk-de-17}{17}}
\IxMain{ṭarīḳ altarkīb}{\Go{rk-de-17}{17}}
\IxMain{Tausender}{\Go{rk-de-44}{44}}
\IxMain{Teilung}{\Go{rk-de-25}{25}}
\IxMain{temenias etc.}{\Go{rk-de-83}{83}, \Go{rk-de-88}{88}, \Go{rk-de-89}{89}, \Go{rk-de-90}{90}, \Go{rk-de-92}{92}}
\IxMain{Terminologie}{\Go{rk-de-3}{3}, \Go{rk-de-7}{7}, \Go{rk-de-9}{9}, \Go{rk-de-10}{10}, \Go{rk-de-14}{14}, \Go{rk-de-20}{20}, \Go{rk-de-33}{33}, \Go{rk-de-36}{36}, \Go{rk-de-50}{50}, \Go{rk-de-51}{51}, \Go{rk-de-54}{54}, \Go{rk-de-56}{56}, \Go{rk-de-60}{60}, \Go{rk-de-63}{63}, \Go{rk-de-67}{67}, \Go{rk-de-69}{69}, \Go{rk-de-81}{81}, \Go{rk-de-96}{96}, \Go{rk-de-101}{101}, \Go{rk-de-102}{102}, \Go{rk-de-108}{108}, \Go{rk-de-111}{111}}
\IxMain{Testamente}{\Go{rk-de-26}{26}}
\IxMain{\Gr{τετράγωνος}}{\Go{rk-de-68}{68}, \Go{rk-de-69}{69}}
\IxMain{Textaufgaben}{\Go{rk-de-8}{8}, \Go{rk-de-9}{9}, \Go{rk-de-11}{11}}
\IxMain{Theologumena}{\Go{rk-de-92}{92}}
\IxMain{thuld}{\Go{rk-de-85}{85}}
\IxMain{tisu}{\Go{rk-de-84}{84}}
\IxMain{Titel (der Algebra usw.)}{\Go{rk-de-5}{5}, \Go{rk-de-7}{7}, \Go{rk-de-14}{14}–\Go{rk-de-19}{19}}
\IxMain{trairâçikam}{\Go{rk-de-94}{94}}
\IxMain{Trennung}{\Go{rk-de-17}{17}, \Go{rk-de-19}{19}, \Go{rk-de-20}{20}}
\IxMain{ṯulṯ}{\Go{rk-de-54}{54}}
\IxMain{two notions}{\Go{rk-de-97}{97}, \Go{rk-de-98}{98}}
\IxGap
\IxMain{Übersetzer}{\Go{rk-de-65}{65}, \Go{rk-de-73}{73}, \Go{rk-de-80}{80}, \Go{rk-de-81}{81}, \Go{rk-de-101}{101}}
\IxMain{Übersetzungen}{\Go{rk-de-3}{3}, \Go{rk-de-4}{4}, \Go{rk-de-7}{7}, \Go{rk-de-15}{15}, \Go{rk-de-22}{22}–\Go{rk-de-25}{25}, \Go{rk-de-33}{33}, \Go{rk-de-38}{38}, \Go{rk-de-42}{42}, \Go{rk-de-52}{52}, \Go{rk-de-69}{69}, \Go{rk-de-72}{72}}
\IxMain{ʿuḳūd}{\emph{s.} ʿaḳd}
\IxMain{Umkehrungsverfahren}{\Go{rk-de-21}{21}, \Go{rk-de-22}{22}}
\IxMain{Umschrift arabischer Worte}{\Go{rk-de-4}{4}, \Go{rk-de-8}{8}, \Go{rk-de-88}{88}}
\IxMain{Unbestimmte Analytik}{\Go{rk-de-31}{31}}
\IxMain{unitates}{\Go{rk-de-79}{79}, \Go{rk-de-80}{80}, \Go{rk-de-81}{81}}
\IxMain{Unpaarige Zahl}{\Go{rk-de-91}{91}}
\IxMain{ʿušr}{\Go{rk-de-54}{54}}
\IxGap
\IxMain{Varga}{\Go{rk-de-35}{35}}
\IxMain{Verdoppelung}{\Go{rk-de-20}{20}}
\IxMain{Vereinigung}{\Go{rk-de-16}{16}, \Go{rk-de-17}{17}, \Go{rk-de-19}{19}, \Go{rk-de-20}{20}}
\IxMain{Verfahren mit der angenommenen Zahl}{\Go{rk-de-15}{15}}
\IxMain{Verhältnisse}{\Go{rk-de-101}{101}, \Go{rk-de-102}{102}}
\IxMain{Verheiratung in Krankheit}{\Go{rk-de-26}{26}}
\IxMain{Verminderung}{\Go{rk-de-15}{15}}
\IxMain{Vermögen}{\Go{rk-de-8}{8}, \Go{rk-de-9}{9}, \Go{rk-de-50}{50}, \Go{rk-de-51}{51}, \Go{rk-de-58}{58}, \Go{rk-de-60}{60}, \Go{rk-de-61}{61}}
\IxMain{Vertauschung}{\Go{rk-de-26}{26}}
\IxMain{Vervollständigung}{\Go{rk-de-9}{9}, \Go{rk-de-11}{11}, \Go{rk-de-26}{26}, \Go{rk-de-108}{108}, \Go{rk-de-110}{110}}
\IxMain{Vierecke}{\Go{rk-de-107}{107}, \Go{rk-de-108}{108}}
\IxMain{Viereckszahl}{\Go{rk-de-69}{69}}
\IxMain{Vollkommene Zahl}{\Go{rk-de-91}{91}, \Go{rk-de-92}{92}}
\IxMain{Vollständige Zahl}{\Go{rk-de-91}{91}}
\IxMain{Vorausbezahlung}{\Go{rk-de-27}{27}}
\IxGap
\IxMain{Waḍʿijj}{\Go{rk-de-77}{77}}
\IxMain{Wage der Weisheit}{\Go{rk-de-45}{45}}
\IxMain{watar}{\Go{rk-de-106}{106}}
\IxMain{Wegschaffen von Brüchen}{\Go{rk-de-13}{13}}
\IxMain{Wert}{\Go{rk-de-99}{99}}
\IxMain{Werte von \Gr{π}}{\Go{rk-de-103}{103}, \Go{rk-de-105}{105}}
\IxMain{Wiederherstellung und Gegenüberstellung}{\Go{rk-de-7}{7}, \Go{rk-de-35}{35}, \Go{rk-de-111}{111}}
\IxMain{Wortrechnung}{\Go{rk-de-22}{22}, \Go{rk-de-23}{23}}
\IxMain{Wortschrift der Zahlen}{\Go{rk-de-41}{41}}
\IxMain{Würfel, Würfelzahl}{\Go{rk-de-68}{68}, \Go{rk-de-69}{69}, \Go{rk-de-91}{91}}
\IxMain{Wurzel}{\Go{rk-de-8}{8}, \Go{rk-de-25}{25}, \Go{rk-de-35}{35}, \Go{rk-de-62}{62}, \Go{rk-de-64}{64}, \Go{rk-de-105}{105}}
\IxMain{Wurzel der Zahl}{\Go{rk-de-35}{35}, \Go{rk-de-71}{71}, \Go{rk-de-91}{91}}
\IxGap
\IxMain{Yāvat tāvat}{\Go{rk-de-60}{60}}
\IxMain{\Gr{ὑπάρχοντα}}{\Go{rk-de-60}{60}}
\IxGap
\IxMain{Zahl}{\Go{rk-de-13}{13}, \Go{rk-de-14}{14}, \Go{rk-de-69}{69}, \Go{rk-de-71}{71}}
\IxMain{Zahlbezeichnungen}{\Go{rk-de-36}{36}, \Go{rk-de-114}{114}}
\IxMain{Zahlensystem}{\Go{rk-de-24}{24}, \Go{rk-de-35}{35}, \Go{rk-de-70}{70}–\Go{rk-de-73}{73}}
\IxMain{Zahlgröße}{\Go{rk-de-64}{64}}
\IxMain{Zahlwörter}{\Go{rk-de-75}{75}}
\IxMain{zenis etc.}{\Go{rk-de-83}{83}, \Go{rk-de-88}{88}, \Go{rk-de-89}{89}, \Go{rk-de-90}{90}, \Go{rk-de-92}{92}}
\IxMain{zensus}{\Go{rk-de-65}{65}}
\IxMain{Zerlegung}{\Go{rk-de-17}{17}, \Go{rk-de-20}{20}}
\IxMain{Ziffern im Abendland}{\Go{rk-de-30}{30}, \Go{rk-de-47}{47}, \Go{rk-de-75}{75}}
\IxMain{zijādah}{\Go{rk-de-15}{15}, \Go{rk-de-20}{20}, \Go{rk-de-106}{106}}
\IxMain{Zurückführung}{\Go{rk-de-8}{8}, \Go{rk-de-9}{9}, \Go{rk-de-11}{11}}
\IxMain{Zusammensetzung}{\Go{rk-de-21}{21}}
\IxGap
\end{IxCols}
\ChHead{I2}{\Pg{122}Index II. Eigennamen}{Index II. Eigennamen}{Index II}
{\small\noindent Kleine Varianten in der Umschreibung arabischer Namen sind nicht berücksichtigt; einige Namen sind doppelt angeführt.\par}\smallskip
\begin{IxCols}
\IxMain{ʿAbd al Ḥamīd}{\Go{rk-de-47}{47}}
\IxMain{ʿAbd al Ḳāhir b. Ṭāhir}{\Go{rk-de-48}{48}}
\IxMain{ʿAbdallāh}{\Go{rk-de-39}{39}}
\IxMain{ʿAbdallāh b. Ǵābir}{\Go{rk-de-38}{38}}
\IxMain{ʿAbdalmelik}{\Go{rk-de-39}{39}}
\IxMain{Abraham}{\Go{rk-de-22}{22}}
\IxMain{Abraham ben Ezra}{\Go{rk-de-45}{45}}
\IxMain{Abū Ḥanīfah}{\Go{rk-de-26}{26}, \Go{rk-de-27}{27}, \Go{rk-de-49}{49}, \Go{rk-de-110}{110}, \Go{rk-de-111}{111}}
\IxMain{Abū Kāmil Šuǵāʿ b. Aslam}{\Go{rk-de-16}{16}, \Go{rk-de-22}{22}, \Go{rk-de-47}{47}}
\IxMain{Abu’lwafā}{\Go{rk-de-29}{29}}
\IxMain{Abū Ṣāliḥ}{\Go{rk-de-22}{22}}
\IxMain{Ahlwardt}{\Go{rk-de-48}{48}}
\IxMain{Aḥmad b. Ḥanbal}{\Go{rk-de-49}{49}}
\IxMain{Ajjūb al Baṣrī}{\Go{rk-de-22}{22}}
\IxMain{Ajjūb b. Sulaimān}{\Go{rk-de-22}{22}}
\IxMain{Albērūnī}{\Go{rk-de-34}{34}, \Go{rk-de-45}{45}}
\IxMain{Alchoarismi, Alchwarizmî, Algaurizim, Algoritmi, Alḫwārazmī, Alkhārizmi usw.}{\Go{rk-de-4}{4}, \Go{rk-de-7}{7}, \Go{rk-de-11}{11}, \Go{rk-de-18}{18}, \Go{rk-de-30}{30}, \Go{rk-de-33}{33}, \Go{rk-de-35}{35}, \Go{rk-de-36}{36}, \Go{rk-de-73}{73}, \Go{rk-de-93}{93}, \Go{rk-de-94}{94}, \Go{rk-de-111}{111}, \Go{rk-de-112}{112}}
\IxMain{Alcuin}{\Go{rk-de-81}{81}}
\IxMain{Algebras}{\Go{rk-de-84}{84}}
\IxMain{Algorithmus}{\Go{rk-de-4}{4}}
\IxMain{Alḫāzinī}{\Go{rk-de-45}{45}}
\IxMain{Alkarḫī}{\Go{rk-de-13}{13}, \Go{rk-de-20}{20}, \Go{rk-de-54}{54}, \Go{rk-de-64}{64}, \Go{rk-de-69}{69}}
\IxMain{Almaʾmūn}{\Go{rk-de-29}{29}, \Go{rk-de-46}{46}, \Go{rk-de-112}{112}}
\IxMain{Alwalīd}{\Go{rk-de-39}{39}, \Go{rk-de-114}{114}}
\IxMain{Annadīm}{\Go{rk-de-41}{41}}
\IxMain{Annairīzī}{\Go{rk-de-17}{17}}
\IxMain{Āryabhaṭṭa usw.}{\Go{rk-de-30}{30}, \Go{rk-de-31}{31}, \Go{rk-de-32}{32}, \Go{rk-de-94}{94}}
\IxMain{Athelhard von Bath}{\Go{rk-de-81}{81}, \Go{rk-de-85}{85}}
\IxMain{Averroes}{\Go{rk-de-4}{4}}
\IxGap
\IxMain{Bannier}{\Go{rk-de-81}{81}}
\IxMain{Becker}{\Go{rk-de-38}{38}, \Go{rk-de-39}{39}}
\IxMain{Behā eddīn}{\Go{rk-de-15}{15}, \Go{rk-de-20}{20}, \Go{rk-de-33}{33}, \Go{rk-de-54}{54}, \Go{rk-de-102}{102}}
\IxMain{Besthorn}{\Go{rk-de-17}{17}, \Go{rk-de-85}{85}}
\IxMain{Bhāskara}{\Go{rk-de-29}{29}, \Go{rk-de-30}{30}, \Go{rk-de-32}{32}, \Go{rk-de-33}{33}, \Go{rk-de-94}{94}, \Go{rk-de-95}{95}, \Go{rk-de-96}{96}, \Go{rk-de-104}{104}, \Go{rk-de-106}{106}, \Go{rk-de-107}{107}, \Go{rk-de-108}{108}}
\IxMain{al Bīrūnī}{\Go{rk-de-34}{34}, \Go{rk-de-45}{45}}
\IxMain{Björnbo}{\Go{rk-de-4}{4}, \Go{rk-de-23}{23}, \Go{rk-de-85}{85}}
\IxMain{Boethius, Boetius}{\Go{rk-de-30}{30}, \Go{rk-de-45}{45}, \Go{rk-de-68}{68}, \Go{rk-de-81}{81}, \Go{rk-de-88}{88}}
\IxMain{Boncompagni}{\Go{rk-de-18}{18}, \Go{rk-de-19}{19}, \Go{rk-de-55}{55}, \Go{rk-de-71}{71}}
\IxMain{Bosmans}{\Go{rk-de-4}{4}}
\IxMain{Brahmagupta}{\Go{rk-de-29}{29}, \Go{rk-de-30}{30}, \Go{rk-de-32}{32}, \Go{rk-de-94}{94}, \Go{rk-de-106}{106}, \Go{rk-de-107}{107}}
\IxMain{Breydenbach}{\Go{rk-de-87}{87}}
\IxMain{Bubnow}{\Go{rk-de-82}{82}, \Go{rk-de-84}{84}, \Go{rk-de-86}{86}}
\IxGap
\IxMain{Cantor}{\Go{rk-de-6}{6}, \Go{rk-de-7}{7}, \Go{rk-de-10}{10}, \Go{rk-de-14}{14}, \Go{rk-de-15}{15}, \Go{rk-de-17}{17}, \Go{rk-de-21}{21}, \Go{rk-de-22}{22}, \Go{rk-de-23}{23}, \Go{rk-de-30}{30}, \Go{rk-de-34}{34}, \Go{rk-de-36}{36}, \Go{rk-de-37}{37}, \Go{rk-de-40}{40}, \Go{rk-de-45}{45}, \Go{rk-de-46}{46}, \Go{rk-de-49}{49}, \Go{rk-de-54}{54}, \Go{rk-de-60}{60}, \Go{rk-de-61}{61}, \Go{rk-de-64}{64}, \Go{rk-de-67}{67}–\Go{rk-de-71}{71}, \Go{rk-de-75}{75}, \Go{rk-de-77}{77}, \Go{rk-de-78}{78}, \Go{rk-de-80}{80}, \Go{rk-de-81}{81}, \Go{rk-de-83}{83}, \Go{rk-de-91}{91}, \Go{rk-de-92}{92}, \Go{rk-de-93}{93}, \Go{rk-de-103}{103}, \Go{rk-de-105}{105}, \Go{rk-de-108}{108}, \Go{rk-de-109}{109}, \Go{rk-de-111}{111}, \Go{rk-de-114}{114}}
\IxMain{Carra de Vaux}{\Go{rk-de-11}{11}, \Go{rk-de-12}{12}, \Go{rk-de-21}{21}}
\IxMain{Chasles}{\Go{rk-de-30}{30}}
\IxMain{Clair-Tisdall}{\Go{rk-de-41}{41}}
\IxMain{Clive Bayley}{\Go{rk-de-46}{46}, \Go{rk-de-84}{84}}
\IxMain{Colebrooke}{\Go{rk-de-4}{4}, \Go{rk-de-6}{6}, \Go{rk-de-7}{7}, \Go{rk-de-27}{27}, \Go{rk-de-28}{28}, \Go{rk-de-32}{32}, \Go{rk-de-34}{34}, \Go{rk-de-94}{94}, \Go{rk-de-95}{95}, \Go{rk-de-104}{104}, \Go{rk-de-106}{106}, \Go{rk-de-107}{107}, \Go{rk-de-108}{108}}
\IxMain{Cossali}{\Go{rk-de-23}{23}, \Go{rk-de-27}{27}}
\IxMain{Curtze}{\Go{rk-de-17}{17}}
\IxGap
\IxMain{Dalman}{\Go{rk-de-54}{54}}
\IxMain{Dieterici}{\Go{rk-de-55}{55}, \Go{rk-de-75}{75}, \Go{rk-de-77}{77}, \Go{rk-de-78}{78}, \Go{rk-de-101}{101}, \Go{rk-de-109}{109}}
\IxMain{al Dīnawarī}{\Go{rk-de-47}{47}}
\IxMain{Diophant}{\Go{rk-de-11}{11}, \Go{rk-de-28}{28}–\Go{rk-de-35}{35}, \Go{rk-de-68}{68}, \Go{rk-de-69}{69}}
\IxMain{Dozy}{\Go{rk-de-13}{13}, \Go{rk-de-98}{98}}
\IxMain{Duval}{\Go{rk-de-44}{44}}
\IxGap
\IxMain{Eneström}{\Go{rk-de-4}{4}, \Go{rk-de-16}{16}, \Go{rk-de-17}{17}, \Go{rk-de-43}{43}, \Go{rk-de-72}{72}, \Go{rk-de-76}{76}, \Go{rk-de-81}{81}, \Go{rk-de-82}{82}, \Go{rk-de-85}{85}, \Go{rk-de-113}{113}}
\IxMain{Ersch und Gruber}{\Go{rk-de-37}{37}}
\IxMain{Euklid}{\Go{rk-de-29}{29}, \Go{rk-de-30}{30}, \Go{rk-de-35}{35}, \Go{rk-de-64}{64}}
\IxMain{Euklides}{\Go{rk-de-84}{84}}
\IxGap
\IxMain{al Fazārī}{\Go{rk-de-112}{112}}
\IxMain{Flügel}{\Go{rk-de-22}{22}, \Go{rk-de-29}{29}, \Go{rk-de-42}{42}}
\IxMain{Freytag}{\Go{rk-de-13}{13}}
\IxMain{Friedlein}{\Go{rk-de-88}{88}, \Go{rk-de-90}{90}}
\IxGap
\IxMain{Gerbert}{\Go{rk-de-82}{82}, \Go{rk-de-86}{86}}
\IxMain{Gerhard von Cremona}{\Go{rk-de-4}{4}, \Go{rk-de-23}{23}, \Go{rk-de-81}{81}}
\IxMain{Gesenius}{\Go{rk-de-37}{37}}
\IxMain{Ghaligai}{\Go{rk-de-82}{82}}
\IxMain{Günther}{\Go{rk-de-7}{7}, \Go{rk-de-36}{36}, \Go{rk-de-54}{54}, \Go{rk-de-64}{64}, \Go{rk-de-65}{65}}
\IxGap
\IxMain{al Ḫabrī}{\Go{rk-de-48}{48}}
\IxMain{Ḥaǵǵāǵ}{\Go{rk-de-17}{17}}
\IxMain{Ḥāǵǵī Ḫalīfa}{\Go{rk-de-6}{6}, \Go{rk-de-7}{7}, \Go{rk-de-22}{22}, \Go{rk-de-48}{48}}
\IxMain{Hankel}{\Go{rk-de-4}{4}, \Go{rk-de-6}{6}, \Go{rk-de-7}{7}, \Go{rk-de-30}{30}, \Go{rk-de-31}{31}, \Go{rk-de-32}{32}, \Go{rk-de-34}{34}, \Go{rk-de-60}{60}, \Go{rk-de-61}{61}, \Go{rk-de-103}{103}, \Go{rk-de-105}{105}}
\IxMain{Hartmann}{\Go{rk-de-87}{87}}
\IxMain{Hārūn al Rašīd}{\Go{rk-de-30}{30}, \Go{rk-de-113}{113}}
\IxMain{Heiberg}{\Go{rk-de-17}{17}, \Go{rk-de-45}{45}, \Go{rk-de-81}{81}, \Go{rk-de-93}{93}}
\IxMain{Heis}{\Go{rk-de-60}{60}}
\IxMain{Helmreich}{\Go{rk-de-84}{84}}
\IxMain{Heron}{\Go{rk-de-35}{35}, \Go{rk-de-104}{104}, \Go{rk-de-109}{109}}
\IxMain{Hochheim}{\Go{rk-de-13}{13}}
\IxMain{Hofmann}{\Go{rk-de-44}{44}}
\IxMain{Hultsch}{\Go{rk-de-93}{93}}
\IxMain{al Ḫwārazmī}{\Go{rk-de-4}{4} ff.}
\IxMain{Hypatia}{\Go{rk-de-30}{30}}
\IxGap
\IxMain{Ibn al Adamī}{\Go{rk-de-112}{112}}
\IxMain{Ibn al Bannā}{\Go{rk-de-77}{77}}
\IxMain{Ibn al Faraḍī}{\Go{rk-de-48}{48}}
\IxMain{Ibn al Hāʾim}{\Go{rk-de-12}{12}, \Go{rk-de-20}{20}, \Go{rk-de-21}{21}}
\IxMain{Ibn al Ḳifṭī}{\Go{rk-de-112}{112}}
\IxMain{Ibn Ḥadīd}{\Go{rk-de-38}{38}}
\IxMain{Ibn Ḫaldūn}{\Go{rk-de-6}{6}, \Go{rk-de-7}{7}, \Go{rk-de-14}{14}, \Go{rk-de-19}{19}, \Go{rk-de-21}{21}}
\IxMain{Ibn Rušd}{\Go{rk-de-4}{4}}
\IxMain{Ibn Waḥšija}{\Go{rk-de-43}{43}}
\IxMain{Ibrāhīm}{\Go{rk-de-22}{22}}
\IxMain{Iḫwān aṣ-ṣafā}{\Go{rk-de-13}{13}, \Go{rk-de-19}{19}, \Go{rk-de-21}{21}, \Go{rk-de-43}{43}, \Go{rk-de-44}{44}, \Go{rk-de-55}{55}, \Go{rk-de-56}{56}, \Go{rk-de-69}{69}, \Go{rk-de-75}{75}, \Go{rk-de-77}{77}, \Go{rk-de-78}{78}, \Go{rk-de-79}{79}, \Go{rk-de-87}{87}, \Go{rk-de-91}{91}, \Go{rk-de-101}{101}}
\IxGap
\IxMain{Jezdegird}{\Go{rk-de-112}{112}}
\IxMain{Job f. Salomonis}{\Go{rk-de-21}{21}, \Go{rk-de-22}{22}}
\IxMain{Johannes}{\Go{rk-de-38}{38}}
\IxMain{Johannes Hispalensis, Johannes von Sevilla}{\Go{rk-de-4}{4}, \Go{rk-de-55}{55}, \Go{rk-de-67}{67}, \Go{rk-de-80}{80}}
\IxMain{Juynboll}{\Go{rk-de-52}{52}}
\IxGap
\IxMain{al Kalaṣādī}{\Go{rk-de-48}{48}, \Go{rk-de-77}{77}}
\IxMain{Karabacek}{\Go{rk-de-38}{38}, \Go{rk-de-40}{40}, \Go{rk-de-44}{44}, \Go{rk-de-46}{46}}
\IxMain{Karpinski}{\Go{rk-de-4}{4}, \Go{rk-de-24}{24}, \Go{rk-de-41}{41}, \Go{rk-de-42}{42}, \Go{rk-de-43}{43}, \Go{rk-de-46}{46}}
\IxMain{Kaye}{\Go{rk-de-33}{33}, \Go{rk-de-34}{34}, \Go{rk-de-113}{113}, \Go{rk-de-114}{114}}
\IxMain{Ḳazwīnī}{\Go{rk-de-41}{41}}
\IxMain{al Khārizmī usw.}{\Go{rk-de-4}{4}}
\IxMain{v. Kremer}{\Go{rk-de-6}{6}}
\IxGap
\IxMain{Lagrange}{\Go{rk-de-31}{31}}
\IxMain{Lane}{\Go{rk-de-5}{5}}
\IxMain{Larfeld}{\Go{rk-de-41}{41}}
\IxMain{Leonardo Pisano}{\Go{rk-de-47}{47}, \Go{rk-de-64}{64}}
\IxMain{Libri}{\Go{rk-de-8}{8}, \Go{rk-de-14}{14}, \Go{rk-de-15}{15}, \Go{rk-de-21}{21}, \Go{rk-de-23}{23}, \Go{rk-de-25}{25}, \Go{rk-de-59}{59}, \Go{rk-de-61}{61}, \Go{rk-de-76}{76}, \Go{rk-de-79}{79}, \Go{rk-de-100}{100}}
\IxMain{Löw}{\Go{rk-de-105}{105}}
\IxGap
\IxMain{Mahāvīra}{\Go{rk-de-95}{95}}
\IxMain{Mālik b. Anas}{\Go{rk-de-49}{49}}
\IxMain{al Maʾmūn}{\emph{s.} Almaʾmūn}
\IxMain{Marre}{\Go{rk-de-4}{4}, \Go{rk-de-103}{103}, \Go{rk-de-104}{104}, \Go{rk-de-105}{105}}
\IxMain{Maslama b. Aḥmad al-Maǵrīṭī}{\Go{rk-de-85}{85}, \Go{rk-de-112}{112}}
\IxMain{Maximus Planudes}{\Go{rk-de-45}{45}}
\IxMain{Merx}{\Go{rk-de-44}{44}}
\IxMain{al Missīsī}{\Go{rk-de-48}{48}}
\IxMain{Moritz}{\Go{rk-de-37}{37}}
\IxMain{Mortet}{\Go{rk-de-91}{91}}
\IxMain{Muḥammad al Šāfiʿī}{\Go{rk-de-49}{49}}
\IxMain{Muḥammad b. Mūsā}{\Go{rk-de-4}{4} ff.}
\IxMain{Muhammed}{\Go{rk-de-36}{36}}
\IxMain{v. Mžik}{\Go{rk-de-112}{112}}
\IxGap
\IxMain{Nallino}{\Go{rk-de-112}{112}}
\IxMain{al-Nadīm}{\Go{rk-de-41}{41}}
\IxMain{al-Narizius}{\Go{rk-de-17}{17}}
\IxMain{Nau}{\Go{rk-de-45}{45}, \Go{rk-de-46}{46}}
\IxMain{Nesselmann}{\Go{rk-de-7}{7}, \Go{rk-de-15}{15}, \Go{rk-de-102}{102}}
\IxMain{Nikolaus Rhabdas}{\Go{rk-de-93}{93}, \Go{rk-de-102}{102}}
\IxMain{Nikomachus}{\Go{rk-de-35}{35}, \Go{rk-de-68}{68}, \Go{rk-de-72}{72}}
\IxGap
\IxMain{ʿOmar al Ḫajjām}{\Go{rk-de-13}{13}}
\IxGap
\IxMain{Pauly-Wissowa}{\Go{rk-de-93}{93}}
\IxMain{Pertsch}{\Go{rk-de-43}{43}}
\IxMain{Platon}{\Go{rk-de-93}{93}}
\IxMain{Plato von Tivoli}{\Go{rk-de-81}{81}}
\IxMain{Probst}{\Go{rk-de-87}{87}}
\IxMain{Ptolemaeus}{\Go{rk-de-112}{112}}
\IxGap
\IxMain{Qorra b. Šarīk}{\Go{rk-de-38}{38}}
\IxMain{Quatremère}{\Go{rk-de-20}{20}}
\IxGap
\IxMain{Radulph von Laon}{\Go{rk-de-83}{83}, \Go{rk-de-84}{84}, \Go{rk-de-85}{85}, \Go{rk-de-86}{86}}
\IxMain{Rainer}{\Go{rk-de-37}{37}, \Go{rk-de-38}{38}}
\IxMain{Rašīd}{\Go{rk-de-39}{39}}
\IxMain{Robert von Chester}{\Go{rk-de-4}{4}, \Go{rk-de-24}{24}, \Go{rk-de-80}{80}, \Go{rk-de-81}{81}}
\IxMain{Rodet}{\Go{rk-de-32}{32}, \Go{rk-de-33}{33}, \Go{rk-de-34}{34}, \Go{rk-de-113}{113}}
\IxMain{Rosen}{\Go{rk-de-3}{3}–\Go{rk-de-9}{9}, \Go{rk-de-23}{23}, \Go{rk-de-26}{26}–\Go{rk-de-30}{30}, \Go{rk-de-34}{34}, \Go{rk-de-50}{50}, \Go{rk-de-51}{51}, \Go{rk-de-53}{53}, \Go{rk-de-54}{54}, \Go{rk-de-57}{57}, \Go{rk-de-58}{58}, \Go{rk-de-62}{62}–\Go{rk-de-67}{67}, \Go{rk-de-71}{71}, \Go{rk-de-75}{75}, \Go{rk-de-79}{79}, \Go{rk-de-80}{80}, \Go{rk-de-96}{96}, \Go{rk-de-97}{97}, \Go{rk-de-98}{98}, \Go{rk-de-101}{101}, \Go{rk-de-103}{103}, \Go{rk-de-104}{104}, \Go{rk-de-105}{105}, \Go{rk-de-108}{108}}
\IxMain{Rudolff}{\Go{rk-de-5}{5}}
\IxMain{Ruska}{\Go{rk-de-41}{41}, \Go{rk-de-46}{46}, \Go{rk-de-112}{112}}
\IxGap
\IxMain{Sachau}{\Go{rk-de-34}{34}}
\IxMain{de Sacy}{\Go{rk-de-37}{37}, \Go{rk-de-41}{41}, \Go{rk-de-43}{43}, \Go{rk-de-44}{44}}
\IxMain{Schanz}{\Go{rk-de-93}{93}}
\IxMain{Schott-Reinhardt}{\Go{rk-de-38}{38}, \Go{rk-de-39}{39}}
\IxMain{Sédillot}{\Go{rk-de-29}{29}, \Go{rk-de-30}{30}}
\IxMain{Send ben Alī}{\Go{rk-de-15}{15}}
\IxMain{Severus bar Šakkū}{\Go{rk-de-46}{46}}
\IxMain{Severus Sabokht}{\Go{rk-de-45}{45}, \Go{rk-de-46}{46}}
\IxMain{Silberberg}{\Go{rk-de-45}{45}}
\IxMain{Sinān b. al Fatḥ}{\Go{rk-de-15}{15}, \Go{rk-de-48}{48}}
\IxMain{de Slane}{\Go{rk-de-20}{20}}
\IxMain{Smith}{\Go{rk-de-4}{4}}
\IxMain{Smith u. Karpinski}{\Go{rk-de-4}{4}, \Go{rk-de-47}{47}, \Go{rk-de-85}{85}, \Go{rk-de-88}{88}}
\IxMain{Steinschneider}{\Go{rk-de-24}{24}}
\IxMain{Suter}{\Go{rk-de-4}{4}, \Go{rk-de-12}{12}, \Go{rk-de-16}{16}, \Go{rk-de-22}{22}, \Go{rk-de-47}{47}, \Go{rk-de-48}{48}, \Go{rk-de-81}{81}, \Go{rk-de-82}{82}, \Go{rk-de-85}{85}, \Go{rk-de-111}{111}, \Go{rk-de-112}{112}}
\IxGap
\IxMain{Taḳī eddīn el Ḥanbalī}{\Go{rk-de-12}{12}}
\IxMain{Tannery}{\Go{rk-de-68}{68}, \Go{rk-de-93}{93}, \Go{rk-de-102}{102}}
\IxMain{Theon von Smyrna}{\Go{rk-de-35}{35}, \Go{rk-de-72}{72}}
\IxMain{Theophanes}{\Go{rk-de-40}{40}}
\IxMain{Tropfke}{\Go{rk-de-10}{10}, \Go{rk-de-65}{65}, \Go{rk-de-67}{67}, \Go{rk-de-68}{68}, \Go{rk-de-93}{93}}
\IxMain{Turchill}{\Go{rk-de-85}{85}}
\IxGap
\IxMain{Unger}{\Go{rk-de-46}{46}, \Go{rk-de-47}{47}}
\IxGap
\IxMain{van Vloten}{\Go{rk-de-4}{4}, \Go{rk-de-105}{105}}
\IxMain{Vullers}{\Go{rk-de-4}{4}}
\IxGap
\IxMain{Wahrmund}{\Go{rk-de-105}{105}}
\IxMain{al Wannī}{\Go{rk-de-48}{48}}
\IxMain{Wiedemann}{\Go{rk-de-4}{4}, \Go{rk-de-45}{45}, \Go{rk-de-46}{46}}
\IxMain{Wieleitner}{\Go{rk-de-58}{58}, \Go{rk-de-113}{113}}
\IxMain{Woepcke}{\Go{rk-de-4}{4}, \Go{rk-de-13}{13}, \Go{rk-de-14}{14}, \Go{rk-de-16}{16}, \Go{rk-de-30}{30}, \Go{rk-de-37}{37}, \Go{rk-de-40}{40}, \Go{rk-de-77}{77}, \Go{rk-de-78}{78}, \Go{rk-de-84}{84}}
\IxGap
\IxMain{Yohannan}{\Go{rk-de-42}{42}}
\IxGap
\end{IxCols}
\EnglishHyphens

\OpenWork{rk}{Ruska 1917}{de,en}\Enter{en}{de}\pagestyle{text}\thispagestyle{textfirst}
\EnglishHyphens
\LangTitle{ENGLISH TRANSLATION}{On the Oldest Arabic Algebra and Art of Reckoning}{by Julius Ruska, Heidelberg 1917}{Ruska: On the Oldest Arabic Algebra, English}
\Pg{3}That mathematics among the \emph{Arabs} flowed together from Indian and Greek sources, and was in many cases brought into the stream of intellectual life by Persians, Syrians and Jews, is a fact that follows as clearly from the content of the Arabic writings and from the literary tradition as it agrees with the historical setting of Islamic civilization as a whole. But we face harder questions at once when we want to trace this generally acknowledged dependence back to particular sources, when we try to uncover the channels, buried over long stretches, through which the foreign material was brought in, and when we are to decide whether a particular piece of knowledge had received its form already on the way to the place where it was gathered, or owes its shape only to Arabic influence. The difficulties grow when judgments on such things rest not on the sources at first hand but on translations and adaptations, which have blurred the character of the original work and are often already determined by a personal point of view. The temptation to carry modern ways of expression and modern conceptions into older works, or to judge their content by modern standards, is especially near in the field of mathematics, since an unaccustomed form and a circumstantial manner of presentation are obstacles to quick understanding, and the mathematician usually cares more for the content than for the form of what was known.

For all investigations that concern the \emph{form} of the presentation, and so for the whole history of terminology, one will therefore have to go back to the original sources again and again in order to reach new or better assured results.

A new investigation of the oldest Arabic algebra seemed especially promising after a cursory comparison had shown that the translation which \textsc{Fr. Rosen} in 1831 added to the \Pg{4}text of the Algebra of Muḥammad b. Mūsā al-Ḫwārazmī\Note{A whole pattern card of transcriptions of this name can be put together; thus \textsc{Colebrooke} (1817) writes Khuwárezmí, \textsc{Rosen} (1831) of Khowarezm, \textsc{Woepcke} (1863) Alkhârizmî, \textsc{Marre} (1865) Al Khârezm, \textsc{Rodet} (1878) Al-Khârizmi, \textsc{Hankel} (1874) al Ḫovârezmî, \textsc{Cantor} (1880) Alchwarizmî, \textsc{van Vloten} (1895) Al-Khowarezmi, \textsc{Suter} (1900) el-Chowâresmî or Chwâresmî, \textsc{Björnbo} (1905) Alkwarizmi, \textsc{Wiedemann} (1906) al Chârizmî, \textsc{Bosmans} (1906) El-Chowārizmī, \textsc{Karpinski} (1910) Al-Khowarizmi, \textsc{Smith} (1911) Al-Khowārazmī, \textsc{Eneström} Alkhwarizmi and Alkwarismi. To these are added the old forms Alchoarismi in the translation of Gerard of Cremona, Alghuarizim, Alguarizin, Algaurizm, Algaurizin in the manuscripts of the translation of Robert Castrensis ⟨Robert of Chester⟩ (Bibl. Math., 3rd series, vol. 11, 1910/11, p. 130; the forms with \emph{in} and \emph{im} have evidently arisen from the forms with \emph{m} and \emph{mi}, those with \emph{au} from \emph{ua}), Alghoarismi, Algoarismi, Algorismi in the Pratica Arismetrice of Johannes Hispalensis ⟨John of Seville⟩, Algoritmi in the treatise de numero Indorum. Popular development leads from Algorismus to \emph{augorisme} and \emph{augrim} (\textsc{Smith-Karpinski}, The hindu-arabic numerals, Boston 1911, pp. 120, 121).\NPar All forms with Khwa- and Chwa- rest on a letter-for-letter transcription of the group of signs \AR{خوا}, which is peculiar to the Persian language and is pronounced somewhat like \emph{khō} (cf. \Gr{Χωρασμία}, \Gr{Χοράσμιοι}). Since the second vowel of \AR{خوارزم} Ḫwārazm is a fatḥa according to \textsc{Vullers} (p. 736), the exact transcription of the nisba is al-Ḫwārazmī or Alḫwārazmī. Rendering \AR{خ} by k and \AR{ز} by s is wrong; transcribing \AR{خ} by ch or kh is not unambiguous enough; a general use of Ḫ and ḫ meets with typographical difficulties. These and other reefs are avoided if, following \textsc{Rosen}, one calls the author Muḥammad b. Mūsā. If one wishes to stress the historical connections, it will be better to write Algoritmi or Algorithmus, as one also says Averroes and not Ibn Rušd. As little as we can replace the word Averroism by Ibnrušdism, so little is the modern transcription Alḫwārazmī suited to keep alive the memory of the algorithmists.} does not give the wording of the original but allows itself rather great liberties. It also seemed desirable because so many opposed and mutually exclusive views have been expressed on the foundations of Arabic algebra that the subject still cannot be said to be exhausted. In the further course of the work it then proved necessary to draw other texts and translations into the investigation as well, and so in the end there arose a series of more or less connected separate contributions to the history of older Arabic mathematics. The index that is added will make it easier to find particular subjects of the investigations.

\ChHead{H1}{I. The Title of the Algebra of Muḥammad b. Mūsā}{I. The Title of the Algebra of Mu\9036\045ammad b. M\81\153s\81\001}{I. Title of the Algebra}
\Pg{5}If Muḥammad b. Mūsā did not himself mention, in the introduction to his “Algebra”, the subjects of which he intends to treat, one might be tempted to regard the work that has come down to us as an arbitrary combination of two or three originally separate writings. But its content agrees throughout with what the author describes as his intention:

\ArPar{على ان الّفت من حساب الجبر والمقابلة كتابا مختصرا حاصرا للطيف الحساب وجليله لما يلزم الناس من الحاجة اليه فى موارثتهم ووصاتهم وفى مقاسماتهم )مقاسمتهم \LR{\textsc{Rosen}}( واحكامهم وتجاراتهم وفى جميع ما يتعاملون به بينهم من مساحة الارضين وكرى الانهار والهندسة وغير ذلك من وجوهه وفنونه}
\noindent “to write a concise book on the method of calculation by completion and balancing (\emph{ḥisāb alǵabr walmuḳābalah}), confined to what is pleasing and highly esteemed\Note{\textsc{Rosen} \GoX{ro-en-3}{p. 3}: confining it to what is \emph{easiest} and \emph{most useful} in arithmetic; but \AR{لطيف} does not mean “easy”, nor \AR{جليل} “useful”. It is remarkable how closely the German algebra of \textsc{Chr. Rudolff} of Jauer (1525) echoes this recommendation in its title: “Behend vnnd hübsch Rechnung durch die kunstreichen regeln Algebre, so gemeincklich die Coß genannt werden. Darinnen alles so treülich an tag gegeben, das auch allein auß vleißigem Lesen on allen mündtlichē vnterricht mag begriffen werden ... Einem jeden liebhaber dieser Kunst lustig vnd ergetzlich ...” ⟨“Nimble and pretty reckoning by the ingenious rules of Algebra, commonly called the Coss. In which everything is brought to light so faithfully that it can be understood by diligent reading alone, without any oral instruction ... Pleasant and delightful to every lover of this art ...”⟩} in the method of calculation, for what people constantly need in their inheritances and their legacies, and in their divisions and their judgments at law and their trade, and in everything in which they have to do with one another\Note{\textsc{Rosen} joins this part of the sentence to what precedes and goes on with “\emph{or where the measuring} ...”.} in the measuring of lands and the making of canals and geometry and other things of the kind, according to its aspects and its kinds.”

If we wished to press the expression \AR{الّفت}, which originally means the collecting and uniting of several parts of a thing, and even “the putting many things into such a state \emph{that one name becomes applicable to them}, whether there be to some of the parts a relation to others by precedence and sequence, or not” (\textsc{Lane}, vol. I, p. 80), we could see in it a hint that the work is an extract from various sources. The author himself nowhere gives any indication where he has his material from, and \Pg{6}how far he personally deserves credit for the form it has been given. If we bear in mind that as an astronomer he admittedly relied on Indian science, and that he also wrote a book on Indian reckoning, then the direction is given in which one has to search \emph{first}. But before we turn to the investigations that have been published on this since \textsc{Colebrooke}, the title and the general plan of the book must be considered somewhat more closely.

Again and again astonishment has been expressed that Muḥammad b. Mūsā gave his work a title which he does not explain, and that he chose for it two operations which do not occur at all in the “properly theoretical part” of his book.\Note{\textsc{M. Cantor}, Vorlesungen über Gesch. d. Math. I³, 1907, p. 719.} I believe that the understanding of these facts has been made quite needlessly difficult, because the book was not judged historically, with the “eyes of the author” (\textsc{Cantor}, loc. cit., p. 728), but without regard to its whole content, by the few theoretical chapters at the beginning alone, which are of special interest to the historians of mathematics.

\textsc{H. Hankel} already made a beginning with this displacement of the facts when he described the content of the first part of the Algebra quite rightly, but separated the geometrical chapters from it and remarked of the rest of the work that the problems on the division of inheritances treated there were of no scientific interest, even though they had been of the greatest practical value for Mohammedans.\Note{\textsc{H. Hankel}, Zur Geschichte der Mathematik in Alterthum und Mittelalter, Leipzig 1874, p. 260.} What is said about them beyond this goes back to two footnotes of \textsc{Rosen}'s (loc. cit., pp. \GoX{ro-en-91}{91}, \GoX{ro-en-133}{133}). \textsc{Cantor} then added a few more sentences after \textsc{A. v. Kremer}'s Culturgeschichte des Orients, and also pointed to what Ibn Ḫaldūn and Ḥāǵǵī Ḫalīfa say about the science of dividing inheritances.\Note{On p. 729 it should read not \emph{al farāʾiḍ} but \emph{ʿilm alfarāʾiḍ}; the expression would have to be translated not by “legally established condition” but, as in Ḥāǵǵī Ḫalīfa IV, p. 393, by “doctrina hereditates dividendi” ⟨“the science of dividing inheritances”⟩, or still more briefly by “law of inheritance”.} This section of the Algebra is, according to \textsc{Cantor}, “Arabic through and through” and to be regarded as the basis of numerous later writings that deal exclusively with the division of inheritances and the calculations occurring in it. Specimens of this practice of calculation \Pg{7}are unfortunately not given, and so it is not surprising that the most recent account of these things amounts to a heap of misunderstandings.\Note{\textsc{S. Günther}, Geschichte der Mathematik, Leipzig 1908, p. 204: “The \emph{discussions} of Mohammed on juridical arithmetic, which lose themselves very much in details, and in which the division of inheritances in particular plays a part, must here be content with a bare mention. They were without doubt of great value for cadi and advocate, and still serve Ibn Chaldûn in the 14th century, and Hadschî Chalfa in the 17th, as a point of departure for \emph{activity of their own} in the field of mathesis forensis.”}

We shall have to come back to details further on. At this stage of the investigation it is enough to hold fast to the fact that Muḥammad b. Mūsā neither meant to write nor did write an “Algebra” in our sense. His book claims to be nothing more than an \emph{introduction to applied reckoning}, supported by numerous model examples worked out in full. Whether, by our standards, this purpose, stated in the introduction, of giving guidance for the solution of problems from the field of everyday reckoning and the calculation of areas and volumes is fully attained, need not be discussed here; but we do owe an answer to the question how the author came to give his work a title that is supposed to be so unintelligible.

If we are to believe \textsc{Günther}, it was only “according to later reports” that one knew that an equation counted as \emph{put in order} when only positive terms stood on both sides, while the word \emph{opposition} corresponded to the omission of equal quantities on the left and the right. \textsc{Cantor} too (I³, p. 719) and \textsc{Hankel} (p. 260, note ∗∗) appeal to the explanations of later Arabic writers, and whoever wishes can read in \textsc{Rosen} (\GoX{ro-en-180}{pp. 180 ff.}) or \textsc{Nesselmann} (Die Algebra der Griechen, pp. 40 ff.) the text and translation of original passages in which an explanation of the expressions \emph{alǵabr} and \emph{almuḳābalah} is given. There can be no doubt that the various \emph{translations} of the two terms are unable to give a clear idea of their mathematical sense. \emph{Restauratio et oppositio} is just as unclear a pair of concepts as \emph{restoring and comparing} (\textsc{Colebrooke}) or \emph{completion and reduction} (\textsc{Rosen}), \emph{Wiederherstellung und Gegenüberstellung} ⟨“restoration and opposition”⟩ (\textsc{Cantor}) or \emph{Ergänzung und Ausgleichung} ⟨“completion and balancing”⟩, as I have translated above. But if we grant the author that we must have read him through before we criticize him, we get an essentially different picture. We meet the two expressions \Pg{8}again first where the author explains that in the \emph{ḥisāb alǵabr walmuḳābalah} \emph{three kinds of numbers} occur, which are called \AR{جذور} \emph{ǵuḏūr}, i.e. \emph{roots}, \AR{اموال} \emph{amwāl}, i.e. \emph{fortunes}, and \AR{عدد مفرد} \emph{ʿadad mufrad}, i.e. \emph{number standing alone}.\Note{I give the terms in transcription as well, because readers who are interested in the history of mathematics know the Arabic script and language only by way of exception. In the Arabic quotations I confine myself to the consonantal text, unless particular reasons make it necessary to add the vowels or other reading signs. — The word \emph{ǵuḏūr} is the plural of \emph{ǵiḏr}, \emph{amwāl} the plural of \emph{māl}; \emph{mufrad} comes from \emph{farada}, \emph{farida}, to be set apart, to be alone, to be single, to be simple. The last meaning explains the numerus \emph{simplex} of the Latin translation (\textsc{Libri}, Histoire des Sciences Mathématiques en Italie, 1838, \GoX{ge-la-254}{p. 254}); numerus \emph{absolutus} would have been better.} From this nothing can be gathered yet. But already on \GoA{15}{page 15}, at the end of the theoretical part, which treats the six normal forms of equations, the reader is told \emph{that every other equation can be brought by the method of completion and balancing to one of the six normal forms}:

\ArPar{ووجدنا كل ما يعمل به من حساب الجبر والمقابلة لا بد ان يخرجك الى احد الابواب الستة التى وصفت فى كتابى}
\noindent The hint is repeated on \GoA{25}{p. 25} in the introduction to the “chapter of the six questions”, that is, at the place where the author passes on to the “worded problems”, whose equation has first to be brought to one or other of the normal forms. In the first example, which in our notation leads to the equation $x^2=40x-4x^2$, only ‘completion’ occurs. After the equation has been derived, the result is expressly summed up: “So it is a fortune equal to forty somethings less four fortunes”, and it goes on: “Now complete it by the four fortunes, and \emph{add them to} the one fortune (\AR{فاجبره بالاربعة الاموال وزدها على المال}), then forty somethings become equal to five fortunes; then the single fortune is equal to eight roots” etc. It surely takes no more than a moderate pupil's understanding to grasp from this what is meant by ‘completion’. The same expression with the same circumstantial explanation returns in the third example. But since \textsc{Rosen} in both places translates \emph{reduce it} instead of \emph{complete it}, and also renders \AR{فاردده} \emph{faʾrdudhu}, which is used for the reduction of the coefficient of the unknown to 1, by \emph{reduce it}, confusion \Pg{9}has been brought into the terminology already here. It becomes quite incurable when afterwards the correct \emph{reduce by it}, \AR{قابل به} \emph{ḳābil bihi}, for which it would have been better to say \emph{compare} or \emph{balance by it}, is added, and when with \emph{complete it} the operation of \AR{اكمال} \emph{ikmāl} or \AR{اتمام} \emph{itmām} is translated as well. Nor can the remarks on \GoX{ro-en-179}{p. 179} (first and last paragraph) change anything in this for readers of the translation.

As in the second problem the sense of \AR{فاردده الى مال واحد} “and reduce it to a single fortune” follows quite naturally from the context,\Note{The example is $100=2\tfrac{7}{9}v$, from which $v=36$ by division.} so the fourth supplies an example of the use of \emph{ikmāl}, that is, of ‘making whole’ by multiplication, and thus of the removal of a coefficient that is a proper fraction: “So make your fortune whole, and its making whole comes about by your multiplying all that you have by twelve.”\Note{The example is $\tfrac{v}{12}=x+24$, from which $v=12x+288$. I write $v$ instead of $x^2$, in order to express the independence in language of the two terms \emph{māl} and \emph{schaiʾ} in the signs as well.} In the fifth problem, finally, ‘balancing’ occurs too: “So it is fifty dirhams and a fortune equal to twenty-nine dirhams and ten somethings; \emph{now balance by it} (\AR{فقابل به}), \emph{and this consists in your casting away} twenty-nine from the fifty, so that there remain twenty-one dirhams and a fortune equal to ten somethings.” \emph{In this way the explanation is given through the whole book, problem by problem}, that is, the equation is derived, and every step up to the solution of the problem is demonstrated and impressed upon the reader. Only in the geometrical section is there no occasion to apply the method of calculation that serves for the solution of equations, with its special expressions.

After this one will certainly no longer be able to maintain that Muḥammad b. Mūsā has nowhere explained these expressions, as can be read already in \textsc{Rosen} \GoX{ro-en-177}{p. 177}, all the more since the various definitions from later times too only amount to replacing “completion” by “addition” and “balancing” by “taking away equal quantities”.\Note{That with such explanations often only the opposite of clarity is achieved is seen from the marginal note of the manuscript which \textsc{Rosen} quotes in the first place, and of which I will give the essential parts at least in translation: “In this branch of calculation, the method commonly employed is the restoring of something defective in its deficiency, and the adding of an \Pg{10}amount equal to this restoration to the other side, so as to make the completion (on the one side) and this addition (on the other side) to face (or to balance) one another.”\NPar Since my attention is drawn to the fact that the explanations in \textsc{Cantor} (I³, p. 719) are unclear as well, and that \textsc{Tropfke} (Geschichte der Elementarmathematik I, p. 152), in a modernizing way, describes \emph{dschebr} as “carrying negative terms over to the other side of the equation”, and \emph{muḳābala} wrongly as “uniting terms of the same kind on both sides into one term”, I will try to explain the \emph{four} operations by which every equation of the first degree is solved, from the way of thinking of the Arabs, in a numerical example. In the equation $13x-5=7x+4$ the left side is “incomplete”, since it contains a “subtractive” or “missing” term. It must therefore be set right, made whole, completed, as a broken limb is set, a missing one is made up. The Arab knows nothing of “carrying over” a negative term or of “ordering” the equation; he says “complete with five”. The “comparison” of the two sides $13x=7x+9$ then gives an excess of $7x$, which can be left out; so “balance with the excess $7x$”. The resulting equation $6x=9$ must now still be “reduced” to $1x=1\tfrac{1}{2}$, or in cases such as $\tfrac{3}{4}x=6$ be “made whole” to $1x=8$, in order to obtain the value of the unknown.} No Arab will have misunderstood the \Pg{10}expression “reckoning by completion and balancing” when he had read his way into the book and met in the text the imperatives “complete” or “balance” with the directions for carrying out the calculation. That the author explains the operations only where he \emph{applies} them for the first time is as sensible, and as right as teaching, as it would have been pointless to mention them already in the “properly theoretical part”, where no use at all is made of them.

The question whether Muḥammad b. Mūsā was the \emph{first} to use the two expressions \emph{alǵabr} and \emph{almuḳābalah} and to introduce them into the practice of equations, or whether in this he already followed a fixed tradition and old usage, can be brought nearer to its solution only in connection with an examination of the whole terminology and literary form of his work. So much can be said already now, that if a tradition did exist, it can be sought in the domain of the Arabic language \emph{only within the practice of commercial reckoning}. But no testimonies that would be older than the Algebra of Muḥammad b. Mūsā are known up to now, and so for the present we shall at least reckon with the possibility that he himself, in working up his sources, put those vivid expressions in the place of the more abstract terminology of the Greeks and Indians.

\Pg{11}The most general equation that can be obtained from a worded problem leads to the equating of two expressions that arise by addition, subtraction, multiplication and division of known and unknown quantities. By a sufficient number of transformations one finally obtains two expressions which contain the known and unknown terms only in \emph{additive and subtractive connection}. It is from this form that Diophantus starts when he says, in an often quoted place of the first book of the \Gr{Ἀριθμητικά}: \Gr{ἐὰν δέ πως ἐν ὁποτέρῳ ἐνυπάρχῃ ἢ ἐν ἀμφοτέροις ἐν ἐλλείψεσί τινα εἴδη}, \Gr{δεήσει} (¹) \emph{\Gr{προσθεῖναι τὰ λείποντα εἴδη ἐν ἀμφοτέροις τοῖς μέρεσιν}}, \Gr{ἕως ἂν ἑκατέρων τῶν μερῶν τὰ εἴδη ἐνυπάρχοντα γένηται}, \Gr{καὶ πάλιν} (²) \emph{\Gr{ἀφελεῖν τὰ ὅμοια ἀπὸ τῶν ὁμοίων}}, \Gr{ἕως ἂν ἑκατέρῳ τῶν μερῶν ἓν εἶδος καταλειφθῇ} (ed. \textsc{Tannery} I, p. 14) ⟨“but if by any chance some terms are present in deficiency in one of the two sides or in both, it will be necessary (¹) to add the missing terms in both parts, until the terms of both parts have become present, and again (²) to take away like from like, until in each of the two parts one term is left”⟩. The first transformation would be in Arabic \AR{زيادة الاجناس الناقصة على الجملتين )الطرفين(}; it is denoted, short and crisp, by the word \AR{الجبر} \emph{al-ǵabr}, “completion”, which otherwise means the setting of broken bones. The other operation is \AR{حذف )اسقاط( المقادير المتشابهة}; it is called, just as vividly, \emph{al-muḳābalah}, that is, “compensation” or “balancing”.\Note{The collating of manuscripts too, and the opposition, that is, the standing over against one another of stars, are denoted by this expression. Of the languages that come into question, only Arabic has the ability to express the relation of reciprocity by special verbal forms; by this, and in connection with the use of the dual, the terminology attains in many cases an unsurpassable clarity and brevity. Thus, for example, the theorem “Any two straight lines cut one another in such a way that the two angles lying opposite one another at them are equal to one another” is expressed by the 7 words \AR{كل خطين متقاطعين فالزاويتان المتقابلتان منهما متساويتان}, of which \emph{almutaḳābilatān}, “the two lying opposite one another”, is the reciprocal form of \emph{ḳābala}.} To these two most important operations there is then added \AR{الردّ} \emph{al-radd}, the “reduction” of the coefficient of the unknown to 1 when it is greater than 1, and \AR{الاكمال} \emph{al-ikmāl}, the “making whole” when the coefficient is a proper fraction.

These are the facts as we find them in the oldest algebra. When \textsc{Carra de Vaux}, in his note Sur le sens exact du mot “al-djebr” (Bibl. Math., 2nd series, vol. 11, 1897, pp. 1, 2), pointed out that \emph{al-djebr} “n'est pas toujours opposé au mot \emph{al-mukâbalah}, comme on pourrait le croire d'après le titre de l'ouvrage d'Al-Khârizmi” ⟨“is not always opposed to the word \emph{al-mukâbalah}, as one might believe from the title of Al-Khârizmi's work”⟩, but that one also finds it used in opposition \Pg{12}to the word \emph{el-hatt} (\AR{الحطّ}), the evidence he adduces from authors of the 14th century proves nothing for the original use of the terms.

In those authors — they are the arithmetic of Taḳī eddīn el-Ḥanbalī, of whom, according to \textsc{H. Suter} (Die Mathematiker und Astronomen der Araber und ihre Werke, Abhandlungen z. Gesch. d. math. Wiss., Heft X, p. 199), it is only established that he lived before 1410, and a work of Ibn el-Hāʾim, who lived 1355–1412 (\textsc{Suter}, loc. cit., p. 171) — a method for solving equations is not in question at all. The two operations of addition and multiplication are set over against the two operations of subtraction and division, and the former, since carrying them out leads to a \emph{greater} number, are called \emph{ǵabr}, here then probably “filling up” or “increase”, the latter, since a \emph{smaller} number results, \emph{ḥaṭṭ}, i.e. “lowering” or “abatement”. ‘It is \emph{ǵabr} when one says, by how much must you increase 10 to obtain 17, or by what must you multiply 10 to obtain 17; it is \emph{ḥaṭṭ} when one says, by how much must you divide 10, or by how much must you diminish 10, to obtain 7.’ When \textsc{Carra de Vaux} renders these groupings, unknown in the older literature, by the modern-minded sentences: “Il est donc clair que le \emph{djebr} c'est l'opération exprimée par \emph{les deux équations} $a+x=b$, $a.x=b$ et que le \emph{hatt}, c'est l'opération qu'expriment ces deux ci: $a-x=b$, $a:x=b$” ⟨“It is therefore clear that the \emph{djebr} is the operation expressed by \emph{the two equations} $a+x=b$, $a.x=b$, and that the \emph{hatt} is the operation expressed by these two: $a-x=b$, $a:x=b$”⟩, and ties to them the conclusion, “comme ces quatre opérations sont les plus simples possible de l'algèbre, on doit croire que tel est bien le \emph{sens primitif} des deux mots” ⟨“as these four operations are the simplest possible in algebra, one must believe that this is indeed the \emph{original sense} of the two words”⟩, he not only mixes up quite different things but turns the historical development upside down, since he goes on to assert: “Le mot \emph{djebr} dont nous venons d'indiquer le sens primitif, a \emph{ensuite} servi à désigner un nombre indéterminé de questions diverses, parmi lesquelles \emph{six} sont fondamentales, selon Al-Khârizmi ...; le mot \emph{hatt}, \emph{devenu impropre} à cause de la complication des problèmes, a disparu devant le mot \emph{mukâbalah}” ⟨“The word \emph{djebr}, whose original sense we have just indicated, \emph{afterwards} served to denote an indeterminate number of various questions, among which \emph{six} are fundamental, according to Al-Khârizmi ...; the word \emph{hatt}, \emph{having become unsuitable} because of the complication of the problems, disappeared before the word \emph{mukâbalah}”⟩. With the six normal forms of equations, to which \textsc{Carra de Vaux} alludes, and with the alleged disappearance of the word \emph{muḳābalah}, the opposites \emph{ǵabr} and \emph{ḥaṭṭ} have nothing whatever to do.

\Pg{13}\textsc{Rodet}'s attempt too, to interpret the word \AR{جبر} \emph{ǵabara} in the sense of ‘to enrich’ (J. As., 7th series, vol. XI, 1878, p. 38), is hardly likely to find favour, especially since the meaning drawn from \textsc{Freytag}, \emph{post paupertatem ditavit (amicum)} ⟨“he enriched (a friend) after poverty”⟩, also goes back, according to the Arabic lexicographers, to the restoring of a broken arm. Nearer would lie the meaning ‘to fill up, refill, \emph{replace}’, which is attested in \textsc{Dozy} (\AR{يجبر هذا من بيت المال} he replaced this from the treasury); but that too is a derived meaning, and there is no reason to replace the interpretation of the word \emph{alǵabr} given by Arabs who themselves knew the language and the subject by another.

For the further history of the word “algebra” it is of interest that already among the Iḫwān aṣ-ṣafā, that is, about the year 1000, it is used without the concept \emph{muḳābalah} to form the word “algebraist”; for the treatise on number, the first of the 56 philosophical treatises of the Brethren, contains (ed. Bombay I, p. 37) a section \AR{فى الضرب والجذر والمكعبات وما يستعمله الجبريون والمهندسون من الالفاظ ومعانيها} “On multiplication and the root(s) and the cubes, and on what the \emph{algebraists} and the geometers use of expressions and their meanings.” But should the section be a later interpolation — I cannot, it is true, defend my doubts with compelling reasons —, the purely technical use of the word is in any case assured at the latest with ʿOmar al-Ḫajjām (d. 1123). For after he has defined in the introduction the \emph{ṣanāʿat alǵabr walmuḳābalah}, the “art” or technique of completion and balancing (ed. \textsc{Woepcke}, p. 4), he goes on to speak simply of the “solutions of algebra”, \emph{istiḫrāǵāt alǵabr}, and of the books and the habits of the \emph{algebraists} (pp. 4, 5, 7).

Finally an \emph{extension} of the concept \emph{alǵabr} must be mentioned, which is found already in the reckoning book of Alkarḫī (d. about 1030). It consists in Alkarḫī's subsuming the removal of fractions, too, that is, what Muḥammad b. Mūsā calls \emph{ikmāl}, under the concept \emph{ǵabr} (Cod. Gotha 1474, fol. 54ᵃ; \textsc{Hochheim}, Al Kâfî fîl Hisâb, part III, p. 10): If on one of the two sides of the equation there is an ‘exception’ \emph{istiṯnā}, that is, a subtractive quantity, one must add the same quantity on this side, so that the negative term (\AR{لفظ الاستثنا} \emph{lafẓ al-istiṯnā}, the expression of the exception) disappears, and on the \Pg{14}other side one must add just as much, so that the equality is preserved (\AR{لتبقى المعادلة}); this is completion \emph{alǵabr}. \emph{But it also takes place in yet another way.} For if one of the two sides is \emph{divided} by a number (\AR{مقدار} \emph{miḳdār}, amount), the expression of the division is made to disappear, while the equality is kept, by multiplying all that one has by this number. All this is done in order to bring the unknown nearer to the domain of the known and to remove it far from its own domain. \emph{All these operations belong to completion}, until the problem arrives in the domain of balancing \emph{muḳābalah}, that is, at the removal of the quantities associated with (the unknown).

From the wording one clearly recognizes the original use and the secondary extension of the concept. When therefore Ibn Ḫaldūn (1332–1406) in his Muḳaddama, in explaining \emph{alǵabr walmuḳābalah} (ed. Beirut 1886, p. 422), writes the sentence \AR{ويجبرون ما فيها من الكسر حتى تصير صحيحا} “and they set right what is broken in it, so that it becomes whole”, he has overlooked the main thing and has let himself be misled by the nearest sense of the word, that is, the “setting” of a broken limb, to a defective definition.

\ChHead{H2}{II. The Liber augmenti et diminutionis and the kitāb alǵamʿ waltafrīḳ}{II. The Liber augmenti et diminutionis and the kit\81\001b al\81\365am\82\277 waltafr\81\053\9036\063}{II. Liber augmenti et diminutionis}
It would not have been necessary to dwell so long on the title of the Algebra if the understanding of the whole development of mathematics did not depend on the interpretation of the terms, and if a piece of history were not contained already in the titles of the mathematical writings. I am thinking here, of course, also of the \emph{Liber augmenti et diminutionis}, which \textsc{Libri} published in 1838 in the first volume of his Histoire des Sciences Mathématiques en Italie, pp. 304 ff., and of the conjectures that have been expressed on the content of a work of Muḥammad b. Mūsā of which only the title \AR{كتاب الجمع والتفريق} \emph{kitāb alǵamʿ waltafrīḳ} has come down to us (\textsc{Cantor} I¹ p. 627, I² p. 687, I³ p. 730). Here there are difficulties which people have been trying for decades to clear up and remove. \textsc{Woepcke} seems to have been the first \Pg{15}to equate the Arabic title \emph{fīʾlǵamʿ waltafrīḳ} with the liber \emph{augmenti et diminutionis} (J. As., 6th series, vol. I, 1863, p. 514): “J'ajouterai que je trouve dans le Fihrist la mention de deux traités «de l'augmentation et de la diminution» (\AR{فى الجمع والتفريق}), \emph{c'est à dire} de la règle des deux fausses positions, par Send Ben Alî et par Sinân Ibn Alfath, précisément les mêmes qui avaient écrit aussi ... des traités de calcul indien ...” ⟨“I will add that I find in the Fihrist the mention of two treatises ‘on augmentation and diminution’ (\AR{فى الجمع والتفريق}), \emph{that is to say}, on the rule of the two false positions, by Send Ben Alî and by Sinân Ibn Alfath, precisely the same who had also written ... treatises on Indian reckoning ...”⟩. It is, however, highly doubtful whether these two titles may be identified with one another, for in Arabic “increase” is not \AR{جمع} \emph{ǵamʿ}, and “diminution” is not \AR{تفريق} \emph{tafrīḳ}. Liber augmenti et \emph{diminutionis} would be in Arabic \AR{كتاب الزيادة والنقصان} \emph{kitāb alzijādah walnuḳṣān}, while a \emph{kitāb fīʾlǵamʿ waltafrīḳ} would have to be translated somewhat like ‘liber de \emph{aggregatione et dispersione}’ ⟨‘book on collecting and scattering’⟩. The method of increase and diminution is better known under the name of the rule of “two errors” (reg. elchatayn = \AR{الخطاين} \emph{alḫaṭāʾain}) or of the double false position, also as the “rule of the two scales”. \textsc{Cantor} in his lectures (I³, p. 731) has given in German translation the first example from the Liber augmenti et diminutionis, in which the sense of the name is explained; the wording of the Arabic text can be followed more easily from the old Latin translation. In a later chapter of this translation (\textsc{Libri}, loc. cit., p. 324) the method is expressly called Capitulum numerationis ejus \emph{secundum augmentum et diminutionem}, i.e. \AR{باب حسابه بالزيادة والنقصان} ⟨“chapter of its reckoning by increase and diminution”⟩; in the heading and at the beginning of the book it is also called \emph{numeratio divinationis}, that is, “method of calculation by guessing”, which seems to be a free rendering of the Indian name “method with the assumed number”. The constantly recurring phrases \emph{errasti per ... addita} or \emph{cum ... additis}, \emph{errasti per ... diminuta} or \emph{cum ... diminutis} ⟨“you have erred by ... added”, “you have erred by ... taken away”⟩ (I have put dots in the place of the number word) correspond to Arabic \AR{خطات بزائدة} and \AR{خطات بناقصة} respectively, and cannot be expressed by \AR{بجامعة} or \AR{بمجموعة} and \AR{بمفرقة} respectively. These retranslations and critical doubts are fully confirmed by Behā eddīn's “Essence of the Art of Reckoning” (ed. \textsc{Nesselmann}, text p. 26), in which, in the explanation of the method of the two errors, the expression \AR{وان اخطأ بزيادة او نقصان} \emph{waʾin aḫṭaʾa bizijādatin au nuḳṣānin} is found, which \textsc{Nesselmann} translates somewhat freely by “but if it deviates to one side or the other (by plus or minus)”: in Latin it \Pg{16}would have been \emph{et si erravit per augmentum aut diminutionem} ⟨“and if he has erred by increase or diminution”⟩. Nor do the Arabic treatises on the “rule of two errors” which \textsc{Suter} has lately given in translation (Bibl. Math., 3rd series, vol. 8, 1907/8, p. 24 and vol. 9, 1908/9, pp. 111 ff.) give any support for the method's having been denoted by the words \emph{alǵamʿ waltafrīḳ}.

A last proof that the two titles are different can be derived from the fact that the mathematician Abū Kāmil Šuǵāʿ b. Aslam wrote both a book “on the two errors” and one on \emph{ǵamʿ} and \emph{tafrīḳ}. It is true that \textsc{Suter} (Zeitschr. f. Math. u. Physik, Suppl. z. 37. Jahrg., 1892, p. 70) wanted, with the help of a conjecture — the insertion of \AR{ويقال له} “it is also called” —, to weld the two into a single one, but this is done only for the sake of \textsc{Woepcke}'s translation, and therefore has no force as proof. As long as it has not been shown from the content of works still to be discovered, or by other compelling reasons, that the two titles mean the same, one will have to accept the opposite as right or probable.

But what can have been contained in a work on \emph{ǵamʿ} and \emph{tafrīḳ}? That some chapters or other of the \emph{art of reckoning} or of \emph{algebra} are concerned follows without doubt from the fact that the title is always mentioned in connection with writings of arithmetical content. Now the nearest meaning of \emph{ǵamʿ} is that of “uniting” or “summation”. In this sense \emph{ǵamaʿa} is used no less than four times in the first example mentioned above: \emph{Aggrega} ergo ..., postquam ergo \emph{aggregasti} ..., quod \emph{aggregatum est} ..., deinde \emph{aggrega} ... ⟨“Collect therefore ..., after you have collected therefore ..., what has been collected ..., then collect ...”⟩. A distinction is thus made in language between “adding to” and “increasing” and the “uniting” of given numbers into a sum. Now in the Algebra of Muḥammad b. Mūsā a special chapter is devoted to the addition and subtraction of various kinds of quantities that occur in equations; it is headed in the original \AR{باب الجمع والنقصان} \emph{bāb alǵamʿ walnuḳṣān}, in the old Latin translation \emph{Capitulum aggregationis et diminutionis} ⟨“chapter of collecting and diminishing”⟩. \textsc{Eneström} therefore conjectures (Bibl. Math., 3rd series, vol. 8, 1907/8, p. 184) that the work or works that bear the title \emph{fīʾlǵamʿ waltafrīḳ} are expansions of the Capitulum aggregationis et diminutionis. The possibility that such additions and subtractions are concerned cannot be dismissed. But the conjecture would remain uncertain even if proof \Pg{17}were brought that \emph{tafrīḳ} and \emph{nuḳṣān} are used as equivalents already in \emph{older} times. For we have no indications whatever that this chapter was treated in expanded form, outside the frame of the algebra, by anyone, let alone already by Muḥammad b. Mūsā.

The old lexica of the Arabs know nothing of \emph{tafrīḳ} in the sense of ‘taking away’ or subtraction. The second stem of the verb \AR{فرق} \emph{faraḳa}, from which the verbal noun \emph{tafrīḳ} is formed, always has only the meaning “to take to pieces, separate, scatter, bring into disorder”, never that of “taking away” or “diminishing”. The combination of \emph{ǵamʿ} and \emph{tafrīḳ} will therefore rather express the opposition of \emph{collecting — scattering} or of \emph{uniting — separating}. In the field of \emph{algebra} I find such an opposition only in the chapter on \emph{reckoning with brackets}. This too has been treated by Muḥammad b. Mūsā in its elements, when he shows how sums and differences are to be multiplied, and it would be possible that a special chapter was made of it. The expressions \emph{dissolutio} and \emph{compositio}, it is true, which occur in the Latin translation of Annairīzī's commentary on Euclid (\textsc{M. Curtze}, Anaritii Comm. ad Eucl. p. 89, \textsc{Cantor} I³ p. 387) and which could be interpreted as \emph{removing brackets} and \emph{taking out a factor} in our sense, are in the Arabic original\Note{\textsc{Besthorn} et \textsc{Heiberg}, Euclidis Elementa ex interpretatione al-Hadschdschadschii cum commentariis al-Narizii, Pars II, fasc. 1, 1905, pp. 8, 10 and elsewhere.} \AR{طريق التحليل} \emph{ṭarīḳ altaḥlīl} and \AR{طريق التركيب} \emph{ṭarīḳ altarkīb}, i.e. \Gr{μέθοδος ἀναλυτική} and \Gr{μέθοδος συνθετική} ⟨“analytic method” and “synthetic method”⟩. But since in the numerical example that Annairīzī gives for the passage summation is rendered by \AR{اجتمع} and the sum by \AR{مجموع} \emph{maǵmūʿ}, what is united, there could come into question as an expression for “taking apart”, beside the \AR{قسم} \emph{ḳasama} of the text, which refers to the division into two parts, also \AR{فرّق} and \AR{تفريق} \emph{tafrīḳ} (for a taking apart into numerous parts). Purely as a matter of language there is in any case no difficulty in this attempt at an explanation; but as a matter of fact the circumstance speaks against it, as with \textsc{Eneström}'s hypothesis, that it is not possible to point to an independent treatment of reckoning with brackets in the mathematical literature of the Arabs.

\Pg{18}The two questions of the meaning of the title and of the identification of the work with writings of Muḥammad b. Mūsā known from elsewhere, which had had to remain undecided up to this point, now find, when the treatise “Algoritmi de numero Indorum” published by \textsc{Boncompagni} in 1857 is brought in, a solution as surprising as it is simple.\Note{I had to have the Trattati d'aritmetica, whose first part is formed by the treatise named, sent here on account of quite another question, after the preceding investigations, which end with a ‘non liquet’ ⟨‘it is not clear’⟩, were already finished. It seemed to me useful to take them up unchanged, because nothing can show more clearly than this example the uncertainty of general considerations and the conclusiveness of proof from the literature.} One need only read the first paragraph of the work to the end to find it. The text runs:

\Quot{\emph{Dixit algoritmi}: laudes deo rectori nostro atque defensori dicamus dignas, que et debitum ei reddant, et augendo, multiplicent laudem, deprecemurque eum ut nos dirigat in semita rectitudinis et ducat in uiam ueritatis, et ut auxilietur nobis super bona uoluntate in his que decreuimus exponere ac patefacere \emph{de numero indorum} per .IX. literas, quibus exposuerunt uniuersum numerum suum causa leuitatis atque abreuiationis, ut hoc opus scilicet redderetur leuius querenti arithmeticam, id est numerum tam maximum quam exiguum, et quicquid in eo est \emph{ex multiplicatione et diuisione, collectione quoque ac dispersione} et cetera.}
\Quot{⟨\emph{Algorizmi said}: Let us speak praises worthy of God, our ruler and defender, praises that both render him what is due and by their increase multiply his praise; and let us beseech him to direct us in the path of righteousness and to lead us into the way of truth, and to help us, upon our good will, in the things that we have resolved to set forth and make plain \emph{about the number of the Indians} by nine letters, by which they set forth the whole of their number for the sake of ease and shortness, so that this work might be made easier for one who seeks arithmetic, that is, number, the greatest as well as the small, and whatever there is in it \emph{of multiplication and division, and also of gathering together and separating}, and so on.⟩}
Here the words \emph{ex collectione ac dispersione} testify with full certainty to an Arabic \AR{من الجمع والتفريق} \emph{min alǵamʿ waltafrīḳ}; the connection with \emph{ex multiplicatione et divisione} shows that the words are to be understood \emph{in the sense of addition and subtraction of ordinary numbers}, and the appearance of the two terms at the beginning of the treatise proves that the mysterious \emph{kitāb alǵamʿ waltafrīḳ} of Muḥammad b. Mūsā al-Ḫwārazmī is nothing else than the treatise \emph{de numero Indorum}, i.e. \emph{his book on reckoning with Indian numerals}. The original title of the work may have been \emph{kitāb alǵamʿ waltafrīḳ biḥisāb alhind}; Muḥammad b. Mūsā would then have used the two fundamental operations of reckoning to characterize his guide to reckoning in the same way as he used, of the four operations occurring in the solution of equations, the two most important for the title of his second \Pg{19}work. From the full title there can then have arisen, already in Arabic manuscripts, by an obvious simplification, the titles \emph{kitāb alǵamʿ waltafrīḳ} and \emph{kitāb alḥisāb alhindī}, which the Fihrist mentions side by side, and of which the latter lives on in \emph{Algoritmi de numero Indorum}. The simultaneous occurrence of the titles in later mathematicians, however, is explained quite simply by the fact that the work of Muḥammad b. Mūsā falls into two natural sections, a first part, which gives the presentation of the Indian \emph{system of numerals} — that is \emph{alḥisāb alhindī} or \emph{ḥisāb alhind} — and a second part, which treats \emph{reckoning} with the Indian numerals — that is \emph{alǵamʿ waltafrīḳ}. In \textsc{Boncompagni}'s edition the second, practical part of the treatise begins on \GoX{ar-la-8}{p. 8} with the words: Cum uolueris \emph{addere} numerum super numerum, uel \emph{minuere} numerum de numero, pone utrosque numeros in duobus ordinibus ⟨“When you wish to \emph{add} a number upon a number, or to \emph{subtract} a number from a number, put both numbers in two rows”⟩. It is easy to understand that later authors made two separate books of these two sections; others will have followed Muḥammad b. Mūsā and have treated the whole of reckoning now under the one, now under the other title.

Now that it is established beyond objection, on the ground of the Latin translation of the \emph{reckoning book} of Muḥammad b. Mūsā, that the pair of concepts \emph{ǵamʿ — tafrīḳ} \emph{can} mean addition and subtraction, we have to give ourselves an account of how this specialized technical meaning of \emph{tafrīḳ}, which appears surprisingly early, arose out of the opposition \emph{collectio — dispersio}. We first find a hint for the development of the concept in a passage of the first treatise of the Iḫwān aṣ-ṣafā, in which \emph{reckoning} as such is defined as \emph{uniting} and \emph{separating} of number: \AR{واما الحساب فهو جمع العدد وتفريقه} (ed. Bombay I, p. 23). Here we still have the quite general meaning of the two terms. How the technical meaning had to develop further from this is revealed to us by what Ibn Ḫaldūn says about the art of reckoning, which we give here after the Beirut edition of 1886 (p. 421):

\ArPar{ومن فروع علم العدد صناعة الحساب وهى صناعة علمية فى حساب الاعداد بالضم والتفريق فالضم يكون فى الاعداد بالافراد وهو الجمع وبالتضعيف تضاعف عددا باحاد عدد اخر وهذا هو الضرب والتفريق ايضا يكون فى الاعداد اما بالافراد مثل ازالة عدد من عدد ومعرفة الباقى \Pg{20}وهو الطرح او تفصيل عدد باجزاء متساوية تكون عدتها محصلة وهو القسمة وسواء كان هذا الضم والتفريق فى الصحيح من العدد او الكسر .... وكذلك يكون بالضم والتفريق فى الجذور ....}
“And to the branches of the science of number belongs the \emph{art of reckoning}, and it is a scientific\Note{\textsc{Quatremère} reads (Not. et extr. XVIII 1, p. 95) \AR{صناعة عملية}, and \textsc{De Slane} therefore translates \emph{art pratique} ⟨“practical art”⟩. The Beirut text is right.} art in reckoning with numbers by \emph{uniting} \emph{alḍamm} and \emph{separating} \emph{altafrīḳ}. Uniting \emph{alḍamm} takes place in the numbers in isolation\Note{I translate \emph{biʾlifrād} on account of the following \emph{biʾltaḍʿīf}; one could also read \emph{biʾlafrād} ‘with the single ones’.}, and that is \emph{addition} \emph{alǵamʿ}, and by means of \emph{doubling} (repetition), when one doubles (repeats) a number according to the units of another number, and that is \emph{multiplication} \emph{alḍarb}. And separating \emph{altafrīḳ} likewise takes place either in isolation\NoteAgain{16}, as in the \emph{removal} \emph{izālah} of a number from a number and the knowledge of what remains \emph{albāḳī}, and that is \emph{subtraction} \emph{alṭarḥ}, or in the \emph{taking apart} \emph{tafṣīl} of a number into equal parts whose number is determined, and that is \emph{division} \emph{alḳismah}. And in the same way this uniting and separating takes place in whole numbers or fractions ... and likewise it is with uniting and separating in the roots ...”

With this the development of the concept in terminology lies open. The concept of taking apart comprises both the taking away of an arbitrary part and the splitting of a number into equal parts. But the word \emph{tafrīḳ} was used in the narrower sense already early, without this specialization's passing over to the verb \emph{farraḳa} itself. Alkarḫī too uses the word \emph{tafrīḳ} only twice in his reckoning book, once as a chapter heading for the subtraction of algebraic expressions, another time in the combination \emph{alǵamʿ waltafrīḳ walzijādah walnuḳṣān} (loc. cit., fol. 54ᵃ); for subtracting itself he uses the word \AR{القى} \emph{alḳa} (Cod. Gotha 1474, fol. 52ᵃ: \AR{التفريق اذا اردت ان تلقى مقدارا من مقدار القيت كل جنس من جنسه}). The same holds of Behā eddīn's reckoning book, in which \emph{altafrīḳ} occurs in the heading p. 7 and p. 20, while in the text \AR{نقص} \emph{naḳaṣa} is used everywhere.

With inimitable brevity the commentary on Ibn al-Hāʾim's \AR{اللمع فى علم الحساب} \emph{allumaʿ fī ʿilm alḥisāb} (Cod. \Pg{21}Gotha 1483, fol. 2ᵇ) expresses the thought explained by Ibn Ḫaldūn, when it says: \AR{فالتحليل كالطرح والقسمة والتركيب كالجمع والضرب} “\emph{Dissolution} \emph{altaḥlīl} is like subtraction and division, and \emph{composition} \emph{attarkīb} is like addition and multiplication.” Here we have the expressions that Annairīzī used to translate \Gr{ἀνάλυσις} and \Gr{σύνθεσις}. It hardly needs pointing out that the terms \emph{alǵabr — alḥaṭṭ} too, which \textsc{Carra de Vaux} quotes after Ibn al-Hāʾim, are to be regarded as synonyms of \emph{alǵamʿ — altafrīḳ}.\Note{Cf. above \GoX{rk-en-12}{p. 12}. From the quotation in \textsc{Carra de Vaux} it does not appear which of the works of Ibn al-Hāʾim is meant by ‘Arithmétique’.}

We meet a further use of the term \emph{taḥlīl} among the Iḫwān aṣ-ṣafā, where the increase and \emph{decrease} of numbers is spoken of. When it is said here (ed. Bombay I, p. 23):

\ArPar{واما تحليل العدد الى الواحد فعلى هذا المثال الذى اقول انه اذا اخذ من العشرة واحد تبقى تسعة واذا القى من التسعة واحد تبقى ثمانية}
\noindent .... “And as regards the dissolving \emph{taḥlīl} of number towards one, it is done after these examples, in that I say that when one is \emph{taken away} from 10, 9 remains, and when one is \emph{cast off} from 9, 8 remains” etc. — it is easy to see that the verb \emph{ḥalla} is used in a way that bore within it the germ of the same narrowing of the concept as with \emph{tafrīḳ}. But usage has raised only for \emph{tafrīḳ}, not for \emph{taḥlīl}, the meaning ‘subtraction’ to general validity.

\ChHead{H3}{III. The Regula Sermonis}{III. The Regula Sermonis}{III. Regula sermonis}
To these discussions I add one more remark, on the \emph{method of inversion} taught in the Liber augmenti et diminutionis, which has been introduced into the history of mathematics by \textsc{Cantor} (I³, p. 732) “under the strange name of word reckoning, \emph{regula sermonis}”. The passage on which it depends runs (\textsc{Libri}, p. 312): “Quedam vero harum questionum investigantur secundum regulam que vocatur \emph{infusa}. Et ipsa est \emph{regula Job filii Salomonis divisoris} ... Ex eis vero est \emph{eius sermo qui dixit} ... Incipe igitur cum questione ab eius postremitate, et dic ....” ⟨“But some of these questions are investigated by the rule that is called \emph{infusa}. And this is \emph{the rule of Job, son of Solomon, the divider} ... And of these is \emph{his word who said} ... Begin therefore with the question from its end, and say ....”⟩ And further on, p. 313: “Et modus \emph{regule sermonis eius} est ....” ⟨“And the way of \emph{the rule of his word} is ....”⟩ In the first place it is clear that the senseless \emph{infusa} ⟨“poured in”⟩ has to be replaced by \emph{inversa} ⟨“inverted”⟩. Of the highest interest, \Pg{22}further, is that the method is also called the rule of the judge of inheritances or executor of wills Ajjūb b. Sulaimān — for so the word \emph{divisor} is without doubt to be translated, according to a marginal note of the manuscript, “Dicitur divisor qui res a defuncto relicta(s) partitur, [et] hoc apud Arabes” ⟨“He is called divider who shares out the things left by a dead man, [and] this among the Arabs”⟩. We see in this a confirmation of the conjecture that the art of reckoning and the art of solving equations found a place of cultivation not only among the astronomers but very particularly also among the notaries and scholars of law. If more than the three words \AR{فرائض ايوب البصرى} \emph{farāʾiḍ Ajjūb al-Baṣrī} had come down to us from Ḥāǵǵī Ḫalīfa (vol. IV, p. 398), the assumption that this Ajjūb is the Job filius Salomonis could be tested for its justification. \textsc{Suter} looks for Job (Bibl. Math., 3rd series, vol. 3, 1903, p. 350), like the author of the Liber augmenti et diminutionis, among the Spanish scholars of the 10th and 11th centuries. According to him two Eijūb b. Soleimān can come into consideration, who occupied themselves with the division of inheritances; the greater probability is in favour of Abū Ṣāliḥ Eijūb b. Soleimān of Cordova, who died in 914. A decision between the two conjectures will become possible only when the full name of the man of Baṣra is established, or \emph{the author Abraham} himself, who “compilavit et secundum librum qui Indorum dictus est composuit” ⟨“compiled” the book “and composed it after the book that is called that of the Indians”⟩. Even if, as \textsc{Suter} later sought to prove in a lecture at the Third International Congress of Mathematicians at Heidelberg in 1904 (cf. Verhandlungen, p. 558), the Egyptian Abū Kāmil Šuǵāʿ b. Aslam should be hidden behind the name Ibrāhīm — a conjecture that is supported with good reasons and gains in interest from the fact that it is just this author who is named in the Fihrist as the author of a \emph{kitāb alǵamʿ waltafrīḳ} as well as of a \emph{kitāb alḫaṭāʾain} (\textsc{Flügel}, Kitāb al-Fihrist, vol. I, p. 281) —, the man of Baṣra would have to be considered as the first Arabic writer to have introduced the Indian method of inversion into the technique of equations.

But when \textsc{Cantor} now asserts, loc. cit., that this method had the strange name of \emph{word reckoning} among the Arabs, a glance at the Latin text and the retranslation into Arabic shows that this assertion rests on a misunderstanding. In the text it says not \emph{regula sermonis} but regula sermonis \emph{eius}, and that is nothing more than the \Pg{23}literal rendering of the Arabic \AR{قياس قوله} \emph{ḳijāsu ḳaulihi}, an expression that says nothing else than “the rule that he states”, as it already says before, \emph{eius sermo qui dixit}, i.e. \AR{قول قائل} \emph{ḳaulu ḳāʾilin} ⟨“the word of one who says”⟩. So “word reckoning” will have to disappear in future from the list of mathematical terms.

\ChHead{H4}{IV. Survey of the Contents of the Algebra of Muḥammad b. Mūsā, and the Judgments on Its Sources from \textsc{Cossali} to \textsc{Cantor}}{IV. Survey of the Contents of the Algebra of Mu\9036\045ammad b. M\81\153s\81\001, and the Judgments on Its Sources from Cossali to Cantor}{IV. Contents and sources}
We return to the Algebra of Muḥammad b. Mūsā and obtain a first survey of its contents by putting the chapter headings together. It is known that the text of the book rests on the single Oxford manuscript CMXVIII Hunt. 214, which was completed in the year 743 of the Hijra, that is, about 1342 (\textsc{Rosen}, \GoX{ro-en-xiii}{p. XIII}). Its condition — it is written in a plain and legible hand, but unfortunately destitute of most of the diacritical points — would make a comparison with the Latin manuscripts that pass for translations or adaptations of the Arabic work seem very desirable, especially since here too much still needs to be established more exactly. That the translation of Gerard of Cremona published by \textsc{Libri} in the first volume of his history, pp. \GoX{ge-la-253}{253} ff., \emph{comprises only the first 50 pages of the original, that is, only the algebra in the narrower sense} without the geometry and the calculation of inheritances, was for example until recently noted nowhere in historical works. \textsc{Libri} himself, it is true, points out in a detailed footnote to p. 121 (La préface manque dans toutes les trois, et elles se terminent par le chapitre \emph{Conventionum negociatorum} ⟨“The preface is missing in all three, and they end with the chapter \emph{Conventionum negociatorum}”⟩) and in the preliminary remark to Note XII, \GoX{ge-la-253}{p. 253}, that the Latin translation of the three Paris manuscripts is incomplete. But in \textsc{Cantor} (I³ p. 719, I² p. 675) it says simply “an old Latin translation”, and also in the paper by \textsc{Björnbo} devoted to this translation (Gerhard von Cremonas Übersetzung von Alkwarizmis Algebra etc., Bibl. Math., 3rd series, vol. 6, 1905, p. 239) there is no reminder of this circumstance, which is neither self-evident nor indifferent. It is clear that by the suppression of the introduction, which expressly referred also to the geometrical part of the work and to the part on inheritance law, the appearance is created that the translated fragment is the whole book. Strikingly, \Pg{24}the translation of Robert Castrensis, completed about 1145, does not go further either, as appears from the information given by \textsc{Steinschneider} (Bibl. Math., 3rd series, vol. 1, 1900, p. 273), since it closes with the words \emph{que his attinent agendum est} = \AR{وهذا ما يتعامل الناس بينهم}. Only \textsc{L. C. Karpinski}, in his paper “Robert of Chester's translation of the algebra of Al-Khowarizmi” (Bibl. Math., 3rd series, vol. 11, 1910/11, p. 128), has again pointed out that the introduction and the sections on geometry and inheritance law are missing in all the old translations.

If we follow the division into chapters of the Arabic text, the following structure of the whole results:

(\emph{Introduction}, pp. \GoA{1}{1}, \GoA{2}{2}.) Invocation of God, praise of the Prophet, description of the laborious work of the scholars, account of the occasion for the writing of the book and of its purpose.

\DispC{[missing in \textsc{Libri}]}
[\emph{First main part} — without a heading; pp. \GoA{3}{3} to \GoA{50}{50}.] // Construction of the number system; definition of the kinds (\AR{ضروب} \emph{ḍurūb}) of numbers that occur in the method of calculation by completion and balancing; enumeration of the three \emph{simple} cases of equations; then examples:

\ListItem{“As regards the fortunes that are equal to the roots ...” (Three examples.)}
\ListItem{“As regards the fortunes that are equal to the number ...” (Three examples.)}
\ListItem{“As regards the roots that are equal to a number ...” (Three examples.)}
Short intermediate remark on the three \emph{compound} cases of equations; then examples:

\ListItem{“As regards the fortunes and the roots that are equal to the number ...” (Three examples.)}
\ListItem{“As regards the fortunes and the number that are equal to the roots ...” (One example.)}
\ListItem{“As regards the roots and the number that are equal to the fortune ...” (One example.)}
A closing remark leads over to the \emph{geometrical proofs} of the solutions: “And I have drawn a figure for each chapter of them, by which the reason of the halving is pointed out.” Three examples:

\ListItem{\Pg{25}“As regards the \emph{reason} why a fortune and ten roots are equal to thirty-nine dirhams ...” (Two different geometrical proofs with figures.)}
\ListItem{“As regards a single fortune and twenty dirhams which are equal to ten of its roots ...” (One figure.)}
\ListItem{“As regards three roots and four of number which are equal to one fortune ...” (One figure.)}
\emph{The chapter of multiplication} (\AR{باب الضرب} \emph{bāb alḍarb}; pp. \GoA{15}{15} to \GoA{19}{19} above).

\emph{The chapter of addition (aggregation) and subtraction} (\AR{باب الجمع والنقصان} \emph{bāb alǵamʿ walnuḳṣān}; pp. \GoA{19}{19}, \GoA{20}{20}).

\emph{Division} (\AR{القسم} \emph{alḳasm}, pp. \GoA{20}{20}, \GoA{21}{21})\Note{\textsc{Rosen}, by his headings On multiplication, On addition and subtraction, On division, has blurred the characteristic finding in the Arabic text that at \emph{division} the word ‘chapter’ is missing. If one follows up the striking fact that the “chapter of division” is separated from that of multiplication, and that not only here but also in the chapter of addition and subtraction there are examples of multiplication and division of roots, one discovers \emph{a complete confusion of the text}. The whole section in the \emph{bāb alǵamʿ walnuḳṣān} from \GoA{19}{p. 19}, line 12 (translation \GoX{ro-en-27}{p. 27}, line 2 from below) to \GoA{21}{p. 21} at the bottom (translation \GoX{ro-en-31}{p. 31} at \emph{Demonstrations}) belongs in a “chapter of multiplication and \emph{division}”. If it is taken out of its present place, the few sentences on addition and subtraction of aggregates are followed at once by the \emph{geometrical proofs}, whose beginnings are given above. \emph{In the Latin translation} (\textsc{Libri}, pp. \GoX{ge-la-269}{269} ff.) \emph{there is the same corruption of the text}; it has even advanced one stage further, by the dropping out of the words \emph{de divisione}.} . . . . . . . . . .

\ListItem{“As regards the \emph{reason} for the root of two hundred less ten, added to (united with) twenty less the root of two hundred ...” (Figure.)}
\ListItem{“As regards the \emph{reason} for the root of two hundred less ten, subtracted from twenty less the root of two hundred ...” (Figure.)}
\ListItem{“As regards one hundred and a fortune less twenty roots, to which are added (with which are united) fifty and ten roots less two fortunes ...” (Without a figure.)}
\emph{The chapter of the six questions} (pp. \GoA{25}{25} to \GoA{29}{29}). The first of the six ... The second question ... The third question ... The fourth question ... The fifth question ... The sixth question ...

\Pg{26}\emph{The chapter of mixed questions.} (Heading in a line of its own; 33 examples treated more or less fully; pp. \GoA{30}{30} to \GoA{48}{48} above.)

\emph{The chapter of commercial dealings} (\AR{باب المعاملات}, as heading; three examples. Pp. \GoA{48}{48} to \GoA{50}{50}).

\DispC{[\emph{Second main part} — without special emphasis:]\\[4pt] \emph{Chapter of measurement} (pp. \GoA{50}{50} to \GoA{64}{64}).}
The chapter is a loose stringing together of geometrical definitions, properties of figures and formulas, set off by catchwords.

\DispC{[\emph{Third main part} — with the heading set off:]\\[4pt] \emph{The book of testaments} (pp. \GoA{65}{65}–\GoA{122}{122}).}
\emph{A chapter of it on capital and debt} (pp. \GoA{65}{65} to \GoA{67}{67}; three examples worked out).

\emph{Another chapter on testaments} (pp. \GoA{67}{67}, \GoA{68}{68}; two examples explained).

\emph{Another chapter on testaments} (pp. \GoA{68}{68} to \GoA{71}{71}; two examples).

\emph{In another kind} (\AR{وجه}) \emph{of testaments} ... (pp. \GoA{71}{71} to \GoA{86}{86}. This beginning returns three times, twice with 4 and once with 8 examples.)

\emph{The chapter of the testament with the dirham} (pp. \GoA{86}{86} to \GoA{92}{92}; four examples).

\emph{The chapter of making whole} (\AR{باب التكملة} \emph{bāb altakmilah}, pp. \GoA{93}{93} to \GoA{98}{98}; seven examples).

\emph{The method of calculation in a turn of fate} (\AR{حساب الدور} \emph{ḥisāb aldaur}, computation of returns\Note{\textsc{Rosen}'s translation is wrong. The word \emph{daur} denotes the \emph{mutual exchange} (A for B, B for A), in our case an exchange of testator and heirs, when the heir dies first. But it can also be rendered more generally by ‘turn of fate’, in the sense of an unforeseen event that annuls or restricts the testamentary disposition.}).

\emph{A chapter of it on marriage in the} (last) \emph{illness} (pp. \GoA{98}{98} to \GoA{101}{101}; four examples).

\emph{The chapter of the setting free} (of slaves) \emph{in illness} (pp. \GoA{101}{101} to \GoA{116}{116}; fifteen examples, among them some with an appeal to Abū Ḥanīfah, the year of whose death was 767).

\Pg{27}\emph{The chapter of compensation in a turn of fate.} (\AR{العقر فى الدور} \emph{alʿaḳr fīʾldaur}, return of the dowry\Note{\textsc{Rosen}'s translation is wrong. What is meant is \emph{compensation} for the diminution of the value of a slave woman in consequence of cohabitation.}, pp. \GoA{116}{116} to \GoA{120}{120}; six examples, among them again some with an appeal to Abū Ḥanīfah).

\emph{The chapter of payment in advance in illness} (\AR{السلم فى المرض} \emph{alsálam fīʾl maraḍ}, surrender\Note{The word \emph{sălăm} usually means \emph{payment in advance} before receipt of the goods; but in the two examples delivery in advance or the pledging of goods seems to be meant. The corresponding verb \emph{áslama} is translated by \textsc{Rosen} as deliver.} in illness, pp. \GoA{121}{121}, \GoA{122}{122}; two examples).

This survey of the contents can already prompt reflection on the reasons that led the author to unite three subjects which in our view are quite heterogeneous under the collective title \emph{kitāb alǵabr walmuḳābalah}. It would also be easy to show how in the 10th and 11th centuries a separation takes place, so that algebra, commercial reckoning, practical geometry and the single parts of the practice of dividing inheritances are treated in separate writings. But since we are to be concerned for the present with the sources and models of Muḥammad b. Mūsā's Algebra and with the question of the degree of his independence, a short account of the judgments expressed on these things up to now must precede the new attempt to arrive at a decision.

Short and to the point, \textsc{Cossali} in 1797 sums up his conviction in his history of algebra.\Note{\textsc{Cossali}, Origine, trasporto in Italia, primi progressi in essa dell'algebra, Parma 1797. Since the work is not accessible to me at present, I must give the passage concerning our author after the translation of \textsc{Colebrooke} (Dissertation, p. LXXIX).} Nothing in the way of historical facts speaks for the view that Muḥammad b. Mūsā borrowed from the Greeks the algebra that he taught the Muhammadans. He came from a country that was far from Greece and borders on India, he was versed in the language of the Indians, occupied himself thoroughly with Indian writings, which he translated, corrected, excerpted and perfected, and he was the first teacher of algebra among the Muhammadans. If, then, he \Pg{28}did not take it from the Greeks, he must either have invented it himself or have borrowed it from the Indians; but the latter is the more probable.

On the basis of extensive studies in the sources of Indian mathematics and their comparison with the original text of the Algebra of Muḥammad b. Mūsā on the one hand, and with the arithmetic of Diophantus on the other, \textsc{Colebrooke} in 1817 comes to the same result in his \emph{Dissertation}: “Neither that comparison, nor the exclusive consideration of the \emph{Khuwárezmí's} performance, leads to any other conclusion, than, as before intimated, that, being conversant with the sciences of the Hindus, especially with their astronomy and their method of numerical calculation, and being the author of the earliest Arabic treatise on Algebra, he must be deemed to have learnt from the Hindus the resolution of \emph{simple and quadratic equations}, or, in short, Algebra, a branch of their art of computation.”

The circumstance too, that the form of presentation of the Arabic algebra deviates from the Indian and in some things rather resembles the Diophantine way of treatment, is according to \textsc{Colebrooke} of no weight against the fact that the Arabs came to know Diophantus only towards the end of the 10th century, and that the first work on algebra comes from an astronomer who had studied Indian mathematics in all its branches and made the Indian art of reckoning accessible to his countrymen (Diss. p. XXI). Indian and Greek algebra, he says, are sufficiently different to justify the assumption of an independent origin. But if one wished to assume that, in connection with astronomy and astrology, germs of algebra had also reached India from the Greek cultural world, this tender germ had in any case developed quickly and fruitfully on the favourable soil of India (Diss. p. XXII).

\textsc{Colebrooke} was the first to bring the Arabic text of the Algebra of Muḥammad b. Mūsā to light again and to make the chapters on the solution of quadratic equations accessible by translation. The \emph{complete edition of the text} by \textsc{F. Rosen} (1831) then offered the possibility of investigating the whole achievement of the author critically. \textsc{Rosen} himself does not express an opinion on the work as a whole, and in the question of the sources he places himself entirely at the standpoint of \textsc{Colebrooke} (cf. \textsc{Rosen}, Preface pp. \GoX{ro-en-ix}{IX}, \GoX{ro-en-x}{X}). But he sets out very thoroughly the differences between the form in which the Indian astronomers give their rules and the presentation of \Pg{29}Muḥammad b. Mūsā: “Bhaskara and Brahmagupta give dogmatical precepts, unsupported by argument, which, even by the metrical form in which they are expressed, seem to address themselves rather to the memory than to the reasoning faculty of the learner: Mohammed gives his rules in simple prose, and establishes their accuracy by geometrical illustrations. The Hindus give comparatively few examples ...: the Arab, on the contrary, is remarkably rich in examples, but he introduces them with the same perspicuous simplicity of style which distinguishes his rules. In solving their problems, the Hindus are satisfied with pointing at the result ...: the Arab shows the working of each example at full length, keeping his view constantly fixed upon the two sides of the equation, as upon the two scales of a balance ...”

\textsc{Rosen} is the first to stress the \emph{elementary character} of the first Arabic algebra, by pointing to the author's own words “that the caliph Al Mamun encouraged him to write a \emph{popular} work on Algebra”. We meet this hint also in \textsc{Libri} (loc. cit., p. 121, “un traité d'algèbre populaire” ⟨“a popular treatise of algebra”⟩), who seeks to support the sentence “Quant à l'algèbre, tout concourt à prouver que les Arabes l'ont reçue des \emph{Indiens}” ⟨“As for algebra, everything concurs to prove that the Arabs received it from the \emph{Indians}”⟩, pp. 118 ff., by stressing the quite different character of the algebraic problems treated by Diophantus.

From Muḥammad b. Mūsā's statement that the caliph's interest in the sciences had encouraged him to compose his work, \textsc{Sédillot} makes a commission of Almaʾmūn's, “de composer un traité d'algèbre populaire” ⟨“to compose a popular treatise of algebra”⟩ (Matériaux pour servir à l'hist., 1845–49, p. 447), or “de rédiger des éléments d'algèbre” ⟨“to draw up elements of algebra”⟩ (J. As., 5th series, II, 1853, p. 325). The double name \emph{Gebr et Mokabalah}, he says, had to all appearance served the Arabs to denote the work of Diophantus,\Note{This view seems to rest on the fact that in the Fihrist (p. 283, ed. \textsc{Flügel}) the work of Abu ʾlwafā bears the title \AR{تفسير كتاب ديوفنطس فى الجبر} ⟨“explanation of the book of Diophantus on algebra”⟩. But it is quite natural that Abu ʾlwafā, at the end of the 10th century, chose the current term in order to distinguish “algebra” from theoretical “arithmetic” \AR{ارثماطيقى}.} who had always rightly been regarded as the inventor, “le véritable inventeur” ⟨“the true inventor”⟩ (J. As., loc. cit., p. 326), of algebra. From the circumstance that Abu ʾlwafā (d. 998) translated Diophantus or commented on him, one must not conclude that only he made the Arabs acquainted with this author; he had also translated Euclid, and \Pg{30}yet the Elements of Euclid had been taught in the schools of Baghdad since the times of Hārūn al-Raschīd. \textsc{Rosen} too admitted that Muḥammad b. Mūsā solves his problems by the same rules that Diophantus followed, and which were only taught in a less easily intelligible way by the Indian mathematicians. If the Arab does not treat the indeterminate problems of the second and first degree, the explanation is found in the preface of the book; it was “un livre élémentaire, un manuel pratique à l'usage du peuple” ⟨“an elementary book, a practical manual for the use of the people”⟩, and the knowledge of the Arabs surely comprised a much wider field (un horizon plus vaste), since they even occupied themselves with equations of the third degree. The reasons adduced by \textsc{Rosen} for the Indian origin of Arabic algebra were thus little convincing; nor could any weight be given to the expression “qui Indorum dictus est” ⟨“which is called that of the Indians”⟩ in the Liber augmenti et diminutionis. If \textsc{Chasles} had proved that even our ten numerals were known to the Christian West already in the time of Boëtius, what was then left for the Indians? One must not forget that the work of Diophantus has come down to us only incomplete, and that we also possess none of the commentaries which the scholars of the Alexandrian school and the famous Hypatia herself had added. Could not the seven lost books contain higher theories? Could not a Greek of that time have perfected the algebra of his contemporary? Can Aryabhatta and Brahmegupta not simply have been copyists of the Alexandrian scholars? Everything spoke for Bhaskara's having drawn from Arabic sources, and Brahmegupta from Greek ones. The priority of the Greeks could be contested in the field of algebra as little as in other fields of science, and neither the Greeks nor the Arabs had had anything to learn from the Indians scientifically (p. 461).

It was necessary to render this sharp protest against the overestimation of the Indians in some detail, since it seems to have escaped both \textsc{Hankel} and \textsc{Cantor}. Whether \textsc{Woepcke} occupied himself more thoroughly with the question of the sources is not known to me; he seems to stand entirely on the ground of the received tradition, since he calls Alkhârizmî the author “que nous pouvons considérer comme l'introducteur par excellence de l'astronomie, de l'algèbre et de l'arithmétique indiennes parmi les Arabes de l'orient” ⟨“whom we can regard as the introducer par excellence of Indian astronomy, algebra and arithmetic among the Arabs of the East”⟩ (J. As., 6th series, vol. I, 1863, p. 514).

\Pg{31}We owe the first appreciation of the complete Algebra of Muḥammad b. Mūsā that arose from a critical consideration of the history of mathematics to \textsc{Hankel} (Zur Geschichte der Mathematik in Alterthum und Mittelalter, 1874, pp. 259 to 264 and p. 271). As regards Indian mathematics, there can according to him be no doubt that the men who developed it in its original manner were independent scientific investigators (p. 181). As far as the material side of algebra is concerned, they had, it is true, not got much beyond what Diophantus too had already achieved, but if one understands by algebra the application of arithmetical operations to compound quantities of every kind, be they rational or irrational numbers or spatial magnitudes, then \emph{the learned Brahmans of Hindustan are the true inventors} of the discipline. Their greatest achievement lay in the field of indeterminate analysis. Since Āryabhaṭṭa the Indians have known a method of solving the equation of the first degree $ax+by=c$ in whole numbers; \textsc{Hankel} calls the method of solving the indeterminate equation of the second degree the finest thing achieved in the theory of numbers before \textsc{Lagrange}. Since now, at the end of all Greek science, without mediation with what it had achieved up to then, algebra suddenly appears on Greek soil too, in a form such as can never occur at the beginning of an independent development, and in a state advanced indeed, yet unfinished and hasty, while in India there is an organically rich development of the science, which almost completely encloses the algebra of Diophantus, it is probable enough that the latter is only a branch torn from the tree of Indian science, which, transplanted to Alexandria, had indeed begun to shoot anew, but, unable to strike root, had soon perished without a trace (p. 204). The relation of Diophantus to the Indians was to be thought of in this way, that he already found a motley variety of problems, which he then, provided with acute developments of his own, put together in a form more in keeping with the Greek spirit (p. 205).

The first, purely mathematical part of Muḥammad b. Mūsā's Algebra too, in its meagreness, arouses little interest as to its matter. The deviations from the algebra of the Indians, however, are considerable enough to make difficulties for the assumption of an Indian borrowing. \textsc{Hankel} finds it especially striking \Pg{32}that Muḥammad b. Mūsā entirely ignored the symbolic language of his Indian models. But since there are considerable differences from Diophantus as well, there remains only the assumption that he worked after a tradition, and that with those operations \emph{al ǵebr wʾal muḳabala} he taught his countrymen nothing altogether new and foreign. This tradition must be presupposed among the \emph{Syrians} and the \emph{Persians}. Among them, under the double influence of Greek and Indian science, there may have developed this mediating algebra, which bears features of the one and of the other but is inferior to both in scientific value.

The highest estimate of Indian algebra, and the most decided denial of any connection between Arabic and Indian algebra, we find in \textsc{L. Rodet} (L'algèbre d'Alkhârizmi, J. As., 7th series, vol. 11, 1878, pp. 5 to 98). On the basis of a renewed study of the original texts this scholar comes to the following results:

1) There was in \emph{India}, at the latest since the end of the 5th century, a school of algebraists who had made astonishing progress in this branch of mathematical science. This school, perhaps fertilized by a first foundation of Greek knowledge, perhaps also in possession of scientific knowledge going back to Babylonian sources, is infinitely superior to the Greek school both in the generality of its ideas and in the elegance of its calculation.

2) The \emph{Arabs}, contrary to their own assurances, did \emph{not} bring Indian science to the West. Muḥammad b. Mūsā in particular taught nothing in his Algebra that recalls his predecessor Brahmagupta, older by almost a century, or even Āryabhaṭṭa, older by three centuries. His ideas, his method, his way of calculating are purely Greek and in many cases absolutely identical with what we see practised in the work of Diophantus.

\textsc{Rodet}'s investigation begins each time with a passage from Muḥammad b. Mūsā's Algebra and sets over against its methods the original passages from Bhāskara and Āryabhaṭṭa with translation, as well as quotations after \textsc{Colebrooke}'s translation of Brahmagupta, on the one side, and the Greek Diophantus with translation on the other; it extends to the treatment of positive and negative \Pg{33}quantities in algebraic expressions, to the procedure for setting up the final equation, to the method of solving the complete equation of the second degree and to the interpretation of the double solution in the case of two positive roots. The importance of terminology too is duly stressed: les expressions choisies par un écrivain créateur, comme Al-Khârizmi, d'un vocabulaire scientifique, permettent souvent d'appercevoir quelle est au fond l'idée qui l'a conduit au choix de ces expressions, et, par conséquent, de se rendre compte, jusque dans les plus intimes détails, de ses notions scientifiques ⟨“the expressions chosen by a writer who, like Al-Khârizmi, is the creator of a scientific vocabulary often allow one to perceive what the idea really is that led him to the choice of these expressions, and consequently to give oneself an account, down to the most intimate details, of his scientific notions”⟩. Less fortunate are remarks such as that Muḥammad b. Mūsā could have read Diophantus in a Syriac or Pehlevi translation or even in the original, and that the Bactrian Persians, among whom Al-Khârizmi grew up, had known the \emph{principes de l'algèbre grecque} ⟨“principles of Greek algebra”⟩. Nor does it surely prove anything for an acquaintance of Muḥammad b. Mūsā with Diophantus when an author of the 16th/17th century like Behā eddīn gives a definition of \emph{alǵabr walmuḳābalah} that is, according to \textsc{Rodet}, the literal translation of a passage of Diophantus (pp. 38, 39, 43). But above all, Bhāskara, who belongs to the 12th century, ought not to be brought into the field throughout, in the first place, as a witness for the higher level of Indian algebra against Muḥammad b. Mūsā.

Since \textsc{Rodet} no Sanskritist or Arabist has examined the text of Muḥammad b. Mūsā more closely. But quite recently an English scholar in Simla, \textsc{G. R. Kaye}, has devoted a new study to the mathematical writings and methods of the Indians, and has thereby come to results that are little flattering and directly opposed to \textsc{Rodet}'s glorification of the Indians. For our purpose it will be enough to give a few passages from the paper ‘Some notes on Hindu mathematical methods’ (Bibl. Math., 3rd series, vol. 11, 1910/11, pp. 289 ff.) in translation.\Note{\EdTag{This edition}Kaye wrote in English, Ruska quotes him in German; the English here is translated from Ruska's German and is not Kaye's own wording. The same holds of the two sentences of al-Bīrūnī that Kaye takes from Sachau's English.}

P. 289: “In India mathematics was always only the handmaid of religious ritual, which embraced certain sides of astronomy and astrology, and of commerce; it is questionable whether pure mathematics was ever cultivated for its own sake in this country. The rules were taught more or less as workmen's rules (\emph{rules of thumb}), which one had to know in order to carry out calculations that belonged to the correct performance of certain \Pg{34}religious or semi-religious ceremonies, or that one had to use for purposes of trade. The field of mathematics has never been regarded as essential for a higher education, and forms today very rarely a part of the course of study of the Sanskrit schools in India ....”

P. 298: “The Hindus have never been reliable judges of their own methods, and we must not neglect the opinions of contemporary foreigners when they are accessible. Fortunately we can cite the views of Alberuni, an able mathematician and level-headed critic, who visited India in the time between Brahmagupta and Bhaskara. The views of Alberuni are not particularly favourable to the Hindus as regards their mathematical abilities, but that takes nothing from the value of his criticism, as some Hindus think. He writes as follows (Alberuni's India ed. \textsc{E. C. Sachau} I, p. 25): ‘One finds mostly that even the so-called scientific theorems of the Indians are in a state of utter confusion, devoid of any logical order ..., since they cannot raise themselves to the methods of strictly scientific deduction.’ And further: ‘I began to set forth to them the elements on which this science rests, and to explain to them some rules of logical deduction and the scientific method of all mathematics; then they flocked together round me from all sides.’ The evidence that we have given is suited to confirm Alberuni's view; we must conclude that the Indian mathematicians had no interest in what we call mathematical \emph{method}. They gave no definitions, they preserved little logical order, they did not care whether the rules they used were properly proved or not, and were in general indifferent to fundamental principles. They never valued mathematics as a subject of study, and indeed their attitude to the science can be described as decidedly \emph{unmathematical}.”

The account that \textsc{M. Cantor} has given in the three editions of his Vorlesungen of the oldest history of Arabic mathematics, and in particular of the relations between Arabic and Greek or Indian mathematics, rests in the main on the translations contributed by \textsc{Colebrooke} and \textsc{Rosen} and on the preparatory work of \textsc{Hankel}; \textsc{Rodet}'s \Pg{35}investigations are quoted only a few times, in the discussion of Indian algebra. The relation of Muḥammad b. Mūsā to his sources is on the whole determined, without doubt rightly, in this way: “that as Indian there appears chiefly the art of reckoning, as Greek on the other hand, though not to the exclusion of every \emph{alteration} coming from India, algebra as well as geometry, in other words the properly scientific mathematics”. The judgment on the last half of the Algebra, in which “in the eyes of the author the centre of gravity of his task may well have lain”, has already been pointed out above. The \emph{measurements} are claimed as Greek, the “\emph{rule of three}, only improperly assigned to algebra, which appears in the continuation of Alchwarizmî's work and is not known to us in a similar way from Greek writers”, as Indian. At least the geometrical proofs for the solution of mixed quadratic equations are Greek; probably Greek algebra went through a completely independent development from Euclid by way of Heron to Diophantus; a century and a half after Diophantus Greek scholars appeared at the Persian court; much that has been preserved for us in Greek only in Diophantus may have been carried along by them; even though Alchwarizmî may have been the first Arabic writer on his subject, he by no means treated a subject new to his countrymen; rather, it must have been already known, through oral teaching, taken from personal transmissions of foreign knowledge or from writings composed in a language other than Arabic, what restoration and what opposition is. Greek elements predominate by far in the algebra; the name of the square of the unknown can by no means be derived from the Indian \emph{varga}, but well from the Greek \Gr{δύναμις}; the name “root” for the unknown could have arisen by various roundabout ways from \Gr{ῥίζη}; the name \emph{schai}, thing, recalls the Egyptian \emph{hau}; the sequence of the letters of the figures is Greek. Whoever wrote the sentence that unity is the root of every number and outside number must also have been well schooled in the theory of numbers of the Neopythagoreans and have possessed knowledge of speculative arithmetic that points back directly or indirectly to Nicomachus and Theon of Smyrna. But the introduction of algebra must have taken place a sufficiently long time before Alchwarizmî to make it possible \Pg{36}for those concepts, and the technical expressions invented for them, to have become current already among the \emph{experts} — for it was for such that Alchwarizmî wrote.

After \textsc{Cantor} there is still \textsc{S. Günther}'s Geschichte der Mathematik (I, Leipzig 1908) to be named; but the work, so far as our questions come into consideration, can make no claim to independence, and so only the judgment may be recorded that Muḥammad b. Mūsā was the first “really outstandingly productive” mathematician of the East, and that his algebraic mode of solution is “original” (loc. cit., pp. 201, 204).

The survey shows that there is hardly a conceivable solution of the question of the sources that has not been tried, and no view that would not be cancelled again by an opposite judgment. \emph{Progress in clearing up the points in dispute will be possible only by bringing in new manuscript sources, by discussing the external preconditions for the rise of a mathematical literature among the Arabs, by really entering into the intentions and aims of the author, and by a more exact analysis of the terminology.}

\ChHead{H5}{V. On the History of the Arabic Notations for Numbers}{V. On the History of the Arabic Notations for Numbers}{V. Notations for numbers}
It cannot be said often and emphatically enough that the Arabs who flooded the Persian and Roman provinces did not bring with them a jurisprudence or an administration ready-made, but were forced to take over the methods of administration and the forms of law of the conquered countries essentially unchanged. That they succeeded with astonishing speed in finding their way into the larger conditions, and in making their own not only the institutions of state but also all the other fruits of an old, fully ripened culture, is known. But that would surely have been impossible if the intellectual distance between the conquering people and the contemporary Persians, Greeks and Egyptians had been as great as it used to be assumed until quite recent times. In particular, one must not imagine the Arabs of the towns, the bearers of the intellectual and political movement, as half savages who before the appearance of Muhammad had been inaccessible to every cultural influence from the neighbouring peoples (\textsc{Cantor} \Pg{37}I³, p. 693), or who, even in the time at which they become important for the history of mathematics, could hardly have written. \textsc{Woepcke} in 1863 could still appeal for his sentence “lorsque les Arabes sortirent du désert ..., ils possédaient à peine l'écriture” ⟨“when the Arabs came out of the desert ..., they hardly possessed writing”⟩ to \textsc{Silvestre de Sacy}'s Mémoire of the year 1831,\Note{\textsc{F. Woepcke}, Mémoire sur la propagation des chiffres indiens, Journ. As., 6th series, vol. 1, p. 236.} but today \textsc{Silvestre de Sacy}'s Grammaire arabe of 1810 and the articles of \textsc{Gesenius} in the encyclopaedia of \textsc{Ersch} and \textsc{Gruber} from the year 1820 can no longer be used as sources for our knowledge of Arabic writing (\textsc{Cantor} I³, p. 707). Authentic documents and written monuments that reach back to the first time of Islam reveal the surprising fact “that the Arabic script already then possessed a form that differs hardly at all from the usual script, later called Neskhī \AR{نسخى}, but all the more from the angular, stiff ‘Kufic’ script, which had been taken for the mother of the cursive script”. It is now established that the Arabic script developed in the 4th and 5th centuries after Christ out of the Nabataean cursive; from its alphabet there arose, by the addition of the Arabic sounds \AR{ث}, \AR{خ}, \AR{ذ}, \AR{ض}, \AR{ظ}, \AR{غ}, the old Arabic alphabet, whose order of letters has been preserved in the numerical values given to these signs, \AR{ث} = 500, \AR{خ} = 600, \AR{ذ} = 700, \AR{ض} = 800, \AR{ظ} = 900, \AR{غ} = 1000.\Note{Cf. the article by \textsc{B. Moritz} in the Enzyklopädie des Islām, 7th fascicle, 1910, p. 399, and the plates of script belonging to it.} From its place of origin, which is to be looked for perhaps in Petra, perhaps in the kingdom of the Ghassanids then beginning to flourish, the script spread with trade to the north and the south. In the 6th century it was probably already known in the whole domain of the North Arabic language, and is likely to have been in use especially in the two towns that formed the starting point of the religious and national movement, in Mecca and Medina.

Quite inestimable sources for the history of the transfer of Graeco-Egyptian administrative and reckoning practice into the language and script of the Arab masters have been at our disposal for some time in the \emph{papyri of el-Faijūm} and other places of discovery (collection of Archduke \textsc{Rainer}), and for some years in those of the \emph{find of Aphrodito}. A survey, accessible also to the non-Arabist, \Pg{38}of the treasures of the first-named collection is contained in the “Führer durch die Ausstellung” in its “Arabische Abtheilung”, prepared by \textsc{J. von Karabacek} (Vienna 1894); the most important Arabic-Greek documents of the find of Aphrodito have been published and treated by \textsc{C. H. Becker}.\Note{\textsc{C. H. Becker}, Veröffentlichungen aus der Heidelberger Papyrus-Sammlung III. 1, Papyri \textsc{Schott-Reinhardt} I, 1906. By the same, Neue arabische Papyri des Aphroditofundes, Der Islam, vol. 2, 1911, p. 245.} Taken together they give an almost unbroken picture of the progressive Arabization of writing and accounting, and at the same time also the proof that the Arabs held fast to the \emph{Greek numerals} for a surprisingly long time and tenaciously. Many documents of authorities, even decrees of Arab generals from the time of the conquest, are written only in Greek; but one may assume that the conquerors knew how to win recognition for their own language at once as well, and that \emph{bilingual decrees} like that “document of the sub-general ʿAbd allâh ibn Ǵâbir, drawn up in the 22nd year of the Hijra, on 25 April 643 A.D., as magnificent as it is inestimable, which is preserved in the papyrus collection of Archduke \textsc{Rainer} as the oldest written monument of Islâm”,\Note{\textsc{J. v. Karabacek}, Zur orientalischen Altertumskunde, Sitzungsber. der ph.-hist. Kl. d. Kais. Ak. d. W., vol. 161, 1909, p. 62. The Greek part was written by the notary and deacon John, the Arabic by Ibn Ḥadīd.} are by no means an exception. While the settled peasant population still used the Coptic language, and the trading and manufacturing population of the towns and the officials mainly the Greek language in business dealings, the Arabs who had become at home in the country wrote their letters and communications just as naturally in Arabic. The highest government authorities could be the earliest to think of drawing up their official orders \emph{only} in Arabic; their dissemination in the province of foreign speech could still take place only by the issue of bilingual documents or by the making of Greek and Coptic translations. In the decree mentioned above the Arabic stands in the second place, later the reverse is more frequent; from the year 80 of the Hijra a purely Greek decree is still known. In the bilingual documents from the time of the governor Qorra b. Šarīk (in office 90–96 of the Hijra = 708–714 A.D.), which \textsc{C. H. Becker} has published, loc. cit., the numbers of the Greek text, standing in the second place, \Pg{39}which was in any case the more important one for the recipients, always appear first “in numerals”, then “in words”, the number of the year in numerals; in the Arabic text all statements of number are written out in words. An example (\textsc{C. H. Becker}, Papyri \textsc{Schott-Reinhardt}, pp. 82/83; cf. the picture of the document on plate VI) may serve as evidence:

\par\addvspace{5pt}\needspace{6\baselineskip}\NumAr{3}{..... انّه اصابكم من}
\nobreak\NumAr{4}{جزية سنة ثمان وثمنين اربع مائة دينٰر واحد وستّين}
\nobreak\NumAr{5}{ونصف دينٰر عددا ومن ضريبة الطعام مئتين إردبّ}
\nobreak\NumAr{6}{قمح وسبعين إردبّا وثلث إردبّ ونصف ويبة}
\nobreak\NumAr{7}{وكتب راشد فى صفر من سنة احدى وتسعين}
\ShortRule
\NumLine{9}{... \Gr{Ἔλαχεν ὑμῖν} (\Gr{ὑπὲρ}) \Gr{δημοσίω}(\Gr{ν}) \Gr{ἰνδ}(\Gr{ικτι})\Gr{ό}(\Gr{νος}) \Gr{ϛ κ}(\Gr{α})\Gr{τὰ Ἀρ}(\Gr{αβας})}
\NumLine{10}{\Gr{ἔτου}(\Gr{ς}) \Gr{πη αρ}(\Gr{ί})\Gr{θ}(\Gr{μια}) \Gr{ν}(\Gr{ομισμάτια}) \Gr{υξα}𐅵 \Gr{τετρακοσίω}(\Gr{ν}) \Gr{ἑξήκοντα ἓν ἥμισυ}}
\NumLine{11}{(\Gr{ὑπὲρ}) \Gr{ἐμβολῆ}(\Gr{ς}) \Gr{σί}(\Gr{του}) \Gr{ἀρτ}(\Gr{άβας}) \Gr{σο }\Strk{\Gr{γ}}\Gr{ }\Strk{\Gr{ι}}\Gr{β διακοσία}(\Gr{ς}) \Gr{ἑυδομήκοντα τρίτον}}
\NumLine{12}{\Gr{δωδέκατο}[\Gr{ν}] [\Gr{μόνα}. \Gr{Ἐ}]\Gr{γρά}(\Gr{φη}) \Gr{μη}(\Gr{νὸς}) \Gr{Θω}(\Gr{θ}) \Gr{ἰνδ}(\Gr{ικτι})\Gr{ό}(\Gr{νος}) \Gr{ὀγδόης}}
\NumLine{13}{... \Gr{σίτου ἀρτ}(\Gr{ά})\Gr{βας σο }\Strk{\Gr{γ}}\Gr{ }\Strk{\Gr{ι}}\Gr{β}.}
\emph{Arabic text:}

\NumLine{3}{“..... There has fallen to you of}
\NumLine{4}{the money tax of the year eighty-eight\Note{Greek 88.} four hundred and sixty-one}
\NumLine{5}{and a half dinars\Note{Greek “461$\tfrac{1}{2}$, four hundred, sixty, one, a half”.} of counted coin, and of the levy in kind two hundred}
\NumLine{6}{and seventy irdabbs of wheat and a third of an irdabb and half a waiba\Note{Greek “artabas of grain 270 $\tfrac{1}{3}$ $\tfrac{1}{12}$, two hundred, seventy, one third, one twelfth, only”.}}
\NumLine{7}{And Rāšid has written (this) in Ṣafar of the year ninety-one.”}
In the year 87 of the Hijra (706 A.D.), according to the reports of the Arabic historians, ʿAbdallāh, the son of the caliph ʿAbdalmelik, introduced Arabic administration in Egypt. About the same time the caliph Alwalīd in Damascus had forbidden the use of the Greek language in the keeping of the tax registers, \emph{but had to allow an exception for the numerals}, “parce qu'il était impossible d'écrire en arabe un, ou \Pg{40}deux, ou trois, ou huit et demi, etc.” ⟨“because it was impossible to write in Arabic one, or two, or three, or eight and a half, etc.”⟩\Note{\textsc{Woepcke}, loc. cit., p. 237; after Theophanis Chronographia, Paris 1655. Repeated by \textsc{Cantor} I³, p. 709.} That the innovation of a purely Arabic administration could not yet be carried through is now proved by our texts; but above all the passage brought in by \textsc{Woepcke} is documented and confirmed by the numerous documents, spread over the whole eighth and ninth centuries, in decreasing frequency but still reaching into the tenth century, and in one example even dated from the year 513 of the Hijra, that is, 1120 A.D., which contain Greek numerals in the middle of the Arabic text and are therefore called “Arabic-Greek” in \textsc{Karabacek}'s “Führer”. The \emph{Coptic} numerals too, which are only a slight modification of the Greek, may have been used in Egypt (\textsc{Woepcke}, loc. cit., p. 238), but such Arabic documents from an old time do not yet seem to be known. Of special interest in our connection is a palimpsest from the beginning of the 9th century, which already in the 7th century, as the old strokes of the writing show, had been used by an Arab who was practising the writing of the Greek letter numerals. It contains in two rows the Greek letter numerals from \Gr{α} to \Gr{ι} and, above the first two, the Arabic number words (Führer no. 649).

Compared with these documents, those with \emph{Arabic} letter numerals are quite strikingly few. A writing exercise from the 9th century, which contains the Arabic and Greek letter numerals set over against one another, shows the transfer and the simultaneous use of the signs. The oldest documentary example that has become known so far is a bilingual tax document from the 8th century, which in the Arabic text, standing in the second place, gives the amount of the tax also in Arabic letter numerals (Führer no. 605). The next example, which is also exactly dated, from the year 851, is a balance of the treasury of el-Faijūm (Führer no. 761). \textsc{Karabacek} supposes that this manner of reckoning had for the great mass a rather secret character, especially since it lacked the differentiation of the single letter values by the diacritical points; I see an obstacle to its spread in accounting also in the fact that these combinations of letters did not stand out clearly enough from the text in words and could easily give occasion for confusions and errors. Once the numbers had been rendered by the Arabic words, one could also leave out the signs, \Pg{41}and so in all connected texts that do not contain tabular compilations or otherwise accumulated numbers, the writing of numbers in words has remained in use until today, which may be a step backwards from the standpoint of the mathematician but has the advantage of greater certainty.\Note{From abbreviations of the writing in words have arisen the Dīwānī or chancery numerals, which \textsc{S. de Sacy} has illustrated on Tab. VIII of his Grammaire arabe; the merchants' numerals too, which \textsc{W. St. Clair-Tisdall} illustrates under the name \emph{Siyāq} Method of Reckoning in his Modern Persian Conversation-Grammar (Heidelberg 1902), p. 220, are nothing else than strongly abbreviated writing in words.} If it is right that the use of the letters as numerals is to be traced back to Miletus and the 8th century B.C.,\Note{\textsc{W. Larfeld}, Handbuch der griech. Epigraphik, vol. I, 1907, pp. 419 ff.} then the notations for numbers of the Hebrews and Syrians, which are founded on the use of the alphabet, must have been invented after the Greek model. The normal Semitic alphabet of 22 letters at first led smoothly through units and tens. Then there were still 4 signs left, which could be used for the numbers 100 to 400, but the question was how the remaining 5 hundreds were to be represented. The older Hebrew and the Syriac notation use the nearest way out, by forming the higher hundreds additively from signs for the lower ones, setting thus 500 = \RtoL{\Wd{HE}{תק}} = 400 + 100 etc. up to 900 = \RtoL{\Wd{HE}{תתק}} = 400 + 400 + 100. The same procedure is to be found, according to \textsc{S. de Sacy}, also in Arabic manuscripts. More interesting is a second Syriac procedure, which simply puts for the hundreds the letters of the tens with the addition of a diacritical point, for thereby the number of the numeral letters is reduced to two enneads. From here it is understandable how Arabic writers — I mention, besides An-nadīm, the author of the Fihrist, to whom \textsc{L. C. Karpinski} recently drew attention again,\Note{\textsc{L. C. Karpinski}, Hindu numerals in the Fihrist, Bibl. Math., 3rd series, vol. 11, 1910/11, p. 121, with a reduced reproduction of the signs after the Fihrist, p. 120.} also the manuscript treated in \emph{my} Ḳazwīnī studies\Note{\textsc{J. Ruska}, Ḳazwīnīstudien, Der Islam, vol. 4, 1913, p. 258.} — could take the Indian numerals for nine basic signs which, by the addition of one or two diacritical points, render the numerical values of the groups of letters \AR{ى} to \AR{ص} and \AR{ق} to \AR{ظ}. Here the point-shaped zeros of the tens \Pg{42}and hundreds, and those of 1000, are simply taken as diacritical points (Fihrist pp. 18/19):

\ArPar{وذكر هذا الرجل المقدّم ذكره انّهم فى الاكثر يكتبون بالتسعة الاحرف على هذا المثال ١ ٢ ٣ ۴ ٥ ٦ ٧ ٨ ٩ فاذا بلغ الى ط اعاد الحرف الاوّل ونقّطه تحته على هذا المثال \Dd{1}{١} \Dd{1}{٢} \Dd{1}{٣} \Dd{1}{۴} \Dd{1}{٥} \Dd{1}{٦} \Dd{1}{٧} \Dd{1}{٨} \Dd{1}{٩}\LR{\EndRtl \Note{The points that are missing in places in the manuscript, and the numeral 8 and \AR{ض} respectively of the second series, have been supplied according to the sense.}} فيكون ى ك ل م ن س ع ف ص يزاد عشرة عشرة فاذا بلغ الى صاد يكتب على هذا المثال وينقط تحت كل حرف نقطتين هكذا \Dd{2}{١} \Dd{2}{٢} \Dd{2}{٣} \Dd{2}{۴} \Dd{2}{٥} \Dd{2}{٦} \Dd{2}{٧} \Dd{2}{٨} \Dd{2}{٩} فيكون ق ر ش ت ث خ ذ )ض( ظ\LR{\EndRtl \NoteAgain{37}} فاذا بلغ ظ كتب الحرف الاوّل من الاصل وهو هذا \Dd{3}{آ} )\LR{read} ا( ونقط تحته ثلث نقط هكذا )\LR{supply} \Dd{3}{ا}( فيكون قد اتى على جميع حروف المعجم ويكتب ما شاء ۞}
I again add the \emph{literal} translation, since the one given by \textsc{L. C. Karpinski}, which comes from Dr. \textsc{A. Yohannan}, being “free”, is, like all so-called free translations, not to be used for critical historical investigations.

“And this man, who was mentioned before, mentioned that they mostly write with the nine characters, after these examples: 1 2 3 4 5 6 7 8 9; when he has then come to ṭ, he repeats the first character and provides it with one point beneath, after these examples: \Dd{1}{1} \Dd{1}{2} \Dd{1}{3} \Dd{1}{4} \Dd{1}{5} \Dd{1}{6} \Dd{1}{7} \Dd{1}{8} \Dd{1}{9}, so that it becomes j k l m n s ʿ f ṣ, being increased from ten to ten; when he has then come to ṣ, he writes after these examples and sets under each character two points, as follows: \Dd{2}{1} \Dd{2}{2} \Dd{2}{3} \Dd{2}{4} \Dd{2}{5} \Dd{2}{6} \Dd{2}{7} \Dd{2}{8} \Dd{2}{9}, so that it becomes ḳ r š t ṯ ḫ ḏ ḍ ẓ; and when he has then reached the ẓ, he writes the first character from the beginning, namely this one: 1, and sets three points under it, as follows: \Dd{3}{1}, and it comes about in this way that he arrives at the totality of the characters of the (Arabic) alphabet and writes what he will.”

The two changes of the text at \AR{\Dd{3}{آ}} follow of themselves from the context. That “these subscript dots are used here only as we use Roman numerals” (\textsc{Karpinski}, p. 123, line 3 from below) is an untenable assumption; in the second row of letters there is not “\AR{ض} or \AR{غ} omitted”, as is remarked exactly after \textsc{Flügel} (Kitâb al-Fihrist II, p. 10 on I, p. 19), but without doubt only \AR{ض}; the last \Pg{43}row of letters is not that of the “Persian letters” — the word \emph{muʿǵam} denotes the whole Arabic alphabet — and represents not “the higher hundreds and 1000” but all the hundreds without the thousand. The author forgets in the following sentence to mention the letter numeral \AR{غ} expressly, as indeed he no longer specially stresses the progress from 100 to 100 either.

There is no reason at all to doubt the genuineness of the passage in the Fihrist (\textsc{Eneström} in Jahrb. über d. Fortschr. d. M., vol. 41, 1910, p. 53); it refers without question to the Indian numerals — these are for the Arab just as much “characters” as his own alphabet — and finds its analogue in other Arabic treatises on the scripts of the peoples.\Note{At its end the text would also admit the interpretation that the Indian can write all the letters of the Arabic alphabet with the help of his 9 signs furnished with diacritical points. Without doubt some Arabs who came to foreign countries also possessed knowledge of foreign script and language. But one must beware of concluding, from the interest of single authors and their positive knowledge, that this knowledge was generally spread. Whatever these contributed was very soon distorted beyond recognition in the hands of ignorant copyists. This is seen from the specimens of script given in the Fihrist, pp. 13 to 20, as well as from those of the Berlin Cod. \textsc{Pertsch} 345 (Ḳazwīnīstudien pp. 17, 257). A certain knowledge of the Hebrew script seems still to occur most frequently; what is otherwise passed off as foreign script is mostly nothing but a mixture of Arabic characters and ligatures with Indian numerals or quite senseless flourishes. What the manuscripts offer is reproduced typographically in the Bombay edition of the Iḫwān aṣ-ṣafā I p. 110; how far the nonsense is carried is shown by a statement on the \emph{Persian} script, according to which the nine signs \AR{يك دو سه چهار پنج شش هفت هشت نه}, that is, the Persian number words from 1 to 9 written out, are said to be \emph{Persian letters}!}

The points set \emph{above} the Ġobār numerals in \textsc{de Sacy} (Gramm. arabe I, Tab. VIII) to denote the tens and hundreds are of course also nothing else than zeros; but from the arrangement of the 3 points for the number 1000 (\AR{\Dd{a}{ا}}) one gains the impression that the origin of the points was completely forgotten in the source used by \textsc{de Sacy}, or at least unknown to the copyist. \textsc{Karpinski} mentions points set above after Ibn Waḥšija (Bibl. Math., 3rd series, vol. 13, 1913, p. 98).

The third ennead is filled up in the later \emph{Hebrew} way of writing numbers — now perhaps after the analogy of the Arabic — by the addition of the final letters, in the Arabic \Pg{44}by the six new letters added to the common Semitic alphabet, \mbox{\AR{ث خ ذ ض ظ غ}}.\Note{The \AR{ث}, like the signs preceding it, arose from the \AR{ت} by the addition of an upper point.} That this Arabic way of writing did not come up only in the 5th century of the Hijra, as \textsc{de Sacy} supposes (Gr. arabe, I, p. 74, note 6), is proved both by the specimens published by \textsc{Karabacek} — according to the Führer, p. 201, \AR{ط} (for \AR{ظ}) with the numerical value 900 occurs already in the year 851 — and by the writings of the Iḫwān aṣ-ṣafā, which come from the 10th century. Where and how long the common Semitic notation mentioned by \textsc{de Sacy}, loc. cit., p. 74, still existed beside this specifically Arabic one would have to be investigated exactly.

Through the surplus sixth letter the Arabic script for numbers gains the possibility of representing the thousands and all powers of a thousand, to any height, conveniently and without accents and other auxiliary signs. A table of this kind is found in the Bombay edition of the writings of the Iḫwān aṣ-ṣafā, vol. I, p. 25; the following survey shows in simplified form the range of numbers represented by it:

\RkTab{\renewcommand{\arraystretch}{1.25}\begin{tabular}{|r@{\enspace}r|r@{\enspace}r|r@{\enspace}r|r@{\enspace}r|r@{\enspace}r|r@{\enspace}r|}\hline 1 & \AR{ا} & 10 & \AR{ى} & 100 & \AR{ق} & 1000 & \AR{غ} & 10\,000 & \AR{يغ} & 100\,000 & \AR{قغ}\\ 2 & \AR{ب} & 20 & \AR{ك} & 200 & \AR{ر} & 2000 & \AR{بغ} & 20\,000 & \AR{كغ} & 200\,000 & \AR{رغ}\\ 3 & \AR{ج} & 30 & \AR{ل} & 300 & \AR{ش} & 3000 & \AR{جغ} & 30\,000 & \AR{لغ} & 300\,000 & \AR{شغ}\\ 4 & \AR{د} & 40 & \AR{م} & 400 & \AR{ت} & 4000 & \AR{دغ} & 40\,000 & \AR{مغ} & 400\,000 & \AR{تغ}\\ 5 & \AR{ه} & 50 & \AR{ن} & 500 & \AR{ث} & 5000 & \AR{هغ} & 50\,000 & \AR{نغ} & 500\,000 & \AR{ثغ}\\ 6 & \AR{و} & 60 & \AR{س} & 600 & \AR{خ} & 6000 & \AR{وغ} & 60\,000 & \AR{سغ} & 600\,000 & \AR{خغ}\\ 7 & \AR{ز} & 70 & \AR{ع} & 700 & \AR{ذ} & 7000 & \AR{زغ} & 70\,000 & \AR{عغ} & 700\,000 & \AR{ذغ}\\ 8 & \AR{ح} & 80 & \AR{ف} & 800 & \AR{ض} & 8000 & \AR{حغ} & 80\,000 & \AR{فغ} & 800\,000 & \AR{ضغ}\\ 9 & \AR{ط} & 90 & \AR{ص} & 900 & \AR{ظ} & 9000 & \AR{طغ} & 90\,000 & \AR{صغ} & 900\,000 & \AR{ظغ}\\\hline\end{tabular}}
To write numbers of any size presents no difficulty at all by this scheme; the repetition of the sign \AR{غ} yields the million \AR{غغ} and the higher powers of 1000, as among the Greeks the powers of 10 000 are represented by the repetition of Mu.\Note{What is reported of the writing of large numbers among the Syrians in \textsc{A. Th. Hofmann}'s Grammatica Syriaca of the year 1827, p. 82, in the revision of \textsc{A. Merx} 1867, pp. 15/16 (cf. also \textsc{R. Duval}, Traité de gramm. syr., 1881, pp. 15/16), gives the impression of a learned invention of the grammarians and has hardly been really used anywhere.}

\Pg{45}Only from the Indian numerals could one hit upon the method, given by Albērūnī (973–1048) in his Chronology and, following him, by Alḫāzinī (d. about 1130) in his “Balance of Wisdom”,\Note{Cf. \textsc{E. Wiedemann}, Beiträge zur Gesch. d. Naturw. XIV, in Sitzungsber. d. Phys.-med. Sozietät in Erlangen, vol. 40, 1908, p. 19, note ³, and p. 50.} of using the Arabic letter numerals to safeguard large numbers written in numerals, in such a way that for example 37045 was represented by \mbox{\AR{ج ع د ه}} or 50086 by \mbox{\AR{و ح ث}}. I do not know whether more frequent use was made of this, or whether the example developed in the chessboard problem is only a fancy of Albērūnī's.

The \emph{Hebrew} letter numerals \RtoL{\Wd{HE}{א}} to \RtoL{\Wd{HE}{ט}} in place of the numerals, and a circle for the zero, are used by Abraham ibn Ezra (1092–1167) in his reckoning book.\Note{\textsc{M. Silberberg}, Sefer ha-Mispar, Das Buch der Zahl, ein hebräisch-arithmetisches Werk des R. Abraham ibn Esra, 1895, pp. 2 and 95.} Byzantine examples of a use of the \emph{Greek} letters \Gr{α} to \Gr{θ} with a special sign \Uni{03DF}{\Kop} for zero, and of numerals with point-shaped zeros, have been published by \textsc{J. L. Heiberg} in the Festschrift for \textsc{Cantor} (Abhandlungen zur Gesch. d. Math., 9. Heft, 1899, p. 165 and p. 173 above; cf. also p. 174). They belong to manuscripts of the 15th century\Note{Somewhat older is Maximus Planudes, cf. \textsc{Cantor} I³, p. 510.} and in many parts betray by arrangement and matter an Arabic source. Thus the \Gr{διπλασιασμὸς τοῦ ζατρικίου} ⟨“doubling of the chessboard”⟩ (= \emph{šaṭranǵ}) is not missing either, with the wrong number

\DispC{\Gr{θ γ η ζ β α β }\Uni{03DF}{\Kop}\Gr{ γ ϛ η ε δ ζ ζ ε η }\Uni{03DF}{\Kop}\Gr{ η}, that is\\[4pt] 9. 3 8 7. 2 1 2. 0 3 6. 8 5 4. 7 7 5. 8 0 8, which\\[4pt] 9. \emph{2 2 3. 3 7} 2. 0 3 6. 8 5 4. 7 7 5. 8 0 8 ought to be;}
\noindent the Indian numerals are called \Gr{ἀριθμοὶ Περσικοί} ⟨“Persian numbers”⟩, the rule of three is called \Gr{ὁ τῆς λογιστικῆς μάντις} ⟨“the diviner of the art of reckoning”⟩.

For the history of the spread of the Indian numerals to the West it is necessary to keep literary reports on the \emph{system} of the nine signs and documentary or literary proofs of their actual \emph{use} in science or practice strictly apart. What has been asserted in older and more recent times about the Neopythagoreans, or put forward as a conjecture, must be left out of play here, just like the forged Boetius. The oldest unobjectionable report on Indian reckoning was discovered by \textsc{F. Nau} in a writing of the Syrian Severus Sabokht of the year 662 (Journ. As., 10th series, vol. 16, \Pg{46}1910, p. 225). The author\Note{\textsc{Karpinski}, in his paper Hindu numerals among the Arabs (Bibl. Math., 3rd series, vol. 11, 1910/11, p. 98), wrongly gives the date 622 A.D. Nor is Severus Sabokht “a certain S. S.”, but a great figure of Syriac literature, as \textsc{Nau} himself hints in the paper named: “homme de grande valeur qui a influé beaucoup sur la littérature syriaque — il a été évêque de son monastère, il en a fait un \emph{centre d'études grecques} ... Nous pouvons être certains que la connaissance des chiffres indiens, constatée en 662 au bord de l'Euphrate (i.e. on the upper Euphrates in the monastery of Qennešrīn near Niṣibis) chez Sévère, a été transmise par lui à des nombreux disciples” ⟨“a man of great worth who had much influence on Syriac literature — he was bishop of his monastery, he made it a \emph{centre of Greek studies} ... We can be certain that the knowledge of the Indian numerals, attested in 662 on the bank of the Euphrates in Severus, was handed on by him to numerous disciples”⟩. Less can I declare myself in agreement with \textsc{Nau}'s conclusion that it was the Syrians who conveyed the Indian numerals to the Arabs and the modern Greeks. For every trace of a connection between the monastery of Severus and the court of Almaʾmūn is missing, and Severus Sabokht himself with his mathematical interests is quite an isolated phenomenon among the Syrians (cf. \textsc{J. Ruska}, Studien zu Severus bar Šakkū's Buch der Dialoge, Zeitschr. f. Assyriol., vol. 12, 1896, p. 10).} turns in it against the presumption of the Greeks, who claimed to have invented all science, and names, beside Babylonians and Syrians, that is, Assyrians, as founders of astronomy, also the Indians as astronomers and mathematicians, saying among other things: “I will not speak of the skilful manner of their reckoning and of their method of calculation, which surpasses all description, namely that with nine signs ...” From the wording of the text one might draw the conclusion that the zero had not yet been invented at that time; but this would be premature, in so far as in much later writings too only the “nine signs” and the special sign for the remaining empty of places are spoken of.\Note{Cf. for example the passage from Jaʿḳūbī translated by \textsc{E. Wiedemann} in the Sitzungsber. d. Phys.-med. Sozietät Erlangen, vol. 40, 1908, p. 38. The distinction between the zero and the numerals maintained itself with us into the 16th century (\textsc{Fr. Unger}, Die Methodik der praktischen Arithmetik, Leipzig 1888, p. 70).} The oldest \emph{zero} attested by documents on Indian soil dates from the year 738 (\textsc{Cantor} I³, p. 603, after \textsc{E. Clive Bayley}, Journ. R. As. Soc., New Ser., vol. XV, 1883, p. 27); the oldest Arabic zero, in Arabic documents the oldest example of the Indian numerals at all, is found in the number of the year 260 of a papyrus document (Führer no. 798, pp. 216/7; corresponds to the year 873/4 A.D.). Between them lies the book \emph{de numero Indorum} of Muḥammad b. Mūsā, which describes the zero as a \emph{circulum parvulum} ⟨“little circle”⟩ (with the addition \emph{in similitudine .o. literae} ⟨“in the likeness of the letter o”⟩, which comes from the translator or adapter of the work). \Pg{47}One may therefore assume that the Indian system of numerals and reckoning, if it was taught scientifically among the Arabs at the beginning of the 9th century, began to spread in the Islamic world in the course of this and the following centuries. If it displaced the Greek and Arabic notations for numbers only slowly, since even astronomers and geographers held fast to the accustomed signs for their tables, exactly the same phenomenon in the West stands over against this. Here the oldest documentary traces of the numerals reach back to the 10th century.\Note{For this the evidence in \textsc{Smith} and \textsc{Karpinski}, The Hindu-Arabic Numerals, Boston and London 1911, pp. 137 ff., is to be compared.} But regardless of the efforts of the Pisan Leonardo (Liber abbaci 1202) and other masters, the Roman numerals were used in science and practice for centuries still, so that in Germany about 1500 these are actually called “German numbers” as opposed to the “ciphers”.\Note{\textsc{Fr. Unger}, loc. cit., p. 14.}

\ChHead{H6}{VI. On the Inheritance Problems in the Algebra of Muḥammad b. Mūsā, and the Original Use of the Terms \emph{māl} and \emph{schaiʾ}}{VI. On the Inheritance Problems in the Algebra of Mu\9036\045ammad b. M\81\153s\81\001, and the Original Use of the Terms m\81\001l and schai\82\276}{VI. Inheritance problems}
As further sources for the history of reckoning and of algebra, the Arabic treatises on the \emph{division of inheritances} come into consideration. Up to now no use has been made of them anywhere in the history of mathematics, although, from the first fruit of this union of mathematics and jurisprudence, which we have before us in Muḥammad b. Mūsā's “Algebra”, a habitual and materially grounded union of the art of reckoning and the science of dividing inheritances can be followed through centuries. I recall the historian, astronomer and mathematician al-Dīnawarī, who died in 895 and who presented the whole field treated by Muḥammad b. Mūsā in separate writings,\Note{The Fihrist, p. 78, mentions by him a book on \emph{ḥisāb alhind}, a book \emph{alǵamʿ waltafrīḳ}, a book \emph{alǵabr walmuḳābalah}, a book \emph{nawādir alǵabr}, a book \emph{alwaṣājā} and a book \emph{ḥisāb aldaur}. Cf. \textsc{Suter}, Die Math. und Astr. d. Araber, p. 31, no. 60. Al-Dīnawarī died in 895.} the Ḳāḍī ʿAbd al-Ḥamīd of Baṣra, “very learned in the art of reckoning, algebra, mensuration and the division of inheritances”,\Note{\textsc{Suter}, loc. cit., p. 38, no. 72.} then Abū \Pg{48}Kāmil Šuǵāʿ b. Aslam,\Note{\textsc{Suter} p. 43, no. 81. According to Ḥāǵǵī Ḫalīfa Abū Kāmil wrote a work \emph{alwaṣājā bilǵabr walmuḳābalah}.} further the numerous men versed in the division of inheritances and the art of reckoning who are mentioned by Ibn al-Faraḍī (Bibl. arabico-hisp., vol. VIII),\Note{\textsc{Suter} no. 61. 84. 86. 87. 91. 92. 100. 101. 106. 121. 128. 134 etc.} the reckoner al-Miṣṣīṣī,\Note{\textsc{Suter} p. 66, no. 145; \emph{kitāb alwaṣājā} and \emph{kitāb ḥisāb aldaur}; Fihr. 281.} Sinān b. al-Fatḥ,\Note{\textsc{Suter} p. 66, no. 149; \emph{kitāb alwaṣājā}.} ʿAbd al-Ḳāhir b. Ṭāhir of Baghdad,\Note{\textsc{Suter} p. 90, no. 199. According to Ibn Ḫallikān I, 298 he was very well versed in arithmetic and in the division of inheritances, and wrote on the latter — not on arithmetic, as is noted in \textsc{Suter} — several works, one of which bears the title \emph{kitāb altakmilah} and so probably represents a continuation of the corresponding chapter in Muḥammad b. Mūsā.} al-Wannī and his pupil ʿAbdallāh b. Ibrāhīm al-Ḫabrī,\Note{\textsc{Suter} p. 103, no. 229 and p. 108, no. 250. The principal work of al-Ḫabrī, who died about 1083, the \emph{Kitāb altalḫīṣ fī ʿilm alfarāʾiḍ}, is in the possession of the Royal Library at Berlin. It would be worth an investigation in the first place, since it contains numerous mathematical chapters. (Cf. \textsc{W. Ahlwardt}, Verzeichn. d. arab. Hss., vol. IV, pp. 186 ff.)} and, to name one more mathematician of the late period, al-Kalaṣādī, who besides a series of writings on arithmetic and algebra also composed a work on the whole of the division of inheritances.\Note{\textsc{Suter} p. 180, no. 444; the title of the work p. 182.} One will certainly discover no important mathematical theorems in these writings, but one will in any case come nearer to the roots of the Arabs' art of reckoning, and to the \emph{practical} foundations of their interest in mathematics, if one gives more attention to everyday reckoning. The needs of life in trade and traffic, in buying and selling goods of every kind, houses and land, animals and slaves, in banking transactions, in the execution of wills and the distribution of estates, in the levying of tolls, of taxes on yield and on property and so on, had under all circumstances to be treated by calculation, and were dealt with by practical rules on the basis of money value, measure and weight. From these tasks and requirements one must start everywhere if one wishes to describe the natural course of development of the art of reckoning and not to give too shadowy a picture of the origin of mathematical methods and problems.

\Pg{49}If the calculations on the division of inheritances were really Arabic through and through and rested wholly on the Koran, one would have to be able to follow the course of development from the schools of law founded by Muḥammad b. Mūsā's time (Abū Ḥanīfah died in the year 767, Mālik b. Anas about 795, Muḥammad al-Šāfiʿī about 820, Aḥmad b. Ḥanbal 855) to the problems of the Algebra. In truth the \emph{law of inheritance} supplies only the raw material for the problems, and whether the technique of the calculation is Arabic or not must first be investigated. When we remember that the Roman jurists too already took pleasure in intricate cases of inheritance, and sought to decide them by the practical art of reckoning or by Solomonic wisdom (\textsc{Cantor} I³, p. 561), justified doubts will rise in us about the originality of the Arabic treatment of the problems, and when we find that it is in many cases a matter of solving equations of the first degree with the help of balancing and completion, we can now assume Greek models without hesitation.

It cannot be doubted that in the circles of the tax officials, the notaries, the surveyors, the merchants and the bankers there existed, for all problems that belong to the regular course of business, a fixed tradition, which was taught to the candidates and clerks just as it is done nowadays in the government offices and counting houses. From these circles may have come the first suggestions for writing down and working out model examples, and Muḥammad b. Mūsā's book means to present nothing else than such a collection of rules and examples for general use, with exact instruction for carrying out the calculations. The lack of problems really taken from life in the first part of the Algebra, that is, in the domain of quadratic equations, the poverty of the examples in the chapter of dealings, the schematic character of many examples in other parts of the book point to the want of a fully developed literature of exercises and school books, such as we possess today in the works and collections of problems on commercial arithmetic, on the rule of three and the like; the quadratic equations, which have up to now been regarded as the principal part and the principal purpose of the “Algebra”, now appear rather as a splendid façade and a learned addition, or if one will also as the beginning of the transition to the purely scientific, speculative questions and interests of mathematics.

\Pg{50}If the view put forward here is right, we must also seek to penetrate to an understanding of the terminology from common usage and from the \emph{practical problems}, that is, from the problems of the first degree, not from the quadratic equations. It is then clear that the \emph{fundamental concept that returns in all problems} can be no other than that of a \emph{sum of money}, a \emph{fortune}, be it known or unknown, capital, estate or value of a commodity. All this and more is denoted by the word \AR{مال} \emph{māl}. In the Koran, which we cite as the oldest source, we find the word \emph{māl} and the plural \emph{amwāl} in the meaning fortune, possessions, money and goods, wealth, often also in the combination “goods and children” \AR{اموال واولاد} or “with their goods and their blood” \AR{باموالهم وبانفسهم}; there is talk of the devouring of the goods of orphans, of the spending of riches in the way of God; “capital sums” are called \AR{رووس الاموال}, i.e. capita bonorum ⟨“heads of goods”⟩, and “he heaps up goods” is \AR{جمع مالا} \emph{ǵamaʿa mālan} (Sura CIV, 2). In the papyri of Aphrodito \AR{مال} can be translated by money or yield of the tax, amount of the tax (\AR{عاجل عاجل بما اجتمع من المال}: quick, quick with what comes together of the tax); good, that is, full-value money is \AR{مال طيب} \emph{māl ṭajjib}, the treasury is called \AR{بيت المال} \emph{bait almāl}, the collecting of the amounts of the tax \AR{جمع المال} \emph{ǵamʿ almāl}.

In its quite general meaning, as an existing or assumed \emph{fortune}, the word is used in the \emph{inheritance problems}. Two examples with a translation true to the words may at the same time explain the nature of the problems:

\ArPar{)\LR{\hbox{\textsc{Rosen} pp. \GoA{67}{67}/\GoA{68}{68}}}( \OvR{فان قال} امراة هلكت وتركت زوجها وابنها وثلث بنات واوصت لرجل بثمن مالها وسبعه \OvR{فاقم} سهام الفريضة فتاخذها من عشرين فخذ مالا فالق ثمنه وسبعه فيبقى مال الا ثمنا وسبعا فتمم مالك وهو ان تزيد عليه خمسة عشر جزءا من احد واربعين جزءا فاضرب سهام الفريضة وهى عشرون فى احد واربعين فيكون ثمانى مائة وعشرين فتزيد على ذلك خمسة عشر جزءا من احد واربعين وهو ثلثمائة جزء فيصير ذلك كله الفا ومائة وعشرين سهما للموصى له من ذلك بالثمن والسبع سبع ذلك وثمنه وهو ثلثمائة السبع مائة وستون والثمن مائة واربعون فيبقى ثمانى مائة وعشرون سهما بين الورثة على سهامهم ۞}
\Pg{51}After \textsc{Rosen} pp. \GoX{ro-en-89}{89}/\GoX{ro-en-90}{90}: \emph{If the instance be}: “A woman dies, leaving her husband, \emph{a} son, and three daughters, and bequeathing \emph{to a stranger} one-eighth and one-seventh of her capital”; then you constitute the shares of the \emph{heirs}, by taking them out of twenty. Take a capital, and subtract from it one-eighth and one-seventh \emph{of the same}. The remainder is, a capital less one-eighth and one-seventh. \emph{Complete} your capital by adding to that which you have already, fifteen forty-one parts. Multiply the parts of the \emph{capital}, which are twenty, by forty-one; the product is eight hundred and twenty. Add to it fifteen forty-one parts of the same, which are three hundred: the sum is one thousand one hundred and twenty \emph{parts}. The person to whom one-eighth and one-seventh were bequeathed, receives one-eighth and one-seventh of this. One seventh of it is one hundred and sixty, and one-eighth one hundred and forty. Subtracting this, there remain eight hundred and twenty \emph{parts} for the heirs, proportionably to their legal shares.

In literal rendering from the Arabic: “And when \emph{he} (or someone, supply \AR{قائل}) \emph{says}: A woman died and left her husband and \emph{her} son and three daughters, and bequeathed to a \emph{man} an eighth of her \emph{fortune} and its seventh; then set up the shares of the (legal) \emph{inheritance}, by taking them from twenty. Take therefore a \emph{fortune} and cast away its eighth and seventh, so there remains a fortune less an eighth and a seventh. Now make your fortune whole (\AR{فتمم}), and that is (or consists in this), that you add to it fifteen parts of forty-one parts; then strike (i.e. multiply) the shares of the \emph{inheritance}, namely twenty, into forty-one, so this becomes eight hundred and twenty; then add to this fifteen parts of forty-one, and those are three hundred parts, so all this gives a thousand and a hundred and twenty \emph{shares}; for him to whom the eighth and the seventh of it were bequeathed, a seventh of it and its eighth, and that is three hundred, the seventh a hundred and sixty and the eighth a hundred and forty; so there remain eight hundred and twenty \emph{shares} between the heirs according to their shares.”

Some of the more striking deviations of \textsc{Rosen}'s translation are set off by italics; they confirm the observation that the rendering of the technical expressions is unreliable. This does not always change much in the sense, but it makes a \Pg{52}restoration of the expressions from the translation impossible, and all conclusions built on it uncertain.

Muḥammad b. Mūsā does not tell his readers how he comes to the twenty shares for the heirs. They know as Muslims that according to the Koran (Sura IV, 13) the husband, after deduction of the legacies, is entitled to a quarter of the estate when there are children who inherit too, and that a boy receives twice as much of the rest as a girl (Sura IV, 12); the rule is also observed for the legacy, that the testator may freely dispose of at most one third of his net fortune.\Note{Cf. \textsc{Th. W. Juynboll}, Handbuch d. islam. Gesetzes, Leiden 1910, p. 255.} The daughters therefore receive $\tfrac{1}{5}$ each, the son $\tfrac{2}{5}$ of $\tfrac{3}{4}$ of the fortune, that is $\tfrac{3}{20}$, $\tfrac{3}{20}$, $\tfrac{3}{20}$, $\tfrac{6}{20}$, the father $\tfrac{5}{20}$ of what still remains after deduction of the legacy. To be quite clear, Muḥammad b. Mūsā would have had to add further that $\tfrac{1}{8}$ and $\tfrac{1}{7}$ together are $\tfrac{15}{56}$ of the fortune, that one therefore keeps 41 of 56 parts for the legal heirs and must for that reason add $\tfrac{15}{41}$ of the remainder to it in order to obtain the whole fortune. In order to get whole numbers, he multiplies 20 by 41 and so gains the number 820. These 820 are to be increased by 15 further parts, that is, by $15\cdot 20=300$. The final calculation we can then represent in the form of a “settlement with the heirs” as follows:

\RkTab{\renewcommand{\arraystretch}{1.15}\begin{tabular}{@{}l@{\qquad}r@{${}={}$}r@{}r@{}}&$41\cdot20+15\cdot20$&&$1120$\\&$1120:7$&$160$&\\&$1120:8$&$140$&\\\cline{2-3}For the legacy&\multicolumn{1}{r@{}}{}&$300$&${}={}\phantom{1}300$\\\cline{3-4}There remain for the heirs&\multicolumn{1}{r@{}}{}&&$820$\end{tabular}}
It is quite possible that in this procedure we have before us an example of the older technique, and that the problem with its simple conditions belongs to the stock of model examples which already \emph{before} the introduction of equations belonged to the judges of inheritance and the notaries for practising the rules of division. A stage further leads an example which I render exactly after the text p. \GoA{86}{86}, using numerals, and abbreviations for the words \emph{fortune}, \emph{dirham} and \emph{share} — this is called here \AR{نصيب} \emph{naṣīb} instead of \AR{سهم} \emph{sahm}, a hint that the problem comes from \emph{another source}:

“A man died and left four sons, and bequeathed to a man as much as the share of one of them and \Pg{53}the fourth of what remains of the third [of the fortune after deduction of the share — supplied by \textsc{Rosen}], and a dirham. Then the rule for this is that you take $\tfrac{1}{3}$ of a fort., then take away (cast away) from it a sh., so that there remains $\tfrac{1}{3}$ less a sh. Thereupon you take away $\tfrac{1}{4}$ of what has remained to you, that is, $\tfrac{1}{4}$ of $\tfrac{1}{3}$ less $\tfrac{1}{4}$ of a sh., and also take away 1 dhm., so there remains to you $\tfrac{3}{4}$ of $\tfrac{1}{3}$ of a fort., that is $\tfrac{1}{4}$ of the fort., less $\tfrac{3}{4}$ of a sh. and less 1 dhm. Now add this to (the still existing) $\tfrac{2}{3}$ of the fort., then you have 11 parts of 12 (parts) of a fort. less $\tfrac{3}{4}$ of a sh. and less 1 dhm., which are equal to 4 sh. \emph{Complete} this now (\AR{فاجبر ذلك}) with $\tfrac{3}{4}$ of a sh. and with 1 dhm., so 11 parts of 12 of a fort. become equal to 4 sh. and $\tfrac{3}{4}$ of a sh. and 1 dhm. \emph{Now make} your fort. \emph{whole} (\AR{فكمل}), and that by adding to the sh. and the dhm. 1 part of 11 parts of them, so you get 1 fort. that is equal to 5 sh. and 2 parts of 11 parts of a sh., and 1 dhm. and 1 part of 11 parts of a dhm.”

If we express the text in our accustomed signs, setting the legacy = $x$, the capital = $k$, the share of a son = $t$, the dirham = $\Delta$, we come, by carrying out the prescribed operations, first to the relation

\DispC{$\displaystyle \tfrac{1}{3}k-x=\tfrac{1}{3}k-t-\tfrac{1}{4}(\tfrac{1}{3}k-t)-\Delta=\tfrac{3}{4}\cdot\tfrac{1}{3}k-\tfrac{3}{4}t-\Delta,$}
\noindent then to the equation

\DispC{$\displaystyle \tfrac{2}{3}k+\tfrac{1}{4}k-\tfrac{3}{4}t-\Delta=\tfrac{11}{12}k-\tfrac{3}{4}t-\Delta=4t,$}
\noindent from which by \emph{alǵabr} $\tfrac{11}{12}k=4\tfrac{3}{4}t+\Delta$, and by \emph{ikmāl}

\DispC{$\displaystyle k=4\tfrac{3}{4}t+\tfrac{1}{11}\cdot 4\tfrac{3}{4}t+1\tfrac{1}{11}\Delta=5\tfrac{2}{11}t+1\tfrac{1}{11}\Delta.$}
Muḥammad b. Mūsā now goes on: “But if you wish to bring out the \emph{dirham} as a whole number (\AR{صحيحا}), do not make your fortune whole, but throw off (\AR{اطرح}) one of the 11 parts of the fort. with the dhm. (that is, against the dhm. of the other side) and divide the 10 that remain according to the shares into 4 sh.; then they are 4 and $\tfrac{3}{4}$ of a sh., consequently the quotient is 2 and 2 parts of 19 parts of a dirham. Make therefore the fortune equal to 12 (supply dirhams), so the share is two\Note{In the text there stands by mistake \AR{سهمين} instead of \AR{اثنين}.} and 2 parts of 19 parts. — And if you wish that the \emph{share} should come out whole, make your fort. whole and complete it, then the dhm. is 11 of the fortune.” That means, transferred to \Pg{54}our way of expression: if in the equation $\tfrac{11}{12}k=4\tfrac{3}{4}t+\Delta$ one sets the capital = $12\Delta$ and takes away $\Delta$ on both sides, there remains $10\Delta=4\tfrac{3}{4}t$, consequently

\DispC{$\displaystyle t=10\Delta:\tfrac{19}{4}=\tfrac{40}{19}\Delta=2\tfrac{2}{19}\Delta.$}
The last sentence \AR{وان اردت ان تخرج النصيب صحيحا فتمم مالك واجبره فيكون الدرهم احد عشر من المال} is translated by \textsc{Rosen} as “Or if you wish to exhibit the share distinctly, complete your \emph{square} and reduce it, when the dirhem will be eleven of the \emph{capital}”. One sees that the habit of rendering \emph{māl} by \emph{square} leads here to a quite absurd expression.

The translation gives occasion for one more remark, on the Arabic \emph{fractional numbers}. In \textsc{S. Günther} the following description is found about them, p. 200: “Of the later Alkhârkî (read Alkarḫī) and the still much later Behā Eddīn it is moreover reported to us that one reckoned also \emph{with common fractions}. But only such were admitted as \emph{expressible} whose denominators were units; if the denominator grew beyond 9, the fraction was \emph{mute}, and then there was only a circumlocutory designation for it.” About the same we read also in \textsc{Cantor} I³, p. 718, only that an explanation of the facts is added which is on the whole correct and is passed over by \textsc{Günther}. \textsc{Rodet} even wanted to find a resemblance to the “making expressible” of fractions by turning them into a sum of unit fractions among the Egyptians; \textsc{Cantor} doubts whether the distinction had been in force already for Muḥammad b. Mūsā's times. It would be time for this purely philological discussion to disappear from the mathematical literature. The point is that Arabic forms special fractional numbers from the cardinal numbers 3 to 10, such as \emph{ṯulṯ} a third, \emph{ḫums} a fifth, \emph{ʿušr} a tenth;\Note{Beside the principal series \emph{ṯulṯ}, \emph{rubʿ}, \emph{ḫums}, \emph{suds} etc. Arabic also forms single forms after the scheme \emph{ḳatīl}, such as \emph{ṯalīṯ}, \emph{ḫamīs}, \emph{ʿašīr}. Both kinds of fractional numbers, together with formations with the suffix \emph{-ūt} and circumlocutions, occur in Aramaic (\textsc{Dalman}, Gramm. d. jüdisch-paläst. Aramäisch, Leipzig 1894, pp. 101, 102); isolated examples of fractional numbers such as \emph{tūltā}, \emph{ḥūmšā}, \Pg{55}\emph{rōbaʿ}, \emph{ḥōmeš} also in Syriac and Hebrew. For the rest the fractions are expressed, as in the Indo-European languages, by the ordinal numbers or by the circumlocution “three of seven parts”.} these are the “expressible” fractions. For the tens, which appear as plurals of the units, corresponding formations are linguistically impossible, and for composite numbers they are possible only when they can be split into factors up to 10, so that for example a forty-eighth is called “a sixth of an eighth”. Of course this distinction has existed as long as there has been an Arabic language.

\Pg{55}Muḥammad b. Mūsā himself already speaks of the facts in his reckoning book; the passage is found on \GoX{ar-la-17}{p. 17} of the Latin version\Note{\textsc{B. Boncompagni}, Trattati d'Aritmetica I. Algoritmi de numero Indorum. Other adapters, such as Joannes Hispalensis, have shortened the passage because they did not know what to make of it (loc. cit., p. 49).} and runs: Scito quod fraciones [so] appellentur multis nominibus in numerabilibus atque infinitis, ut medietas, tercia, quarta, nona et decima, et una pars ex .XIII., et pars ex .XVIII., et cetera ⟨“Know that fractions are called by many names, innumerable and infinite, as a half, a third, a fourth, a ninth and a tenth, and one part of thirteen, and a part of eighteen, and so on”⟩. How people later philosophized about this is shown by a passage of the Iḫwān aṣ-ṣafā (ed. Bombay, vol. I, p. 28): “And know, O brother .., that the \emph{broken number} has many orders (\emph{marātib}), because there is no whole number that would not have a part or two parts or a number of parts, like twelve: for to it (belong) a half and a third and a fourth and a sixth and the half of a sixth, and likewise twenty-eight, and others than these two, of the numbers ... And a set of ten words comprises them all: \emph{one} word of them is general and indefinite (\AR{مبهمة} \emph{mubhamah}), and \emph{nine} are special and definite (\AR{مفهومة} \emph{mafhūmah}); of the nine words \emph{one} word is original (\AR{موضوعة} \emph{mauḍūʿah}), namely the “half”, and \emph{eight}\Note{In \textsc{Dieterici}, Die Propädeutik der Araber, Berlin 1865, p. 6, “nicht” ⟨“not”⟩ instead of “acht” ⟨“eight”⟩, owing to a misreading by the compositor.} are derived (\AR{مشتقة} \emph{muštaḳḳah}), namely the “third” from three and the “fourth” from four and the “fifth” from five and the “sixth” from six and the “seventh” from seven and the “eighth” from eight and the “ninth” from nine and the “tenth” from ten; and as regards the general, indefinite word, it is the “part”, because the “one of eleven” is called a “part” of eleven, and likewise of thirteen and of seventeen and what is like it; and as regards those of the words for the fractions that (then still) remain, they are appended (\AR{مضافة} \emph{muḍāfah}) to those ten words, as one says instead of one of twelve the half of the sixth, and instead of one of fifteen a fifth of the third, and instead of one of twenty the half of the tenth” etc. Later eleven is called “the first \emph{mute} number”, which is then explained further on (p. 29, line 6 from below) by its having no expressible part: \Pg{56}\AR{واما ما قيل ان الاحد عشر اول عدد اصم فلانه ليس له جزء ينطق به}. In translating the problem I have taken account of the difference in linguistic expression by using numerals for the “expressible” fractions and by rendering the “mute” fractions literally; but there is, as one sees, not the slightest reason in the matter itself for distinctions, and no secrets of any kind are hidden behind the designations.

\par\addvspace{11pt plus 3pt}
We come a step further again with problems in which, in place of the individualized unknown, there steps a universally valid technical expression that can be used for every kind of quantity sought. It is true that \emph{māl} too can count as such, \emph{as long as it is a matter of determining sums of money}. But only with the introduction of the expression \AR{شىء} \emph{schaiʾ} do we really come to this generalization, and it has to be investigated what meaning properly belongs to the word that lives on in the history of algebra as \emph{cosa}, “matter, thing”.

That \emph{schaiʾ} means a “thing”, a “matter”, is quite right. But why was precisely this word chosen to denote the unknown? One could think first of philosophical generalities. Thus the Iḫwān aṣ-ṣafā begin their reflections on the theory of number (loc. cit., vol. I, p. 23) with the remark: The most general of the words and names (nomina) is when we say “the thing”, and the “thing” is either one or more than one, etc. But there can be no question of such abstractions here. We already come nearer to the reasons for the choice of the expression when we observe that the word is in many cases used simply in the sense of \emph{māl}, “possessions”; as when it says in the Koran, Sura VII, 83 (similarly XI, 86, XXVI, 183): \AR{فاوفوا الكيل والميزان ولا تبخسوا الناس اشياءهم} “give full measure and weight, and do not injure the people in their things”. But in countless turns of phrase the word denotes not a \emph{thing} but “\emph{some} thing or other”, \emph{some} quantity, \emph{something}, for example: \AR{من المال شاى} something of the yield of the tax (\AR{شاى} old spelling for \AR{شىء}; Der Islam, vol. 2, p. 248), \AR{بشىء من علمه} “with something of his knowledge”, \AR{شىء من الخوف} “something of fear”; hence in connection with negations \emph{nothing}, for example \AR{لم تك شيئا} “you are nothing”, \AR{ما تنفقوا بشىء} “spend nothing”; in connection with \AR{كل} \emph{everything}, for example \AR{دبر كل شىء} “he directs everything”, \AR{هو بكل شىء عليم} “he is all-knowing”, \Pg{57}\AR{على كل شىء قدير} “almighty”; with the interrogative \AR{اى} “what”, for example \AR{اى شىء اكبر من} “what is greater than ...?”

\emph{Schaiʾ} is therefore to be translated by “something”, in the sense of an arbitrary number or quantity still to be determined, \emph{in all} mathematical problems where it serves to denote the unknown. A third example from the calculations of inheritances may at the same time illustrate the progress in the notation:

\ArPar{)\LR{\hbox{pp. \GoA{65}{65}/\GoA{66}{66}}}( فان ترك ابنين وترك عشرة دراهم عينا وعشرة دراهم دينا على احد الابنين واوصى لرجل بخمس ماله ودرهم \OvR{فقياسه} ان تجعل ما يستخرج من الدين شيئا فتزيده على العين فيكون شيئا وعشرة دراهم فتعزل خمسها لانه اوصى بخمس ماله وهو درهمان وخمس شىء فيبقى ثمانية دراهم واربعة اخماس شىء ثم تعزل الدرهم الذى اوصى به فيبقى سبعة دراهم واربعة اخماس شىء فتقسمه بين الابنين فيكون لكل واحد ثلثة دراهم ونصف درهم وخمسا شىء ]وهو يعدل الشىء فقابل به فتلقى خمس شىء[\LR{\EndRtl \Note{Addition by \textsc{Rosen}.}} من شىء فيبقى ثلثة اخماس شىء تعدل ثلثة دراهم ونصف فكمل الشىء وهو ان تزيد عليه مثل ثلثيه وتزيد على الثلثة والنصف مثل ثلثيه وهو درهمان وثلث فيكون خمسة وخمسة اسداس وهو الشىء الذى استخرج من الدين ۞}
“And if he has left two sons and has left ten dirhams in capital and ten dirhams of a debt owed by one of the sons, and has bequeathed to a man a fifth of his fortune and a dirham, then the rule of calculation\Note{The solution of the problem becomes intelligible only through the explanation given by \textsc{Rosen} on the first example of this section: If a father dies, leaving \emph{n} sons, one of whom owes the father a sum exceeding the \emph{n}th part of the residue of the father's estate; after paying legacies, then such son retains the whole sum which he owes the father: part, as a set-off against his share of the residue, the surplus as a gift from the father.} is that you call what comes in (is brought out) of the debt ‘something’, and add it to the capital, so it gives something and ten dirhams. Then you take off a fifth of it, because he bequeathed a fifth of his fortune, and that is two dirhams and a fifth of something, so there remain eight dirhams and four fifths of something. Then you take off the dirham that he bequeathed, \Pg{58}so there remain seven dirhams and four fifths of something; then you divide it between the two sons, so each gets three dirhams and the half of a dirham and two fifths of something [and that is equal to the something. Now balance by it, by taking away two fifths of something] from something, so there remain three fifths of something equal to three dirhams and a half. Now make the something whole, and that consists in your adding to it two thirds of itself and adding to the three and a half two thirds of the same, and that is two dirhams and a third, so this gives five and five sixths, and that is \emph{the something} that comes in of the debt.”

This is, transferred into our signs:

\DispC{$\displaystyle (x+10)-\tfrac{1}{5}(x+10)=8+\tfrac{4}{5}x;$\\[4pt] $\displaystyle 8+\tfrac{4}{5}x-1=7+\tfrac{4}{5}x;$\\[4pt] $\displaystyle 3\tfrac{1}{2}+\tfrac{2}{5}x=x;\quad 3\tfrac{1}{2}=\tfrac{3}{5}x.$}
\noindent For making whole, $\tfrac{2}{3}$ of each side is added, so that

\DispC{$\displaystyle x=3\tfrac{1}{2}+\tfrac{2}{3}\cdot\tfrac{7}{2}=3\tfrac{1}{2}+2\tfrac{1}{3}=5\tfrac{5}{6}.$}
It is noteworthy that in the book on the division of inheritances the designation of the unknown by the word \AR{شىء} \emph{schaiʾ} is used only in the chapter “On restitution” and in the three problems that belong to the chapter “On capital and debt”. In the chapter “On making whole” one regularly finds instead \AR{خذ مالا} “assume some \emph{fortune} or other”; in other cases a number that yields simple results is at once proposed. It cannot be mistaken that different school traditions or literary sources lie behind the different groups of problems, and it would certainly not be without importance for the history of mathematics too if one took up these inheritance problems with more zeal than up to now.\Note{Mr. \textsc{H. Wieleitner} (Speyer), to whom I am indebted for improvements in this chapter, has worked through the problems anew and will publish his presentation, which in part deviates from \textsc{Rosen} and is more closely fitted to the original, in the Zeitschrift f. d. math. u. nat. Unterr.}

If we sum up the result, we found as the natural and original expression for the unknown the word \emph{māl} “\emph{fortune}”, and as the unit of measure of given sums of money the \emph{dirham}. Beside the fortune or the estate a number of other concepts can appear as unknowns, which are removed either on the ground of the given relations to the fortune or by \Pg{59}arbitrary assumptions. The introduction of the word \emph{schaiʾ} lends the way of expression a more general character, but is fairly indifferent for the problems treated.

The relation of the two expressions appears more clearly in the ‘Liber augmenti et diminutionis’. This work comprises nine chapters in all; the first treats of the fortune, the second of business, the third of gifts, the fourth of apples, etc. By these names certain groups of problems are designated in each case, which repeat the same basic thought with variations. Thus the first problem in \textsc{Libri} (vol. I, p. 305) runs: Est \emph{census} de quo ejus tertia dempta, et quarta, fuit octo quod remansit ⟨“There is a \emph{census} from which, its third and its fourth being taken away, what remained was eight”⟩; that 8 dirhams are meant is self-evident. The second problem is more complete: Est \emph{census} de quo dempte fuerunt ejus tertia et quattuor \emph{dragme}, et quarta ejus quod remansit, et residuum fuit viginti \emph{dragme} ⟨“There is a \emph{census} from which were taken away its third and four \emph{dragmas}, and a fourth of what remained, and the remainder was twenty \emph{dragmas}”⟩. Here there can be no question at all of a “square”; nevertheless people have believed that the secondary meaning of the word \emph{māl}, which it \emph{can} have in quadratic equations, has to be put in everywhere, and have thereby made the way to the understanding of a quite natural development more difficult for themselves. Thus \textsc{Libri} writes in the note on p. 304: “On sait qu'anciennement le mot \emph{census} signifiait l'inconnue à la seconde puissance, et que la \emph{res}, c'était l'inconnue elle-même. On verra quelquefois ici ces deux dénominations confondues dans des équations qui, ne contenant que la seconde puissance de l'inconnue et point de premières puissances, peuvent être considerées comme étant du premier ou du second degré, lorsque on ne tient pas compte du nombre des racines” ⟨“It is known that formerly the word \emph{census} signified the unknown in the second power, and that the \emph{res} was the unknown itself. One will sometimes see here these two denominations confused in equations which, containing only the second power of the unknown and no first powers, can be considered as being of the first or of the second degree, when one takes no account of the number of the roots”⟩, and accordingly he believes that the equation of the problems in which the word \emph{census} occurs has to be formed with $x^2$, thus with

\DispC{$\displaystyle x^2-\tfrac{1}{3}x^2-4-\tfrac{1}{4}\left(x^2-\tfrac{1}{3}x^2-4\right)=20$}
\noindent for the problem quoted above, without considering what measure of lack of understanding he thereby imputes to his Arabs. The same holds for the chapter “On business”. Here the first problem runs: Cum \emph{censu} negociatus est et duplatus est census ex quo donavit \emph{dragmam} unam. Deinde negociatus est cum residuo et duplatus est. Et donavit ex eo duas dragmas. Postea negociatus est cum residuo et duplatus est. Et donavit ex eo tres dragmas. Et quod remansit fuit decem. Quantus ergo fuit primus census? ⟨“He traded with a \emph{census}, and the census was doubled, and from it he gave away one \emph{dragma}. Then he traded with the remainder, and it was doubled. And he gave away two dragmas of it. Afterwards he traded with the remainder, and it was doubled. And he gave away three dragmas of it. And what remained was ten. How much then was the first census?”⟩ Here \textsc{Libri} manages to write the equation once with $x^2$ and then with $y$, \Pg{60}because in the application of the method of the two errors the word \emph{māl} is used, and in the ordinary method of solving equations the word \emph{schaiʾ}. In truth the matter lies in this way, that the double solutions of the problems, with their double terminology, again point to two different schools. If it should be right that the method of the two errors comes from India, as the author assures us in the text,\Note{P. 305: Compilavi hunc librum secundum quod sapientes Indorum adinvenerunt de numeratione divisionis etc. ⟨“I compiled this book according to what the wise men of the Indians discovered about the reckoning of division”⟩. The mention of the Indians in the heading is to be put down to the translator.} then, in agreement with the tradition, \emph{the Indian terminology} would have to be drawn upon \emph{first} for the explanation of the expressions \emph{māl}, \emph{dirham} and \emph{schaiʾ}. We should thus come without any difficulty to the equating of

\ListItem{\emph{māl} = \emph{dhānam} “un bien, une propriété, une richesse, un profit” ⟨“a good, a property, a wealth, a profit”⟩ (\textsc{Rodet}, p. 23),}
\ListItem{\emph{schaiʾ} = \emph{yāvat tāvat}, some quantity or other (against \textsc{Hankel}, p. 264, and \textsc{Cantor} I³, p. 723),}
\ListItem{\emph{dirham} = \emph{rūpa} = \emph{rūpaka} (\textsc{Cantor} I³, p. 620; cf. \textsc{Rodet}, p. 44¹).}
\noindent That the Indian \emph{yāvat tāvat} = \emph{quantum tantum} ⟨“as much as, so much”⟩ can hardly be translated into Arabic otherwise, and in any case not more simply, than by the word \emph{schaiʾ}, follows from the evidence given above. There can therefore be only two questions left: do the technical expressions that are added for the \emph{quadratic} equations also agree with the Indian ones, and can we do without the assumption of \emph{direct} borrowings from Greek sources?

It is without doubt possible, indeed probable, that part of the Indian terms goes back to \emph{Greek} ones. Thus \emph{rūpaka} can without more ado be equated with \Gr{δραχμή} ⟨“drachma”⟩, and \emph{dhānam}, as the designation of a positive quantity, may be identical with \Gr{τὰ ὑπάρχοντα} = possessions, fortune, substantia, or \Gr{εἶδος ὑπάρχον} = valor positivus ⟨“positive value”⟩. Only for the unknown is an equivalent expression missing. This would justify the conclusion that at least here an Indian innovation is present. The groups of problems themselves can be of very different origin and different age. The problem “On business” agrees with the well-known problem of the Greek woman who went into the temple of Jupiter and, after the doubling of her money, offered two drachmas (cf. \textsc{Heis}, Samml. v. Beisp., 1889, p. 134); problems on apples and nuts, as in the Capitulum \emph{de pomis} ⟨“chapter on apples”⟩, on \Pg{61}the exchange of money, as in the Capitulum \emph{obviationis} ⟨“chapter of the meeting”⟩,\Note{\textsc{Libri}, vol. I, p. 345: Duo viri \emph{obviaverunt} sibi quorum quisque \emph{censum} habebat, et dixit unus eorum alteri. Da mihi ex hoc quod habes \emph{dragmam}, et habebo quantum tibi remanebit etc. ⟨“Two men \emph{met}, each of whom had a \emph{census}, and one of them said to the other: Give me of what you have a \emph{dragma}, and I shall have as much as will remain to you, etc.”⟩} and inheritance problems are found also in the Greek Anthology; even the Indian designation of the various unknowns by various \emph{colours} may have its model in the problem that is known under the name of the cattle problem. But there is not the slightest occasion to see in the word \emph{māl} the translation of \Gr{δύναμις}, as \textsc{Hankel} (loc. cit., p. 264, note ∗) first asserted and \textsc{Cantor} has repeated with approval. Neither does \Gr{δύναμις} mean a “possession” or a “fortune”, nor could an Arab render the right meaning “power”, \emph{potentia}, from which our “Potenz” ⟨mathematical power⟩ is derived, by \emph{māl}. Only the \emph{double sense} of our German word “Vermögen” ⟨“fortune” and “ability, power”⟩ could lead to the mixing up of the concepts that has settled, since \textsc{Hankel}, in the accounts of the history of mathematics.

\ChHead{H7}{VII. The Terminology of the Quadratic Equations}{VII. The Terminology of the Quadratic Equations}{VII. Quadratic equations}
Geometrical problems on the putting together and transformation of areas will have given the Greeks the first impulse to the treatment and solution of \emph{quadratic} equations. In Muḥammad b. Mūsā we find the geometrical construction only as a means of illustration, as a proof of the correctness of the rules given. But the whole of the rest of the presentation, and the character of the problems, is purely \emph{arithmetical}. At the beginning of the Algebra we meet the famous definitions:

\ArPar{ووجدت الاعداد التى يحتاج اليها فى حساب الجبر والمقابلة على ثلثة ضروب وهى جذور واموال وعدد مفرد لا ينسب الى جذر ولا الى مال ۞ فالجذر منها كل شىء مضروب فى نفسه من الواحد وما فوقه من الاعداد وما دونه من الكسور ۞ والمال كلما اجتمع من الجذر المضروب فى نفسه ۞ والعدد المفرد كل ملفوظ به من العدد بلا نسبة الى جذر ولا الى مال ۞ فمن هذه الضروب الثلثة ما يعدل بعضه بعضا وهو كقولك اموال تعدل جذورا ۞ واموال تعدل عددا ۞ وجذور تعدل عددا ۞}
\Pg{62}After \textsc{Rosen}: I observed that the numbers which are required in calculating by Completion and Reduction are of three kinds, namely, \emph{roots}, \emph{squares}, and \emph{simple numbers} relative to neither root nor square. — A \emph{root} is any quantity which is to be multiplied by itself, consisting of units, or numbers ascending, or fractions descending. — A \emph{square} is the whole amount of the root multiplied by itself. — A \emph{simple number} is any number which may be pronounced without reference to root or square. — A number belonging to one of these three classes may be equal to a number of another class; you may say, for instance, “squares are equal to roots”, or “squares are equal to numbers”, or “roots are equal to numbers”.

Literally: And I found the numbers that one needs in the method of calculation by completion and balancing to be of three kinds, and they are \emph{roots} (\emph{ǵuḏūr}) and \emph{fortunes} (\emph{amwāl}) and \emph{absolute number} (\emph{ʿadad mufrad}), which is not referred to a root and not to a fortune. Now the \emph{root} (\emph{alǵiḏr}), to it (belongs) everything that is multiplied by itself, of the one, and what is above it (the one) of the numbers, and what is below it of the fractions. And the \emph{fortune} (\emph{almāl}) is everything that results (collects, \emph{iǵtamaʿa}) from the root multiplied by itself. And the \emph{absolute number} is everything of number that is pronounced without relation to a root and a fortune. Now among these three kinds (there is) what is \emph{equal} to one another, namely as when you say “fortunes are equal to roots”, and “fortunes are equal to a number”, and “roots are equal to a number”.

A note of \textsc{Rosen}'s tells us in addition that by the word \emph{root} the \emph{first power of the unknown} is to be understood. The word \emph{square}, we read elsewhere (\GoX{ro-en-50}{p. 50}, note ∗), is used in the text to signify either, 1st, a square, properly so called, fractional or integral; 2d, a rational integer, not being a square number; 3d, a rational fraction, not being a square; 4th, a quadratic surd, fractional or integral. With these difficulties, which he has himself piled up, \textsc{Rosen} is therefore forced to excuse himself each time in a footnote when he sensibly translates \emph{māl} by \emph{number} (pp. \GoX{ro-en-51}{51}, \GoX{ro-en-54}{54}, \GoX{ro-en-58}{58}, \GoX{ro-en-60}{60}, \GoX{ro-en-61}{61}, \GoX{ro-en-62}{62}, \GoX{ro-en-63}{63}) or must even put \emph{square-root} in the place of \emph{square} (pp. \GoX{ro-en-53}{53}, \GoX{ro-en-62}{62}, \GoX{ro-en-64}{64}).

Are we now really to believe that the creator of the Arabic terminology heaped such a tangle of concepts upon \Pg{63}the word \emph{māl}? Should it not be possible to find a way out of the labyrinth?

\par\addvspace{11pt plus 3pt}
We shall proceed methodically if we first make clear the meaning of the newly added term \AR{جذر} \emph{ǵiḏr}. Until the contrary is proved we may assume that the word has a clear and unambiguous sense. This sense must be such that it is confirmed without contradiction through the whole text. Now it is certain that the connection between \emph{māl} and \emph{ǵiḏr} can be expressed in our algebraic signs just as well by $y\cdot y=x^2$ as by $\sqrt{y}\cdot\sqrt{y}=x$; from the definition alone no decision can therefore be gained. Whoever, in spite of all difficulties, does not give up translating \emph{māl} by \emph{square} will have to interpret \emph{ǵiḏr}, with \textsc{Rosen} and against the sense of the word, as \emph{first power}; but then he comes to a terminological difficulty, for a “first” power is an absurdity for antiquity and the Middle Ages. But whoever goes on using \emph{māl} in its natural sense, which it has everywhere, has no need of a reinterpretation for \emph{ǵiḏr} either. Now \emph{ǵiḏr} is used beyond doubt in the sense of \emph{square root of a number}, and is fixed in it by the examples of the chapter on addition and subtraction (\GoA{19}{p. 19}). The root of 200 even \textsc{Rosen} cannot reinterpret into the “first power of an unknown”, and when he renders the example \AR{ماية ومال الا عشرين جذرا مجموع اليه خمسون وعشرة اجذار الا مالين} by “A hundred and a \emph{square} minus twenty \emph{roots}, added to fifty and ten \emph{roots} minus two \emph{squares}”, he has translated either \emph{māl} or \emph{ǵiḏr} wrongly. Equally mistaken is the translation of \AR{واعلم ان كل جذر مال معلوم او اصم تريد ان تضعفه ومعنى اضعافك اياه ان تضربه فى اثنين فينبغى ان تضرب اثنين فى اثنين ثم فى المال} by “If you require to double \emph{the root of any known or unknown square} (the meaning of its duplication being that you multiply it by two) then it will suffice to multiply two by two and then by the square”; for it must read “every rational or irrational root of a number”.\Note{Why \textsc{Rosen} corrects his translation of \GoX{ro-en-27}{p. 27} in a note on \GoX{ro-en-192}{p. 192} without drawing attention to the fact that with “\emph{the root of a rational or irrational number}” he now says something quite \emph{different}, has not become clear to me; still less why, in spite of such experiences that force themselves upon him, he stubbornly persists in rendering \emph{māl} by \emph{square}. The translation becomes right only when the words \AR{معلوم او اصم} are referred to \AR{جذر} \emph{ǵiḏr} and not to \AR{مال}; for a “square” \Pg{64}surely cannot be “irrational” for the Arab! — The passage proves, by the way, that the concepts rational (\Gr{ῥητός}) and irrational (\Gr{ἄλογος}) were already familiar to Muḥammad b. Mūsā and were not carried over into Arabic only by Alkarḫī (\textsc{Cantor} I³, p. 764, \textsc{Günther} I, p. 207). Considering their origin in the long-known Euclid this is not astonishing either. The \emph{surdus} ⟨“deaf”⟩ of Leonardo of Pisa is of course a translation of \AR{اصمّ} \emph{asamm}.} All \Pg{64}difficulties vanish at one stroke when we translate \emph{māl}, the fortune, by \emph{number}, or, in order to avoid a confusion with the “absolute number”, by \emph{numerical quantity}, and \emph{ǵiḏr} by \emph{root} (in the proper sense). So and not otherwise are the expressions in the Algebra of Muḥammad b. Mūsā to be understood; whether and how a further development attaches itself to them will still have to be investigated. If we go back to the examples that follow the definitions quoted above, the greater ease of the new translation shows itself at once. We say not “a \emph{square} is equal to five of its roots”, but “a \emph{number} is equal to five of its roots”; we say not “a \emph{square}, multiplied by its fourfold, gives a third of the original square”, but “a \emph{number}” etc. — here even \textsc{Rosen} uses the expression \emph{a quantity} —; we translate the example \GoA{38}{p. 38} \AR{فان قال مال تضربه فى ثلثه فيكون عشرة فقياسه انك اذا ضربته فى مثله كان ثلثين فتقول المال جذر ثلثين} not by “If somebody ask you for the amount of a \emph{square-root}, which when multiplied by its third amounts to ten, the solution is, that when multiplied by itself it will amount to thirty; and it is consequently the root of thirty”, but by “when one says, a \emph{number}, multiplied by its third, gives ten — the method for it is that, when you multiply it by itself, it gives 30, so that you call the number the \emph{root of 30}”.

If we look at the examples in which an absolute term occurs beside roots and fortune, the original and unforced sense of \emph{māl} and \emph{ǵiḏr} comes out still more clearly. For an Arab to whom the sense of his language is alive, for whom therefore \emph{māl} means “fortune” and \emph{ǵiḏr} “root of a number”, could not read and understand an example like \AR{مال تضرب اربعة اجذاره فى خمسة اجذاره فيعود مثلى المال وزيادة ستة وثلثين درهما} otherwise than “a \emph{fortune}; if you multiply four of its roots by five of its roots, there come of it \emph{two equal fortunes and an increase of 36 dirhams}”. If one leaves out “dirhams” and writes “square” for fortune, because \emph{we} are accustomed to $x^2$ \Pg{65}and the predicate “dirhams” is superfluous for us (\textsc{Günther}, loc. cit., p. 202), one does violence to the sense of the text and sins against the spirit of the historical tradition; the mathematicians of the closing Middle Ages who knew the language, and who true to the word rendered \emph{māl} by \emph{census} or \emph{substantia}, have in any case translated better and more suitably.

I can perhaps best prove this by the example which \textsc{Tropfke}, in his Geschichte der Elementarmathematik, vol. I, p. 313, gives in its wording from the German Algebra of 1461. It is identical with a problem in Muḥammad b. Mūsā, whose text according to \textsc{Rosen}, \GoA{47}{p. 47}, runs as follows: \AR{مال عزلت جذره وزدت على جذره جذر ما بقى فكان درهمين} “A fortune; you take away its root and add to its root the root of what remains, so it is two dirhams.” The equation, in our signs and in exact agreement with the Arabic text, is $\sqrt{x}+\sqrt{x-\sqrt{x}}=2\Delta$; by the wording we have no right to put $x+\sqrt{x^2-x}=2\Delta$, for if we recognize \emph{ǵiḏr} as “square root” in the case of the difference $x^2-x$, we must render \emph{ǵiḏru mālin} as “root of a fortune” by $\sqrt{x}$. And so the German Algebra too says — whether after an older Latin or Italian model may be left undecided — as follows:

\Quot{“Gib mir ain zensus vnd zuech darvon sin wurtz vnd von dem daz vberbelyb an dem zensus zuech och auß dye wurtz, die zwo wurtz tue zusammen daz 2 zal daraus werden.” ⟨“Give me a census, and draw from it its root, and from what remains over of the census draw out the root also; put the two roots together, so that 2 in number come of it.”⟩}
This text is represented by $\sqrt{x}+\sqrt{x-\sqrt{x}}=2\Delta$. The reduction then goes on, according to the Arabic text, in this way, that $\sqrt{x}$ is taken away from both sides and each side is multiplied by itself, so that $4\Delta+x-4\sqrt{x}=x-\sqrt{x}$. By \emph{muḳābalah} and \emph{ǵabr} there follows $4\Delta+x=x+3\sqrt{x}$; that is the \emph{second} equation that \textsc{Tropfke} gives, loc. cit. — one misses a hint of its dependence on the first —, and from it there follows by “taking away fortune against fortune”, that is, once more by \emph{muḳābalah}, $3\sqrt{x}=4\Delta$: “the root is therefore equal to one dirham and a third, and that is the root of the fortune, and the \emph{fortune} is one dirham and seven ninths of a dirham”.

A quite strict rendering of the form of the Arabic equations would have to use the signs $v$ (fortune, Vermögen) and $w$ (root, Wurzel) and the sign $\Delta$ (for dirham); the relation $w=\sqrt{v}$ \Pg{66}would reduce the equations with three “kinds” of quantities to such with two kinds. One would therefore have to write not $x^2+20=12x$ but $v+20\Delta=12w$ or $v+20\Delta=12\sqrt{v}$.

The “unknown”, the expression \emph{schaiʾ}, serves almost only as an auxiliary quantity in deriving the equation. Thus when it says for example (\GoA{28}{p. 28}): “Ten; I divide it into two parts, then I multiply each part by itself and add both, so it gives fifty-eight dirhams”, and when it then goes on: “The method is that you call one of the two parts ‘something’ and the other ‘ten less something’; then multiply ten less something by itself, so it gives a hundred and a fortune less twenty somethings; then multiply something by something, so it gives a fortune; thereupon add both, so this gives a hundred and two fortunes less twenty somethings equal to fifty-eight” etc. We can here denote the “something” by $x$ and obtain

\DispC{$\displaystyle (10-x)\cdot(10-x)+x\cdot x=58\Delta$ or\\[4pt] $\displaystyle 100-20x+x\cdot x+x\cdot x=58\Delta$ and, because $x\cdot x=v$,\\[4pt] $\displaystyle 100-20x+2v=58\,(\Delta).$}
However near it lies for us to render \emph{māl} now by “square”, the text does not force us to do so, for the final equation $v+21=10x$ is afterwards explained in such a way that the half of the \emph{roots} is equal to 5; so \emph{schaiʾ} is replaced by \emph{ǵiḏr}, and \emph{māl} keeps its sense. As little are we forced or entitled to interpret “root” in the modern sense as the unknown of an equation or as the “solution of an equation”. Those are developments of which Muḥammad b. Mūsā did not think.

Only \emph{with the passage from the arithmetical to the geometrical form} of the solution of the mixed quadratic equations does that manner of designation come into force in which the concept \emph{ǵiḏr} is represented by a \emph{side of a square}. The passage is marked by Muḥammad b. Mūsā so clearly and distinctly that nothing needs to be added. The place runs (pp. \GoA{8}{8} and \GoA{9}{9} of the text):

\ArPar{فاما ما يحتاج فيه الى تنصيف الاجذار من الثلثة الابواب الباقية فقد وصفته بابواب صحيحة وصيرت لكل باب منها صورة يستدل بها على العلة التنصيف ۞ فاما علة مال وعشرة اجذار يعدل تسعة وثلثين درهما فصورة ذلك سطح مربع مجهول الاضلاع وهو المال الذى تريد \Pg{67}ان تعرفه وتعرف جذره وهو سطح اب وكل ضلع من اضلاعه فهو جذره وكل ضلع من اضلاعه اذا ضربته فى عدد من الاعداد فما بلغت الاعداد فهى اعداد جذور ۞ كل جذر مثل جذر ]\LR{read} ضلع[ ذلك السطح فلما قيل ان مع المال عشرة اجذاره اخذنا ربع العشرة آلخ}
Literally: “And now as regards that in which the halving of the roots is necessary, of the three remaining cases, I have described it in complete chapters \emph{and have drawn for each case of them a figure}, by which the reason of the halving is pointed out. — Now as regards the reason for ‘a fortune and ten roots are equal to thirty-nine dirhams’ — the figure for it is a quadrilateral surface, unknown in respect of its \emph{sides} (\emph{aḍlāʿ}, plural of \emph{ḍilʿ}, literally \emph{ribs}, cf. \Gr{πλευραί}), and that is the fortune which you wish to know, and whose root you wish to know, namely the surface AB, and each side of its sides, that is its root; and each side of its sides, when you strike it into a number of the numbers (i.e. when you multiply it by any number), then the numbers that come out are numbers of roots. Each root is equal to the \emph{side} of this surface. When therefore it is said that ten of its roots are added to the fortune, we take the fourth of ten” etc.

This quite clear text is of course completely distorted again when \textsc{Rosen} translates that the figure “represents the \emph{square} (instead of \emph{the quantity}), the which, or the root of which, you wish to know”, and as little can the facts be recognized from the modernized accounts in \textsc{Cantor} and others. When we speak today of “quadratic” equations and of the “square of the unknown”, we are hardly conscious any more of the geometrical sense of the designation; but the Arab knows as little of quadrilateral equations as of a word \emph{māl} for a quadrilateral. When, by the way, John of Seville calls the square of the unknown \emph{res} (\textsc{Cantor} I³, p. 802), this is of course not “a bad translation of \emph{mâl}” but the translation of \emph{schaiʾ}. We have seen that \emph{māl}, just as well as \emph{ǵiḏr}, is denoted by the auxiliary expression \emph{schaiʾ}.

We can now come closer to the question whether the terminology of the \emph{quadratic} equations among the Arabs also agrees with the Indian. As regards the expression \emph{root}, \Pg{68}it can only be \emph{answered in the affirmative}. For whatever the origin of the Indian \emph{mūla} may be, the Arab surely knew nothing of the \emph{radix} of Boetius (\textsc{Cantor} I³, p. 724), nor of the \Gr{ῥίζη} that is said to occur in Nicomachus.\Note{\textsc{Cantor} I³, p. 724. \textsc{Tropfke} remarks (vol. I, p. 214, note 864) that he has not been able to find the word \Gr{ῥίζη} in Nicomachus.} The word is and remains a \emph{borrowing from India}, and would prove a certain dependence of Arabic algebra on Indian models even if other expressions did not speak for it as well.

That Muḥammad b. Mūsā as yet knows nothing of Diophantus, and that in particular the expression \emph{māl} cannot be derived from \Gr{δύναμις}, follows also from the comparison of Diophantus's definitions with the opening of the Arabic Algebra. Diophantus begins (ed. \textsc{Tannery}, p. 2) with the \emph{geometrical picture} of the number multiplied by itself, by naming among the kinds of numbers that can occur first the \emph{squares}, and giving the number by whose multiplication the square arises the name \emph{side of the square}: \Gr{τυγχανόντων δὴ οὖν ἐν τούτοις ὧν μὲν} \emph{\Gr{τετραγώνων}}, \Gr{οἵ εἰσιν ἐξ ἀριθμοῦ τινος ἐφ}' \Gr{ἑαυτὸν πολυπλασιασθέντος}· \Gr{οὗτος δὲ ὁ ἀριθμὸς καλεῖται} \emph{\Gr{πλευρὰ τοῦ τετραγώνου}} ⟨“now since among these there are some that are \emph{squares}, which are made from some number multiplied by itself; and this number is called \emph{the side of the square}”⟩; after that he defines the \emph{cubes}, the fourth, fifth and sixth powers with the words:

\ListItem{\Gr{ὧν δὲ} \emph{\Gr{κύβων}}, \Gr{οἵ εἰσιν ἐκ τετραγώνων ἐπὶ τὰς αὐτῶν πλευρὰς πολυπλασιασθέντων}, ⟨“some that are \emph{cubes}, which are made from squares multiplied by their sides”⟩}
\ListItem{\Gr{ὧν δὲ} [\Gr{δυναμοδυνάμεων},] \Gr{οἵ εἰσιν ἐκ τετραγώνων ἐφ}' \Gr{ἑαυτοὺς πολυπλασιασθέντων}, ⟨“some that are [square-squares], which are made from squares multiplied by themselves”⟩}
\ListItem{\Gr{ὧν δὲ} [\Gr{δυναμοκύβων},] \Gr{οἵ εἰσιν ἐκ τετραγώνων ἐπὶ τοὺς ἀπὸ τῆς αὐτῆς αὐτοῖς πλευρᾶς κύβους πολυπλασιασθέντων}, ⟨“some that are [square-cubes], which are made from squares multiplied by the cubes that come from the same side as they do”⟩}
\ListItem{\Gr{ὧν δὲ} [\Gr{κυβοκύβων},] \Gr{οἵ εἰσιν ἐκ κύβων ἐφ}' \Gr{ἑαυτοὺς πολυπλασιασθέντων κτλ} ... ⟨“some that are [cube-cubes], which are made from cubes multiplied by themselves, etc.”⟩}
I have put the three terms in brackets because I regard them as additions of copyists; for only when they are \emph{missing} here does the continuation of the text give a clear sense: \Gr{Ἐδοκιμάσθη οὖν ἕκαστος τούτων τῶν ἀριθμῶν} \emph{\Gr{συντομωτέραν ἐπωνυμίαν}} \Gr{κτησάμενος στοιχεῖον τῆς ἀριθμητικῆς θεωρίας εἶναι}· \emph{\Gr{καλεῖται οὖν}} \Gr{ὁ μὲν τετράγωνος} \emph{\Gr{δύναμις}} \Gr{καὶ ἔστιν αὐτῆς σημεῖον τὸ Δ ἐπίσημον ἔχον Υ}, \Gr{Δ δύναμις}· \Gr{ὁ δὲ κύβος} ... \Gr{ὁ δὲ ἐκ τετραγώνου ἐφ}' \Gr{ἑαυτὸν πολυπλασιασθέντος} \emph{\Gr{δυναμοδύναμις}} ... \Gr{ὁ δὲ ἐκ τετραγώνου ἐπὶ} \Pg{69}\Gr{τὸν ἀπὸ τῆς αὐτῷ πλευρᾶς κύβον πολυπλασιασθέντος} \emph{\Gr{δυναμόκυβος}} ... \Gr{ὁ δὲ ἐκ κύβου ἑαυτὸν πολυπλασιάσαντος} \emph{\Gr{κυβόκυβος}} ... ⟨“Now it has been approved that each of these numbers, having received \emph{a shorter name}, is an element of the theory of arithmetic; \emph{so} the square \emph{is called} \emph{dynamis}, and its sign is \Gr{Δ} with the mark \Gr{Υ}, \Gr{Δ} dynamis; the cube ... the one made from a square multiplied by itself \emph{dynamodynamis} ... the one made from a square multiplied by the cube from the same side \emph{dynamocubus} ... the one made from a cube multiplying itself \emph{cubocubus} ...”⟩

If Diophantus introduces the expression \Gr{δύναμις}, i.e. “power” (raising?), for \Gr{τετράγωνος} only here, and speaks of a “shorter name” of the kinds of numbers arising by repeated multiplication with themselves, he cannot already have used before the words that would otherwise be unintelligible.

Almost more clearly than from this construction of the concepts of number, we see from the continuation of the Diophantine text, which brings the extension of the definitions to powers of fractions (\Gr{ἀριθμοστόν}, \Gr{δυναμοστόν}, \Gr{κυβοστόν} etc.) and the multiplication of powers and fractional powers, that Muḥammad b. Mūsā had no knowledge whatever of this work. An actual and thorough acquaintance with Diophantus can be shown among the Arabs only for the middle of the 10th century. It shows itself, as regards our question, in the further development of the names for the powers in Alkarḫī. Here \emph{māl} finally becomes the mathematical \emph{equivalent} of \Gr{δύναμις}, but not as a “translation” of the word, rather on the ground of the definition. It must be stressed that the original, natural meaning of the expression also remains undiminished beside the technical one (cf. \textsc{Cantor} I³, pp. 767, 768 and 621).\Note{It is of great interest that in the writings of the Iḫwān aṣ-ṣafā (ed. Bombay I, pp. 37, 38) one meets a terminology that does not know the expression \emph{māl}, which comes from the equations, at all, but calls the root \emph{ǵiḏr} and the square \emph{ʿadad maǵḏūr} = \emph{numerus radicatus} ⟨“rooted number”⟩. The definitions stand in a section “on multiplication (\emph{alḍarb}) and the root (\emph{alǵiḏr}, probably better, as later, ‘the quadrilateral numbers’ \emph{almurabbaʿāt}) and the cubic numbers (\emph{almukaʿʿabāt}), and on what the algebraists and geometers use of expressions and their meanings”. The product of any two numbers is called a quadrilateral number \emph{ʿadad murabbaʿ}, and when the numbers are \emph{equal}, a “rooted” quadrilateral number \emph{ʿadad maǵḏūr}; the two equal numbers are called the roots. With a quadrilateral number that is not a square, the different factors are called the two “parts” (\Gr{μέρη}?) or “sides” \AR{ضلعان} (\emph{ḍilʿān}); this is the way of expression of the geometers. In another place (p. 30) it says: \AR{وكل عدد اذا ضرب فى نفسه يصير ]سمى \LR{D.}[ جذرا والمجتمع من ذلك مجذورا} “and every number that is multiplied by itself becomes the root [is called \emph{ǵiḏr}], and what is collected from it (the product) becomes [or is called] \emph{maǵḏūr}”.}

Can we now, on the ground of these investigations, simply say that the Algebra of Muḥammad b. Mūsā is of Indian, not of Greek origin? That would be at the least premature, indeed wrong. For the geometrical proofs for the solution \Pg{70}of the mixed quadratic equations betray, by the letters set beside them, which correspond to the Greek alphabet (\textsc{Cantor} I³, p. 724), just as surely Greek influence. We may therefore speak of a \emph{working together of Indian and Greek mathematics}, and we stand before the question what degree of independence we can grant to the Arab.

The sources leave us in the lurch on both sides. We thus have the choice between various possibilities. It is not exactly probable that \emph{Indian} algebra, as it is presented in the writings of the astronomers translated up to now, was taught \emph{only} in this abstract or concentrated form. There must have been bridges that led from elementary reckoning to the heights of scientific mathematics. To Indian learners too the concept of the negative number will first have been made clear by fortune and debts; the elementary mathematicians will therefore probably have remained at this stage, while astronomers moved in more abstract trains of thought. If Muḥammad b. Mūsā wanted, as he himself announces, to write an \emph{introduction} to algebra, he had to keep to the middle line. That he held to \emph{elementary writings} unknown to us is in itself just as possible as that he deviated of his own accord from the presentation of the Indian astronomers. What measure of independence as a writer we credit him with remains a matter of personal taste as long as we are not in a position to compare older writings, which beyond doubt served him as foundations, with his own literary achievements. To what degree this is possible can be shown only by the concluding consideration, in which the results of the investigation of our author's astronomical writings are to be set over against the Algebra.

\ChHead{H8}{VIII. On the Construction of the Number System}{VIII. On the Construction of the Number System}{VIII. The number system}
The sentences which Muḥammad b. Mūsā sends ahead, as an introduction, of the definitions quoted on \GoX{rk-en-61}{p. 61} have found various interpretations. I repeat them in the original text and in literal translation, in order to attach a few remarks to them:

\ArPar{)\LR{\hbox{\GoA{3}{p. 3}}}( وانى لما نظرت فيما يحتاج اليه الناس من الحساب وجدت جميع ذلك عدد ]\LR{read} اعداد[ ووجدت جميع الاعداد انما تركبت من \Pg{71}الواحد والواحد داخل فى جميع الاعداد ۞ ووجدت جميع ما يلفظ به من الاعداد ما جاوز الواحد الى العشرة يخرج مخرج الواحد ثم تثنى العشرة وتثلث كما فعل بالواحد فيكون منها العشرون والثلثون الى تمام المائة ثم تثنى الماية وتثلث كما فعل بالواحد وبالعشرة الى الالف ثم كذلك يردد الالف عند كل عقد الى غاية المدرك من العدد ۞}
Literally: “And behold, after I had considered what the people need in reckoning, I found as the totality of it the \emph{numbers}, and I found that the totality of the numbers is composed only of the one, and \emph{the one entering into the totality of the numbers}.”\Note{\textsc{Rosen}: When I considered what people generally want in calculating, I found that it always is a number. I also observed that every number is composed of units, and that \emph{any number may be divided into units}.}

“And I found the totality of what is pronounced of the numbers (i.e. for which there are special \emph{number words}), what goes beyond the \emph{one} up to \emph{ten}, progressing by the amount of the one; then the ten is doubled and tripled, as was done with the one, so that there arise from it the twenty and thirty up to the completion of the \emph{hundred}; thereupon the hundred is doubled and tripled, as was done with the one and with the ten, up to a \emph{thousand} etc.; then the thousand is likewise repeated at every \emph{ʿaḳd} (\AR{عقد}) up to the utmost of the range of number.”

In the sentences on the \emph{one} there is nothing to be found that goes beyond the most elementary school wisdom. They are, as is well known, quoted in the Latin translation of Muḥammad b. Mūsā's reckoning book published by \textsc{B. Boncompagni} (Rome 1857),\Note{\textsc{B. Boncompagni}, Trattati d'Aritmetica, I, \GoX{ar-la-2}{p. 2}.} in connection with a further remark on unity. \textsc{Cantor} (I³, pp. 715 f.) has rendered the passage in German as follows:

“And I have already disclosed in the book Aldschebr and Almukâbala, that is, of restoration and opposition, that every number is composite, and that every number is composed upon one. Unity is therefore found in every number, \emph{and} this is what is said \emph{in another book of arithmetic}. \emph{Because} unity is the root of every number and outside number ....”

\Pg{72}But to get the sense right one must read as follows: “... that every number is composed upon one, \emph{that} unity therefore is found in every number. — And this is what is said in another book of arithmetic: \emph{that} unity is the root of every number and outside number ...” The quotation from the “Algebra” goes only as far as “is found”. \textsc{Eneström} let himself be misled by \textsc{Rosen}'s free translation when he\Note{Bibl. Math., 3rd series, vol. 8, 1907/08, p. 70.} looks for the equivalent of the passage further on, in “every number which may be expressed from one to ten, surpasses the preceding by one unit” etc. But the following piece is a clear and unambiguous quotation from “\emph{another} book on arithmetic”. What book this is, and whether Muḥammad b. Mūsā alludes by it to a book on speculative arithmetic written by himself, is the question.

According to \textsc{Eneström} (loc. cit., p. 71) one would have to assume that \textsc{Cantor} had made Muḥammad b. Mūsā the author of such a book. But there is no question of this anywhere; \textsc{Cantor} only concludes that whoever wrote in this way “must have been well schooled in the theory of numbers of the Neopythagoreans”, and “that the author had at his command knowledge about it that goes back directly or indirectly to Nicomachus, perhaps also to Theon of Smyrna, who stressed most clearly that unity is not a number”. But how the matter really stands with the passage one recognizes at once when one takes it in its whole extent. It runs:

\Quot{Et iam patefeci \emph{in libro algebre et almucabalah}, id est restaurationis et oppositionis, quod uniuersus numerus sit compositus, et quod uniuersus numerus componatur super unum. Vnum ergo inuenitur in uniuerso numero.}
\Quot{\emph{Et hoc est quod in alio libro arithmetice dicitur}: Quia unum est radix uniuersi numeri, et est extra numerum. Radix numeri est, quare per eum inuenitur omnis numerus. Extra numerum uero est, quare inuenitur per se, idest absque alio aliquo numero. Reliquus autem numerus sine uno inueniri non potest. Cum enim unum dicis, inuentione sui non indiget alio numero. Reliquus autem numerus indiget [indiget] uno: quare non potes dicere duo uel tria, nisi precedat unum. Nichil aliud est ergo numerus, nisi unitatum collectio; et hoc quod diximus non potes dicere duo uel \Pg{73}tria, nisi precedat unum: non de uoce diximus, ut ita dicam, set de re. Non enim possunt esse duo uel tria, si unum auferatur. Vnum uero potest esse absque secundo uel tercio. Igitur nichil aliud sunt duo, nisi unius duplicitas uel geminatio: et similiter tria nichil aliud sunt, nisi eiusdem unitatis triplicatio: sic de reliquo numero intellige. \emph{Set nunc redeamus ad librum.}}
\Quot{Inueni, \emph{inquid algorizmi}, omne quod potest dici ex numero, et esse quicquid excedit unum usque in .IX. etc. ...}
\Quot{⟨“And I have already made plain \emph{in the book of algebra and almucabala}, that is, of restoration and opposition, that every number is composite, and that every number is composed upon one. One is therefore found in every number.\par\noindent \emph{And this is what is said in another book of arithmetic}: For one is the root of every number, and it is outside number. It is the root of number, because by it every number is found. But it is outside number, because it is found by itself, that is, without any other number. But the rest of number cannot be found without one. For when you say one, it needs no other number for the finding of itself. But the rest of number needs one: for you cannot say two or three unless one goes before. Number is therefore nothing other than a collection of units; and when we said that you cannot say two or three unless one goes before, we did not say this of the word, so to speak, but of the thing. For two or three cannot be, if one is taken away. But one can be without a second or a third. Two, then, is nothing other than the doubling or twinning of one; and likewise three is nothing other than the tripling of the same unit: understand the rest of number in this way. \emph{But now let us return to the book.}\par\noindent I have found, \emph{says Algorizmi}, all that can be said of number, and that it is whatever exceeds one up to nine, etc. ...”⟩}
Here it can surely be grasped with the hands that the whole passage is an \emph{insertion of the translator}, or, as we shall now say more correctly, of the \emph{adapter} of the reckoning book, and that we must not make Muḥammad b. Mūsā responsible for this scholastic hair-splitting. As clearly as the addition betrays itself as such by its content and its linguistic form, so clearly is what follows again a quotation from Muḥammad b. Mūsā's own Algebra, which expands into a more circumstantial treatment of the subject. One need only set the text and translation of the second half of the quotation given on \GoX{rk-en-71}{p. 71} beside the text of the reckoning book to convince oneself of it:

\Quot{“\emph{Inueni omne quod potest dici ex numero}, et esse \emph{quicquid excedit unum usque in .IX.} [read X], idest quod est inter .IX. [read X] et unum, idest duplicatur unum et fiunt duo; et triplicatur idem unum, fiuntque tria, et sic in ceteris usque in .IX. \emph{De inde} ponuntur .X. in loco unius, et \emph{duplicantur .X. ac triplicantur, quemadmodum factum est de uno, fiuntque} ex eorum duplicatione .XX., ex triplicatione .XXX., et ita \emph{usque ad .XC. Post hec} redeunt .C. in loco unius, et \emph{duplicantur} ibi \emph{atque triplicantur quemadmodum factum est de uno et .X.}; efficiunturque ex eis .CC. et .CCC. et cetera \emph{usque in .DCCCC. Rursum ponuntur mille} in loco unius; et duplicando et triplicando, ut diximus, fiunt ex eis .II. milia, et .III. et cetera \emph{usque in infinitum numerum, secundum hunc modum.} — Et inueni quod operati sunt yndi ex his differentiis. Quarum prima est differentia unitatum etc.”}
\Quot{⟨“\emph{I have found all that can be said of number}, and that it is \emph{whatever exceeds one up to nine} [read ten], that is, what is between nine [read ten] and one, that is, one is doubled and two are made; and the same one is tripled, and three are made; and so with the rest up to nine. \emph{Then} ten are put in the place of one, and \emph{the ten are doubled and tripled, just as was done with one; and} from their doubling twenty \emph{are made}, from their tripling thirty, and so on \emph{up to ninety. After this} a hundred come back in the place of one, and \emph{are} there \emph{doubled and tripled, just as was done with one and ten}; and from them two hundred and three hundred are made, and the rest \emph{up to nine hundred. Again a thousand are put} in the place of one; and by doubling and tripling, as we have said, two thousand and three are made from them, and so on \emph{up to infinite number, in this way.} — And I have found that the Indians worked by these places. Of these the first is the place of the units, etc.”⟩}
The agreeing passages are, as far as possible, set off by italics. Comparison in detail shows that two different ways of looking at the matter have been worked together. In the older Algebra the author stresses the construction of the number system \emph{in language}, and so names the ten basic numbers and the limiting numbers 100 and 1000; the “Art of Reckoning of the Indians” looks more to the \emph{classes} of the numbers, and so groups them by units, \Pg{74}tens, hundreds, thousands etc. It would be more correct if it read: \emph{usque in} X, C, M; for only then can one say \emph{deinde ponuntur} X, \emph{post hec redeunt} C, \emph{rursum ponuntur} M. At the end one misses the translation of \AR{عند كل عقد} “at every limb number”. With the following sentence the theme of the reckoning book, as it is struck by Muḥammad b. Mūsā at the beginning with \emph{Cum uidissem yndos constituisse .IX. literas in uniuerso numero suo} ⟨“When I had seen that the Indians had set up nine letters in the whole of their number”⟩, is taken up again.

At the end of the long section, pp. \GoX{ar-la-3}{3}/\GoX{ar-la-4}{4}, too, there stand the words \emph{Nos autem redeamus ad librum} ⟨“But let us return to the book”⟩. We have therefore to look for signs of where we must set the boundary between the genuine text of the reckoning book and the explanation of the adapter. It was already pointed out above, \GoX{rk-en-46}{p. 46}, that the expression \emph{in similitudine .o. litere} betrays the hand of an adapter. We can now mark the greatest part of \GoX{ar-la-3}{p. 3} as commentary. For when, after the closing words just quoted, the next paragraph goes on “Post differentiam decenorum sequitur \emph{differentia centenorum, in qua duplicatur ac triplicatur quicquid est a .C. in .DCCCC.}” ⟨“After the place of the tens follows \emph{the place of the hundreds, in which whatever is from a hundred to nine hundred is doubled and tripled}”⟩ etc., the interruption of the text must have taken place where the tens were being spoken of. But this is the case a few lines after the mention of the Indians, at the place enclosed between the signs ‖:

\Quot{... Quarum prima est differentia unitatum, in qua duplicatur et triplicatur quicquid est inter unum et .IX. Secunda differentia decenorum, in qua duplicatur uel triplicatur quicquid est a .X. in nonaginta. ‖ Tercia differentia centenorum, in qua duplicatur uel triplicatur quicquid est a .C. in .DCCCC. ‖ Quarta uero est differentia milium, in qua duplicatur ac triplicatur quicquid est a mille in .IX. M. Quinta differentia est .X. hoc modo: quocienscumque ascenderit numerus, adduntur differentie.}
\Quot{⟨... Of these the first is the place of the units, in which whatever is between one and nine is doubled and tripled. The second is the place of the tens, in which whatever is from ten to ninety is doubled or tripled. ‖ The third is the place of the hundreds, in which whatever is from a hundred to nine hundred is doubled or tripled. ‖ The fourth is the place of the thousands, in which whatever is from a thousand to nine thousand is doubled and tripled. The fifth place is ten thousand, in this way: as often as the number rises, places are added.⟩}
To this is attached the explanation for the units and tens, with the words: erit dispositio numeri ita: omne unum quod fuerit ⟨“the arrangement of the number will be thus: every one that is”⟩ etc., just as later the sentence on the hundreds is followed by the explanation: et eius figura est sicut figura unius ⟨“and its figure is like the figure of one”⟩ etc. A careful examination and comparison of the existing versions of the reckoning book would certainly lead to further results, but such an investigation lies outside the frame of this work. That the manuscript is \emph{mutilated}, since it by no means comprises the whole Indian art of reckoning but breaks off with the multiplication of whole numbers and fractions, seems as yet to have been noticed \Pg{75}nowhere.\Note{At least I find no hint of it in \textsc{Cantor} I³, p. 718.} Another peculiarity of the Latin manuscript too has hardly been noticed yet: that it \emph{uses the numerals of the Indians}, which after all it wants to teach together with their method of reckoning, \emph{only in very few places}, and so in their stead puts Roman numerals and words written out, or simply leaves gaps where the numerals ought to stand. It may be left to those who know the medieval mathematical manuscripts to draw their conclusions from this.

I return to the passage from the Algebra given above, in order to explain the second part of the quotation. The beginning is not intelligible without more ado, neither after the Latin “omne quod potest \emph{dici} ex numero” nor after the English of \textsc{Rosen} “which may be \emph{expressed} from one to ten”. The sense of the whole is that, to express all numbers to infinity, one needs no more than twelve \emph{basic words}, the number words from 1–10, the number word 100 and the number word 1000; an observation that often returns in Arabic reckoning books, but is again discussed at special length by the Iḫwān aṣ-ṣafā, whose explanations I give after the edition of Bombay\Note{The edition of \textsc{Dieterici} has, p. 257, a strongly shortened text, whose variants may be compared there. Our text too is not free from mistakes and obscurities; I have removed them according to the sense.} (vol. I, p. 24):

\ArPar{واعلم يا اخى بان العدد الصحيح رتب اربع مراتب احاد وعشرات ومئات والوف فالاحاد من واحد الى تسعة والعشرات من عشرة الى تسعين والمئات من مائة الى تسع مائة والالوف من الف الى تسعة الف ويشتملها كلها اثنتا عشر لفظة بسيطة وذلك من واحد الى عشرة عشرة الفاظ ولفظة مائة ولفظة الف فصار الجميع اثنتا عشرة لفظة بسيطة واما سائر الالفاظ فمشتقة منها او مركبة او مكررة فالمكررة ]\LR{read} فالمشتقة[ كالعشرين من العشر والثلثين من الثلثة والاربعين من الاربعة وامثال ذلك واما المركبة ]كالماءتين[ وثلثمائة واربعمائة وخمسمائة فانها مركبة من لفظة المائة مع سائر الاحاد وكذلك ]الفان[ وثلثة الف واربعة الف فانها مركبة من لفظة الالف مع سائر الالفاظ من الاحاد \Pg{76}والعشرات والماءت كما يقال خمسة الاف وسبعة الاف وعشرون الفا ومائة الف وسائر ذلك وهذه صورتها ۞}
“And know, O brother, that whole number is graded in four steps (orders, \emph{marātib}), by units, tens, hundreds and thousands; the units (reach) from 1 to 9 and the tens from 10 to 90 and the hundreds from 100 to 900 and the thousands from 1000 to 9000; \emph{twelve simple words} comprise them all, namely from 1 to 10 ten words, and the word hundred and the word thousand, so that altogether there are twelve simple words. But as concerns the remaining words, they are etymologically derived (\emph{muštaḳḳah}) from them, or compounded (\emph{murakkabah}), or repeated (\emph{mukarrarah}). The \emph{etymologically derived} ones are such as \emph{ʿišrūna} (20) from \emph{ʿašrun} (10) and \emph{ṯalāṯūna} (30) from \emph{ṯalāṯatun} (3) and \emph{arbaʿūna} (40) from \emph{arbaʿatun} (4) and the like; as regards the \emph{compounded} ones, such as [200\Note{The number words 200 and 2000 are in Arabic, as duals, etymologically derived, and so stand here wrongly.} and] 300 and 400 and 500, they are compounded of the word hundred with the remaining units, and likewise [2000\NoteAgain{75} and] 3000 and 4000, for they are compounded of the word thousand with the remaining words of the units and tens and hundreds, as one says 5000 and 7000 and 20 000 and 100 000 etc.; and this is their representation:”

These words are followed by the table already given above, \GoX{rk-en-44}{p. 44}. We miss in the text and in the table examples of the “repeated” numbers, and should have to complete the text somewhat as follows: “And as regards the \emph{repeated} numbers, such as three thousand thousand and five thousand thousand thousand and the like, they are repeated from the word thousand with the remaining words of the units and tens and hundreds.”

What is here developed at great length Muḥammad b. Mūsā says with inimitable brevity; indeed mathematically he goes a step further, in saying that the number word 1000 is \emph{repeated} at every “limb” \emph{to infinity} (to the utmost range of number). This is the sense of the passage which \textsc{Rosen} renders awry with the words: “then the thousand \emph{can be thus repeated at any complex number}”.\Note{The corresponding Latin text in \textsc{Libri} (loc. cit., \GoX{ge-la-254}{p. 254}) is not, as \textsc{Eneström} (Bibl. Math., 3rd series, vol. 8, 1907/08, p. 151⁴) thinks, mutilated \Pg{77}but literally right, if only one puts a full stop before \emph{reiteratur}, so that it would read: “... post hoc similiter. Reiteratur mille apud unumquemque articulum usque ad id quod comprehendi potest de numeris ultime” ⟨“... after this likewise. A thousand is repeated at every articulus up to what can be comprehended of the numbers at the last”⟩.}

\Pg{77}We have seen above that the Iḫwān aṣ-ṣafā distinguish four orders of the whole numbers. They develop the theme still further on p. 26, by remarking that this is not a thing necessary by nature (\emph{ḍarūrijj}), founded in the essence of number, like the distinction of even and odd, whole and broken numbers, but only one laid down by usage (\emph{waḍʿijj}), in that the philosophers made this choice.\Note{The words \emph{biʾiḫtijārin minhum} do not mean “introduced arbitrarily”, as \textsc{Dieterici}, Propädeutik der Araber, p. 4, translates.} The reason lies in this, that the Creator made most of the fundamental things of nature four by four, such as the four basic qualities of hot and cold, moist and dry, the four elements fire, air, water, earth, the four humours of the body, the four seasons, the four regions of the world, the four astronomical cardinal points and the four stages of created beings, stones, plants, animals, men.\Note{A similar passage from the commentary of Alkalaṣādī on the \emph{Talḫīṣ} of Ibn Albannā has been given by \textsc{Woepcke} in the Journ. As., 6th series, vol. 1, 1863, p. 58. But there only \emph{six} orders are ascribed to the Pythagoreans.} \emph{More than four orders are distinguished only by the “Pythagoreans”}, and these are, according to the table on p. 28, the following from $10^4$ to $10^{15}$:

\RkTab{\renewcommand{\arraystretch}{1.2}\begin{tabular}{@{}l@{\enspace}c@{\quad}r@{\enspace}l@{\quad}c@{\enspace}l@{}}$10^{4}$ & = & \AR{دبوات} & \emph{dabawāt} & = & ten-thousands\\ $10^{5}$ & = & \AR{نوعات} & \emph{nauʿāt} & = & hundred-thousands\\ $10^{6}$ & = & \AR{غايات} & \emph{ġājāt} & = & thousand-thousands\\ $10^{7}$ & = & \AR{سورات} & \emph{sūrāt} & = & ten-thousand-thousands\\ $10^{8}$ & = & \AR{حلبات} & \emph{ḥalabāt} & = & hundred-thousand-thousands\\ $10^{9}$ & = & \AR{البطات} & \emph{albaṭāt} & = & thousand-thousand-thousands\\ $10^{10}$ & = & \AR{هنيات} & \emph{hanijāt} & = & ten thousand t. t.\\ $10^{11}$ & = & \AR{دعورات} & \emph{daʿwarāt} & = & hundred thousand t. t.\\ $10^{12}$ & = & \AR{وهوات} & \emph{wahuwāt} & = & thousand thousand t. t.\\ $10^{13}$ & = & \AR{مجوات} & \emph{maǵawāt} & = & ten thousand t. t. t.\\ $10^{14}$ & = & \AR{ومور)ات\LR{?}(} & \emph{wamūr(āt)} & = & hundred thousand t. t. t.\\ $10^{15}$ & = & \AR{مارو)ات\LR{?}(} & \emph{māruw(āt)} & = & thousand thousand t. t. t.\end{tabular}}
This is the passage that is mentioned in \textsc{Cantor} (I³, p. 739) in the form: “but the Pythagoreans, the men of numbers, knew 16 steps of them $1000\cdot1000\cdot1000\cdot1000\cdot1000$”, and which he understands in this way, that, while in Arabic the independent number \Pg{78}words do not extend to other units of order than to 1, 10, 100, 1000, the Pythagoreans possessed such names up to $10^{15}$. If this conception was right and the statement true, he says, then the connection between Indians and Neopythagoreans in things that relate to the number system was the richer by a new piece of evidence, and the hypothesis of the penetration of Indian numerals into that Greek school became ever more probable.

The conception of the passage is right; for its senseless form not \textsc{Cantor} but \textsc{Dieterici} is to be made responsible, who neither translated his own Arabic text completely nor, as it seems, gave this itself completely from the manuscript.\Note{\textsc{Fr. Dieterici}, Die Abhandlungen der Ichwân es-safâ in Auswahl, p. 279 below. The page numbering jumps here from 258 to 279 ff. — While the Bombay text before the table only says “and this (is) their picture”, \textsc{Dieterici}'s edition offers “and this (is) their picture \emph{and their words and orders}”, as the table in the Bombay text shows it; but it gives only the Arabic number words from the units to $1000\cdot1000\cdot1000\cdot1000\cdot1000$. Without an inspection of the manuscripts used by \textsc{Dieterici} it cannot be decided who suppressed the table, but it must be said with the greatest sharpness that the unfavourable judgments on the content of the writings of the Iḫwān aṣ-ṣafā, which are based on \textsc{Dieterici}'s work as a translator, often enough fall back on him himself.} But whether the statement is true demands a special investigation. The form of the words which the Bombay edition gives is mostly adapted to Arabic; their transcription in Latin letters is not binding as far as the short vowels come into question; the last two words seem mutilated, but corruptions of every kind are possible with each word, and as long as numerous manuscripts have not been brought in for comparison, nothing at all can be said about the probable or even the original form of these expressions. As a matter of fact the communication agrees with the known fact that the Indians possess special words for the higher powers of ten; but I have not succeeded in finding any certain agreement with names given in the literature accessible to me, and it was improbable from the start.\Note{One could at best change \AR{دبوات} into \AR{عيوات} \emph{ʿajuwāt} and set it = \emph{ayuta}, likewise \AR{نوعات} = \emph{nijuta}, \AR{غايات} = \emph{prayuta}; \emph{maǵawāt} may recall \emph{madhya}. Material for further comparisons after Indian authors and after Alberūnī is found in \textsc{Woepcke}, Journ. As., 6th series, vol. 1, 1863, pp. 251–285.} Least of all may one believe that any tangible reports are hidden behind the name “Pythagoreans”. \emph{Far too much weight is still attached to} \Pg{79}\emph{such pseudo-scientific statements}; the only thing that can be held fast with some probability is this, that the Iḫwān aṣ-ṣafā had in some way received knowledge of Indian names for the higher powers of 10. That they ascribed these to the “men of number” (\AR{اصحاب العدد} — the expression is missing in the Bombay edition), and that for them these coincided with the Pythagoreans, is not further surprising and proves nothing for old connections.

The expression \AR{عقد} \emph{ʿaḳd}, “limb” or limb number, at the end of the passage quoted above returns also in the ‘chapter of multiplication’. Muḥammad b. Mūsā speaks here (\textsc{Rosen}, \GoA{15}{p. 15}) of “limb numbers with or without units”, in order to explain by them the multiplication of two binomials:

\ArPar{فاذا كانت عقود ومعها احاد او مستثنا منها احاد فلا بد من ضربها اربع مرّات العقود فى العقود والعقود فى الاحاد والاحاد فى العقود والاحاد فى الاحاد ۞ فاذا كانت الاحاد التى مع العقود زائدة \LR{\ensuremath{\ast}} جميعها فالضرب الرابع زائد ايضا ۞ واذا كان احدهما زائد والاخر ناقصا فالضرب الرابع ناقص ۞}
“And when there are limb numbers and with them (i.e. added to them) units, or excepted from them (i.e. subtracted) units, then it is unavoidable to multiply them four times: the limb numbers by the limb numbers, and the limb numbers by the units, and the units by the limb numbers, and the units by the units. And when the units that are (joined) with the limb numbers are additive ∗ \emph{or subtractive} altogether, the fourth multiplication is likewise additive. But when one of the two (units) is additive and the other subtractive, the fourth multiplication is subtractive.”

At the place marked with ∗, as is easily seen, the words \AR{او ناقصة} are missing. Only the Latin translation has the complete text here (\textsc{Libri}, \GoX{ge-la-265}{p. 265}): ... quod si omnes \emph{unitates} que sunt cum \emph{articulo} fuerint addite \emph{aut diminute} omnes, tunc quarta multiplicatio erit addita ⟨“... but if all the \emph{units} that are with the \emph{articulus} are added, \emph{or} are all \emph{diminished}, then the fourth multiplication will be added”⟩. \textsc{Rosen}, however, instead of these simple words, adds at the end the sentence: “if they are both negative, then the fourth multiplication is likewise positive”, without drawing the reader's attention to his intervention.

\Pg{80}The examples given by Muḥammad b. Mūsā all turn on the numbers $10\pm1$, $10\pm2$, so that \emph{from them alone} one could conclude that the word \emph{ʿaḳd} has the narrower meaning “ten” (cf. \textsc{de Sacy}, Gramm. arabe I, § 741). One could then repeat of Alḫwārazmī what (\textsc{Cantor} I³, p. 909) says with not so much right of the “algorithmist”: “to him ... \emph{articulus} meant ten with exactly the same ease as \emph{septem} seven, \emph{viginti} twenty ... he felt neither obliged nor entitled to introduce new words where it was only a matter of \emph{old concepts} ...” On the other hand \textsc{Rosen}'s ‘\emph{greater} number’ or ‘\emph{complex} number’ cannot be justified by the remark on \GoX{ro-en-187}{p. 187}: “from this passage, and another on page 10 [read 15], it \emph{would appear}, that our author uses the word \AR{عقد}, plur. \AR{عقود}, knot or tie, as a general expression for \emph{all} numerals of a higher order than that of the units”. For only in the first place, where it says “every limb number to the utmost range of number”, is the extended meaning of \emph{ʿaḳd} without doubt present.

\textsc{Rosen}'s freely paraphrasing translation fails in both places when one wants to use it for investigations in textual criticism: nobody can guess that what he calls \emph{greater number} and \emph{complex number} is in Arabic \AR{عقد}, i.e. according to \textsc{Rosen} “knot” or “tie”. The Latin translation, \emph{true to the words}, leaves us in no doubt about it; whoever wrote \emph{articuli} (or, like Robert of Chester, \emph{nodi} ⟨“knots”⟩) had the Arabic word \AR{عقود} before him, whoever wrote \emph{unitates} translated the word \AR{احاد}.

It is by no means a matter of fallacies, as \textsc{Cantor} says, when one uses Latin \emph{translations} to restore the original text, but of a procedure altogether unobjectionable in method and followed in the whole of philology, provided only that it is applied with the criticism that is necessary at all times. What he says on p. 802\Note{Following the remark that John of Seville uses the words \emph{digitus} and \emph{articulus}, it says: “Those translators of the 12th century, the others as well as John of Seville, simply used the words that had the widest currency in their time, in so far as they coincided with the sense of the Arabic, here for example with \emph{units} and \emph{tens}. They did not, after all, want to make historical investigations and for that reason to hold fast to the \emph{wording} of what was given as exactly as possible. Rather they intended to bring the \emph{content}, which was worth spreading, to the knowledge of their countrymen who did not know Arabic, and had therefore to strive to use \emph{already known}, easily understood expressions. \emph{Only where something} \Pg{81}\emph{quite new in concept occurred was it translated, with more or less skill, according to the wording.}”} and elsewhere about the translators of the \Pg{81}12th century is just as contestable as the remark on p. 705 that the Arabic copyists had shown a special skill in making names unrecognizable. The Latin copyists surely have nothing to reproach them with in this point.\Note{Cf. on this also \textsc{H. Suter}, Bibl. Math., 3rd series, vol. 3, 1903, p. 408.} But a protest against the disparagement, lacking any foundation in the facts, and the distorted characterization of the achievements of a Robert of Chester, an Adelard of Bath, a Gerard of Cremona, a Plato of Tivoli etc. seems to me the more necessary, since it is just such uncontrollable general judgments that spread by preference through all possible literary channels into the world and are accepted on trust.

\textsc{Cantor} speaks of “joint number in the ancient sense” and of “old concepts” which Latin had put into the hands of the abacists. But since, in consequence of \textsc{Heiberg}'s sharp criticism,\Note{In Philologus, vol. 43, 1884, pp. 507–19; cf. \textsc{Cantor} I³, p. 588.} he has given up the passage of the “forged geometry of Boethius” in the third edition of his history of mathematics, the oldest use of the expression \emph{articulus} that can be interpreted in the sense of the Arabic \emph{ʿaḳd} is found only in Alcuin (d. 804), in the sentence: “Item progressionem numerorum \emph{articulis}, quasi quibusdam \emph{unitatibus}, ad infinita crescere per quasdam finitas formas videmus” ⟨“Likewise we see the progression of numbers grow to infinity by \emph{articuli}, as by certain \emph{units}, through certain finite forms”⟩ (\textsc{Cantor} I³, p. 840²). Neither classical Greek nor ancient Latin knows anything of the technical meaning of the word; the only passage that \textsc{Bannier} in the Thesaurus Linguae Latinae (vol. II, 1900–1906, col. 696, 5) knows how to adduce for it is the one from the — “forged Boethius”. Are we now to assume that Alcuin invented the expression himself, or is it conceivable that already in his time sparks of Arabic science flew from Spain to the Frankish empire?

The closer investigation into the appearance of the designation \emph{articulus} that \textsc{Eneström} desired (Bibl. Math., 3rd series, vol. 9, 1908/9, p. 350) can lead to no result as long as the history of the expression in the \emph{Arabic} field is not established. If one could show here a natural development that comprises all the designations occurring in the writings of the abacists and algorithmists, the main question about the origin \Pg{82}of the Latin terminology would be settled as well. As is well known, \textsc{N. Bubnow} in 1914, in his work “Arithmetische Selbständigkeit der europäischen Kultur”, defended, on the basis of his researches on Gerbert and his predecessors, the thesis that reckoning in Europe developed independently of the Arabs. A discussion of his investigations, which rest one-sidedly on Latin texts, on the basis of Arabic sources will be necessary before a final judgment can be given.

\ChHead{H9}{IX. The Names of the Arabic Numerals}{IX. The Names of the Arabic Numerals}{IX. Names of the numerals}
In one of his queries\Note{Bibl. Math., 3rd series, vol. 8, 1907/08, p. 416.} \textsc{Eneström} draws attention to the fact that in the \emph{Pratica d'arithmetica} of \textsc{Ghaligai} (edition of 1548) the translation of an Arabic algebra is mentioned, in which “the 7 terms Geber, Elmechel, Elchal, Elchelif, Elfazial, Buram and Eltermen” were said to occur. According to a communication from \textsc{Suter} the Algebra of Alkhwarizmi does not in any case contain the terms Elchelif, Buram and Eltermen; it was therefore desirable that the Arabic treatises on algebra now known should be examined as to whether they contained the 7 terms.

\textsc{Eneström} unfortunately does not say how \textsc{Suter} resolves the remaining 4 terms. But one easily sees that, besides the self-evident \emph{geber}, \emph{elmechel} is = \emph{almuḳābalah}, and that \emph{elfazial} can have arisen from \emph{alfaṣl} (the difference), \emph{elchal} by misreading from \emph{almāl} (the fortune). I should perhaps still venture to put \emph{eltermen} together with \emph{alitmām} (the making whole); in \emph{elchelif} there could be hidden \emph{alḥaḏf} (the taking away), but \emph{buram} is hopelessly corrupt and defies every attempt at restoration as long as the translation itself is not before us and the context does not allow conclusions as to the Arabic word. The whole is an instructive example of what mutilations one has to expect when Arabic words were turned into Latin script and handed on, not understood, further and further.

The task of restoring the Arabic expression is considerably simpler when the mutilated words appear in Latin texts. When for example in a description of the astrolabe that is ascribed to Gerbert\Note{\textsc{N. Bubnow}, Gerberti postea Silvestri II papae Opera Mathematica. Berlin 1899, p. 119. I hope soon to be able to comply fully with the editor's wish that Arabists might put in order the \Pg{83}mutilated Arabic words of the Liber de Astrolabio.} we meet the word Hototalzagad \Pg{83}with the variants hotetalgazat, hottottaltagath, hotaltagab, hotetalsagat, noto taltagad, we should hardly be able, without the Latin text, to find the underlying Arabic expression. But if we read after it: id est breves lineae horarum ⟨“that is, short lines of the hours”⟩, the solution follows without more ado: \AR{خطوط الساعات} \emph{ḫuṭūṭ alsāʿāt} = \emph{hour lines}.

When we meet in the same place the groups of words Ethehiaser (ethehiafer) and Elewiul (elevil, elaul), Aldimataser (aldimatafer, alhimata) and Athenia, Alhamsira (alhansira) and Atheliza (atheziza), Ethezzea and Arrabea, Ethemina (ethemima) and Alchamiza, Escebeha and Escendeliza (esscedezza), we should again be at a loss without the remark that these words mean the Arabic \emph{names of the hours} on the hour circle.

The Roman numerals set beside the words lead to the simple solution that the names must be the feminines of the Arabic \emph{ordinal numbers}; but who, without this guiding thought, would suspect in Escendeliza the word \emph{alsādisah} (\emph{essādisa}, West Arabic \emph{essēdisa}), in Alhamsira the word \emph{alʿāširah}, in Aldimatafer or Alhimata the word \emph{alḥādijat ʿašra(ta)}, in Ethehiafer the word \emph{alṯānijat ʿašra(ta)}? One now recognizes the miswriting of \emph{h} for \emph{n} and of \emph{f} for long \emph{s} in Ethe\emph{h}ia\emph{f}er, the loss of \emph{ha} or \emph{he} in Al\emph{(hā)}dimata\emph{f}er, and the dropping of \emph{ser} in Alhimata; one can also explain the expanded form Escend-\emph{eliza} from the preceding Ath-eliza, and understand the confusion of \emph{m} and \emph{n} in Ethemi\emph{m}a; but how the insertion of the \emph{m} in Alha\emph{m}sira and Aldi\emph{m}atafer came about, hardly anyone will be able to say.

I thought it right to send these examples ahead when I turn to a new investigation of the riddling names \emph{igin}, \emph{andras}, \emph{ormis}, \emph{arbas}, \emph{quimas}, \emph{calcis}, \emph{zenis}, \emph{temenias}, \emph{celentis} for the numerals, which have been handed down to us by Radulph of Laon (d. 1131) and also in somewhat older sources, and which have attained a doubtful fame in the history of reckoning. The occasion for taking up the case again is given not so much by \textsc{Cantor}'s remark (I² p. 842, I³ p. 896) that he regards the riddle as still not solved with certainty and would gladly welcome with joy a more reliable interpretation of those words, \Pg{84}which would also finally answer the question of the time of their origin, nor by the treatment of the subject by \textsc{E. Clive Bayley},\Note{Cf. Journ. Roy. As. Soc., New Series, vol. 15, 1883, pp. 61 ff.} which \textsc{Cantor} overlooked, and the most recent discussion of the question by \textsc{N. Bubnow},\Note{\textsc{N. Bubnow}, Arithmetische Selbständigkeit der europäischen Kultur, Berlin 1914, pp. 63 ff. I hope to be able to go into the remaining contents of this important book in another connection.} as by the conviction that all attempts are to be regarded as \emph{mistaken in method} which look for the solution of the riddle outside the only historically possible connection, that of Arabic and Latin.

We smile at \textsc{Helmreich} (1595), who in the preface to his reckoning book has algebra invented by the great geometer Algebras in Egypt at the time of Alexander Magnus, who was a preceptor or forerunner of Euclid, the prince of Megara;\Note{\textsc{Nesselmann}, Algebra der Griechen, p. 46.} but are we to assume that a Radulph of Laon at the beginning of the 12th century knew more of Chaldaeans and Assyrians and could communicate “Chaldaean” names for the numerals, including the zero, which did not exist at all among the Chaldaeans in this manner? It is surely nothing short of monstrous to assume, on the ground of this note emerging in the 12th century, with \textsc{E. Clive Bayley}, “that some reminiscence, at least, of the \emph{names} of the Chaldaean units may have survived also, though in a more or less corrupted form, to Neo-Pythagorian times”, and then, on the ground of an alleged descent(!) of Arabic and Hebrew from Old Assyrian, to produce with the help of “hardening” and “euphony” from ‘eštin’ \emph{igin} and from ‘tisu’ \emph{celentis}, and, when all this still does not suffice to explain the words given by Radulph, to derive the “Neopythagorean” \emph{andras} and \emph{ormis} from Tamil \emph{iraṇḍu} and \emph{muṇru}!\Note{\textsc{E. Clive Bayley}, loc. cit., pp. 61–64: The resemblance is here so close(!) that it is hardly to be doubted that the Neo-Pythagoreans did adopt these terms from a Southern Indian source.}

I can probably also pass over the fantastic attempts to set \emph{igin} = \Gr{ἡ γυνή} ⟨“the woman”⟩, \emph{andras} = \Gr{ἀνδρ}(\Gr{ός}?) ⟨“of the man”⟩, \emph{ormis} = \Gr{ὁρμή} ⟨“impulse”⟩, and to connect \emph{caltis} with \Gr{καλότης} ⟨“beauty”⟩, \emph{celentis} with \Gr{ἀθήλυντος} ⟨“not womanly”⟩ or \Gr{σελήνη} ⟨“moon”⟩.\Note{\textsc{Woepcke}, Journ. As., 6th series, vol. 1, 1863, p. 50, after \textsc{Vincent} and \textsc{Bienaymé}; cf. \textsc{Cantor} I³, p. 895; \textsc{Bubnow}, loc. cit., p. 66.} If anything at all is to come of the whole investigation, we must not, as has mostly been done up to now, \Pg{85}regard the tradition as inviolable and faultless; nor may we go on correcting the expressions handed down until they fit some theory or other; rather we can only put the question in this way: If the words named are supposed to be the names of the numerals, how could it come about that some of these names agree with those of the Arabic number words, \emph{but others do not show the slightest similarity to the Arabic number words to which they are supposed to correspond}?

First we have to test the assumption that the words really represent the \emph{Arabic} names for the numerals. Against Radulph's Chaldaeans we can appeal to two testimonies of about the same age, which expressly call the names Arabic. The one is mentioned by \textsc{Smith-Karpinski} in The Hindu-Arabic Numerals, p. 118; a certain Turchill writes about 1200: “has autem figuras ... a pytagoricis habemus, \emph{nomina uero ab arabibus}” ⟨“but these figures ... we have from the Pythagoreans, \emph{the names however from the Arabs}”⟩. The other was communicated by \textsc{Eneström} from a manuscript of the 11th/12th century\Note{Bibl. Math., 3rd series, vol. 8, 1907/8, p. 78.} and runs: “Versus \emph{de nominibus caracterum arabicorum} ad abacum pertinentium” ⟨“Verses \emph{on the names of the Arabic characters} belonging to the abacus”⟩. But such confirmations have become superfluous since the edition of the astronomical tables of Muḥammad b. Mūsā undertaken by \textsc{A. Björnbo} and completed by \textsc{H. Suter}\Note{\textsc{H. Suter}, Die astronomischen Tafeln des Muḥammad ibn Mūsā al-Khwārizmī in der Bearbeitung des Maslama ibn Aḥmed al-Madjrīṭī und der latein. Übersetzung des Athelhard von Bath auf Grund der Vorarbeiten von \textsc{A. Björnbo} und \textsc{R. Besthorn} herausgegeben und kommentiert. D. Kgl. Danske Vidensk. Selsk. Skrifter, 7. Raekke, Hist. og Filos. Afd. III, 1. Copenhagen 1914.} has brought the direct proof that in the Latin translations of that time the Chaldaeans mean not the old Babylonians but the Arabs. The Chaldaeans are mentioned for the first time by Adelard in the 7th chapter \emph{De alwacat id est medio planetarum} etc., where it says (loc. cit., \GoX{zi-la-9}{p. 9}): Item nota, quod secundum \emph{Caldeos} IIII milia passus cameli miliare faciunt, atque XXXIII miliaria et tertia, id est \emph{thuld}, in terra gradus, in coelo dimidius, unde totus terrae circulus XXIIII milia miliaria continet ⟨“Note further that according to the Chaldaeans 4 thousand paces of a camel make a mile, and 33 miles and a third, that is \emph{thuld}, on the earth half a degree in the heaven, so that the whole circle of the earth contains 24 thousand miles”⟩ etc. This mile, of which $66\tfrac{2}{3}$ are to go to a degree, is according to \textsc{Suter} (\GoX{zi-de-43}{p. 43}) the mile of 4000 cubits usually employed by the Arabic geographers and astronomers in their statements, and \emph{thuld} is of course the Arabic word for a third (see above, \GoX{rk-en-54}{p. 54}). The facts come out still \Pg{86}more clearly in the 10th chapter \emph{De inventione loci Saturni, Jovis et Martis}, where the adapter (\GoX{zi-la-11}{p. 11}) makes the addition: ... quodque inde surget, a \emph{Caldeis} \emph{elhacil}, a nobis obtentum vel centrum ultimum potest dici ⟨“... and what arises from it can be called by the Chaldaeans \emph{elhacil}, by us the obtained or the last centre”⟩. This is the word \AR{الحاصل} \emph{alḥāṣil}, the result; so we see that these Chaldaeans speak Arabic; and to crown it all, manuscript O has even put the word \emph{arabice} ⟨“in Arabic”⟩ for a \emph{Caldeis}.

The use of the word Chaldaeans for Arabs can also be proved from the Liber de astrolabio, drawn upon just now and published by \textsc{Bubnow} in the Opera Gerberti. We find on p. 127, as the transition to chap. IV \emph{Ad inveniendum Nadair solis}, the words: Nam \emph{Chaldaica} astutia seu calculando seu scribendo ita progreditur ⟨“For Chaldaean ingenuity proceeds in this way, whether in reckoning or in writing”⟩; at the end of chap. XVII \emph{De vocabulis Latinis et Arabibus stellarum et formationibus earundem} ⟨“On the Latin and Arabic names of the stars and their figures”⟩, p. 138, there stands the remark: Sunt praeter has duae Ganamalgurab, Alcasal vel Alhimech\Note{Ganamalgurab is evidently \AR{جناح الغراب} \emph{ǵanāḥ alġurāb}, the wing of the raven; for Alcasal the manuscripts also offer Alhazal, Albazal; for Alhimech: Alcumech, Alchimelech. The two words, put together in the right order, give \AR{السماك العزل} \emph{alsimāk alʿazal}, the unarmed Simāk, i.e. Spica.} in Centauro, quibus \emph{Chaldaei} satis ad discernendas horas utuntur ⟨“There are besides these two, Ganamalgurab, Alcasal or Alhimech in the Centaur, which the Chaldaeans use a good deal for distinguishing the hours”⟩; in the fragment of another Arabic work on the astrolabe (Appendix V) the adapter mentions, p. 372, \emph{Chaldaicas} gentilogias, qui omnem humanam vitam astrologicis attribuunt ratiocinationibus ⟨“Chaldaean nativities, who ascribe the whole of human life to astrological reasonings”⟩.

That \emph{siriace} ⟨“in Syriac”⟩ too stands for \emph{arabice} is clear from a note in \textsc{Bubnow}, Opera Gerberti, p. 125, where the latina sollertia ⟨“Latin cleverness”⟩ has translated the Arabic names of the 28 stations of the moon in an incredible way.\Note{“Haec de XII signorum mansionibus \emph{siriace} temulenta(!) nomina sic transtulit latina sollertia: Alnait (supra lin.: cornu) Albotaim (s. l.: venter). Aldoraia (cervix). Aldabran (cor). Almiscen (cauda)” ⟨“These names, drunken(!) in Syriac, of the mansions of the 12 signs, Latin cleverness has thus translated: Alnait (above the line: horn), Albotaim (above the line: belly), Aldoraia (neck), Aldabran (heart), Almiscen (tail)”⟩ etc. Alnait is = \AR{الناطح} \emph{alnāṭiḥ}, the butting one; Albotaim = \AR{البطين} \emph{albuṭain}; Aldoraia = \AR{الثريا} \emph{alṯurajjā}, the Pleiades; Aldabran = \AR{الدبران} \emph{aldebarān}, the following one; Almiscen probably = \AR{الميسان} \emph{almaisān}, the one striding proudly along, a star of the 6th station of the moon.} All the more astonishing is it that \textsc{Bubnow}, on p. 72 of his work on the arithmetical independence of European culture, writes about the numerals: “No abacist of the 10th to 11th centuries hints anywhere that these signs were something new \emph{or even Arabic}. Radulf lived at a time when Arabic influence was growing ever stronger, and nevertheless he indulges in conjectures about their origin from Assyria, \emph{quite as we do, and calls them Chaldaean}.”

\Pg{87}With the proof that the Chaldaeans of the medieval translators are \emph{the Arabs of their own time}, the ground is taken away once and for all from wild speculation. The names \emph{must} be explained from Arabic, and we only have to make clear to ourselves the course of their reception and mutilation in Latin manuscripts.

It is easy to see that not only for the Latins but also for the Arabs in the early time there was the necessity of expressing the numerical value of the 9 or 10 signs by words written beside them. We may therefore expect, everywhere where the Indian art of reckoning was taught, tables such as occur for example in the repeatedly mentioned table of the Iḫwān aṣ-ṣafā and are repeated here in the original script:

\RkTab{\setlength{\tabcolsep}{5.5pt}\renewcommand{\arraystretch}{1.35}\begin{tabular}{@{}cccccccccc@{}}\AR{ى} & \AR{ط} & \AR{ح} & \AR{ز} & \AR{و} & \AR{ه} & \AR{د} & \AR{ج} & \AR{ب} & \AR{ا}\\ \AR{عشرة} & \AR{تسعة} & \AR{ثمانية} & \AR{سبعة} & \AR{ستة} & \AR{خمسة} & \AR{اربعة} & \AR{ثلثة} & \AR{اثنان} & \AR{واحد}\\ \AR{١٠} & \AR{٩} & \AR{٨} & \AR{٧} & \AR{٦} & \AR{٥} & \AR{۴} & \AR{٣} & \AR{٢} & \AR{١}\end{tabular}}
From a similar table\Note{The example above, \GoX{rk-en-44}{p. 44}, may be recalled once more. One could also think of oral communication; then the words heard would have been written beside the signs. That would not essentially affect the final result of the investigation. How the Arabic number words presented themselves to the ear of a traveller at the close of the 15th century may be communicated from a list of words which \textsc{B. von Breydenbach}, chamberlain of the cathedral chapter at Mainz, gives at the end of his description of his journey, after the print of Augsburg 1488, together with the sound values of today's vulgar Arabic (Syrian after \textsc{Hartmann} and Egyptian after \textsc{Probst}):\par\vskip 3pt{\setlength{\tabcolsep}{5pt}\noindent\hbox to\linewidth{\hfil \begin{tabular}{@{}cccccccc@{}}Wohejt & Etneyn & Telate & Arba & Campß & Sithy & Sada & Themani\\ ains & zwai & drey & vier & fünff & sechs & siben & acht\\ \emph{wāḥid} & \emph{tnain} & \emph{tlǟti} & \emph{arbaʿ} & \emph{chamsi} & \emph{sitti} & \emph{sabʿa} & \emph{tmǟni}\\ \emph{wâḥed} & \emph{etnên} & \emph{telât(e)} & \emph{árbaʿ} & \emph{ḫámas} & \emph{sitt(e)} & \emph{sabʿa} & \emph{taman(je)}\end{tabular}\hfil}\par\vskip 4pt\noindent\hbox to\linewidth{\hfil \begin{tabular}{@{}ccccccc@{}}Tyßza & Eyschara & Woheyttasch & Tementasch & Telatasch & .... & Acharin\\ neün & zehe & ailff & zwelf & XIII & .... & XX\\ \emph{tisʿa} & \emph{ʿašra} & \emph{ḥdaʿš} & \emph{ṭnaʿš} & \emph{tlaṯtaʿš} & .... & \emph{ʿišrîn}\\ \emph{tísʿa} & \emph{ʿ\'{\"a}šara} & \emph{ḥadāšär} & \emph{etnāšär} & \emph{telatâsär} & .... & \emph{ʿäšrîn.}\end{tabular}\hfil}\par}\vskip 3pt\NPar Sada is misheard or misprinted for Saba, Tementasch for Tenentasch, Acharin for Ascharin. The tens agree more with the Syro-Palestinian forms, the units with the Egyptian (2, 3, 8). \textsc{Breydenbach} had occasion on his journey to hear both dialects.} our words must come, and we now have, starting from the incontestable \Pg{88}correspondences, to investigate whether \emph{a certain regularity is to be perceived in the transcription of the words}. If I put the Arabic words in the transcription usual today beneath the medieval words, there seems at first to open little prospect of success:

\RkTab{\setlength{\tabcolsep}{11pt}\renewcommand{\arraystretch}{1.1}\begin{tabular}{@{}ccccc@{}}igin & andras & ormis & arbas & quimas\\ \emph{wāḥid} & \emph{iṯnān} & \emph{ṯalāṯat} & \emph{arbaʿat} & \emph{ḫamsat}\\[5pt] calcis & zenis & temenias & celentis & sipos\\ \emph{sittat} & \emph{sabʿat} & \emph{ṯamānijat} & \emph{tisʿat} & \emph{ṣifr.}\end{tabular}}
But it is to be observed, \emph{first}, that the short vowels are meaningless and could be set at discretion already by the person who first made the transcription; \emph{secondly}, that for the transcription of the Arabic consonants there was no norm of any kind, so that the same consonants could be written with different Latin letters, and different consonants with the same ones, if only the sound picture was roughly right; and \emph{thirdly}, that only the vowelless skeleton of letters of the words, and even this with the possibility of wrongly or defectively set diacritical points and of confusion of similar signs, may be brought into the procedure of comparison. If it is added that in the further transmission of the Latin original countless mistakes and variants could arise and did arise, then door and gate seem to be opened to every arbitrariness. Nevertheless it is known to every Arabist, and must be known to every mathematician who attempts riddles of this kind, that not a word too much is said here, and that one must reckon with all these possibilities if one wants to reach the goal in the attempt to solve the riddle.

Accordingly we should have, bringing in the variants that have become known\Note{After \textsc{Smith-Karpinski}, The Hindu-Arabic Numerals, p. 118, and the plate in \textsc{Friedlein}, Boetius, opposite p. 396. The list of readings urgently needs to be checked against the original manuscripts.} and with some regularities emphasized, the following series of correspondences:

\ListItem{(1) \emph{igin, ingnin} — \AR{واحد}, \AR{احں} or \AR{اثنين}?}
\ListItem{(2) \emph{andras} — \AR{اربعة}?}
\ListItem{(3) \emph{ormis, hormis, armis} — \AR{ارمعة}?}
\ListItem{(4) \emph{arbas} — \AR{اربعة}}
\ListItem{\Pg{89}(5) \emph{quimas, quinas} — \AR{خمس}, \AR{خمسة}}
\ListItem{(6) \emph{calcis, caletis, calctis, caltis} — \AR{ثلثة}}
\ListItem{(7) \emph{zenis, zencis} — \AR{سبعة} or \AR{ستة}}
\ListItem{(8) \emph{temenias, temeinas, zemenias} — \AR{ثمانية}}
\ListItem{(9) \emph{celentis, scelentis, zcelentis} — \AR{ثلثة}, \AR{ثلنتة}?}
On a comparison with our modern transcription one sees at once that the word \emph{wāḥid} is missing, that in both series only \emph{one} word occurs that ends in \emph{n}: \emph{igin} — \emph{iṯnān} (or \emph{iṯnēn}), and that the ending \emph{-at} is everywhere rendered by \emph{as} or \emph{is}, that is, \emph{t} by \emph{s}.

From the forms under (8) \emph{temenias, zemenias} = \emph{ṯamānijat} it appears that the sound \emph{ṯ}, corresponding to the English \emph{th}, is rendered by \emph{t} and \emph{z}. The form (5) \emph{quimas} (\emph{quinas}) is probably (with Spanish-French \emph{qu}) to be read as \emph{kimas} and corresponds to the \emph{ḫams(at)} of our list. The forms under (6) and (9) all lie within the range of variation of \emph{ṯalāṯat}: nearest to it (with \emph{c} = \emph{z}) comes \emph{caletis}; to this are attached on the one side \emph{calctis}, \emph{calcis} and \emph{caltis}, on the other side \emph{celentis} and \emph{zcelentis}. To the kin of \emph{arbas} (4) there seems to belong also the series \emph{ormis}, \emph{hormis}, \emph{armis}, indeed perhaps even \emph{andras}. The first equation could have arisen from the Arabic by misreading (\AR{اربعة} = \AR{ارٮعة} or \AR{ارمعة}); the form \emph{andras} would let one suppose an \emph{amras} as an intermediate link. We thus come to the view \emph{that the series handed down is no longer complete} but renders only the number words 2, 3, 4, 5, 7, 8, and \emph{that it contains doublings, by which it has fallen into confusion}, so that it offers the word for 3 in a wrong place at 6 and 9, the word for 4 at 3 and 4, that for 2 at 1. The word for 7 results graphically at once from \AR{سنعة} for \AR{سبعة} (\emph{zenis} for \emph{zebis}); \emph{zencis} is miswritten after \emph{calcis}. But \AR{سنة} for \AR{ستة} 6 may just as well underlie it. The word \emph{igin} could also have arisen from \AR{احن} (for \AR{احد} \emph{igid}, properly \emph{aḥad}), which would stand for \AR{واحد}; but then the absence of 2 would have to be explained.

The word for the \emph{zero} is in the manuscripts \emph{sipos}. It has long been pointed out that this is corrupted from \emph{ṣifr}. The graphic possibility is obvious; only \AR{صفز} or \AR{صعز} instead of \AR{صفر}, that is, a doubling or displacement of the diacritical point in the manuscript, needs to be assumed in order to explain the final \emph{s}. Whether, in spite of all this, it must not be derived from \Gr{ψῆφος} ⟨“counter”⟩, \Pg{90}and was only later replaced by \emph{cifra} = \AR{صفر}, is a question that cannot be settled here in passing.

In any case it seems more suitable to allow transpositions and confusions of the words that were not understood, or to assume doublets, when the sounds fit in without difficulty, than to transform by violent means words that simply cannot be made to coincide with the numerical values ascribed to them, until they can no longer be recognized. How easily such confusions and wrong entries come about is taught by a glance at the \emph{facsimile plate} added by \textsc{Friedlein} to the edition of Boetius. Only the Codd. \emph{e}, \emph{n} and \emph{n₂} show the 9 words rightly above the 9 columns, only in \emph{n₂} are they written in \emph{one} line; in \emph{e} they are broken from \emph{arbas} to \emph{sipos} into 2, in \emph{n} all of them into 2 or 3 pieces and set one beneath the other; in \emph{n₃} \emph{igin}(?) is written across 2 columns, while at the same time \emph{sipo} stands above \emph{scele(n)tis}\Note{After an exemplar that had sipos above celentis.} in the column of nine. \emph{The oldest manuscript} \emph{n₁} (cod. Vatican. 3123, saec. X, \textsc{Friedlein} p. 372) \emph{no one seems as yet to have thought worthy of a closer consideration at all}, and yet it shows best how the confusion can have arisen. Here the words are placed \emph{vertically}, as in Arabic manuscripts. The word \emph{an-dras} stands above 2 and 3, \emph{ormis} above 4, \emph{arbas} above 5, \emph{quimas} above 6, \emph{calcis}(?) above 7, \emph{zenis}(?) above 8, \emph{zeme-nias} above 9 and 0, \emph{sce-len-tis} above three empty compartments; the word \emph{sipos} is missing, while the sign for the zero stands in the right place. What bold hypotheses could and would be set up if only this one manuscript were known! And what may the exemplar have been like from which it arose?

Whatever position one takes towards the whole matter, it is and remains hard to understand that at a time in which there surely was opportunity to make certain of the right forms of the Arabic number words, this tangle of confusions and malformations could be passed on. With such general things as \emph{number words} one cannot appeal, as with medical or astronomical concepts, to difficulties of the matter. There remains almost only the assumption that a manuscript tradition bad in itself was carried off early to \Pg{91}a place where no trace of Arabic knowledge was present, where the words were therefore not recognized as Arabic number words but were taken for the foreign names of the \emph{numerals}. From that original the literary curiosity must then have spread further; a literary curiosity without any importance in the matter itself this whole introduction of \emph{Arabic} names for numerals remains, numerals that could just as well be named in Latin, and were so named.\Note{Thus in the \emph{Carmen de algorismo} communicated by \textsc{V. Mortet} in his paper “Le plus ancien traité français d'algorisme” (Bibl. Math., 3rd series, vol. 9, 1908/9, p. 55), where it says:\NPar VERSE Haec algorismus ars praesens dicitur, in qua / Talibus Indorum fruimur bis quinque figuris: / 0 . 9 . 8 . 7 . 6 . 5 . 4 . 3 . 2 . 1. / Primaque significat unum; duo vero secunda; / Tertia significat tria; sic procede sinistra, / Donec ad extremum venias, quae \emph{cifra} vocatur, / Quae nil significat: dat significare sequenti.\NPar ⟨“This present art is called algorism, in which we use these twice five figures of the Indians: 0 9 8 7 6 5 4 3 2 1. The first signifies one, the second two; the third signifies three; so go on to the left, until you come to the last, which is called \emph{cifra}, which signifies nothing: it gives the next one its meaning.”⟩}

One might also recall the analogy of the transfer of the Semitic \emph{names of the letters} to the Greeks. As there the foreign signs were transferred with their names, which were not understood, so in the time of transition the Arabic number words will have been used as “names” for the numerals.

Of the author of the well-known memorial verses (\textsc{Cantor} I³, p. 893) one can say that he neither understood Arabic nor knew anything of the Arabic origin of the words; otherwise he could not possibly have kept them without looking into them. Nevertheless I believe myself able to show in these verses, where they are not a mere jingle of words, echoes of Arabic compilations on the “properties of numbers”, and should therefore not, like \textsc{Cantor}, regard them only as memorial verses for impressing the strange words. In the Iḫwān aṣ-ṣafā, for example (ed. Bombay I, 29–31), one finds such a section \AR{فى خواص العدد}, on the properties of number; in it the 1 is called \emph{root} (\AR{اصل} \emph{aṣl}) and origin of the numbers, the 2 is the first \emph{proper} number, the 3 the first \emph{odd} number, the 4 the first \emph{square number} (\AR{عدد مجذور} \emph{ʿadad maǵḏūr}), the 5 the first \emph{circular number} (because of $5\cdot 5=25$, $5\cdot 25=125$), the 6 the first \emph{complete} number (\AR{عدد تام} \emph{ʿadad tāmm}), the 7 the first \emph{perfect} number (\AR{عدد كامل} \emph{ʿadad kāmil}), the 8 the first \emph{cubic} or solid number, the 9 the \Pg{92}first square of an \emph{odd} number etc. If we set the verses over against this enumeration:

\VerseBlock{Ordine \emph{primigeno} sibi nomen possidet Igin.\VL Andras ecce locum previndicat ipse secundum.\VL Ormis post \emph{numerus non compositus} sibi \emph{primus}.\VL Denique \emph{bis binos} succedens indicat Arbas.\VL Significat quinos \emph{ficto de nomine} Quimas.\VL Sexta tenet calcis \emph{perfecto} munere gaudens.\VL Zenis enim \emph{digne} septeno \emph{fulget honore}.\VL Octo \emph{beatificos} Temenias exprimit unus\VL \emph{Terque} notat \emph{trinum} Celentis nomine rithmum —,}
\Quot{⟨“In the \emph{first-born} order Igin has its name. Behold, Andras itself claims the second place. Ormis after it, the \emph{first number not composite}. Then Arbas, following, shows \emph{twice two}. Quimas signifies five \emph{by a made-up name}. Calcis holds the sixth place, rejoicing in its \emph{perfect} office. Zenis \emph{shines worthily} in sevenfold \emph{honour}. Temenias alone expresses the eight \emph{blessed ones}, and Celentis notes by its name the number \emph{three times three}.”⟩}
\noindent one recognizes at once from the words printed in italics the parallels that are present. Unintelligible to me are only the beatifying eight and the \emph{ficto de nomine} with five; but the latter could still be an echo of the Arabic division of the forms of the number words (\AR{من الاسم الموضوع}? see above, \GoX{rk-en-77}{p. 77}), the former recall the 8 beatitudes (see the supplement, \GoX{rk-en-114}{p. 114}). Perhaps Latin models that lie nearer can be found; that all these things go back to the circle of ideas of the Theologumena Arithmeticae is self-evident.

I am at the end of this investigation. Whether the sober result will satisfy generally I do not know; that it stands on firm feet as to method will hardly be contested. If philological and critical principles had always been kept in view, the whole array of learning and acuteness for the uncovering of old Chaldaean or Pythagorean wisdom would have been superfluous. The purpose of this investigation would be attained if by it at least a stop were put to further fantasies in future.

\ChHead{H10}{X. The Chapter on Dealings}{X. The Chapter on Dealings}{X. Dealings}
The problems of the second degree that Muḥammad b. Mūsā treats in the first section of his Algebra are of a purely formal nature and contribute nothing to the purpose which, according to the preface (cf. above, \GoX{rk-en-5}{p. 5}), the work is to serve. Of the real problems of business, of commercial reckoning, the author comes to speak only in the \AR{باب المعاملات} \emph{bāb almuʿāmalāt}, the chapter on dealings. On account of its meagre mathematical content it has up to now hardly found any notice, and is described in \textsc{Cantor} I³, \Pg{93}p. 726, with the words: “Indian too is probably the \emph{rule of three}, only improperly assigned to algebra, which appears in the continuation of Alchwarizmî's work and is not known to us in a similar way from Greek writers.” The historical importance of the section at once becomes an essentially different one if one gives this sentence the more definite form: “Altogether Indian \emph{in content and form} is the chapter on dealings”, and if one bears in mind that there is here the possibility of testing Muḥammad b. Mūsā's way of working, and his personal merit in making Indian reckoning popular, on an unobjectionable example.

A Greek origin of the chapter is excluded: the whole mathematical tradition knows nothing of problems by a rule of three, in spite of the high development of the theory of proportions.\Note{Cf. also \textsc{Tropfke}, Gesch. d. Elementarmath. I, Leipzig 1902, p. 97.} Only late, about the middle of the 14th century, there emerge in Nicolaus Rhabdas of Smyrna problems of “political arithmetic”, i.e. everyday reckoning, which are solved by means of the rule of three.\Note{\textsc{P. Tannery}, Notice sur les deux lettres arithmétiques de Nicolas Rhabdas, Notices et extraits des Manuscr. de la Bibl. nat. XXXII¹, Paris 1886, pp. 121 ff.; \textsc{Cantor}, I³, p. 514.} Still later — in the 15th century — are to be placed the Byzantine texts published by \textsc{J. L. Heiberg},\Note{\textsc{J. L. Heiberg}, Byzantinische Analekten, in Abhandl. z. Gesch. d. Math., 9. Heft, 1899, p. 167.} in which we find the saying: \Gr{ἡ δὲ τῶν τριῶν μέθοδος ὁ τῆς λογιστικῆς μάντις ἐστί}, \Gr{καθώς φησιν ὁ παλαιὸς λόγος} ⟨“the method of the three is the diviner of the art of reckoning, as the old word says”⟩. However old this “word” may be, it is surely rather of Arabic or Italian than of Greek origin. The scholion on Plato's Charmides 165 E too, adduced by \textsc{Hultsch},\Note{\textsc{Pauly-Wissowa}, Realenzyklopädie, vol. V, col. 1054; cf. also \textsc{P. Tannery}, loc. cit., p. 123.} in which “finally” it is given as the purpose of \emph{logistic} that it serves the needs of everyday life, so as to conclude usable contracts about mine and thine, about debit and credit, about divisions of inheritances etc., flies in the face of the purely theoretical definition given in the Charmides itself, \Gr{οἷον ἡ λογιστική ἐστίν που τοῦ ἀρτίου καὶ τοῦ περιττοῦ πλήθους ὅπως ἔχει πρὸς αὑτὰ καὶ πρὸς ἄλληλα} ⟨“as for instance logistic is concerned with the even and the odd, how they are related in quantity to themselves and to one another”⟩ (ed. \textsc{Schanz}, VI², p. 17), and proves nothing for a use of the rule of three.

In contrast to the failure of the Greek tradition with regard to the rule of three, we can follow among the \emph{Indians} an unbroken \Pg{94}chain of tradition, fixed in form and in manner of designation, from Āryabhatta in the 5th to Bhāskara in the 12th century. Among the extremely terse rules that \textsc{Rodet} has translated in his Leçons de calcul d'Âryabhata\Note{Journ. asiat., 7th series, vol. 13, 1879, p. 402.} there is found the following:

\Quot{XXVI. Dans la «règle de trois», le «résultat» (ou «fruit» \emph{phalam}) multiplié par la «demande» et divisé par le «type» donne le «résultat de la demande». ⟨26. In the ‘rule of three’, the ‘result’ (or ‘fruit’ \emph{phalam}), multiplied by the ‘demand’ and divided by the ‘type’, gives the ‘result of the demand’.⟩}
\textsc{Rodet} transcribes and translates the Sanskrit words by \emph{trairâçikam} = règle de trois ⟨“rule of three”⟩; \emph{phalam} = fruit, résultat, revenu ⟨“fruit, result, yield”⟩; \emph{icchâ} = demande, quantité pour laquelle on demande ⟨“demand, quantity for which one asks”⟩, \emph{pramâna} = type, quantité type ⟨“type, standard quantity”⟩;\Note{\textsc{Rodet}, L'algèbre d'Al-Khârizmi, Journ. as., 7th series, vol. 11, p. 47.} to these is added \emph{icchâpala} = résultat de la demande ⟨“result of the demand”⟩.\Note{This after \textsc{Colebrooke}, Algebra with Arithmetic and Mensuration, p. 33.}

Quite the same expressions we meet in Brahmagupta in the first half of the 7th century; the wording of the rule is, according to \textsc{Colebrooke}, loc. cit., p. 283:

\Quot{10. In the \emph{rule of three}, argument, fruit and requisition [addition of the translator “are names of the terms”]: the first and last terms must be similar. \emph{Requisition}, multiplied by the \emph{fruit}, and divided by the \emph{argument}, is the \emph{produce}.}
A commentator adds that the middle term is differently (dissimilar) denominated and that the rule refers to whole numbers; if fractions occur, they are all to be brought to the same denominator. As an example he gives: Someone gives away 108 cows in 3 days; how many cows does he bring away in a year and a month?

\DispC{Statement: Days 3. Cows 108. Days 390.\\[4pt] Answer: Cows 14 040.}
To this is attached, p. 284, the rule for the inverse ratio and for more than 3 given quantities:

\Quot{11. In the \emph{inverse rule of three terms}, the product of argument and fruit, being divided by the demand, is the answer.\par\noindent 11–12. In the case of [three or] more uneven terms, up to eleven, transition of the fruit takes place on both sides.}
\Pg{95}The commentator remarks that the case with 3 terms is to be excluded, because it is already treated in the main rule, and that the rule has in view the cases with 5, 7, 9, 11 terms; he also gives further examples.

From the middle of the 9th century there is preserved a mathematical work by Mahāvīra, which in the fifth chapter treats of the simple and compound, direct and inverse rule of three and contains applications to the calculation of interest, to trade and to measurements (mensuration).\Note{\textsc{D. E. Smith}, Bibl. Math., 3rd series, vol. 9, 1908/09, p. 108.}

The fullest treatment of the rule we find in Bhāskara and his commentators; here too I give the text after the translation of \textsc{Colebrooke} (loc. cit., p. 33):

\Quot{70. \emph{Rule of three terms.} The first and last terms, which are the \emph{argument} and \emph{requisition}, must be of like denomination; the \emph{fruit}, which is of a different species, stands between them: and that, being multiplied by the demand (i.e. \emph{requisition}) and divided by the first term, gives the \emph{fruit of the demand}. In the \emph{inverse} method, the operation is reversed.}
In the examples the given numbers are simply set side by side; the first two run, in German translation:\Note{\EdTag{This edition}Ruska gives these two examples in German; the English here is translated from his German and is not Colebrooke's wording.}

\Quot{71. If one obtains $2\tfrac{1}{2}$ \emph{palas} of saffron for $\tfrac{3}{7}$ \emph{nishca}: say at once, most excellent merchant, how much saffron one obtains for 9 \emph{nishcas}?\par\noindent Statement: $\tfrac{3}{7}\cdot\tfrac{5}{2}\cdot\tfrac{9}{1}$. Answer: 52 \emph{palas} and 2 \emph{carshas}.}
\Quot{72. If one obtains 104 \emph{nishcas} for 63 \emph{palas} of the best camphor, consider and tell me, my friend, what one gets for $12\tfrac{1}{4}$ \emph{palas}?\par\noindent Statement: $63\cdot104\cdot\tfrac{49}{4}$. Answer: 20 \emph{nishcas}, 3 \emph{drammas}, 8 \emph{pańas}, 3 \emph{cácinís}, 11 cowry shells and $\tfrac{1}{9}$ part.}
The rules on the inverse and compound rule of three run after \textsc{Colebrooke}:

\Quot{74. \emph{Rule of three inverse}: If the fruit diminish as the requisition increases, or augment as that decreases, they, who are skilled in accounts, consider the rule of three terms to be inverted.}
\Quot{\Pg{96}79. \emph{Rule of compound proportion.} In the method of five, seven, nine or more terms, transpose the fruit and divisors; and the product of multiplication of the larger set of terms, being divided by the product of the less set of terms, the quotient is the produce.}
There is no need to go into the examples, sometimes already rather intricate, of Bhāskara, who wrote three centuries after Muḥammad b. Mūsā. The rules themselves become somewhat more detailed, it is true, but remain, as always with the Indians, pure recipes for reckoning. The technical expressions need a closer explanation especially for this reason, \emph{that the Arabic ones were formed after them}.

The way of expression will change for German according as we take as a basis a calculation of interest or of goods. In a calculation of interest it says for example: “What does a capital of 3500 marks bear, if 100 marks bear 4 marks interest?” Here the number 100 is = \emph{prâmana}, \emph{le type}, \emph{the argument}, that is, the \emph{norm}, the \emph{basic capital}; the number 4 = \emph{phalam}, \emph{le résultat}, \emph{le revenu}, \emph{the fruit}, that is, its \emph{yield} — we say, exactly as of a tree or a field, that capital “bears” interest. The number 3500 is \emph{icchâ}, \emph{la demande}, \emph{the requisition}, for us the \emph{capital}; the number sought is therefore \emph{icchâpala}, \emph{le résultat de la demande}, for us the \emph{interest}, the \emph{yield of the capital}. In calculations of goods we shall be able to translate \emph{prâmana} by \emph{basic quantity} or basic measure, \emph{phalam} by \emph{basic price} or basic value, \emph{icchâ} by offer or \emph{total quantity}, \emph{icchâpala} by \emph{total price} or total value, since it will mostly be a matter of calculating, from the market price given for a smaller quantity, the amount for a larger quantity.

After these preparations we can turn to the chapter on dealings in Muḥammad b. Mūsā's Algebra. It is necessary to give the text and \textsc{Rosen}'s translation, in order to become clear about the mistakes contained in them. The theoretical part of the chapter runs as follows (\textsc{Rosen}, \GoA{48}{p. 48}):

\ArPar{باب المعاملات ۞ اعلم ان معاملات الناس كلها فمن البيع والشرى والصرف والاجارة وغير ذلك على وجهين باربعة اعداد يلفظ بها السائل وهى المسعر والسعر والثمن والمثمن\LR{\EndRtl \Note{Read \AR{والمثمن والثمن}. Of course one could also transpose \AR{السعر والمسعر} before it.}} فالعدد الذى هو المسعر مبائن \Pg{97}للعدد الذى هو المثمن\LR{\EndRtl \Note{Read \AR{الثمن}.}} والعدد الذى هو السعر مبائن للعدد الذى هو الثمن\LR{\EndRtl \Note{Read \AR{المثمن}.}} وهذه الاربعة الاعداد ثلثة منها ابدا ظاهرة معلومة وواحد منها مجهول وهو الذى فى قول القائل كم وعنه يسأل السائل ۞ والقياس فى ذلك ان تنظر الى الثلثة الاعداد الظاهرة فلا بد ان يكون منها اثنان كل واحد منهما مبائن لصاحبه فتضرب العددين الظاهرين المتبائنين كل واحد منهما فى صاحبه فما بلغ فاقسمه على العدد الاخر الظاهر الذى مبائنه مجهول فما خرج لك فهو العدد المجهول الذى يسأل عنه السائل فهو مبائن للعدد الذى قسمت عليه ۞}
After \textsc{Rosen}'s translation (\GoX{ro-en-68}{p. 68}): “\emph{On mercantile transactions.} You know that all mercantile transactions of people, such as buying and selling, exchange and hire, comprehend always two notions and four numbers, which are stated by the enquirer; namely, \emph{measure} and \emph{price}, and \emph{quantity} and \emph{sum}. The number which expresses the measure, is \emph{inversely proportionate} to the number which expresses the sum, and the number of the price inversely proportionate to that of the quantity. Three of these four numbers are always known, one is unknown, and this is implied when the person inquiring says ‘how much?’ and it is the object of the question. — The computation in such instances is this, that you try the three given numbers; two of them must necessarily be inversely proportionate the one to the other. Then you multiply these two proportionate numbers by each other, and you divide the product by the third given number, the proportionate of which is unknown. The quotient of this division is the unknown number, which the inquirer asked for; and it is inversely proportionate to the divisor.”

The words of the text that correspond to the first four words of the translation printed in italics are:

\ListItem{1. \AR{المسعر}, \emph{almusaʿʿar} = \emph{the measure}}
\ListItem{2. \AR{السعر}, \emph{alsiʿr} = \emph{the price}}
\ListItem{3. \AR{الثمن}, \emph{alṯáman} = \emph{the quantity}}
\ListItem{4. \AR{المثمن}, \emph{almuṯamman} = \emph{the sum}.}
Even one who knows no Arabic recognizes from the transcription that in Arabic there are pairs of words which are formed from the \Pg{98}same root, while \textsc{Rosen} uses four different, and moreover rather indefinite, expressions for the translation. That is already a mistake in method; but to this is added that the expressions 3. and 4. are wrongly placed in the Arabic text, if we accept the translation, or conversely that \textsc{Rosen}'s translation is wrong, if we let the text stand.

To arrive at an understanding of the expressions, we must start from \emph{siʿr} and \emph{ṯaman}. If we translate \emph{alsiʿr} by “the \emph{valuation}”, then \emph{almusaʿʿar} is “the \emph{valued thing}”, the goods valued;\Note{The \AR{مسعّر} \emph{musaʿʿir} is the “inspecteur des poids et mesures” ⟨“inspector of weights and measures”⟩, and \AR{تسعير)ة(} \emph{tasʿīr} or \emph{tasʿīrah} is the “règlement pour le prix des denrées” ⟨“regulation of the price of provisions”⟩ (\textsc{Dozy} s. v.).} in the same way the participle \emph{almuṯamman}, “\emph{what is worth it}”, is formed after \emph{alṯáman}, “the \emph{worth}”. We must therefore set \emph{alṯaman} = \emph{the sum}, \emph{almuṯamman} = \emph{the quantity}. The words \emph{musaʿʿar} and \emph{siʿr} render in a free way, adapted to the spirit of the Arabic language, the Indian \emph{prâmana} (argument) and \emph{phalam} (fruit), while in \emph{muṯamman} and \emph{ṯaman} we have the equivalents of \emph{icchâ} (demand) and \emph{icchâpala} (fruit of the demand). From the mathematical standpoint, a progress in terminology is to be seen in this, that the Arabic designation already \emph{grammatically} brings to expression the likeness in kind of the quantities, in \emph{musaʿʿar} and \emph{muṯamman} on the one side, \emph{siʿr} and \emph{ṯaman} on the other — we should put the words “goods” and “price” over the terms —; the Indian has to remark expressly that ‘\emph{argument} and \emph{requisition} must be of \emph{like denomination}; the fruit, which is of a different species, \emph{stands between them}’.

Of any allusion to the Greek theory of proportions there is not the least to be read in Muḥammad b. Mūsā, neither in the chapter on dealings nor elsewhere. With this \textsc{Rosen}'s bold attempt to translate the word \AR{مبائن} \emph{mubāʾin} by \emph{inversely proportionate} also falls to the ground. We must keep to the basic meaning “set apart, separated”, or to the meaning “standing opposite one another”, which easily follows from it, and so, as is the case with the Indian quotation just given, have in view in the translation only the purely external aspect of the arrangement of the four numbers in the scheme of calculation. The word is nothing more than a synonym of the participle \AR{مقابل} \emph{muḳābil} “set over against”, which reminds us of the \AR{مقابلة} \emph{muḳābalah}, oppositio. The expression \emph{two notions} too, at the beginning of the translation, \Pg{99}is misleading. Muḥammad b. Mūsā speaks not of two notions but of \AR{وجهين}, i.e. two “aspects”, and means by it — as clearly appears from one of the examples — that one can ask either for the “worth” or for “what is worth it”.

If, in rendering the Arabic, one lays more weight on photographic fidelity than on elegantly sailing round reefs and difficulties, the text would have to be translated somewhat as follows: —

\Quot{“Know that the dealings of men — they all (belong) to buying and selling and exchange and hire and other things of the kind, in two aspects, with four numbers which the asker pronounces, namely the \emph{valued thing} and the \emph{valuation} and \emph{what is worth it} and the \emph{worth}. The number that is the valued thing stands opposite the number that is the worth, and the number that is the valuation stands opposite the number that is what is worth it. And these four numbers, \emph{three} of them are always manifest, known, and \emph{one} of them is hidden, and that is the one which in the speech of the speaker\Note{Here too \AR{فى قول القائل} “in loquela loquentis” ⟨“in the speech of the speaker”⟩ is no \emph{regula sermonis}.} (is called) \emph{how much}, and for which the asker asks.\par\noindent And the rule in this (is) that you look at the three manifest numbers; then there is no way out but that two of them, each of the two (are) standing opposite its companion; so multiply the two manifest numbers standing opposite one another, each of the two by its companion, and what results, divide by the last manifest number, whose opposite (is) unknown; and what comes out for you, that is the unknown number for which the asker asks, and it stands opposite the number by which you have divided.”}
The confusion of \AR{ثمن} and \AR{مثمّن} is found only in the introductory part; it will therefore be enough to give the problems that now follow without repeating the Arabic text, in exact translation. They are the following:

\Quot{\emph{I. And examples of it under one aspect of it are:} When it is said ‘For you 10 at 6, how many for you at 4?’, then his word 10 is the valued number, and his word ‘at 6’ \Pg{100}is the valuation, and his word ‘how many for you’ is the unknown number that is worth it, and his word ‘at 4’ is the number that is the worth. Now the valued number, namely 10, stands opposite the number that is the worth, namely 4; so multiply the 10 by the 4, and both are the manifest ones standing opposite one another, then it gives 40; now divide it by the last manifest number, which is the valuation, namely 6, so it gives $6\tfrac{2}{3}$, and that is the unknown number that is hidden in the word “how many”, and that is what is worth it, and its opposite is the 6, which is the valuation.}
\Quot{\emph{II. And the second aspect} is the word of him who says ‘10 at 8, at how much of worth 4?’, and sometimes one says ‘four of them, how much their worth?’ Now the 10 are the valued number, and it stands opposite the number that is the unknown worth, which is in his word ‘how much’; and the 8 is the number that is the valuation, and this stands opposite the manifest one that is what is worth it, namely 4; so multiply the two manifest numbers standing opposite one another, one by the other, namely 4 by 8, so it gives 32, and divide it by the last manifest number, which is the valued one, namely 10, so it gives $3\tfrac{1}{5}$, and that is the number that is the worth, and it stands opposite the 10 by (over!) which you have divided. And so (are) all dealings of the people and their rule, so God, who is exalted, will.}
\Quot{\emph{III. And when an asker asks and says:} A day labourer whom I hired by the month for 10 dirhams works 6 days, how much is his share? — then you know that 6 days are $\tfrac{1}{5}$ of the month, and that what his share of the dirhams is (is reckoned) according to what he has worked of a month. And the rule for it is that his word ‘month’ (makes) 30 days, and that is the valued thing, and his word ‘10 dirhams’ is the valuation, and his word ‘6 days’ is what is worth it, and his word ‘how much is his share’ is the worth. So multiply the valuation, namely 10, by what is worth it, which stands opposite it, namely 6, that gives 60, and divide it by the 30, which are the (last) manifest number, and that is the valued thing; that gives 2 dirhams, and that is the worth. And this is what the people deal in with one another, of exchange and of measure and of weight.}
It is worth while to cast one more glance into the Latin translation of the chapter (\textsc{Libri}, loc. cit., \GoX{ge-la-286}{p. 286}). We find the critical sentences at the beginning rendered quite unobjectionably with the following words: Scias quod conventiones negationis hominum sunt secundum \emph{duos modos} cum quattuor numeris quibus interrogator loquitur. Qui sunt \emph{pretium et appretiatum secundum positionem}, et \emph{pretium et appretiatum secundum querentem}. Numerus vero qui est appretiatum secundum positionem \emph{opponitur} numero qui est pretium secundum querentem ⟨“Know that the agreements in the trading of men are in \emph{two ways}, with four numbers which the asker speaks. These are \emph{the price and the thing priced according to what is laid down}, and \emph{the price and the thing priced according to the asker}. The number that is the thing priced according to what is laid down \emph{is opposed to} the number that is the price according to the asker”⟩ ... Likewise later: ‘Horum \Pg{101}vero quattuor numerorum tres semper \emph{manifesti et noti}, et unus est \emph{ignotus} ...’ ⟨“Of these four numbers three are always \emph{manifest and known}, and one is \emph{unknown} ...”⟩ and ‘Impossible est enim quin duo eorum sint quorum unusquisque suo compari est \emph{oppositus}’ ... ⟨“For it is impossible but that two of them are such that each is \emph{opposed} to its fellow ...”⟩ etc.

We see the earlier observation confirmed, that this Latin translation is better than \textsc{Rosen}'s rendering; indeed we can even prove once more that it renders a better text than the one \textsc{Rosen} had at his disposal. Not only are those critically contested passages given here in quite the right order; the text of the first example too shows a variant that renders the sense of the problem more clearly. For here it says not ‘10 at 6, how many at 4’ but ‘decem \emph{cafficii} (\AR{قفيز} \emph{ḳafīz}, a well-known measure of capacity) sunt pro sex \emph{dragmis}: quot ergo perveniet tibi pro quattuor \emph{dragmis}?’ ⟨“ten \emph{cafficii} are for six \emph{drachmas}: how many then will come to you for four \emph{drachmas}?”⟩.

A comparison of the Indian rules and examples with Muḥammad b. Mūsā's presentation of the subject shows, beside all dependence — this is to be seen quite especially also in the lack of a proof for the procedure —, still enough of personal character. The Arab at once takes all four numbers into view and groups them in pairs, while the Indians name the rule after the three known numbers and lay special stress on the position of the middle one between two of like denomination; the Arab does not slavishly imitate the Indian terminology but improves it, by setting two derived words over against two basic words. But in his three examples, worked out at length and made intelligible to the most elementary understanding, he confines himself to the simple and direct rule of three, and thereby remains considerably behind the Indians.

Among the treatises of the Iḫwān aṣ-ṣafā the sixth is wholly devoted to the treatment of the arithmetical and geometrical ratios. A certain survey of its contents can be gained from the translation of \textsc{Dieterici} (loc. cit., pp. 154–168); only one must not use it as a source. The mathematical content is essentially Greek; the calculation of unknown quantities in trade is spoken of several times (ed. Bombay I, pp. 6, 11; \textsc{Dieterici} pp. 159, 167), but only \AR{ثمن} and \AR{مثمن} are distinguished; the most characteristic sentence runs (loc. cit., p. 11):

\ArPar{كل سائل اذا سال عن ثمن شىء ما فلا بد له ان يلفظ باربعة مقادير ثلثة منها معلومة وواحدة مجهولة وبين كل قدرين منها نسبتان مستوية ومعكوسة ۞}
\Pg{102}“Everyone who asks about the price of anything must necessarily pronounce four quantities, of which three are known and one is unknown; and between every two quantities there are two ratios, a direct one and an inverse one.”

Of the formal treatment of the problems, as Muḥammad b. Mūsā introduced it into Arabic mathematics after the Indian model, only few remnants are left in Behā eddīn. In his chapter \AR{فى استخراج المجهولات بالاربعة المتناسبة} “On the elimination of the unknowns by the four proportional (numbers)” he stands entirely on the ground of the theory of proportions. Only in the example, which is evidently modelled on the first problem in Muḥammad b. Mūsā, do we still meet the latter's terminology as well:

\ArPar{لو قيل خمسة ارطال بثلثة دراهم رطلان بكم فخمسة ارطال المسعر\LR{\EndRtl \Note{\textsc{Nesselmann} vocalizes \AR{المُسعَر} and \AR{المُثمَن}; the first is wrong, the second at the least unusual. He renders the terms by \emph{the valued thing}, \emph{the worth}, \emph{the thing bought}, \emph{the price}.}} والثلثة السعر والرطلان المثمن\LR{\EndRtl \NoteAgain{113}} والمسئول عنه الثمن ونسبة المسعر الى السعر كنسبة المثمن الى الثمن فالمجهول الرابع فاقسم مسطح الوسطين وهو ستة على الاول وهو خمسة ۞}
“If it were said: ‘five pounds at three dirhams, two pounds at how much?’, then 5 pounds is the valued thing, and 3 the valuation, and the 2 pounds what is worth it, and what is asked for is the worth, and the ratio (\emph{nisbah}) of the valued thing to the valuation is as the ratio of what is worth it to the worth; the unknown is the fourth (number); so divide the product (the area) of the two middle (numbers), namely 6, by the first, namely 5.”

It goes beyond the limits drawn for me to investigate more closely the treatise \Gr{Μέθοδος πολιτικῶν λογαριασμῶν} ⟨“Method of everyday calculations”⟩ of Nicolaus Rhabdas too as to its origin. \textsc{P. Tannery} calls it (loc. cit., p. 136) “un morceau unique en grec” ⟨“a unique piece in Greek”⟩, without entering into the question of its origin. The distinction of the three cases (pp. 196/7) is the Indian one, so the foundations of the work are either Indian or Arabic-Persian (see above, \GoX{rk-en-40}{p. 40}); how far the author offers an independent achievement in the examples cannot be decided at present.

\ChHead{H11}{\Pg{103}XI. From the Chapter on Measurement}{XI. From the Chapter on Measurement}{XI. Measurement}
The chapter on \emph{measurement} was translated into French by \textsc{Aristide Marre}, first in 1846 in the Nouvelles Annales de Mathématiques, vol. 5, pp. 557–570, after \textsc{Rosen}'s translation, then in 1865 in the Annali di Matematica pura ed applicata, vol. 7, p. 269, «littéralement sur le texte arabe lui-même» ⟨“literally from the Arabic text itself”⟩. I do not intend to compare these three translations with the original,\Note{The first sentence \AR{اعلم ان معنى واحد فى واحد انما هى مساحة ومعناه ذراع فى ذراع} runs literally: “Know that the sense of ‘one into one’ (is) only (one) measurement, and its sense is ‘one cubit into one cubit’”. \textsc{Marre} objects to \textsc{Rosen}'s translation \emph{one by one is mensuration}, but believes that one must read \AR{انما الى مساحة}, so as to be able to translate ‘un par un \emph{appartient} au Messâhat’ ⟨“one by one \emph{belongs} to the Messâhat”⟩. The change of the text is in any case mistaken, for one cannot say in Arabic \AR{معنى واحد الى مساحة}; but one can, where needed, also insert “concerns” as a copula.} but confine myself to remarks on terminology which the original itself suggests to me. But first a question of principle has to be settled.

\textsc{Cantor} has reported on the chapter on the measurements in I³, pp. 726 ff., and remarks that it comes “undoubtedly again from Greek sources”. \textsc{Hankel} too had already (loc. cit., p. 271) put forward the assertion that nothing Indian was to be found in the chapter but the value $\sqrt{10}$ for \Gr{π}. But nothing is proved by such assurances. What matters above all is after all the question: Did Muḥammad b. Mūsā use Greek or Indian sources in working out his Algebra? Must we think of written presentations of the subject, so that Muḥammad b. Mūsā was able to read either Sanskrit or Greek, or is one to think of the matter being conveyed in a living exchange of ideas between him and learned Indians or Greeks at the court of the caliph? May we simply leave out the nearest source, which according to tradition was after all \emph{Indian}, because the elementary things with which the geometry deals are of course also Greek?

The proof of the Greek origin of the chapter \textsc{Cantor} seeks to give with the help of a square figure for the Pythagorean theorem, which as the \emph{only} one has letters at the corners and points of intersection, and indeed “such as ... when transferred into Greek give a correct sequence of the letters chosen”. The correction \AR{ز} for \AR{ر} is right in any case; the absence of the \AR{و} shows that it is a matter of a transfer of the letters of the Greek \Pg{104}alphabet. But what does this prove for the other figures? These, since they everywhere bear marks of length in Indian numerals, \emph{must on the same principle just as undoubtedly count as Indian}. \emph{For this is, as a glance into} \textsc{Colebrooke}\emph{'s work shows, a specifically Indian method.} It is unintelligible how one could push aside as unimportant this fact, which holds for \emph{all}\Note{That on \GoA{62}{p. 62} the circle with the diameter bears no number is certainly an accident; 7 and 22 ought to stand there, as in the corresponding figures in Bhāskara (\textsc{Colebrooke} pp. 88, 89).} figures except the square named.

If Muḥammad b. Mūsā's numerical examples are almost throughout simpler than those of the Indian commentators, that corresponds to our observations on the chapter on the rule of three and agrees with the purpose of making things popular.\Note{\textsc{Marre} remarks quite rightly (Annali di Matem. 1865, p. 274, note ∗∗∗∗) of Muḥammad b. Mūsā: il n'oublie pas qu'il écrit \emph{pour le vulgaire} et non pour des mathématiciens ⟨“he does not forget that he is writing \emph{for the common people} and not for mathematicians”⟩.} Some numerical examples are identical with, or proportional to, Indian ones, although there was no reason against choosing any other numbers; thus the rectangle with the sides 6 and 8 (\textsc{Rosen} \GoX{ro-en-76}{p. 76} = \textsc{Colebrooke} p. 75), the rhombus with the diagonals 6, 8 and 30, 40 (\textsc{Rosen} \GoX{ro-en-77}{p. 77} = \textsc{Colebrooke} p. 74).

That one also finds in Muḥammad b. Mūsā things which seem to come from Heron and other Greek sources I do not of course deny; but the proof will be hard to give that these parts could be taken \emph{only} directly from a Greek source. That would be possible only if we were as exactly informed about Indian mathematics as we are about Greek. Observations that offered themselves to me in going through the text of the measurements confirm the conviction, gained from outward signs, that the chapter with its selection of problems of calculation stood under Indian influence to a greater degree than has been believed up to now. But I also stress those points that seem to offer echoes of Heron's ‘Measurements’.

What strikes one as Greek, not Indian, besides the title \emph{bāb almisāḥah}, is the introduction, in which the \emph{unit of measure} of area is spoken of. The purpose of the sentence: \AR{وكل سطح مربع متساوى الاضلاع فان احد اضلاعه فى واحد جذره وفى اثنين جذراه صغر ذلك السطح او كثر} \Pg{105}‘and every quadrilateral surface equal in sides (supply: and angles), behold, one of its \emph{sides} into one is its \emph{root}, and into two is two of its roots, no matter whether this surface is small or large’, has not become clear to me, unless it be that here the Indian expression was to be brought into connection with the Greek.

The word \AR{معينة} \emph{muʿajjanah} or \AR{معين} \emph{muʿajjan} for the \emph{rhombus} is specifically Arabic and is derived either from the form of the eye or from that of the letter \AR{‍ع‍}.\Note{The sentence \AR{اشتق اسمه من العين} (\textsc{van Vloten}, Mafātīḥ al-olūm, p. 206) can mean both. I hold the second translation to be the more apt; but since the ʿAin is after all originally an outline of the eye, nothing stands in the way of the other view either. According to \textsc{Wahrmund} the word is said to denote also ‘rue’ in the botanical sense, which is otherwise called \AR{حرمل} \emph{ḥarmal} (Peganum harmala L.); since I find a confirmation neither in \textsc{Löw} nor elsewhere, I regard the statement with great scepticism. \EdTag{This edition}The German word \emph{Raute} means both ‘rhombus’ and the plant ‘rue’.}

On the three values of \Gr{π} I have nothing to add to what has already been said by \textsc{Rosen} (Algebra, pp. \GoX{ro-en-198}{198}, \GoX{ro-en-199}{199}), \textsc{Marre} (loc. cit., p. 272, note ∗), \textsc{Hankel} (loc. cit., p. 216) and \textsc{Cantor} (I³, p. 728). On the other hand I should like to devote a few words to another passage, which must be of Indian descent. It runs (\GoA{52}{p. 52}):

\ArPar{وكل قطعة من مدورة مشبهة بقوس فلا بد ان يكون مثل نصف مدورة او اقل من نصف مدورة او اكثر من نصف مدورة والدليل على ذلك ان سهم القوس اذا كان مثل نصف الوتر فهى نصف مدورة سوا واذا كان اقل من نصف الوتر فهى اقل من نصف مدورة واذا كان السهم اكثر من نصف الوتر فهى اكثر من نصف مدورة ۞ واذا اردت ان تعرف من اى دائرة هى فاضرب نصف الوتر فى مثله واقسمه على السهم وزد ما خرج على السهم فما بلغ فهو قطر المدورة التى تلك القوس منها ۞ فان اردت ان تعرف تكسير القوس فاضرب نصف قطر المدورة فى نصف القوس واحفظ ما خرج ثم انقص سهم القوس من نصف قطر المدورة ان كانت القوس اقل من نصف مدورة وان كانت اكثر من نصف مدورة فانقص نصف قطر المدورة من سهم القوس ثم اضرب ما بقى فى نصف وتر القوس وانقصه مما حفظت ان كانت القوس اقل من نصف مدورة او زده عليه ان كانت القوس اكثر من نصف مدورة فما بلغ بعد الزيادة او النقصان فهو تكسير القوس ۞}
\Pg{106}“And every piece of a circle is similar to a \emph{bow} (\AR{قوس} \emph{ḳaus}), and it is necessarily either equal to half a circle or less than half a circle or more than half a circle; and the indication of this is that, when the \emph{arrow} (\AR{سهم} \emph{sahm}) of the bow is equal to half the \emph{chord} (\AR{وتر} \emph{watar}), then it (the piece) is likewise half the circle; and when it is less than half the chord, it is less than half the circle; and when the arrow is more than half the chord, it is more than half the circle. — And when you wish to know of which circle it is, multiply half the chord by itself and divide it by the arrow, and increase what comes out by the arrow; then what results is the \emph{diameter} of the circle of which this bow is. — And when you wish to know the \emph{area} (\AR{تكسير} \emph{taksīr}) of the bow, multiply half the diameter of the circle into half the bow and keep what comes out; then take away the arrow of the bow from half the diameter of the circle, when the bow is less than half a circle; and when it is more than half a circle, take away half the diameter of the circle from the arrow of the bow. Thereupon multiply what remains by half the chord of the bow, and take it away from what you have kept, when the bow is less than half a circle, or add it to it, when the bow is more than half a circle. What results after the adding or taking away (\AR{بعد الزيادة او النقصان} \emph{baʿda ’lzijādati awi ’lnuḳṣāni}, cf. \GoX{rk-en-15}{p. 15}), that is the \emph{area} of the bow.”

\emph{Greek} geometry knows nothing of bow, arrow and chord. The ‘bow’ is called \Gr{περιφέρεια} ⟨“circumference”⟩, the ‘chord’ \Gr{ἡ ἐν τῷ κύκλῳ εὐθεῖα} ⟨“the straight line in the circle”⟩ or \Gr{εὐθεῖα ἐλάττων τοῦ διαμέτρου} ⟨“a straight line less than the diameter”⟩, the ‘arrow’ \Gr{κάθετος τμήματος κύκλου} ⟨“the perpendicular of a segment of a circle”⟩. But we do meet the three concepts that belong together, in the closest connection with the first rule, both in Brāhmagupta (\textsc{Colebrooke} p. 309) and in Bhāskara (ibid., p. 89). The commentaries on Bhāskara explain (p. 89, n. 4): A portion of the circumference is a \emph{bow}. The right line between its extremities, like the string of a bow, is its \emph{chord}. The line between them is the \emph{arrow}, as resembling one set on a bow. For ‘bow’ \emph{dhanush}, \emph{chápa} and other synonyms are used, for ‘chord’ \emph{jívá}, \emph{jyá}, \emph{jyacá}, \emph{guńa}, \emph{maurví} and other synonyms of the bowstring, for ‘arrow’ \emph{śara}, \emph{ishu} etc. The formula given by Muḥammad \Pg{107}b. Mūsā for the diameter of the circle would in our way of writing, if $s$ denotes the chord, $p$ the arrow and $d$ the diameter, take the form

\DispC{(I)$\quad\dfrac{s^2}{4p}+p=d$}
\noindent It is found in Brāhmagupta\Note{\textsc{Colebrooke} pp. 309/10: “In a circle the \emph{chord} is the square-root of the diameter less the arrow taken into the arrow and multiplied by four. The square of the chord divided by four times the arrow, and added to the arrow, is the \emph{diameter}. Half the difference of the diameter and the root extracted from the difference of the squares of the diameter and the chord is \emph{the smaller arrow}.” In Bhāskara, p. 89, rule III in the second form is placed at the beginning.} and Bhāskara also solved for $s$ and $p$ in the forms

\DispC{(II)$\quad s=\sqrt{(d-p)\,4p}$\\[4pt] (III)$\quad p=\dfrac{d}{2}-\dfrac{1}{2}\sqrt{d^2-s^2}$ or $p=\dfrac{d}{2}-\dfrac{1}{2}\sqrt{(d+s)(d-s)}.$}
We find a proof neither with the Indians nor with Muḥammad b. Mūsā; it follows easily from the equation

\DispC{$\displaystyle \left(\dfrac{s}{2}\right)^2+p^2=pd$}
\noindent with the help of the square of the chord of the half angle.

The second rule (for the area of the segment of a circle) runs, transferred into our signs (with $b$ for the bow):

\DispC{$\displaystyle F=\dfrac{d}{2}\cdot\dfrac{b}{2}-\left(\dfrac{d}{2}-p\right)\dfrac{s}{2}$ or $\dfrac{d}{2}\cdot\dfrac{b}{2}+\left(p-\dfrac{d}{2}\right)\dfrac{s}{2}.$}
One could be tempted to infer a Greek source from the absence of these formulas in Brāhmagupta and Bhāskara and from the circumstantial distinction of the two cases. But I should not venture to assert that the Indians, who built up trigonometry, should not also have known how one finds a segment of a circle as the difference or sum of the sector and the triangle formed from the chord and two radii.

There is a curious contradiction between text and figure for the calculation of the parallelogram. The text says that the quadrilateral similar to the rhombus is calculated like the rhombus, that is, from the 2 diagonals; \Pg{108}the figure belonging to it\Note{Together with the sentence \AR{وهذه صورة المشبهة بالمعينة} it has got into a wrong place, though typographical reasons may have given occasion to this. In the English translation the arrangement is right.} is a parallelogram that is divided by two altitudes from the obtuse angles into a rectangle and 2 triangles. This division into three is found, for the more general case of a trapezium with parallel sides, also in Bhāskara (\textsc{Colebrooke} p. 75, figure 3); for the rest the classification of the quadrilaterals corresponds throughout to the Greek, not to the Indian way of distinction, as \textsc{Cantor} (I³, p. 727) already points out.

The so-called Heronian triangle with the sides 15, 14, 13 (text \GoA{59}{p. 59}, translation \GoX{ro-en-80}{pp. 80 ff.}) is mathematical common property. It will therefore never be possible to say with certainty whether Muḥammad b. Mūsā took it from an Indian or a Greek source. The detailed calculation of the height and of the area is neither Greek nor Indian but \emph{wholly the manner of the Arabic author}. Whoever wants to calculate the area of the triangle must first know its height (\AR{عمود} \emph{ʿamūd}) and the “place where its stone falls” (\AR{مسقط حجرها} \emph{masḳiṭu ḥaǵarihā}). This point, which \textsc{Rosen} describes as “the point from which the line representing the height does arise”, lies on the base (\AR{القاعدة} \emph{alḳāʿidah}) at a certain distance (\emph{ʿalā šaiʾin}, according to a ‘something’) from one of the two (other) sides (\AR{ضلعين} \emph{ḍilʿain}) of the triangle. If one takes 14 as base and 13 as adjacent side, the ‘something’ multiplied by itself becomes a square (\emph{māl}). If we take it away from $13\cdot13=169$, we know that the root of $169-x^2$ is the height. Now of the base $14-x$ has remained to us. This, multiplied by itself, gives $196+x^2-28x$; this we subtract from $15\cdot15$, so there remain 29 [dirhams] and $28x-x^2$, and the root of it is likewise the height. Since we thus know that the two roots are equal to one another, balance the two by leaving out the squares, because they are both subtractive; then there remain $29+28x=169$, and if one takes away 29 (on both sides), there remains $28x=140$, so $x=5$. \emph{This is the masḳiṭ alḥaǵar} (\textsc{Rosen}: the distance of the said point), \emph{which is adjacent to the side 13}, and the making whole (\AR{تمام} \emph{tamām}) of the base towards the other side is 9. To calculate the height one multiplies 5 by itself and subtracts it from the square of the adjacent side, namely 13; then the root of 144, that is 12, is the height. It is called \emph{ʿamūd} (column), because it always \Pg{109}stands perpendicular on the base; the product of half the base, 7, into the height 12 gives the area 84.

I have at first rendered the expression \emph{masḳiṭ alḥaǵar} quite literally by “place where the stone falls”. \textsc{Dieterici} translates aptly “place where the plumb line falls”; we should say “foot of the perpendicular”. But we see the expression also used for the sections of the base (the \emph{segments} of the Indian texts), that is, for the \emph{projections} of the sides on the base. This is of course the model for the “word \emph{casus}, peculiar in its appearance”, which is mentioned by \textsc{Cantor} II¹, p. 37, in two uses.

On the rest of the chapter there is nothing further to say than that the calculation of the truncated pyramid seems again to be “Greek” in so far as it is not treated, as far as I know, in the Indian texts published up to now, and that the problem occurring in Heron, to inscribe a square in the isosceles triangle 10, 10, 12, is worked out by Muḥammad b. Mūsā with an elementary breadth similar to that of the area of the Heronian triangle.

\ChHead{H12}{XII. Muḥammad b. Mūsā's Algebra as Part of His Whole Scientific Achievement}{XII. Mu\9036\045ammad b. M\81\153s\81\001's Algebra as Part of His Whole Scientific Achievement}{XII. The Algebra in his work}
Our critical expedition through the various parts of the Algebra has on the whole confirmed what Muḥammad b. Mūsā himself states in the introduction about the content and purpose of his work. In any case one has no right to disregard the intentions of the author expressed there, and to judge by our standards, to select by our taste, what can be rightly appraised only from the circumstances of the time. Nor will one be permitted to say in future that the book was meant only for specialists, when the author himself stresses the generally intelligible character of his work.

The investigations into terminology in the algebraic section of the work, and the comparison of the chapters on dealings and on measurement with Indian sources, have led in agreement to the result that the contribution which \emph{Indian} mathematics has made as the nearest source is after all \emph{considerably greater} than is commonly assumed. From \emph{Greek} models, whether directly or through the medium \Pg{110}of Syriac, the figures denoted by letters are to be derived, where I must leave undecided whether only the custom of denoting geometrical figures by letters, or also essential parts of the accompanying text, were taken from Greek models. There only remains the question whether \emph{the application of algebra to the solution of inheritance problems} is perhaps the special merit of Muḥammad b. Mūsā, or whether in this too he followed paths already cleared. We already know that he repeatedly appeals to Abū Ḥanīfah, and have therefore to submit those passages to an examination.

The first group is found in the examples towards the end of the chapter “On the setting free in illness”. Here evidently only legal principles of Abū Ḥanīfah are cited, as when it says on \GoA{113}{p. 113}: \AR{فقول ابى حنيفة ان العتق اولى} “the saying of Abū Ḥanīfah runs that the setting free lies nearer (is to be considered in the first place)”, or on \GoA{114}{p. 114}: \AR{فقياسه فى قول ابى حنيفة انه لا يضرب صاحب الجارية باكثر من الثلث فيكون الثلث بينهما نصفين} “And its solution (rests) on the saying of Abū Ḥanīfah that the (first) owner of the slave woman may not be charged with more than a third, and the third goes between the two in two halves”, and similarly on \GoA{115}{p. 115}. The suffix in \AR{قياسه} is of course to be referred to the preceding example and not to Abū Ḥanīfah.

The second group of quotations is contained in the chapter “On making whole”. Muḥammad b. Mūsā begins the solution of the first problem on \GoA{116}{p. 116} with the words: “Make the first of him to whom the slave woman was given equal to \emph{something}”. This prescription he repeats in the next problems, until at the end of such a calculation it says in a postscript (\GoA{117}{p. 117}, line 3 from below): \AR{وفى قول ابى حنيفة تجعل الشىء وصية وما صار اليه بالعقر ايضا وصية} “And in (according to) the saying of Abū Ḥanīfah you make the \emph{something} into an inheritance, and what comes out with the setting free\Note{\EdTag{This edition}The Arabic has \AR{العقر} \emph{alʿaḳr}, which Ruska renders on p. 27 by “compensation”.} likewise into an inheritance”. Immediately after it we read (\GoA{118}{p. 118}, line 1): \AR{فان قول ابى حنيفة الثلث بينهما نصفان وقياسه ان تجعل الوصية .... شيئا} “Abū Ḥanīfah says: the third (divide) between the two in two halves; and its solution is that you call the inheritance ... \emph{something}” etc. Lastly (\GoA{118}{p. 118}, line 6 from below) we find the sentence \AR{فان القياس فى قول ابى حنيفة ان تجعل الوصية شيئا فيبقى الخ}, which one can translate: “The solution lies in the saying of Abū Ḥanīfah that you call the inheritance \Pg{111}\emph{something}”, but will certainly translate more correctly: “The solution in the \emph{sense of the saying of Abū Ḥanīfah} rests on this, that you call the inheritance \emph{something}” etc. So this passage too cannot serve to support the conjecture that Muḥammad b. Mūsā had any predecessors worth naming for his methods of solution.

There remains undecided, since it is impossible to point to direct sources, the question of the author's personal share in the \emph{Arabic stamp given to algebra}. Although the tradition unanimously sees in him the first author of an Arabic algebra, the possibility has nevertheless been considered that he found the terminology already complete. In particular \textsc{Cantor} (I³, p. 722), on the ground of the assumption that Muḥammad b. Mūsā nowhere explained the expressions \emph{ǵabr} and \emph{muḳābalah}, has argued “that Alchwarizmî, though he may have been the first Arabic writer on his subject, in no case treated a subject \emph{new} to his countrymen, but that rather it \emph{must already have been known} through oral teaching what \emph{restoration} and what \emph{opposition} was”. But now that the investigation carried out above (pp. \GoX{rk-en-7}{7}–\GoX{rk-en-10}{10}) has shown that assumption to be erroneous, the assertion too can no longer be upheld that “the introduction of algebra must have taken place a sufficiently long time before Alchwarizmî to allow the possibility that those concepts, and the technical terms invented for them, could already have become current among the \emph{specialists} — for it was for such that Alchwarizmî wrote”. In any case not much is gained for the history of mathematics among the Arabs if one puts in the place of a man of flesh and blood an unknown person who is supposed to have created the terminology a few decades earlier.

That Muḥammad b. Mūsā was a scientific personality of strong individuality is proved by his \emph{astronomical} and \emph{geographical} works, really written for “specialists”, so far as a happy chance has preserved them for us. About his \emph{astronomical} tables we are now informed by the great work of \textsc{Suter} named on \GoX{rk-en-85}{p. 85}. Which of the various Indian Siddhāntas Muḥammad b. Mūsā used for his tables can no longer be decided with certainty; probably he, the born Persian, also consulted the Persian “Tables \Pg{112}of the Shah”, which were translated into Arabic already in the 2nd century of the Hiǵra.\Note{\textsc{Suter}, commentary, \GoX{zi-de-32}{p. 32}. Only Maslama al-Maǵrīṭī (d. 1007/8) replaced the era of Jezdegird, which Muḥammad b. Mūsā had laid at the foundation of his tables, by the Muhammadan era.} But beside these eastern sources the Almagest of Ptolemy is used as well, and with this the reports are confirmed which Ibn al-Ḳifṭī gives in his biography of Al-Fazārī, after Ibn al-Adamī, on the foundations of the tables of Al-Ḫwārazmī: “In his tables he based himself on the mean places of the \emph{Sindhind}, but departed from it in the equations (of the planets) and in the obliquity (of the ecliptic); he fixed his equations after the method of the \emph{Persians}, and the declination of the sun after the method of \emph{Ptolemy}.”\Note{\textsc{Suter}, commentary, \GoX{zi-de-33}{p. 33}.}

For a closer knowledge of a \emph{geographical} work of tables, not mentioned by the Arabic bibliographers but several times traceable in the literature, which the University Library of Strasbourg possesses, special merit has been earned by \textsc{C. A. Nallino}\Note{\textsc{C. A. Nallino}, Al Ḫuwârizmî e il suo rifacimento della Geografia di Tolomeo. Atti della R. Accad. dei Lincei, Anno CCXCI. Serie Quinta. Classe di Sc. Mor. Vol. II, Memorie, Rome 1896.} and recently by \textsc{H. v. Mžik}.\Note{\textsc{Hans v. Mžik}, Ptolemaeus und die Karten der arabischen Geographen (Mitt. d. k. k. geogr. Ges. in Wien, vol. 58, 1915, p. 152). The same, Afrika nach der arabischen Bearbeitung der \Gr{γεωγραφικὴ ὑφήγησις} des Claudius Ptolemaeus von Muḥammad ibn Mūsā al-Ḫwārizmī (Denkschr. d. Akad. d. Wiss. in Wien, Philos.-hist. Klasse, vol. 59, 1916, 4. Abh.).} The \AR{كتاب صورة الارض} \emph{kitāb ṣūrat alarḍ} ⟨“Book of the Image of the Earth”⟩ is the text accompanying a map of the earth, and most probably the great set of maps that Almaʾmūn had made by a society of scholars who presumably came together from all the provinces of the caliphate. It seems to have been the special task of the astronomer Alḫwārazmī to bring the content of the maps into the form of a book, in the same way as Ptolemy had done before for Greek maps in the \Gr{γεωγραφικὴ ὑφήγησις} ⟨“Guide to Geography”⟩. The work shows a freedom of treatment such as one would not have expected to find towards the master Ptolemy in that early time of Arabic science.\Note{I have given a report on these investigations in a paper “Neue Bausteine zur Geschichte der arabischen Geographie”, which was to be published in the Geogr. Zeitschrift, vol. 23, 1917, but had not yet appeared when the printing of this work was completed.}

\Pg{113}Thus the picture that we obtain of the scientific life work of Muḥammad b. Mūsā gains more and more in content. We see our author in the midst of a world of scholars striving upwards, seeking and receiving scientific stimulus from all sides, as a member of an academy that had its intellectual centre in the library at Baghdad, founded by Hārūn al Rašīd and generously furthered by Almaʾmūn. First of all an astronomer and astrologer, this scholar, who came of an old Persian family,\Note{An indication of this is the surname al-Maǵūsī, which al-Ṭabarī gives him. Cf. \textsc{Nallino}, loc. cit., p. 7. In the chapter “Vita ed opere d'al-Ḫuwârizmî” the scanty reports that we possess on our author are carefully collected.} will at first have relied on Persian and Indian tradition. Indian works on the auxiliary mathematical sciences, and personal intercourse with Indian astronomers, may have given him the stimulus to write the two works on the Indian art of reckoning and on the most important chapters of applied reckoning. Greek models, if present at all, come only in the second place for the Algebra; an original achievement seems to be present in the chapter on the inheritance problems.

This result, gained from the investigation of the Algebra and the other writings of Muḥammad b. Mūsā, is in complete agreement with the fact that the Greek sources were opened up to the Arabs only in the course of the 9th and 10th centuries, by an extensive activity of translation. It is independent of the esteem that one has for Indian mathematics in itself or in its relation to Greek science. If therefore \textsc{G. R. Kaye} in his latest work\Note{\textsc{G. R. Kaye}, Indian Mathematics, Calcutta and Simla 1915, p. 41. Mr \textsc{Wieleitner} received the work in July 1917 through Mr \textsc{Eneström} and kindly put it at my disposal. \textsc{Kaye}'s papers in the Journ. \& Proc. As. Soc. of Bengal, 1907 and 1911, have become accessible to me only after the completion of the proofs; I must reserve a more thorough appreciation of his results for a later opportunity.} professes the view of \textsc{Rodet}, according to which the oldest Arabic algebra shows \emph{no trace of Indian influence and is as good as completely Greek}, this renewal of older views may well be refuted by the present work. Even if it can be granted that in medieval \emph{Europe} there were no clear ideas about India and that the title “de \Pg{114}numero Indorum” proves nothing, one will surely not want to assert in earnest that the scholars in \emph{Baghdad}, who had intercourse with Indians and Greeks and used both kinds of sources, did not know what was Indian and what was Greek reckoning and notation of numbers. How violently \textsc{Kaye} at times deals with incontestable historical facts is shown by his presentation of the administrative measure of the caliph Alwalīd, discussed above on pp. \GoX{rk-en-39}{39} and \GoX{rk-en-40}{40}, in the Notes on Indian Mathematics (Journ. As. Soc. Bengal, vol. 3, 1907, p. 491). For him it is only an anecdote; since the Arabic notation of numbers with the help of the letters of the alphabet is exactly the same as the Greek and, according to \textsc{Bayley}, undoubtedly possesses a high age, the edict could not possibly refer to the Greek alphabetic writing of numbers; it must either relate to some special set of numerals, perhaps the \emph{apices} of the Neopythagoreans, or the whole story is an invention. That the story is in agreement with the documents has been made sufficiently clear above. One will therefore have to exercise just as much caution towards the excess of criticism and scepticism in \textsc{Kaye} as towards the often all too great credulity of older authors.

\ShHead{HS}{Supplement to \GoX{rk-en-91}{p. 91}}{Supplement to p. 91}{Supplement}
The number-mystical closing chapter of the treatise on algorism which \textsc{Cantor} published in the paper “Über einen Codex des Klosters Salem” in the Z. f. Math. u. Physik, vol. 10, 1865, contains on p. 12 the following passage:

\Quot{Octavus propter \emph{octo beati(tu)dines} non immerito \emph{sacratus} judicatur, et quia Christus octava die resurrexisse creditur, et omnis resurrectio octava die a fidelibus futura expectatur etc. ⟨“The eighth is not undeservedly held \emph{sacred}, on account of the \emph{eight beatitudes}, and because Christ is believed to have risen on the eighth day, and the whole resurrection is expected by the faithful to come on the eighth day, etc.”⟩}
With this the conjecture on the origin of the designation \emph{beatificus} octo finds an unobjectionable confirmation.

\ChHead{I1}{\Pg{115}Index I. Words and Subjects}{Index I. Words and Subjects}{Index I}
{\small\noindent Consonants with diacritical signs are placed in alphabetical order among those without. Arabic words are given with or without the article, as they occur in the text. Cross-references are meant to make finding easier when both cases occur or when quotations use different transcriptions.\par}\smallskip
\begin{IxCols}
\IxMain{abacists}{\Go{rk-en-81}{81}, \Go{rk-en-86}{86}}
\IxMain{ʿadad kāmil}{\Go{rk-en-91}{91}}
\IxMain{ʿadad maǵḏūr}{\Go{rk-en-69}{69}}
\IxMain{ʿadad mufrad}{\Go{rk-en-8}{8}, \Go{rk-en-62}{62}}
\IxMain{ʿadad murabbaʿ}{\Go{rk-en-69}{69}}
\IxMain{ʿadad tāmm}{\Go{rk-en-91}{91}}
\IxMain{adapter, adaptation}{\Go{rk-en-3}{3}, \Go{rk-en-46}{46}, \Go{rk-en-74}{74}}
\IxMain{addition}{\Go{rk-en-12}{12}, \Go{rk-en-16}{16}, \Go{rk-en-18}{18}, \Go{rk-en-20}{20}, \Go{rk-en-25}{25}, \Go{rk-en-63}{63}}
\IxMain{aḍlāʿ}{\emph{see} ḍilʿ}
\IxMain{aggregare, aggregatio}{\Go{rk-en-15}{15}, \Go{rk-en-16}{16}}
\IxMain{ʿaḳd, ʿuḳūd}{\Go{rk-en-71}{71}, \Go{rk-en-74}{74}, \Go{rk-en-79}{79}, \Go{rk-en-80}{80}, \Go{rk-en-81}{81}}
\IxMain{alʿaḳr}{\Go{rk-en-27}{27}}
\IxMain{albāḳī}{\Go{rk-en-20}{20}}
\IxMain{alcasal etc.}{\Go{rk-en-86}{86}}
\IxMain{alchamiza}{\Go{rk-en-83}{83}}
\IxMain{alḍarb}{\Go{rk-en-20}{20}, \Go{rk-en-25}{25}, \Go{rk-en-69}{69}}
\IxMain{aldimataser etc.}{\Go{rk-en-83}{83}}
\IxMain{Alexandria}{\Go{rk-en-31}{31}}
\IxMain{alfaṣl}{\Go{rk-en-82}{82}}
\IxMain{alǵabr, ǵabr}{\Go{rk-en-7}{7}, \Go{rk-en-10}{10}, \Go{rk-en-11}{11}, \Go{rk-en-12}{12}, \Go{rk-en-13}{13}, \Go{rk-en-14}{14}, \Go{rk-en-21}{21}, \Go{rk-en-53}{53}, \Go{rk-en-64}{64}}
\IxMain{alǵabr walmuḳābalah}{\Go{rk-en-5}{5}, \Go{rk-en-8}{8}, \Go{rk-en-10}{10}, \Go{rk-en-13}{13}, \Go{rk-en-14}{14}, \Go{rk-en-27}{27}, \Go{rk-en-32}{32}, \Go{rk-en-33}{33}, \Go{rk-en-47}{47}, \Go{rk-en-71}{71}, \Go{rk-en-72}{72}}
\IxMain{alǵamʿ}{\emph{see} ǵamʿ}
\IxMain{algebra}{\Go{rk-en-3}{3}–\Go{rk-en-7}{7}, \Go{rk-en-10}{10}, \Go{rk-en-13}{13}–\Go{rk-en-17}{17}, \Go{rk-en-23}{23}–\Go{rk-en-31}{31}, \Go{rk-en-35}{35}, \Go{rk-en-47}{47}, \Go{rk-en-49}{49}, \Go{rk-en-68}{68}, \Go{rk-en-69}{69}, \Go{rk-en-70}{70}, \Go{rk-en-72}{72}, \Go{rk-en-84}{84}, \Go{rk-en-111}{111}}
\IxMain{algebraists}{\Go{rk-en-13}{13}, \Go{rk-en-32}{32}}
\IxMain{algorithmists}{\Go{rk-en-4}{4}, \Go{rk-en-81}{81}}
\IxMain{Algoritmi de numero Indorum}{\Go{rk-en-4}{4}, \Go{rk-en-18}{18}, \Go{rk-en-19}{19}, \Go{rk-en-46}{46}, \Go{rk-en-55}{55}, \Go{rk-en-71}{71}}
\IxMain{alḥaḏf}{\Go{rk-en-82}{82}}
\IxMain{alhamsira etc.}{\Go{rk-en-83}{83}}
\IxMain{alhimech etc.}{\Go{rk-en-86}{86}}
\IxMain{alitmām}{\Go{rk-en-9}{9}, \Go{rk-en-82}{82}}
\IxMain{alḳā}{\Go{rk-en-20}{20}}
\IxMain{alḳismah}{\Go{rk-en-20}{20}}
\IxMain{Almagest}{\Go{rk-en-112}{112}}
\IxMain{almāl}{\emph{see} māl}
\IxMain{almuḳābalah}{\Go{rk-en-7}{7}, \Go{rk-en-10}{10}–\Go{rk-en-14}{14}, \Go{rk-en-64}{64}, \Go{rk-en-82}{82}, \Go{rk-en-98}{98}}
\IxMain{almusaʿʿar}{\Go{rk-en-97}{97}, \Go{rk-en-98}{98}}
\IxMain{almuṯamman}{\Go{rk-en-97}{97}–\Go{rk-en-99}{99}, \Go{rk-en-101}{101}}
\IxMain{\Gr{ἄλογος}}{\Go{rk-en-64}{64}}
\IxMain{alphabet}{\Go{rk-en-37}{37}, \Go{rk-en-41}{41}–\Go{rk-en-44}{44}}
\IxMain{alradd}{\Go{rk-en-11}{11}}
\IxMain{alsalam}{\Go{rk-en-27}{27}}
\IxMain{alsimāk alʿazal}{\Go{rk-en-86}{86}}
\IxMain{alsiʿr}{\Go{rk-en-97}{97}, \Go{rk-en-98}{98}}
\IxMain{altaḥlīl}{\Go{rk-en-21}{21}}
\IxMain{altakmilah}{\Go{rk-en-26}{26}}
\IxMain{alṯaman}{\Go{rk-en-97}{97}–\Go{rk-en-99}{99}, \Go{rk-en-101}{101}}
\IxMain{alṭarḥ}{\Go{rk-en-20}{20}}
\IxMain{altarkīb}{\Go{rk-en-21}{21}}
\IxMain{alwacat}{\Go{rk-en-85}{85}}
\IxMain{amwāl}{\emph{see} māl}
\IxMain{\Gr{ἀνάλυσις}}{\Go{rk-en-21}{21}}
\IxMain{andras}{\Go{rk-en-83}{83}, \Go{rk-en-84}{84}, \Go{rk-en-88}{88}, \Go{rk-en-89}{89}, \Go{rk-en-90}{90}, \Go{rk-en-92}{92}}
\IxMain{\Gr{ἀνδρός}}{\Go{rk-en-84}{84}}
\IxMain{any thing}{\Go{rk-en-56}{56}}
\IxMain{\Gr{ἀφελεῖν}}{\Go{rk-en-11}{11}}
\IxMain{Aphrodito find}{\Go{rk-en-37}{37}, \Go{rk-en-38}{38}, \Go{rk-en-50}{50}}
\IxHead{Arabic}
\IxSub{algebra}{\emph{see} algebra}
\IxSub{documents}{\Go{rk-en-37}{37} ff.}
\IxSub{fractional numbers}{\Go{rk-en-54}{54}, \Go{rk-en-55}{55}, \Go{rk-en-56}{56}}
\IxSub{language}{\Go{rk-en-8}{8}, \Go{rk-en-11}{11}}
\IxSub{letter numerals}{\Go{rk-en-40}{40}–\Go{rk-en-44}{44}, \Go{rk-en-114}{114}}
\IxSub{mile}{\Go{rk-en-85}{85}}
\IxSub{names of stars}{\Go{rk-en-86}{86}}
\IxSub{names of the hours}{\Go{rk-en-83}{83}}
\IxSub{names of the numerals}{\Go{rk-en-85}{85}, \Go{rk-en-87}{87}}
\IxSub{number words}{\Go{rk-en-40}{40}, \Go{rk-en-41}{41}, \Go{rk-en-75}{75}, \Go{rk-en-76}{76}, \Go{rk-en-85}{85}, \Go{rk-en-87}{87}, \Go{rk-en-90}{90}, \Go{rk-en-91}{91}}
\IxSub{ordinal numbers}{\Go{rk-en-83}{83}}
\IxSub{schools of law}{\Go{rk-en-49}{49}}
\IxSub{script}{\Go{rk-en-8}{8}, \Go{rk-en-37}{37}, \Go{rk-en-43}{43}, \Go{rk-en-105}{105}}
\IxMain{arabice}{\Go{rk-en-86}{86}}
\IxMain{Arabs}{\Go{rk-en-3}{3}, \Go{rk-en-9}{9}, \Go{rk-en-12}{12}, \Go{rk-en-13}{13}, \Go{rk-en-29}{29}, \Go{rk-en-30}{30}, \Go{rk-en-32}{32}, \Go{rk-en-36}{36}, \Go{rk-en-37}{37}, \Go{rk-en-38}{38}, \Go{rk-en-47}{47}, \Go{rk-en-48}{48}, \Go{rk-en-59}{59}, \Go{rk-en-67}{67}, \Go{rk-en-69}{69}, \Go{rk-en-85}{85}, \Go{rk-en-86}{86}, \Go{rk-en-87}{87}}
\IxMain{Aramaic fractional numbers}{\Go{rk-en-54}{54}}
\IxMain{arbas}{\Go{rk-en-83}{83}, \Go{rk-en-88}{88}, \Go{rk-en-89}{89}, \Go{rk-en-90}{90}, \Go{rk-en-92}{92}}
\IxMain{area of the bow}{\Go{rk-en-106}{106}}
\IxMain{arithmetic}{\Go{rk-en-29}{29}, \Go{rk-en-35}{35}, \Go{rk-en-49}{49}, \Go{rk-en-71}{71}, \Go{rk-en-72}{72}}
\IxMain{\Gr{ἀριθμητικά}}{\Go{rk-en-11}{11}}
\IxMain{\Gr{ἀριθμοὶ Περσικοί}}{\Go{rk-en-45}{45}}
\IxMain{\Gr{ἀριθμοστόν}}{\Go{rk-en-69}{69}}
\IxMain{arrabea}{\Go{rk-en-83}{83}}
\IxMain{arrow}{\Go{rk-en-106}{106}}
\IxMain{art of reckoning}{\Go{rk-en-16}{16}, \Go{rk-en-18}{18}, \Go{rk-en-19}{19}, \Go{rk-en-20}{20}, \Go{rk-en-22}{22}, \Go{rk-en-46}{46}, \Go{rk-en-47}{47}, \Go{rk-en-48}{48}, \Go{rk-en-73}{73}}
\IxMain{articulus}{\Go{rk-en-79}{79}, \Go{rk-en-80}{80}, \Go{rk-en-81}{81}}
\IxMain{aṣamm}{\Go{rk-en-64}{64}}
\IxMain{aslama}{\Go{rk-en-27}{27}}
\IxMain{Assyrians}{\Go{rk-en-46}{46}, \Go{rk-en-84}{84}, \Go{rk-en-86}{86}}
\IxMain{astrolabe}{\Go{rk-en-82}{82}, \Go{rk-en-83}{83}, \Go{rk-en-86}{86}}
\IxMain{astrology}{\Go{rk-en-28}{28}, \Go{rk-en-33}{33}}
\IxMain{astronomers, astronomy}{\Go{rk-en-6}{6}, \Go{rk-en-12}{12}, \Go{rk-en-22}{22}, \Go{rk-en-28}{28}, \Go{rk-en-33}{33}, \Go{rk-en-46}{46}, \Go{rk-en-47}{47}, \Go{rk-en-70}{70}, \Go{rk-en-85}{85}, \Go{rk-en-111}{111}}
\IxMain{astronomical tables}{\Go{rk-en-47}{47}, \Go{rk-en-85}{85}, \Go{rk-en-111}{111}, \Go{rk-en-112}{112}}
\IxMain{atheliza etc.}{\Go{rk-en-83}{83}}
\IxMain{\Gr{ἀθήλυντος}}{\Go{rk-en-84}{84}}
\IxMain{athenia}{\Go{rk-en-83}{83}}
\IxMain{augorisme, augrim}{\Go{rk-en-4}{4}}
\IxMain{Averroism}{\Go{rk-en-4}{4}}
\IxGap
\IxMain{bāb alḍarb}{\Go{rk-en-25}{25}}
\IxMain{bāb alǵamʿ walnuḳṣān}{\Go{rk-en-16}{16}, \Go{rk-en-25}{25}}
\IxMain{bāb almuʿāmalāt}{\Go{rk-en-26}{26}, \Go{rk-en-92}{92}}
\IxMain{bāb altakmilah}{\Go{rk-en-26}{26}, \Go{rk-en-48}{48}}
\IxMain{Babylonians}{\Go{rk-en-32}{32}, \Go{rk-en-46}{46}, \Go{rk-en-85}{85}}
\IxMain{Balance of Wisdom}{\Go{rk-en-45}{45}}
\IxMain{balancing}{\Go{rk-en-7}{7}, \Go{rk-en-9}{9}, \Go{rk-en-10}{10}, \Go{rk-en-11}{11}, \Go{rk-en-49}{49}}
\IxMain{base}{\Go{rk-en-108}{108}, \Go{rk-en-109}{109}}
\IxMain{basic words}{\Go{rk-en-75}{75}, \Go{rk-en-76}{76}}
\IxMain{beatifying eight}{\Go{rk-en-92}{92}, \Go{rk-en-114}{114}}
\IxMain{book of arithmetic}{\Go{rk-en-71}{71}}
\IxMain{Book of Number}{\Go{rk-en-45}{45}}
\IxMain{book of testaments}{\Go{rk-en-26}{26}, \Go{rk-en-27}{27}}
\IxMain{bow}{\Go{rk-en-106}{106}}
\IxMain{brackets, reckoning with}{\Go{rk-en-17}{17}}
\IxMain{Brahmans}{\Go{rk-en-31}{31}}
\IxMain{buram}{\Go{rk-en-82}{82}}
\IxMain{Byzantine numerals}{\Go{rk-en-45}{45}}
\IxGap
\IxMain{cafficii}{\Go{rk-en-101}{101}}
\IxMain{calcis etc.}{\Go{rk-en-83}{83}, \Go{rk-en-88}{88}, \Go{rk-en-89}{89}, \Go{rk-en-90}{90}, \Go{rk-en-92}{92}}
\IxMain{caliphs}{\Go{rk-en-29}{29}, \Go{rk-en-39}{39}, \Go{rk-en-103}{103}}
\IxMain{capital}{\Go{rk-en-50}{50}}
\IxMain{capitulum de pomis}{\Go{rk-en-60}{60}}
\IxMain{capitulum obviationis}{\Go{rk-en-61}{61}}
\IxMain{casus}{\Go{rk-en-109}{109}}
\IxMain{cattle problem}{\Go{rk-en-61}{61}}
\IxMain{celentis}{\Go{rk-en-83}{83}, \Go{rk-en-84}{84}, \Go{rk-en-88}{88}, \Go{rk-en-89}{89}, \Go{rk-en-90}{90}, \Go{rk-en-92}{92}}
\IxMain{census}{\Go{rk-en-59}{59}, \Go{rk-en-61}{61}, \Go{rk-en-65}{65}}
\IxMain{Chaldaeans}{\Go{rk-en-84}{84}–\Go{rk-en-87}{87}}
\IxMain{chapter of measurement}{\Go{rk-en-26}{26}, \Go{rk-en-35}{35}, \Go{rk-en-103}{103} ff.}
\IxMain{chapter on dealings}{\Go{rk-en-26}{26}, \Go{rk-en-92}{92} ff.}
\IxMain{chapters of the Algebra}{\Go{rk-en-24}{24} ff.}
\IxMain{chessboard problem}{\Go{rk-en-45}{45}}
\IxMain{\Gr{Χοράσμιοι}, \Gr{Χωρασμία}}{\Go{rk-en-4}{4}}
\IxMain{chord}{\Go{rk-en-106}{106}}
\IxMain{cifra}{\Go{rk-en-90}{90}, \Go{rk-en-91}{91}}
\IxMain{circular number}{\Go{rk-en-91}{91}}
\IxMain{circulus}{\Go{rk-en-46}{46}}
\IxMain{collating}{\Go{rk-en-11}{11}}
\IxMain{collecting — scattering}{\Go{rk-en-17}{17}}
\IxMain{collectio ac dispersio}{\Go{rk-en-18}{18}, \Go{rk-en-19}{19}}
\IxMain{collection of Archduke Rainer}{\Go{rk-en-37}{37}, \Go{rk-en-38}{38}}
\IxMain{colours}{\Go{rk-en-61}{61}}
\IxMain{commercial reckoning}{\Go{rk-en-5}{5}, \Go{rk-en-7}{7}, \Go{rk-en-10}{10}, \Go{rk-en-25}{25}, \Go{rk-en-27}{27}, \Go{rk-en-48}{48}, \Go{rk-en-49}{49}}
\IxMain{compensation}{\Go{rk-en-11}{11}}
\IxMain{compensation (damages)}{\Go{rk-en-27}{27}}
\IxMain{complete number}{\Go{rk-en-91}{91}}
\IxMain{completion and balancing}{\Go{rk-en-5}{5}, \Go{rk-en-7}{7}–\Go{rk-en-14}{14}, \Go{rk-en-49}{49}}
\IxMain{\emph{completion and reduction}}{\Go{rk-en-7}{7}}
\IxMain{\emph{complex number}}{\Go{rk-en-76}{76}, \Go{rk-en-80}{80}}
\IxMain{compositio}{\Go{rk-en-17}{17}}
\IxMain{Coptic numerals}{\Go{rk-en-40}{40}}
\IxMain{copyists}{\Go{rk-en-43}{43}, \Go{rk-en-80}{80}, \Go{rk-en-81}{81}}
\IxMain{cosa, Coss}{\Go{rk-en-5}{5}, \Go{rk-en-56}{56}}
\IxMain{cube, cubic number}{\Go{rk-en-68}{68}, \Go{rk-en-69}{69}, \Go{rk-en-91}{91}}
\IxGap
\IxMain{ḍamm, alḍamm}{\Go{rk-en-20}{20}}
\IxMain{ḍarūrijj}{\Go{rk-en-77}{77}}
\IxMain{daur}{\Go{rk-en-26}{26}, \Go{rk-en-27}{27}, \Go{rk-en-47}{47}}
\IxMain{dhānam}{\Go{rk-en-60}{60}}
\IxMain{diacritical points}{\Go{rk-en-37}{37}, \Go{rk-en-41}{41}, \Go{rk-en-42}{42}, \Go{rk-en-44}{44}}
\IxMain{diameter}{\Go{rk-en-106}{106}}
\IxMain{differentia}{\Go{rk-en-73}{73}, \Go{rk-en-74}{74}}
\IxMain{digitus}{\Go{rk-en-80}{80}}
\IxMain{ḍilʿ, aḍlāʿ}{\Go{rk-en-67}{67}, \Go{rk-en-69}{69}, \Go{rk-en-108}{108}}
\IxMain{diminution}{\Go{rk-en-15}{15}}
\IxMain{\Gr{διπλασιασμὸς τοῦ ζατρικίου}}{\Go{rk-en-45}{45}}
\IxMain{dirham}{\Go{rk-en-9}{9}, \Go{rk-en-52}{52}, \Go{rk-en-53}{53}, \Go{rk-en-58}{58}, \Go{rk-en-60}{60}, \Go{rk-en-65}{65}}
\IxMain{dispersio}{\Go{rk-en-15}{15}}
\IxMain{dissolutio}{\Go{rk-en-17}{17}}
\IxMain{division}{\Go{rk-en-12}{12}, \Go{rk-en-20}{20}, \Go{rk-en-25}{25}}
\IxMain{divisor}{\Go{rk-en-22}{22}}
\IxMain{Dīwānī numerals}{\Go{rk-en-41}{41}}
\IxMain{djebr, aldjebr}{\Go{rk-en-11}{11}, \Go{rk-en-12}{12}}
\IxMain{doubling}{\Go{rk-en-20}{20}}
\IxMain{\Gr{δραχμή}}{\Go{rk-en-60}{60}}
\IxMain{dragma}{\Go{rk-en-59}{59}, \Go{rk-en-61}{61}, \Go{rk-en-101}{101}}
\IxMain{dschebr (see also alǵabr)}{\Go{rk-en-10}{10}}
\IxMain{dual}{\Go{rk-en-11}{11}, \Go{rk-en-76}{76}}
\IxMain{duo modi}{\Go{rk-en-100}{100}}
\IxMain{\Gr{δύναμις}}{\Go{rk-en-35}{35}, \Go{rk-en-61}{61}, \Go{rk-en-68}{68}, \Go{rk-en-69}{69}}
\IxMain{\Gr{δυναμοδύναμις}}{\Go{rk-en-68}{68}}
\IxMain{\Gr{δυναμόκυβος}}{\Go{rk-en-68}{68}, \Go{rk-en-69}{69}}
\IxMain{\Gr{δυναμοστόν}}{\Go{rk-en-69}{69}}
\IxGap
\IxMain{Egypt, Egyptians}{\Go{rk-en-36}{36}, \Go{rk-en-37}{37}, \Go{rk-en-40}{40}, \Go{rk-en-54}{54}}
\IxMain{\Gr{εἶδος}, \Gr{εἴδη}}{\Go{rk-en-11}{11}, \Go{rk-en-60}{60}}
\IxMain{elchal}{\Go{rk-en-82}{82}}
\IxMain{elchelif}{\Go{rk-en-82}{82}}
\IxMain{elementary character of Muḥammad b. Mūsā's Algebra}{\Go{rk-en-29}{29}, \Go{rk-en-30}{30}, \Go{rk-en-70}{70}, \Go{rk-en-104}{104}, \Go{rk-en-109}{109}}
\IxMain{elewiul etc.}{\Go{rk-en-83}{83}}
\IxMain{elfazial}{\Go{rk-en-82}{82}}
\IxMain{elmechel}{\Go{rk-en-82}{82}}
\IxMain{eltermen}{\Go{rk-en-82}{82}}
\IxMain{equations}{\Go{rk-en-7}{7}–\Go{rk-en-13}{13}, \Go{rk-en-16}{16}, \Go{rk-en-22}{22}, \Go{rk-en-24}{24}, \Go{rk-en-28}{28}, \Go{rk-en-33}{33}, \Go{rk-en-49}{49}}
\IxMain{equations of the planets}{\Go{rk-en-112}{112}}
\IxMain{escebeha}{\Go{rk-en-83}{83}}
\IxMain{escendeliza etc.}{\Go{rk-en-83}{83}}
\IxMain{Essence of the Art of Reckoning}{\emph{see} Behā eddīn}
\IxMain{ʿeštīn}{\Go{rk-en-84}{84}}
\IxMain{ethehiaser etc.}{\Go{rk-en-83}{83}}
\IxMain{ethemina}{\Go{rk-en-83}{83}}
\IxMain{ethezzea}{\Go{rk-en-83}{83}}
\IxMain{Euclid, commentary on}{\Go{rk-en-17}{17}}
\IxMain{everyday reckoning}{\Go{rk-en-48}{48}, \Go{rk-en-93}{93}}
\IxMain{exception}{\Go{rk-en-13}{13}}
\IxMain{exchange}{\Go{rk-en-26}{26}}
\IxMain{expressible fractions}{\Go{rk-en-54}{54}–\Go{rk-en-56}{56}}
\IxMain{\Gr{εὐθεῖα}}{\Go{rk-en-106}{106}}
\IxGap
\IxMain{facsimile plate}{\Go{rk-en-90}{90}}
\IxMain{farāʾiḍ}{\Go{rk-en-6}{6}, \Go{rk-en-22}{22}}
\IxMain{Fihrist}{\Go{rk-en-15}{15}, \Go{rk-en-22}{22}, \Go{rk-en-29}{29}, \Go{rk-en-41}{41}, \Go{rk-en-42}{42}, \Go{rk-en-43}{43}, \Go{rk-en-47}{47}, \Go{rk-en-48}{48}}
\IxMain{fortune}{\Go{rk-en-8}{8}, \Go{rk-en-9}{9}, \Go{rk-en-50}{50}, \Go{rk-en-51}{51}, \Go{rk-en-58}{58}, \Go{rk-en-60}{60}, \Go{rk-en-61}{61}}
\IxMain{fractional powers}{\Go{rk-en-69}{69}}
\IxMain{fractions}{\Go{rk-en-54}{54} ff.}
\IxMain{Frankish empire}{\Go{rk-en-81}{81}}
\IxGap
\IxMain{ǵabara}{\Go{rk-en-13}{13}}
\IxMain{ǵabr}{\emph{see} alǵabr}
\IxMain{ǵamʿ, alǵamʿ}{\Go{rk-en-15}{15}, \Go{rk-en-16}{16}, \Go{rk-en-17}{17}, \Go{rk-en-19}{19}, \Go{rk-en-20}{20}, \Go{rk-en-21}{21}, \Go{rk-en-25}{25}, \Go{rk-en-50}{50}}
\IxMain{ǵamaʿa}{\Go{rk-en-16}{16}, \Go{rk-en-50}{50}}
\IxMain{ǵanāḥ alġurāb}{\Go{rk-en-86}{86}}
\IxMain{ganamalgurab}{\Go{rk-en-86}{86}}
\IxMain{geber}{\Go{rk-en-82}{82}}
\IxMain{ǵebr et mokabalah}{\Go{rk-en-29}{29}}
\IxMain{geographers}{\Go{rk-en-85}{85}, \Go{rk-en-111}{111}}
\IxMain{geographical tables}{\Go{rk-en-111}{111}, \Go{rk-en-112}{112}}
\IxMain{\Gr{γεωγραφικὴ ὑφήγησις}}{\Go{rk-en-112}{112}}
\IxMain{geometers}{\Go{rk-en-13}{13}, \Go{rk-en-69}{69}}
\IxMain{geometrical picture of the power}{\Go{rk-en-68}{68}}
\IxMain{geometrical proofs for the solution of the quadratic equations}{\Go{rk-en-24}{24}, \Go{rk-en-25}{25}, \Go{rk-en-61}{61}, \Go{rk-en-67}{67}, \Go{rk-en-69}{69}}
\IxMain{geometrical section of the Algebra}{\Go{rk-en-6}{6}, \Go{rk-en-9}{9}, \Go{rk-en-23}{23}, \Go{rk-en-24}{24}, \Go{rk-en-26}{26}, \Go{rk-en-27}{27}, \Go{rk-en-35}{35}, \Go{rk-en-103}{103}–\Go{rk-en-109}{109}}
\IxHead{German}
\IxSub{Algebra}{\Go{rk-en-5}{5}, \Go{rk-en-65}{65}}
\IxSub{numbers}{\Go{rk-en-47}{47}}
\IxMain{Ghassanid kingdom}{\Go{rk-en-37}{37}}
\IxMain{ǵiḏr, ǵuḏūr}{\Go{rk-en-8}{8}, \Go{rk-en-62}{62}–\Go{rk-en-69}{69}}
\IxMain{Ġobār numerals}{\Go{rk-en-43}{43}}
\IxMain{good, goods}{\Go{rk-en-50}{50}}
\IxHead{Greek}
\IxSub{algebra}{\Go{rk-en-7}{7}, \Go{rk-en-11}{11}, \Go{rk-en-28}{28}, \Go{rk-en-29}{29}, \Go{rk-en-33}{33}, \Go{rk-en-70}{70}}
\IxSub{anthology}{\Go{rk-en-61}{61}}
\IxSub{astrology and astronomy}{\Go{rk-en-28}{28}}
\IxSub{letter numerals}{\Go{rk-en-38}{38}, \Go{rk-en-39}{39}, \Go{rk-en-40}{40}, \Go{rk-en-45}{45}}
\IxSub{studies of the Syrians}{\Go{rk-en-46}{46}}
\IxSub{terminology}{\Go{rk-en-11}{11}, \Go{rk-en-60}{60}, \Go{rk-en-68}{68}, \Go{rk-en-69}{69}, \Go{rk-en-106}{106}}
\IxMain{Greeks}{\Go{rk-en-3}{3}, \Go{rk-en-10}{10}, \Go{rk-en-27}{27}, \Go{rk-en-28}{28}, \Go{rk-en-30}{30}, \Go{rk-en-35}{35}–\Go{rk-en-39}{39}, \Go{rk-en-41}{41}, \Go{rk-en-44}{44}, \Go{rk-en-60}{60}, \Go{rk-en-70}{70}, \Go{rk-en-103}{103}, \Go{rk-en-104}{104}, \Go{rk-en-113}{113}, \Go{rk-en-114}{114}}
\IxMain{\Gr{γυνή}}{\Go{rk-en-84}{84}}
\IxGap
\IxMain{ḥaṭṭ, elḥaṭṭ}{\Go{rk-en-12}{12}, \Go{rk-en-21}{21}}
\IxMain{hau}{\Go{rk-en-35}{35}}
\IxHead{Hebrew}
\IxSub{fractional numbers}{\Go{rk-en-55}{55}}
\IxSub{letter numerals}{\Go{rk-en-41}{41}, \Go{rk-en-43}{43}}
\IxSub{script}{\Go{rk-en-43}{43}}
\IxMain{height of the triangle}{\Go{rk-en-108}{108}}
\IxMain{Heronian triangle}{\Go{rk-en-108}{108}}
\IxMain{Hindu}{\emph{see} Indians}
\IxMain{ḥisāb aldaur}{\Go{rk-en-26}{26}, \Go{rk-en-47}{47}, \Go{rk-en-48}{48}}
\IxMain{ḥisāb alǵabr etc.}{\Go{rk-en-5}{5}, \Go{rk-en-8}{8}}
\IxMain{ḥisāb alhind, alhisāb alhindī}{\Go{rk-en-19}{19}, \Go{rk-en-47}{47}}
\IxMain{hototalzagad etc.}{\Go{rk-en-82}{82}, \Go{rk-en-83}{83}}
\IxMain{hour circle}{\Go{rk-en-83}{83}}
\IxMain{hour lines}{\Go{rk-en-83}{83}}
\IxMain{ḫums}{\Go{rk-en-44}{44}}
\IxMain{ḫuṭūṭ alsāʿāt}{\Go{rk-en-83}{83}}
\IxGap
\IxMain{icchā}{\Go{rk-en-94}{94}, \Go{rk-en-96}{96}, \Go{rk-en-98}{98}}
\IxMain{icchāpala}{\Go{rk-en-94}{94}, \Go{rk-en-96}{96}, \Go{rk-en-98}{98}}
\IxMain{igin etc.}{\Go{rk-en-83}{83}, \Go{rk-en-84}{84}, \Go{rk-en-88}{88}, \Go{rk-en-89}{89}, \Go{rk-en-92}{92}}
\IxMain{ikmāl}{\Go{rk-en-9}{9}, \Go{rk-en-11}{11}, \Go{rk-en-13}{13}, \Go{rk-en-53}{53}}
\IxMain{ʿilm alfarāʾiḍ}{\Go{rk-en-6}{6}, \Go{rk-en-22}{22}, \Go{rk-en-48}{48}}
\IxMain{indeterminate analysis}{\Go{rk-en-31}{31}}
\IxHead{Indian}
\IxSub{astronomy}{\Go{rk-en-28}{28}, \Go{rk-en-111}{111}, \Go{rk-en-112}{112}}
\IxSub{mathematics, especially algebra and art of reckoning}{\Go{rk-en-6}{6}, \Go{rk-en-18}{18}, \Go{rk-en-19}{19}, \Go{rk-en-27}{27}–\Go{rk-en-35}{35}, \Go{rk-en-70}{70}, \Go{rk-en-74}{74}, \Go{rk-en-93}{93}, \Go{rk-en-109}{109}, \Go{rk-en-113}{113}}
\IxSub{numerals}{\Go{rk-en-18}{18}, \Go{rk-en-19}{19}, \Go{rk-en-30}{30}, \Go{rk-en-37}{37}, \Go{rk-en-41}{41}, \Go{rk-en-42}{42}, \Go{rk-en-43}{43}, \Go{rk-en-45}{45}, \Go{rk-en-47}{47}, \Go{rk-en-75}{75}, \Go{rk-en-78}{78}, \Go{rk-en-89}{89}, \Go{rk-en-91}{91}, \Go{rk-en-104}{104}}
\IxMain{Indians}{\Go{rk-en-3}{3}, \Go{rk-en-10}{10}, \Go{rk-en-27}{27}–\Go{rk-en-30}{30}, \Go{rk-en-34}{34}, \Go{rk-en-43}{43}, \Go{rk-en-46}{46}, \Go{rk-en-47}{47}, \Go{rk-en-60}{60}, \Go{rk-en-68}{68}, \Go{rk-en-69}{69}, \Go{rk-en-70}{70}, \Go{rk-en-73}{73}, \Go{rk-en-93}{93}, \Go{rk-en-103}{103}}
\IxMain{inheritance, law and science of}{\Go{rk-en-6}{6}, \Go{rk-en-7}{7}, \Go{rk-en-49}{49}, \Go{rk-en-52}{52}}
\IxMain{inheritance problems}{\Go{rk-en-5}{5}, \Go{rk-en-6}{6}, \Go{rk-en-7}{7}, \Go{rk-en-23}{23}, \Go{rk-en-26}{26}, \Go{rk-en-27}{27}, \Go{rk-en-47}{47}–\Go{rk-en-51}{51}, \Go{rk-en-57}{57}, \Go{rk-en-58}{58}, \Go{rk-en-61}{61}, \Go{rk-en-110}{110}}
\IxMain{\emph{inversely proportionate}}{\Go{rk-en-97}{97}, \Go{rk-en-98}{98}}
\IxMain{inversion, method of}{\Go{rk-en-21}{21}, \Go{rk-en-22}{22}}
\IxMain{irandu}{\Go{rk-en-84}{84}}
\IxMain{Islam}{\Go{rk-en-36}{36}–\Go{rk-en-38}{38}, \Go{rk-en-47}{47}}
\IxMain{istiḫrāǵāt alǵabr}{\Go{rk-en-13}{13}}
\IxMain{istiṯnā}{\Go{rk-en-13}{13}}
\IxMain{itmām}{\Go{rk-en-9}{9}, \Go{rk-en-82}{82}}
\IxMain{izālah}{\Go{rk-en-20}{20}}
\IxGap
\IxMain{Jews}{\Go{rk-en-3}{3}, \Go{rk-en-45}{45}}
\IxMain{joint number}{\Go{rk-en-81}{81}}
\IxMain{Jupiter, temple of}{\Go{rk-en-60}{60}}
\IxMain{juristic arithmetic}{\Go{rk-en-7}{7}}
\IxMain{jurists}{\Go{rk-en-49}{49}}
\IxMain{jurists, jurisprudence}{\Go{rk-en-22}{22}, \Go{rk-en-47}{47}, \Go{rk-en-49}{49}}
\IxGap
\IxMain{ḳābala}{\Go{rk-en-11}{11}}
\IxMain{ḳābil bihi}{\Go{rk-en-9}{9}}
\IxMain{ḳafīz}{\Go{rk-en-101}{101}}
\IxMain{\Gr{καλότης}}{\Go{rk-en-84}{84}}
\IxMain{ḳasama}{\Go{rk-en-17}{17}}
\IxMain{\Gr{κάθετος τμήματος κύκλου}}{\Go{rk-en-106}{106}}
\IxMain{ḳaus}{\Go{rk-en-106}{106}}
\IxMain{ḳijāsu ḳaulihi}{\Go{rk-en-23}{23}}
\IxMain{kinds of numbers}{\Go{rk-en-24}{24}}
\IxHead{kitāb}
\IxSub{alfihrist}{\emph{see} Fihrist}
\IxSub{alǵabr walmuḳābalah}{\Go{rk-en-5}{5}, \Go{rk-en-27}{27}, \Go{rk-en-47}{47}, \Go{rk-en-48}{48}}
\IxSub{alǵamʿ waltafrīḳ}{\Go{rk-en-14}{14}, \Go{rk-en-15}{15}, \Go{rk-en-16}{16}, \Go{rk-en-18}{18}, \Go{rk-en-19}{19}, \Go{rk-en-22}{22}, \Go{rk-en-47}{47}}
\IxSub{alḫaṭāʾain}{\Go{rk-en-22}{22}}
\IxSub{alḥisāb alhindī}{\Go{rk-en-19}{19}}
\IxSub{altakmilah}{\Go{rk-en-48}{48}}
\IxSub{altalḫīṣ fī ʿilm alfarāʾiḍ}{\Go{rk-en-48}{48}}
\IxSub{alwaṣājā}{\Go{rk-en-47}{47}, \Go{rk-en-48}{48}}
\IxSub{alzijādah walnuḳṣān}{\Go{rk-en-15}{15}}
\IxSub{ḥisāb aldaur}{\Go{rk-en-47}{47}, \Go{rk-en-48}{48}}
\IxSub{nawādir alǵabr}{\Go{rk-en-47}{47}}
\IxSub{ṣūrat alarḍ}{\Go{rk-en-112}{112}}
\IxMain{knots}{\Go{rk-en-80}{80}}
\IxMain{Koran}{\Go{rk-en-49}{49}, \Go{rk-en-50}{50}, \Go{rk-en-52}{52}, \Go{rk-en-56}{56}}
\IxMain{Kufic script}{\Go{rk-en-37}{37}}
\IxMain{\Gr{κυβόκυβος}}{\Go{rk-en-68}{68}, \Go{rk-en-69}{69}}
\IxMain{\Gr{κύβος}}{\Go{rk-en-68}{68}}
\IxMain{\Gr{κυβοστόν}}{\Go{rk-en-69}{69}}
\IxGap
\IxHead{Latin}
\IxSub{memorial verses}{\Go{rk-en-91}{91}, \Go{rk-en-92}{92}}
\IxSub{translations}{\Go{rk-en-65}{65}, \Go{rk-en-80}{80}, \Go{rk-en-81}{81}}
\IxMain{lengths, marks of}{\Go{rk-en-104}{104}}
\IxMain{letters as numerals}{\Go{rk-en-37}{37}–\Go{rk-en-41}{41}, \Go{rk-en-43}{43}–\Go{rk-en-45}{45}}
\IxMain{letters, names of the}{\Go{rk-en-91}{91}}
\IxMain{letters, sequence of the}{\Go{rk-en-35}{35}, \Go{rk-en-70}{70}, \Go{rk-en-103}{103}, \Go{rk-en-110}{110}}
\IxMain{liber abbaci}{\Go{rk-en-47}{47}}
\IxMain{liber augmenti et diminutionis}{\Go{rk-en-14}{14}, \Go{rk-en-15}{15}, \Go{rk-en-22}{22}, \Go{rk-en-30}{30}, \Go{rk-en-59}{59}}
\IxMain{limb, limb number}{\Go{rk-en-74}{74}, \Go{rk-en-76}{76}, \Go{rk-en-79}{79}, \Go{rk-en-80}{80}}
\IxMain{\Gr{λογιστική}}{\Go{rk-en-45}{45}, \Go{rk-en-93}{93}}
\IxMain{lowering}{\Go{rk-en-12}{12}}
\IxGap
\IxMain{mafhūmah}{\Go{rk-en-55}{55}}
\IxMain{maǵmūʿ}{\Go{rk-en-17}{17}}
\IxMain{making whole}{\Go{rk-en-9}{9}, \Go{rk-en-11}{11}, \Go{rk-en-26}{26}, \Go{rk-en-108}{108}, \Go{rk-en-110}{110}}
\IxMain{māl, amwāl}{\Go{rk-en-8}{8}, \Go{rk-en-9}{9}, \Go{rk-en-47}{47}, \Go{rk-en-50}{50}, \Go{rk-en-54}{54}, \Go{rk-en-56}{56}, \Go{rk-en-58}{58}, \Go{rk-en-60}{60}–\Go{rk-en-67}{67}, \Go{rk-en-69}{69}, \Go{rk-en-82}{82}, \Go{rk-en-108}{108}}
\IxMain{\Gr{μάντις}}{\Go{rk-en-45}{45}, \Go{rk-en-93}{93}}
\IxMain{map of the earth}{\Go{rk-en-112}{112}}
\IxMain{marātib}{\Go{rk-en-55}{55}, \Go{rk-en-76}{76}}
\IxMain{marriage in illness}{\Go{rk-en-26}{26}}
\IxMain{masḳiṭ alḥaǵar}{\Go{rk-en-108}{108}, \Go{rk-en-109}{109}}
\IxMain{mathematical method}{\Go{rk-en-34}{34}, \Go{rk-en-48}{48}}
\IxMain{mathesis forensis}{\Go{rk-en-7}{7}}
\IxMain{mauḍūʿah}{\Go{rk-en-55}{55}, \Go{rk-en-77}{77}}
\IxMain{Mecca and Medina}{\Go{rk-en-37}{37}}
\IxMain{men of number}{\Go{rk-en-79}{79}}
\IxMain{\Gr{μέρη}}{\Go{rk-en-69}{69}}
\IxMain{method with the assumed number}{\Go{rk-en-15}{15}}
\IxHead{\Gr{μέθοδος}}
\IxSub{\Gr{ἀναλυτική}}{\Go{rk-en-17}{17}}
\IxSub{\Gr{πολιτικῶν λογαριασμῶν}}{\Go{rk-en-102}{102}}
\IxSub{\Gr{συνθετική}}{\Go{rk-en-17}{17}}
\IxSub{\Gr{τῶν τριῶν}}{\Go{rk-en-93}{93}}
\IxMain{miḳdār}{\Go{rk-en-14}{14}}
\IxMain{Miletus}{\Go{rk-en-41}{41}}
\IxMain{million}{\Go{rk-en-44}{44}}
\IxMain{model examples}{\Go{rk-en-49}{49}, \Go{rk-en-52}{52}}
\IxMain{money, sum of money}{\Go{rk-en-50}{50}, \Go{rk-en-56}{56}}
\IxMain{money tax}{\Go{rk-en-39}{39}}
\IxMain{moon, stations of the}{\Go{rk-en-86}{86}}
\IxMain{mubhamah}{\Go{rk-en-55}{55}}
\IxMain{muḍāfah}{\Go{rk-en-55}{55}}
\IxMain{Muhammadans}{\Go{rk-en-6}{6}, \Go{rk-en-27}{27}, \Go{rk-en-36}{36}, \Go{rk-en-52}{52}}
\IxMain{muḳābalah}{\emph{see} almuḳābalah}
\IxMain{mūla}{\Go{rk-en-68}{68}}
\IxMain{multiplication}{\Go{rk-en-12}{12}, \Go{rk-en-13}{13}, \Go{rk-en-20}{20}, \Go{rk-en-25}{25}, \Go{rk-en-69}{69}}
\IxMain{muṇru}{\Go{rk-en-84}{84}}
\IxMain{murakkabah}{\Go{rk-en-76}{76}}
\IxMain{muštaḳḳah}{\Go{rk-en-55}{55}, \Go{rk-en-76}{76}}
\IxHead{mute}
\IxSub{fractions}{\Go{rk-en-54}{54}, \Go{rk-en-55}{55}, \Go{rk-en-56}{56}}
\IxSub{number}{\Go{rk-en-55}{55}}
\IxGap
\IxMain{naḳaṣa}{\Go{rk-en-20}{20}}
\IxMain{names of the units}{\Go{rk-en-84}{84}}
\IxMain{naṣīb}{\Go{rk-en-52}{52}}
\IxMain{negative term}{\Go{rk-en-10}{10}, \Go{rk-en-13}{13}}
\IxMain{Neopythagoreans}{\Go{rk-en-35}{35}, \Go{rk-en-45}{45}, \Go{rk-en-72}{72}, \Go{rk-en-77}{77}, \Go{rk-en-78}{78}, \Go{rk-en-79}{79}, \Go{rk-en-84}{84}, \Go{rk-en-85}{85}, \Go{rk-en-114}{114}}
\IxMain{Neskhī}{\Go{rk-en-37}{37}}
\IxMain{nine signs}{\Go{rk-en-41}{41}–\Go{rk-en-46}{46}}
\IxMain{nisbah}{\Go{rk-en-102}{102}}
\IxMain{Nisbe}{\Go{rk-en-4}{4}}
\IxMain{nodi}{\Go{rk-en-80}{80}}
\IxMain{normal forms}{\Go{rk-en-8}{8}, \Go{rk-en-12}{12}}
\IxMain{notaries}{\Go{rk-en-49}{49}, \Go{rk-en-52}{52}}
\IxMain{notations for numbers}{\Go{rk-en-36}{36}, \Go{rk-en-114}{114}}
\IxMain{nuḳṣān}{\Go{rk-en-15}{15}, \Go{rk-en-17}{17}, \Go{rk-en-20}{20}, \Go{rk-en-25}{25}}
\IxMain{number}{\Go{rk-en-13}{13}, \Go{rk-en-14}{14}, \Go{rk-en-69}{69}, \Go{rk-en-71}{71}}
\IxMain{number system}{\Go{rk-en-24}{24}, \Go{rk-en-35}{35}, \Go{rk-en-70}{70}–\Go{rk-en-73}{73}}
\IxMain{number words}{\Go{rk-en-75}{75}}
\IxMain{numerals in the West}{\Go{rk-en-30}{30}, \Go{rk-en-47}{47}, \Go{rk-en-75}{75}}
\IxMain{numeratio divinationis}{\Go{rk-en-15}{15}}
\IxMain{numerical quantity}{\Go{rk-en-64}{64}}
\IxHead{numerus}
\IxSub{absolutus}{\Go{rk-en-8}{8}}
\IxSub{beatificus}{\Go{rk-en-92}{92}, \Go{rk-en-114}{114}}
\IxSub{oppositus}{\Go{rk-en-100}{100}, \Go{rk-en-101}{101}}
\IxSub{radicatus}{\Go{rk-en-69}{69}}
\IxSub{simplex}{\Go{rk-en-8}{8}}
\IxGap
\IxMain{odd number}{\Go{rk-en-91}{91}}
\IxMain{operations, algebraic}{\Go{rk-en-6}{6}, \Go{rk-en-8}{8}, \Go{rk-en-10}{10}, \Go{rk-en-11}{11}, \Go{rk-en-12}{12}, \Go{rk-en-14}{14}, \Go{rk-en-18}{18}, \Go{rk-en-32}{32}, \Go{rk-en-53}{53}}
\IxMain{opposition}{\Go{rk-en-7}{7}, \Go{rk-en-11}{11}, \Go{rk-en-35}{35}, \Go{rk-en-98}{98}, \Go{rk-en-111}{111}}
\IxMain{orders of the numbers}{\Go{rk-en-55}{55}, \Go{rk-en-76}{76}, \Go{rk-en-77}{77}, \Go{rk-en-78}{78}}
\IxMain{\Gr{ὁρμή}}{\Go{rk-en-84}{84}}
\IxMain{ormis etc.}{\Go{rk-en-83}{83}, \Go{rk-en-84}{84}, \Go{rk-en-88}{88}, \Go{rk-en-89}{89}, \Go{rk-en-90}{90}, \Go{rk-en-92}{92}}
\IxGap
\IxMain{\Gr{π}, values of}{\Go{rk-en-103}{103}, \Go{rk-en-105}{105}}
\IxMain{Pahlavi}{\Go{rk-en-33}{33}}
\IxMain{palimpsest}{\Go{rk-en-40}{40}}
\IxMain{papyri}{\Go{rk-en-37}{37}, \Go{rk-en-38}{38}, \Go{rk-en-40}{40}, \Go{rk-en-46}{46}}
\IxMain{parallelogram}{\Go{rk-en-107}{107}}
\IxMain{payment in advance}{\Go{rk-en-27}{27}}
\IxMain{perfect number}{\Go{rk-en-91}{91}, \Go{rk-en-92}{92}}
\IxMain{\Gr{περιφέρεια}}{\Go{rk-en-106}{106}}
\IxHead{Persian}
\IxSub{language}{\Go{rk-en-4}{4}}
\IxSub{number words}{\Go{rk-en-43}{43}}
\IxSub{script}{\Go{rk-en-43}{43}}
\IxMain{Persians}{\Go{rk-en-3}{3}, \Go{rk-en-32}{32}, \Go{rk-en-33}{33}, \Go{rk-en-36}{36}, \Go{rk-en-111}{111}, \Go{rk-en-112}{112}}
\IxMain{Petra}{\Go{rk-en-37}{37}}
\IxMain{phalam}{\Go{rk-en-94}{94}, \Go{rk-en-96}{96}, \Go{rk-en-98}{98}}
\IxMain{place where the plumb line falls, etc.}{\Go{rk-en-108}{108}, \Go{rk-en-109}{109}}
\IxMain{\Gr{πλευρά}}{\Go{rk-en-67}{67}, \Go{rk-en-68}{68}}
\IxMain{political arithmetic}{\Go{rk-en-93}{93}}
\IxMain{possession}{\Go{rk-en-50}{50}, \Go{rk-en-56}{56}, \Go{rk-en-60}{60}}
\IxMain{potentia}{\Go{rk-en-61}{61}}
\IxMain{power}{\Go{rk-en-61}{61}, \Go{rk-en-63}{63}, \Go{rk-en-69}{69}}
\IxHead{powers}
\IxSub{of a thousand}{\Go{rk-en-44}{44}}
\IxSub{of ten thousand}{\Go{rk-en-44}{44}}
\IxMain{prāmana}{\Go{rk-en-94}{94}, \Go{rk-en-96}{96}, \Go{rk-en-98}{98}}
\IxMain{projections}{\Go{rk-en-109}{109}}
\IxMain{properties of number}{\Go{rk-en-91}{91}}
\IxMain{proportions}{\Go{rk-en-101}{101}, \Go{rk-en-102}{102}}
\IxMain{\Gr{προσθεῖναι}}{\Go{rk-en-11}{11}}
\IxMain{\Gr{ψῆφος}}{\Go{rk-en-89}{89}}
\IxMain{putting together}{\Go{rk-en-21}{21}}
\IxMain{pyramid, truncated}{\Go{rk-en-109}{109}}
\IxMain{Pythagorean theorem}{\Go{rk-en-103}{103}}
\IxMain{Pythagoreans}{\emph{see} Neopythagoreans}
\IxGap
\IxMain{Qennešrīn}{\Go{rk-en-46}{46}}
\IxMain{quadratic equations}{\Go{rk-en-24}{24}, \Go{rk-en-28}{28}, \Go{rk-en-49}{49}, \Go{rk-en-60}{60}, \Go{rk-en-61}{61}, \Go{rk-en-67}{67}}
\IxMain{quadrilateral number}{\Go{rk-en-69}{69}}
\IxMain{quadrilaterals}{\Go{rk-en-107}{107}, \Go{rk-en-108}{108}}
\IxMain{\emph{quantity}}{\Go{rk-en-67}{67}}
\IxMain{quantum tantum}{\Go{rk-en-60}{60}}
\IxMain{quimas}{\Go{rk-en-83}{83}, \Go{rk-en-88}{88}, \Go{rk-en-89}{89}, \Go{rk-en-90}{90}, \Go{rk-en-92}{92}}
\IxGap
\IxMain{radix}{\Go{rk-en-68}{68}}
\IxMain{ratios}{\Go{rk-en-101}{101}, \Go{rk-en-102}{102}}
\IxMain{reduction}{\Go{rk-en-7}{7}, \Go{rk-en-8}{8}, \Go{rk-en-9}{9}, \Go{rk-en-11}{11}}
\IxHead{regula}
\IxSub{elchatayn}{\Go{rk-en-15}{15}}
\IxSub{infusa}{\Go{rk-en-21}{21}}
\IxSub{inversa}{\Go{rk-en-21}{21}}
\IxSub{sermonis}{\Go{rk-en-21}{21}, \Go{rk-en-22}{22}, \Go{rk-en-99}{99}}
\IxMain{removal of fractions}{\Go{rk-en-13}{13}}
\IxMain{res}{\Go{rk-en-59}{59}, \Go{rk-en-67}{67}}
\IxMain{restauratio et oppositio}{\Go{rk-en-7}{7}}
\IxMain{restoration and opposition}{\Go{rk-en-7}{7}, \Go{rk-en-35}{35}, \Go{rk-en-111}{111}}
\IxMain{\emph{restoring and comparing}}{\Go{rk-en-7}{7}}
\IxMain{\Gr{ῥητός}}{\Go{rk-en-64}{64}}
\IxMain{\Gr{ῥίζη}}{\Go{rk-en-35}{35}, \Go{rk-en-68}{68}}
\IxMain{rhombus}{\Go{rk-en-105}{105}, \Go{rk-en-107}{107}}
\IxMain{ribs}{\Go{rk-en-67}{67}}
\IxMain{Roman numerals}{\Go{rk-en-42}{42}, \Go{rk-en-47}{47}, \Go{rk-en-75}{75}}
\IxMain{\emph{root}}{\Go{rk-en-62}{62}, \Go{rk-en-63}{63}}
\IxMain{root}{\Go{rk-en-8}{8}, \Go{rk-en-25}{25}, \Go{rk-en-35}{35}, \Go{rk-en-62}{62}, \Go{rk-en-64}{64}, \Go{rk-en-105}{105}}
\IxMain{root of number}{\Go{rk-en-35}{35}, \Go{rk-en-71}{71}, \Go{rk-en-91}{91}}
\IxHead{rule}
\IxSub{of the two errors}{\Go{rk-en-15}{15}, \Go{rk-en-16}{16}, \Go{rk-en-22}{22}}
\IxSub{of the two scales}{\Go{rk-en-15}{15}}
\IxSub{of three}{\Go{rk-en-35}{35}, \Go{rk-en-45}{45}, \Go{rk-en-49}{49}, \Go{rk-en-93}{93}–\Go{rk-en-102}{102}, \Go{rk-en-104}{104}}
\IxMain{\emph{rules of thumb}}{\Go{rk-en-33}{33}}
\IxMain{rūpaka, rūpa}{\Go{rk-en-60}{60}}
\IxGap
\IxMain{sahm}{\Go{rk-en-52}{52}, \Go{rk-en-106}{106}}
\IxMain{schaiʾ, šaiʾ}{\Go{rk-en-9}{9}, \Go{rk-en-35}{35}, \Go{rk-en-47}{47}, \Go{rk-en-56}{56}–\Go{rk-en-60}{60}, \Go{rk-en-66}{66}, \Go{rk-en-67}{67}, \Go{rk-en-108}{108}}
\IxMain{Sefer ha-mispar}{\Go{rk-en-45}{45}}
\IxMain{segment of a circle}{\Go{rk-en-107}{107}}
\IxMain{\Gr{σελήνη}}{\Go{rk-en-84}{84}}
\IxMain{separating}{\Go{rk-en-17}{17}, \Go{rk-en-19}{19}, \Go{rk-en-20}{20}}
\IxMain{setting free in illness}{\Go{rk-en-26}{26}, \Go{rk-en-110}{110}}
\IxMain{setting right}{\Go{rk-en-10}{10}, \Go{rk-en-11}{11}, \Go{rk-en-14}{14}}
\IxMain{share}{\Go{rk-en-51}{51}, \Go{rk-en-52}{52}}
\IxMain{Siddhānta}{\Go{rk-en-111}{111}, \Go{rk-en-112}{112}}
\IxMain{side of a square}{\Go{rk-en-66}{66}–\Go{rk-en-69}{69}}
\IxMain{sides}{\Go{rk-en-67}{67}, \Go{rk-en-105}{105} (\Go{rk-en-108}{108})}
\IxMain{ṣifr}{\Go{rk-en-88}{88}, \Go{rk-en-89}{89}, \Go{rk-en-90}{90}}
\IxMain{Sindhind}{\Go{rk-en-112}{112}}
\IxMain{sipos}{\Go{rk-en-88}{88}, \Go{rk-en-90}{90}}
\IxMain{siriace}{\Go{rk-en-86}{86}}
\IxMain{Siyāq Method}{\Go{rk-en-41}{41}}
\IxMain{something}{\Go{rk-en-8}{8}, \Go{rk-en-9}{9}, \Go{rk-en-56}{56}, \Go{rk-en-57}{57}, \Go{rk-en-58}{58}, \Go{rk-en-66}{66}, \Go{rk-en-108}{108}, \Go{rk-en-110}{110}}
\IxMain{sources}{\Go{rk-en-3}{3}, \Go{rk-en-5}{5}, \Go{rk-en-7}{7}, \Go{rk-en-10}{10}, \Go{rk-en-23}{23}, \Go{rk-en-27}{27}, \Go{rk-en-28}{28}, \Go{rk-en-32}{32}, \Go{rk-en-35}{35}, \Go{rk-en-36}{36}, \Go{rk-en-52}{52}, \Go{rk-en-70}{70}, \Go{rk-en-103}{103}, \Go{rk-en-104}{104}, \Go{rk-en-112}{112}}
\IxMain{specialists}{\Go{rk-en-36}{36}, \Go{rk-en-70}{70}, \Go{rk-en-111}{111}}
\IxMain{Spica}{\Go{rk-en-86}{86}}
\IxMain{\emph{square}}{\Go{rk-en-54}{54}, \Go{rk-en-62}{62}, \Go{rk-en-63}{63}, \Go{rk-en-67}{67}}
\IxHead{square}
\IxSub{of a number}{\Go{rk-en-64}{64}, \Go{rk-en-69}{69}, \Go{rk-en-91}{91}}
\IxSub{of the unknown}{\Go{rk-en-35}{35}, \Go{rk-en-54}{54}, \Go{rk-en-59}{59}, \Go{rk-en-63}{63}, \Go{rk-en-64}{64}, \Go{rk-en-67}{67}, \Go{rk-en-69}{69}}
\IxMain{\emph{square-root}}{\Go{rk-en-62}{62}}
\IxMain{square root}{\Go{rk-en-63}{63}, \Go{rk-en-65}{65}, \Go{rk-en-68}{68}}
\IxMain{substantia}{\Go{rk-en-65}{65}}
\IxMain{subtraction}{\Go{rk-en-12}{12}, \Go{rk-en-20}{20}, \Go{rk-en-21}{21}, \Go{rk-en-25}{25}}
\IxMain{summation}{\Go{rk-en-16}{16}}
\IxMain{surdus}{\Go{rk-en-64}{64}}
\IxMain{\Gr{σύνθεσις}}{\Go{rk-en-22}{22}}
\IxHead{Syriac}
\IxSub{fractional numbers}{\Go{rk-en-54}{54}}
\IxSub{letter numerals}{\Go{rk-en-41}{41}}
\IxMain{Syrians}{\Go{rk-en-3}{3}, \Go{rk-en-32}{32}, \Go{rk-en-33}{33}, \Go{rk-en-41}{41}, \Go{rk-en-44}{44}, \Go{rk-en-45}{45}, \Go{rk-en-46}{46}, \Go{rk-en-110}{110}}
\IxGap
\IxMain{table of the Arabic numerals}{\Go{rk-en-44}{44}}
\IxMain{Tables of the Shah}{\Go{rk-en-111}{111}}
\IxMain{tafrīḳ, altafrīḳ}{\Go{rk-en-15}{15}–\Go{rk-en-21}{21}}
\IxMain{tafṣīl}{\Go{rk-en-20}{20}}
\IxMain{taḥlīl}{\Go{rk-en-21}{21}}
\IxMain{taking to pieces}{\Go{rk-en-17}{17}, \Go{rk-en-20}{20}}
\IxMain{taksīr}{\Go{rk-en-106}{106}}
\IxMain{tamām}{\Go{rk-en-108}{108}}
\IxMain{ṭarīḳ altaḥlīl}{\Go{rk-en-17}{17}}
\IxMain{ṭarīḳ altarkīb}{\Go{rk-en-17}{17}}
\IxMain{tax documents}{\Go{rk-en-40}{40}}
\IxMain{tax officials}{\Go{rk-en-49}{49}}
\IxMain{tax, yield of the}{\Go{rk-en-50}{50}, \Go{rk-en-56}{56}}
\IxMain{temenias etc.}{\Go{rk-en-83}{83}, \Go{rk-en-88}{88}, \Go{rk-en-89}{89}, \Go{rk-en-90}{90}, \Go{rk-en-92}{92}}
\IxMain{terminology}{\Go{rk-en-3}{3}, \Go{rk-en-7}{7}, \Go{rk-en-9}{9}, \Go{rk-en-10}{10}, \Go{rk-en-14}{14}, \Go{rk-en-20}{20}, \Go{rk-en-33}{33}, \Go{rk-en-36}{36}, \Go{rk-en-50}{50}, \Go{rk-en-51}{51}, \Go{rk-en-54}{54}, \Go{rk-en-56}{56}, \Go{rk-en-60}{60}, \Go{rk-en-63}{63}, \Go{rk-en-67}{67}, \Go{rk-en-69}{69}, \Go{rk-en-81}{81}, \Go{rk-en-96}{96}, \Go{rk-en-101}{101}, \Go{rk-en-102}{102}, \Go{rk-en-108}{108}, \Go{rk-en-111}{111}}
\IxMain{testaments}{\Go{rk-en-26}{26}}
\IxMain{\Gr{τετράγωνος}}{\Go{rk-en-68}{68}, \Go{rk-en-69}{69}}
\IxMain{Theologumena}{\Go{rk-en-92}{92}}
\IxMain{thing}{\Go{rk-en-35}{35}, \Go{rk-en-56}{56}}
\IxMain{thousands}{\Go{rk-en-44}{44}}
\IxMain{thuld}{\Go{rk-en-85}{85}}
\IxMain{tisu}{\Go{rk-en-84}{84}}
\IxMain{title (of the Algebra etc.)}{\Go{rk-en-5}{5}, \Go{rk-en-7}{7}, \Go{rk-en-14}{14}–\Go{rk-en-19}{19}}
\IxMain{trairâçikam}{\Go{rk-en-94}{94}}
\IxMain{transcription of Arabic words}{\Go{rk-en-4}{4}, \Go{rk-en-8}{8}, \Go{rk-en-88}{88}}
\IxMain{translations}{\Go{rk-en-3}{3}, \Go{rk-en-4}{4}, \Go{rk-en-7}{7}, \Go{rk-en-15}{15}, \Go{rk-en-22}{22}–\Go{rk-en-25}{25}, \Go{rk-en-33}{33}, \Go{rk-en-38}{38}, \Go{rk-en-42}{42}, \Go{rk-en-52}{52}, \Go{rk-en-69}{69}, \Go{rk-en-72}{72}}
\IxMain{translators}{\Go{rk-en-65}{65}, \Go{rk-en-73}{73}, \Go{rk-en-80}{80}, \Go{rk-en-81}{81}, \Go{rk-en-101}{101}}
\IxMain{treasury}{\Go{rk-en-13}{13}, \Go{rk-en-40}{40}, \Go{rk-en-50}{50}}
\IxMain{ṯulṯ}{\Go{rk-en-54}{54}}
\IxMain{turn of fate}{\Go{rk-en-26}{26}, \Go{rk-en-27}{27}}
\IxMain{\emph{two notions}}{\Go{rk-en-97}{97}, \Go{rk-en-98}{98}}
\IxGap
\IxMain{ʿuḳūd}{\emph{see} ʿaḳd}
\IxMain{unit of measure}{\Go{rk-en-104}{104}}
\IxMain{unitates}{\Go{rk-en-79}{79}, \Go{rk-en-80}{80}, \Go{rk-en-81}{81}}
\IxMain{uniting}{\Go{rk-en-16}{16}, \Go{rk-en-17}{17}, \Go{rk-en-19}{19}, \Go{rk-en-20}{20}}
\IxMain{unity, one}{\Go{rk-en-35}{35}, \Go{rk-en-71}{71}, \Go{rk-en-72}{72}}
\IxMain{ʿušr}{\Go{rk-en-54}{54}}
\IxGap
\IxMain{valuation}{\Go{rk-en-99}{99}}
\IxMain{valued thing, what is worth it}{\Go{rk-en-99}{99}}
\IxMain{varga}{\Go{rk-en-35}{35}}
\IxGap
\IxMain{waḍʿijj}{\Go{rk-en-77}{77}}
\IxMain{watar}{\Go{rk-en-106}{106}}
\IxMain{wing of the raven}{\Go{rk-en-86}{86}}
\IxMain{word reckoning}{\Go{rk-en-22}{22}, \Go{rk-en-23}{23}}
\IxMain{worded problems}{\Go{rk-en-8}{8}, \Go{rk-en-9}{9}, \Go{rk-en-11}{11}}
\IxMain{worth}{\Go{rk-en-99}{99}}
\IxMain{writing of numbers in words}{\Go{rk-en-41}{41}}
\IxGap
\IxMain{yāvat tāvat}{\Go{rk-en-60}{60}}
\IxMain{year, numbers of the}{\Go{rk-en-39}{39}}
\IxMain{\Gr{ὑπάρχοντα}}{\Go{rk-en-60}{60}}
\IxGap
\IxMain{zenis etc.}{\Go{rk-en-83}{83}, \Go{rk-en-88}{88}, \Go{rk-en-89}{89}, \Go{rk-en-90}{90}, \Go{rk-en-92}{92}}
\IxMain{zensus}{\Go{rk-en-65}{65}}
\IxMain{zero}{\Go{rk-en-41}{41}, \Go{rk-en-43}{43}, \Go{rk-en-45}{45}, \Go{rk-en-46}{46}, \Go{rk-en-84}{84}, \Go{rk-en-89}{89}, \Go{rk-en-90}{90}}
\IxMain{zijādah}{\Go{rk-en-15}{15}, \Go{rk-en-20}{20}, \Go{rk-en-106}{106}}
\end{IxCols}
\ChHead{I2}{\Pg{122}Index II. Proper Names}{Index II. Proper Names}{Index II}
{\small\noindent Small variants in the transcription of Arabic names are not taken into account; some names are given twice.\par}\smallskip
\begin{IxCols}
\IxMain{ʿAbd al Ḥamīd}{\Go{rk-en-47}{47}}
\IxMain{ʿAbd al Ḳāhir b. Ṭāhir}{\Go{rk-en-48}{48}}
\IxMain{ʿAbdallāh}{\Go{rk-en-39}{39}}
\IxMain{ʿAbdallāh b. Ǵābir}{\Go{rk-en-38}{38}}
\IxMain{ʿAbdalmelik}{\Go{rk-en-39}{39}}
\IxMain{Abraham}{\Go{rk-en-22}{22}}
\IxMain{Abraham ben Ezra}{\Go{rk-en-45}{45}}
\IxMain{Abū Ḥanīfah}{\Go{rk-en-26}{26}, \Go{rk-en-27}{27}, \Go{rk-en-49}{49}, \Go{rk-en-110}{110}, \Go{rk-en-111}{111}}
\IxMain{Abū Kāmil Šuǵāʿ b. Aslam}{\Go{rk-en-16}{16}, \Go{rk-en-22}{22}, \Go{rk-en-47}{47}}
\IxMain{Abū Ṣāliḥ}{\Go{rk-en-22}{22}}
\IxMain{Abu’lwafā}{\Go{rk-en-29}{29}}
\IxMain{Adelard of Bath}{\Go{rk-en-81}{81}, \Go{rk-en-85}{85}}
\IxMain{Ahlwardt}{\Go{rk-en-48}{48}}
\IxMain{Aḥmad b. Ḥanbal}{\Go{rk-en-49}{49}}
\IxMain{Ajjūb al Baṣrī}{\Go{rk-en-22}{22}}
\IxMain{Ajjūb b. Sulaimān}{\Go{rk-en-22}{22}}
\IxMain{Albērūnī}{\Go{rk-en-34}{34}, \Go{rk-en-45}{45}}
\IxMain{Alchoarismi, Alchwarizmî, Algaurizim, Algoritmi, Alḫwārazmī, Alkhārizmi etc.}{\Go{rk-en-4}{4}, \Go{rk-en-7}{7}, \Go{rk-en-11}{11}, \Go{rk-en-18}{18}, \Go{rk-en-30}{30}, \Go{rk-en-33}{33}, \Go{rk-en-35}{35}, \Go{rk-en-36}{36}, \Go{rk-en-73}{73}, \Go{rk-en-93}{93}, \Go{rk-en-94}{94}, \Go{rk-en-111}{111}, \Go{rk-en-112}{112}}
\IxMain{Alcuin}{\Go{rk-en-81}{81}}
\IxMain{Algebras}{\Go{rk-en-84}{84}}
\IxMain{Algorithmus}{\Go{rk-en-4}{4}}
\IxMain{Alḫāzinī}{\Go{rk-en-45}{45}}
\IxMain{Alkarḫī}{\Go{rk-en-13}{13}, \Go{rk-en-20}{20}, \Go{rk-en-54}{54}, \Go{rk-en-64}{64}, \Go{rk-en-69}{69}}
\IxMain{Almaʾmūn}{\Go{rk-en-29}{29}, \Go{rk-en-46}{46}, \Go{rk-en-112}{112}}
\IxMain{Alwalīd}{\Go{rk-en-39}{39}, \Go{rk-en-114}{114}}
\IxMain{Annadīm}{\Go{rk-en-41}{41}}
\IxMain{Annairīzī}{\Go{rk-en-17}{17}}
\IxMain{Āryabhaṭṭa etc.}{\Go{rk-en-30}{30}, \Go{rk-en-31}{31}, \Go{rk-en-32}{32}, \Go{rk-en-94}{94}}
\IxMain{Averroes}{\Go{rk-en-4}{4}}
\IxGap
\IxMain{Bannier}{\Go{rk-en-81}{81}}
\IxMain{Becker}{\Go{rk-en-38}{38}, \Go{rk-en-39}{39}}
\IxMain{Behā eddīn}{\Go{rk-en-15}{15}, \Go{rk-en-20}{20}, \Go{rk-en-33}{33}, \Go{rk-en-54}{54}, \Go{rk-en-102}{102}}
\IxMain{Besthorn}{\Go{rk-en-17}{17}, \Go{rk-en-85}{85}}
\IxMain{Bhāskara}{\Go{rk-en-29}{29}, \Go{rk-en-30}{30}, \Go{rk-en-32}{32}, \Go{rk-en-33}{33}, \Go{rk-en-94}{94}, \Go{rk-en-95}{95}, \Go{rk-en-96}{96}, \Go{rk-en-104}{104}, \Go{rk-en-106}{106}, \Go{rk-en-107}{107}, \Go{rk-en-108}{108}}
\IxMain{al Bīrūnī}{\Go{rk-en-34}{34}, \Go{rk-en-45}{45}}
\IxMain{Björnbo}{\Go{rk-en-4}{4}, \Go{rk-en-23}{23}, \Go{rk-en-85}{85}}
\IxMain{Boethius, Boetius}{\Go{rk-en-30}{30}, \Go{rk-en-45}{45}, \Go{rk-en-68}{68}, \Go{rk-en-81}{81}, \Go{rk-en-88}{88}}
\IxMain{Boncompagni}{\Go{rk-en-18}{18}, \Go{rk-en-19}{19}, \Go{rk-en-55}{55}, \Go{rk-en-71}{71}}
\IxMain{Bosmans}{\Go{rk-en-4}{4}}
\IxMain{Brahmagupta}{\Go{rk-en-29}{29}, \Go{rk-en-30}{30}, \Go{rk-en-32}{32}, \Go{rk-en-94}{94}, \Go{rk-en-106}{106}, \Go{rk-en-107}{107}}
\IxMain{Breydenbach}{\Go{rk-en-87}{87}}
\IxMain{Bubnow}{\Go{rk-en-82}{82}, \Go{rk-en-84}{84}, \Go{rk-en-86}{86}}
\IxGap
\IxMain{Cantor}{\Go{rk-en-6}{6}, \Go{rk-en-7}{7}, \Go{rk-en-10}{10}, \Go{rk-en-14}{14}, \Go{rk-en-15}{15}, \Go{rk-en-17}{17}, \Go{rk-en-21}{21}, \Go{rk-en-22}{22}, \Go{rk-en-23}{23}, \Go{rk-en-30}{30}, \Go{rk-en-34}{34}, \Go{rk-en-36}{36}, \Go{rk-en-37}{37}, \Go{rk-en-40}{40}, \Go{rk-en-45}{45}, \Go{rk-en-46}{46}, \Go{rk-en-49}{49}, \Go{rk-en-54}{54}, \Go{rk-en-60}{60}, \Go{rk-en-61}{61}, \Go{rk-en-64}{64}, \Go{rk-en-67}{67}–\Go{rk-en-71}{71}, \Go{rk-en-75}{75}, \Go{rk-en-77}{77}, \Go{rk-en-78}{78}, \Go{rk-en-80}{80}, \Go{rk-en-81}{81}, \Go{rk-en-83}{83}, \Go{rk-en-91}{91}, \Go{rk-en-92}{92}, \Go{rk-en-93}{93}, \Go{rk-en-103}{103}, \Go{rk-en-105}{105}, \Go{rk-en-108}{108}, \Go{rk-en-109}{109}, \Go{rk-en-111}{111}, \Go{rk-en-114}{114}}
\IxMain{Carra de Vaux}{\Go{rk-en-11}{11}, \Go{rk-en-12}{12}, \Go{rk-en-21}{21}}
\IxMain{Chasles}{\Go{rk-en-30}{30}}
\IxMain{Clair-Tisdall}{\Go{rk-en-41}{41}}
\IxMain{Clive Bayley}{\Go{rk-en-46}{46}, \Go{rk-en-84}{84}}
\IxMain{Colebrooke}{\Go{rk-en-4}{4}, \Go{rk-en-6}{6}, \Go{rk-en-7}{7}, \Go{rk-en-27}{27}, \Go{rk-en-28}{28}, \Go{rk-en-32}{32}, \Go{rk-en-34}{34}, \Go{rk-en-94}{94}, \Go{rk-en-95}{95}, \Go{rk-en-104}{104}, \Go{rk-en-106}{106}, \Go{rk-en-107}{107}, \Go{rk-en-108}{108}}
\IxMain{Cossali}{\Go{rk-en-23}{23}, \Go{rk-en-27}{27}}
\IxMain{Curtze}{\Go{rk-en-17}{17}}
\IxGap
\IxMain{Dalman}{\Go{rk-en-54}{54}}
\IxMain{Dieterici}{\Go{rk-en-55}{55}, \Go{rk-en-75}{75}, \Go{rk-en-77}{77}, \Go{rk-en-78}{78}, \Go{rk-en-101}{101}, \Go{rk-en-109}{109}}
\IxMain{al Dīnawarī}{\Go{rk-en-47}{47}}
\IxMain{Diophantus}{\Go{rk-en-11}{11}, \Go{rk-en-28}{28}–\Go{rk-en-35}{35}, \Go{rk-en-68}{68}, \Go{rk-en-69}{69}}
\IxMain{Dozy}{\Go{rk-en-13}{13}, \Go{rk-en-98}{98}}
\IxMain{Duval}{\Go{rk-en-44}{44}}
\IxGap
\IxMain{Eneström}{\Go{rk-en-4}{4}, \Go{rk-en-16}{16}, \Go{rk-en-17}{17}, \Go{rk-en-43}{43}, \Go{rk-en-72}{72}, \Go{rk-en-76}{76}, \Go{rk-en-81}{81}, \Go{rk-en-82}{82}, \Go{rk-en-85}{85}, \Go{rk-en-113}{113}}
\IxMain{Ersch and Gruber}{\Go{rk-en-37}{37}}
\IxMain{Euclid}{\Go{rk-en-29}{29}, \Go{rk-en-30}{30}, \Go{rk-en-35}{35}, \Go{rk-en-64}{64}}
\IxMain{Euclides}{\Go{rk-en-84}{84}}
\IxGap
\IxMain{al Fazārī}{\Go{rk-en-112}{112}}
\IxMain{Flügel}{\Go{rk-en-22}{22}, \Go{rk-en-29}{29}, \Go{rk-en-42}{42}}
\IxMain{Freytag}{\Go{rk-en-13}{13}}
\IxMain{Friedlein}{\Go{rk-en-88}{88}, \Go{rk-en-90}{90}}
\IxGap
\IxMain{Gerard of Cremona}{\Go{rk-en-4}{4}, \Go{rk-en-23}{23}, \Go{rk-en-81}{81}}
\IxMain{Gerbert}{\Go{rk-en-82}{82}, \Go{rk-en-86}{86}}
\IxMain{Gesenius}{\Go{rk-en-37}{37}}
\IxMain{Ghaligai}{\Go{rk-en-82}{82}}
\IxMain{Günther}{\Go{rk-en-7}{7}, \Go{rk-en-36}{36}, \Go{rk-en-54}{54}, \Go{rk-en-64}{64}, \Go{rk-en-65}{65}}
\IxGap
\IxMain{al Ḫabrī}{\Go{rk-en-48}{48}}
\IxMain{Ḥaǵǵāǵ}{\Go{rk-en-17}{17}}
\IxMain{Ḥāǵǵī Ḫalīfa}{\Go{rk-en-6}{6}, \Go{rk-en-7}{7}, \Go{rk-en-22}{22}, \Go{rk-en-48}{48}}
\IxMain{Hankel}{\Go{rk-en-4}{4}, \Go{rk-en-6}{6}, \Go{rk-en-7}{7}, \Go{rk-en-30}{30}, \Go{rk-en-31}{31}, \Go{rk-en-32}{32}, \Go{rk-en-34}{34}, \Go{rk-en-60}{60}, \Go{rk-en-61}{61}, \Go{rk-en-103}{103}, \Go{rk-en-105}{105}}
\IxMain{Hartmann}{\Go{rk-en-87}{87}}
\IxMain{Hārūn al Rašīd}{\Go{rk-en-30}{30}, \Go{rk-en-113}{113}}
\IxMain{Heiberg}{\Go{rk-en-17}{17}, \Go{rk-en-45}{45}, \Go{rk-en-81}{81}, \Go{rk-en-93}{93}}
\IxMain{Heis}{\Go{rk-en-60}{60}}
\IxMain{Helmreich}{\Go{rk-en-84}{84}}
\IxMain{Heron}{\Go{rk-en-35}{35}, \Go{rk-en-104}{104}, \Go{rk-en-109}{109}}
\IxMain{Hochheim}{\Go{rk-en-13}{13}}
\IxMain{Hofmann}{\Go{rk-en-44}{44}}
\IxMain{Hultsch}{\Go{rk-en-93}{93}}
\IxMain{al Ḫwārazmī}{\Go{rk-en-4}{4} ff.}
\IxMain{Hypatia}{\Go{rk-en-30}{30}}
\IxGap
\IxMain{Ibn al Adamī}{\Go{rk-en-112}{112}}
\IxMain{Ibn al Bannā}{\Go{rk-en-77}{77}}
\IxMain{Ibn al Faraḍī}{\Go{rk-en-48}{48}}
\IxMain{Ibn al Hāʾim}{\Go{rk-en-12}{12}, \Go{rk-en-20}{20}, \Go{rk-en-21}{21}}
\IxMain{Ibn al Ḳifṭī}{\Go{rk-en-112}{112}}
\IxMain{Ibn Ḥadīd}{\Go{rk-en-38}{38}}
\IxMain{Ibn Ḫaldūn}{\Go{rk-en-6}{6}, \Go{rk-en-7}{7}, \Go{rk-en-14}{14}, \Go{rk-en-19}{19}, \Go{rk-en-21}{21}}
\IxMain{Ibn Rušd}{\Go{rk-en-4}{4}}
\IxMain{Ibn Waḥšija}{\Go{rk-en-43}{43}}
\IxMain{Ibrāhīm}{\Go{rk-en-22}{22}}
\IxMain{Iḫwān aṣ-ṣafā}{\Go{rk-en-13}{13}, \Go{rk-en-19}{19}, \Go{rk-en-21}{21}, \Go{rk-en-43}{43}, \Go{rk-en-44}{44}, \Go{rk-en-55}{55}, \Go{rk-en-56}{56}, \Go{rk-en-69}{69}, \Go{rk-en-75}{75}, \Go{rk-en-77}{77}, \Go{rk-en-78}{78}, \Go{rk-en-79}{79}, \Go{rk-en-87}{87}, \Go{rk-en-91}{91}, \Go{rk-en-101}{101}}
\IxGap
\IxMain{Jezdegird}{\Go{rk-en-112}{112}}
\IxMain{Job f. Salomonis}{\Go{rk-en-21}{21}, \Go{rk-en-22}{22}}
\IxMain{Johannes Hispalensis, John of Seville}{\Go{rk-en-4}{4}, \Go{rk-en-55}{55}, \Go{rk-en-67}{67}, \Go{rk-en-80}{80}}
\IxMain{John}{\Go{rk-en-38}{38}}
\IxMain{Juynboll}{\Go{rk-en-52}{52}}
\IxGap
\IxMain{al Kalaṣādī}{\Go{rk-en-48}{48}, \Go{rk-en-77}{77}}
\IxMain{Karabacek}{\Go{rk-en-38}{38}, \Go{rk-en-40}{40}, \Go{rk-en-44}{44}, \Go{rk-en-46}{46}}
\IxMain{Karpinski}{\Go{rk-en-4}{4}, \Go{rk-en-24}{24}, \Go{rk-en-41}{41}, \Go{rk-en-42}{42}, \Go{rk-en-43}{43}, \Go{rk-en-46}{46}}
\IxMain{Kaye}{\Go{rk-en-33}{33}, \Go{rk-en-34}{34}, \Go{rk-en-113}{113}, \Go{rk-en-114}{114}}
\IxMain{Ḳazwīnī}{\Go{rk-en-41}{41}}
\IxMain{al Khārizmī etc.}{\Go{rk-en-4}{4}}
\IxMain{v. Kremer}{\Go{rk-en-6}{6}}
\IxGap
\IxMain{Lagrange}{\Go{rk-en-31}{31}}
\IxMain{Lane}{\Go{rk-en-5}{5}}
\IxMain{Larfeld}{\Go{rk-en-41}{41}}
\IxMain{Leonardo Pisano}{\Go{rk-en-47}{47}, \Go{rk-en-64}{64}}
\IxMain{Libri}{\Go{rk-en-8}{8}, \Go{rk-en-14}{14}, \Go{rk-en-15}{15}, \Go{rk-en-21}{21}, \Go{rk-en-23}{23}, \Go{rk-en-25}{25}, \Go{rk-en-59}{59}, \Go{rk-en-61}{61}, \Go{rk-en-76}{76}, \Go{rk-en-79}{79}, \Go{rk-en-100}{100}}
\IxMain{Löw}{\Go{rk-en-105}{105}}
\IxGap
\IxMain{Mahāvīra}{\Go{rk-en-95}{95}}
\IxMain{Mālik b. Anas}{\Go{rk-en-49}{49}}
\IxMain{al Maʾmūn}{\emph{see} Almaʾmūn}
\IxMain{Marre}{\Go{rk-en-4}{4}, \Go{rk-en-103}{103}, \Go{rk-en-104}{104}, \Go{rk-en-105}{105}}
\IxMain{Maslama b. Aḥmad al-Maǵrīṭī}{\Go{rk-en-85}{85}, \Go{rk-en-112}{112}}
\IxMain{Maximus Planudes}{\Go{rk-en-45}{45}}
\IxMain{Merx}{\Go{rk-en-44}{44}}
\IxMain{al Missīsī}{\Go{rk-en-48}{48}}
\IxMain{Moritz}{\Go{rk-en-37}{37}}
\IxMain{Mortet}{\Go{rk-en-91}{91}}
\IxMain{Muhammad}{\Go{rk-en-36}{36}}
\IxMain{Muḥammad al Šāfiʿī}{\Go{rk-en-49}{49}}
\IxMain{Muḥammad b. Mūsā}{\Go{rk-en-4}{4} ff.}
\IxMain{v. Mžik}{\Go{rk-en-112}{112}}
\IxGap
\IxMain{al-Nadīm}{\Go{rk-en-41}{41}}
\IxMain{Nallino}{\Go{rk-en-112}{112}}
\IxMain{al-Narizius}{\Go{rk-en-17}{17}}
\IxMain{Nau}{\Go{rk-en-45}{45}, \Go{rk-en-46}{46}}
\IxMain{Nesselmann}{\Go{rk-en-7}{7}, \Go{rk-en-15}{15}, \Go{rk-en-102}{102}}
\IxMain{Nicolaus Rhabdas}{\Go{rk-en-93}{93}, \Go{rk-en-102}{102}}
\IxMain{Nicomachus}{\Go{rk-en-35}{35}, \Go{rk-en-68}{68}, \Go{rk-en-72}{72}}
\IxGap
\IxMain{ʿOmar al Ḫajjām}{\Go{rk-en-13}{13}}
\IxGap
\IxMain{Pauly-Wissowa}{\Go{rk-en-93}{93}}
\IxMain{Pertsch}{\Go{rk-en-43}{43}}
\IxMain{Plato}{\Go{rk-en-93}{93}}
\IxMain{Plato of Tivoli}{\Go{rk-en-81}{81}}
\IxMain{Probst}{\Go{rk-en-87}{87}}
\IxMain{Ptolemy}{\Go{rk-en-112}{112}}
\IxGap
\IxMain{Qorra b. Šarīk}{\Go{rk-en-38}{38}}
\IxMain{Quatremère}{\Go{rk-en-20}{20}}
\IxGap
\IxMain{Radulph of Laon}{\Go{rk-en-83}{83}, \Go{rk-en-84}{84}, \Go{rk-en-85}{85}, \Go{rk-en-86}{86}}
\IxMain{Rainer}{\Go{rk-en-37}{37}, \Go{rk-en-38}{38}}
\IxMain{Rašīd}{\Go{rk-en-39}{39}}
\IxMain{Robert of Chester}{\Go{rk-en-4}{4}, \Go{rk-en-24}{24}, \Go{rk-en-80}{80}, \Go{rk-en-81}{81}}
\IxMain{Rodet}{\Go{rk-en-32}{32}, \Go{rk-en-33}{33}, \Go{rk-en-34}{34}, \Go{rk-en-113}{113}}
\IxMain{Rosen}{\Go{rk-en-3}{3}–\Go{rk-en-9}{9}, \Go{rk-en-23}{23}, \Go{rk-en-26}{26}–\Go{rk-en-30}{30}, \Go{rk-en-34}{34}, \Go{rk-en-50}{50}, \Go{rk-en-51}{51}, \Go{rk-en-53}{53}, \Go{rk-en-54}{54}, \Go{rk-en-57}{57}, \Go{rk-en-58}{58}, \Go{rk-en-62}{62}–\Go{rk-en-67}{67}, \Go{rk-en-71}{71}, \Go{rk-en-75}{75}, \Go{rk-en-79}{79}, \Go{rk-en-80}{80}, \Go{rk-en-96}{96}, \Go{rk-en-97}{97}, \Go{rk-en-98}{98}, \Go{rk-en-101}{101}, \Go{rk-en-103}{103}, \Go{rk-en-104}{104}, \Go{rk-en-105}{105}, \Go{rk-en-108}{108}}
\IxMain{Rudolff}{\Go{rk-en-5}{5}}
\IxMain{Ruska}{\Go{rk-en-41}{41}, \Go{rk-en-46}{46}, \Go{rk-en-112}{112}}
\IxGap
\IxMain{Sachau}{\Go{rk-en-34}{34}}
\IxMain{de Sacy}{\Go{rk-en-37}{37}, \Go{rk-en-41}{41}, \Go{rk-en-43}{43}, \Go{rk-en-44}{44}}
\IxMain{Schanz}{\Go{rk-en-93}{93}}
\IxMain{Schott-Reinhardt}{\Go{rk-en-38}{38}, \Go{rk-en-39}{39}}
\IxMain{Sédillot}{\Go{rk-en-29}{29}, \Go{rk-en-30}{30}}
\IxMain{Send ben Alī}{\Go{rk-en-15}{15}}
\IxMain{Severus bar Šakkū}{\Go{rk-en-46}{46}}
\IxMain{Severus Sabokht}{\Go{rk-en-45}{45}, \Go{rk-en-46}{46}}
\IxMain{Silberberg}{\Go{rk-en-45}{45}}
\IxMain{Sinān b. al Fatḥ}{\Go{rk-en-15}{15}, \Go{rk-en-48}{48}}
\IxMain{de Slane}{\Go{rk-en-20}{20}}
\IxMain{Smith}{\Go{rk-en-4}{4}}
\IxMain{Smith and Karpinski}{\Go{rk-en-4}{4}, \Go{rk-en-47}{47}, \Go{rk-en-85}{85}, \Go{rk-en-88}{88}}
\IxMain{Steinschneider}{\Go{rk-en-24}{24}}
\IxMain{Suter}{\Go{rk-en-4}{4}, \Go{rk-en-12}{12}, \Go{rk-en-16}{16}, \Go{rk-en-22}{22}, \Go{rk-en-47}{47}, \Go{rk-en-48}{48}, \Go{rk-en-81}{81}, \Go{rk-en-82}{82}, \Go{rk-en-85}{85}, \Go{rk-en-111}{111}, \Go{rk-en-112}{112}}
\IxGap
\IxMain{Taḳī eddīn el Ḥanbalī}{\Go{rk-en-12}{12}}
\IxMain{Tannery}{\Go{rk-en-68}{68}, \Go{rk-en-93}{93}, \Go{rk-en-102}{102}}
\IxMain{Theon of Smyrna}{\Go{rk-en-35}{35}, \Go{rk-en-72}{72}}
\IxMain{Theophanes}{\Go{rk-en-40}{40}}
\IxMain{Tropfke}{\Go{rk-en-10}{10}, \Go{rk-en-65}{65}, \Go{rk-en-67}{67}, \Go{rk-en-68}{68}, \Go{rk-en-93}{93}}
\IxMain{Turchill}{\Go{rk-en-85}{85}}
\IxGap
\IxMain{Unger}{\Go{rk-en-46}{46}, \Go{rk-en-47}{47}}
\IxGap
\IxMain{van Vloten}{\Go{rk-en-4}{4}, \Go{rk-en-105}{105}}
\IxMain{Vullers}{\Go{rk-en-4}{4}}
\IxGap
\IxMain{Wahrmund}{\Go{rk-en-105}{105}}
\IxMain{al Wannī}{\Go{rk-en-48}{48}}
\IxMain{Wiedemann}{\Go{rk-en-4}{4}, \Go{rk-en-45}{45}, \Go{rk-en-46}{46}}
\IxMain{Wieleitner}{\Go{rk-en-58}{58}, \Go{rk-en-113}{113}}
\IxMain{Woepcke}{\Go{rk-en-4}{4}, \Go{rk-en-13}{13}, \Go{rk-en-14}{14}, \Go{rk-en-16}{16}, \Go{rk-en-30}{30}, \Go{rk-en-37}{37}, \Go{rk-en-40}{40}, \Go{rk-en-77}{77}, \Go{rk-en-78}{78}, \Go{rk-en-84}{84}}
\IxGap
\IxMain{Yohannan}{\Go{rk-en-42}{42}}
\end{IxCols}

\PartPage{part-III}{III. The astronomical tables}{\Banner{III\quad THE ASTRONOMICAL TABLES}{Zīj al-Khwārizmī}}
\noindent A \emph{zīj} is a handbook of astronomical tables with the rules for using them. al-Khwārizmī's was based on an Indian work and reckoned with Persian years. It is lost in Arabic. Maslama al-Majrīṭī of Córdoba (died 1007/08) reworked it for the Arab calendar, and Adelard of Bath translated this version into Latin in the twelfth century. So these tables are not all al-Khwārizmī's own; Suter's introduction and commentary say what can be known of it.\par
\noindent The 37 chapters give the rules: the calendars, the places of the sun, the moon and the five planets, their stations and latitudes, sines and shadows, the length of the day, conjunctions and eclipses, and the astrological houses and rays. The 116 tables give the numbers. They are printed here whole, page by page, with the readings of the manuscripts at the foot.\par
\noindent \textbf{Heinrich Suter} (1848–1922) published them at Copenhagen in 1914 from four manuscripts, on the preliminary work of Axel Anthon Bjørnbo and Rasmus Besthorn, with an introduction, a commentary that reckons an example for each chapter, a glossary of the Arabic words in the Latin, and an index.\par
\noindent The Latin has the rules and the tables; the German has Suter's writings; the English has both.\par\medskip
\noindent\PLink{zi-la-start}{Latin: rules and tables}\qquad\PLink{zi-de-start}{German: Suter's writings}\qquad\PLink{zi-en-start}{English}\par

\renewcommand{\BkPre}{Tables: }
\input{zi-la}
\OpenWork{zi}{Astronomical tables}{de,en}\Enter{de}{en}\pagestyle{text}\thispagestyle{textfirst}\GermanHyphens\def\SuEcl{Ekliptik}
\LangTitle{DEUTSCHER TEXT}{Die astronomischen Tafeln des Muḥammed ibn Mūsā al-Khwārizmī}{Vorwort, Einleitung, Kommentar, Zusätze, Glossar und Register von Heinrich Suter, 1914}{German: Suter's commentary}
\ChHead{s0}{\Pg{V}VORWORT}{Vorwort}{Vorwort}
Die Herausgabe dieser astronomischen Tafeln wurde von dem leider zu früh verstorbenen, hervorragenden dänischen Gelehrten A. \Name{Björnbo} vor etwa fünf Jahren begonnen. Nach seinem im Oktober 1911 erfolgten Tode wurde mir sein Manuskript von der hohen kgl. dänischen Gesellschaft der Wissenschaften übermittelt, nachdem ich mich bereit erklärt hatte, die von A. \Name{Björnbo} begonnene Arbeit zu Ende zu führen. Dieses Manuskript enthielt den Text dieses Werkes mit den Lesarten, wie sie sich aus der Kollation von drei Handschriften (\emph{Oxford}, \emph{Chartres} und \emph{Paris}) ergeben hatten, ebenso die Tafeln mit den Lesarten dieser Handschriften, sowie die Übertragung der Mehrzahl der darin auftretenden arabischen Ausdrücke ins Lateinische durch den verdienten dänischen Arabisten, Herrn Dr. R. \Name{Besthorn} in Kopenhagen. A. \Name{Björnbo} hatte noch kurz vor seinem Tode vernommen, dass noch eine vierte Handschrift dieser \Name{Athelhard}’schen Übersetzung in der Nationalbibliothek zu \emph{Madrid} vorhanden sei; mir blieb also \Name{erstens} die Aufgabe, auch diese Handschrift noch zur Vergleichung herbeizuziehen; \Name{zweitens} musste ich auch das Ms. von \emph{Chartres} noch einmal zur Revision kommen lassen, indem A. \Name{Björnbo} auf verschiedenen Blättern seines Manuskriptes auf eine nochmalige Vergleichung mit dieser Handschrift hingewiesen hatte; \Name{drittens} war es notwendig, zu dem kurzen, oft schwer verständlichen Text einen Kommentar auszuarbeiten, und der Arbeit eine Einleitung, ein Glossar, sowie ein Namen- u. Sachregister beizufügen. Ende Juli 1913 reichte ich der kgl. dänischen Gesellschaft der Wissenschaften meine Arbeit zur Prüfung ein, im December desselben Jahres beschloss sie, dieselbe in ihren \emph{Skrifter} zu veröffentlichen, wofür ich ihr hier meinen verbindlichen Dank ausspreche.\par
\Pg{VI}Zu Dank verpflichtet bin ich ebenfalls den Herren Professoren Dr. D. \Name{Andersen} in Kopenhagen, und Dr. G. \Name{Billeter} in Zürich für die gütige Hilfe, die sie mir bei der Korrektur geleistet haben. Leider trifft mein Dank an einen dritten Gelehrten diesen nicht mehr unter den Lebenden: Herr C. F. \Name{Pechüle}, Observator an der kgl. Sternwarte in Kopenhagen, der im Mai dieses Jahres gestorben ist, hat mich auf einige Punkte im Kommentar aufmerksam gemacht, die eine etwas andere Auffassung und Darstellung verlangten; ich habe seine Bemerkungen im Nachtrag 1) in Berücksichtigung gezogen.\par
Der Unterzeichnete hegt die Hoffnung, dass die Veröffentlichung dieses Werkes dazu beitragen möge, die Kenntnis der ältern arabischen Astronomie zu fördern, und besonders das Verständnis der astronomischen Tafeln des abendländischen Mittelalters, die sehr wahrscheinlich zum grossen Teile diese Athelhard’sche Übersetzung zur Grundlage haben, zu erleichtern.\par
Küsnacht, bei Zürich, im Juli 1914.\par
\par{\raggedleft \emph{H. Suter.}\par}
\ChHead{s6}{\Pg{VII}EINLEITUNG}{Einleitung}{Einleitung}
Schon im Jahre 1846 hat der hervorragende französische Gelehrte M. \Name{Chasles} in einem Artikel der \emph{Comptes rendus de l’Académie des Sciences}\PrNote{1}{VII}{T. XXIII, p. 848 ff.} auf die Wichtigkeit der \Name{Athelhard}’schen Übersetzung der Tafeln \Name{Al-Khwārizmīs} für die Geschichte der Astronomie aufmerksam gemacht. Er hat aber das Werk nicht eingehend studiert, da er keine Herausgabe desselben beabsichtigt hatte, deshalb halten auch die meisten Folgerungen, die er aus seinem Studium gezogen hat, heute vor der Kritik nicht mehr stand. \Name{Chasles} wusste nämlich damals noch nicht, dass verschiedene arabische Autoren dem spanisch-arabischen Mathematiker und Astronomen \Name{Maslama} \Name{al-Madjrīṭī}\PrNote{2}{VII}{Vergl. H. \Name{Suter}, \emph{Die Mathematiker u. Astronomen der Araber}, etc. in Abhandlungen zur Geschichte der mathem. Wissensch., X (1900), p. 76—77.} eine Bearbeitung, oder besser Umarbeitung der Tafeln \Name{Al-Khwārizmīs} zuschreiben. Diese Umarbeitung bestand hauptsächlich, wie die arabischen Biographen \Name{Ibn al Ḳifṭī} und \Name{Ibn Abī Uṣaibiʿa} nach dem \Name{Ḳāḍī Ibn Ṣāʿid}\PrNote{3}{VII}{Ibid. p. 106—107.} berichten, in der Umwandlung der nach der \emph{Aera} \Name{Yezdegirds} verfassten Tafeln in solche, die auf die \Name{muhammedanische} \emph{Aera} sich stützten, dann auch, wie einige Stellen des Textes und einige Tafeln beweisen, in teilweiser Ersetzung des Meridians von \emph{Arin}, den \Name{Al-Khwārizmī} zu Grunde gelegt hatte, durch denjenigen von \emph{Cordova}, dem Wohnorte \Name{Al-Madjrīṭīs}.\par
Aus eben diesen Textstellen und Tafeln (vergl. auch den Kommentar) folgt nun mit beinahe absoluter Sicherheit, dass wir in dieser Übersetzung \Name{Athelhards}\PrNote{4}{VII}{Auch geschrieben \Name{Adhelhard}, \Name{Adelhard}, \Name{Adelard}, etc.} nicht diejenige des ursprünglichen astronomischen Werkes \Name{Al-Khwārizmīs}, sondern der Umarbeitung desselben durch \Name{Maslama al-Madjrīṭī} vor uns haben. Auf diese Tatsache hat, so viel ich weiss, zuerst C. H. \Name{Haskins} hingedeutet in seiner Abhandlung über \emph{Adelard of Bath}\PrNote{5}{VII}{In \emph{The English Historical Review}, July 1911, p. 493.}; ob auch A. \Name{Björnbo} dieselbe erkannt habe, ergibt sich aus seinen hinterlassenen Papieren nicht, ist aber nicht wahrscheinlich, sonst hätte er wohl in seiner Abhandlung \emph{Al-Chwarizmi’s trigonometriske Tavler}\PrNote{6}{VII}{In der \emph{Festskrift til H. G. Zeuthen}, København 1909.} darauf aufmerksam gemacht. Hieraus folgt natürlich, dass wir in Bezug auf Schlüsse, \Pg{VIII}die man über die Abhängigkeit der ältern arabischen Astronomie von der indischen aus diesem Werke gezogen hat und etwa noch ziehen möchte, sehr vorsichtig sein müssen, denn es ist sehr schwierig, ja in den meisten Fällen unmöglich zu entscheiden, was in dem vorliegenden Werke noch von \Name{Al-Khwārizmī} herrührt, und was \Name{Maslama} zuzuschreiben ist. Das Werk verliert aber dadurch keineswegs an Interesse, denn erstens wird der Hauptteil des ursprünglichen Werkes in der Bearbeitung wohl noch vorhanden sein, und zweitens werden allfällige Einflüsse, die dieses Werk auf die abendländische Astronomie des Mittelalters ausgeübt hat, jedenfalls dieser Bearbeitung des spanisch-arabischen Astronomen zu verdanken sein, denn das ursprüngliche Werk ist sehr wahrscheinlich dem christlichen Abendlande nie bekannt geworden.\par
Bevor wir auf die Besprechung der Manuskripte eintreten, die dieser Ausgabe zu Grunde liegen, wird es wohl am Platze sein, einige kurze biographische Notizen über die arabischen Gelehrten beizufügen, die hier in erster Linie in Frage kommen; für weiteres Material verweise ich auf meine oben (p. VII) zitierte Arbeit.\par
1. \Name{Muḥammed b. Mūsā al-Khwārizmī} (auch \Name{al-Khuwārizmī} geschrieben) \Name{Abū ʿAbdallāh}\PrNote{1}{VIII}{Als sein Beiname (\emph{Kunya}) wird auch \emph{Abū Djaʿfar} genannt, doch halte ich \emph{Abū ʿAbdallāh} für den richtigen, der erstere ist wahrscheinlich aus einer Verwechslung unseres Astronomen mit dem etwas später lebenden \Name{Muh. b. Mūsā b. Shākir} (gest. 873), der diesen Beinamen hatte, entstanden.}, gehörte zu den Astronomen, die in \Name{Al-Ma’mūns} (reg. als Khalife von 813—833) Diensten standen; er war nach Abstammung ein Perser, sein Geburts- und Todesjahr sind nicht bekannt. Er verfasste im Auftrage \Name{Al-Ma’mūns} einen Auszug aus einem indischen \emph{Siddhānta} (= astronomisches Werk, System), den \Name{Ibrāhīm} (nach Andern \Name{Muh. b. Ibrāhīm}) \Name{al-Fazārī} aus dem Indischen ins Arabische übersetzt hatte, und der bei den Arabern „der \emph{grosse Sindhind}“ genannt wurde, der Auszug hiess dann im Gegensatz dazu „der \emph{kleine Sindhind}“. Ebenso verfasste er astronomische Tafeln (\emph{zīdj}), die sich auf diesen indischen \emph{Siddhānta} stützten, und die in zwei Ausgaben erschienen sein sollen.\PrNote{2}{VIII}{Die Quellen stimmen hier nicht ganz überein, nach andern wäre es auch möglich, dass diese Tafeln selbst der Auszug aus dem grossen \emph{Sindhind} gewesen wären, diese Frage ist nicht mehr zu entscheiden.} Er bestimmte darin die mittlern Örter der Planeten nach der persischen \emph{Aera} \Name{Yezdegirds} und nach dem Meridian von \emph{Arin} (vergl. Kommentar). Diese Tafeln sind also nicht mehr vorhanden, dagegen ihre Umarbeitung durch \Name{Maslama al-Madjrīṭī} in der lateinischen Übersetzung des \Name{Athelhard von Bath}. — Ferner verfasste er ein Buch über die \emph{indische Rechnungsweise}, arabisch ebenfalls nicht mehr vorhanden, in lateinischer Übersetzung (Übersetzer nicht festgestellt) herausgegeben von B. \Name{Boncompagni}\PrNote{3}{VIII}{\emph{Trattati d’aritmetica}, I, Roma, 1857.}; ein solches über die \emph{Algebra} (\emph{fī’l-djebr wa’l-muḳābala}), ins Lateinische übersetzt von \Name{Gerhard von Cremona} und \Name{Robert von Chester} (\emph{Cestrensis}), arabisch mit englischer Übersetzung herausgegeben von F. \Name{Rosen}\PrNote{4}{VIII}{\emph{Algebra of Mohammed ben Musa, edited and translated} by \Name{Frederic Rosen}, London, 1831.}; eine \emph{Geographie} \Pg{IX}(\emph{ṣūrat al-arḍ}), die eine ziemlich selbständige Bearbeitung der Geographie des \Name{Ptolemäus} darstellt, in Strassburg noch arabisch vorhanden\PrNote{1}{IX}{Vergl. C. A. \Name{Nallino}: \emph{Al-Ḫuwārizmī e il suo rifacimento della geografia di Tolomeo}, in den Memorie della Reale Accademia dei Lincei (Classe di scienze morali, storiche e filologiche), Serie 5, Vol. II., P. I., Roma, 1894.}; eine \emph{Chronik} (\emph{kitāb alta’rīkh}), und noch drei Schriften über Sonnenuhren und Astrolabien, die alle nicht mehr vorhanden sind. Die „indische Rechenkunst“ und die „Algebra“ sind die Werke, denen man hauptsächlich die erste Bekanntschaft mit diesen Disziplinen im christlichen Abendlande zu verdanken hat; vielleicht, wir können dies nicht mit Sicherheit behaupten, bildeten auch seine astronomischen Tafeln in der Bearbeitung \Name{Maslamas} die Grundlage für die späteren astronomischen Arbeiten im westarabischen und christlichen Mittelalter.\par
2. \Name{Maslama b. Aḥmed al-Madjrīṭī, Abū’l-Ḳāsim}, aus Cordova, lebte zur Zeit \Name{Ḥakems} II. (961—976) und \Name{Hishāms} II. (976—1013) und starb 1007/08. Er war zu seiner Zeit der bedeutendste Mathematiker und Astronom des arabischen Spaniens, seine Hauptwerke sind: Über das \emph{kaufmännische} oder \emph{Geschäfts-Rechnen} (\emph{al-muʿāmalāt}), weder arabisch noch in Übersetzung vorhanden; über \emph{Konstruktion} \emph{und Gebrauch des Astrolabiums}, arabisch noch vorhanden im Escurial; Übersetzung und Kommentar des \emph{Planisphärium} des \Name{Ptolemäus}, ins Lateinische übersetzt von \Name{Hermannus Dalmata}, gedruckt zu Basel 1536 und Venedig 1558; ein \emph{Auszug} aus den \emph{Tafeln} \Name{Al-Battānīs}, nicht mehr vorhanden; die \emph{Umarbeitung der Tafeln} \Name{Al-Khwārizmīs}, nur noch in der lateinischen Übersetzung des \Name{Athelhard von} \Name{Bath} vorhanden, die wir hier der Öffentlichkeit übergeben.\par
Wir geben hier auch noch die Stelle in wörtlicher Übersetzung wieder, die der spanisch-arabische Historiker \Name{Ibn Ṣāʿid} (gest. 1070 in Toledo)\PrNote{2}{IX}{Vergl. meine oben (p. VII) zitierte Arbeit, p. 106.} über die Bearbeitung der Tafeln \Name{Al-Khwārizmīs} durch \Name{Maslama} uns überliefert hat\PrNote{3}{IX}{Aus der Ausgabe seines Werkes \emph{Ṭabaḳāt al-umam} (= Klassen der Völker) durch L. \Name{Cheikho}, S. J., Beirut 1912, p. 69.}: „Er beschäftigte sich mit der Bearbeitung der Tafeln \Name{Al-Khwārizmīs}; er wandelte die persische Zeitrechnung derselben in die arabische um, und bestimmte die mittlern Örter der Planeten für den Beginn der \emph{Hidjra}; er fügte zu dem Werke noch weitere schöne Tafeln hinzu, in denen er jedoch ihm (d. h. \Name{Khwārizmī}) genau folgte und nicht auf die Fehler in seinem Werke aufmerksam machte; ich habe auf diesen Umstand hingewiesen in meinem Buche „über die Verbesserung der Bewegung der Planeten und die Belehrung über die Irrtümer der Astronomen“.“\par
Diese Stelle beweist uns also, dass nicht alle Tafeln in dieser Bearbeitung von \Name{Al-Khwārizmī} herstammen; welches aber diejenigen sind, die \Name{Maslama} hinzugefügt hat, ist schwer zu entscheiden, wir haben auf diesen Punkt schon oben aufmerksam gemacht und kommen auf denselben noch im Kommentar zurück. — Mit der Bemerkung, \Name{Maslama} habe die Fehler \Name{Al-Khwārizmīs} nicht bemerkt, oder nicht auf dieselben aufmerksam gemacht, meint er wohl in erster Linie die Nichtbeachtung der Praezession der Aequinoctialpunkte.\par
\Pg{X}Leider ist von den arabischen Texten \Name{Al-Khwārizmīs} sowohl als \Name{Maslamas}, soweit unsre heutige Kenntnis der arabischen Handschriften geht, nichts mehr vorhanden; wir geben freilich die Hoffnung noch nicht auf, dass von der Bearbeitung \Name{Maslamas} noch einmal in spanischen Bibliotheken etwas gefunden werden könnte, ist doch auch erst vor drei Jahren zum ersten mal durch C. H. \Name{Haskins} auf das Vorhandensein einer Handschrift der \Name{Athelhard}’schen Übersetzung in Madrid aufmerksam gemacht worden.\PrNote{1}{X}{\emph{English Historical Review}, July 1911, p. 493—494.}\par
Was die von A. \Name{Björnbo} und mir benutzten Handschriften anbetrifft, so ist eine genaue Beschreibung derselben mir nicht möglich, da mir nur diejenige von \emph{Chartres}, die ich noch einmal kommen lassen musste, vorgelegen hat, von denjenigen von \emph{Oxford} und \emph{Madrid} sind mir nur Photographien der Athelhard’schen Übersetzung zu Gesichte gekommen, die sehr unvollständige Handschrift der \emph{Mazarin}’schen Bibliothek in \emph{Paris} habe ich nie gesehen. Ich muss mich daher darauf beschränken, nach den mir vorliegenden Photographien und nach den Katalogen der \emph{Bibliothèque} \emph{publique} von \emph{Chartres} und der \emph{Bibliothèque Mazarine}\PrNote{2}{X}{Beide im Jahre 1890 zu Paris erschienen.} in \emph{Paris} einige wenige Notizen über diese Handschriften zu geben.\par
Die Manuskripte von \emph{Chartres}, Bibliothèque publique, (C) und \emph{Oxford}, Bodleian Library, (O) sind beide Pergament-Handschriften aus dem 12. Jahrh., nach den Angaben der Verfasser der Kataloge; das erstere ist bezeichnet mit Nr. 214 (173)\PrNote{3}{X}{\emph{Catalogue général des mss. des biblioth. publ. de France}, Départements, Tome XI, p. 109—110.}, das zweite mit Cod. Auct. F. I. 9. Sie sind im allgemeinen gut geschrieben und leicht zu lesen, C etwas besser als O. Der beschriebene Blattraum misst bei C 26/18 cm, bei O (nach den Photographien) im Durchschnitt 15/10 cm. Beide Handschriften sind ziemlich vollständig, doch enthält C mehrere grössere Stellen, die in O fehlen, und auch umgekehrt (s. Text). Unsere Abhandlung bildet in C den Schluss von fol. 41\textsuperscript{r} bis 102\textsuperscript{r}, in O nimmt sie fol. 99\textsuperscript{v} bis 159\textsuperscript{v} ein, fol. 159 ist aber aus Versehen ans Ende verschoben worden, es sollte zwischen 99 und 100 stehen, so dass die Arbeit eigentlich mit fol. 158 abschliesst.\par
C und O enthalten noch einige andere Abhandlungen, von denen ich nur die wichtigsten nennen will: In C befinden sich noch die erste Hälfte der Abhandlung über das Astrolabium von \Name{Hermannus Contractus}, und Fragmente der Geometrie \Name{Gerberts} und des \emph{Liber Embadorum} von \Name{Savasorda} (nach \Name{Chasles}); in O kommen noch vor: der \emph{Computus} \Name{Gerlandi} und der \emph{Abacus} \Name{Bernelini} (\emph{auctore juniore} \emph{Bernhelmo!}).\par
Das Manuskript der Bibliothèque Mazarine in \emph{Paris} (M)\PrNote{4}{X}{\Name{Björnbo} hatte für diese Handschrift den Buchstaben M gewählt; ich wollte in dieser Hinsicht keine Änderungen mehr vornehmen, und habe daher für das Ms. der \emph{Biblioteca Nacional} zu Madrid den Buchstaben N gewählt.}, bezeichnet mit Nr. 3642 (1258)\PrNote{5}{X}{\emph{Catalogue général des mss. des biblioth. publ. de France}, Départements, Tom. III, p. 151– 152.} ist ganz unvollständig; statt 37 Kapitel im Texte enthält es deren nur die ersten 21, und diese bilden die kleinere Hälfte des Textes, und statt c. 120 \Pg{XI}Tafeln hat es deren nur 9. Es ist ebenfalls eine Pergament-Handschrift aus dem 13. Jahrh., der beschriebene Blattraum misst durchschnittlich 30/23 cm. Es haben verschiedene Hände daran gearbeitet, Björnbo hat dies durch die Bezeichnungen M\textsubscript{1}, M\textsubscript{2}, etc. ausgedrückt.\PrNote{1}{XI}{So scheint z. B. die erste Tafel der Gleichung Saturns (Tafel 27) in drei Abschriften von verschiedener Hand (M\textsubscript{1}, M\textsubscript{2}, M\textsubscript{3}) auf fol. 86 u. 87 vorhanden zu sein, die zweite Tafel der Gleichung dieses Planeten (Tafel 28) in zwei Abschriften (M\textsubscript{1} u. M\textsubscript{2}) auf denselben Blättern; die folgenden Tafeln fehlen alle.} Es ist sehr wahrscheinlich, dass M eine unvollständige und sehr flüchtige Abschrift von C sei, da auch fehlerhafte Lesarten meistens übereinstimmen. Unsere Abhandlung nimmt in diesem Ms. fol. 82\textsuperscript{r}—89\textsuperscript{v} ein. Neben ihr befinden sich darin unter anderem noch: \Name{Thebit}, \emph{de iis quae indigent expositione} \emph{antequam legatur Almagesti}, unvollständig; \Name{Jordanus}, \emph{de pondere}; der Traktat, der mit \emph{communis et consuetus} . . . beginnt\PrNote{2}{XI}{Vergl. G. \Name{Eneström}, in der \emph{Biblioth. mathemat.}, 3. Folge, Bd. 8, p. 135 ff.}; \emph{liber alchorismi arithmeticae qui editus est a} \emph{magistro Johanne}.\par
Mit der Handschrift der Biblioteca Nacional in \emph{Madrid} (N), bezeichnet mit Nr. 10016, die A. \Name{Björnbo} leider nicht mehr benutzen konnte, haben wir uns etwas ausführlicher zu beschäftigen, da sie von besonderer historischer Wichtigkeit ist. Sie ist eine Pergament-Handschrift aus dem 13. Jahrh. nach den Angaben des Kataloges, die mir durch die Bemühungen des Herrn \Name{Miguel Asín}, Prof. des Arabischen an der Universität Madrid, dem ich hier öffentlich für seine liebenswürdige Hilfe, besonders auch zur Erlangung von Photographien der Handschrift, meinen verbindlichsten Dank ausspreche, zur Kenntnis gekommen sind. Der beschriebene Blattraum misst nach den Photographien im Text 16/10 cm, in den Tafeln 17/12 cm. Die Handschrift ist sehr schön und gleichmässig geschrieben, und enthält wenig Abkürzungen, die Initialen sind in schwarz, rot und grün ausgeführt, auch die Zahlen der verschiedenen Kolonnen der Tafeln und die Titel derselben wechseln oft (nicht durchweg) in schwarzer, roter und grüner Tinte mit einander ab\PrNote{3}{XI}{Dies wurde für die Photographie der Tafeln zum Verhängnis, die mit grüner und roter Tinte geschriebenen Titel und Zahlen wurden im Bilde so schwach, dass die beste Loupe sogar an einigen Stellen versagt hat.}. Die Handschrift befand sich ursprünglich in der Kathedrale von \emph{Toledo}. Herr Prof. \Name{Asín} bemerkte mir in einem Briefe, dass es wahrscheinlich sei, dass dieselbe aus Italien nach Spanien gekommen sei, weil sie einen Teil der Sammlung des Cardinals \Name{Celada} gebildet habe, die in Italien zusammengestellt worden sei. Wir glauben doch eher, dass sie erst in Spanien in diese Sammlung geraten sei, die wohl in Italien begonnen, aber vielleicht in Spanien fortgesetzt worden sein mag.\par
Auch diese schöne Handschrift ist leider unvollständig, von den 37 Kapiteln des Textes enthält sie nur 1—5, 22 u. 23, 31—37, also noch weniger als M, dafür aber von den c. 125 Tafeln deren 110 (es fehlen nur die Nummern: 4—8, 21, 57\textsuperscript{b}, 59, 59\textsuperscript{a}, 59\textsuperscript{b}, 60, 61, 67, 68, 115, 116).\par
Im ersten Satze (Titel) des Textes im Ms. N führt sich \Name{Rodbertus Cestrensis}, d. i. \Name{Robert von Chester}, mit den Worten \emph{et per rodbertum cestrensem ordine digestus}, \Pg{XII}die in den übrigen drei Handschriften fehlen, als „Ordner“ der Übersetzung des \Name{Athelhard von Bath} ein. Diese ordnende Hand spürt man nun allerdings in verschiedener Hinsicht im Texte, wie wir unten noch sehen werden, nicht aber in der Reihenfolge der Tafeln, da zeigt sich im Ms. N eine arge Unordnung, der wir in C und O nicht begegnen, aber jedenfalls dürfen wir diese nicht \Name{Robert von Chester} in die Schuhe schieben, sondern spätern Abschreibern oder Bindern der Handschrift.\par
L. C. \Name{Karpinski}\PrNote{1}{XII}{\emph{Biblioth. mathem.} 3. Folge, 11. Bd. (1911) p. 127.} betrachtet \Name{Robert von Chester} identisch mit \Name{Robertus} \Name{Ketenensis}, oder \Name{Retinensis} (\Name{Robert von Reading}), der den Korān zuerst ins Lateinische übersetzt (1143) und sich dann, wie er selbst bemerkt\PrNote{2}{XII}{In der Einleitung zu seiner Korān-Übersetzung.}, dem Studium und der Übersetzung astronomisch-astrologischer Werke der Araber zugewandt hat. Bekanntlich existiert von ihm auch eine Übersetzung der \emph{Algebra} \Name{Al-Khwārizmīs}\PrNote{3}{XII}{\emph{Biblioth. mathem.} ibid. p. 125—131.}. — Es ist schade, dass das Resultat dieser ordnenden Hand \Name{Robert von Chesters} uns leider wieder ungeordnet und unvollständig zugekommen ist.\par
Unsere Abhandlung nimmt in der Handschrift N fol. 8\textsuperscript{r}—68\textsuperscript{v} ein. Ausserdem finden sich in diesem Codex noch eine Reihe von meist anonymen Texten und Tafeln mit astronomischem und astrologischem Inhalt, von denen uns nur die unmittelbar nach unserer Abhandlung folgenden (fol. 69—84, d. h. bis zum Schluss) interessieren; es sind Tafeln über verschiedene astronomische Gebiete, besonders über Finsternisse, verfasst von dem Engländer \Name{Roger von Hereford} (c. 1150—1220)\PrNote{4}{XII}{Vergl. meine Abhandlung: \emph{Die Mathematik auf den Universitäten des Mittelalters}, p. 21 (Wissenschaftl. Beilage zum Programm der Kantonsschule in Zürich, 1887).} für die Breite und Länge dieses Ortes, die zu 52° bezw. 24° angegeben werden. So heisst es z. B. fol. 71: \emph{Sunt autem hae tabulae compositae super Herefordiam a magistro} \Name{Rogerio Herefordensi}, \emph{sicut et praemissa tabula de eclipsi solis et regulae praescriptae. Est autem longitudo Herefordiae ab occidente arcus XXIV graduum, latitudo} \emph{vero LII}\PrNote{5}{XII}{An einer andern Stelle ist die Breite zu 51° 30′ angegeben.}. — Fol. 73 folgt: \emph{Tabula medii motus solis super mediam noctem Herefordiae} \emph{secundum annos domini}. — Diese Tafeln können als Ergänzungen der Übersetzung \Name{Athelhards} aufgefasst werden, denn gerade diese Partie des Werkes über die Finsternisse lässt zu wünschen übrig, indem die Tafeln der \emph{Ascensiones obliquae} für \emph{Cordova} fehlen; dieses hat nun wohl \Name{Roger von Hereford} nachgeholt, aber nicht für Cordova, sondern für seinen Heimatsort.\par
In welcher Beziehung stehen nun diese Handschriften zu einander? Wie ich oben schon erwähnt habe, ist M höchst wahrscheinlich eine flüchtige Abschrift von C. Was N anbetrifft, so sind wir der Ansicht, \Name{Robert von Chester} habe sowohl C als O, bezw. ihre Archetypen, vor sich gehabt; im Texte folgt er fast wörtlich C, nur wenige Abweichungen kommen vor; in den Zahlen der Tafeln folgt er bald der Lesart von C, bald der von O, doch ist das erste häufiger. Die verbessernde Hand \Name{Roberts} zeigt sich vor allem darin, dass er die vielen arabischen Wörter, die C und O unübersetzt oder neben der Übersetzung beibehalten haben, mit ganz wenigen Ausnahmen durch \Pg{XIII}lateinische ersetzt hat; so hat er für \emph{dakaicae} stets \emph{minuta}, für \emph{eltheniae secunda}, für \emph{elwacat medius cursus}, für \emph{tadil coaequatio} (nicht \emph{aequatio}), für \emph{elgeib sinus}, für \emph{elfelek} \emph{elmustakim circulus aequatorialis} oder \emph{aequinoctialis}, etc.\par
Am schwierigsten ist das Verhältnis von C zu O und die Beziehung beider zum Autographen \Name{Athelhards} zu erklären. \Name{Björnbo}, der hierüber keine schriftlichen Angaben hinterlassen hat, war nach einer brieflichen Mitteilung von Herrn Prof. \Name{Heiberg} in Kopenhagen an mich der Ansicht, „dass nur Abschriften zweier nicht vollendeten Arbeitsexemplare des Übersetzers vorlägen, so dass die Restitution eines Urtextes unmöglich wäre; vielmehr müssten in vielen Fällen beide Texte neben einander gedruckt werden.“ So stark weichen nun doch die beiden Texte C und O nicht von einander ab, dass dies notwendig wäre, \Name{Björnbo} hat selbst nur in einem einzigen Kapitel (Nr. 7) dies getan, und wir sind ihm hierin gefolgt. Darin hat er recht, dass eine Restitution des Urtextes unmöglich ist, und dass sehr wahrscheinlich Text und Tafeln auch in C und O unvollständig sind, wenn auch in geringem Masse. Die Abweichungen sind aber immerhin derart, dass sie nicht vom blossen Abschreiben der einen Handschrift von der andern herrühren können; darum hat sich uns die Vermutung aufgedrängt, der Schreiber von O oder von C, welcher von beiden können wir nicht entscheiden, habe neben der Übersetzung \Name{Athelhards} noch eine andere vor sich gehabt, und habe nun bald aus der einen, bald aus der andern den Text genommen, der ihm als der bessere erschien. In der Tat ist es sehr wahrscheinlich, dass auch \Name{Hermannus Dalmata}, Zeitgenosse und Freund des \Name{Robert v. Chester}, die (von \Name{Maslama} umgeänderten) Tafeln \Name{Al-Khwārizmīs} übersetzt habe. An einer Stelle der Übersetzung des von \Name{Maslama} kommentierten \emph{Planisphärium} des \Name{Ptolemäus}, die lange Zeit fälschlich dem \Name{Rudolf von Brügge} zugeschrieben wurde, sagt \Name{Hermannus}: \emph{Quem locum a Ptolemaeo minus diligenter} \emph{perspectum cum} \Name{Albatene} \emph{miratur et} \Name{Alchoarismus}, \emph{quorum hunc quidem opera} \emph{nostra Latium habet, illius vero commodissima translatio} \Name{Roberti} \emph{mei industria, Latinae} \emph{orationis thesaurum accumulat}\PrNote{1}{XIII}{Vergl. \Name{Wüstenfeld}, \emph{Die Übersetzungen arab. Werke in das Lateinische seit dem 11. Jahrh.}, p. 52 (in Abhandlungen der k. Gesellsch. d. Wissensch. zu Göttingen, histor.-philolog. Kl. XXII, 2, 1877); \Name{Steinschneider}, \emph{Die europäischen Übersetzungen aus dem Arabischen}, A, p. 34 (in Sitzungsberichte der k. Akademie d. Wissensch. in Wien, philos. histor. Kl. CXLIX, 1904); \emph{Al-Battānī}, edid. \Name{Nallino}, I, Praefatio, p. XLIX.}. Sollte damit vielleicht die verschiedene Wiedergabe des arabischen Buchstabens \emph{schīn} in den beiden Mss. C und O durch \emph{sh} (englisch), bezw. \emph{sc} (dalmat.-italien.?) in Zusammenhang stehen? Diese Frage weiter zu verfolgen und wenn möglich zu entscheiden, muss ich den Herren Philologen überlassen. Es tritt dann auch die Frage noch hinzu, ob \Name{Hermannus Dalmata} auch die Übersetzung \Name{Athelhards} zur Vergleichung herbeigezogen habe; als Freund von \Name{Robert v. Chester}, dem „Ordner“ derselben, wird er wohl mit dieser Übersetzung bekannt gewesen sein.\par
Da ich die Photographien des Ms. N aus Madrid erst erhielt (hauptsächlich durch meine Schuld), als der Text und die Tafeln schon fertig für den Druck \Pg{XIV}geschrieben waren, habe ich, um nicht zu viel Korrekturen in den Fussnoten anbringen zu müssen, folgenden Weg eingeschlagen: In den Fällen, wo N mit C übereinstimmt, und diese bilden die Mehrzahl, habe ich das Ms. N meistens gar nicht erwähnt; wo also N in den Fussnoten fehlt, ist seine Lesart gleich derjenigen von C. — Da N ziemlich viel Abweichungen von C und O in den Kolonnen-Titeln aufweist, so habe ich solche für die beiden Hauptgruppen von Tafeln im folgenden zusammengestellt, um sie nicht immer wieder bei jeder Tafel in den Noten angeben zu müssen:\par
In Tafel 9 bis 20, die die mittlere Bewegung der Planeten und des Drachenkopfes der Mondbahn enthalten, hat N\par
\TTab{}{llll}{für & \emph{Medialitas} & stets & \emph{Medius cursus}\\
„ & \emph{plani} & „ & \emph{residui}\\
„ & \emph{Heza} & „ & \emph{Argumentum}\\
„ & \emph{partes horarum} & bisweilen & \emph{minuta horarum}\\}
Die Monatsnamen sind in N fast durchweg (Abweichungen in Klammer) so geschrieben:\par
\TTab{}{l@{\hskip 14mm}l}{\emph{Almuharram} & \emph{Rageb}\\
\emph{Szafar} (\emph{Szaffar, Szaphar}) & \emph{Saaben} (\emph{Szaaben})\\
\emph{Rabbe}\PrMark{1} (\emph{Rabe}) & \emph{Ramadhan} (\emph{Ramadham})\\
\emph{Rabbe}\PrMark{1} (\emph{Rabe}) & \emph{Sewil}\\
\emph{Jumedi}\PrMark{1} & \emph{Dulkidda} (\emph{Dulkadda})\\
\emph{Jumedi}\PrMark{1} & \emph{Dulheigga} (\emph{Dulheiga, Dulhegga})\\}\PrText{1}{XIV}{Ohne die unterscheidenden Nummern I und II.}

In Tafel 22 bis 56 (21 fehlt in N), die die Gleichungen der Sonne, des Mondes und der fünf Planeten enthalten, hat N\par
\TTab{}{llll}{für & \emph{Examinatio} & stets & \emph{Coaequatio}\\
„ & \emph{Catar} (\emph{Semita, Pagina, Via}) & „ & \emph{Linea}\\
„ & \emph{Computatio minuenda} & meistens & \emph{Computatio diminuta}\\
„ & \emph{Computatio augenda} & „ & \emph{Computatio aucta}\\
„ & \emph{Sublimatio examinata} & stets & \emph{Sublimatio definita}\\
„ & \emph{Heza} & „ & \emph{Argumentum}\\}
Das Ms. N enthält nun noch einige grössere Zusätze und Randglossen, die ich nicht gut in die Fussnoten aufnehmen konnte, da sie fast alle eines Kommentars bedürfen; ich gebe sie hier in der Einleitung in der Reihenfolge, wie sie sich im Texte und in den Tafeln vorfinden:\par
1) Auf fol. 8\textsuperscript{r} kommen nach den Worten \emph{omnia quae hic} (in unserm Text p. 2), die den Schluss der ersten Spalte bilden sollten, noch folgende vier Zeilen in gleicher Schrift, die offenbar nicht zu unserm Text, sondern wahrscheinlich zu dem Text von 7\textsuperscript{v} gehören: \emph{Ab aequinoctio usque ad solstitium augmentatio sive diminutio dierum} \emph{et noctium duorum minutorum et XL secundorum computatur}.\par
\Pg{XV}2) Am Schlusse der zweiten Spalte desselben fol. (in unserm Text p. 2) steht nach den Worten \emph{quandoque in hieme interdum in aestate accidat} folgende Tabelle der arabischen Monate ohne Angabe der Zahl der Tage:\par
\TTab{}{ll}{\emph{Almuharram} & . . . . . . . . .\\
\emph{Szaphar} & . . . . . . . . .\\
\emph{Rabbe} & . . . . . . . . .\\
\emph{Rabbe} & . . . . . . . . .\\
\emph{Jumedi} & . . . . . . . . .\\
\emph{Jumedi} & . . . . . . . . .\\
\emph{Rageb} & . . . . . . . . .\\
\emph{Saaben} & . . . . . . . . .\\
\emph{Ramadhan} & . . . . . . . . .\\
\emph{Sewil} & . . . . . . . . .\\
\emph{Dulkidda} & . . . . . . . . .\\
\emph{Dulheiga} & . . . . . . . . .\\}
3) Die Tafel 3, die in den Mss. C und O je eine Seite in Anspruch nimmt, ist in N auf zwei Seiten (9\textsuperscript{r} und 9\textsuperscript{v}) verteilt; es kommen nämlich hier einige Kolonnen hinzu, die in C und O fehlen, die aber in den \emph{Tabulae spuriae}, die \Name{Nallino} der Ausgabe \Name{Al-Battānīs} hinzugefügt hat (II, p. 300—307) vorkommen. Es lassen sich also alle die unechten Tafeln \Name{Al-Battānīs} auf die \Name{Maslama}’sche Bearbeitung der Tafeln \Name{Al-Khwārizmīs} zurückführen, und damit hat sich die Vermutung, die \Name{Nallino} über diese Tafeln ausgesprochen hat (II, p. 308—309: \emph{Haud improbabile est tabulas} \emph{p. 302—307 ex opere Maslamah quoque, ut de p. 300—301 affirmatur, exscriptas esse, etc.}) bewahrheitet. Die in Ms. N hinzukommenden Kolonnen sind folgende:\par
A) Auf fol. 9\textsubscript{r} kommt nach der Kolonne \emph{Anni Alexandri collecti}, die in unserer Tafel 3 die 2. Kol. ist, eine Kolonne mit der Überschrift \emph{Anni iazdeiardi} (\emph{Yezdegirdi}) \emph{post aeram arabum}; diese stimmt mit der Kolonne 4 bei \Name{Al-Battānī} (II, 304), überschrieben: \emph{Anni Persarum sine intercalatione, etc.}, und zwar bis auf die Radix, die dort zu 9\textsuperscript{a}11\textsuperscript{m}9\textsuperscript{d} angegeben wird (s. auch Tafel 1, wo sich auch die unrichtige Radix 9\textsuperscript{a}11\textsuperscript{m}4\textsuperscript{d} findet).\par
B) Auf fol. 9\textsuperscript{v} befindet sich die der vorigen entsprechende Kolonne für die \emph{anni} \emph{plani} oder \emph{residui}, sie steht nach der Kolonne \emph{Anni Alexandri plani}, die in unserer Tafel 3 die 4. Kol. ist; sie stimmt mit der Kolonne 4 bei \Name{Al-Battānī} (II, 305), überschrieben: \emph{Anni singuli Persarum sine intercalatione}, und zwar bis auf die Tage für \emph{annus} 27, wo unsere Tafel 19, \Name{Al-Battānī} aber 18 hat.\par
C) Auf fol. 9\textsuperscript{r} befindet sich unmittelbar nach der Kolonne A für die \emph{Anni iazdeiardi} eine solche für die \emph{Anni Diocletiani completi}, sie stimmt im ganzen mit der Kol. 3 bei \Name{Al-Battānī} (II, 304), überschrieben \emph{Anni Coptorum intercalationem habentes etc.} Bei verschiedenen arabischen Astronomen wurde die \emph{Aera Diocletiani} (Beginn am 29. Aug. 284 n. Chr.) auch \emph{Aera Coptorum} genannt, mit welchem Namen sonst ver\Pg{XVI}schiedene andere Aeren, so die \emph{Aera Nabonassaris}, diejenige \emph{Philippi Aridaei}, und von \Name{Al-Battānī} auch die \emph{Aera Augusti} oder \emph{Alexandrina}, über deren Beginn keine volle Übereinstimmung herrscht, bezeichnet wurden\PrNote{1}{XVI}{Vergl. \emph{Al-Battānī}, ed. \Name{Nallino}, I, 244—245.}. Die Kolonne in N zeigt verschiedene Abweichungen von der bei \Name{Al-Battānī}: Unter a) sollte es heissen 483 statt 488, unter b) 977 statt 997; dann sollten natürlich die vier letzten Zeilen so lauten:\par
\TTab{}{rrrr}{920. & 0. & 25. & \textsuperscript{1}/\textsubscript{4}\\
949. & 1. & 4. & 0\\
978. & 2. & 13. & \textsuperscript{3}/\textsubscript{4}\\
1007. & 4. & 21. & \textsuperscript{1}/\textsubscript{2}\\}
Auch \Name{Al-Battānī} hat 919. 12 statt 920. 0, und die letzte Zeile fehlt bei ihm. Die Zahlen der Kol. \emph{Dies} stimmen mit denen bei \Name{Al-Battānī}, wenn wir die 25 der zweiten Zeile von oben weglassen, und die übrigen Zahlen der Kolonne alle um eine Zeile nach oben rücken, bis auf die beiden untersten Zahlen (13 u. 21).\par
{\tabcolsep=4.6pt\TTab{}{rrrr|rrrr|rrrrr}{\multicolumn{4}{c|}{A.} & \multicolumn{4}{c|}{B.} & \multicolumn{5}{c}{C.}\\
Anni & \multicolumn{3}{c|}{Anni iazdeiardi} & Anni & \multicolumn{3}{c|}{Anni iezdeiardi} & Anni & \multicolumn{4}{c}{Anni diocletiani}\\
collecti & \multicolumn{3}{c|}{post aeram arabum} & residui & \multicolumn{3}{c|}{} & collecti & \multicolumn{4}{c}{completi}\\
 & Anni & Menses & Dies &  & Anni & Menses & Dies &  & Anni & Menses & Dies & Partes\\
Radix & 9 & 11 & 4 & 1 & 0 & 11 & 24 & Radix & 337 & 10 & 19 & \textsuperscript{3}/\textsubscript{4}\\
30 & 19 & 2 & 12 & 2 & 1 & 11 & 14 & 30 & 366 & 11 & 25 & \textsuperscript{1}/\textsubscript{2}\\
60 & 48 & 3 & 28 & 3 & 2 & 11 & 3 & 60 & 396 & 1 & 28 & 0\\
90 & 77 & 5 & 14 & 4 & 3 & 10 & 22 & 90 & 425 & 2 & 2 & \textsuperscript{3}/\textsubscript{4}\\
120 & 106 & 7 & 0 & 5 & 4 & 10 & 12 & 120 & 454 & 3 & 10 & \textsuperscript{1}/\textsubscript{2}\\
150 & 135 & 8 & 16 & 6 & 5 & 10 & 1 & 150 & 488\textsuperscript{a}) & 4 & 19 & \textsuperscript{1}/\textsubscript{4}\\
180 & 164 & 10 & 2 & 7 & 6 & 9 & 21 & 180 & 512 & 6 & 28 & 0\\
210 & 193 & 11 & 18 & 8 & 7 & 9 & 10 & 210 & 541 & 7 & 7 & \textsuperscript{3}/\textsubscript{4}\\
240 & 223 & 0 & 29 & 9 & 8 & 8 & 29 & 240 & 570 & 8 & 15 & \textsuperscript{1}/\textsubscript{2}\\
270 & 252 & 2 & 15 & 10 & 9 & 8 & 19 & 270 & 599 & 10 & 24 & \textsuperscript{1}/\textsubscript{4}\\
300 & 281 & 4 & 1 & 11 & 10 & 8 & 8 & 300 & 628 & 11 & 3 & 0\\
330 & 310 & 5 & 17 & 12 & 11 & 7 & 27 & 330 & 658 & 0 & 12 & \textsuperscript{1}/\textsubscript{2}\\
360 & 339 & 7 & 3 & 13 & 12 & 7 & 17 & 360 & 687 & 1 & 15 & \textsuperscript{1}/\textsubscript{4}\\
390 & 368 & 8 & 19 & 14 & 13 & 7 & 6 & 390 & 716 & 3 & 24 & 0\\
420 & 397 & 10 & 5 & 15 & 14 & 6 & 25 & 420 & 745 & 4 & 3 & \textsuperscript{3}/\textsubscript{4}\\
450 & 426 & 11 & 21 & 16 & 15 & 6 & 15 & 450 & 774 & 5 & 11 & \textsuperscript{1}/\textsubscript{2}\\
480 & 456 & 1 & 2 & 17 & 16 & 6 & 4 & 480 & 803 & 6 & 20 & \textsuperscript{1}/\textsubscript{4}\\
510 & 485 & 2 & 18 & 18 & 17 & 5 & 24 & 510 & 832 & 8 & 28 & 0\\
540 & 514 & 4 & 4 & 19 & 18 & 5 & 13 & 540 & 861 & 9 & 8 & \textsuperscript{3}/\textsubscript{4}\\
570 & 543 & 5 & 20 & 20 & 19 & 5 & 2 & 570 & 890 & 10 & 16 & \textsuperscript{1}/\textsubscript{2}\\
600 & 572 & 7 & 6 & 21 & 20 & 4 & 22 & 600 & 919 & 12 & 25 & \textsuperscript{1}/\textsubscript{4}\\
630 & 601 & 8 & 22 & 22 & 21 & 4 & 11 & 630 & 948 & 13 & 4 & 0\\
660 & 630 & 10 & 8 & 23 & 22 & 4 & 0 & 660 & 997\textsuperscript{b}) & 14 & 13 & \textsuperscript{3}/\textsubscript{4}\\
690 & 659 & 11 & 24 & 24 & 23 & 3 & 20 & 690 & 1006 & 16 & 21 & \textsuperscript{1}/\textsubscript{2}\\
 &  &  &  & 25 & 24 & 3 & 9 &  &  &  &  & \\
 &  &  &  & 26 & 25 & 2 & 29 &  &  &  &  & \\
 &  &  &  & 27 & 26 & 2 & 19 &  &  &  &  & \\
 &  &  &  & 28 & 27 & 2 & 7 &  &  &  &  & \\
 &  &  &  & 29 & 28 & 1 & 27 &  &  &  &  & \\
 &  &  &  & 30 & 29 & 1 & 16 &  &  &  &  & \\}}
\Pg{XVII}4) Am Fusse von fol. 9\textsuperscript{r} findet sich eine kleine Tafel, die die Verwandlung der \emph{arabischen} Jahre in die \emph{christlichen} ermöglicht, aber nur für die \emph{anni collecti} von 30 bis 660; sie ist also unvollständig, vielleicht ist sie ein Überrest der im Kommentar p. 36 erwähnten, in den übrigen Handschriften fehlenden Tafel, sie ist allerdings nur ein Scholium einer spätern Hand, ich gebe sie hier aber ebenfalls:\par
\TTab{}{rrrrrr}{Notae & Anni arab. & Anni dom. collecti & Menses & Dies & Fract.\\
5 & 30 & 650 & 7 & 23 & 3\\
4 & 60 & 679 & 9 & 2 & 2\\
1 & 90 & 708 & 10 & 11 & 1\\
5 & 120 & 737 & 11 & 20 & 0\\
4 & 150 & 767 & 0 & 28 & 2\\
2 & 180 & 796 & 2 & 2 & 1\\
7 & 210 & 825 & 3 & 11 & 0\\
5 & 240 & 824\textsuperscript{a}) & 4 & 29 & 3\\
4 & 270 & 883 & 5 & 28 & 2\\
1 & 300 & 912 & 7 & 7 & 1\\
5 & 330 & 941 & 8 & 16 & 0\\
4 & 360 & 970 & 9 & 24 & 3\\
2 & 390 & 999 & 11 & 3 & 2\\
7 & 420 & 1029 & 0 & 7 & 0\\
5 & 450 & 1058 & 1 & 15 & 3\\
3 & 480 & 1087 & 2 & 24 & 2\\
1 & 510 & 1116 & 4 & 3 & 1\\
5 & 540 & 1145 & 5 & 12 & 0\\
4 & 570 & 1174 & 6 & 20 & 3\\
2 & 600 & 1203 & 7 & 29 & 2?\\
7 & 630 & 1232 & 9 & 7 & 1\\
5 & 660 & 1261 & 10 & 17 & 0\\
 & 690 & 1290 & 11 & 25 & 3\\
 & 720 & 1320 & 1 & 4 & 2\\
 & 750 & 1349 & 2 & 13 & 1\\}
Zu dieser Tafel haben wir zu bemerken: Unter a) sollte es heissen 854; die Zahlen der letzten Kolonne bedeuten „Viertel“; die Zahlen der Kolonne \emph{Dies} sind öfters fehlerhaft, man kann sie nach den heutigen Tafeln leicht verbessern; auch die \emph{Fractiones} stimmen nicht durchweg. Die letzten drei Zeilen für die Jahre 690, 720 u. 750 sind von einer neuern Hand hinzugefügt, und zwar in arabischen Ziffern, die mir diejenigen des 14. bis 15. Jahrhunderts zu sein scheinen\PrNote{1}{XVII}{Die Ziffern der 2., 4. u. 6. Kolonne waren für mich wegen zu schwacher photographischer Abbildung unlesbar, ich verdanke eine Abschrift derselben aus dem Original Herrn \Name{Gonzalez}, Archivar in Madrid, einem Schüler von Herrn Prof. \Name{Asín}, aufs beste.}.\par
5) Am Rande von fol. 9\textsuperscript{r} steht folgende Note von 2. Hand: \emph{Era (Aera) quoque} (?) \emph{cesaris augusti tempore posita est: dicta autem era ex quo omnis orbis es (aes) reddere} \emph{professus est reipublicae. Era secundum ysidorum adcescit (sic!) — Bissextus autem} \Pg{XVIII}\emph{accescitur}\PrNote{1}{XVIII}{Wohl für \emph{accersitur} = \emph{arcessitur} (= herholen, hernehmen).} \emph{a sexto. Nonas marcii usque ad diem pridie kalendarum ianuarii apponitur} \emph{in cursu lunae} (?)\par
Die Worte \emph{dicta autem era ex quo . . . reipublicae} sind in der Tat ein Zitat aus \Name{Isidor v. Sevilla}, das auch von L. \Name{Ideler} in seinen Versuchen, das Wort \emph{aera} zu erklären, angeführt wird\PrNote{2}{XVIII}{\emph{Handbuch der mathem. u. technischen Chronologie}, Berlin 1825—26, II, 426—430.}. Die Erklärung von \emph{bissextus} ist kaum zu verstehen, und wohl auch unrichtig aufgefasst vom Schreiber. Bekanntlich kommt es davon her, dass man in Schaltjahren \emph{zwei mal} gesagt hat: \emph{Sextus ante Kalendas Martii}, also den 24. Februar \emph{zwei mal} gezählt hat. Der Schreiber nimmt statt der \emph{Kalendae Martii} die \emph{Nonae Martii}, und meint dann wohl mit dem folgenden, dass der Schalttag an verschiedenen Stellen eingeschaltet worden sei, sogar auch am Ende des Monats Dezember, was, wie wir unten sehen werden, in der sog. spanischen Aera der Fall war. — Was mit den Worten \emph{in cursu lunae} gesagt werden will, verstehen wir nicht.\par
6) Auf fol. 11\textsuperscript{v} ist zu den Worten \emph{ideo quotiens duodecim menses in annum reducimus, totiens ab ipsa reductionis summa} (in unserm Text p. 6) folgende Randnote von 2. Hand beigefügt: \emph{id est a mensibus et diebus residuis ex quibus fit annus qui} \emph{aliis annis adiicitur; non enim complebitur annus ex XII mensibus XXX dierum nisi} \emph{addatur V dies et quarta; menses enim tantum XXX dierum hic dantur} (?), \emph{unde erit eis} \emph{quandoque addendum quandoque subtrahendum ut vere romani menses habeantur.}\par
7) Am untern Rand von fol. 18\textsuperscript{v} (Tafel 15) findet sich folgende Note: \emph{Adiectiones} \emph{Veneris et Mercurii sunt adiectio solis; hae autem adiectiones omnes iuxta civitatem Londoniae in hoc libro computantur et mediis cursibus planetarum adiciuntur} (sic). — Hiermit will der Verfasser dieser Note, und dies ist ohne Zweifel \Name{Robert von Chester}\PrNote{3}{XVIII}{Denn dieser hat nach dem Zeugnis des \Name{Hermannus Dalmata} das Werk \Name{Al-Battānīs} ins Lateinische übersetzt, und soll auch die Tafeln desselben für den Meridian von London umgerechnet haben. Vergl. oben p. XIII, und \Name{Al-Battānī}, ed. \Name{Nallino} I, \emph{Praefatio}, XXXIV–XXXV, wo aber noch \Name{Rudolphus Brugensis} statt \Name{Hermannus Dalmata} steht.}, sagen, dass die mittlern Längen von Venus und Merkur die gleichen seien wie die der Sonne, und dass er für diese und die drei obern Planeten die \emph{adiectiones} für den Meridian von London berechnet habe. Unter diesen \emph{adiectiones} ist folgendes zu verstehen: Die nach den Tafeln 9—20 für Sonne, Mond und die Planeten berechneten mittlern Längen gelten für den Meridian von \emph{Arin} (\emph{Udjain}), für London muss der mittlern Länge jedes dieser Himmelskörper eine bestimmte Grösse beigefügt werden, und zwar die mittlere Bewegung (\emph{motus medius}) desselben für c. 5\textsuperscript{h} (denn Udjain ist c. 75° östlich von London), diese zu addierende Grösse nennt \Name{Robert von Chester} \emph{adiectio}. — Er hat nun diese \emph{adiectiones} an verschiedenen Stellen angegeben (jeweilen am untern Rand des Blattes) und zwar: für Saturn auf fol. 24\textsuperscript{v} (Tafel 9) zu 18″, für Jupiter auf fol. 28\textsuperscript{v} (Tafel 11) zu 45″, für Mars auf fol. 14\textsuperscript{v} (Tafel 13) zu 4′ 49″, für den Drachenkopf auf fol. 23\textsuperscript{v} (Tafel 19) zu 30″; die Tafeln für die mittlere Bewegung der Sonne und des Mondes fehlen in N. Diese Zahlen stimmen aber nicht mit unsern Tafeln für einen Zeitunterschied von 5\textsuperscript{h}, \Name{Robert von Chester} scheint diesen nicht ganz 4\textsuperscript{h} angenommen zu haben, die angenähert richtigen Zahlen \Pg{XIX}sind nach den Tafeln 10, 12, 14 u. 20: Saturn 25″, Jupiter 1′ 2″, Mars 6′ 33″, Drachenkopf 40″ (für die Sonne 12′ 19″, für den Mond 2° 44′ 42″).\par
8) Auf fol. 23\textsuperscript{v} (Tafel 19) fügt N in der linken Ecke unten folgende in den Sekunden und teilweise auch in den Minuten von den unmittelbar oberhalb stehenden Daten der \emph{Medialitas draconis} abweichende Zahlen hinzu:\par
\TTab{}{rrrrr}{collecti & medio die Cordubae &  &  & \\
360 & 5 & 5 & 20 & 42\\
390 & 11 & 28 & 48 & 24\\
420 & 6 & 22 & 16 & 50?\\
450 & 1 & 15 & 43 & 49\\
480 & 8 & 9 & 11 & 32\\
510 & 3 & 2 & 39 & 14\\
540 & 9 & 26 & 6 & 57\\
570 & 4 & 19 & 34 & 39\\}
9) Auf fol. 24\textsuperscript{r} (Tafel 20) hat N in der letzten Kolonne (die Tertien lässt es weg) folgende Zahlen für die Sekunden: 0, 0, 0, 0, 1, 1, 1, 1, 2, 2, 2, 3, 3, 3, 4, 4, 4, 4, 5, 5, 5, 6, 6, 6, 6, 7, 7, 7, 8, 8. Man sieht, dass verschiedene dieser Zahlen, auch wenn die abgeworfenen Tertien berücksichtigt werden, nicht mit denen der Mss. C u. O übereinstimmen.\par
10) Auf fol. 42\textsuperscript{r} ist nach den Worten: \emph{Sed et aequalibus idem e contrario addendo} \emph{inaequales fient} (in unserm Text p. 25) von 2. Hand hinzugefügt: \emph{Verus dies naturalis} \emph{medius est XXIIII horarum, id est revolutio CCCLX graduum et LIX min. et V sec. Unde} (od. \emph{una}) \emph{hora est XV grad. et II. min. et XXVIII sec. Sed quoniam gradus aequinoctialis} \emph{lineae, secundum quam haec determinata} (?) \emph{sunt, et zodiaci in quo sol movetur, non} \emph{similiter transeunt meridianam lineam, sed et sol aliquando citius aliquando tardius} \emph{contra celum movetur, necesse est ergo naturali diei medio aliquando addi, aliquando} \emph{subtrahi. Attamen haec tabula sic facta est, quod semper subtrahitur a die media, sed} \emph{aliquando sequenti die maius aliquando minus quam priori. Sed quando maius tunc} \emph{ille dies aequatus a meridiana linea in meridianam erit minor die media, si autem minus} \emph{tunc necesse est esse maiorem; maior enim subtractio minuit de medio, minor vero subtractio de medio et aequali residuum relinquit maius quam faceret subtractio maior.} \emph{Exempli gratia: si hodie a revolutione sperae}\PrNote{1}{XIX}{\emph{revolutio sperae} = 360°.} \emph{et LIX min. et VIII sec. subtraherentur} \emph{II min. et VIII sec., et in sequenti die III min. et VIII sec., esset tunc dies aequatus} \emph{revolutio sperae et LVIII min., quod est minus die medio; item si priori die III min. et} \emph{VIII sec. subtraherentur et sequenti die tantum II min. et VIII sec., erit dies aequatus} \emph{revolutio sperae et LX min., quod est maius die medio.}\par
11) In den Tafeln der Konjunktion und Opposition von Sonne und Mond für die \emph{anni collecti} (fol. 42\textsuperscript{v} u. 43\textsuperscript{r}, Tafeln 69 u. 70) führt N noch die Daten für die Jahre \Pg{XX}541 und 571 an, die in C und O fehlen; die erstern scheinen von gleicher Hand zu sein, wie die vorhergehenden, die letztern von einer andern Hand. Da die Tafel stets von jedermann fortgesetzt werden kann, so verzichten wir auf die Wiedergabe dieser Zeilen.\par
12) Auf fol. 47\textsuperscript{v} (in unserm Text p. 29) ist nach den Worten \emph{erit et ipsa meridionalis} von 2. Hand (?) hinzugefügt: \emph{Haec circa meridiem, alibi autem: Inventa vera} \emph{lunae latitudine nadair}\PrNote{1}{XX}{Wahrscheinlich \emph{nadir}.} \emph{gradus coniunctionis ponatur in astrolabio super horam coniunctiones et videatur quot gradibus distet gradus coniunctionis a centro minimi circuli} \emph{almucantarat, et si fuit vera lunae latitudo septemtrionalis, auferatur ab illis gradibus,} \emph{si meridiana, addatur; et per id fiat introitus in tabulas latitudinis per aspectum.}\par
13) Auf fol. 49\textsuperscript{r} (in unserm Text p. 29) ist nach den Worten: \emph{horas coniunctionis} \emph{quaesitae ponet} von 2. Hand hinzugefügt: \emph{Introitus harum tabularum hic est: primo} \emph{videatur coniunctionis distantia solis et lunae a capite vel cauda et si fuerit luna in} \emph{longiori longitudine sui brevis circuli}\PrNote{2}{XX}{\emph{brevis circuli} = \emph{epicycli}.} \emph{intretur in tabulas priores, aliter in posteriores} \emph{et sumatur de digitis quod opponitur distantiae praedictae. Exinde sumatur diversitas} \emph{aspectus lunae et videatur quot digitis ipsa aequipolleat. Et si fuerit luna tunc septemtrionalis a sole addantur illi digiti super inventos digitos in tabula, si meridiana, demantur} \emph{si poterit, aliter enim non erit eclipsis; et sic inventum erit quantitas eclipsis. Et tunc} \emph{cum illo invento in tabula sumantur minuta casus in eius directo et erit mora usque ad} \emph{mediam eclipsim. In diversitate aspectus quot fuerint digiti sic inveniatur: Per tabulas} \emph{elbut inveniatur quantitas solaris corporis et dividatur in XII aequas partes quia semper} \emph{duodecima diametri solis digitus dicitur. Videatur quotiens eius duodecima in diversitate} \emph{aspectus contineatur, et tot fient ex ea digiti. Si ergo inventum fuerit plus XII digitis} \emph{et XLVIII min. in longitudine propiori vel plus X et XLVIII min. in longiori, et luna} \emph{fuerit septemtrionalis a sole, auferantur praedicti digiti de invento et residuum clarum} \emph{in sole relinquitur. Si vero luna fuerit meridiana et inventum secundum se obscurabit} \emph{de sole, haec secundum eos quibus sol semper meridianus est; quia cum fuerit septemtrionalis contra operari oportebit.}\par
Hierauf folgt von 3. Hand: \emph{Sed et in maiori elongatione ante caudam vel post} \emph{caput, quia usque ad XXIII gradus fit solis eclipsis. Et tunc sciatur vera lunae latitudo} \emph{et diversitas aspectus latitudinis eius; et auferatur minus de maiori, et per residuum erit} \emph{quantitas scita eclipsis, cuius digiti per solis et residui quantitatem, ut praedictum est,} \emph{investigentur, et per eos mora in tabula. Iungantur autem medietates}\PrNote{3}{XX}{Im Text \emph{mediates}.} \emph{diametrorum} \emph{solis et lunae, et si residuum praedictum fuerit eis aequale vel maius, non erit eclipsis,} \emph{si nichilum fuerit residuum, totalis, si vero residuum minus fuerit, erit eclipsis partialis.}\par
Wir haben im Kommentar zu Kap. 35 bemerkt, dass dieses sehr kurz und jedenfalls unvollständig sei. Dies scheint auch der Verfasser des ersten der obigen Zusätze gefühlt zu haben, und glaubte daher, eine bessere, verständlichere Darstellung der Bestimmung einer Sonnenfinsternis geben zu müssen. Allein seine Regel ist, \Pg{XXI}wenn man sie mit derjenigen \Name{Al-Battānīs} vergleicht, wohl auch nicht richtig, zum mindesten ebenfalls unvollständig, was eine spätere Hand veranlasst hat, eine zweite Berichtigung hinzuzufügen.\par
Im Text und in den Tafeln kommen einige ganz verdorbene \emph{arabische} Wörter und Sätze vor, die ich an dieser Stelle zu erklären versuchen möchte, da ich dieselben im Glossar nicht gut unter einem bestimmten Stichwort unterbringen konnte. Wie sie in das Werk gekommen sind, ist mit Ausnahme der persischen Namen für die Planeten schwer zu entscheiden, mir scheinen sie blosse Spielereien des Übersetzers, oder eines Abschreibers zu sein; es ist kaum anzunehmen, dass sie von \Name{Maslama} \Name{al-Madjrīṭī}, oder gar von \Name{Al-Khwārizmī} herstammen. Für die freundliche Hilfe, die mir bei den schwierigen Stellen die Herren Proff. \Name{Nallino} in Palermo und \Name{Seybold} in Tübingen geleistet haben, spreche ich ihnen auch an dieser Stelle meinen verbindlichen Dank aus.\par
Im Ms. O steht auf fol. 103\textsuperscript{v} (Tafel 7) folgende Note am obern Rand: \emph{kulelach.} \emph{vveli. kemithl. elhileli. fikemelen. wanuczeni.} Dies soll wohl heissen: \emph{kull al-aḥwāli} \emph{kamithl al-hilāli fī kamālin wanuḳṣānin,} und bedeutet frei übersetzt: Alle Veränderungen (des Lebens, der Natur) verhalten sich wie der Mond, (sie äussern sich) in einer Zunahme (bis zur Vollständigkeit), und in einer (darauf folgenden) Abnahme.\par
In demselben Ms. steht auf fol. 104\textsuperscript{v} (Tafel 9) über dem Kolonnentitel \emph{Heza Saturni} \emph{supradictum} folgende Note: \emph{Nota quod hoc argumentum felek eltedewir servit. bifelek} \emph{eltedewir lieztekim asmir.} — \emph{Felek eltedewir} = \emph{falak al-tadwīr} ist der \emph{Epizykel} der Planeten; \emph{lieztekim asmir} könnte, wie \Name{Nallino} vermutet, heissen: \emph{liyastakīm as-sair}, oder \emph{al-masīr}, d. h. dass er den Lauf (des Planeten) bestimme, ordne, reguliere; in der Tat ist der Epizykel zu diesem Zwecke eingeführt worden.\par
In dem gleichen Ms. befindet sich auf fol. 127\textsuperscript{v} (Tafel 55) am obern Rand folgende Note: \emph{Cullel. kavvekib. kumna. fiscerafehu. ille Otari. ahine unxi ademu.} \Name{Nallino} vermutete, das Ganze möchte ein Vers zur Ehre oder Lobpreisung irgend einer hohen Persönlichkeit (eines Fürsten) sein, und sollte lauten: \emph{Kullu’l-kawākibi} \emph{ḳumna fī sharafihi illā ʿOṭārida,} d. h. alle Planeten erhoben sich zu seiner Ehre ausser Merkur; die drei Wörter aber \emph{ahine unxi ademu} blieben ihm unklar. — Bei einem Besuche im Herbst 1913 bei Herrn Prof. \Name{Seybold} in Tübingen legte ich ihm diese Stelle ebenfalls vor, sie erinnerte ihn sofort an einige Ḳorānstellen\PrNote{1}{XXI}{Vergl. die Suren II, 32; VII, 11; XX, 116.}, wo von den Engeln die Rede ist, die alle ausser \emph{Iblīs} (dem Satan) vor \emph{Adam} niederfielen, und er stellte daher die wohl mit Recht begründete Vermutung auf, das \emph{a} von \emph{ahine} sei wohl verdorben aus \emph{d} und gehöre ans Ende von \emph{Otari}, das \emph{x} in \emph{unxi} sei nach spanischer Transskriptionsart als \emph{sh} zu lesen, so dass also die drei letzten Wörter zu lesen wären: \emph{ḥīna unshi’a ādamu}, also der ganze Satz in halb klassischer, halb vulgärer Aussprache: \emph{kull al-kawākib ḳumna fī sharafihi illā ʿOṭārid ḥīna unshi’a} \emph{ādamu}, d. h. alle Planeten erhoben sich zu seiner (Adams) Ehre ausser Merkur, zur Zeit da Adam erschaffen wurde. — Dass hier \emph{Merkur} die Stelle des \emph{Satans} (\emph{Iblīs}) vertritt, hat seinen Grund wohl darin, dass im Mittelalter der griechische \emph{Hermes} mit \Pg{XXII}dem \emph{Hermes Trismegistos} oder \emph{Thoth} der Aegypter identifiziert worden ist, und dieser war der Schutzgott der Alchemisten, Astrologen und Magier. In den Mirakel- und Zauberbüchern des christlichen Mittelalters wird als einer der sieben Fürsten der Unterwelt \emph{Ophiel} genannt; dieses Wort ist sehr wahrscheinlich zusammengesetzt aus dem griech. \emph{ophis} = Schlange, und dem hebr. \emph{el} = Gott, also Schlangengott = \emph{Hermes}; verbunden mit dem \emph{megistos} des Wortes \emph{Trismegistos} wurde \emph{Ophiel} zu \emph{Megistophiel,} und hieraus entstand das verderbte oder absichtlich entstellte \emph{Mephistopheles.} Es ist dies wohl die beste Etymologie für dieses Wort\PrNote{1}{XXII}{Vergl. J. \Name{Goebel} in \emph{Beilage zur Allgem. Zeitung}, 1905, Nr. 195.}.\par
Wieder im Ms. O stehen am obern Rand von fol. 132\textsuperscript{v} (in unserm Text p. 20) die vier Wörter: \emph{eltabeb, helhacib, elhaazem, el-munegim}; das erste, zweite und vierte sind wohl zu lesen: \emph{al-ṭabīb, al-ḥāsib, al-munaddjim}, und bedeuten dann: der Arzt, der Rechner, der Astronom; das dritte weiss ich nicht zu deuten. Was der Schreiber mit diesen Wörtern sagen will, ist mir unklar, vielleicht meint er, dass das folgende Kapitel: \emph{Quot gradibus in qualibet regione quodlibet oriatur signum} für diese Berufsarten von Wichtigkeit sei.\par
Im Ms. C stehen auf fol. 83\textsuperscript{r} (p. 27 unseres Textes) nach den Worten \emph{et accipies} \emph{quod contra invenies} die folgenden: \emph{wakhod mebibelche}; \Name{Nallino} glaubt und wohl mit Recht, das letzte Wort müsse gelesen werden \emph{mekibelche} und dann hiesse der Satz: \emph{wakhudh mā ḳibālahā}\PrNote{2}{XXII}{Für den Leser, dem das Arabische unbekannt ist, bemerken wir, dass die Westaraber das \emph{ā} wie \emph{ē} ausgesprochen haben, und jetzt in Marokko noch so sprechen (\emph{Fēs} für \emph{Fās}).}, d. h. und nimm was ihm (d. h. dem Argument) gegenüber steht; also einfach der arabische Text zu der vorhergehenden Übersetzung \emph{et accipies quod contra invenies.}\par
In den Titeln der Tafeln 27, 33, 39 u. 45 steht in beiden Mss. C u. O jeweilen nach dem \emph{arabischen} Namen des Planeten noch der \emph{persische}, nur auf Tafel 51 fehlt der persische für Merkur. Diejenigen für Saturn (\emph{Keiwen} = \emph{Kaiwān}), Jupiter (\emph{Hormi} = \emph{Hormuz}) und Mars (\emph{Baheram} = \emph{Bahrām}) habe ich wohl erkannt, die für Venus\PrNote{3}{XXII}{Für diesen Planeten hatten die Perser zwei verschiedene Namen.} aber sind so verdorben, dass mir die Deutung nicht gelingen wollte. Auf fol. 122\textsuperscript{v} (Tafel 45) des Ms. O stehen nach dem arabischen Namen für Venus (\emph{elzohara}) folgende Worte: \emph{beied hakht eneid,} auf fol. 65\textsuperscript{r} des Ms. C steht nach demselben arabischen Worte: \emph{bei ed halt eneid.} Ich vermutete wohl im letzten Worte \emph{eneid} den mir bekannten persischen Namen für Venus \emph{nāhīd}, mich störte aber das \emph{e} vor \emph{neid}, ich wusste nämlich nicht, dass der persische Name auch \emph{anāhīd} geschrieben wird; gänzlich unverständlich aber war mir \emph{beied hakht} oder \emph{bei ed halt.} Da führte mich auch wieder das Wissen \Name{Nallinos} in diesen Dingen auf den richtigen Weg: \emph{beied hakht} \emph{eneid} ist verdorben aus \emph{bēdukht anāhīd}; dies sind Namen zweier alter iranischer weiblicher Gottheiten, die später dann auf den Planeten Venus übertragen worden sind. — Es ist sehr wahrscheinlich, dass diese persischen Namen für die Planeten von \Name{Al-Khwārizmī} herstammen, denn \Name{Maslama} wird kaum persisch verstanden haben.\par
\Pg{XXIII}Über die Grundsätze, die mich bei der Wiedergabe des Textes und der Tafeln geleitet haben, muss ich folgendes bemerken:\par
Im Texte sind die Wörter wiedergegeben, wie sie in den Handschriften stehen, mit den Ausnahmen, dass erstens für die Genitiv- und Dativendung der ersten Deklin. Sing. das heutige \emph{ae} statt des mittelalterlichen \emph{e} geschrieben worden ist, zweitens für \emph{u}, wenn es vor einem Vokal steht, also \emph{v} gelesen wird, stets dieser Buchstabe gesetzt worden ist; drittens ist in beiden Mss. für \emph{t} vor \emph{i} und folgendem Vokal oft (nicht immer) \emph{c} gesetzt, wir haben immer \emph{t} geschrieben.\par
Der Text und die Tafeln enthalten nur römische Ziffern, mit Ausnahme einiger Zusätze aus späterer Zeit in O und N. Im Text habe ich die römischen Ziffern beibehalten mit Ausnahme des Zusatzes von späterer Hand zu Kap. 21, der sehr viele und grössere Zahlen enthält und nur in C vorkommt. In den Tafeln habe ich, um den Druck und das Lesen zu erleichtern, alle Ziffern durch arabische ersetzt.\par
Für die Null kommen im Text sowohl als in den Tafeln drei Zeichen vor: C und O haben bald \Gr{τ} (= \emph{teca})\PrNote{1}{XXIII}{Vergl. M. \Name{Curtze}, \emph{Petri Philomeni de Dacia in Algorismum vulgarem Johannis de Sacrobosco Commentarius}, Hauniae 1897, p. 2 u. 26.}, bald \Gr{θ} (= \emph{theta}?), N hat stets \Over{0}\PrNote{2}{XXIII}{\Gr{τ} und \Over{0} befinden sich auch in dem \emph{Prologus N. Ocreati in Helceph ad Adelardum Batensem} \emph{magistrum suum} (herausgeg. von C. \Name{Henry} in den Abhandlungen z. Geschichte der mathem. Wissenschaften III, p. 131 ff.). Ebenso steht im Ms. des Escurial, das \Name{Nallino} zu seiner Ausgabe \Name{Al-}\Name{Battānīs} benutzt hat, in den Tafeln, wenn z. B. Minuten fehlen, dafür das Zeichen \Over{0}.}. Interessant ist, dass in N an verschiedenen Stellen, von denen ich in den Fussnoten einige erwähnt habe, für 38 (einige male auch für 28) geschrieben steht XXX0 (bezw. XX0); um die Zahl in römischen Ziffern nicht zu gross werden zu lassen, wurde also VIII durch 0 ersetzt, es ist dies jedenfalls der Anfangsbuchstabe von \emph{octo}.\par
Was die Tafeln anbetrifft, so weisen alle Handschriften mit Ausnahme von N in den Titeln und Kolonnenüberschriften eine unglaubliche Willkür und Inkonsequenz auf; bald steht sowohl der arabische als auch der lateinische Titel, bald nur der arabische, bald nur der lateinische, bald gar kein Titel. Auch die Kolonnenüberschriften lauten oft verschieden, obgleich sie dasselbe bezeichnen sollen, so steht z. B. im gleichen Ms. in der einen Tafel \emph{menses arabici}, in der andern \emph{menses arabum}, in der einen \emph{in annis collectis}, in der andern bloss \emph{in collectis}, in der einen \emph{via}, in der andern \emph{semita}, in einer dritten \emph{catar} (= \emph{linea}), in der einen \emph{recedentis}, in der andern \emph{descendentis}, u. s. w.; oft sind auch Kolonnentitel ganz weggelassen, besonders in C. Das grösste Durcheinander herrscht in den Bezeichnungen der kleinern Winkelteile: die eine Tafel hat \emph{Min. Sec.}, die andere \emph{Dak.}\PrNote{3}{XXIII}{\textbf{\emph{Dak.}} = \textbf{\emph{Dakaicae}} (v. Gloss. arab.).} \emph{Then.}\PrNote{4}{XXIII}{\textbf{\emph{Then.}} = \textbf{\emph{Theniae}} (v. Gloss. arab.).}, eine dritte \emph{Dak. Sec.}, eine vierte (besonders in C, aber nicht durchweg) \emph{P.}\PrNote{5}{XXIII}{\textbf{\emph{P.}} = \textbf{\emph{Puncta}} für \textbf{\emph{Min.}}} \emph{M.}\PrNote{6}{XXIII}{\textbf{\emph{M.}} = \textbf{\emph{Minuta}} für \emph{Sec.}}, und zwar diese Namen bald so abgekürzt, bald vollständig ausgeschrieben. Nur in der Bezeichnung der Tierkreiszeichen (\emph{Signa}) und Grade (\emph{Gradus}) herrscht Übereinstimmung, nur sind sie \Pg{XXIV}bisweilen mehr, bisweilen weniger abgekürzt. In diesem Punkte habe ich die Sache möglichst vereinfacht und stets Sig. Gr. Min. Sec. geschrieben.\par
Die Festsetzung des Textes und der kritische Apparat sind im grossen und ganzen das Werk \Name{Björnbos}. Dieser Gelehrte war, wie ich aus einem Briefe des Hrn. Prof. \Name{Heiberg} an mich erfahren habe, der Ansicht, dass der Text von C der beste sei, und darum hat er auch diesen im allgemeinen zu Grunde gelegt. Eine nochmalige Vergleichung von C u. O\PrNote{1}{XXIV}{\Name{Björnbo} hat dies auch noch beabsichtigt gehabt, was verschiedene Notizen in seinem Ms. beweisen; leider konnte er aber eine zweite Lesung nicht mehr ausführen, ich war daher öfters genötigt, an seiner Wiedergabe der Lesarten Änderungen vorzunehmen.} hat mir aber gezeigt, dass an verschiedenen Stellen die Lesart von O die treffendere sei (einige male auch die von N), ich habe mir daher erlaubt, in solchen Fällen die bessere Lesart in den Text aufzunehmen. Ist in den Fussnoten die Lesart eines Ms. nicht angegeben, so stimmt sie mit derjenigen des Textes überein.\par
Der Kommentar, der auf den Text folgt, ist ganz meine Arbeit. Ich fragte mich zuerst, ob es wohl nötig wäre, dem Text eine deutsche Übersetzung folgen zu lassen, da der Gegenstand oft sehr kurz und unklar dargelegt ist; allein ich sagte mir, dass damit dem Leser doch nur halb gedient wäre, denn wer mit der alten und mittelalterlichen Astronomie nicht bekannt ist, könnte mit einer blossen Übersetzung nicht viel anfangen, es müsste auch einer solchen ein Kommentar beigegeben werden; darum habe ich auf die Übersetzung verzichtet, und mich mit einem Kommentar begnügt, den ich dadurch nutzbarer zu machen suchte, dass ich zu den hauptsächlichsten astronomischen Problemen, die in diesem Werke behandelt werden, Beispiele gegeben habe, die nach den Regeln des Textes gelöst sind. — Im Kommentar habe ich die Titel der einzelnen Kapitel des Textes ziemlich wörtlich übersetzt; die Kapitel sind behufs bequemer Verweisung nummeriert, was in den Handschriften nicht der Fall ist.\par
Ich muss gestehen, dass dieser Kommentar eine schwierige und mühevolle Arbeit für mich war, und wer die einzelnen Kapitel des Textes durchliest, wird dies wohl auch erklärlich finden. Da hat mir nun die ausgezeichnete Ausgabe \Name{Al-Battānīs} und der Kommentar dazu von C. A. \Name{Nallino} und G. \Name{Schiaparelli}\PrNote{2}{XXIV}{Ich zitiere dieses Werk, das von 1899—1907 in drei Teilen unter dem Titel: \emph{Al-Battānī} \emph{sive Albatenii Opus astronomicum, edit. a} C. A. \Name{Nallino}, in den \emph{Pubblicazioni del R. Osservatorio} \emph{di Brera in Milano}, N. XL, erschienen ist, künftig stets mit \Name{Batt.}, ed. \Name{Nallino}, oder auch nur \Name{Batt.}} die wertvollsten Dienste geleistet, ohne diese Ausgabe wäre mir die Kommentierung des vorliegenden Werkes kaum möglich gewesen; es sind aber trotz dieser Hilfe noch verschiedene Punkte unklar geblieben, zu deren Aufhellung vielleicht, wie ich hoffe, in diesen Fragen bewanderte Gelehrte ihre Unterstützung leihen werden.\par
Ich habe mir erlaubt, im Kommentar für die drei am meisten auftretenden Eigennamen Abkürzungen anzuwenden, da dadurch auch der Druck wesentlich erleichtert wird; so schreibe ich für \Name{Al-Khwārizmī} stets \Name{Kh.}, für \Name{Al-Battānī} \Name{Batt.}, für \Name{Ptolemäus} \Name{Ptol.}\par
\Pg{XXV}Das Werk schliessen zwei Indices ab, ein \emph{arabisches Glossar} und ein allgemeines \emph{Namen- und Sachregister}. Der Grundstock des erstern ist von Dr. R. O. \Name{Besthorn} in Kopenhagen verfasst, dem mit J. L. \Name{Heiberg} zusammen wir die Herausgabe der ältesten arabischen Euklid-Übersetzung verdanken. Verschiedenes ist nachher von mir ergänzt worden, so besonders die richtigen Formen der ägyptischen und persischen Monatsnamen. Die arabischen Namen gebe ich nur in Transskription, zuerst wie sie im Texte stehen, und dann in der richtigen Form; hierbei halte ich mich an die Regeln der \emph{Enzyklopädie des Islām}, die gegenwärtig unter der Leitung von Prof. \Name{Houtsma} in Utrecht u. A. erscheint; für den Leser will ich hier nur anführen, dass \emph{dj} wie \emph{dsch}, \emph{z} wie weiches \emph{s}, \emph{kh} wie alemannisches \emph{ch}, \emph{y} wie \emph{j}, \emph{dh} u. \emph{th} wie weiches u. hartes englisches \emph{th} auszusprechen sind; die übrigen Zeichen bedürfen keiner Erklärung. Die Bedeutung der arabischen Wörter habe ich mit Zustimmung des Hrn. Dr. \Name{Besthorn}, der sie ursprünglich in lateinischer Sprache beigefügt hat, in deutscher Sprache wiedergegeben. — Was die Benützung des Glossars anbetrifft, so mache ich darauf aufmerksam, dass bei allen Wörtern, die mit dem Artikel \emph{al} oder \emph{el} beginnen, dieser wegzulassen ist, man suche also \emph{elmuht} unter \emph{muht}, \emph{eltheniae} unter \emph{theniae}, etc. — Bei sehr häufig wiederkehrenden Wörtern, wie \emph{dakaicae} (= minutae), \emph{theniae} (= secundae) und einigen andern, lasse ich die Verweisung auf die Seiten weg, mit Ausnahme derjenigen, wo ihre Bedeutung erklärt wird.\par
Für beide Indices gilt folgendes: Zahlen ohne vorangehenden Buchstaben bezeichnen die Seitenzahl der Einleitung, des Textes und des Kommentars, solche mit vorangehendem T. die Nummern der Tafeln, N in Klammer bedeutet „Note“.\par
\ChHead{s79}{\Pg{32}KOMMENTAR}{Kommentar}{Kommentar}
\ChHead{s80}{{Einleitung des Textes.}}{Einleitung des Textes.}{Einleitung des Textes}
\LCen{(Text p. 1—2.)}
Das arabische Wort \emph{ezich} = \emph{elzīdj} (gesprochen \emph{ez-zīdj}) ist, wie noch verschiedene andere arabische technische Ausdrücke, nicht übersetzt; es ist ursprünglich ein persisches Wort (\emph{zīg}) und bedeutet die Grundfäden (Zettel) des Zeuges, in die der Weber oder Sticker den Einschlag oder die Stickerei hineinwirkt, dann diesem entsprechend „astronomisches Tafelwerk“. Solche gab es in der arabischen astronomischen Litteratur eine grosse Zahl: Die ältesten waren die nach den indischen \emph{Siddhāntas} (s. Einleitung) verfassten Tafeln von \Name{Ibrāhīm al-Fazārī} und \Name{Yaʿḳūb b. Ṭāriḳ}; dann kommen die beiden Ausgaben des \emph{Sindhind} (arab. Schreibweise des indischen \emph{Siddhānta}) des \Name{Muh. b. Mūsā al-Khwārizmī}, die wahrscheinlich in den Jahren 800—830 n. Chr. verfasst worden sind; hierauf die „erprobten Tafeln“ der Astronomen \Name{Al-}\Name{Ma’mūns} (\Name{Yaḥyā b. Abī Manṣūr}, \Name{Sened b. ʿAlī}, \Name{ʿAbbās b. Saʿīd al-Djauharī} u. a.)\PrNote{1}{32}{Vergl. für diese Astronomen: H. \Name{Suter}, \emph{Die Mathematiker und Astronomen der Araber}, etc., p. 3—14, und unsere Einleitung zu dieser Ausgabe.}. — Es ist möglich, dass die spätere Ausgabe des \emph{Sindhind} von \Name{Kh.} schon etwas beeinflusst gewesen sein mag durch die Beobachtungen der Astronomen \Name{Al-Ma’mūns}, und sich deshalb etwas weiter von den indischen Vorlagen entfernt hat als die erste Ausgabe, und dass wahrscheinlich, wie wir aus dem Inhalt des vorliegenden Werkes schliessen möchten, \Name{Maslama al-Madjrīṭī} (s. Einleitung) diese zweite Ausgabe einer Umarbeitung unterzogen hat. Doch lässt sich selbstverständlich hierüber nichts sicheres sagen, wir stellen nur Vermutungen auf, die uns als berechtigt erscheinen. — Welchen der verschiedenen indischen \emph{Siddhāntas} \Name{Kh.} seinen Tafeln zu Grunde gelegt habe, ist ebenfalls nicht sicher zu entscheiden; bis jetzt hat man es als ziemlich wahrscheinlich betrachtet, dass es der \emph{Brahma-Siddhānta} (verfasst von \Name{Brahmagupta} in der ersten Hälfte des 7. Jahrh. n. Chr.) gewesen sei; wir werden aber weiter unten sehen, dass auch andere \emph{Siddhāntas} in Frage kommen können, besonders der \emph{Sūrya-Siddhānta}. Dies würde dann darauf hindeuten, dass vielleicht \Name{Kh.} auch die persischen „Tafeln des Shāh“ (\emph{zīdj al-shāh}, oder \emph{zīdj al-shahriyār})\PrNote{2}{32}{Vergl. \Name{Batt.}, ed. \Name{Nallino}, I, 218.} zu Rate gezogen hat, die im 2. Jahrh. der \emph{Hidjra} ins Arabische übersetzt worden sind, \Pg{33}und sich wahrscheinlich auf den \emph{Sūrya-Siddhānta} stützten. Besonders der Wert des Apogeums der Sonne und die Art der Berechnung der Gleichungen der Planeten könnten aus diesen persischen Tafeln genommen sein, sagt doch \Name{Ibn al-Ḳifṭī}\PrNote{1}{33}{Vergl. die Ausgabe von \Name{Lippert}, Leipzig, 1903, p. 270—271.} in seiner Biographie \Name{Al-Fazārīs} nach \Name{Ibn al-Adamī}\PrNote{2}{33}{Vergl. H. \Name{Suter}, \emph{Die Mathematiker und Astronomen der Araber}, etc. p. 44.} folgendes: „Er (\Name{Kh.}) stützte sich in seinen Tafeln auf die mittlern Örter des \emph{Sindhind}, wich aber von ihm ab in den Gleichungen (der Planeten) und in der Schiefe (der Ekliptik); er setzte seine Gleichungen fest nach der Methode der \Name{Perser}, und die Deklination der Sonne nach der Methode des \Name{Ptolemäus}.“ Da die letztere Behauptung, wie wir unten sehen werden, richtig ist, so mag wohl auch die erste wahr sein, nachweisen können wir dies nicht, da diese persischen Tafeln nicht mehr vorhanden sind.\par
Nach der Einleitung des Textes beziehen sich die Daten der Tafeln für die mittlern und wahren Örter von Sonne, Mond und Planeten (oder wie die Araber sagen, der sieben Planeten) auf den Meridian von \emph{Arin} (falsche Schreibweise für \emph{Azīn} oder \emph{Uzain}, und dieses wieder die arabische Form für das indische \emph{Udjain}, in Sanskrit \emph{Ujjayini}), im nördlichen Vorder-Indien gelegen, (g. B. 23° 11′, g. L. 75° 52′ Gr.) Was die Zeit anbetrifft, worauf sich die \emph{Radix} der verschiedenen Tafeln jeweilen bezieht, so ist als Anfangszeitpunkt angegeben der Mittag des 1. \emph{Muḥarram} des Jahres 1 der Hidjra (d. i. der 15. Juli 622 n. Chr.); z. B. in Tafel 4 steht als Radix für die Sonne 3\textsuperscript{s} 23° 25′ 48″ (= 113° 25′ 48″), d. h. dies war die mittlere Länge der Sonne am Mittag (astron. Beginn des Tages bei den meisten arab. Astronomen) des 1. \emph{Muḥarram} des Jahres 1 der \emph{Hidjra} für den Meridian von \emph{Arin}. \Name{Maslama al-Madjrīṭī} hat also, wie wir schon in der Einleitung bemerkt haben, die \emph{Aera} \Name{Yezdegirds} (Beginn am 16. Juni 632 n. Chr.), die \Name{Kh.} zu Grunde gelegt hatte, durch die muhammedanische ersetzt, den Meridian von \emph{Arin} aber hat er beibehalten; dies gilt aber nur für die Tafeln der mittlern und wahren Bewegung der Sonne, des Mondes und der fünf Planeten; wir werden später sehen, dass \Name{Maslama} eine Reihe von Tafeln (besonders die der Konjunktionen, Oppositionen und Finsternisse) auf den Meridian von \emph{Cordova} bezogen hat. Es ist also die Möglichkeit nicht ausgeschlossen, dass diese Tafeln ursprünglich nicht im Werke \Name{Kh.}’s enthalten waren; hierauf hindeutende Angaben hat ja, wie wir in der Einleitung gesehen haben, der spanische Gelehrte \Name{Ibn Ṣāʿid} gemacht, und \Name{Ibn al-Ḳifṭī}\PrNote{3}{33}{Edid. \Name{Lippert}, p. 326.} hat sie wiederholt; doch wäre in diesem Falle das Werk \Name{Kh.}’s auch gar zu unbedeutend gewesen, denn gerade diese Tafeln gehören zu den wichtigsten eines astronomischen Werkes.\par
In dieser Einleitung tritt auch der einzige Eigenname auf, den ausser denen des Verfassers und des Übersetzers diese Tafeln enthalten, der Name „\Name{Ptolomaeus}“. Man sieht also, was sich auch aus dem Studium der Tafeln ergibt, dass \Name{Kh.} schon, wie dann die spätern Astronomen, insbesondere \Name{Batt.}, sich auf den \emph{Almagest} des \Name{Ptolemäus} stützte, und also auch durch diesen wesentlich beeinflusst worden ist, was sich im Laufe unserer Betrachtung an verschiedenen Stellen zeigen wird.\par
\ShHead{k1}{\Pg{34}{Kap. 1. Beschreibung des arabischen Jahres.}}{Kap. 1. Beschreibung des arabischen Jahres.}{Kap. 1}
\LCen{(Text p. 2.)}
Das arabische Mondjahr hat ungefähr 354\textsuperscript{11}/\textsubscript{30} Tage; es ist in 12 Monate mit abwechselnd 30 und 29 Tagen geteilt; um den Bruchteil eines Tages auszugleichen, werden bisweilen dem letzten Monat, der sonst 29 Tage zählt, 30 Tage gegeben; in welchen Jahren dies geschieht, sagt \Name{Kh.} nicht, es sind dies das 2., 5., 7., 10., 13., 16., 18., 21., 24., 26. u. 29. in einem Zyklus von 30 Jahren. Ein solches Jahr mit 355 Tagen heisst \emph{sana kabīsa} = Schaltjahr. Die arabischen Monate heissen (\Name{Kh.} nennt im Text bloss die zwei ersten und den letzten):\par
\TTab{}{lrlr}{1) \emph{Muḥarram} & = 30 Tage & 7) \emph{Radjab} & = 30 Tage\\
2) \emph{Ṣafar} & = 29 „ & 8) \emph{Shaʿbān} & = 29 „\\
3) \emph{Rabīʿ I} & = 30 „ & 9) \emph{Ramaḍān} & = 30 „\\
4) \emph{Rabīʿ II} & = 29 „ & 10) \emph{Shawwāl} & = 29 „\\
5) \emph{Djumādā I} & = 30 „ & 11) \emph{Dhū’l-Ḳaʿda} & = 30 „\\
6) \emph{Djumādā II} & = 29 „ & 12) \emph{Dhū’l-Ḥidjdja} & = 29 „ (in Schalt-\\}
\par{\raggedleft jahren 30)\par}
Diese Namen sind im Text und in den Tafeln oft sehr entstellt; zu bemerken ist besonders, dass \emph{dj} meistens durch \emph{i} wiedergegeben wird, so wird der letzte Monat fast durchweg \emph{Dulheia} geschrieben; \emph{sh} wird oft, besonders in Ms. O durch \emph{sc} ausgedrückt (s. auch Einleitung).\par
Am Schlusse des Kapitels bemerkt \Name{Kh.}, dass aus der Länge des arabischen Mondjahres im Verhältnis zum Sonnenjahr der Umstand hervorgehe, dass der Anfang des arabischen Jahres in verschiedene Jahreszeiten, bald in den Winter, bald in den Sommer falle.\par
\ShHead{k2}{{Kap. 2. Beschreibung des römischen Jahres.}}{Kap. 2. Beschreibung des r\80\366mischen Jahres.}{Kap. 2}
\LCen{(Text p. 2—4, Tafel 1.)}
Mit diesem Namen bezeichnen die arabischen Astronomen gewöhnlich die Jahre der Aera \emph{Dhū’l-Ḳarnains} (d. h. \Name{Alexanders des Grossen}), d. i. der sog. \emph{Seleucidischen} Aera, die am 1. Oktober 312 v. Chr. ihren Anfang nahm, und deren Jahre zu 365\textsuperscript{1}/\textsubscript{4} Tagen wie in der \emph{julianischen} Zeitrechnung angenommen wurden. Interessant ist die Bemerkung unseres Textes, dass der Schalttag jeweilen (also alle 4 Jahre) am Ende des Dezembers angefügt werde. \Name{Nallino}\PrNote{1}{34}{\Name{Batt.}, ed. \Name{Nallino}, II, 314—316.} bezeichnet dies als eine irrtümliche Ansicht; er kannte aber diese Stelle unserer Tafeln noch nicht, nach dieser scheint es ziemlich sicher zu sein, dass wenigstens bei den christlichen Spaniern des 10. Jahrh. (zur Zeit \Name{Maslamas}) diese \emph{Intercalation} des Schalttages wirklich im Dezember stattgefunden hat, statt im Februar. Es ergibt sich dies auch in unserer Tafel 3\textsuperscript{a} aus den \emph{Notulae} oder \emph{Signa}, die vom Dezember auf den Januar in den Schaltjahren um 4 zunehmen, in den übrigen Jahren aber um 3. Die Spanier kannten ja auch eine besondere Zeitrechnung (s. unten), die 38 Jahre vor der unsrigen begann, so konnten sie wohl auch eine eigene Intercalation haben, die nur bei ihnen Giltig\Pg{35}keit hatte, im Osten aber unbekannt war; es sagen ja auch die Verfasser der \emph{Alphonsinischen} Tafeln (nach \Name{Nallino}): \emph{Dissentiunt de mense cui dies bissextus addere debeant;} \emph{alii enim mensi Decembri eum addunt, alii Februario.} Dasselbe sagen auch spätere westarabische Autoren.\par
Im letzten Alinea dieses Kapitels ist auf eine Tafel verwiesen, die die Zeiten angibt, die seit dem Eintreten wichtiger Ereignisse, wie z. B. der Sündflut, oder der Thronbesteigung (bezw. des Todes) hervorragender Herrscher bis zu einem gewissen Zeitpunkt verflossen sind; diese Tafel steht in den Manuskripten nicht an erster Stelle, weil sie aber im Texte zuerst erwähnt wird, haben wir sie auch als Tafel 1 gesetzt. Diese Tafel wird auch in dem in eckige Klammern eingeschlossenen Zusatz (p. 3—4) erwähnt, der nur in den Mss. CMN vorkommt. Dass dieser Zusatz im arabischen Ms. \Name{Kh.}’s nicht gestanden, auch von \Name{Maslama} nicht hinzugefügt worden sein kann, beweisen gewisse Sätze desselben, wie z. B.: \emph{nos vero latinorum studemus utilitati, ideo} \emph{et in primis tabulam suppositam praenotavimus, per quam ab eo quidem anno quo hic} \emph{liber in nostrum sermonem translatus est} . . . . Dieser Zusatz ist also als Kommentar oder Scholium des Übersetzers oder eines Abschreibers zu betrachten, und weist uns vielleicht auch darauf hin, dass die Mss. CMN von einer andern Übersetzung herstammen könnten als O (vergl. meine Einleitung).\par
In diesem Zusatz ist die Zeit, die von der Sündflut bis auf \emph{Dhū’l-Ḳarnain}, d. h. bis zum Beginn der \emph{Seleucidischen Aera} verflossen war, zu IIDCCXCIII Jahren, II Monaten, V Tagen angegeben; das II vor D sollte geschrieben sein \Over{II} und bedeutet dann MM, die Zeit beträgt also 2793 J. 2 M. 5 T. — Die Tafel 1 ist sehr ungeordnet in Bezug auf die verschiedenen Aeren, ich gebe im folgenden die wichtigsten in direkter Reihenfolge an:\par
\TTab{}{lllrrrl}{Von \Name{Adam} bis zum \emph{Diluvium} &  &  & 2280 Jahre &  &  & \\
Vom \emph{Diluvium} bis auf \Name{Nabukodonossor}\PrMark{1} &  &  & 2356 „ & 7 Mon. & 23 Tg. & \\
Von \Name{Nabukodonossor} bis auf \Name{Alexander} &  &  & 436 „ & 6 „ & 12\textsuperscript{1}/\textsubscript{2} „ & (?)\\
Von \Name{Alexander} bis auf \Name{Christus} &  &  & 311 „ & 3 „ &  & \\
Von \Name{Christus} bis auf die \emph{Hidjra} &  &  & 621 „ & 6 „ & 15 „ & \\
Von der \emph{Hidjra} bis auf \Name{Yezdegird} &  &  & 9 „ & 11 „ & 4 „ & \\}\PrText{1}{35}{Dies ist die von \Name{Ptol.} gebrauchte \emph{Aera Nabonassars} (\Name{Batt.} u. a. nennen ihn \emph{Bukhtanassar} \emph{primus}), am 26. Februar 747 v. Chr. beginnend; dies stimmt allerdings nicht ganz mit den obigen Angaben.}
In dieser Tafel 1 ist auch zweimal eine \emph{Aera azofar} genannt; es ist dies eine in Spanien vor und nach der Zeit \emph{Maslamas} unter der christlichen Bevölkerung gebräuchliche Aera, die genau 38 Jahre vor unserer christlichen Zeitrechnung ihren Anfang hatte, wie es auch unsere Tafel 1 in der fünft- und viertletzten Zeile richtig angibt; nach der sechst- und siebtletzten Zeile aber wäre der Unterschied beider Aeren 38 Jahre und 2 Tage, hier wird wohl ein Fehler vorliegen. — Diese spanische Aera hiess bei den Arabern \emph{ta’rīkh al-ṣufr} (gesprochen \emph{aṣ-ṣufr}); ob dies mit \emph{ṣifr} \Pg{36}(= leer, Null) in Verbindung stehe, wie \Name{Ideler}\PrNote{1}{36}{\emph{Handbuch der math. u. techn. Chronologie}, Berlin 1826, II, 423—425.} vermutet, ist sehr unwahrscheinlich.\PrNote{2}{36}{Vergl. auch \Name{Dozy}, \emph{Supplément aux dictionnaires arabes}, s. v. \emph{ṣafar} u. \emph{aṣfar}.}\par
Am Schlusse dieses Zusatzes wird eine zweite Tafel erwähnt, mit welcher die Jahre der christlichen Zeitrechnung (es steht aber neben \emph{anni domini} auch \emph{anni romani} im Text) in arabische verwandelt werden können; die Tafel fehlt in allen Mss. (s. Einleitung), es befindet sich bloss die Tafel 3 in CO und N, die betitelt ist: \emph{Pagina} \emph{reducendi annos Alexandri ad elhigeram}, die aber in erster Linie dazu dient, arabische Jahre in solche der Seleucidischen Aera zu verwandeln, allerdings kann sie für das umgekehrte auch dienen, wir kommen auf sie unten zurück.\par
\ShHead{k3}{{Kap. 3. Über die Überschriften der Tafel-Kolonnen.}}{Kap. 3. \80\334ber die \80\334berschriften der Tafel-Kolonnen.}{Kap. 3}
\LCen{(Text p. 4—5.)}
So muss man den Titel \emph{de numerorum praescriptionibus} übersetzen. Der Verfasser erklärt hier, was man unter \emph{anni collecti}, \emph{anni plani}, \emph{gradus}, \emph{dakaicae}, etc. zu verstehen habe, und wie man beim Gebrauche der Tafeln (er führt als Beispiel diejenigen für die Bestimmung der mittlern Örter der Planeten an) zu verfahren habe. Ich habe zu diesem Kapitel folgende Bemerkungen hinzuzufügen: In \emph{anni plani} ist \emph{planum} die Übersetzung des arabischen \emph{mabsūṭ} = ausgebreitet; statt \emph{planum} findet man daher auch (in C) \emph{expansum}, \Name{wir} würden sagen \emph{anni singuli}, N hat \emph{anni residui}. — Die erste Kolonne der Tafeln\PrNote{3}{36}{Nach der Kolonne der Jahre.} für die Bestimmung der mittlern Örter der Planeten enthält gewöhnlich den Weg des Planeten von der \emph{Radix} an in je 30 Jahren; dann folgt die Kolonne für die einzelnen Jahre von 1 bis 30, dann die Kolonne für die Monate u. s. f. Für das Wort „Minute“ wird eigentümlicherweise öfters in C und O das arabische \emph{daḳīḳa}, und zwar in der Pluralform \emph{daḳā’iḳ} gebraucht, diese wird lateinisch durch \emph{dakaica} wiedergegeben, und dieses dann wie ein echt lateinisches Wort dekliniert (z. B. \emph{dakaicarum}). Dagegen wird, besonders in Ms. C, für „Sekunde“ die arabische Singularform \emph{thenia} = \emph{thāniya} gesetzt, und von dieser der Plural \emph{theniae} gebildet, statt die arabische Pluralform \emph{thawānī} zu setzen. Im übrigen hat das Ms. C meistens \emph{puncta} statt \emph{minutae}\PrNote{4}{36}{Ich schreibe \emph{minutae} und \emph{secundae} statt \emph{minuta} und \emph{secunda}, indem ich diese Wörter als Adjectiva zu \emph{partes} auffasse, das richtige wäre eigentlich (\emph{partes}) \emph{primae}, (\emph{partes}) \emph{secundae}.}, und \emph{minuta} statt \emph{secundae}\PrMark{4}. — Auf die Willkür und Inkonsequenz, die in diesen Kolonnen-Überschriften herrscht, habe ich schon in der Einleitung aufmerksam gemacht.\par
\ShHead{k4}{{Kap. 4. Über den Beginn der arabischen Monate.}}{Kap. 4. \80\334ber den Beginn der arabischen Monate.}{Kap. 4}
\LCen{(Text p. 5, Tafeln 2—2\textsuperscript{b}.)}
Dieses Kapitel, zu dem Tafel 2 gehört, die in allen vier Mss., in O aber auf der letzten Seite (159\textsuperscript{r}) sich befindet, lehrt den Wochentag (\emph{feria}) bestimmen, mit dem jeder beliebige arabische Monat in jedem beliebigen Jahre beginnt. Ich gebe, \Pg{37}um die Regeln des Textes, die oft etwas schwer verständlich sind, klar zu machen, folgende zwei Beispiele:\par
1. An welchem Wochentage begann der \emph{Ramaḍān} des Jahres 529 d. H.?\par
\TTab{}{llr}{für 510 Jahre ist die Nota (d. h. Wochentag-Nummer)\PrMark{1} &  & = 1\\
„ 19 „ „ „ „ &  & = 6\\
„ den Monat Ramaḍān ist die Nota &  & = 6\\
 &  & Summa = 13\\}\PrText{1}{37}{1 = Sonntag, 2 = Montag, u. s. f. . . . 7 = Samstag.}
Von dieser Summe wird 7 subtrahiert (bezw. sie wird durch 7 geteilt), der Rest ist 6, d. h. der 1. \emph{Ramaḍān} war ein \emph{Freitag}.\par
2. Dieses Kapitel enthält am Schlusse die Angabe, dass der 26. Januar des J. 1126 (julian. Zeitrechnung) auf den 1. \emph{Muḥarram} des J. 520 d. H. fiel, und ein \emph{Dienstag} (\emph{feria} \emph{tertia}) war; wir wollen auch die Richtigkeit dieser Angabe aus Tafel 2 nachweisen:\par
\TTab{}{llr}{für 510 Jahre ist die Nota &  & = 1\\
„ 10 „ „ „ „ &  & = 1\\
„ den Monat Muḥarram ist die Nota &  & = 1\\
 &  & Summa = 3\\}
\noindent d. h. der 1. \emph{Muḥarram} d. J. 520 war ein \emph{Dienstag}. — Diese Angabe findet sich bloss in Ms. O und will wahrscheinlich sagen, dass die Übersetzung dieses Werkes ins Lateinische an diesem Tage entweder begonnen, oder vollendet worden sei, demnach läge der Schluss nahe, dass das Ms. O, wenn nicht den Autographen \Name{Athelhards}, so doch eine bald nachher gemachte Abschrift desselben darstellen könnte.\par
In Tafel 2 steht die Bezeichnung \emph{keb.} (= \emph{kebice} = Schaltjahr) mehrmals an unrichtiger Stelle, auch fehlt ein Schaltjahr, indem die Zahl derselben innerhalb 30 Jahren 11 beträgt.\PrNote{2}{37}{Siehe oben p. 34.}\par
Ich schliesse hier noch die Erwähnung zweier Tafeln an, die im Texte gar nicht genannt sind, und die ich mit 2\textsuperscript{a} und 2\textsuperscript{b} bezeichnet habe. Die erste Tafel lehrt, mit welchem Wochentage die Monate der \emph{Aera} \Name{Yezdegirds} beginnen; man wird leicht den Wochentag bestimmen können, wenn wir bemerken, dass diese Tafel in der ersten Kolonne der Abteilung, die mit \emph{Signa vel Notae} überschrieben ist, jeweilen den Wochentag des Beginns der Monate des 1. Jahres der Aera angibt; so begann der 1. \emph{Affrordinme} des Jahres 1 mit einem Dienstag (3), der 1. \emph{Azdihestme} mit einem Donnerstag (5), u. s. w. Für jedes folgende Jahr verschiebt sich der Wochentag um eins, da das persische Jahr 365 Tage zählte. Da jeder persische Monat 30 Tage hatte, ausser dem \emph{Abenme}, in welchem die 5 Tage über 360 hinaus eingeschaltet wurden, wodurch er auf 35 Tage, also 5 volle Wochen kam, hat der folgende Monat \emph{Adarme} dieselben \emph{Notae} wie \emph{Abenme}.\PrNote{3}{37}{Eine Anleitung, wie man für jedes beliebige Jahr dieser Aera den Wochentag des Anfangs jedes Monats bestimme, giebt \Name{Al-Bīrūnī} in seiner \emph{Chronologie} (engl. Übersetzung von \Name{Sachau}, p. 184, arab. Text p. 203).} — Die Tafel 2\textsuperscript{b} enthält die \emph{ägyptischen} (\emph{koptischen}) \Pg{38}Monate, die auch \Name{Ptol.} für seine astronomischen Angaben gebraucht hat, mit ihren \emph{Signa} oder \emph{Notae}. — Die persischen sowohl als koptischen Namen sind in den beiden Mss. M und N, in denen allein die beiden Tafeln 2\textsuperscript{a} und 2\textsuperscript{b} stehen, ziemlich entstellt, wir haben die richtigen nach \Name{Nallino}\PrNote{1}{38}{\Name{Batt.}, ed. \Name{Nallino}, I, 67 u. 243.} und \Name{Al-Bīrūnīs} \emph{Chronologie}\PrNote{2}{38}{Englische Übersetzung v. \Name{Sachau}, p. 82, u. 199—217, arab. Text p. 215—233.} in das Glossar aufgenommen.\par
\ShHead{k5}{{Kap. 5. Über die Auffindung des römischen Jahres.}}{Kap. 5. \80\334ber die Auffindung des r\80\366mischen Jahres.}{Kap. 5}
\LCen{(Text p. 6—7, Tafeln 3 u. 3\textsuperscript{a}.)}
Der Titel heisst eigentlich: \emph{De anni bissextilis inventione}. Es handelt sich aber in der Tat um die Verwandlung der Jahre der \emph{Hidjra} in Jahre der \emph{Seleucidischen Aera}, oder um die Auffindung des \emph{römischen} Datums, das einem gegebenen \emph{arabischen} Datum entspricht. Die Jahre der römischen Aera wurden nämlich auch \emph{anni bissextiles} (Schaltjahre) genannt, was etwas eigentümlich erscheint, da ja die Araber auch Schaltjahre hatten; es steht dieses \emph{anni bissextiles} aber im Gegensatz zu den \emph{anni vagi} der Aegypter, die keine \emph{Intercalation} kannten. Die zugehörige Tafel 3 ist betitelt: \emph{Pagina reducendi} \emph{annos Alexandri ad elhigeram}, was eigentlich unrichtig ist. Die Tafel ist etwas anders eingerichtet als die entsprechenden Tafeln bei \Name{Batt.}\PrNote{3}{38}{Ed. \Name{Nallino}, II, 9—18.}, die für den Anfang jedes Jahres der \emph{Hidjra} von 1 bis 600 das zugehörige Datum der \emph{römischen Aera} geben; die Tafel \Name{Kh.}’s nimmt viel weniger Raum ein, erfordert aber noch Nebenrechnungen. Wir geben drei Beispiele für diese Reduktion:\par
1. Welchem Tage der \emph{römischen Aera} entspricht der \emph{1. Muḥarram} des Jahres 520 d. H.?\par
\TTab{}{llrrrl}{Am Ende des 510. Jahres d. H. waren verflossen &  & 1427 J. & 7 M. & 5\textsuperscript{1}/\textsubscript{4} T. & der röm. Aera\\
9 muhammed. Jahre sind &  & = 8 „ & 8 „ & 27 „ & „ „ „\\
 & Summa: & 1436 „ & 3 „ & 32\textsuperscript{1}/\textsubscript{4} „ & \\}
Da eine einmalige Verwandlung von 12 Monaten zu einem Jahre stattgefunden hat, so hat man von dieser Summe 5\textsuperscript{1}/\textsubscript{4} Tage zu subtrahieren (nimmt man nämlich für 12 Monate ein Jahr, so hat man 5\textsuperscript{1}/\textsubscript{4} Tage zu viel genommen)\PrNote{4}{38}{Da die Monate nur zu 30 Tagen gerechnet sind.}, dies gibt 1436 J. 3 M. 27 T.; da unter den 3 Monaten vom Oktober an zwei Monate mit 31 Tagen sich befinden, so muss man von der Zahl der Tage noch 2 subtrahieren, dies gibt 25 Tage, d. h. seit dem Beginn der römischen Aera (1. Okt. 312 v. Chr.) sind 1436 J. 3 M. 25 T. verflossen, d. h. der \emph{1. Muḥarram} 520 d. H. entspricht dem \emph{26. Kānūn II.} des Jahres 1437, d. i. dem \emph{26. Januar} des J. 1126 n. Chr.\par
2. Welchem Tage der \emph{römischen Aera} entspricht der \emph{5. Radjab} des Jahres 413 d. H.?\par
\TTab{\Pg{39}}{llrrrl}{Am Ende des 390. Jahres d. H. waren verflossen &  & 1311 J. & 2 M. & \textsuperscript{1}/\textsubscript{4} T. & der röm. Aera\\
22 muhammed. Jahre sind &  & = 21 „ & 4 „ & 5\textsuperscript{3}/\textsubscript{4} „ & „ „ „\\
die 6 ersten muhammed. Monate sind &  & = & 5 „ & 27 „ & „ „ „\\
dazu im Radjab noch &  &  &  & 4 „ & \\
 & Summa: & 1333 „ & 0 „ & 7 „ & \\}
Da wieder eine einmalige Verwandlung von 12 Monaten in ein Jahr stattgefunden hat, muss man von dieser Summe 5\textsuperscript{1}/\textsubscript{4} Tage abziehen, dies gibt 1333 J. 0 M. 2 T., d. h. seit dem Beginn der römischen Aera sind bis zum 5. Radjab 413 d. H. 1333 J. 0 M. 2 T. verflossen, oder der 5. Radjab 413 entspricht dem 3. \emph{Tishrīn I.} des Jahres 1334, d. i. dem \emph{3. Oktober} 1022 n. Chr.\PrNote{1}{39}{Fällt das Datum in die Monate Oktober bis Dezember, so muss man von der römischen Jahreszahl 312 abziehen, um die christliche (julianische) Jahreszahl zu erhalten, sonst 311, wofür der Leser die Erklärung leicht finden wird.}\par
3. Welchem Tage der \emph{römischen Aera} entspricht der \emph{3. Shawwāl} des Jahres 399 d. H.?\par
\TTab{}{llrrrl}{Am Ende des 390. Jahres d. H. waren verflossen &  & 1311 J. & 2 M. & \textsuperscript{1}/\textsubscript{4} T. & der röm. Aera\\
8 muhammed. Jahre sind &  & = 7 „ & 9 „ & 8\textsuperscript{1}/\textsubscript{4} „ & „ „ „\\
die 9 ersten muhammed. Monate sind &  & = & 8 „ & 26 „ & „ „ „\\
dazu im Shawwāl noch &  &  &  & 2 „ & \\
 & Summa: & 1319 „ & 7 „ & 36\textsuperscript{1}/\textsubscript{2} „ & \\}
Da wieder eine einmalige Verwandlung von 12 Monaten in ein Jahr stattgefunden hat, muss man von dieser Summe 5\textsuperscript{1}/\textsubscript{4} Tage abziehen, dies gibt 1319 J. 7 M. 31\textsuperscript{1}/\textsubscript{4} T.; da unter den 7 Monaten vom Oktober an vier Monate mit 31 Tagen sich befinden, so muss man von der Zahl der Tage noch 4 subtrahieren, dies gibt 1319 J. 7 M. 27\textsuperscript{1}/\textsubscript{4} T.; da ferner unter diesen 7 Monaten der Februar sich befindet, muss man zu der Zahl der Tage noch 2 addieren, dies gibt 1319 J. 7 M. 29\textsuperscript{1}/\textsubscript{4} T., d. h. seit dem Beginn der römischen Aera sind bis zum 3. Shawwāl 399 d. H. 1319 J. 7 M. 29 T. verflossen, oder der \emph{3. Shawwāl} 399 entspricht dem \emph{30. Hiyār} (richtige Form \emph{Ayyār}) 1320, d. i. dem \emph{30. Mai} 1009.\par
Nach den heutigen Vergleichungstabellen erhält man für das erste Beispiel den 27. Januar, für das zweite den 4. Oktober, und für das dritte den 31. Mai; \Name{Kh.} oder \Name{Maslama} hat also wie \Name{Batt.} den Beginn der muhammedanischen Aera auf den 15. Juli 622 statt auf den 16. angesetzt.\par
Die Tafel 3\textsuperscript{a} dient dazu zu bestimmen, ob das gefundene römische Jahr ein Schaltjahr sei oder nicht, und mit welchem Wochentage es und seine Monate beginnen. Die mit den Monatsnamen überschriebenen Kolonnen enthalten die \emph{Signa} (\emph{Notae}). Es ist zu bemerken, dass man, wenn man den Beginn eines Monats eines bestimmten Jahres in der \emph{julianischen} Zeitrechnung haben will, zu dieser Jahreszahl noch 311 (312) zu addieren hat.\PrNote{2}{39}{Vergl. die vorhergehende Note.} Ferner ist zu berücksichtigen, dass im julianischen \Pg{40}Kalender nach Verfluss von 28 Jahren die Tage eines Monats wieder auf dieselben Wochentage fallen wie vorher, dass also in Tafel 3\textsuperscript{a} unter \emph{Anni romanorum plani} nur die Reste verzeichnet sind, die sich bei der Division der Jahreszahl durch 28 ergeben, statt des Restes 0 steht die Zahl 28 am Ende der Kolonne. Um diese Division jeweilen zu ersparen, befindet sich in Tafel 3 eine Kolonne (die letzte) mit den Vielfachen von 28, dieselben Vielfachen in bedeutend grösserer Zahl findet man auch auf Tafel 1. Ich gebe drei Beispiele:\par
1. Welcher Wochentag war der 5. März (syr. \emph{ādhār}, in unsern Tafeln geschrieben adar) des Jahres 1363 der \emph{römischen} Aera?\par
In Tafel 1 findet man die nächste durch 28 teilbare Zahl unter 1363 gleich 1344, dieses von 1363 abgezogen, bleibt 19, in Tafel 3\textsuperscript{a} findet man zu 19 in der Kolonne „\emph{Mart.}“ überschrieben die \emph{Nota} 1, d. h. der 1. März fiel auf einen Sonntag, der 5. also auf einen \emph{Donnerstag}. Dieses Jahr der römischen Aera war ein Schaltjahr, denn in der Kolonne \emph{Anni bissextiles} überschrieben steht \emph{bissext.}, in der Tat, denn es entspricht dem Jahre 1052 der julianischen Zeitrechnung.\par
2. Welcher Wochentag war der 26. Januar 1126 der \emph{julianischen} Zeitrechnung? Wir addiren zu 1126 die Zahl 311, dies giebt 1437, in Tafel 3 findet man die nächste durch 28 teilbare Zahl gleich 1428, diese von 1437 abgezogen, bleibt 9, in Tafel 3\textsuperscript{a} findet man zu 9 in der Kolonne Januar überschrieben die \emph{Nota} 6, d. h. der 1. Januar fiel auf einen Freitag, also auch der 8., 15., 22., der 26. also auf einen \emph{Dienstag}. Dieses Resultat entspricht der Angabe, die sich p. 5 des Textes befindet (siehe auch oben p. 37).\par
3. Welcher Wochentag war der 10. Oktober des Jahres 1912 der \emph{julianischen} Zeitrechnung?\par
Wir addieren zu 1912 die Zahl 312 (siehe p. 39), dies gibt 2224, die nächste durch 28 teilbare Zahl ist 2212 (diese Zahl steht nicht mehr in unsern Tafeln), Rest 12, dazu gehört in Tafel 3\textsuperscript{a} unter Oktober die Note 2, also fiel der 1. Oktober auf einen Montag, ebenso der 8., der 10. also auf einen \emph{Mittwoch}.\par
Für die richtigen Lesarten der syrischen Monatsnamen, die in den Überschriften der einzelnen Kolonnen an oberster Stelle stehen, verweise ich auf das Glossar.\par
Diese sechs ersten Tafeln (1, 2, 2\textsuperscript{a}, 2\textsuperscript{b}, 3, 3\textsuperscript{a}) entsprechen, einzelne ganz, andere nur teilweise den unechten, d. h. nicht von \Name{Batt.} stammenden Tafeln, die \Name{Nallino} am Ende seiner Ausgabe (II, p. 300—305) angefügt hat, und die jedenfalls, was bei einigen direkt angegeben ist, von \Name{Maslama al-Madjrīṭī} herstammen. Dies bildete natürlich einen wesentlichen Grund für unsere Vermutung, dass wir in diesem Werke nicht die ursprünglichen Tafeln \Name{Kh.}’s, sondern die Bearbeitung \Name{Maslamas} vor uns haben. Die Entsprechung dieser Tafeln ist folgende:\par
\TTab{}{lll}{\Name{Batt.} p. 301 (1. Hälfte) & = & \Name{Kh.} Tafel 2\\
„ p. 301 (2. Hälfte) & = & „ „ 2\textsuperscript{a}\\
„ p. 302 & = & „ „ 3\textsuperscript{a} und linke Hälfte von 1\\
\Name{Batt.} p. 303 & = & \Name{Kh.} Tafel 2\textsuperscript{b}\\
„ p. 304—305 & = & „ „ 3 (Hier sind aber nur die \emph{anni Romanorum}\\
 &  & aufgenommen, die \emph{anni Coptorum} und\\
 &  & \emph{Persarum} nicht (s. Einleitung)).\\}
\ShHead{k6}{\Pg{41}{Kap. 6. Über die Einteilung der Sphäre.}}{Kap. 6. \80\334ber die Einteilung der Sph\80\344re.}{Kap. 6}
\LCen{(Text p. 7.)}
Dieses kurze Kapitel bedarf keines Kommentars.\par
\ShHead{k7}{{Kap. 7. Über die mittlere Bewegung der Planeten.}}{Kap. 7. \80\334ber die mittlere Bewegung der Planeten.}{Kap. 7}
\LCen{(Text p. 7—9, Tafeln 4—20.)}
Dieses Kapitel mit seinen Tafeln nimmt in jedem astronomischen Werk der Griechen und Araber eine Hauptstelle ein. Mit ihrer Hilfe berechnet man die mittlern Örter der Sonne, des Mondes und der fünf Planeten, und zwar zuerst mit Hilfe der Kolonne \emph{anni collecti} überschrieben die Örter von je 30 zu 30 Jahren, dann für die \emph{anni plani} oder \emph{singuli}, hierauf für die Monate, Tage und Stunden, ja sogar für je 2 zu 2 Minuten; man kann also für jeden dieser sieben Himmelskörper seine mittlere Länge, d. h. seinen Abstand vom Frühlingspunkt für jeden beliebigen Zeitpunkt bis auf zwei Minuten hinunter bestimmen. Da für die Bestimmung der Breite des Mondes und auch für die Astrologie die Stellung der Knoten der Mondbahn von Bedeutung war, so wird neben Sonne, Mond und den fünf Planeten auch die mittlere Bewegung des nördlichen oder aufsteigenden Mondknotens (arab. \emph{al-ʿaḳd al-shamālī}) angegeben. In unsern Tafeln wird er mit dem persisch-arabischen Wort \emph{gavzehar} (= \emph{djauzahar}), lateinisch durch \emph{draco} (besser wäre \emph{caput draconis} = Drachenkopf) bezeichnet.\par
Bei \Name{Batt.} heisst die mittlere Bewegung \emph{al-masīr al-wasaṭ} (= der mittlere Lauf), oder auch nur \emph{al-wasaṭ} (das Mittel), oder sogar nur \emph{al-masīr} (Lauf, Weg, Reise); in unsern Tafeln steht teils das arabische \emph{wasaṭ}, geschrieben \emph{wazat} und \emph{wacat}, teils \emph{medialitas}, oder \emph{mediocritas}, teils \emph{medius cursus}.\par
Der mittlere Ort ist jeweilen angegeben in Tierkreiszeichen (\emph{Signa}), Graden, Minuten und Sekunden; \Name{Batt.} hat die Signa in Grade verwandelt, und vernachlässigt die Sekunden bei den fünf Planeten, während er sie bei der Sonne und beim Monde ebenfalls angibt.\par
Die \emph{Radix}, die im Anfang der \emph{anni collecti} verzeichnet ist, gibt, wie oben schon bemerkt wurde, die Länge der Planeten am Mittag des 1. \emph{Muḥarram} des Jahres 1 d. H. für den Meridian von \emph{Udjain} an; aber wenn man auch den Längenunterschied zwischen \emph{Udjain} (c. 75° 52′ Gr.) und \emph{Raḳḳa} (c. 39° 4′ Gr.) in Rechnung bringt, so stimmt die Radix doch nicht mit derjenigen \Name{Batt.}’s. Unsere Tafeln haben z. B. für die Sonne die Radix 113° 25′ 48″, \Name{Batt.} dagegen 113° 58′ 4″; im Anfang des Jahres 511 d. H. macht der Unterschied c. 9° 15′ aus; dies sind jedenfalls die 9°, von denen \Name{Ibn ʿEzrā} in der Vorrede zur Übersetzung der \emph{Gründe der Tafeln des} \Name{Khwārizmī} spricht\PrNote{1}{41}{Vergl. \Name{Steinschneider}: \emph{Zur Geschichte der Übersetzungen aus dem Indischen ins Arabische}, in Zeitschr. d. deutschen morgenländ. Gesellsch. 24. Bd., p. 355.}; \Pg{42}auch bei den Längen der Planeten finden wir diesen Unterschied von 8\textsuperscript{1}/\textsubscript{2} bis 9\textsuperscript{1}/\textsubscript{2}° wieder, mit Ausnahme des Mars, wo der Unterschied 11\textsuperscript{1}/\textsubscript{2}° ist; wahrscheinlich liegen hier Fehler der Abschreiber vor. Diese Unterschiede rühren von der Nichtbeachtung der \emph{Praezession} des Frühlingspunktes her; in der Tat legte \Name{Kh.} für die Bestimmung des mittlern Laufes der Sonne das \emph{Sternjahr} und nicht das \emph{tropische} Jahr, wie \Name{Batt.} zu Grunde; wenn wir nämlich nach Tafel 4 und 5 die Zeit bestimmen, die die Sonne braucht, um einen ganzen Umkreis (= 360°) zu durchlaufen, so finden wir:\par
\TTab{}{lllr}{In 12 · 30 = & 360 Tagen & = 12 · (29° 34′ 5″) = & 354° 49′\\
„ & 5 „ & = & 4° 55′ 41″\\
„ & 6 Stdn. & = & 14′ 47″\\
„ & 13 Min. & = & 32″\\
also in & 365\textsuperscript{d} 6\textsuperscript{h} 13\textsuperscript{m} & = & 360° 0′ 0″\\}
\noindent \Name{Kh.} nahm also die Länge des Sternjahres zu 365\textsuperscript{d} 6\textsuperscript{h} 13\textsuperscript{m} an; wir finden im \emph{Sūrya-}\emph{Siddhānta}\PrNote{1}{42}{E. \Name{Burgess}, \emph{Translation of the S. S.}, im Journal of the American Oriental Society, Vol. VI, 1860, p. 161.} für die Länge des Sternjahres 365\textsuperscript{d} 6\textsuperscript{h} 12,6\textsuperscript{m}, was ungefähr mit unserer Berechnung stimmt\PrNote{2}{42}{S. unten Kap. 21 u. 22.}. — \Name{Kh.} erwähnt das tropische Jahr gar nicht in seinem Werke, und es scheint in der Tat, dass auch die Inder bis und mit \Name{Brahmagupta} es nicht gekannt haben. Das, was im \emph{Sūrya-Siddhānta}\PrNote{3}{42}{Transl. \Name{Burgess}, l. c. p. 244—249.} über die Praezession gesagt ist, soll nach \Name{Burgess} und \Name{Thibaut}\PrNote{4}{42}{\emph{Astronomie, Astrologie u. Mathematik}, im Grundriss der Indo-Arischen Philologie u. Altertumskunde, 3. Bd. 9. Heft, p. 45–46.} eine spätere Einschiebung sein; dagegen lehrte allerdings Āryabhaṭṭa am Ende des 5. Jahrh. n. Chr. die \emph{Trepidation} der Fixsterne, bezw. des Frühlingspunktes.\par
Als Beispiele für den Gebrauch der Tafeln geben wir die Berechnung des mittlern Ortes der Sonne und des Mondes für Mittag den \emph{15. Ṣafar} des J. 540 d. H.\par
\TTab{}{lllr}{\emph{1. Sonne}: & Länge am Ende des 510. Jahres & = & 38° 35′ 45″\\
 & Zunahme in 29 Jahren & = & 49° 2′ 50″\\
 & „ „ 1 Monat & = & 29° 34′ 5″\\
 & „ „ 14 Tagen & = & 13° 47′ 54″\\
 & Summa & = & 131° 0′ 34″\\}
\noindent Also war die mittlere Länge der Sonne zur genannten Zeit = 131° 0′ 34″.\par
\TTab{}{lllr}{\emph{2. Mond}: & Länge am Ende des 510. Jahres & = & 40° 56′ 38″\\
 & Zunahme in 29 Jahren & = & 53° 24′ 16″\\
 & „ „ 1 Monat & = & 35° 17′ 26″\\
 & „ „ 14 Tagen & = & 184° 28′ 8″\\
 & Summa: & = & 314° 6′ 28″\\}
\noindent Also war die mittlere Länge des Mondes zur genannten Zeit = 314° 6′ 28″.\par
\Pg{43}Es wird im Text am Schlusse der Regel bemerkt, wie man zu verfahren habe, wenn der Ort, für den man die mittlere Länge eines Planeten bestimmen will, östlich oder westlich von \emph{Arin} liege.\par
Am Schlusse des Kapitels findet sich ein Zusatz, der in C und O nur am Rande, dagegen in M im Texte steht, und der sich über das Verhältnis von Graden und Meilen ausspricht; es wird angegeben, dass auf der Erde auf einen Grad 66\textsuperscript{2}/\textsubscript{3} Meilen kommen, dass also der Umfang der Erde 24000 Meilen sei; anfänglich ist bemerkt, dass nach den Chaldäern 4000 Kameelschritte eine Meile ausmachen.\par
Diese Meile, von denen 66\textsuperscript{2}/\textsubscript{3} auf einen Grad gehen sollen, ist die von den arabischen Geographen und Astronomen in ihren Angaben gewöhnlich gebrauchte Meile zu 4000 Ellen (\emph{dhirāʿ}), die Elle zu 24 Fingern (\emph{aṣbaʿ} oder \emph{iṣbaʿ}); nach \Name{Nallino}\PrNote{1}{43}{\emph{Il valore metrico del grado di meridiano secondo i geografi arabi}, im Cosmos di Guido Cora, Vol. XI, 1892—93, fascic. I—IV, u. \emph{Estratto}, Torino, 1893.} war eine solche Meile c. 1973 m. Nach der Gradmessung unter \Name{al-Ma’mūn} kam dann neben diesem Werte auch der bessere von 56\textsuperscript{2}/\textsubscript{3} Meilen = 1° in Gebrauch.\par
M. \Name{Chasles}\PrNote{2}{43}{\emph{Recherches sur l’astronomie ancienne}, in Comptes-rendus de l’Académie des Sciences, t. XXIII, Paris, 1846, p. 851.} schliesst aus obiger Stelle, dass schon die \emph{Chaldäer} (Babylonier) den nahezu richtigen Umfang der Erde gekannt hätten. Wir wollen dies nicht absolut bestreiten, aber erstens ist die Angabe, dass es für eine Meile von c. 2000 Meter 4000 Kameelschritte brauche, schon etwas verdächtig, und zweitens sind hier unter \emph{Caldei} höchst wahrscheinlich die \emph{Araber} verstanden, denn wir halten diese Stelle für eine Einschiebung des Übersetzers, oder von Abschreibern; p. 11 des Textes kommt nämlich in einer Stelle, die unzweifelhaft eine Einschiebung ist, nochmals das Wort \emph{Caldei} vor, und dort bezeichnet es sicher die Araber; das Ms. O hat auch in der Tat statt „a Caldeis“ „arabice“.\par
\ShHead{k8}{{Kap. 8. Über die Auffindung des (wahren) Ortes der Sonne.}}{Kap. 8. \80\334ber die Auffindung des (wahren) Ortes der Sonne.}{Kap. 8}
\LCen{(Text p. 9—10, Tafel 21—26.)}
Um den wahren Ort der Sonne aus dem mittlern zu bestimmen, muss man nach der Vorschrift dieses Kapitels von der mittlern Länge der Sonne die Länge des \emph{Apogeums} derselben, die in diesen Tafeln zu 77° 55′ angenommen wird\PrNote{3}{43}{Diese Zahl kann, wenn die Zahlen durch arab. Buchstaben ausgedrückt sind, leicht mit 77° 15′ verwechselt werden, und dann würde der Wert mit dem der spätern Redaktion des \emph{Sūrya-}\emph{Siddhānta} und des arab. \emph{Sindhind} (nach dem Zeugnis \Name{Ibn Hibintās}) stimmen (vergl. \Name{Batt.}, ed. \Name{Nallino}, I, 218).}, subtrahieren, dies gibt die sogenannte \emph{Anomalie} der Sonne; zu dieser als Argument sucht man in den Tafeln 21—26 die sogenannte \emph{Gleichung} der Sonne; diese Gleichung muss man von der mittlern Länge der Sonne subtrahieren, bezw. zu ihr addieren, je nachdem die Anomalie kleiner oder grösser als 180° ist, das Resultat gibt die \emph{wahre Länge} der Sonne.\par
\emph{Beispiel}: Im vorigen Kapitel fanden wir die mittlere Länge der Sonne für den Mittag des \emph{15. Ṣafar} des Jahres 540 d. H. = 131° 0′ 34″. Subtrahieren wir davon das \Pg{44}\emph{Apogeum} = 77° 55′, so erhalten wir die \emph{Anomalie} = 53° 5′ 34″, mit diesem Argument tritt man in die Tafel 22 ein und findet hier für die \emph{Gleichung} der Sonne mit Hilfe der Interpolation 1° 46′, diese Gleichung von der mittlern Länge subtrahiert, gibt als \emph{wahren Ort} der Sonne 129° 14′ 34″, d. h. die Sonne befand sich in diesem Zeitpunkt in 9° 14′ 34″ des Löwen.\par
Die Erklärung, wie man bei allfälligen Minuten der Anomalie zu verfahren habe, ist in unserm Texte (p. 9—10: \emph{Quod si ab argumento partes aliquae restiterint} . . .) verdorben; es ist natürlich dieselbe Berechnung von Proportionalteilen auszuführen, wie bei unsern logarith.-trigonometrischen Tafeln.\PrNote{1}{44}{Vergl. auch \Name{Batt.}, ed. \Name{Nallino}, I, 72, Z. 9—13.}\par
Wir geben im folgenden die geometrische Erklärung zu dem obigen Verfahren der Bestimmung der wahren Länge der Sonne nach \Name{Ptol.-Batt.}, und zwar nach der exzentrischen Hypothese, d. h. die Sonne bewege sich in einem zur Ekliptik exzentrischen Kreise, nicht auf einem Epizykel. \Name{Ptol.} hat übrigens schon gezeigt, dass man genau zu demselben Resultate komme mit Hilfe eines Epizykels.\par
Es sei \emph{E} der Mittelpunkt der Ekliptik, also der Erdmittelpunkt, \emph{M} der Mittelpunkt des exzentrischen Kreises, in dem sich die Sonne gleichförmig bewegen soll. \emph{A} ist also das Apogeum, \emph{P} das Perigeum der Sonne; diese letztere befinde sich im Punkte \emph{S}, \emph{F} sei der Frühlingspunkt. Nun ist ∢ \emph{FMS} die mittlere Länge der Sonne, hievon zieht man die Länge des Apogeums, d. h. den ∢ \emph{FMA} ab, und hat dann den ∢ \emph{AMS}, die sogenannte \emph{mittlere Anomalie}, in unsern Tafeln gewöhnlich \emph{Argument} genannt. Wir wollen aber den ∢ \emph{AES} haben, unter dem von der Erde (\emph{E}) aus gesehen, der Bogen \emph{AS} erscheint, den die Sonne vom Apogeum an durchlaufen hat; diesen Winkel erhalten wir, wenn wir von der mittlern Anomalie den ∢ \emph{\Gr{α}}, die sogenannte \emph{Gleichung} der Sonne, subtrahieren. Der ∢ \emph{AES}, oder auch \emph{AMG}, wenn \emph{MG} ∥ \emph{ES}, heisst nun die \emph{wahre Anomalie}, addiert man dazu wieder ∢ \emph{AMF}, d. h. die Länge des Apogeums, so hat man den ∢ \emph{FMG} oder Bogen \emph{FG}, d. h. die \emph{wahre Länge} der Sonne. — In unserm Text wird die Gleichung \emph{\Gr{α}} direkt von der mittlern Länge der Sonne abgezogen, was natürlich auf dasselbe hinauskommt.\par
\SuFig{44}
Wie man für jeden Bogen \emph{AS}, oder für jede mittlere Anomalie, die Gleichung berechnet, will ich hier nicht ausführlich auseinandersetzen, ich bemerke nur, dass \Name{Ptol.}\PrNote{2}{44}{\emph{Almagest} III, 5 (ed. \Name{Heiberg}, I, 240—255, deutsche Übers. von K. \Name{Manitius}, I, 173—180).} und \Name{Batt.}\PrNote{3}{44}{Ed. \Name{Nallino}, I, 48, 219—220.} sie mittels des pythagor. Lehrsatzes und trigonometrischer Beziehungen aus den Dreiecken \emph{HME} und \emph{HES} berechnen, \Name{al-Bīrūnī}\PrNote{4}{44}{Vergl. \emph{Biblioth. mathem.} \textbf{11}\textsubscript{3}, 1910, p. 45 u. 71.} aber, indem er mit Hilfe des Cosinus-Satzes aus dem Dreieck \emph{EMS} zuerst \emph{ES}, und dann aus dem rechtwinkligen Dreieck \emph{HES} den ∢ \emph{\Gr{α}} berechnet.\par
\Pg{45}Die Werte der \emph{Gleichung} der Sonne stimmen übrigens mit denjenigen \Name{Batt.}’s (ed. \Name{Nallino}, II, 78—83), die nach der Formel: tg aeq. = \FracT{\emph{e} sin \emph{m}}{1 + \emph{e} cos \emph{m}} berechnet sind, nicht überein, schon für 1° der mittlern Anomalie ist der Unterschied 16″. Dies kann nur von einem andern Werte der Exzentrizität \emph{e} der Sonnenbahn herrühren; \Name{Batt.} nimmt diese (also in voriger Figur \emph{ME}) zu 2\textsuperscript{p} 4\textsuperscript{3}/\textsubscript{4}′ (wenn \emph{MA} = 60\textsuperscript{p} gesetzt wird) an; bei \Name{Kh.} findet man keine Angabe für die Exzentrizität der Sonne; aus dem Maximum der Gleichung (2° 14′) bei 90° finden wir \emph{e} = 2\textsuperscript{p} 20′, bei andern Proben, die wir gemacht haben, fanden wir sie = 2\textsuperscript{p} 22′; der \emph{Sūrya-Siddhānta} hat nach \Name{Burgess}\PrNote{1}{45}{l. c. p. 220.} eine maximale Gleichung von 2° 10′ 31″, dies entspricht einer Exzentrizität \emph{e} = 2\textsuperscript{p} 17′; \Name{Ptol.} nimmt eine Exzentrizität von 2\textsuperscript{p} 29′ 30″ an, rundet sie aber bisweilen zu 2\textsuperscript{p} 30′ auf. Wir sehen also, dass \Name{Kh.} weder dem \emph{Sūrya-Siddhānta} noch \Name{Ptol.} folgt, vielleicht entnahm er seinen Wert den Werken \Name{Brahmaguptas}, oder den persischen Tafeln (s. oben p. 32).\par
\ShHead{k9}{{Kap. 9. Über die Auffindung des (wahren) Ortes des Mondes.}}{Kap. 9. \80\334ber die Auffindung des (wahren) Ortes des Mondes.}{Kap. 9}
\LCen{(Text p. 10, Tafeln 21—26.)}
In den Tafeln 6—8 findet man neben der mittlern Länge des Mondes auch seine Anomalie auf analoge Weise; die hiezu dienende Kolonne ist in unsern Tafeln überschrieben: \emph{Argumentum lunae}. Die Bestimmung \Name{Kh.}’s ist gegenüber derjenigen \Name{Batt.}’s sehr einfach, der erstere entnimmt die Gleichung des Mondes einer einzigen Kolonne, während der letztere deren vier braucht, indem er die Ungleichheiten der Mondbewegung, die sogenannte \emph{Evectio} und \emph{Prosneusis} berücksichtigt.\PrNote{2}{45}{Man vergleiche für die Bestimmung \Name{Batt.}’s die Regeln des Textes bei \Name{Nallino} I, 50—54 u. 75, und die Erklärungen dazu in II, 223—226.} Wir wollen nach unsern Regeln und Tafeln den wahren Ort des Mondes für den Mittag des 15. Ṣafar des Jahres 540 d. H. bestimmen.\par
\TTab{}{lllr}{\emph{Beispiel}: & Die \emph{Anomalie} beträgt am Ende des 510. Jahres & = & 61° 52′ 40″\\
 & Zunahme für 29 Jahre & = & 348° 56′ 57″\\
 & „ „ den 1. Monat Muḥarram & = & 31° 56′ 59″\\
 & „ „ 14 Tage & = & 182° 54′ 36″\\
 & Summa: &  & 625° 41′ 12″\\
 &  &  & — 360°\\
 & \emph{Anomalie} & = & 265° 41′ 12″\\}
Dafür findet man in der Tafel 24 die \emph{Gleichung} 4° 55′ 7″\PrNote{3}{45}{Für 265° Grad findet man 4° 54′ 52″ und für die 41′ ergeben sich noch 15″.}, diese wird zu der mittlern Länge addiert, die wir oben = 314° 6′ 28″ gefunden haben, weil die Anomalie grösser als 180° ist, dies gibt für den \emph{wahren Ort} des Mondes 319° 1′ 35″, d. h. der Mond befand sich zu der gegebenen Zeit in 19° 1′ 35″ des Wassermanns.\par
Nach den Tafeln \Name{Batt.}’s findet man 330° 41′, dieselben geben nämlich für die \Pg{46}mittlere Länge am Ende des 510. Jahres 50° 44′ 20″ an, statt wie unsere Tafeln 40° 56′ 38″, und die Gleichung wird 6° 19′ 57″ gefunden statt 4° 55′ 7″.\par
Wie die Mondtafeln \Name{Kh.}’s berechnet sind, ist mir nicht klar geworden; die grösste Gleichung beträgt bei 90° mittlerer Anomalie 4° 56′, dies entspricht einem Epizykelradius von c. 5\textsuperscript{p} 10′, anstatt 5\textsuperscript{p} 15′, wie \Name{Batt.} hat; berechnet man aber die Gleichung für andere Anomalien (\emph{m}) nach der Formel\par
\LCen{tg aeq. anom. = \FracT{\emph{e} sin \emph{m}}{1 + \emph{e} cos \emph{m}},}
\noindent worin \emph{e} also = \FracT{5\textsuperscript{p} 10′}{60\textsuperscript{p}} = 0,08611 zu setzen ist, so findet man keine Übereinstimmung, es müssen mithin eine der oben genannten, oder beide Ungleichheiten doch wohl berücksichtigt worden sein, in welcher Weise aber konnten wir nicht herausfinden.\par
In den Tafel- und Kolonnenüberschriften finden wir für das arabische \emph{Taʿdīl} = \emph{Gleichung} bald das arabische Wort in der Form \emph{Tadil}, bald das lateinische \emph{Examinatio}, \emph{Aequatio} kommt nicht vor, statt dieses Wortes hat N \emph{Coaequatio}. Das Wort \emph{elheza}, auch \emph{elheca} geschrieben, ist das arabische \emph{al-khāṣṣa} (auch \emph{al-ḥāṣṣa} geschrieben) = die (dem Planeten) eigentümliche (Bewegung), richtig wäre: \emph{al-ḥaraka al-khāṣṣa} = die (ihm) eigentümliche Bewegung, d. i. die sogenannte \emph{Anomalie}, d. h. der Bogen, den der Mond oder der Planet auf dem Epizykel vom Apogeum desselben aus bis zu einem bestimmten Zeitpunkt durchlaufen hat. Dieses Wort wird in unserm Werke, besonders in Ms. C, mit \emph{Argumentum} übersetzt; es wird verwechselt mit \emph{al-ḥiṣṣa} = Anteil, Loos, d. h. das Argument, mit dem man in eine Tafel eintritt.\par
\ShHead{k10}{{Kap. 10. Bestimmung des (wahren) Ortes der drei obern Planeten.}}{Kap. 10. Bestimmung des (wahren) Ortes der drei obern Planeten.}{Kap. 10}
\LCen{(Text p. 10—11, Tafeln 27—44.)}
Betrachten wir zuerst die \emph{Apogeen} der Planeten und der Sonne, so finden wir für dieselben im Text p. 14—15 und in den Tafeln 27—44 folgende Werte:\par
\TTab{}{llllll}{Saturn & Jupiter & Mars & Venus & Merkur & Sonne\\
244° 55′ & 172° 32′ & 128° 24′ & 81° 15′ & 224° 54′ & 77° 55′.\\}
Diese Zahlen stimmen, auch wenn die \emph{Praezession} berücksichtigt wird, weder mit denen des \Name{Ptol.} noch mit denen des \Name{Batt.}, auch nicht mit den Werten im \emph{Sūrya-Siddhānta} und in der \emph{Panchasiddhāntikā} überein.\PrNote{1}{46}{Vergl. \Name{Burgess}, l. c. p. 216 u. 427; ebenso \emph{the Panchasiddhāntikā of Varāha Mihira}, ed. by G. \Name{Thibaut}, etc., Benares 1889, p. 93 der engl. Übersetzung.} Besonders weichen die Werte für Jupiter, Merkur und Venus in den genannten Werken wesentlich von einander ab; der Wert für das Apogeum der Sonne stimmt, wenn wir für 55′ 15′ lesen, wie wir oben (p. 43) schon bemerkt haben, mit dem Werte, den der arabische \emph{Sindhind} nach dem Zeugnis \Name{Ibn Hibintās} gegeben hat; ebenso der Wert für Jupiter mit demjenigen der „erprobten Tafeln“ nach \Name{Ibn Yūnus}\PrNote{2}{46}{\Name{Batt.}, ed. \Name{Nallino}, I, 218 u. 239—242.}. Am stärksten weicht der Wert für Merkur von denen der übrigen Tafeln ab, in denen er nicht über 202° hinaus geht, doch ist davon der \emph{Sūrya-Siddhānta} auszunehmen, in welchem \Pg{47}das Apogeum des Merkur zu 220° 28′ angegeben wird, immerhin noch c. 4\textsuperscript{1}/\textsubscript{2}° geringer als bei \Name{Kh.} Die Übereinstimmung des Jupiter-Apogeums bei \Name{Kh.} und den „erprobten Tafeln“ bestärkt uns in der oben (p. 32) schon ausgesprochenen Ansicht, dass gewisse Angaben der Tafeln \Name{Kh.}’s den „erprobten Tafeln“ der Astronomen \Name{Al-Ma’mūns} entnommen sein könnten. Allerdings weicht \Name{Kh.} wieder (wenn man sich wenigstens auf die Berichte des \Name{Ibn Yūnus} über die „erprobten Tafeln“ verlassen kann) darin von diesen Tafeln ab, dass er die Länge des Apogeums der Venus nicht gleich der des Apogeums der Sonne annimmt.\par
Ich gebe im folgenden zum bessern Verständnis dieser Fragen eine kurze Darstellung der Bewegung eines obern Planeten nach \Name{Ptol.} und \Name{Batt.}, ich schliesse mich möglichst nahe an \Name{Nallino} an.\PrNote{1}{47}{Ibid. II, 238—241.}\par
Es wird angenommen, der Planet bewege sich auf einem \emph{Epizykel}, dessen Centrum\PrNote{2}{47}{Da in der Folge oft deutsche mit lateinischen Bezeichnungen abwechseln, schreibe ich der Einheitlichkeit wegen stets „Centrum“ statt „Zentrum“.} \emph{H} sich auf dem in Bezug auf die Erde \emph{E} exzentrischen Kreise mit dem Mittelpunkt \emph{M}, dem sogenannten \emph{Deferens}, mit ungleicher Winkelgeschwindigkeit bewege, und zwar sowohl in Bezug auf den Punkt \emph{M} als auf den Punkt \emph{E}. Das Centrum \emph{H} bewege sich aber gleichförmig auf einem dritten fingierten Kreis (ich lasse diesen in der Zeichnung weg) mit dem Centrum \emph{E′} (\emph{E′M} = \emph{ME}), dem sogenannten \emph{Aequans}, oder besser, die Bewegung des Punktes \emph{H} erscheine von diesem Punkt \emph{E′} aus gleichförmig. Sowohl der Planet auf dem Epizykel, als auch das Centrum des Epizykels auf dem Deferens bewegen sich von Westen nach Osten. Die obern Planeten vollenden ihren Umkreis im \emph{Epizykel} in einem siderischen Jahr, die Centren ihrer Epizykeln ihren Umkreis im \emph{Deferens} in verschiedenen Zeiten. \emph{EM} ist die Exzentrizität der Planetenbahn, \emph{EE′} die doppelte. Das \emph{wahre Apogeum} des Epizykels ist in jeder Lage des Punktes \emph{H} der Punkt, in welchem die Verlängerung von \emph{EH} die Ekliptik trifft (in unserer Fig. also \emph{R}), das \emph{mittlere Apogeum} der Punkt, in welchem die Verlängerung von \emph{E′H} die Ekliptik trifft (in unserer Fig. also \emph{Q}). Beide Punkte fallen zusammen, wenn der Mittelpunkt des Epizykels im Apogeum \emph{G} oder im Perigeum \emph{K} des Deferens sich befindet. \emph{AFB} sei die Ekliptik, das Apogeum \emph{G} habe in der Ekliptik die Länge \emph{FA}, das Centrum \emph{H} des Epizykels hat nach seiner mittlern Bewegung um das Centrum \emph{E′} des Aequans die Länge \emph{FQ}, nach seiner wahren Bewegung aber aus dem Centrum der Erde \emph{E} gesehen die Länge \emph{FR}; die Differenz zwischen beiden, der mittlern und der wahren Länge, d. h. der Bogen \emph{RQ}, \Pg{48}wird von \Name{Batt.} die \emph{Gleichung der Anomalie und des Centrums} oder auch nur \emph{Gleichung} \emph{des Centrums} genannt, sie ist auch die Differenz zwischen dem \emph{mittlern} und \emph{wahren} \emph{Apogeum} des Epizykels. — Diese Gleichung wird durch den ∢ \emph{E′HE} gemessen; zieht man \emph{MS} und \emph{EN} senkrecht auf die Verlängerung von \emph{QHE′}, so hat man aus dem rechtwinkligen Dreieck \emph{ENH}:\par
\SuFig{47}
\LCen{sin \emph{E′HE} = \FracT{\emph{EN}}{\emph{EH}}, oder tg \emph{E′HE} = \FracT{\emph{EN}}{\emph{HN}}.}
Es sei nun \emph{m} = Bogen \emph{AQ}, d. h. die Differenz zwischen der mittlern Länge des Planeten und derjenigen des Apogeums des exzentrischen Kreises, welcher Bogen durch den ∢ \emph{AE′Q} gemessen wird, und von den Arabern das \emph{Centrum} (\emph{al-markaz}) genannt wurde, weil er aus dem Centrum des \emph{Aequans} gemessen gedacht wird; ferner sei \emph{e} die Exzentrizität \emph{EM} = \emph{E′M}, \emph{\Gr{ρ}} = \emph{HM} = Radius des Deferens, so findet man leicht:\par
\LCen{tg aeq. centri = tg \emph{E′HE} = \FracT{2\emph{e} sin \emph{m}}{\ensuremath{\sqrt{\text{\emph{\Gr{ρ}}\textsuperscript{2} − (\FracT{\emph{e} sin \emph{m}}{\emph{R}})\textsuperscript{2}}}} + \FracT{\emph{e} cos \emph{m}}{\emph{R}}}\PrNote{1}{48}{\emph{R} bedeutet hier 60\textsuperscript{p}, da die trigonom. Funktionen der Araber sich immer auf einen Kreis mit dem Radius 60 beziehen; in der zweiten Formel ist der Radius des Kreises = 1 statt = 60 angenommen.},}
\noindent oder \emph{R} = 1, und \FracT{\emph{e}}{\emph{\Gr{ρ}}} = \emph{e}\textsubscript{1} gesetzt:\par
\LCen{tg \emph{E′HE} = \FracT{2\emph{e}\textsubscript{1} sin \emph{m}}{\ensuremath{\sqrt{\text{1 − (\emph{e}\textsubscript{1} sin \emph{m})\textsuperscript{2}}}} + \emph{e}\textsubscript{1} cos \emph{m}}\PrNote{2}{48}{Wollte man den ∢ \emph{E′HE} mit Hilfe des Sinus bestimmen, was sehr wahrscheinlich \Name{Batt.} getan hat, so würde die Formel wesentlich komplizierter (vergl. \Name{Batt.} ed. \Name{Nallino}, II, 240).}.}
Die \emph{Gleichung der Anomalie und des Centrums} mit Hilfe dieser Formeln bestimmt ergibt die Werte, die bei \Name{Batt.} in den Tafeln der Gleichungen der Planeten (ed. \Name{Nallino} II, 108—137) in Kolonne III stehen. Es muss aber an der Länge der Planeten noch eine andere Korrektur vorgenommen werden, die abhängig ist von der Stellung des Planeten im Epizykel. Der Planet sei in \emph{P} (s. folg. Fig.), es wird der Bogen \emph{RT}, oder der ∢ \emph{RET} gesucht; zieht man \emph{PS} senkrecht auf \emph{ER}, so ist:\par
\LCen{sin \emph{RET} = \FracT{\emph{PS}}{\emph{EP}} = \FracT{\emph{PS}}{Geozentr. Dist. d. Plan.},}
\noindent aber \emph{PS} = \emph{PH} · sin \emph{RHP} = \emph{r} sin \emph{\Gr{ψ}}, wo \emph{r} der Radius des Epizykels, in Dezimalteilen des Radius des Deferens oder des Aequans (\emph{MH} = 1) ausgedrückt ist, und \emph{\Gr{ψ}} den Winkel (Bogen) bedeutet, den der Planet vom Apogeum des Epizykels an bis zum Ort \emph{P} beschrieben hat, d. h. die \emph{Anomalie}. Die Distanz \emph{EP} des Planeten von der Erde ist aber = \ensuremath{\sqrt{\text{(\emph{EH} + \emph{HS})\textsuperscript{2} + \emph{PS}\textsuperscript{2}}}} = \ensuremath{\sqrt{\text{(Dist. centri epic. + \emph{r} cos \emph{\Gr{ψ}})\textsuperscript{2} + (\emph{r} sin \emph{\Gr{ψ}})\textsuperscript{2}}}}, also\par
\LCen{sin \emph{RET} = \FracT{\emph{r} sin \emph{\Gr{ψ}}}{\ensuremath{\sqrt{\text{(Dist. centri epic. + \emph{r} cos \emph{\Gr{ψ}})\textsuperscript{2} + (\emph{r} sin \emph{\Gr{ψ}})\textsuperscript{2}}}}}.}
\noindent Dieser Winkel wird die \emph{Gleichung der Anomalie} genannt, er ist der Unterschied zwischen der wahren Länge des Centrums \emph{H} des Epizykels und der wahren Länge des Planeten in der Ekliptik. Durch die Tangens ausgedrückt, findet man einfacher:\par
\LCen{\Pg{49}tg \emph{RET} = \FracT{\emph{PS}}{\emph{ES}} = \FracT{\emph{PS}}{\emph{EH} + \emph{HS}} = \FracT{\emph{r} sin \emph{\Gr{ψ}}}{Dist. centri epic. + \emph{r} cos \emph{\Gr{ψ}}}.}
Diese \emph{Gleichung der Anomalie} ändert sich, wie man sieht, mit der variabeln Distanz des Centrums des Epizykels von der Erde; \Name{Batt.} hat in Kol. VI die Gleichung der Anomalie für eine mittlere Distanz gegeben, Kol. V u. VII dienen dazu, die Korrekturen für die Abweichung der übrigen Distanzen von der mittlern zu bestimmen; auf Einzelheiten können wir hier nicht eintreten (s. das Beispiel unten).\par
\SuFig{49}
Was nun die Tafeln \Name{Kh.}’s anbetrifft, so lässt er in erster Linie die Kol. V u. VII bei \Name{Batt.}, durch welche die von der geozentrischen Distanz des Epizykelcentrums abhängige Gleichung der Anomalie korrigiert wird, weg. Dagegen hat \Name{Kh.} eine Kolonne, überschrieben mit \emph{Sublimatio} \emph{Saturni examinata}, oder besser \emph{Apogeum} \emph{Saturni aequatum}, deren Werte zwischen 8\textsuperscript{s} 4° 55′ (= 244° 55′ = wirkliches Apogeum des Saturns) und 8\textsuperscript{s} 2° 3′ (= 242° 3′) variieren. Dies ist nun wohl der Punkt, auf den sich die Angaben bei einigen arabischen Autoren über die Tafeln \Name{Kh.}’s beziehen. Ich habe oben (p. 33) schon angeführt, dass \Name{Ibn al-Adamī} berichtet hat, dass \Name{Kh.} seine Gleichungen (der Planeten) nach der Methode der Perser (also wahrscheinlich nach den Tafeln des \emph{Shāh}) berechnet habe; ich muss nun hier noch hinzufügen, dass \Name{Abū Naṣr Manṣūr b. ʿAlī b. ʿIrāḳ} (c. 950—1000)\PrNote{1}{49}{Vergl. \Name{Suter}, in \emph{Abhandlgn. zur Gesch. der mathem. Wissensch.} X, 81.} eine Abhandlung an \Name{Al-Bīrūnī} gerichtet hat „über die Gründe der \emph{Halbierung} der \emph{Gleichung} bei den Astronomen die dem Sindhind folgten“.\PrNote{2}{49}{Vergl. \Name{Albērūnī}, \emph{Chronologie orientalischer Völker}, ed. \Name{Sachau}, Leipzig, 1878, p. XXXXVII.} Wie verhält es sich nun mit dieser \emph{Halbierung} der \emph{Gleichung}? Schon M. \Name{Chasles} hat in der oben (p. VII der Einleitung) zitierten Abhandlung diese Frage berührt, aber seine Darstellung ist in gewissen Punkten nicht ganz klar und auch nicht ganz richtig. Er sagt p. 849: \emph{Former un apogée fictif, c’est comme si l’on donnait une équation fictive à l’apogée réel. Et en effet, j’ai trouvé depuis cette équation ou la manière} \emph{de la former dans d’autres tables que j’ai reconnues être imitées du Sindhind et dans} \emph{lesquelles ces traces manifestes d’une astronomie étrangère avaient échappé à l’attention} \emph{des astronomes historiens. L’équation en question est précisément la moitié de l’équation} \emph{du centre, c’est ainsi que l’auteur la désigne. C’est la prosthaphérèse de longitude de} \emph{Ptolemée.} — Es ist nun wohl richtig, dass \Name{Kh.} auch das \emph{Apogeum} korrigiert, und nicht nur die \emph{Anomalie} und das \emph{Centrum} des Planeten; es ist auch möglich, dass diese Korrektur des Apogeums ein Ersatz für den von den Indern, bezw. Persern fallen\Pg{50}gelassenen \emph{Aequans} des \Name{Ptol.} sein soll; \Name{Chasles} irrt sich aber, oder verschreibt sich, wenn er sagt: \emph{L’équation en question est précisément la moitié de l’équation du} \emph{centre}; wir haben gefunden, dass die in Frage kommende Gleichung (des Apogeums) bei \Name{Kh.} die \emph{Hälfte der Gleichung der Anomalie} ist. Die Sache verhält sich so:\par
Die Gleichung der Anomalie (in unsern Tafeln \emph{Examinatio argumenti}) wird halbiert; die eine Hälfte wird als Gleichung (Korrektur) des \emph{Apogeums} von diesem abgezogen, und ergibt so das korrigierte Apogeum, das in der zweiten Hauptkolonne (vergl. z. B. Tafel 27 für Saturn), überschrieben \emph{Sublimatio examinata}, verzeichnet ist; die andere Hälfte wird wahrscheinlich zur Korrektur der \emph{Gleichung} des \emph{Centrums} verwendet, in welcher Weise aber, haben wir nicht herausgefunden. Wir haben verschiedene Proben gemacht, und dabei diese Hälfte das eine mal gleich, das andere mal viel grösser, ein drittes mal bedeutend kleiner wie die Gleichung des Centrums gefunden. Ich gebe hier zwei von diesen Proben, indem ich die Zahlen bei \Name{Kh.} mit den entsprechenden bei \Name{Batt.} vergleiche, die von denen des \Name{Ptol.} wenig abweichen.\par
Wir nehmen zur Vergleichung: 1) die Daten beider Tafeln, die zum Argument 70° des Saturns (bei \Name{Kh.} Tafel 29, bei \Name{Batt.} II, 110) gehören:\par
\TTab{}{llll}{\Name{Batt.} &  & Aequat. (anomal. et) centri & Aequat. anomaliae\\
 &  & 6° 2′ & 5° 37′\\
\Name{Kh.} & Sublim. examin. & Examin. centri & Examin. argumenti (anomaliae)\\
 & 242° 20′ & 8° 1′ & 5° 10′\\}
\noindent Halbieren wir die \emph{Gleichung der Anomalie} bei \Name{Kh.}, also 5° 10′, so erhalten wir 2° 35′, diese von dem wirklichen Apogeum des Saturns, das p. 14 des Textes zu 244° 55′ angegeben ist, subtrahiert, gibt die \emph{Sublimatio examinata} = 242° 20′; diese Hälfte zur Gleichung des Centrums bei \Name{Batt.} = 6° 2′ addiert, gibt 8° 37′, was von der Gleichung des Centrums bei \Name{Kh.}, nämlich 8° 1′, um 36′ abweicht.\par
2) die Daten beider Tafeln, die zum Argument 70° des Jupiters (bei \Name{Kh.} Tafel 35, bei \Name{Batt.} II, 116) gehören:\par
\TTab{}{llll}{\Name{Batt.} &  & Aequat. (anomal. et) centri & Aequat. anomaliae\\
 &  & 4° 52′ & 9° 36′\\
\Name{Kh.} & Sublim. exam. & Examin. centri & Examin. argumenti (anomaliae)\\
 & 167° 50′ & 4° 44′ & 9° 25′\\}
\noindent Halbiert man die \emph{Gleichung der Anomalie} bei \Name{Kh.}, also 9° 25′, so erhält man 4° 42′, diese von dem wirklichen Apogeum des Jupiters, das p. 14 des Textes zu 172° 32′ angegeben ist, subtrahiert, gibt die \emph{Sublimatio examinata} =167° 50′; diese Hälfte ist hier nur um 2′ kleiner als die Gleichung des Centrums bei \Name{Kh.} (vergl. Nachträge).\par
Die Gründe dieses Verfahrens sind uns, wie schon gesagt, nicht klar geworden, wir haben nur soviel herausgefunden, dass man ungefähr auf denselben wahren Ort des Planeten kommt, ob man nach der Methode \Name{Batt.}’s, oder nach der \Name{Kh.}’s vorgehe, vorausgesetzt, dass man bei letzterem die \emph{Praezession} berücksichtige, was er eben nicht getan hat. Sehr bedauert aber haben wir bei unsrer Kommentierungs-Arbeit, \Pg{51}und besonders bei diesem Kapitel über die wahren Örter der Planeten, dass die „Gründe der Tafeln des \Name{Kh.}“ von \Name{Al-Bīrūnī}\PrNote{1}{51}{Oder \Name{Aḥmed b. al-Muthannā}, vergl. \emph{Biblioth. mathem.} 3. Folge, XII, p. 282.}, in der hebräischen Übersetzung des \Name{Ibn ʿEzrā} noch existierend, noch nicht zur Veröffentlichung gelangt sind.\par
Sehen wir noch zu, was der \emph{Sūrya-Siddhānta} über die Bestimmung des wahren Ortes der Planeten enthält. Seine Regeln\PrNote{2}{51}{\emph{Transl.} \Name{Burgess}, p. 211—216.} sind wesentlich komplizierter als diejenigen \Name{Kh.}’s, woraus wir wohl den Schluss ziehen dürfen, dass schon die persischen Tafeln des \emph{Shāh} eine Vereinfachung der indischen Methode vorgenommen hatten. Ich führe hier nur die Verse 43 u. 44 (des II. Buches) in der engl. Übersetzung von E. \Name{Burgess}\PrNote{3}{51}{Ibid. p. 214—215.} an:\par
43. \emph{The process of correction for the apsis is the only one required for the sun and} \emph{moon; for Mars and the other planets are prescribed that for the conjunction, that for} \emph{the apsis, again that for the apsis and that for the conjunction — four in succession.}\par
44. \emph{To the mean place of the planet apply half the equation of the conjunction,} \emph{likewise half the equation of the apsis; to the mean place of the planet apply the whole} \emph{equation of the apsis and also that of the conjunction.}\par
Mit diesen Regeln würde man ohne Kommentar wohl nicht viel anfangen können, wir sehen nur soviel daraus, dass es sich dabei auch um \emph{Halbierung} der \emph{Gleichung} handelt. \Name{Burgess} kommentiert diese Verse in folgender Weise:\par
\emph{The phraseology of the text is not entirely explicit, and would bear, if taken alone,} \emph{a different interpretation from that which the commentary puts upon it, and which the} \emph{rules to be given later show to be its true meaning; this is as follows: first calculate} \emph{from the mean place of the planet the equation of the conjunction, and apply the half} \emph{of it to the mean place; from the position thus obtained calculate the equation of the} \emph{apsis, and apply half of it to the longitude as already once equated; from this result} \emph{find once more the equation of the apsis and apply it to the original mean place of the} \emph{planet; and finally calculate from and apply to this last place the whole equation of} \emph{the conjunction.}\par
\Name{Burgess} gibt dann Beispiele für die Berechnung der wahren Örter der fünf Planeten nach diesen Regeln. Wir haben uns lange mit der Vergleichung dieser Berechnungen mit den nach den Regeln \Name{Kh.}’s ausgeführten beschäftigt, aber den wahren Zusammenhang nicht herausfinden können. Im \emph{Sūrya-Siddhānta} wird zwei mal eine Gleichung halbiert: zuerst die \emph{Gleichung der Konjunktion} (bei uns \emph{Gleichung} \emph{des Centrums}), und die Hälfte dieser Gleichung der mittlern Länge des Planeten hinzugefügt; hierauf wird die \emph{Gleichung der Apsis} (des Epizykels, bei uns \emph{Gleichung der} \emph{Anomalie}) halbiert, und die Hälfte wieder der neuen, korrigierten Länge des Planeten hinzugefügt; dann wird von dieser zum zweiten mal korrigierten Länge wieder die \emph{Gleichung der Anomalie} bestimmt und diese zur ursprünglichen mittlern Länge addiert, endlich wird von diesem Resultate die \emph{Gleichung des Centrums} bestimmt und dieselbe zu dem vorhin erhaltenen Resultate addiert, so hat man die \emph{wahre Länge} des Planeten. \Name{Burgess} hat nach diesen Regeln den wahren Ort des Saturns für \Pg{52}den 1. Jan. 1860 für den Meridian von Washington bestimmt und denselben um c. 11° grösser als die mittlere Länge gefunden, wir haben ihn nach den Regeln \Name{Kh.}’s und mit denselben Angaben, wie sie \Name{Burgess} machte, nur um c. 3° grösser gefunden; dies ist ein so starker Unterschied, dass man fast annehmen muss, \Name{Burgess} habe die Regeln des \emph{Sūrya-Siddhānta} nicht richtig aufgefasst oder angewandt. In jedem Falle aber müssen, wie schon angedeutet worden ist, die Regeln der persischen Tafeln des \emph{Shāh}, wenn ihnen \Name{Kh.} wirklich gefolgt ist, ziemlich von denjenigen des \emph{Sūrya-}\emph{Siddhānta} abgewichen sein; von den \emph{zwei} Halbierungen von Gleichungen, die \Name{Burgess} in den indischen Tafeln gefunden hat, ist bei \Name{Kh.} unserer Ansicht nach nur \emph{eine} geblieben.\par
Im folgenden geben wir als Beispiel für die Bestimmung des \emph{wahren Ortes} eines obern Planeten diejenige für \emph{Saturn} und zwar sowohl nach den Tafeln \Name{Batt.}’s als auch nach denen \Name{Kh.}’s.\par
\emph{Berechnung des wahren Ortes des Saturns} für den Anfang (Mittag) des 15. Ṣafar des Jahres 540 d. H.\par
\LCen{1. Nach \Name{Al-Battānī}.}
\TTab{}{llrr}{Mittlere Länge der Sonne & (nach den Tafeln II, 19—23) & = & 140° 46′\\
„ „ des Saturns & ( „ „ „ II, 24—28) & = & 36° 13′ (396° 13′)\\
 & Anomalie des Saturns: &  & 104° 33′\\
Mittlere Länge des Saturns & = & 396° 13′ & \\
Apogeum (im J. 540)\PrMark{1} & = & 248° 30′ & \\
Centrum & = & 147° 43′ & \\
Gleichung des Centrums & = & 3° 37′ 40″\PrMark{2} (nach Tafel II, 112) & \\
Centrum aequatum & = & 144° 5′ 20″ & \\
Anomalie & = & 104° 33′ & \\
Gleichung des Centrums & = & 3° 37′ 40″\PrMark{2} & \\
Anomalia aequata & = & 108° 10′ 40″ & \\}\PrText{1}{52}{Hier ist die Praezession von 266 bis 540 d. H. in Berücksichtigung gezogen, das Apogeum ist also um (\FracT{274}{68})° = 4° 2′ grösser als es \Name{Batt.} angibt (244° 28′).}\PrText{2}{52}{Ist das Centrum grösser als 180°, so muss die Gleichung des Centrums zum letztern addiert, dagegen von der Anomalie subtrahiert werden.}
Der Anomal. aeq. von 108° 10′ 40″ entsprechen (in Tafel II, 111) in den Kolonnen VI und VII die Zahlen 6° 6′ und 0° 25′, in der Kolonne IV die Zahl 20′, es muss nun 0° 25′ im Verhältnis 20′ ∶ 60′ verkleinert werden, dies gibt 8′ 20″\PrNote{3}{52}{Sind die Differenzen, die dem Centrum aequat. (hier 144° 5′) in der IV. Kolonne entsprechen, abnehmend, so muss man die Zahlen nehmen, die der Anomal. aequata in den Kol. VI u. V entsprechen.}; dies addiert man zu der Zahl der VI. Kolonne, also zu 6° 6′, dies gibt 6° 14′ 20″, dies zum Centrum aequat. addiert\PrNote{4}{52}{Zu subtrahieren, wenn die Anomal. aeq. grösser als 180° ist.}, gibt:\par
\TTab{\Pg{53}}{llllrl}{ & Centrum aequat. &  & = & 144° 5′ 20″ & \\
 & Aequat. anomal.corr. &  & = & 6° 14′ 20″ & \\
 &  &  &  & 150° 19′ 40″ & \\
 &  & Apogeum & = & 248° 30′ & \\
 &  & addiert: & = & 398° 50′ & \\
 &  &  &  & —360° & \\
 &  &  & = & 38° 50′ = \emph{wahre Länge} & \\}
\noindent d. h. Saturn befand sich zu der gegebenen Zeit in 8° 50′ des Stiers.\par
\LCen{2. Nach \Name{Al-Khwārizmī}.}
\TTab{}{lcr}{Mittlere Länge der Sonne (nach den Tafeln 4 u. 5, s. oben p. 42) & = & 131° 1′\PrMark{1}\\
„ „ des Saturns (nach den Tafeln 9 u. 10) & = & 26° 33′ (386° 33′)\\
\hspace*{7mm}Anomalie (Argumentum) & = & 104° 28′\\
\hspace*{7mm}Mittlere Länge des Saturns & = & 386° 33′\\
\hspace*{7mm}Sublimatio (Apogeum) definita (für 104° 28′) & = & 242° 5′\PrMark{2}\\
\hspace*{14mm}Centrum & = & 144° 28′\\
\hspace*{7mm}Hierzu gehört (nach Tafel 31) die Examinatio centri & = & 4° 56′ 30″\PrMark{3}\\
\hspace*{14mm}subtrahiert: & = & 139° 31′ 30″\\}\PrText{1}{53}{Die Sekunden lassen wir weg, wenn sie unter 30 sind, und runden sie zu 1′ auf, wenn sie über 30 sind.}\PrText{2}{53}{Nach den Regeln des Textes muss man, wenn die Anomalie grösser als 180° ist, zu der Sublim. examin. noch die Examin. argumenti (\emph{elheza}) addieren, und die Summe von der mittlern Länge des Planeten subtrahieren.}\PrText{3}{53}{Ist das Centrum grösser als 180°, so muss die Examin. centri zum Centrum addiert, dagegen von der Anomalie subtrahiert werden.}
Dies ist das Centrum aequatum oder examinatum.\par
\TTab{}{llllrl}{ & Anomalie &  & = & 104° 28′ & \\
 & Examinatio centri &  & = & 4° 56′ 30″\PrMark{3} & \\
 &  & addiert: &  & 109° 24′ 30″ & \\}
Dies ist das Argumentum (Anomalia) examinatum. Zu diesem wird in Tafel 30 die Examinatio argumenti (\emph{elheza}), d. i. die Gleichung der Anomalie gesucht, sie ist = 5° 35′ 35″, diese ist zum Centrum examinatum = 139° 31′ 30″ zu addieren\PrNote{4}{53}{Wenn das Argumentum (Anomalia) examinatum kleiner als 180° ist, dagegen vom Centrum examinatum zu subtrahieren, wenn das Argumentum examinatum grösser als 180° ist.}, dies gibt 145° 7′: diese Grösse nennt \Name{Kh.} das Centrum ultimum; addiert man dazu wieder die Sublimatio examinata = 242° 5′, so hat man die \emph{wahre Länge} des Saturns für die gegebene Zeit, also = 387° 12′ = 27° 12′, d. h. der Saturn befand sich in 27° 12′ des Widders.\par
\Pg{54}Der Fehler von c. 11° gegenüber der Bestimmung des wahren Ortes nach \Name{Batt.} rührt in erster Linie von der kleinern mittlern Länge des Saturns bei \Name{Kh.} her, die in Folge der Nichtbeachtung der Praezession bei \Name{Kh.} um c. 10° kleiner ist als bei \Name{Batt.}, in zweiter Linie aber auch von abweichenden Werten in den Gleichungen des Centrums und der Anomalie. Berücksichtigt man auch bei \Name{Kh.} die Praezession, verfährt aber im übrigen nach seiner Methode, so erhält man für den wahren Ort des Saturns c. 43′ weniger als nach der Methode \Name{Batt.}’s.\par
\ShHead{k11}{{Kap. 11. Bestimmung des (wahren) Ortes der zwei untern Planeten.}}{Kap. 11. Bestimmung des (wahren) Ortes der zwei untern Planeten.}{Kap. 11}
\LCen{(Text p. 12, Tafeln 45—56.)}
\Name{Kh.} bemerkt, dass der wahre Ort von Venus und Merkur auf die gleiche Weise bestimmt werde, wie bei den obern Planeten, dass die mittlere Länge für diese beiden Planeten aber dieselbe sei wie die der Sonne, und dass in den Tafeln für die mittlere Bahn dieser Planeten (Tafeln 15 u. 16) statt der mittlern Länge die Anomalie angegeben sei\PrNote{1}{54}{Dies will der in seinem ersten Teil etwas unklare Satz sagen: \emph{quod eorum in libro scriptum} \emph{est argumentum atque eorundem et solis unum idemque est elwacat.}}. In ähnlicher Weise drückt sich auch \Name{Batt.}\PrNote{2}{54}{Ed. \Name{Nallino}, I, 113.} aus.\par
Wir geben auch hier ein Beispiel für den Planeten Venus und verweisen für die etwas von der der obern Planeten abweichende Theorie und Berechnung der Gleichungen (besonders für Merkur) auf \Name{Batt.}\PrNote{3}{54}{Ibid. II, 243–244.}\par
\emph{Bestimmung des wahren Ortes der Venus} für Mittag den 15. Ṣafar des Jahres 540 d. H.\par
\TTab{}{lcr@{}l}{Anomalie der Venus am Ende des 510. Jahres (nach Tafel 15 u. 16) &  & 232° 45′ & \\
\hspace*{7mm}Zunahme in 29 Jahren &  & 216° 15′ & \\
\hspace*{7mm}„ „ 1 Monat &  & 18° 30′ & \\
\hspace*{7mm}„ „ 14 Tagen &  & 8° 38′ & \\
\hspace*{14mm}Summa: &  & 476° 8′ & \\
 &  & — 360° & \\
\hspace*{7mm}Anomalie & = & 116° 8′ & \\
Mittlere Länge wie die der Sonne & = & 131° 1′ & \ (s. p. 42 u. 53)\\
Sublimatio (Apog.) exam. für 116° 8′ (nach Tafel 48) & = & 59° 9′ & \\
\hspace*{7mm}Centrum & = & 71° 52′ & \\}
\TTab{}{lrlr}{Centrum & 71° 52′ & Anomalie & 116° 8′\\
Examin. Centri (nach Tafel 47) & 2° 7′ & Exam. Centri & 2° 7′\\
Centrum aequat. & 69° 45′ & Argument. exam. & 118° 15′\\}
\noindent Zu diesem Argum. exam. findet man in Tafel 48 als Gleichung der Anomalie (Examinatio elheza) = 44° 43\textsuperscript{1}/\textsubscript{2}′, diese ist zum Centrum aequat. zu addieren, gibt 114° 28\textsuperscript{1}/\textsubscript{2}′, dies ist das Centrum ultimum; hiezu die Sublim. examin. (= 59° 9′) addiert, gibt \Pg{55}173° 37\textsuperscript{1}/\textsubscript{2}′; dies war die \emph{wahre Länge} der Venus zu der gegebenen Zeit, d. h. dieselbe befand sich in 23° 37\textsuperscript{1}/\textsubscript{2}′ der Jungfrau.\par
Nach den Tafeln \Name{Batt.}’s findet man die wahre Länge = 181° 17′. Dass hier der Unterschied nicht 10° wie bei Saturn, sondern nur etwa 7° 40′ beträgt, rührt davon her, dass die mittlere Anomalie der Venus bei \Name{Kh.} c. 5° grösser ist als bei \Name{Batt.}\par
\ShHead{k12}{{Kap. 12. Bestimmung der Länge der Mondknoten.}}{Kap. 12. Bestimmung der L\80\344nge der Mondknoten.}{Kap. 12}
\LCen{(Text p. 12, Tafeln 19 u. 20.)}
Es wird wie bei \Name{Batt.} nur der aufsteigende Knoten (Drachenkopf) berücksichtigt, weil die Länge des absteigenden (Drachenschwanzes) um 180° von jenem abweicht. Die mittlere Länge wird berechnet wie die der Sonne und des Mondes nach den Tafeln 19 u. 20 für jeden gegebenen Zeitpunkt, das Ergebnis wird dann von 360° abgezogen, weil die Bewegung der Knoten retrograd ist, der Rest ist die wahre Länge des Knotens. Ich unterlasse es hiefür ein Beispiel zu geben.\par
\ShHead{k13}{{Kap. 13. Über die Stationen und das Vor- und Rückwärtsschreiten der Planeten.}}{Kap. 13. \80\334ber die Stationen und das Vor- und R\80\374ckw\80\344rtsschreiten der Planeten.}{Kap. 13}
\LCen{(Text p. 12, Tafeln 27—56.)}
\Name{Kh.} stellt für diese Bestimmungen keine eigenen Tafeln auf, wie \Name{Batt.} II, 138 u. 139, sondern hat in den Tafeln für die Gleichungen der Planeten eine besondere Kolonne hiefür, betitelt \emph{Statio prima}; die Kolonne \emph{Statio secunda} bei \Name{Batt.}, die nur die Ergänzungen der Zahlen der \emph{Statio prima} zu 360° enthält, lässt \Name{Kh.} weg.\par
Die Regel ist folgende: Für irgend einen gegebenen Zeitpunkt bestimme man wie bei der Berechnung des wahren Ortes des Planeten sein \emph{Centrum aequat.} (\emph{examinat.}), suche zu diesem Argument die \emph{Statio prima}, subtrahiere sie von 360°, so hat man die \emph{Statio secunda}; dann bestimme man auch die \emph{Anomalia} (\emph{elheza}) \emph{examinata} des Planeten in diesem Zeitpunkte, ist diese einer der beiden Stationen gleich, so ist der Planet stationnär, ist sie aber zwischen den beiden, also grösser als die erste und kleiner als die zweite, so ist er rückwärtsgehend, im andern Falle (also kleiner als die erste, oder grösser als die zweite) vorwärtsschreitend.\PrNote{1}{55}{Der zweite Satz bei \Name{Batt.}: \emph{si contra maior secunda statione et minor prima, directus}, hat einen kleinen Fehler, denn so ist der Fall unmöglich, es muss einfach statt \emph{et} heissen \emph{aut}; der Fehler befindet sich schon im arab. Text, wo statt \emph{wa} stehen sollte \emph{aw} (au). (Ed. \Name{Nallino}, I, 114 u. III, 173).}\par
Ganz gleich lautet die Regel bei \Name{Batt.} (I, 114), nur lässt dieser (wohl weil er es für selbstverständlich hielt) den Fall weg, wo die Anomal. exam. einer der beiden Stationen gleich ist.\par
\emph{Beispiel}: Wie verhielt es sich in dieser Beziehung mit Saturn am Mittag des 15. Ṣafar des Jahres 540 d. H.?\par
Wir haben oben (p. 53) für Saturn gefunden:\par
\TTab{}{lllll}{ & Centrum aequatum &  & Anomalia aequata & \\
 & 139° 31\textsuperscript{1}/\textsubscript{2}′ &  & 109° 24\textsuperscript{1}/\textsubscript{2}′ & \\}
\par{\raggedleft \Pg{56}Zu 139°\PrNote{1}{56}{Ich nehme nur die ganzen Grade.} gehört in Tafel 31 die \emph{Statio prima} 115° 10′\par}
\par{\raggedleft also ist die \emph{Statio secunda} = 244° 50′\par}
Nun ist die \emph{Anomal. aeq.} kleiner als die erste Station, also war Saturn an jenem Tage \emph{vorwärtsschreitend} (\emph{rechtläufig}). Die Regel ist wohl ohne weitern Kommentar zu verstehen.\par
\ShHead{k14}{{Kap. 14. Über die Zeit der Rechtläufigkeit und Rückläufigkeit.}}{Kap. 14. \80\334ber die Zeit der Rechtl\80\344ufigkeit und R\80\374ckl\80\344ufigkeit.}{Kap. 14}
\LCen{(Text p. 12—13, Tafeln 27—56.)}
Will man die Zeit wissen, während welcher ein Planet rechtläufig oder rückläufig ist, so hat man nach \Name{Kh.} so zu verfahren:\par
a) Der Planet sei \emph{rückläufig.} Will man nun wissen, wie lange er schon rückläufig war, so nimmt man den Unterschied zwischen der \emph{Statio prima} und der \emph{Anomal. aeq.} und bestimmt, wie viel Zeit für den Planeten nötig war, um diesen Unterschied zu durchlaufen; will man aber wissen, wie lange er noch rückläufig bleibe, so nimmt man den Unterschied zwischen der \emph{Statio secunda} und der \emph{Anomal.} \emph{aeq.} und bestimmt, wie viel Zeit der Planet gebrauche, um diesen Unterschied zu durchlaufen. Um nun diese Zeiten zu finden, muss man die tägliche Bewegung der Anomalie des Planeten kennen, diese führt \Name{Batt.} in seiner Darstellung dieser Bestimmung an. \Name{Kh.} spricht von diesen täglichen Bewegungen nicht, er sagt einfach: \emph{Deinde per argumentum} (d. i. hier = log. Schluss, Verfahren) \emph{ad hoc negotium proprium, quanto tempore illud transeat, coniectabitur.} Ein mit der Sache nicht Vertrauter würde schwerlich herausfinden, was hiermit gemeint sei; da führen uns die klaren Regeln \Name{Batt.}’s auf den richtigen Weg: man muss die genannten Unterschiede zwischen den Stationen und der Anomal. aeq. durch die tägliche Bewegung der Anomalie des Planeten teilen\PrNote{2}{56}{Diese Zahlen für die tägliche Bewegung der Planeten findet man auf folgenden Tafeln (unter der Kolonnenüberschrift: \emph{Heza} (Anomalia oder Argumentum)): Tafel 9, Saturn = 57′ 8″; Tafel 11, Jupiter = 54′ 9″; Tafel 13, Mars = 27′ 42″; Tafel 16, Venus = 37′ 0″; Tafel 18, Merkur = 3° 6′ 24″.}, und erhält dann die Zahl der Tage, die der Planet schon rückläufig ist, bezw. noch rückläufig bleibt.\par
b) Der Planet sei \emph{rechtläufig.} Für diesen Fall sind die Regeln bei \Name{Batt.} sowohl als bei \Name{Kh.} unvollständig, bei letzterem noch dazu unverständlich. Man muss hier zwei Fälle unterscheiden, nämlich ob die Anomal. aeq. kleiner sei als die 1. Station, oder grösser als die 2.; in beiden Fällen kann man wieder fragen, wie lange bleibt der Planet noch rechtläufig, und wie lange war er schon rechtläufig. \Name{Batt.} betrachtet nur den ersten Fall und stellt nur die erste Frage, \Name{Kh.} betrachtet beide Fälle, stellt aber bei jedem nur eine Frage. Die vollständige Regel wäre folgende:\par
\emph{1. Fall}: Die \emph{Anomal. aeq.} ist \emph{kleiner} als die 1. Station. Will man wissen, wie lange der Planet noch rechtläufig bleibt, so nimmt man den Unterschied zwischen beiden, und dividiert ihn durch die tägliche Bewegung der Anomalie des Planeten\PrNote{3}{56}{Diesen Fall berücksichtigt \Name{Batt.} am Schlusse des 46. Kap. (ed. \Name{Nallino}, I, 114) und \Name{Kh.} am Schlusse seiner Regel (p. 13): \emph{Quod si non procul a statione prima fuerit} . . . .}. \Pg{57}Zu diesem Falle gehört unser obiges Beispiel für den Planeten Saturn: Er ist, wie wir gefunden haben, rechtläufig, der Unterschied zwischen Statio I. und Anomal. aeq. ist 5° 45\textsuperscript{1}/\textsubscript{2}′, also bleibt er noch \FracT{5° 45\textsuperscript{1}/\textsubscript{2}′}{57′} = c. 6 Tage rechtläufig, wird dann stationnär und hierauf rückläufig. — Will man wissen, wie lange der Planet schon rechtläufig war, so addiert man die Anomal. aeq. zur 1. Station\PrNote{1}{57}{Eigentlich: (360° — Stat. II.) + Anomal. aeq.} und teilt die Summe durch 57′; dies gibt in unserm Falle \FracT{224° 34\textsuperscript{1}/\textsubscript{2}′}{57′} = 236 Tage; im ganzen war er also 242 Tage rechtläufig.\par
\emph{2. Fall}: Die \emph{Anomal. aeq.} ist \emph{grösser} als die 2. Station. Will man wissen, wie lange der Planet noch rechtläufig bleibt, so subtrahiert man die Anomal. aeq. von 360°, addiert zum Reste die 1. Station, und dividiert das Resultat durch die tägliche Bewegung der Anomalie des Planeten. Will man wissen, wie lange der Planet schon rechtläufig war, so nimmt man den Unterschied zwischen der Anomal. aeq. und der 2. Station, und teilt ihn durch die tägliche Bewegung der Anomalie des Planeten\PrNote{2}{57}{Diesen Fall berücksichtigt \Name{Batt.} gar nicht, \Name{Kh.} nur die 2. Frage dieses Falles mit der Stelle (p. 13), die beginnt: \emph{Si vero de progrediente scire desideras.} Der Text des 46. Kap. bei \Name{Batt.} weicht übrigens in der Ausgabe von 1645 an einigen Stellen von der Übersetzung \Name{Nallinos} und dem arab. Texte ab; es ist wahrscheinlich, dass der letztere Auslassungen aufweist, die der arab. Text, der \Name{Plato von Tivoli} vorlag, nicht hatte.}.\par
Dieses alles wird sich wohl leicht aus folgender Figur erkennen lassen, wenn wir derselben noch einige Bemerkungen beifügen:\par
\emph{E} sei die Erde, \emph{H} das Centrum des Epizykels, \emph{B} und \emph{C} sind die Stationen I und II, bei denen die Rückläufigkeit beginnt, bezw. aufhört. Nach der Theorie des \Name{Ptol.}, der auch \Name{Batt.} folgt, beginnt die Rückläufigkeit nicht etwa in dem Berührungspunkt \emph{D} der Tangente von \emph{E} an den Epizykel, sondern in einem Punkte \emph{B}, der so liegt, dass \emph{FB} ∶ \emph{BE} = dem Verhältnis der Geschwindigkeit des Epizykelzentrums zu derjenigen des Planeten im Epizykel ist; ist jenes Verhältnis (\emph{FB} ∶ \emph{BE}) grösser als dieses, so ist der Planet rückläufig, und dies findet statt in dem Bogen \emph{BC}, in dem Bogen \emph{CAB} ist er rechtläufig (wobei auch die geringe Zeit des Stillstandes inbegriffen ist). Die Stationen I und II sind aber nicht konstant, sondern ändern sich mit der Lage des Epizykelcentrums \emph{H} im \emph{Deferens}, d. h. mit dem sog. \emph{Centrum} des Planeten; daher muss man mit dem \emph{Centrum} (\emph{aequat.}) in die Tafeln der Recht- und Rückläufigkeit eintreten. Über die Berechnung der Stationen für jedes beliebige Centrum von 0°—180° vergleiche man \Name{Batt.}\PrNote{3}{57}{Ed. \Name{Nallino}, II, 245—247.} und \Name{Ptol.}\PrNote{4}{57}{Ed. \Name{Heiberg}, II, 450—494; Übersetzung v. K. \Name{Manitius}, II, 267– 302.}\par
\SuFig{57}
\Pg{58}Die Werte der \emph{Statio prima} bei \Name{Kh.} stimmen mehr mit denen bei \Name{Batt.}, als mit denen bei \Name{Ptol.} überein, doch kommen zwischen \Name{Kh.} und \Name{Batt.} bisweilen Unterschiede von 1′ bis 2′ vor. Die grössern Abweichungen bei \Name{Ptol.} rühren davon her, dass dieser als Argument das \emph{mittlere Centrum}, die beiden arabischen Astronomen aber das \emph{Centrum aequatum} annehmen. Die Übereinstimmung zwischen \Name{Batt.} und \Name{Kh.} ist gewiss keine zufällige, ohne Zweifel hat \Name{Batt.} die Tafeln \Name{Kh.}’s gekannt und wohl auch benutzt, wenn er sie auch nie zitiert.\par
\ShHead{k15}{{Kap. 15. Über die Deklination der Sonne.}}{Kap. 15. \80\334ber die Deklination der Sonne.}{Kap. 15}
\LCen{(Text p. 13, Tafeln 21—26.)}
Über diese Tafeln ist wenig zu bemerken. \emph{Porta} im Titel ist die Übersetzung des arabischen \emph{bāb} = Pforte, Kapitel. Die Kolonne in den Tafeln 21—26, die die Deklination der Sonne enthält, ist überschrieben: \emph{Obliquatio solis} = Neigung der Sonne (arab. \emph{mail al-shams}); wir finden dann von 0° bis 90° (bezw. 360°—270°) hinzugefügt \emph{accedentis} (für \emph{ascendentis}), von 90° bis 180° (270°—180°) \emph{recedentis} (für \emph{descendentis}). Die \emph{grösste Deklination}, also \emph{Schiefe der Ekliptik}, gibt \Name{Kh.} zu 23° 51′ an. Der \emph{Sūrya-Siddhānta}\PrNote{1}{58}{Ed. \Name{Burgess}, p. 201.} hat 24°, die Verfasser der „erprobten Tafeln“ geben sie zu 23° 33′ an, \Name{Ptol.} hat den Wert 23° 51′ 20″, \Name{Batt.} 23° 35′; \Name{Kh.} schliesst sich also am nächsten an \Name{Ptol.} an, er lässt bloss die 20″ weg (vergl. oben p. 33). Es ist übrigens zu bemerken, dass eine Reihe arabischer Astronomen den ptolemäischen Wert ebenfalls mit Weglassung der Sekunden zu 23° 51′ angeben. Die Werte \Name{Kh.}’s weichen von denen nach der Formel sin \emph{\Gr{δ}} = sin \emph{l} · sin \emph{e} (wo \emph{l} die Grade der Ekliptik vom Frühlingspunkt an gezählt, also die Länge der Sonne, und \emph{e} die Schiefe der Ekliptik bezeichnen) berechneten im Maximum um 2″ ab. Diese Deklinationswerte bilden ein schönes Zeugnis dafür, mit welcher Genauigkeit \Name{Kh.} bei der Abfassung seines Tafelwerkes vorgegangen ist.\par
\ShHead{k16}{{Kap. 16. Über die Breite des Mondes.}}{Kap. 16. \80\334ber die Breite des Mondes.}{Kap. 16}
\LCen{(Text p. 14, Tafel 21—26, u. 19—20.)}
Die Breite des Mondes wird nach der gleichen Formel bestimmt wie die Deklination der Sonne, also \emph{sin latit. lunae} = \emph{sin des Argumentes der Breite} × \emph{sin der Schiefe} \emph{der Mondbahn.} Unter dem Argument der Breite versteht man die Entfernung des wahren Ortes des Mondes in der Ekliptik vom nördlichen Knoten (Drachenkopf). Dieses \emph{Argument der Breite} wird auf folgende Weise gefunden:\par
Man addiert zum wahren Ort des Mondes die mittlere Länge des Drachenkopfes [und subtrahiert von dieser Summe, wenn sie 360° übersteigt, diese Grösse]\PrNote{2}{58}{Was in eckigen Klammern steht, fehlt bei \Name{Kh.}}.\par
\Name{Batt.} hat dieselbe Regel, dann aber noch folgende, die \Name{Kh.} weglässt: Man subtrahiert den wahren Ort des Drachenkopfes vom wahren Ort des Mondes, so hat man das Argument der Breite\PrNote{3}{58}{Ed. \Name{Nallino}, I, 76.}.\par
\Pg{59}Die letztere Regel kommt auch bei den Indern vor\PrNote{1}{59}{\emph{Sūrya-Siddhānta}, ed. \Name{Burgess}, p. 228.}, und gilt in dieser Form auch für die drei obern Planeten; es ist wohl zu beachten, dass \Name{Kh.} die Regel nicht in der indischen Form (wenigstens des \emph{Sūrya-Siddhānta}) gibt.\par
Als grösste Breite (also Schiefe der Mondbahn zur Ekliptik) hat \Name{Kh.} beim Argument 90° den Wert 4° 30′, während \Name{Batt.} wie \Name{Ptol.} 5° hat. Hier folgt nun \Name{Kh.} dem \emph{Sūrya-Siddhānta} (oder den Tafeln des \emph{Shāh}), wenigstens findet sich der gleiche Wert im erstern\PrNote{2}{59}{Ibid. p. 188—189.}, er mag aber auch in die spätern \emph{Siddhāntas} übergegangen sein.\par
\emph{Beispiel}: Es ist die Breite des Mondes für Mittag den 15. Ṣafar des Jahres 540 d. H. zu bestimmen.\par
\TTab{}{r@{\enspace}l}{\multicolumn{2}{@{}p{104mm}@{}}{\raggedright Wahrer Ort des Mondes (s. oben p. 45):}\\
319° 2′\PrMark{3} & \\
279° 41′ & = mittlere Länge des Drachenkopfes\\
\Sum{598° 43′} & \\
— 360° & \\
\Sum{238° 43′} & = Argument der Breite (nach der 1. Regel)\\
319° 2′ & = wahrer Ort des Mondes\\
80° 19′ & = korrig. Länge (= wahrer Ort) des Drachenkopfes\\
\Sum{238° 43′} & = Argument der Breite (nach der 2. Regel)\\}\PrText{3}{59}{Die Sekunden runde ich zu Minuten ab oder auf.}
\TTab{}{l@{\quad}r}{\multicolumn{2}{@{}p{104mm}@{}}{\raggedright Mittlere Länge des Drachenkopfes: (nach den Tafeln 19 u. 20)}\\
am Ende des 510. Jahres & 92° 39′\PrMark{3}\\
für 29 Jahre & 184° 42′\\
„ 1 Monat & 1° 35′\\
„ 14 Tage & 45′\\
Summa: & \Sum{279° 41′}\\
\multicolumn{2}{@{}p{104mm}@{}}{\raggedright 360° — 279° 41′ = 80° 19′ = korrigierte Länge, da der Drachenkopf retrograd ist.}\\}
Mit diesem Argument tritt man in die Tafel 25 ein, und findet da in der letzten\par
\TTab{}{lllr}{Kolonne für 238° (7\textsuperscript{s} 28°) die Latitudo Lunae &  & = & 3° 48′ 57″\\
 & Differenz für 43′ & = & 1′ 46″\\
 & \emph{Breite} des Mondes zu der gegeb. Zeit: &  & 3° 50′ 43″\\}
Nach den Bemerkungen, die \Name{Batt.} seinen Regeln noch beifügt, \Name{Kh.} aber weglässt, ist die Breite des Mondes in diesem Falle \emph{südlich} und \emph{wachsend,} d. h. der Mond geht noch weiter gegen Süden, was auch die Überschrift der letzten Kolonne, \emph{Latitudo} \emph{lunae recedentis,} andeutet.\par
Die Überschriften der beiden ersten Kolonnen der Tafeln 21—26: \emph{Computatio} \emph{minuenda et augmentum examinis et numeri} — \emph{Computatio augenda et diminutio examinis et numeri} sind nicht ganz klar, sie wollen aber wahrscheinlich sagen: Wenn das Argument kleiner als 180° ist, was in der 1. Kolonne der Fall ist, so muss die gefundene Gleichung (\emph{Computatio}) von der mittlern Länge abgezogen werden, wenn es grösser als 180° ist, was in der 2. Kolonne der Fall ist, so muss die Gleichung addiert werden; ferner, wenn das Argument von 0° bis 180° zunimmt, so nimmt auch die Gleichung (\emph{examen}) zu, wenn das Argument aber von 180° bis 360° wächst, so nimmt die Gleichung wieder ab.\par
\ShHead{k17}{\Pg{60}{Kap. 17. Über die Breite der Planeten.}}{Kap. 17. \80\334ber die Breite der Planeten.}{Kap. 17}
\LCen{(Text p. 14, Tafeln 27–56.)}
Der lateinische Titel dieses Kapitels ist unrichtig, dasselbe handelt im 1. Alinea über die drei obern, im 2. Alinea über die zwei untern Planeten. Die Theorie der Änderung der Breite der Planeten ist die schwierigste und dunkelste Partie (13. Buch) bei \Name{Ptol.}, so schwierig und dunkel, dass \Name{Batt.} darauf verzichtet hat, auf diese Theorie näher einzutreten, er gibt nur die Regeln, nach denen man die Breite der Planeten aus den Tafeln finden kann\PrNote{1}{60}{\Name{Batt.}, ed. \Name{Nallino}, I, 115—116, II, 140—141.}.\par
Aber dieses Dunkel hat \Name{Nallino}, nachdem \Name{Delambre} u. a. daran gescheitert sind, in vorzüglicher Weise gelichtet, und dadurch die Theorie des \Name{Ptol.} unserm Verständnis näher gebracht; er hat aber auch versucht, dieselbe auf mathematischem Wege zu begründen, was ihm ebenfalls in schöner Weise gelungen ist. Wir können hier nicht näher auf diese Begründungen eintreten, sondern müssen den Leser auf die Arbeit \Name{Nallinos} verweisen\PrNote{2}{60}{Ibid. II, 247—255.}; wir wollen hier nur kurz die Hauptfaktoren erwähnen, von denen die Breite der Planeten in ihren verschiedenen Stellungen abhängig ist. Die Breite der \emph{drei obern} Planeten hängt ab: erstens von der konstanten Neigung der Ebene des Deferens zur Ekliptik, und zweitens von der variabeln Neigung des Epizykels zur Ebene des Deferens. Die Breite der \emph{zwei untern} Planeten hängt ab: erstens von der Neigung der Ebene des Deferens zur Ekliptik, die \Name{Ptol.} für die untern Planeten als variabel annimmt, zweitens von der variabeln Neigung des Durchmessers Apogeum-Perigeum des Epizykels zur Ebene des Deferens, und drittens von der variabeln Neigung des auf dem genannten Durchmesser senkrecht stehenden zur Ebene der Ekliptik (dieser Durchmesser ist bei den drei obern Planeten stets zur Ebene der Ekliptik parallel). — Was wir einzig an den Darstellungen \Name{Nallinos} auszusetzen haben, ist, dass er die unklaren Figuren des \Name{Ptol.} nicht durch Beifügung perspektivischer Figuren anschaulicher zu machen versucht hat.\par
Vergleichen wir nun die Regeln, die \Name{Kh.} zur Bestimmung der Breite der Planeten gegeben hat, mit denen \Name{Batt.}’s, so sehen wir sofort, dass jene auf andere Theorien sich stützen müssen als diese; es ist auch wohl begreiflich, dass die Schwierigkeit der ptolemäischen Darstellung seine Nachfolger abgeschreckt hat, dem Wege des grossen Meisters zu folgen, und sie gezwungen hat, andere einfachere Methoden anzuwenden.\par
Sehen wir uns nun die Regel des \emph{Sūrya-Siddhānta} an\PrNote{3}{60}{\emph{Transl.} Burgess, \emph{Journal of the American Orient. Soc.}, Vol. VI, p. 228.}, so finden wir auch hier keine direkte Übereinstimmung mit derjenigen \Name{Kh.}’s; aber dass beide von ähnlichen Gesichtspunkten aus vorgegangen sind, ist doch ersichtlich. Die Regel des \emph{Sūrya-Siddhānta} heisst: Der Sinus des Bogens (Differenz der wahren Länge des Planeten und der Länge des Knotens) multipliziert mit der maximalen Breite und geteilt durch den Radius (für diese Stellung des Planeten) gibt die Breite für die \Pg{61}betreffende Stellung (Zeit). \Name{Burgess} sagt im Kommentar\PrNote{1}{61}{Ibid. p. 229—230.} zu dieser Regel, dieselbe ergebe sich aus der Zusammensetzung zweier Proportionen, von denen die eine nur beim Monde Gültigkeit habe, die andere aber für die Planeten hinzukomme, nämlich:\par
\TTab{}{lllllllllll}{\emph{1. Prop.} & \emph{r} ∶ sin Dist. v. Knoten &  &  & = & grösste Breite ∶ Breite in der Dist. \emph{r}\PrMark{2} &  &  &  &  & \\
\emph{2. Prop.} & var. \emph{r} ∶ \emph{r} &  &  & = & Breite in der Dist. \emph{r} ∶ Breite in der wahren Dist. &  &  &  &  & \\}\PrText{2}{61}{Eigentlich sollte von den zwei letzten Gliedern der Proportion auch der Sinus genommen werden, da diese Neigungen bei den Planetenbahnen aber nur gering sind, kann man ohne grossen Fehler statt der Sinus die Bogen setzen.}
Aus beiden Proportionen folgt durch Multiplikation:\par
\LCen{var. \emph{r} ∶ sin. Dist. v. Knoten = grösste Breite ∶ Breite in der wahren Dist.}
\noindent also: Breite in der wahren Dist. = \FracT{sin Dist. v. Knoten × grösste Breite}{var. \emph{r}}.\par
Was die erste Proportion anbetrifft, so ergibt sich dieselbe aus der Regel der 4 Grössen in der sphär. Trigonometrie: sin \emph{AB} ∶ sin \emph{AB′} = sin \emph{BC} ∶ sin \emph{B′C′}, die in die Formel:\par
\LCen{sin \emph{\Gr{α}} = \FracT{sin \emph{B′C′}}{sin \emph{AB′}}}
\noindent übergeht, wenn \emph{AB} = 90° wird. Auf unsern Fall angewandt, ist \emph{A} einer der Knoten (Durchschnittspunkte des Deferens mit der Ekliptik), \emph{\Gr{α}} = Neigung des Deferens zur Ekliptik, \emph{BC} = maximale Breite, wenn \emph{AB} = 90° ist, \emph{B′C′} = Breite des Planeten bei seiner Stellung \emph{B′} im Deferens, \emph{AB′} = Differenz der wahren Länge des Planeten und der Länge des Knotens.\par
\SuFig{61a}
Die zweite Proportion ist jedenfalls nur angenähert richtig, wir können sie aus folgender Figur:\par
\emph{P} sei die Stellung des Planeten im Epizykel, \emph{A} seine Projektion auf die Ebene der Ekliptik, \emph{B} die Projektion des Epizykelzentrums auf dieselbe Ebene, so sind die Winkel \emph{HMB} und \emph{PEA} das, was im \emph{Sūrya-Siddhānta} genannt ist: Breite des Planeten in der Distanz \emph{r} (mittlere Distanz \emph{MH}), bezw. Breite des Planeten in der Distanz \emph{r′} (variable Distanz \emph{EP}). Wegen der geringen Neigung der Ebene des Epizykels zur Ekliptik nahmen die Inder die beiden Senkrechten \emph{PA} und \emph{HB} als gleich gross an, dann hat man:\par
\SuFig{61b}
\LCen{sin \emph{HMB} = \FracT{\emph{HB}}{\emph{MH}} = \FracT{\emph{HB}}{\emph{r}}; sin \emph{PEA} = \FracT{\emph{PA}}{\emph{EP}} = \FracT{\emph{PA}}{\emph{r′}}}
\noindent also \FracT{sin \emph{HMB}}{sin \emph{PEA}} = \FracT{\emph{r′}}{\emph{r}}, \Pg{62}oder wie oben bemerkt wurde, statt der Sinus die Bogen (Winkel) gesetzt:\par
\LCen{\FracT{Breite in der mittleren Dist. \emph{r}}{Breite in der wahren Dist. \emph{r′}} = \FracT{\emph{r′}}{\emph{r}},}
\noindent dies ist die 2. Proportion des \emph{Sūrya-Siddhānta.}\par
Es stimmen nun die Werte der Breite der Planeten nach \Name{Batt.} berechnet keineswegs mit den nach dem \emph{Sūrya-Siddhānta} berechneten, aber auch die letztern stimmen nicht mit den nach \Name{Kh.} berechneten. Wir haben oben schon bemerkt, dass die Regel \Name{Kh.}’s keine direkte Übereinstimmung mit der des \emph{Sūrya-Siddhānta} zeige, wir wollen nun nachzuweisen versuchen, wie weit sie übereinstimmen.\par
Wir haben gefunden, dass die Zahlen der letzten Kolonne in den Tafeln 27—56, die die Überschrift \emph{Latitudo secunda} trägt, erhalten werden nach der Formel:\par
\LCen{sin \emph{lat. sec.} = sin \emph{argum.} × sin \emph{lat. maxim.},}
\noindent wo das \emph{argumentum} = wahre Länge des Planeten weniger Länge seines Knotens = Distanz des Planeten vom Knoten ist, und die \emph{lat. max.} (in der mittleren Distanz) = der \emph{lat. secunda} für 90° ist (bei Saturn = 5° nach \Name{Kh.}); es stimmt also diese \emph{lat.} \emph{secunda} mit dem Zähler des Wertes für die Breite in wahrer Distanz (s. p. 61)\PrNote{1}{62}{Wenn man statt „grösste Breite“ „\emph{sin} grösste Breite“ setzt.}. Nun heisst es in der Regel \Name{Kh.}’s, man müsse die \emph{lat. secunda} durch die \emph{lat. prima} teilen, um die gesuchte Breite zu erhalten, aber nicht durch die \emph{lat. prima,} die dem vorigen Argumente (Distanz des Planeten vom Knoten) entspricht, sondern durch diejenige, die dem Argument \emph{Anomalia aequata} (\emph{elheza examinatum} (!) im Texte) entspricht; vergleicht man dies mit der im \emph{Sūrya-Siddhānta} für die Breite in der wahren Distanz gegebenen Formel, so müsste also diese \emph{lat. prima,} die der \emph{Anomalia} \emph{aequata} entspricht, gleich dem variabeln Radius \emph{r′} sein. Die Tafeln der Planeten (Nr. 27—56) enthalten aber dieses \emph{r′} nicht in absoluter Grösse, sondern geben sein Verhältnis zum mittleren Radius \emph{r} an, oder mit andern Worten: Die Zahlen der Kolonne \emph{lat. prima} repräsentieren die Werte für \emph{r′}, wenn \emph{r} = 1 angenommen wird.\par
Wie dieses \emph{r′} bestimmt worden ist, konnten wir nicht herausfinden, aber jedenfalls ist es unrichtig, wenn die Kolonne der \emph{lat. prima} mit Graden und Minuten überschrieben ist, \emph{r′} oder vielmehr \FracT{\emph{r′}}{\emph{r}} ist eine unbenannte Grösse, und es sollte daher statt \emph{Grade} und \emph{Minuten} heissen \emph{Partes} und \emph{Minutae,} dann erhält man auch für den Quotienten von \emph{lat. sec.} durch \emph{lat. prima} wieder Grade und Minuten.\par
Wir wollen nun genau den Regeln \Name{Kh.}’s entsprechend ein \emph{Beispiel} geben. Es sei die \emph{Breite} des \emph{Saturns} für den Anfang des 15. Ṣafar d. J. 540 d. H. zu bestimmen:\par
Die \emph{Anomalia aequata} (\emph{elheza examinata}) für diesen Zeitpunkt ist = 109° 24\textsuperscript{1}/\textsubscript{2}′ (s. p. 53), dazu gehört nach Tafel 30 die latitudo prima 1° 15′, oder vielmehr 1\textsuperscript{\emph{p}} 15′ = 1\textsuperscript{1}/\textsubscript{4}; der wahre Ort des Planeten für diesen Zeitpunkt ist = 27° 12′ (s. p. 53), die Länge des Knotens = 103° 12′ (s. p. 64), diese beiden addiert, gibt 130° 24′; diesem Argument entspricht in Tafel 31 die latitudo secunda 3° 48′ 27″, nun haben wir:\par
\LCen{3° 48\textsuperscript{1}/\textsubscript{2}′ ∶ 1\textsuperscript{\emph{p}} 15′ = 228\textsuperscript{1}/\textsubscript{2}′ ∶ 1\textsuperscript{1}/\textsubscript{4} = 183′ = 3° 3′ = \emph{gesuchte Breite.}}
\Pg{63}Die Berechnung nach den Regeln \Name{Batt.}’s ergibt den Wert 2° 34′; die Berechnung nach den Daten \Name{Batt.}’s, aber nach den Regeln \Name{Kh.}’s ergibt 2° 28′.\par
Ob die Breite \emph{nördlich} oder \emph{südlich} sei, darüber sagt unser Text gar nichts, während sich \Name{Batt.} (I, 115—116) deutlich darüber ausspricht; nach seinen Regeln ist sie in unserm Beispiel für Saturn \emph{südlich}; ferner ist der Planet \emph{descendens,} d. h. von der Ekliptik aus gegen Süden gehend, was man auch in unserer Tafel 31 direkt ablesen kann: die Kolonne, der wir die \emph{lat. sec.} entnommen haben, ist überschrieben \emph{latitudo Saturni recedentis.} — Nach der Regel unseres Textes ist das Argument für die \emph{lat. sec.,} wie es scheint, vom aufsteigenden Knoten aus über das Perigeum des Deferens des Planeten gezählt, von demselben Knoten aus über das Apogeum gezählt wäre es = 360° — 130° 24′ = 229° 36′, aus welchem Werte leichter zu erkennen wäre, dass die Breite südlich ist. — Die hier gegebene Regel für die Bestimmung der \emph{lat. sec.} ist übrigens dieselbe, wie die zur Bestimmung der Breite des Mondes gegebene (s. oben p. 58—59).\par
Vergleicht man unsere Regel mit denjenigen bei \Name{Ptol.} und \Name{Batt.}, die ziemlich übereinstimmend sind, so sieht man, dass sie sich in Bezug auf die Argumente für die Breite und die Verhältniszahlen gerade entgegengesetzt verhalten: \Name{Ptol.} bestimmt die Breitenzahl mit Hilfe der \emph{Anomalia aequata} als Argument, die Verhältniszahl (mit der man die gefundene Breite multiplizieren muss) mit Hilfe der um 50° (beim Saturn) vermehrten wahren Länge des Planeten\PrNote{1}{63}{\Name{Batt.} nimmt statt der wahren Länge das Centrum.} als Argument; \Name{Kh.} dagegen bestimmt die Breitenzahl mit Hilfe des Abstandes des Planeten vom aufsteigenden Knoten (d. h. indirekt mit Hilfe der wahren Länge), die Verhältniszahl (\emph{latit. prima}) aber mit Hilfe der \emph{Anomalia aequata} als Argument. Diese verschiedenen Auffassungen bedingen dann natürlich auch eine ganz abweichende Einrichtung der Tafeln, wir wollen nur einen Hauptunterschied anführen: \Name{Ptol.} und \Name{Batt.} haben bei den obern Planeten beim Argument 180° das Maximum der Breite, bei 0° (360°) das Minimum; \Name{Kh.} dagegen hat bei 90° (270°) das Maximum der \emph{Latitudo secunda,} bei 0° und 180° das Minimum.\par
Für die \emph{untern} Planeten ist die Theorie der Bestimmung der \emph{Breite} und die Berechnung mit Hilfe der Tafeln bei \Name{Ptol.} und \Name{Batt.} noch bedeutend komplizierter als für die obern; man erlasse mir auf dieselbe hier einzutreten, ich verweise den Leser für das nähere auf die \Name{Nallino}’sche Ausgabe \Name{Batt.}’s\PrNote{2}{63}{I, 115—116, und II, 249—253.}.\par
Als \emph{Beispiel} geben wir die Berechnung der \emph{Breite} der \emph{Venus} für den Beginn des 15. Ṣafar 540 d. H. nach den Regeln und Tafeln \Name{Kh.}’s.\par
Die \emph{Anomalia} (\emph{argumentum} im Text) \emph{aequata} der Venus für diesen Zeitpunkt ist nach den Tafeln 15—17 berechnet = 118° 15′ (s. oben p. 54), dazu gehört in Tafel 48 die \emph{latit. prima} = 1\textsuperscript{\emph{p}} 15′.\par
\TTab{}{lllllr}{ &  & Anomalia aequata &  & = & 118° 15′\\
 &  & Länge des Knotens &  & = & 59° 27′\\
Mittlere Länge der Venus gleich der der Sonne &  &  &  & = & 131° 1′\\
 &  & Summa: &  &  & 308° 43′\\}
\noindent dazu gehört in Tafel 46 die \emph{latitud. sec.} 3° 54′.\par
\Pg{64}3° 54′ ∶ 1\textsuperscript{\emph{p}} 15′ = 234′ ∶ 1,25 = 187′ = 3° 7′ = \emph{Breite} der \emph{Venus} im gegebenen Zeitpunkt. Nach den Tafeln \Name{Batt.}’s findet man die Breite = 57′; dieser grosse Unterschied lässt vermuten, dass die Regel \Name{Kh.}’s nicht richtig sei; in der Tat ist es uns unklar, warum die \emph{Anomalia aequata} auch noch zur Summe der mittlern Länge und der Länge des Knotens addiert werden muss, lässt man jene weg, so ergibt sich als Argument für die lat. sec. 190° 28′ und dazu gehört in Tafel 50 die lat. 54\textsuperscript{1}/\textsubscript{2}′, also ist die \emph{Breite} =\par
\LCen{54,5′ ∶ 1,25 = c. 44′.}
Auch hier sagt unser Text über die Art der Breite nichts; nach \emph{Batt.’s} Regeln ist sie \emph{nördlich.}\par
Hiermit verlassen wir dieses schwierige Kapitel über die Breite der Planeten. In unserm Falle wurde diese Frage noch mehr erschwert durch den Umstand, dass auch die indischen astronomischen Werke in diesem Punkte nicht einig sind: Die Regel im \emph{Sūrya-Siddhānta,} die wir oben zitiert haben, stimmt nicht mit derjenigen in der \emph{Panchasiddhāntikā}\PrNote{1}{64}{Ed. G. \Name{Thibaut}, p. 95 und 96 der engl. Übersetzung.}; hier wird für Saturn und Merkur der Sinus der Distanz vom Knoten mit der Konstanten \FracT{9}{8} multipliziert (wenn der Kommentator recht hat), während er im \emph{Sūrya-Siddhānta} mit der variabeln Grösse \FracT{grösste Breite}{\emph{r′}} multipliziert wird.\par
\ShHead{k18}{{Kap. 18. Über Apogeum und Perigeum der Planeten.}}{Kap. 18. \80\334ber Apogeum und Perigeum der Planeten.}{Kap. 18}
\LCen{(Text p. 14—15.)}
Diese technischen Ausdrücke werden vom Übersetzer durch \emph{sublimatio} (O und C haben bisweilen \emph{sullimatio}) und \emph{submissio} wiedergegeben. Wir haben oben schon (p. 46) die Apogeen der Planeten und der Sonne nach \Name{Kh.} angegeben, und auch über ihre Abweichungen von den Werten \Name{Batt.}’s und des \emph{Sūrya-Siddhānta} gesprochen; wir führen hier nur noch an, dass in Bezug auf den Mond die Bemerkung hinzugefügt wird, dass sein Apogeum beweglich sei und zwar betrage diese Bewegung im Tage 6′ 40″ 18‴, in der Stunde 16″ 42‴ 27\textsuperscript{\emph{IV}}; diese Bewegung, die die Ursache des anomalistischen Monats ist, finden wir bei \Name{Batt.} nicht erwähnt; nach den neuern Bestimmungen braucht die Apsidenlinie zu einer vollen Umdrehung 3231,466\textsuperscript{d} (= c. 9\textsuperscript{a}), dies macht im Tage eine Bewegung von 6′ 41″; vergleicht man in den obigen Zahlen die stündliche Bewegung mit der täglichen, so müsste letztere, wenn die erstere richtig ist, 6′ 40″ 58‴ sein, es soll also wahrscheinlich statt 18‴ heissen 58‴, welche Verwechslung in Zahlen mit arabischen Buchstaben ausgedrückt leicht möglich ist; dann stimmen die Angaben \Name{Kh.}’s ausgezeichnet mit den modernen Werten.\par
\ShHead{k19}{{Kap. 19. Über die Knotenpunkte der Planeten.}}{Kap. 19. \80\334ber die Knotenpunkte der Planeten.}{Kap. 19}
\LCen{(Text p. 15.)}
Die Längen des Drachenkopfes für die einzelnen Planeten sind:\par
\TTab{}{lllll}{Saturn & Jupiter & Mars & Venus & Merkur\\
103° 12′ & 82° 1′ & 21° 54′ (44′) & 59° 27′ & 21° 10′.\\}
\Pg{65}Für den Mond bemerkt er wieder, dass seine Knotenpunkte beweglich seien, und zwar betrage die Bewegung derselben täglich 3′ 11″ 48‴, stündlich 7″ 57‴; multipliziert man die letztere Zahl mit 24, so erhält man 3′ 10″ 48‴, so muss es also heissen statt 3′ 11″ 48‴, dann stimmt es auch mit der Tafel 20, die für die tägliche Bewegung des Drachenkopfes 3′ 11″, für die stündliche 8″ hat, wie auch \Name{Batt.} Dass diese Bewegung der Knoten derjenigen der Apsiden entgegengesetzt sei, wird von \Name{Kh.} nicht erwähnt. Nach den neuern Bestimmungen braucht die Knotenlinie zu einer vollen Umdrehung 6798\textsuperscript{d},3355, dies macht im Tag eine Bewegung von 3′ 10″ 38‴, also wiederum eine sehr schöne Übereinstimmung. Die Tafeln \Name{Batt.}’s\PrNote{1}{65}{Ed. \Name{Nallino}, II, 19—22.} stimmen mit denen \Name{Kh.}’s nur bis zu 4 Tagen, von hier an beginnen die Abweichungen, die in einem Jahr auf 1′ 14″, in 30 Jahren auf 34′ 46″ anwachsen.\par
\ShHead{k20}{{Kap. 20 und 21. Über die tägliche Bewegung des Mondes und der Sonne.}}{Kap. 20 und 21. \80\334ber die t\80\344gliche Bewegung des Mondes und der Sonne.}{Kap. 20}
\LCen{(Text p. 15—16.)}
Diese beiden Kapitel stehen hier nicht am richtigen Orte, sie sollten dem Kapitel 7 „Über die mittlere Bewegung der Planeten“ unmittelbar folgen, oder besser mit ihm vereinigt sein.\par
Die mittlere tägliche Bewegung des Mondes wird angegeben zu 13° 10′ 34″ 52‴ 48\textsuperscript{\emph{IV}}, die stündliche zu 32′ 56″ 47‴ 52\textsuperscript{\emph{IV}}; die letzten zwei Zahlen sind unrichtig, es muss heissen 27‴ 12\textsuperscript{\emph{IV}}.\par
Die mittlere tägliche Bewegung der Sonne wird angegeben zu 59′ 8″, die stündliche zu 2′ 27″ 50‴ 25\textsuperscript{\emph{IV}}; die Division von 59′ 8″ durch 24 ergibt aber nur 2′ 27″ 50‴, also sind wahrscheinlich bei 59′ 8″ zehn Tertien ausgefallen oder weggelassen worden.\par
Legen wir für die Bewegung der Sonne die obige mittlere stündliche Bewegung derselben von 2′ 27″ 50‴ 25\textsuperscript{\emph{IV}} zu Grunde, so erhalten wir für die mittlere Bewegung in 365 Tagen 359° 44′ 40″ 50‴. Dieser mittlern Bewegung entspricht eine Jahreslänge von 365\textsuperscript{d} 6\textsuperscript{h} 13\textsuperscript{m} 2\textsuperscript{s}, ungefähr dieselbe Grösse, die wir oben (p. 42) gefunden haben, und die uns also wieder zeigt, dass \Name{Kh.} für seine Sonnen- und Planetentafeln das siderische Jahr als Basis genommen hat. Diese Jahreslänge entspricht aber nicht ganz den Werten, die man in den indischen \emph{Siddhāntas} findet\PrNote{2}{65}{\Name{Batt.} ed. \Name{Nallino}, I, 206.}, sie ist um c. 25\textsuperscript{s} grösser als sie vom \emph{Sūrya-Siddhānta} und dem spätern \emph{Ārya-Siddhānta,} und um 53\textsuperscript{s} grösser als sie vom \emph{Brahma-Siddhānta} angegeben wird. Gehen wir aber umgekehrt von der Jahreslänge dieser \emph{Siddhāntas} aus, so kommen wir beim \emph{Sūrya-Siddhānta} (365\textsuperscript{d} 6\textsuperscript{h} 12\textsuperscript{m} 36,5\textsuperscript{s}) auf eine mittlere tägliche Bewegung von 59′ 8″ 10‴ 10\textsuperscript{\emph{IV}}, beim \emph{Brahma-}\emph{Siddhānta} (365\textsuperscript{d} 6\textsuperscript{h} 12\textsuperscript{m} 9\textsuperscript{s}) auf eine solche von 59′ 8″ 10‴ 21\textsuperscript{\emph{IV}} 22\textsuperscript{\emph{V}}; dem erstern Werte entspricht eine stündliche Bewegung von 2′ 27″ 50‴ 25,4\textsuperscript{\emph{IV}}, dem zweiten eine solche von 2′ 27″ 50‴ 25,8\textsuperscript{\emph{IV}}; da \Name{Kh.} die stündliche Bewegung zu 2′ 27″ 50‴ 25\textsuperscript{\emph{IV}} angibt, so ist die Wahrscheinlichkeit etwas grösser, dass er dem \emph{Sūrya-Siddhānta} und dem \Pg{66}spätern \emph{Ārya-Siddhānta} gefolgt sei, doch kann diese Frage aus den gegebenen Zahlen keineswegs endgiltig entschieden werden\PrNote{1}{66}{Vergl. auch p. 103.}.\par
In einer Note, die nur das Ms. C enthält, werden die Daten des \Name{Ptol.} für die Jahreslänge, die monatliche, tägliche und stündliche mittlere Bewegung der Sonne richtig angegeben, ebenso die Bahn der Sonne in einem Jahre (von 365 ganzen Tagen) und in 18 Jahren\PrNote{2}{66}{Diese Angabe ist in den Graden fehlerhaft, es muss statt 1350 heissen 355.}. Was die Jahreslänge anbetrifft, so ist sie zu 365\textsuperscript{d} 14′ 48″ angegeben, d. h. zu 365 + \FracT{14}{60} + \FracT{48}{3600} Tagen, dies macht in Stunden, Minuten und Sekunden verwandelt = 365\textsuperscript{d} 5\textsuperscript{h} 55\textsuperscript{m} 12\textsuperscript{s}, d. i. die Länge des tropischen Jahres des \Name{Ptol.} — Eigentümlich ist es, dass im ganzen Werke \Name{Kh.}’s keine Angabe über die Länge des zu Grunde gelegten siderischen Jahres zu finden ist.\par
\ShHead{k22}{{Kap. 22. Über das Erscheinen des Mondes am Abend des 29. Tages (des Monats).}}{Kap. 22. \80\334ber das Erscheinen des Mondes am Abend des 29. Tages (des Monats).}{Kap. 22}
\LCen{(Text p. 16—17, Tafel 57\textsuperscript{a}.)}
Dieses Kapitel gehört zu den schwierigsten der arabischen Astronomie. \Name{Al-Bīrūnī} sagt hierüber in seiner \emph{Chronologie}\PrNote{3}{66}{Ed. \Name{Sachau}, arab. Text p. 196, engl. Übers. p. 176.}: „Was das Erscheinen des Neumondes anbetrifft, so ist seine genaue Bestimmung weitläufig und schwierig (zu erklären) und bedarf komplizierter Rechnungen und vieler Tafeln; es möge genügen auf das hinzuweisen, was über diesen Gegenstand in den Tafeln \Name{Al-Battānīs} und \Name{Ḥabash}’ des Rechners gesagt ist“.\par
\Name{Batt.} behandelt diese Frage im 41. Kapitel\PrNote{4}{66}{Ed. \Name{Nallino} I, 85—92.}, und G. \Name{Schiaparelli} und \Name{Nallino} haben sie in ausgezeichneter Weise kommentiert\PrNote{5}{66}{Ibid. I, 265–272.}. Ich kann hier nicht näher auf diesen Gegenstand eintreten, es möge genügen zu bemerken, dass die Regel \Name{Kh.}’s und seine Tafel wahrscheinlich auf anderer Grundlage beruhen müssen als die Darstellung \Name{Batt.}’s. Ich hebe nur einen Punkt hervor, der diese Behauptung zu stützen vermag. Nach \Name{Batt.} hängt das erste Erscheinen der Mondsichel nicht nur von dem Unterschied der wahren Längen von Sonne und Mond ab, sondern auch noch von der Breite des Mondes; er gibt nun (p. 87) die Vorschrift, man müsse das Quadrat des Unterschiedes der wahren Längen von Sonne und Mond zum Quadrat der Breite des Mondes addieren, so erhalte man angenähert das Quadrat der Distanz des Mondes von der Sonne; die Richtigkeit dieser Vorschrift ergibt sich ohne weiters aus beistehender Figur:\par
\SuFig{66}
\LCen{\emph{MS} ∽ \ensuremath{\sqrt{\text{\emph{CS}\textsuperscript{2} + \emph{MC}\textsuperscript{2}}}}.}
\Name{Kh.} aber, der die Breite des Mondes allerdings auch berücksichtigt, sagt (p. 16): „Wenn die Breite des Mondes nördlich ist, so ist sie zu der Differenz der wahren Längen von Sonne und Mond zu addieren, wenn sie südlich ist, von jener \Pg{67}Differenz zu subtrahieren.“ — Wie die Tafel 57\textsuperscript{a} zu gebrauchen ist, um die Zeit der ersten Sichtbarkeit der Mondsichel zu bestimmen, wird am besten aus einem Beispiel klar werden.\par
\emph{Beispiel:} Es ist zu untersuchen, ob am 29. \emph{Shaʿbān}\PrNote{1}{67}{Dass ich diesen Tag wähle, hat seinen Grund darin, weil die Bestimmung des Sichtbarwerdens der Mondsichel eigentlich nur für diesen Tag von Bedeutung ist, denn mit dem Ende des 29. \emph{Shaʿbān} beginnt (Abends 6 Uhr) der Fastenmonat \emph{Ramaḍān.} Die Fasten beginnen aber nicht etwa um 6 Uhr, sondern im Momente, wo die Mondsichel zuerst sichtbar wird. Dies kann längere Zeit vor oder nach 6 Uhr stattfinden. Da nun das Wetter nicht immer gestattet, das Erscheinen der Mondsichel zu beobachten, so müssen eben die Rechnung und die Tafeln zu Hilfe genommen werden.} des Jahres 540 d. H. Abends die Mondsichel sichtbar wurde.\par
\TTab{}{c@{\enspace}c@{\enspace}l@{\quad}r}{\multicolumn{4}{@{}p{104mm}@{}}{\raggedright \emph{Mittlere Länge der Sonne:}}\\
\multicolumn{3}{@{}l@{\quad}}{Am Ende des 510. Jahres} & = 38° 35′ 45″\\
Zunahme & für & 29 Jahre & = 49° 2′ 50″\\
„ & „ & 7 Mon. & = 204° 1′ 11″\\
„ & „ & 29 Tage & = 28° 34′ 57″\\
„ & „ & 6 Std. & = 14′ 47″\\
 &  &  & \Sum{320° 29′ 30″}\\
\multicolumn{3}{@{}l@{\quad}}{Apogeum der Sonne:} & 77° 55′\\
\multicolumn{3}{@{}l@{\quad}}{\emph{Anomalie:}} & \Sum{242° 34′ 30″}\\
\multicolumn{4}{@{}p{104mm}@{}}{\raggedright Hiezu findet man in Tafel 24 die Gleichung 1° 57′ 35″, diese zu der mittlern Länge addiert, gibt für die \emph{wahre Länge} der Sonne rund 322° 27′.}\\}
\TTab{}{c@{\enspace}c@{\enspace}l@{\quad}r}{\multicolumn{4}{@{}p{104mm}@{}}{\raggedright \emph{Mittlere Länge des Mondes:}}\\
\multicolumn{3}{@{}l@{\quad}}{Am Ende des 510. Jahres} & = 40° 56′ 38″\\
Zunahme & für & 29 Jahre & = 53° 24′ 16″\\
„ & „ & 7 Mon. & = 207° 30′ 20″\\
„ & „ & 29 Tage & = 22° 6′ 52″\\
„ & „ & 6 Std. & = 3° 17′ 39″\\
 &  &  & \Sum{327° 15′ 45″}\\
\multicolumn{4}{@{}p{104mm}@{}}{\raggedright \emph{Anomalie des Mondes:}}\\
\multicolumn{3}{@{}l@{\quad}}{Am Ende des 510. Jahres} & = 61° 52′ 40″\\
Zunahme & für & 29 Jahre & = 348° 56′ 57″\\
„ & „ & 7 Mon. & = 184° 27′ 14″\\
„ & „ & 29 Tage & = 18° 53′ 5″\\
„ & „ & 6 Std. & = 3° 15′ 58″\\
 &  &  & \Sum{617° 25′ 54″}\\
 &  &  & —360°\\
\multicolumn{3}{@{}l@{\quad}}{\emph{Anomalie:}} & \Sum{257° 25′ 54″}\\
\multicolumn{4}{@{}p{104mm}@{}}{\raggedright Hiezu findet man in Tafel 24 die Gleichung 4° 48′ 29″, diese zu der mittlern Länge addiert, gibt für die \emph{wahre Länge} des Mondes rund 332° 4′.}\\}
Differenz der beiden wahren Längen = 9° 37′. Wir haben nun die \emph{Breite} des Mondes für diese Zeit zu bestimmen:\par
Wahre Länge des Mondes = 332° 4′.\par
\TTab{}{c@{\enspace}c@{\enspace}l@{\quad}r}{\multicolumn{4}{@{}p{104mm}@{}}{\raggedright Länge des Drachenkopfes (n. Tafel 19 u. 20):}\\
\multicolumn{3}{@{}l@{\quad}}{Am Ende des 510. Jahres} & = 92° 38′ 42″\\
Zunahme & für & 29 Jahre & = 184° 41′ 57″\\
„ & „ & 7 Mon. & = 10° 58′ 16″\\
„ & „ & 29 Tage & = 1° 32′ 14″\\
„ & „ & 6 Std. & = 48″\\
 &  &  & \Sum{289° 51′ 57″}\\}
\noindent \Pg{68}Wahre Länge weniger Länge des Drachenkopfes = 42° 12′. Dies ist das \emph{Argument} für die \emph{Breite,} dazu gehört in Tafel 22 die \emph{Breite} 3° 1′ 22″; diese Breite zu der vorhin gefundenen Differenz der Längen (9° 37′) addiert, denn die Breite des Mondes ist nördlich, gibt rund 12° 38′; diese Grösse wird die \emph{distantia definita} genannt. Mit der wahren Länge des Mondes wird nun in die Tafel 57\textsuperscript{a} eingetreten und zwar in folgender Weise: die wahre Länge wird ausgedrückt in Zeichen, Graden und Minuten, also ist sie in unserm Falle = 11\textsuperscript{s} 2° 4′, der Mond steht also im 2.° (der ersten Facies)\PrNote{1}{68}{Ein Tierkreiszeichen zerfällt in drei Dekane (\emph{facies}), von denen jeder 10° umfasst.} der Fische; in unsern Tafeln entspricht der Kolonne \emph{Pisces} in der Zeile X die Zahl 9° 21′, es wäre aber eher 9° 19′ zu nehmen, da der Ort des Mondes XXX° des Aquarius näher ist als X° der Fische, doch dies macht hier nichts aus; diese Zahl (9° 21′) ist nun kleiner als die oben gefundene Distanz, der Mond ist also weiter von der Sonne entfernt als 9° 21′, also muss an diesem Abend die Mondsichel um 6 Uhr sichtbar sein. Wäre die in den Tafeln gefundene Zahl grösser als die Distanz, so würde die Mondsichel am Abend des 29. \emph{Shaʿbān} nicht mehr sichtbar werden, die Fasten würden also erst am folgenden Abend, d. h. am Abend des 1. \emph{Ramaḍān} beginnen.\par
Die gegebene Berechnung gilt für den Meridian von \emph{Arin.} Im letzten Alinea fügt \Name{Kh.} die Bemerkung hinzu, dass für einen andern Ort als Arin der Zeitunterschied berücksichtigt werden müsse und dementsprechend die Längen von Sonne und Mond zu korrigieren seien.\par
Im mittlern Alinea wird angegeben, wie zu verfahren sei, wenn man wissen wolle, ob am Morgen des 27. Tages des Monats (also ein Tag vor der Konjunktion) die Mondsichel sichtbar werde oder nicht; das Verfahren ist natürlich dem vorigen analog.\par
Wie die Zahlen der Tafel 57\textsuperscript{a} gefunden worden sind, war uns unmöglich festzustellen. Die Regeln \Name{Kh.}’s weichen auch von denen des \emph{Sūrya-Siddhānta}\PrNote{2}{68}{\emph{Transl.} \Name{Burgess}, p. 365 u. 370.} und der \emph{Panchasiddhāntikā}\PrNote{3}{68}{Ed. \Name{Thibaut}, p. 38—39 der Übersetzung.} ziemlich ab; in diesen beiden astronomischen Werken findet man noch die Angabe, die bei \Name{Kh.} fehlt, dass die Mondsichel sichtbar werde im Westen, wenn die Distanz derselben von der Sonne 12 oder mehr Aequatorialgrade betrage.\par
Die Tafel 57\textsuperscript{b} gehört nicht zu diesem Kapitel, ich habe sie an dieser Stelle untergebracht, um den kleinen Raum, den 57\textsuperscript{a} einnimmt, noch auszunützen. Wie der Leser sofort erkennen wird, ist sie eine Multiplikations-Tafel für Sexagesimal-Teile, und bedarf also keiner weitern Erklärung; sie ist im Text auch nirgends erwähnt.\par
\ShHead{k23}{{Kap. 23. Über die Auffindung des Sinus aus dem Bogen und umgekehrt.}}{Kap. 23. \80\334ber die Auffindung des Sinus aus dem Bogen und umgekehrt.}{Kap. 23}
\LCen{(Text p. 17—18, Tafel 58 u. 58\textsuperscript{a}.)}
Über dieses trigonometrische Kapitel haben wir noch einige Bemerkungen zu dem hinzuzufügen, was schon \Name{Björnbo} über die Sinus- und Cotangententafel dieses Werkes veröffentlicht hat.\PrNote{4}{68}{\Name{Al-Chwarizmi}’s \emph{Trigonometriske Tavler.} \emph{Af Festskrift til} H. G. \Name{Zeuthen}, København, 1909.}\par
\Pg{69}\Name{Kh.} nennt den Sinus eines Winkels \emph{elgeib elmustewi} = \emph{al-djaib al-mustawī,} und \Name{Athelhard} gibt dies durch \emph{elgeib planum} wieder (die meisten arabischen Wörter nimmt er als Neutra an); \emph{planus} ist wohl eine Bedeutung von \emph{mustawī,} besser aber wäre hier \emph{rectus} = gerade, oder gerad aufgerichtet. \Name{Athelhard} kannte also (ums Jahr 1126) die Übersetzung von \emph{djaib} durch das lateinische \emph{sinus} noch nicht, dagegen ersehen wir aus dem Madrider Ms. N, dass \Name{Robert von Chester}, der die bessere „Ordnung“ der \Name{Athelhard}’schen Übersetzung wohl etwa zwischen 1143 und 1150 ausgeführt haben mag, das Wort \emph{sinus} gekannt hat. Wir wissen nicht, wann \Name{Gerhard} \Name{von Cremona}, der seine Übersetzungen meist nicht datiert hat, die Astronomie des \Name{Djābir b. Aflaḥ}, in der das Wort \emph{sinus} vorkommt, übersetzt hat, können also nicht entscheiden, ob er oder \Name{Robert von Chester} zuerst dieses Wort gebraucht habe, doch ist die Wahrscheinlichkeit für letztern grösser.\par
Den \emph{Sinus versus} nennt \Name{Athelhard} \emph{elgeib elmankūs} (oder \emph{maʿkūs}) = der umgekehrte Sinus; er übersetzt aber \emph{mankūs} unrichtig mit \emph{diminutum,} indem er es mit \emph{manḳūṣ} verwechselt, das „vermindert“, „verkleinert“ bedeutet, und beinahe gleich ausgesprochen wird. Dies mag wohl ein Beweis dafür sein, dass man damals eine Sprache nicht sowohl aus Büchern erlernte, als vielmehr im sprachlichen Verkehr mit Menschen, daher bei Übersetzungen mehr auf das gesprochene Wort, als auf das geschriebene, bezw. gelesene vertraute; daher mögen wohl auch noch andere falsche Schreibweisen arabischer Wörter stammen.\par
Die unrichtigen Übersetzungen \Name{Athelhards}, \emph{mustawī} durch \emph{planus} und \emph{mankūs} durch \emph{diminutus,} hat \Name{Robert von Chester} nicht verbessert, er nennt den Sinus ebenfalls \emph{sinus planus} und den Sinus versus \emph{sinus diminutus.}\par
Wir haben noch besonders darauf aufmerksam zu machen, dass \Name{Kh.} in der Sinustafel in den vier Spalten, die mit \emph{Semitae numerorum} überschrieben sind, die Winkel aller vier Quadranten angibt, die denselben Sinus (abgesehen vom Vorzeichen) haben, so in der 6. Zahlenzeile:\par
\TTab{}{rlrlrlrlll}{Sig. & Gr. & Sig. & Gr. & Sig. & Gr. & Sig. & Gr. &  & \\
0 & 6 & 5 & 24 & 6 & 6 & 11 & 24 & das heisst: & \\
6° &  & 174° &  & 186° &  & 354° &  &  & \\}
Der Sinus ist angegeben in \emph{partes} (Radius = 60 solcher), oder wie der Text hat \emph{partitiones, dakaicae} = arab. \emph{daḳā’iḳ} = Minuten, und \emph{theniae} (mit dem Artikel \emph{eltheniae}) = arab. \emph{thāniya} = Sekunden\PrNote{1}{69}{Vergl. oben p. 36.}. So ist der Sinus von 6° = 6\textsuperscript{\emph{p}} 16′ 18″ = 6 + \FracT{16}{60} + \FracT{18}{60\textsuperscript{2}} = 6,27166, dies gibt, den Radius = 1 gesetzt: sin 6° = 0,10453 (richtiger Wert = 0,104528).\par
Bei Abweichungen von den Tafeln \Name{Batt.}’s haben wir, wenn der Fehler nur 1″ betrug, die Lesart der Manuskripte in die Tafel aufgenommen, bei einem Fehler von mehr als 1″ aber den richtigen Wert \Name{Batt.}’s, entgegen dem Verfahren \Name{Björnbo}’s in der oben genannten Schrift, der überall die Werte von C und O aufgenommen hat, auch wenn sie unrichtig waren.\par
\Pg{70}Wir sind mit \Name{Björnbo} der Ansicht, \Name{Kh.} habe seine Sinustafel der \Name{Ptolemäischen} Sehnentafel durch Halbierung der Winkel und Sehnen entnommen, erwähnt er doch selbst am Schlusse des Kapitels den \emph{Almagest}; vielleicht rühren auch daher die ziemlich häufig vorkommenden Abweichungen von 1″, indem der eine bei der Halbierung ungerader Sekundenzahlen auf-, der andere abgerundet hat. Unmöglich wäre es freilich nicht, dass der indische Gelehrte, der ums Jahr 750 an den Hof \Name{Al-Manṣūrs} kam, in seinem \emph{Siddhānta} eine Sinustafel von Grad zu Grad fortschreitend mitgebracht hätte, die dann vom indischen Radius 3438 auf den Radius 60 reduziert worden wäre. Doch kennen wir bis jetzt kein früheres Werk als den \emph{Siddhānta-Śiromani} des \Name{Bhāskara}, in dem die Berechnung des Sinus von 1° gelehrt wird. Übrigens darf nicht unerwähnt bleiben, dass ein wahrscheinlich etwas älterer Zeitgenosse \Name{Kh.}’s, \Name{Yaʿḳūb b. Ṭāriḳ}, zwei Werke verfasst hat, betitelt „über die Teilung des \emph{Kardadja}“ (d. h. des Sinus oder Bogens von 3° 45′), und „astronomische Tafeln nach dem \emph{Sindhind} verfasst von Grad zu Grad“.\PrNote{1}{70}{Vergl. H. \Name{Suter}, \emph{Die Mathematiker und Astronomen der Araber}, etc. p. 4.} Hieraus muss man, wenn \Pg{71}diese Titel genau sind, den Schluss ziehen, dass schon vor \Name{Muh. b. Mūsā al-Kh.} Sinustafeln von Grad zu Grad fortschreitend existiert haben.\par
\SuFig{70}
Was die Regeln zur Auffindung des Sinus und Sinus versus zu einem Winkel und umgekehrt betrifft, so werde ich wohl dem Texte nichts beizufügen brauchen. Sonderbar ist die Bemerkung in Alinea 4 „\emph{ut in sequenti tabula subnotatur}“, gleichsam als ob zur Auffindung des Winkels aus dem Sinus eine andere Tafel notwendig wäre. Wir machen hier darauf aufmerksam, dass A. \Name{Björnbo} der Ansicht war\PrNote{1}{71}{Vergl. die oben zitierte \emph{Festskrift til} H. G. \Name{Zeuthen}, p. 14, und v. \Name{Braunmühl}, \emph{Vorlesungen über Geschichte der Trigonometrie}, Leipzig 1900, I, p. 84.}, es könnte das Werk \Name{Kh.}’s noch eine Arcus-Sinustafel enthalten haben, wie sie bei \Name{Abū’l-Ḥasan ʿAlī} von Marokko vorkommt, der sie die „Tafel des Kh.“ nennt.\par
Ich schliesse hier noch eine Figur an, die am Schlusse dieses Kapitels, aber nur im Ms. N steht, und die jedenfalls dem Autographen \Name{Athelhards} nicht angehört hat.\par
Die Zahlen rings herum von I bis XII bedeuten die zwölf Zeichen (\emph{Signa}) zu je 30°; die sechs XX über dem horizontalen Durchmesser bezeichnen je einen Drittel des Radius, also 20 partes; unter dem horizontalen Durchmesser sollte statt Gr. (= Gradus) P. (= Partes) stehen; man kann dann aus der Figur ablesen: sin I = sin 30° = sin V = sin 150° = sin VII = sin 210° = sin XI = sin 330° = XXX P.; sin (I + II) = sin 60° = sin 120° = sin 240° = sin 300° = XXX P. + XXI P. LVII M. XLI S. = LI P. LVII M. XLI S.; sin (I+II+III) = sin 90° = sin 270° = LI P. LVII M. XLI S. + VIII P. II M. XIX S. = LX P. — Zu bemerken ist noch, dass in dieser Figur die Sinuslinien horizontal stehen, dann wäre auch die Übersetzung von \emph{djaib mustawī} durch \emph{sinus planus} eher zu verstehen.\par
\ShHead{k24}{{Kap. 24. Über die Auffindung der Breite eines beliebigen Ortes.}}{Kap. 24. \80\334ber die Auffindung der Breite eines beliebigen Ortes.}{Kap. 24}
\LCen{(Text p. 18.)}
Zuerst wird angegeben, dass, wenn die Sonne im Anfang des Widders oder der Wage (d. h. im Aequator) stehe, ihre Mittagshöhe (\emph{H}) von 90° zu subtrahieren sei, um die geogr. Breite des Ortes zu erhalten (\emph{\Gr{φ}} = 90° — \emph{H}).\par
Steht die Sonne in einem andern Zeichen, so subtrahiert man von ihrer Mittagshöhe ihre Deklination, wenn diese nördlich, oder addiert sie zu der Mittagshöhe, wenn sie südlich ist, und subtrahiert das Resultat von 90°. (\emph{\Gr{φ}} = 90° — (\emph{H} ∓ \emph{\Gr{δ}})).\par
Dann wird die Methode angegeben, mit dem Astrolabium die Polhöhe zu bestimmen, die gleich der geogr. Breite des Ortes ist.\par
Endlich wird die Methode behandelt, aus der grössten und kleinsten Höhe eines Circumpolarsternes die Höhe des Poles, d. h. die geogr. Breite zu bestimmen. (\emph{\Gr{φ}} = \emph{h′} + \FracT{\emph{h″} — \emph{h′}}{2} = \FracT{\emph{h′} + \emph{h″}}{2}).\par
Dieselben Bestimmungen findet man auch bei \Name{Batt.}\PrNote{2}{71}{Ed. \Name{Nallino}, I, 15, 29—30.}\par
\ShHead{k25}{\Pg{72}{Kap. 25. Die Aufgänge der Tierkreiszeichen in der geraden Sphäre.}}{Kap. 25. Die Aufg\80\344nge der Tierkreiszeichen in der geraden Sph\80\344re.}{Kap. 25}
\LCen{(Text p. 18—19, Tafel 59—59\textsuperscript{b}).}
Dieses Kapitel mit den zugehörigen Tafeln lehrt die \emph{Rectascension} (\emph{a}) jedes Grades der Ekliptik in der geraden Sphäre (d. h. am Aequator, oder wie unsere Tafeln haben: \emph{secundum terram Arin})\PrNote{1}{72}{\emph{Arin} (\emph{Azin}, heute \emph{Udjain}, s. oben p. 33) wurde von den ältern arabischen Astronomen unter den Aequator versetzt, und als die Mitte der bewohnten Erdhälfte betrachtet.} berechnen. Es geschieht dies nach derselben Formel wie bei \Name{Batt.}, nämlich\par
\LCen{sin \emph{a} = \FracT{sin \emph{\Gr{δ}} · cos \emph{\Gr{ε}}}{cos \emph{\Gr{δ}} · sin \emph{\Gr{ε}}} · \emph{r}.}
Da \Name{Batt.}, sowie auch \Name{Kh.} die Tangenten und Cotangenten wohl kennen, aber nur Tafeln derselben für den Radius (Gnomon) 12 haben, so benutzen sie nicht die einfachere Formel: sin \emph{a} = tg \emph{\Gr{δ}} · cot \emph{\Gr{ε}}, die der Formel sin \emph{a} = \FracT{tg \emph{b}}{tg \emph{B}} des rechtwinkligen sphärischen Dreieckes entspricht. In unserm Falle ist Winkel \emph{B} die Schiefe (\emph{\Gr{ε}}) der Ekliptik, \emph{c} ein bestimmter Bogen der Ekliptik, \emph{b} die Deklination (\emph{\Gr{δ}}) des Punktes \emph{A} der Ekliptik, \emph{a} der entsprechende Bogen des Aequators, d. h. die \emph{Rectascension} des Punktes \emph{A}; obige Formel lautet also für unsern Fall:\par
\SuFig{72}
\LCen{sin \emph{a} = \FracT{tg \emph{\Gr{δ}}}{tg \emph{\Gr{ε}}} = tg \emph{\Gr{δ}} · cot \emph{\Gr{ε}} = \FracT{sin \emph{\Gr{δ}} · cos \emph{\Gr{ε}}}{cos \emph{\Gr{δ}} · sin \emph{\Gr{ε}}}.}
\noindent Diesen Ausdruck mussten die arabischen Mathematiker noch mit \emph{r} = 60\textsuperscript{\emph{p}} multiplizieren, weil ihre trigonometrischen Funktionen für diesen Radius berechnet waren. Wir geben hiefür ein \emph{Beispiel:}\par
Was für eine Rectascension entspricht dem Bogen 25° des Widders? Für diesen Fall müssen wir zuerst in Tafel 21 die Deklination (Obliquatio) \emph{\Gr{δ}} der Sonne für den 25.° des Widders suchen, sie ist 9° 50′ 21″, die Schiefe der Ekliptik nimmt \Name{Kh.} zu 23° 51′ an, die Berechnung nach der Formel sin \emph{a} = tg \emph{\Gr{δ}} · cot \emph{\Gr{ε}} ergibt (mit fünfstelligen Logarithmen berechnet) für \emph{a} den Wert 23° 5′ 50″, unsere Tafel 59 hat bei 25° Länge (in der Rubrik \emph{Horoscopus arietis}) die Zahl 113° 5′ 49″; da \Name{Kh.}, wie auch \Name{Batt.} in den entsprechenden Tafeln\PrNote{2}{72}{Ed. \Name{Nallino}, II, 61—64.}, die Rectascension von 0° des Steinbocks an zählt statt von 0° des Widders an, so muss man 3 Zeichen = 90° abziehen und erhält so \emph{a} = 23° 5′ 49″.\PrNote{3}{72}{Wir haben bei sechs Proben keinen grössern Fehler als 1″—2″ getroffen.} — \Name{Batt.}’s Werte weichen natürlich von denen \Name{Kh.}’s ab, da er die Schiefe der Ekliptik = 23° 35′ annimmt, auch begnügt sich \Name{Batt.} mit Graden und Minuten, er hat in unserm Beispiele eine Rectascension von 113° 8′ (= 23° 8′).\par
Dass einige arabische Astronomen die Rectascension von 0° des Steinbocks an zählen, hat seinen Grund darin, weil dann gerade diese um 90° vermehrte Rectascension den Grad des Aequators angibt, der zu derselben Zeit aufgeht, da der \Pg{73}betreffende Grad der Ekliptik kulminiert, das war für astrologische Zwecke wichtig zu wissen. In unserm Beispiele geht also der Punkt des Aequators mit der Rectascension 113° 5′ 49″ zu gleicher Zeit auf, da der Punkt der Ekliptik mit der Länge 25° kulminiert.\PrNote{1}{73}{Wir würden sagen: Der Punkt der Ekliptik mit der Länge 25° geht zu gleicher Zeit auf wie der Punkt des Aequators mit der Rectascension 23° 5′ 49″.}\par
\Name{Kh.} braucht den Ausdruck „Sinus der Ergänzung“ (d. h. Cosinus) noch nicht wie \Name{Batt.}, er sagt: „man subtrahiere den Bogen von 90° und suche zu der Differenz den Sinus.“ Der Begriff einer besondern Funktion war bei \Name{Kh.} also noch nicht so weit entwickelt wie bei \Name{Batt.}\par
Die Erklärung der Tafeln stimmt mit derjenigen bei \Name{Batt.}\PrNote{2}{73}{Ed. \Name{Nallino}, I, 13—14.} fast durchweg überein. Wir haben noch einige Fehler unserer Tafeln zu erwähnen: Die Rectascensionen der drei ersten Grade des Krebses (Tafel 59\textsuperscript{a}) stimmen in den Sekunden nicht mit denjenigen des Steinbocks, und sollten doch dieselben sein vermehrt um 180°; unsere Berechnung ergibt sogar in den Minuten noch teilweise Abweichungen, es können diese auch von Fehlern in den Deklinationen herrühren, denn bei Längen, die nicht mehr als 1°—2° von 90° bezw. 270° abweichen, bewirkt ein Unterschied von 1″ in der Deklination einen solchen von 1\textsuperscript{1}/\textsubscript{2}′ bis 2\textsuperscript{1}/\textsubscript{2}′ in der Rectascension; nimmt man z. B. die Deklination bei 89° bezw. 271° 23° 50′ 46″ an statt 23° 50′ 47″, wie die Tafel hat, so wird die Rectascension von 1° des Steinbocks = 1° 5′ 55″ statt 1° 3′ 30″. Nach unsern Berechnungen ergeben sich für die Rectascensionen der drei ersten Grade des Steinbocks und des Krebses folgende Werte, wenn man die Deklinationen nimmt, wie sie in Tafel 23 und 24 angegeben sind:\par
\TTab{}{lrrl}{ & Steinbock: & Krebs: & \\
 & 1° 3′ 30″ & 181° 3′ 30″ & \\
 & 2° 10′ 34″ & 182° 10′ 34″ & \\
 & 3° 16′ 48″ & 183° 16′ 48″ & \\}
Von diesen Werten stimmt nur derjenige für 3° des Krebses mit dem in Tafel 59\textsuperscript{a} gegebenen bis auf 1″ überein.\par
\ShHead{k26}{{Kap. 26 u. 26\textsuperscript{a}. Mit wie viel Graden (des Aequators) an einem beliebigen Orte jedes} {Tierkreiszeichen aufsteigt.}}{Kap. 26 u. 26a. Mit wie viel Graden (des Aequators) an einem beliebigen Orte jedes Tierkreiszeichen aufsteigt.}{Kap. 26}
\LCen{(Text p. 20 u. 21, Tafel 59–59\textsuperscript{b}.)}
Für Orte, die eine bestimmte Breite haben, also nicht im Aequator liegen, hat unser Werk keine besondern Tafeln für die Bestimmung der Aufsteigungen, erstens wohl aus dem Grunde, weil, wenn man viele Breiten berücksichtigen wollte, die Zahl der Tafeln sich sehr vergrössern würde, und zweitens vielleicht auch deshalb, weil diese sog. schiefen Aufsteigungen (\emph{ascensiones obliquae}) in ziemlich einfacher Weise aus den geraden abgeleitet werden können. \Name{Batt.} hat solche Tafeln für die Breiten \Pg{74}von \emph{Mekka}, \emph{Baghdād}, \emph{Ḥarrān} und \emph{al-Raḳḳa}, und dann noch allgemein für alle Orte, deren Tageslängen 13\textsuperscript{h} bis 16\textsuperscript{h}, in Intervallen von je 15\textsuperscript{m}, betragen.\PrNote{1}{74}{Ibid. II, 65—71.}\par
\Name{Batt.} gibt zwei Wege an für die Bestimmung der schiefen Aufsteigungen für irgend einen Ort\PrNote{2}{74}{Ibid. II, 27 u. 187—189.}, der zweite, dem auch teilweise \Name{Kh.} folgt, ist folgender:\par
\LCen{\emph{Ascensio obliqua} für die Breite \emph{\Gr{φ}} = \emph{Ascensio recta} ∓ \emph{arc sin} (\emph{tg \Gr{φ}} · \emph{tg \Gr{δ}})}
\noindent wo \emph{\Gr{δ}} die Deklination des betreffenden Punktes der Ekliptik ist, dessen \emph{Ascensio obliqua} man sucht. Diese Formel ergibt sich aus folgender Figur, aus der sie auch \Name{Ptol.} mittels des Satzes des \Name{Menelaus} ableitet\PrNote{3}{74}{Ed. \Name{Heiberg}, I, 121 ff., Übersetzg. v. K. \Name{Manitius}, I, 83—85.}; \emph{HT} sei der Horizont, \emph{AQ} der Aequator, \emph{EK} die Ekliptik, ♈ der Frühlingspunkt, \emph{P} der nördliche Pol des Aequators, \emph{PN} der Deklinationskreis des aufgehenden Punktes \emph{L} der Ekliptik; dann ist ♈\emph{N} die Rectascension und ♈\emph{D} die Ascensio obliqua des Punktes \emph{L} der Ekliptik, \emph{DN} ist die sog. \emph{Ascensional-Differenz.} Nun ist\par
\SuFig{74}
\LCen{♈\emph{D} = ♈\emph{N} — \emph{DN},}
\noindent \emph{DN} aber ergibt sich aus dem rechtwinkligen sphärischen Dreieck \emph{DNL} in folgender Weise: \emph{LN} ist die Deklination \emph{\Gr{δ}} des Punktes \emph{L}, ∠ \emph{D} = arcus \emph{AH} = 90°—\emph{\Gr{φ}}; also ist nach der oben angeführten Formel (sin \emph{a} = \FracT{tg \emph{b}}{tg \emph{B}}):\par
\LCen{sin \emph{DN} = \FracT{tg \emph{LN}}{tg \emph{D}} = \FracT{tg \emph{\Gr{δ}}}{tg (90—\emph{\Gr{φ}})} = tg \emph{\Gr{δ}} · tg \emph{\Gr{φ}},}
\noindent also ♈\emph{D} = ♈\emph{N} — arc sin (tg \emph{\Gr{δ}} · tg \emph{\Gr{φ}}) oder: \emph{Ascensio obliqua} = \emph{Ascensio recta} — \emph{arc sin} (\emph{tg \Gr{δ}} · \emph{tg \Gr{φ}}). Ist die Deklination \emph{\Gr{δ}} des Punktes \emph{L} südlich, so muss der Bogen, dessen Sinus tg \emph{\Gr{δ}} · tg \emph{\Gr{φ}} ist, zur \emph{Ascensio recta} addiert werden.\par
\Name{Batt.} gebraucht die Formel wieder in der Form: sin \emph{DN} = \FracT{sin \emph{\Gr{φ}} · sin \emph{\Gr{δ}}}{cos \emph{\Gr{φ}} · cos \emph{\Gr{δ}}}, während merkwürdigerweise \Name{Kh.} tg \emph{\Gr{φ}} mit Hilfe des Gnomons bestimmt, oder aus der Schattentafel (Tafel der Cotangenten) entnimmt\PrNote{4}{74}{Die Schatten, besonders der Aequinoctial-Schatten (= tg \emph{\Gr{φ}}) kommen übrigens schon im \emph{Sūrya-Siddhānta} vor, eine Tafel derselben findet sich allerdings darin nicht, es wird jeweilen sin. durch cos. geteilt, oder der Schatten wird mit Hilfe des Gnomons für jeden Fall besonders bestimmt.}, er multipliziert dieses tg \emph{\Gr{φ}} aber nicht mit tg \emph{\Gr{δ}}, sondern in den verschiedenen Fällen mit gewissen Faktoren, deren Ursprung nicht recht klar ist, und die auch nur angenäherte Resultate ergeben. \Name{Kh.} gibt zuerst die Regel für die Bestimmung der \emph{Ascensio obliqua} für das ganze Zeichen des Widders, er sagt: Man multipliziere den Mittagsschatten der Sonne, wenn sie im 1.° des Widders (eigentlich 0.°) sich befindet, mit 114 und teile das \Pg{75}Produkt durch 115, so habe man (in Graden) das, was von der Rectascension subtrahiert, bezw. zu ihr addiert werden müsse, um die \emph{Ascensio obliqua} zu erhalten. Wir geben im folgenden die Berechnung für \emph{Al-Raḳḳa} (geogr. Breite = 36°) nach dieser Regel:\par
\LCen{cot 54° = tg 36° = 8\textsuperscript{\emph{p}} 44′ (nach Tafel 60); 8\textsuperscript{\emph{p}} 44′ · \FracT{114}{115} = 8\textsuperscript{\emph{p}} 39′;}
\noindent dieses setzt \Name{Kh.} = 8° 39′ und zieht es von der Rectascension von 30° des Widders, die nach Tafel 59 = 117° 50′ — 90° = 27° 50′ ist, ab, so ergibt sich die \emph{Ascensio obliqua} für das Zeichen des Widders für \emph{Al-Raḳḳa} = 19° 11′. Nach den Tafel \Name{Batt.}’s erhält man 19° 21′, \Name{Ptol.} (l. c.) hat 19° 12′, da er ungefähr die gleiche Schiefe der Ekliptik annimmt wie \Name{Kh.} Berechnet man \emph{DN} nach der Formel \Name{Batt.}’s, aber mit den Werten \Name{Kh.}’s, so erhält man 8° 37\textsuperscript{1}/\textsubscript{2}′, der Faktor \FracT{114}{115} ist also ein wenig zu gross.\par
Würde man sin \emph{DN} vollständig mit der Cotangenten-Tafel \Name{Kh.}’s berechnen, so fände man zunächst in Tafel 21 die Deklination von 30° des Widders = 11° 39′ 50″ = 11° 40′, dazu gehört in Tafel 60 die Tangente 2\textsuperscript{\emph{p}} 28′, also hätte man: sin \emph{DN} = 8\textsuperscript{\emph{p}} 44′ · 2\textsuperscript{\emph{p}} 28′; dies muss man aber, weil die Tangenten für den Gnomon 12, und die Sinus für den Radius 60 berechnet sind, durch 144 teilen und mit 60 multiplizieren, dies gibt:\par
\LCen{sin \emph{DN} = \FracT{8\textsuperscript{\emph{p}} 44′ · 2\textsuperscript{\emph{p}} 28′ · 60}{144} = 8\textsuperscript{\emph{p}} 44′ · \FracT{148}{144} = 8\textsuperscript{\emph{p}} 59′;}
\noindent zu diesem Sinus gehört in Tafel 58 der Winkel 8° 37′. Um den Sinus zu erhalten, muss man also 8\textsuperscript{\emph{p}} 44′ mit dem Faktor \FracT{148}{144} multiplizieren; um sofort den Winkel zu erhalten, multipliziert \Name{Kh.} 8\textsuperscript{\emph{p}} 44′ mit dem Faktor \FracT{114}{115}; ob und wie dieser aus dem erstern erhalten worden sei, lässt sich schwerlich herausfinden, nach unserer Ansicht ist er auf empirischem Wege gefunden worden.\par
Will man die Ascensional-Differenz nur für einen bestimmten Teil des Zeichens haben, nimmt man einfach den entsprechenden Teil des Faktors, also z. B. für 15° nur \FracT{57}{115}, dies gibt also dann für Bogen \emph{DN} den Wert 4° 19\textsuperscript{1}/\textsubscript{2}′, also für die \emph{Ascensio} \emph{obliqua} von 15° des Widders den Wert 9° 26\textsuperscript{1}/\textsubscript{2}′ (\Name{Batt.} hat 9° 28′).\par
Für das Zeichen des Stiers hat \Name{Kh.} den Faktor \FracT{113}{116}; hier liegt jedenfalls ein Fehler vor, die Ascensional-Differenz wird zu gross, ein besserer Wert wäre \FracT{103}{126}. — Für das Zeichen der Zwillinge gibt \Name{Kh.} den Faktor \FracT{1}{3}, der ziemlich gut stimmt: man erhält für die \emph{Ascensio obliqua} dieses Zeichens mit diesem Faktor den Wert 29° 21′, während \Name{Batt.} 29° 17′ hat. — Im \emph{Sūrya-Siddhānta} finden wir nichts von diesen Faktoren, dagegen in den Versen 60 u. 61 des 2. Kap.\PrNote{1}{75}{\emph{Transl.} \Name{Burgess}, p. 232—233. Dieselbe Regel findet sich auch in der \emph{Panchasiddhāntikā}, ed. G. \Name{Thibaut}, p. 27 der Übersetzung.} die Regel:\par
\LCen{sin Ascens.-Diff. = \FracT{sin \emph{\Gr{δ}} · tg \emph{\Gr{φ}} · 60}{12 · cos \emph{\Gr{δ}}},}
\noindent die mit der oben gegebenen Formel \Name{Batt.}’s übereinstimmt.\par
\Pg{76}Derselbe Faktor, der für den Widder gebraucht wird, gibt auch die Ascensional-Differenz für die Fische, Jungfrau und Wage, der Faktor für den Stier auch diejenige für den Wassermann, Löwe und Skorpion, der Faktor für die Zwillinge auch die für den Steinbock, Krebs und Schützen. Bei Jungfrau, Wage, Löwe, Skorpion, Krebs und Schütze muss aber die Ascensional-Differenz zur Rectascension addiert werden.\par
Im Ms. O befindet sich (in unserm Text p. 21) eine zweite Regel für die Bestimmung der \emph{Ascensio obliqua,} die ich, da sie zu Kap. 26 gehört, aber an späterer Stelle eingeschoben ist, mit Kap. 26\textsuperscript{a} bezeichnet habe. Sie stimmt mit der erstern darin überein, dass sie sagt, man bestimme zuerst tg \emph{\Gr{φ}} (den Aequinoctial-Schatten); dann multipliziert sie diesen aber nicht mit den oben genannten Faktoren, sondern verweist auf eine Tafel \emph{differentiarum,} die aber sowohl in O als in C und N fehlt, in der man für jeden beliebigen Grad der Ekliptik die Grösse finde, mit der man tg \emph{\Gr{φ}} multiplizieren müsse, um den Sinus der Ascensional-Differenz zu erhalten; diese Tafel muss also die Werte für tg \emph{\Gr{δ}} · \FracT{60}{144} für alle Grade der Ekliptik enthalten haben, und hätte also jedenfalls genauere Werte ergeben, als man sie mit Hilfe der obigen Faktoren erhält.\par
\ShHead{k27}{{Kap. 27. Bestimmung der Grösse der Zeitstunde\PrNote{1}{76}{Wie bekannt, unterschieden die Griechen und dann auch die Araber Zeit- und Aequatorialstunden, die erstern waren der 12. Teil des Tagebogens, also ungleich je nach der geogr. Breite und Jahreszeit, die letztern sind unsere heutigen gleichen Stunden.} eines beliebigen Tages für} {einen beliebigen Ort.}}{Kap. 27. Bestimmung der Gr\80\366sse der Zeitstunde eines beliebigen Tages f\80\374r einen beliebigen Ort.}{Kap. 27}
\LCen{(Text p. 20—21.)}
Hiefür enthält unser Werk die kurze Regel: „Man teile den Tagebogen der Sonne durch 12, so hat man das Gesuchte.“ Dies ist allerdings erst die Länge einer Zeitstunde in Graden; um sie in Zeit zu verwandeln, hat man bekanntlich die Beziehungen: 15° = 1\textsuperscript{h}, 15′ = 1\textsuperscript{m}, 15″ = 1\textsuperscript{s}. Wie man aber den Tagebogen bestimme, darüber enthalten unsere Tafeln keine Angaben.\PrNote{2}{76}{Vergl. \Name{Batt.} ed. \Name{Nallino}, I, 28–29.}\par
\ShHead{k28-28}{{Kap. 28—28\textsuperscript{b}. Wie man aus der Höhe der Sonne die beiden Schatten bestimmt} {und umgekehrt.\PrNote{3}{76}{Diese Kap., sowie die Tafel fehlen in N.}}}{Kap. 28\9040\02428b. Wie man aus der H\80\366he der Sonne die beiden Schatten bestimmt und umgekehrt.}{Kap. 28—28}
\LCen{(Text p. 21—22, Tafel 60.)}
Auch über dieses Kapitel hat schon \Name{Björnbo} in der oben (p. 68) zitierten Schrift gesprochen. Der Radius (\emph{Gnomon}) wird also = 12\textsuperscript{\emph{p}} angenommen, bekanntlich hat erst \Name{Ḥabash}\PrNote{4}{76}{Vergl. \emph{Abhandlgn. z. Gesch. d. mathem. Wissensch.} X, 1900, p. 12.}, ein Zeitgenosse \Name{Batt.}’s, die Cotangenten für den Radius 60 berechnet, und dies wahrscheinlich \Name{nach} dem Erscheinen der Tafeln \Name{Batt.}’s, sonst hätte dieser wohl diese Tafeln benutzt.\par
\Pg{77}\Name{Kh.} nennt die Cotangente \emph{el-ẓill el-mustawī} = der ebene oder gerade Schatten, die Tangente \emph{el-ẓill el-mankūs} (oder \emph{maʿkūs}) = der verkehrte Schatten. Besser sind die Ausdrücke, die \Name{Batt.} braucht, nämlich: \emph{el-ẓill el-mabsūṭ} = der ausgebreitete, ebene Schatten, und \emph{el-ẓill el-muntaṣib} oder \emph{el-ḳā’im} = der aufgerichtete, senkrechte Schatten; sie werden auch \emph{zweiter,} bezw. \emph{erster} Schatten genannt.\par
Wie \Name{Batt.}\PrNote{1}{77}{Ed. \Name{Nallino}, I, 22—23 u. 180—182.}, so lehrt auch \Name{Kh.} die Tangente und Cotangente aus dem Sinus und Cosinus berechnen, gebraucht also die Formeln:\par
\LCen{cot \emph{\Gr{α}} = \FracT{cos \emph{\Gr{α}}}{sin \emph{\Gr{α}}} · 12 und tg \emph{\Gr{α}} = \FracT{sin \emph{\Gr{α}}}{cos \emph{\Gr{α}}} · 12.}
Für die Bestimmung der Sonnenhöhe \emph{\Gr{α}} aus der Cotangente wird die Formel angegeben:\par
\LCen{sin (90 — \emph{\Gr{α}}) = \FracT{cot \emph{\Gr{α}} · 60}{\ensuremath{\sqrt{\text{12\textsuperscript{2} + cot\textsuperscript{2}\emph{\Gr{α}}}}}},}
\noindent d. i. unsere heutige Formel: cos \emph{\Gr{α}} = \FracT{cot \emph{\Gr{α}}}{\ensuremath{\sqrt{\text{1 + cot\textsuperscript{2}\emph{\Gr{α}}}}}},\par
\Name{Batt.} gibt auch noch die Formeln: sin \emph{\Gr{α}} = \FracT{1}{\ensuremath{\sqrt{\text{1 + cot\textsuperscript{2}\emph{\Gr{α}}}}}}, sin \emph{\Gr{α}} = \FracT{tg \emph{\Gr{α}}}{\ensuremath{\sqrt{\text{1 + tg\textsuperscript{2}\emph{\Gr{α}}}}}}, cos \emph{\Gr{α}} = \FracT{1}{\ensuremath{\sqrt{\text{1 + tg\textsuperscript{2}\emph{\Gr{α}}}}}}, welche bei \Name{Kh.} fehlen.\par
Am Schlusse verweist \Name{Kh.}, wie auch \Name{Batt.} tut, auf die Cotangententafel, aus der man direkt aus der Höhe den Schatten und umgekehrt bestimmen könne.\par
Wir finden also die erste Cotangententafel bei \Name{Kh.}, und nicht erst bei \Name{Batt.}, bezw. \Name{Ḥabash}. Doch stehen wir entgegen \Name{Björnbo}\PrNote{2}{77}{\emph{Al-Chwarizmi’s Trigonometriske Tavler}, p. 16–17.} davon ab, hieraus weitere Schlüsse zu ziehen; denn es ist keineswegs unmöglich, ja sogar nicht unwahrscheinlich, dass diese Cotangententafel sich nicht im ursprünglichen Werke \Name{Kh.}’s befunden habe, sondern erst von \Name{Maslama} in seine Bearbeitung aufgenommen worden sei, der ja auch einen Auszug aus den Tafeln \Name{Batt.}’s verfasst hat; denn die Regeln des Textes sind sehr ähnlich denjenigen \Name{Batt.}’s, nur etwas kürzer gefasst. — Was die Zahlenwerte anbetrifft, die wir in die Tafel aufgenommen haben, so gilt hier dasselbe, was wir oben (p. 69) bei Besprechung der Sinustafel gesagt haben.\par
Wir kommen hier noch auf einen Ausspruch \Name{Björnbos} in der zitierten Schrift zu sprechen, er sagt p. 17: „\Name{Abū’l-Wefā} endlich tat den letzten und grössten Schritt. Er warf beides, die griechische Sechzig-Teilung und die indische Zwölf-Teilung über Bord, setzte den Radius = 1, machte, ohne die Namen zu ändern, den ebenen Schatten zu dem, was wir verstehen unter Cotangens, den aufrechten Schatten zu dem, was wir unter Tangens verstehen, und schloss damit die Entwicklungsgeschichte der beiden Funktionen ab.“ Dies ist unserer Ansicht nach etwas zu weit gegangen; wenn auch \Name{Abū’l-Wefā} an einer Stelle seines Almagestes sagt: „hieraus ist klar, dass, wenn man den Radius = 1 annimmt, das Verhältnis des Sinus zum Cosinus gleich der Tangente, das Verhältnis des Cosinus zum Sinus gleich der \Pg{78}Cotangente ist“\PrNote{1}{78}{Vergl. \Name{Carra de Vaux}, \emph{L’Almageste d’Aboul-Wéfa}, im \emph{Journal asiatique}, Série 8, T. XIX, p. 420.}, so ist es doch so viel als gewiss, dass weder er selbst noch irgend einer seiner Nachfolger diese Vereinfachung praktisch durchgeführt hat. Allerdings sagt \Name{Carra de Vaux}, \Name{Abū’l-Wefā} habe eine Tafel für Tangens und Cotangens sowohl für den Radius 1 als auch für den Radius 60 aufgestellt, allein dies steht nicht ganz fest, die Tafeln sind leider verloren gegangen, aber wenn auch solche Tafeln einmal vorhanden waren, so wurden sie nachher gewiss nie mehr benutzt.\par
\ShHead{k29}{{Kap. 29. Über elbuht und seine Auffindung.}}{Kap. 29. \80\334ber elbuht und seine Auffindung.}{Kap. 29}
\LCen{(Text p. 22, Tafeln 61—66.)}
Unter \emph{el-buht} verstanden die arabischen und besonders die persischen\PrNote{2}{78}{\Name{Ulūgh Beg} gebraucht den Ausdruck in seinen Tafeln.} Astronomen die wahre oder ungleiche Bewegung der Sonne, des Mondes und der Planeten in einem Tage; das Wort kommt vom indischen \emph{bhukti,} das wörtlich „der Genuss, die Freude“ bedeutet\PrNote{3}{78}{\emph{Sūrya-Siddhānta}, transl. \Name{Burgess}, p. 158: „\emph{When a planet has} \emph{\Name{enjoyed}} \emph{the whole troop} \emph{of asterisms, it has made a complete revolution.“}}, und das im Persischen in \emph{buht} überging, und so von den Arabern übernommen wurde\PrNote{4}{78}{\Name{Batt.} kennt das Wort nicht, oder gebraucht es nicht, vergl. I, XLIII und II, 324.}.\par
Bekanntlich ist die Bewegung der Planeten eine ungleichförmige, im Perigeum schneller als im Apogeum, wir finden also bei 180° Anomalie die grösste, bei 0° die geringste wahre Bewegung. Unsere Tafeln 61—66 sind also leicht zu verstehen: Die Kolonne \emph{semitae numerorum} überschrieben enthält die Anomalien von 0°—180° (bezw. 360°—180°), die zweite Kolonne die wahre Bewegung der Sonne in einer Stunde, die dritte Kolonne die des Mondes in einer Stunde\PrNote{5}{78}{Für die fünf Planeten fehlen die entsprechenden Tafeln, wie auch bei \Name{Batt.}, für Sonne und Mond gibt letzterer sie nur für Anomalien von je 6° zu 6° an, vergl. II, 88.}. Für die Sonne ist das Minimum der Bewegung 2′ 22″, das Maximum 2′ 34″, für den Mond dagegen 30′ 12″, bezw. 35′ 40″; \Name{Batt.} (l. c.) hat die Werte 2′ 23″, 2′ 33″ für die Sonne, 30′ 18″, 36′ 4″ für den Mond.\par
\ShHead{k30}{{Kap. 30. u. 30\textsuperscript{a}. Über die scheinbaren Sonnen- und Monddurchmesser.}}{Kap. 30. u. 30a. \80\334ber die scheinbaren Sonnen- und Monddurchmesser.}{Kap. 30}
\LCen{(Text p. 22—23, Tafeln 61—66.)}
Die scheinbaren Sonnen- und Monddurchmesser nennt \Name{Kh.} \emph{quantitas rotae solis,} bezw. \emph{rotae lunae.} Diese Durchmesser ändern sich natürlich mit der Entfernung dieser Himmelskörper von der Erde. Während nun \Name{Batt.} sich damit begnügt, die maximale, mittlere und minimale Grösse dieser Durchmesser anzugeben\PrNote{6}{78}{Ed. \Name{Nallino}, I, 58.}, gibt sich \Name{Kh.} die Mühe, diese Grössen für jeden Grad der Anomalie von 0°—180° zu bestimmen. In den Kolonnen 4 u. 5 der Tafeln 61—66 gibt er die scheinbaren Halbmesser (\emph{dimidium rotae solis vel lunae}) von Sonne und Mond für die verschiedenen Anomalien. Es treten hier wiederum konstante Faktoren auf, mit denen er die wahren \emph{täglichen} \Pg{79}Bewegungen von Sonne und Mond multipliziert, um die scheinbaren Durchmesser zu erhalten, und zwar ist der Faktor für die Sonne = 33′ = \CaseFrac{33}{60} = \CaseFrac{11}{20}, der für den Mond = 2′ 25″\PrNote{1}{79}{Der Text hat unrichtig 2′ 16″.} = 2\CaseFrac{25}{60} ∶ 60 = \CaseFrac{145}{3600} = \CaseFrac{29}{720}. \Name{Batt.}\PrNote{2}{79}{Ibid. I, 97.} gibt für die Berechnung des Monddurchmessers eine ähnliche Regel; er sagt, man müsse die wahre \emph{stündliche} Bewegung des Mondes mit 5\CaseFrac{7}{8} multiplizieren und durch 6 teilen (also mit \CaseFrac{47}{48} multiplizieren), um den scheinbaren Monddurchmesser zu erhalten; reduzieren wir den Faktor \Name{Kh.}’s auf die \emph{stündliche} wahre Bewegung, so wird er = \CaseFrac{29}{30}, der Unterschied beider Faktoren ist = \CaseFrac{1}{80}. Geben wir für Sonne und Mond je ein \emph{Beispiel:}\par
Die tägliche wahre Bewegung der Sonne für 90° der Anomalie ist nach Tafel 63 = 2′ 28″ · 24, dieses mit \CaseFrac{11}{20} multipliziert, gibt für den Sonnendurchmesser 32′ 33\CaseFrac{1}{2}″, für den Halbmesser also 16′ 16\CaseFrac{3}{4}″; die Tafel hat 16′ 17″\PrNote{3}{79}{Bei andern Werten der Anomalie stimmt freilich die Rechnung nicht immer so schön.}.\par
Die tägliche wahre Bewegung des Mondes für 90° der Anomalie ist nach derselben Tafel 32′ 56″ · 24, dieses mit \CaseFrac{29}{720} multipliziert, gibt für den Monddurchmesser 31′ 50″, für den Halbmesser also 15′ 55″; die Tafel hat 15′ 58″.\par
Man wird übrigens nicht immer den richtigen Wert der täglichen wahren Bewegung von Sonne und Mond finden, wenn man die stündliche mit 24 multipliziert, denn die letztern Werte sind in den Tafeln teils ab-, teils aufgerundet, und durch die Multiplikation mit 24 wird der Fehler soviel mal grösser. Der Text bemerkt daher auch, man finde die tägliche Bewegung, indem man den wahren Ort des Gestirns für den Mittag eines bestimmten Tages und ebenso für den Mittag des folgenden Tages bestimme, der Unterschied beider Örter sei der \emph{buht} dieses Gestirns.\par
Die oben genannten Regeln \Name{Kh.}’s zur Bestimmung der scheinbaren Durchmesser von Sonne und Mond scheinen den indischen Werken entnommen zu sein. Der \emph{Sūrya-Siddhānta} enthält allerdings dieselben nicht in dieser Form, und seine Werte für die mittlern Durchmesser von Sonne und Mond (32′ 25″ bezw. 32′)\PrNote{4}{79}{Transl. \Name{Burgess}, p. 269—272.} stimmen auch nicht ganz mit denen \Name{Kh.}’s (32′ 34″ und 31′ 50″), die Unterschiede sind allerdings gering. Aber \Name{Al-Bīrūnī} hat in seinem Werk über Indien\PrNote{5}{79}{\emph{Alberunis India}, English Edition by E. C. \Name{Sachau}, London 1888 und 1910, II, 79 (arab. Text, London 1887, p. 241).} eine Stelle, die uns beweist, dass \Name{Kh.} in diesem Punkte sich auf indische Quellen gestützt hat; er sagt, dass die Methode der Berechnung der scheinbaren Durchmesser von Sonne und Mond, wie sie der \emph{Khaṇḍakhādyaka}\PrNote{6}{79}{Ein Werk, das \Name{Brahmagupta} nach seinem \emph{Siddhānta}, und auf etwas andern Grundsätzen aufgebaut, geschrieben hat.} des \Name{Brahmagupta} enthalte, die gleiche sei, wie sie in den Tafeln \Name{Kh.}’s gefunden werde. In der Tat kannten die Araber schon früh eine Übersetzung dieses Werkes unter dem Namen \emph{Al-Arkand,} die später von \Name{Al-Bīrūnī} selbst verbessert worden ist, wie er im Verzeichnis seiner Schriften angibt. Es unterliegt also wohl keinem Zweifel, dass \Name{Kh.} auch dieses Werk \Name{Brahmaguptas} gekannt und benutzt habe. (Vergl. weiter unten den Schluss von Kap. 33).\par
\Pg{80}Interessant ist das lateinische Wort \emph{stupor,} mit dem \Name{Athelhard} das persische \emph{buht} wiedergibt, wir können es wohl am besten mit „Stocken“, „Anhalten“ (in der Bewegung) übersetzen, denn wenn das Gestirn bald schneller, bald langsamer geht, so stockt es gleichsam bisweilen in seiner Bewegung\PrNote{1}{80}{Man vergleiche das \Name{Ovid}’sche: \emph{stupuit Ixionis orbis}, oder auch: \emph{stupuerunt verba palato} (\Name{Georges}’ latein. Wörterbuch).}; bei den Planeten passt dieser Ausdruck allerdings besser als bei Sonne und Mond.\par
Über die Bedeutung der 6. u. 7. Kolonne der Tafeln 61—66, die überschrieben sind mit \emph{primum dimidium rotae draconis} und \emph{secundum dimidium rotae draconis,} komme ich am Ende von Kap. 33 zu sprechen.\par
\ChHead{s437}{{Die Tafeln der Tagesgleichung (Zeitgleichung).}}{Die Tafeln der Tagesgleichung (Zeitgleichung).}{Die Tafeln der Tagesgleichung …}
\LCen{(Tafeln 67 und 68.)}
Der Text des vorliegenden Werkes scheint, besonders gegen das Ende hin, mangelhaft zu sein, für diese Tafeln (67 u. 68) z. B. findet sich im Text kein erklärendes Kapitel. Die Tafeln entsprechen den Kolonnen bei \Name{Batt.}\PrNote{2}{80}{Ed. \Name{Nallino}, II, p. 61—64.}, die mit \emph{Aequatio} \emph{nychthemerōn} überschrieben sind, nur beginnen die Tafeln \Name{Batt.}’s mit dem 1. Grad des Steinbocks, bei \Name{Kh.} mit dem 1. Grad des Widders. Ein weiterer Unterschied ist der, dass \Name{Batt.} die \emph{Zeitgleichung} (also Unterschied zwischen \emph{wahrer} und \emph{mittlerer} Zeit) in Graden und Minuten, \Name{Kh.} dagegen in Zeit-Minuten und Sekunden angibt. Sie stimmen dagegen darin überein, dass sie die Zeitgleichung Null annehmen, wenn die wahre Zeit am meisten hinter der mittlern nachgeht, zu allen andern Zeiten muss also dann die wahre Zeit der mittlern vorgehen, d. h. die \emph{Zeitgleichung,} die die Tafel angibt, muss stets \emph{subtrahiert} werden\PrNote{3}{80}{Vergl. hiefür \Name{Batt.}, ed. \Name{Nallino}, I, p. 221—222 (nach \Name{Schiaparelli}).}.\par
\emph{Beispiel:} Die Zeitgleichung ist \emph{Null,} wenn die Sonne im 22.° des Wassermanns steht (\Name{Batt.} hat im 18.° u. 19.° Null, im 22.° 0° 1′); die arabischen Astronomen nahmen also bei diesem Stand der Sonne die wahre Zeit gleich der mittlern an. Wenn die Sonne im 9.° bis 10.° des Skorpions steht, so erreicht die Zeitgleichung ihr \emph{Maximum} mit 34\textsuperscript{m} 28\textsuperscript{s}, d. h. die wahre Zeit geht der mittlern um 34\textsuperscript{m} 28\textsuperscript{s} vor (\Name{Batt.} hat 7° 54′ = 31\textsuperscript{m} 36\textsuperscript{s}). Vergleichen wir diese Werte mit den heutigen, so entspricht der arabischen Zeitgleichung Null unsere Zeitgleichung von + 14\textsuperscript{m} 31\textsuperscript{s} am 12. Febr., und der arabischen Zeitgleichung 34\textsuperscript{m} 28\textsuperscript{s} unsere Zeitgleichung von — 16\textsuperscript{m} 18\textsuperscript{s} am 18. Novbr.; der Unterschied dieser beiden ist 30\textsuperscript{m} 49\textsuperscript{s}, also ist der Wert \Name{Batt.}’s der Wahrheit näher als derjenige \Name{Kh.}’s.\par
Wem sich \Name{Kh.} in dieser Frage angeschlossen hat, können wir nicht entscheiden; das Maximum der Zeitgleichung bei \Name{Kh.} stimmt besser mit dem bei \Name{Ptol.} (33\textsuperscript{m} 30\textsuperscript{s}) als mit dem bei \Name{Batt.} Im \emph{Sūrya-Siddhānta} haben wir keine Werte der Zeitgleichung gefunden\PrNote{4}{80}{Vergl. \emph{Sūrya-Siddhānta}, transl. \Name{Burgess}, p. 220—221.}. — Diese Tafeln der Zeitgleichung werden am Schlusse des folgenden \Pg{81}Kapitels erwähnt, wo es sich um die Umrechnung von Äquatorialstunden in ungleiche Stunden und umgekehrt handelt.\par
\ShHead{k31}{{Kap. 31. Über Konjunktion und Opposition von Sonne und Mond.}}{Kap. 31. \80\334ber Konjunktion und Opposition von Sonne und Mond.}{Kap. 31}
\LCen{(Text p. 23—25, Tafeln 69—72.)}
Mit Hilfe dieser Tafeln sollen nach den Regeln des Textes die Zeiten der Konjunktionen und Oppositionen von Sonne und Mond bestimmt werden. Pag. 25 des Textes finden wir die Bemerkung: \emph{Haec autem omnia pro situ Cordubae dicta sunt.} Dies beweist, dass \Name{Maslama al-Madjrīṭī} diese Tafeln entweder von sich aus hinzugefügt, oder aus denen \Name{Kh.}’s für den Meridian von Cordova umgerechnet hat. Ganz ähnlich eingerichtete, aber in den Zahlenwerten etwas abweichende Tafeln finden sich bei \Name{Batt.}\PrNote{1}{81}{Ed. \Name{Nallino}, II, 306—307.}; sie enthalten aber nur die \emph{anni collecti,} es fehlen die \emph{anni} \emph{plani} (\emph{singuli}) und die \emph{menses}; \Name{Nallino} hat sie mit Recht zu den unechten Tafeln gerechnet. \Name{Batt.} hat für den Meridian von \emph{Al-Raḳḳa} Tafeln der Syzygien in römischen Jahren aufgestellt\PrNote{2}{81}{Ibid. II, 84—86.}, die nach dem gleichen Prinzip eingerichtet sind wie die unsrigen, nur schreiten die \emph{anni collecti} um je 24 Jahre vorwärts statt 30, und sie beginnen mit dem 1. \emph{Ādhār} 879 der Seleucid. Aera = 1. März 568 n. Chr.\par
Die Bestimmung einer \emph{Konjunktion} oder \emph{Opposition} von Sonne und Mond beruht natürlich in erster Linie auf der Berechnung der wahren Längen dieser Gestirne für den betreffenden Zeitpunkt. Findet man diese Längen gleich, so sind diese beiden Gestirne dannzumal in Konjunktion, sind sie um 180° verschieden, so sind sie in Opposition. Stimmen sie nicht ganz überein, so kann man aus dem Unterschied der Längen, und aus den wahren stündlichen Bewegungen der beiden Gestirne auf die Zeit schliessen, die es noch braucht, bis sie in die wahre Konjunktion bezw. Opposition kommen. Die Begründung dieser Korrektur ist bei \Name{Batt.}\PrNote{3}{81}{Ibid. I, 93—94; vergl. dazu die Erklärungen von \Name{Schiaparelli}, I, 273—274.} ziemlich kompliziert dargestellt, er gibt aber auch eine einfachere Darstellung\PrNote{4}{81}{Ibid. I, 94, Z. 26—34.}, die mit derjenigen des \Name{Ptol.}\PrNote{5}{81}{Ed. \Name{Heiberg}, I, 472—475, Übers. v. K. \Name{Manitius}, I, 342—349.} übereinstimmt, und der auch \Name{Kh.} folgt. — Die Herstellung der Tafeln sowohl als auch die Berechnung der Konjunktionen und Oppositionen mit Hilfe derselben ist nach der muhammedanischen Zeitrechnung weit einfacher als nach der seleucidischen oder julianischen, weil die Konjunktionen auf den letzten oder vorletzten Tag des Monats, die Oppositionen stets in dessen Mitte fallen.\par
Das Prinzip, auf dem die Einrichtung der Tafeln und besonders der 3. Kolonne, \emph{Dies et horae} oder nur \emph{Horae} überschrieben, beruht, ist das, die Zeit zu bestimmen, welche von einem bestimmten Zeitpunkt, bezw. von einer bestimmten Stellung der Gestirne (\emph{Radix}) an nötig ist bis zu der gesuchten Konjunktion, d. h. bis die beiden Gestirne die gleiche Länge haben; so wird in Tafel 69 z. B., in der Kolonne \emph{Dies et} \emph{horae} überschrieben, die Zahl 29\textsuperscript{d} 0\textsuperscript{h} 14\textsuperscript{m} 46\textsuperscript{s}, die der Zahl 31 in der Kolonne \emph{Anni} \Pg{82}\emph{collecti} überschrieben entspricht, bedeuten, dass es nach Verfluss von 30 ganzen arabischen Jahren\PrNote{1}{82}{Das 31 bedeutet den 0. \emph{Muḥarram} des Jahres 31 d. H.} noch 29\textsuperscript{d} 0\textsuperscript{h} 14\textsuperscript{m} 46\textsuperscript{s} bedarf bis zur nächsten Konjunktion von Sonne und Mond; ebenso entsprechend in den andern Tafeln für die einzelnen Jahre und Monate, z. B. nach Ablauf des 1. Jahres nach dem 30. braucht es bis zur nächsten Konjunktion nach Tafel 71 noch 8\textsuperscript{h} 48\textsuperscript{m} 7\textsuperscript{s}. — Die 4. Kolonne gibt die mittlere Länge von Sonne und Mond jeweilen für den betreffenden Zeitpunkt an, die 5. Kolonne enthält die Anomalie des Mondes, und die 6. das Argument der Breite des Mondes für jenen Zeitpunkt. Die vorderste Kolonne enthält die \emph{Signa} (oder \emph{Notae}) der betreffenden Jahre, bezw. Monate; diese wie die letzte (6.) Kolonne brauchen wir zur Bestimmung der Konjunktionen und Oppositionen nicht.\par
Wir geben im folgenden ein \emph{Beispiel} einer Konjunktionsberechnung nach den Regeln des Textes, obgleich es hier vielleicht mehr als an irgend einer andern Stelle notwendig gewesen wäre, von diesem schlecht übersetzten, oder uns wenigstens in sehr schlechtem Latein überlieferten Kapitel eine verständliche deutsche Übersetzung zu geben. Wir wählen dafür den Zeitpunkt der Sonnenfinsternis, die \Name{Batt.} im 30. Kapitel\PrNote{2}{82}{Ed. \Name{Nallino}, I, 56—57.} anführt, und deren Elemente \Name{Schiaparelli} nach den Tafeln \Name{Batt.}’s nachgerechnet hat\PrNote{3}{82}{Ibid. I, 228—229.}.\par
Zu welcher Zeit hat am Schlusse des Monats \emph{Muḥarram} d. J. 288 d. H. (= 22./23. Jan. 901) die \emph{Konjunktion} von Sonne und Mond (der \emph{Neumond}) stattgefunden?\par
Nach den Tafeln 69—72 findet man:\par
\TTab{}{llrrrr}{ &  &  & Longit. media & Anomalia & Argumentum\\
 &  & Dies et horae & solis et lunae & lunae & latitud. lunae\\
Am Ende des 270. J. &  & 29\textsuperscript{d} 2\textsuperscript{h} 4\textsuperscript{m} 51\textsuperscript{s} & 123° 49′ 42″ & 252° 31′ 18″ & 30° 19′ 50″\\
für 17 Jahre &  & 0 5 43 50 & 177 30 35 & 226 38 40 & 136 48 10\\
für Muḥarram &  & 0 0 0 0 & 0 0 0 & 0 0 0 & 0 0 0\\
für den 0. Muḥ. 288: &  & 29\textsuperscript{d} 7\textsuperscript{h} 48\textsuperscript{m} 41\textsuperscript{s} & 301° 20′ 17″ & 119° 9′ 58″\PrMark{4} & 167° 8′ 0″\\}\PrText{4}{82}{Eigentlich 479° 9′ 58″, davon werden aber 360° = eine ganze Umdrehung abgezogen.}
Sonne und Mond haben also die gleiche mittlere Länge und zwar 301° 20′ 17″ am 29. Muḥ. des J. 288 d. H. 7\textsuperscript{h} 49\textsuperscript{m} Abends\PrNote{5}{82}{Die Tage der Tafeln beginnen am Mittag bei Kulmination der Sonne. Die Sekunden habe ich zu 1 Min. aufgerundet.}. Man muss nun die wahren Örter von Sonne und Mond bestimmen für diese Zeit nach Kap. 8 u. 9 (Tafeln 21—26):\par
\TTab{}{lrlr}{ & Mittlere Länge d. Sonne: &  & Mittlere Länge d. Mondes:\\
 & 301° 20′ 17″ &  & 301° 20′ 17″\\
Gleichung d. Sonne &  & Gleichung d. Mondes & \\
n. Tafel 25\PrMark{6} & 1° 30′ 39″ & n. Tafel 24\PrMark{7} & 4° 15′ 45″\\
 & 302° 50′ 56″ &  & 297° 4′ 32″\\}\PrText{6}{82}{Diese Gleichung entspricht dem Argument 223° 25′ 17″, das man erhält, wenn man von der mittlern Länge der Sonne die Länge des Apogeums (77° 55′) abzieht.}\PrText{7}{82}{Diese Gleichung entspricht dem Argument 119° 9′ 58″ (119° 10′), nämlich der Anomalie des Mondes.}
\Pg{83}Der Mond ist also um 302° 50′ 56″ — 297° 4′ 32″ = 5° 46′ 24″ hinter der Sonne zurück, d. h. die Sonne \emph{praecessit,} wie es im Texte heisst, die wahre Konjunktion findet also erst nach der oben gefundenen Zeit statt, und zwar, wenn die Sonne als stillstehend betrachtet würde, um so viele Stunden, als die wahre stündliche Bewegung des Mondes in der Längendifferenz 5° 46′ 24″ enthalten ist; da aber die Länge der Sonne sich auch ändert, kommt eine Korrektur zur letztern Differenz hinzu, und zwar der 12. Teil derselben = 28′ 52″, die Längendifferenz ist nun also 6° 15′ 16″; nun ist: 6° 15′ 16″ ∶ 34′ 20″\PrNote{1}{83}{Dies ist nach Tafel 64 die wahre stündliche Bewegung des Mondes für das Argument (Anomalie) 119° 10′.} = 10\textsuperscript{h} 55\textsuperscript{m} 48\textsuperscript{s} die \emph{wahre Konjunktion} hat also stattgefunden am 29. Muḥ. 288 d. H., 18\textsuperscript{h} 44\textsuperscript{m} 29\textsuperscript{s} nach Kulmination der Sonne, d. i. am 23. Januar 901, 6\textsuperscript{h} 44\textsuperscript{m} Morgens\PrNote{2}{83}{Die Tafeln \Name{Schrams} (\emph{Kalendariograph. u. chronolog. Tafeln}, Leipzig, 1908) ergeben den 23. Jan. 6\textsuperscript{h} 43\textsuperscript{m} Morgens für \emph{Greenwich}, also für \emph{Cordova}, das c. 5° westlicher liegt, 6\textsuperscript{h} 23\textsuperscript{m}, der Fehler wäre also c. 21\textsuperscript{m}; \Name{Schram} bemerkt aber, dass seine Tafeln die Syzygien mit einer Genauigkeit von etwa einer halben Stunde ergeben, also könnte sich der Fehler bis auf Null reduzieren. Für \emph{Antiochia} findet \Name{Schiaparelli} die Zeit der wahren Konjunktion = 9\textsuperscript{h} 20\textsuperscript{m} Morgens; da \emph{Antiochia} c. 41° östlich von \emph{Cordova} liegt, so würde die Zeit für Antiochia nach unsern Tafeln 9\textsuperscript{h} 29\textsuperscript{m} ausmachen, also nur 9\textsuperscript{m} Unterschied gegenüber den Tafeln \Name{Batt.}’s.}.\par
Um nun die Örter von Sonne und Mond bei der wahren Konjunktion zu erhalten, muss man nach den gegebenen Vorschriften 6° 15′ 16″ zum wahren Ort des Mondes addieren, zu dem der Sonne aber nur den 12. Teil der Längendifferenz (oder den 13. Teil von 6° 15′ 16″), also 28′ 52″, so muss man natürlich dieselben Grössen erhalten:\par
\TTab{}{lrlr}{Ort der Sonne: & 302° 50′ 56″ & Ort des Mondes: & 297° 4′ 32″\\
 & + 28′ 52″ &  & + 6° 15′ 16″\\
 & 303° 19′ 48″ &  & 303° 19′ 48″\\}
Dies ist also die \emph{wahre Länge} von Sonne und Mond zur Zeit ihrer wahren Konjunktion am 29. Muḥ. 288, Morgens 6\textsuperscript{h} 44\textsuperscript{m}.\par
Der Grund, warum zu der Länge der Sonne \CaseFrac{1}{12} und zu der Länge des Mondes \CaseFrac{13}{12} der Längendifferenz addiert werden müssen (im Falle, wo der Mond der Sonne voraus ist, müssen sie subtrahiert werden), ist jedenfalls der, dass sich die mittlern stündlichen Bewegungen von Sonne und Mond nahezu wie 1 ∶ 13 verhalten\PrNote{3}{83}{Mittlere stündliche Bewegung d. Mondes 32′ 56″, der Sonne 2′ 28″, die Division ergibt 13,3.}. Es sei \emph{K} der Ort der wahren Konjunktion, \emph{S} der Ort der Sonne, \emph{M} derjenige des Mondes, nach der Korrektur durch ihre Gleichungen, so kommen auf \emph{MK} 13 Teile, auf \emph{SK} ein Teil, also auf \emph{MS} 12 Teile, man teilt also die Längendifferenz \emph{MS} durch 12, so hat man einen Teil, addiert diesen zur Länge der Sonne, und sein dreizehnfaches zur Länge des Mondes, so hat man die gleiche wahre Länge beider Gestirne zur Zeit der Konjunktion, und \emph{MK} geteilt durch die wahre stündliche Bewegung des Mondes gibt die Zahl der Stunden an, die noch die beiden Gestirne von den Stel\Pg{84}lungen \emph{M} und \emph{S} an bis zur Konjunktion \emph{K} zu laufen haben. Da das Verhältnis der stündlichen Bewegungen der beiden Gestirne nicht konstant ist, so gibt dies Verfahren nicht ganz genaue Resultate, und \Name{Batt.} bemerkt daher auch, sein weitläufigeres Verfahren sei das richtigere.\par
\SuFig{83}
Es werden nun noch zwei andere Vorschriften gemacht, die für die Bestimmung der Konjunktion ohne Belang sind, aber für die später kommende Berechnung einer allfällig eintretenden Finsternis gebraucht werden. \emph{Erstens} wird (p. 24) bemerkt, die Gleichung des Mondes sei auch vom Argument der Breite zu subtrahieren (bezw. dazu zu addieren), dies gibt in unserm Falle 167° 8′ — 4° 15′ 45″ = 162° 52′ 15″, ferner sei zu dieser Grösse die korrigierte Längendifferenz (6° 15′ 16″) zu addieren, dies gibt: 169° 7′ 31″ als korrigiertes Argument der Breite. \emph{Zweitens} wird (p. 24—25) beigefügt, dass man auch die Anomalie des Mondes noch für die gefundene Zeitkorrektur von 10\textsuperscript{h} 55\textsuperscript{m} 48\textsuperscript{s} zu korrigieren habe; dies geschieht dadurch, dass man diese Grösse mit 32′ 40″, d. h. der mittlern stündlichen Bewegung der Anomalie des Mondes multipliziert, man erhält dadurch, wenn man statt 10\textsuperscript{h} 55\textsuperscript{m} 48\textsuperscript{s} den Dezimalbruch 10,93 nimmt, 5° 57′ 3″, dies zur Anomalie (119° 10′) addiert\PrNote{1}{84}{Diese Korrektur ist zu subtrahieren, wenn der Mond der Sonne voraus ist.} gibt 125° 7′ = die korrigierte Anomalie (im Texte: \emph{argumentum ratum}).\par
Am Schlusse wird noch angegeben, wie man die Zeit der Konjunktion zu korrigieren habe, wenn der Beobachtungsort westlich oder östlich von Cordova liege.\PrNote{2}{84}{Der Text ist hier fehlerhaft, es muss \emph{oriente} mit \emph{occidente} vertauscht werden.} Dann wird noch für den Fall, dass man Aequatorialstunden in ungleiche Stunden, oder umgekehrt verwandeln wolle, darauf hingewiesen, dass man hiefür die Tafeln der Zeitgleichung (67—68) benutzen müsse.\par
Wir geben auch noch ein \emph{Beispiel} einer \emph{Oppositionsberechnung.}\par
Zu welcher Zeit hat um die Mitte des Monats \emph{Rabīʿ II} (zählt 29 Tage) d. J. 146 d. H. die \emph{Opposition} von Sonne und Mond (der \emph{Vollmond}) stattgefunden?\PrNote{3}{84}{Der 1. Rabīʿ II d. J. 146 entspricht dem 17. Juni 763.}\par
Nach den Tafeln 70—72 findet man:\par
\TTab{}{llrrrr}{ &  &  & Longit. media & Anomalia & Argumentum\\
 &  & Dies et horae & solis et lunae & lunae & latitud. lunae\\
Am Ende des 120. Jahr &  & 14\textsuperscript{d} 6\textsuperscript{h} 34\textsuperscript{m} 9\textsuperscript{s} & 279° 28′ 28″ & 29° 12′ 6″ & 67° 12′ 57″\\
für 25 Jahre &  & 4 11 21 & 91 37 55 & 185 3 54 & 201 10 50\\
für 4 Monate &  & \underline{1} 14 12 9\PrMark{4} & 87 18 58 & 77 27 4 & 92 0 42\\
für den 0. Rabīʿ II, 146: &  & 14\textsuperscript{d} 0\textsuperscript{h} 57\textsuperscript{m} 39\textsuperscript{s} & 458° 25′ 21″ & 291° 43′ 4″ & 360° 24′ 29″\\
 &  &  & = 98° 25′ 21″ &  & = 0° 24′ 29″\\}\PrText{4}{84}{\underline{1} bedeutet, dass dieser Tag negativ zu nehmen, also von der Summe der übrigen Tage und Stunden zu subtrahieren ist.}
Man bestimmt nun die wahren Längen von Sonne und Mond nach den Tafeln 21—26:\par
\TTab{\Pg{85}}{lrlrl}{ & Mittlere Länge der Sonne: &  & Mittlere Länge des Mondes:\PrMark{1} & \\
 & 98° 25′ 21″ &  & 98° 25′ 21″ & \\
Gleichung der Sonne &  & Gleichung des Mondes &  & \\
n. Tafel 21: & 0° 45′ 44″ & n. Tafel 23: & 4° 36′ 36″ & \\
 & 97° 39′ 37″ &  & 103° 1′ 57″ & \\}\PrText{1}{85}{Für die weitern Rechnungen behält man diese mit der mittlern Länge der Sonne übereinstimmende Länge des Mondes bei, obgleich sie bei der Opposition in Wirklichkeit um 180° grösser (bezw. kleiner) ist.}
Der Mond ist also um 5° 22′ 20″ der Sonne voraus, die Opposition hat also schon stattgefunden. Man dividiert die Differenz der Längen durch 12, dies gibt 26′ 52″, addiert dieses zu 5° 22′ 20″, gibt 5° 49′ 12″; diese Grösse durch die stündliche wahre Bewegung des Mondes, die nach Tafel 63 = 31′ 50″ ist, geteilt, gibt 10,97\textsuperscript{h} = 10\textsuperscript{h} 58\textsuperscript{m}, diese Zeitdifferenz von der Zeit, zu der die mittlere Opposition stattgefunden hat, abgezogen, gibt als Zeit der wahren Opposition rund 13\textsuperscript{d}14\textsuperscript{h}, d. h. diese \emph{Opposition} hat stattgefunden am 13. Rabīʿ II, 146, 14\textsuperscript{h} nach 12 Uhr Mittags, d. h. nach unserer (bürgerlichen) Zeitrechnung (Beginn des Tages um Mitternacht) am 30. Juni 763, 2 Uhr Morgens\PrNote{2}{85}{Die Tafeln \Name{Schrams} ergeben: am 30. Juni 763, 1\textsuperscript{h} 41\textsuperscript{m} Morgens für Greenwich, also für Cordova 1\textsuperscript{h} 21\textsuperscript{m}, der Unterschied würde also hier c. 40\textsuperscript{m} ausmachen, nach der oben angeführten Bemerkung \Name{Schrams} könnte sich derselbe auf 10\textsuperscript{m} reduzieren.}.\par
Um die wahren Längen von Sonne und Mond bei der Opposition zu erhalten, muss man von dem oben gefundenen Wert der Länge der Sonne den 12. Teil der Differenz der Längen, also 26′ 52″ subtrahieren, von der Länge des Mondes aber das 13 fache, d. h. 5° 49′ 12″, so erhält man:\par
\TTab{}{lrlr}{Länge der Sonne: & 97° 39′ 37″ & Länge des Mondes: & 103° 1′ 57″\\
 & — 26′ 52″ &  & — 5° 49′ 12″\\
 & 97° 12′ 45″ &  & 97° 12′ 45″\\}
Diese Zahl gibt die wahre Länge der Sonne zur Zeit der Opposition an, die des Mondes ist also um 180° grösser, d. h. = 277° 12′ 45″.\par
Nach den Vorschriften des Textes müssen nun noch das Argument der Breite des Mondes und seine Anomalie korrigiert werden.\par
\TTab{}{l@{\quad}r}{Argument der Breite & = 360° 24′ 29″\\
 & — 5° 49′ 12″\\
 & \Sum{354° 35′ 17″}\\
Dazu addiert die Gleichung des Mondes: & 4° 36′ 36″\\
korrig. Argument der Breite: & \Sum{359° 11′ 53″}\\}
\TTab{}{l@{\quad}r}{Anomalie des Mondes & = 291° 43′ 4″\\
Korrektur entsprechend der Zeitkorrektur von 10\textsuperscript{h} 58\textsuperscript{m}\PrMark{3} & 5° 58′ 21″\\
korrigierte Anomalie\PrMark{4}: & \Sum{285° 44′ 43″}\\}\PrText{3}{85}{Wie oben muss man nach der Regel (p. 24) die Zeitkorrektur mit 32′ 40″ multiplizieren.}\PrText{4}{85}{Von \Name{Batt.} \emph{Anomalia aequata} genannt.}
\Pg{86}Aus diesen Beispielen ersieht man, dass \Name{Kh.} (bezw. \Name{Al-Madjrīṭī}) in der Bestimmung der Syzygien im grossen und ganzen dem \Name{Ptol.} gefolgt ist, wie es auch \Name{Batt.} getan hat. Die Bestimmungen des \emph{Sūrya-Siddhānta} sind in dieser Hinsicht unvollständig und dunkel\PrNote{1}{86}{Transl. \Name{Burgess}, p. 275.}.\par
\ShHead{k33}{{Kap. 33. Wie die Verfinsterung des Mondes bestimmt wird.\PrNote{2}{86}{Der Titel des Textes spricht von Sonne und Mond, es werden aber in diesem Kapitel tatsächlich nur die Mondfinsternisse behandelt, die Sonnenfinsternisse folgen im Kap. 35, daher habe ich den Titel in diesem Sinne abgeändert.}}}{Kap. 33. Wie die Verfinsterung des Mondes bestimmt wird.}{Kap. 33}
\LCen{(Text p. 26—28, Tafeln 73—76.)}
Da Kap. 32 an dieser Stelle als eingeschoben erscheint\PrNote{3}{86}{Es befindet sich nur in Ms. C an dieser Stelle, in N erst auf fol. 56\textsuperscript{r}, d. h. an richtiger Stelle, in O fehlt es ganz.}, indem es gar nicht zu dem Gegenstande passt, der in Kap. 31 u. 33 behandelt wird, nämlich die Berechnung der Syzygien und Finsternisse, so schliessen wir hier unmittelbar Kap. 33 an.\par
Die Regeln \Name{Batt.}’s zur Bestimmung der Zeit und Grösse der Finsternisse sind viel komplizierter als bei \Name{Kh.}, er beschäftigt sich damit in den Kap. 43 und 44\PrNote{4}{86}{Ed. \Name{Nallino}, I, 96—113, u. 275—282.}; dafür sind die Tafeln \Name{Kh.}’s etwas weiter ausgeführt, \Name{Batt.} hat verschiedenes der Rechnung überlassen, was bei \Name{Kh.} aus den Tafeln abgelesen werden kann.\par
Zur Berechnung einer \emph{Mondfinsternis} werden zuerst bestimmt und notiert: die Zeit der Opposition, die wahren Örter von Sonne und Mond, und das korrigierte Argument der Breite. Für unser oben (p. 84—85) gegebenes Beispiel einer \emph{Opposition} sind diese Grössen folgende:\par
\TTab{}{lll}{ & Wahrer Ort der Sonne & Korrig. Argument\\
Zeit der Opposition: & (bezw. des Mondes): & der Breite:\\
13. Rabīʿ II, 146, 14\textsuperscript{h} & 97° 12′ 45″ (277° 12′ 45″) & 359° 11′ 53″\\}
Wir müssen nun zuerst untersuchen, ob der Mond in Erdnähe oder Erdferne sei, denn davon hängt die Grösse des Erdschattens, und damit auch die Dauer und Grösse der Finsternis ab. Nach einer Bemerkung am Schlusse, die nur in den Mss. C u. N\PrNote{5}{86}{In N ist der Wortlaut von C durch eine spätere Hand korrigiert worden, s. p. 28, Note 1; ich folge in meiner Darstellung dem Ms. C, dessen Fassung ich als die richtige betrachte.} steht, ist der Mond in \emph{spatio longinquo} (Erdferne), wenn seine Länge 89°—91° beträgt, in \emph{spatio propinquo} (Erdnähe), wenn sie 269°—271° beträgt. In unserm Falle beträgt sie c. 277° 13′, das wird schon nicht mehr als Erdnähe aufgefasst, wenigstens in Bezug auf unsere Berechnung; in diesem Falle müssen wir also nach der Vorschrift mit dem Argument der Breite (359° 12′)\PrNote{6}{86}{Die Tafeln \Name{Batt.}’s (II, 90) haben in der 1. Kolonne die Breite selbst.} sowohl in die Tafeln \emph{pro} \emph{spatio propinquo} als auch in die \emph{pro spatio longinquo} eintreten. Wir finden nun in Tafel 76 zu diesem Argument der Breite (mit Hilfe der Interpolation) folgende Daten:\par
\TTab{\Pg{87}}{llll}{ & Digiti der Verfinsterung: & Min. u. Sec. des Casus: & Min. u. Sec. der halben Mora.\\
 & 20\textsuperscript{dig.} 14′ & 34′ 45″ & 27′ 8″\\}
\noindent in Tafel 74 folgende:\par
\TTab{}{llrr}{ & 19\textsuperscript{dig.} 16′ & 29′ 39″ & 21′ 2″\\
Differenzen: & 0\textsuperscript{dig.} 58′ & 5′ 6″ & 6′ 6″\\}
Dieses sind die Unterschiede der drei Daten in Erdnähe und Erdferne. Was bedeuten nun diese Daten? Aus unserm Texte erfahren wir darüber nichts; \Name{Batt.} belehrt uns aber hierüber im 43. Kap.\PrNote{1}{87}{Ed. \Name{Nallino}, I, 97, Z. 25—98, Z. 5.} Er wie auch \Name{Kh.} verstehen unter \emph{Digiti} der Verfinsterung sowohl bei \emph{partialer} als auch \emph{totaler} Mondfinsternis die Distanz vom Rande des Erdschattens bis zu dem zu ihm konvexen Rande der Mondscheibe, in solchen Teilen, von denen 12 auf den Monddurchmesser kommen.\par
Ist \emph{S} der Mittelpunkt des Erdschattens, der in der Ekliptik liegen muss, \emph{M} der Mittelpunkt des Mondes (in Fig. 1 bei partialer, in Fig. 2 bei totaler Finsternis), so ist in Fig. 1 \emph{AM} in Digiti (Zollen) ausgedrückt die Grösse der Verfinsterung, in Fig. 2 \emph{AB}. Berechnet wird dieselbe in folgender Weise (nach der einfachen Vorschrift \Name{Batt.}’s): Man addiert die beiden Radien des Schattens und des Mondes (in beiden Fig. sei dies \emph{SC}), subtrahiert von dieser Summe die Breite des Mondes (\emph{SM}), so hat man die Grösse der Verfinsterung in Minuten (in Fig. 1 \emph{AM,} in Fig. 2 \emph{CM} = \emph{AB}). Diese multipliziert man mit 12, und teilt das Produkt durch den Monddurchmesser in Minuten, so hat man die Verfinsterung in \emph{Digiti.}\par
\SuFig{87}
Was die Ausdrücke \emph{Casus} und \emph{Mora} anbetrifft, so ist der erstere die Übersetzung des arab. \emph{suḳūṭ,} das wir hier mit „Einfallen“ übersetzen müssen; mit diesem Worte geben die arab. Astronomen das ptolemäische \emph{\Gr{ἔμπτωσις}} = das „Hineinfallen“ wieder; \emph{Casus} bedeutet also die Phase von Beginn der Finsternis bis zum Beginn der Totalität. Der zweite (Mora) ist die Übersetzung des arab. \emph{mukth} (od. \emph{makth}) = „Verweilen“, dies ist die Übersetzung des ptolemäischen \emph{\Gr{μονή}}; \emph{Mora} bedeutet also die Phase der totalen Verfinsterung. — Im Text dieses Kapitels kommt noch \emph{respiratio} vor als Übersetzung des arab. \emph{indjilā’} = „Erscheinen“, das wiederum dem ptolemäischen \Pg{88}\emph{\Gr{ἀναπλήρωσις}} = das „Wiedervollmachen“ (des Mondes) entspricht; besser wäre \emph{emersio} statt \emph{respiratio.}\par
Für die Berechnung der Minuten des \emph{Casus} und der \emph{Mora} geben wir ebenfalls die Regeln \Name{Batt.}’s (I, 98, Z. 5—14) und zeigen ihre Richtigkeit an der Hand folgender zwei Figuren. \Name{Batt.} sagt zuerst: Vom Quadrat der Summe der beiden Radien (\emph{MS}\textsuperscript{2} in Fig. 3) subtrahiere das Quadrat der Breite des Mondes (\emph{SN}\textsuperscript{2}), so gibt die Wurzel aus der Differenz (also \emph{MN}), durch die stündliche Bewegung des Mondes geteilt, die Zeit vom Beginn der Finsternis bis zur Mitte der totalen Verfinsterung (also \emph{Casus} und \emph{halbe Mora} zusammen). — Zweitens sagt er: Wenn totale Verfinsterung stattfindet (und man will die Zeit dieser allein kennen), so subtrahiere man den Monddurchmesser (\emph{MT} in Fig. 4) von der Summe der beiden Radien (\emph{ST})\PrNote{1}{88}{Dafür hätte er auch einfacher sagen können: den Mondradius (\emph{MP}) vom Schattenradius (\emph{SP}).}, vom Quadrate dieser Differenz (\emph{SM}\textsuperscript{2}) subtrahiere man das Quadrat der Breite des Mondes (\emph{SN}\textsuperscript{2}), so gibt die Wurzel aus der Differenz (also \emph{MN}), durch die stündliche Bewegung des Mondes geteilt, die halbe Zeit der totalen Verfinsterung (also die \emph{halbe Mora}). Subtrahiert man diese von der nach der ersten Regel erhaltenen Zeit, so erhält man die Zeit des \emph{Casus.}\par
\SuFig{88}
Kehren wir nun zu den oben erhaltenen Differenzen zwischen den Daten der Erdnähe und Erdferne zurück. Diese erfahren nun eine Korrektur, die von der Änderung des Monddurchmessers in seiner Bewegung vom Apogeum zum Perigeum herrührt, und die mit Hilfe der zweitletzten Kolonne von Tafel 74 (bezw. 73) bestimmt wird, überschrieben \emph{Tabula proportionis.} Man tritt mit der \emph{Anomalia aequata} (korrig. Anomalie), die in unserm Falle rund 285° 45′ ist (s. oben p. 85), in diese Kolonne ein, der zugehörige Wert, \emph{dakaicae superationum} genannt, ist 20′ 43″, mit dieser Zahl, die also = 20\CaseFrac{43}{60} ∶ 60, d. h. in einem Dezimalbruch = 0,345 ist, multipliziert man die obigen drei Differenzen, und erhält die Werte:\par
\TTab{}{lrr}{0\textsuperscript{dig.} 20′ & 1′ 46″ & 2′ 6″\\}
\noindent diese addiert man zu den entsprechenden Werten der zweiten Reihe (für die Erdferne) und erhält so die korrigierten Werte:\par
\TTab{}{lll}{Digiti der Verfinsterung: & Min. u. Sec. des Casus: & Min. u. Sec. der halben Mora:\\
19\textsuperscript{dig.} 36′ & 31′ 25″ & 23′ 8″\\}
\Pg{89}Nun widersprechen sich zwei Stellen in unserm Texte: p. 26 heisst es: \emph{In} \emph{supposita autem tabula tam casus quam morae tempora per dakaicas et elthenias} \emph{horarum determinata sunt}; das Wort \emph{horarum} hat aber nur O, C und N nicht. C und N fügen nun einen Zusatz zu diesem Kapitel hinzu, betitelt: \emph{Scientia examinationis lunarium defectuum} (s. p. 27). In diesem Zusatz findet sich die Vorschrift, diese gefundenen Minuten und Secunden für den Casus und die Mora um einen Zwölftel zu vermehren, und die Summe durch die stündliche Bewegung des Mondes zu teilen, so erhalte man die Zeit der partialen und der totalen Verfinsterung. C fasst also die gefundenen Min. und Sec. als Bogen-Min. und Sec. auf, O dagegen als Zeit-Min. und Sec. Wir müssen nach Vergleichung mit den Vorschriften \Name{Batt.}’s, die mit denen von C ziemlich identisch sind, die Darstellung des letztern Ms. als die richtige annehmen. Aber es besteht auch noch ein Unterschied zwischen den Vorschriften des Ms. C und denen \Name{Batt.}’s, der letztere verlangt die oben erwähnte Addition eines Zwölftels zu den Werten des Casus und der Mora nicht. Wir verfahren nun nach den Vorschriften des Ms. C und finden:\par
\TTab{}{llrlr}{Digiti der Verfinsterung: & Min. u. Sec. des Casus: &  & Min. u. Sec. der halben Mora: & \\
19\textsuperscript{dig.} 36′ &  & 31′ 25″ &  & 23′ 8″\\
 & \CaseFrac{1}{12} davon: & 2′ 37″ & \CaseFrac{1}{12} davon: & 1′ 55″\\
 &  & 34′ 2″\PrMark{1} &  & 25′ 3″\PrMark{1}\\}\PrText{1}{89}{Die entsprechenden Zahlen nach den Vorschriften u. Tafeln \Name{Batt.}’s sind: 31′ 41″ u. 25′ 0″.}
Teilen wir nun die Min. und Sec. des Casus und der Mora durch 32′ 9″, d. i. die stündliche Bewegung des Mondes bei einer Anomalie von 285° 45′, so erhalten wir für die Zeit des \emph{Casus} 1\textsuperscript{h} 3\textsuperscript{m} 30\textsuperscript{s}, für die Zeit der \emph{halben Mora} 46\textsuperscript{m} 45\textsuperscript{s}. Wir haben nun folgende Daten für diese Finsternis:\par
1) \emph{Totale,} aber nicht centrale Verfinsterung, da die Zahl der Digiti grösser ist als 12 — 2) Grösse der Verfinsterung 19\textsuperscript{dig.} 36′ — 3) Dauer der partialen Verfinsterung (\emph{Casus} + \emph{Emersio}) = 2 (1\textsuperscript{h} 3\textsuperscript{m} 30\textsuperscript{s}) = 2\textsuperscript{h} 7\textsuperscript{m} — 4) Dauer der totalen Verfinsterung (\emph{Mora}) = 2 (46\textsuperscript{m} 45\textsuperscript{s}) = 1\textsuperscript{h} 33\textsuperscript{m} 30\textsuperscript{s} — 5) Dauer der \emph{ganzen} Finsternis 3\textsuperscript{h} 40\textsuperscript{m} 30\textsuperscript{s}.\par
Die Opposition hat, wie wir oben (p. 85) gefunden haben, am 13. Rabīʿ II, 146,14\textsuperscript{h} nach 12 Uhr Mittags = 30. Juni 763, 2 Uhr Morgens stattgefunden, dies ist die Zeit der Mitte der Finsternis, also war der Beginn derselben, wenn wir die Sekunden vernachlässigen, am 30. Juni 763, 0\textsuperscript{h} 10\textsuperscript{m} Morgens, das Ende 3\textsuperscript{h} 50\textsuperscript{m} Morgens. — Nach \Name{Oppolzer}\PrNote{2}{89}{\emph{Kanon der Finsternisse} (Denkschriften der Wiener Akademie, mathem. Klasse, LII. Bd.), p. 355, Nr. 3050 der Mondfinsternisse.} ergeben sich folgende Daten (für Greenwich): Mitte der Finsternis 30. Juni 763, 1\textsuperscript{h} 42\textsuperscript{m} Morgens; Grösse = 22,3 Zoll; Dauer der partialen Verfinsterung 2\textsuperscript{h}; Dauer der Totalität 1\textsuperscript{h} 44\textsuperscript{m}; Dauer der ganzen Finsternis 3\textsuperscript{h} 44\textsuperscript{m}. Es ist dies gewiss ein schönes Ergebnis mit Hilfe dieser über 1000 Jahre alten Tafeln der Araber!\par
Wir haben hier noch einiges über die Bestimmung der Grösse des \emph{Erdschattens} bei Mondfinsternissen hinzuzufügen. \Name{Al-Bīrūnī} macht in der oben (p. 79) zitierten Stelle noch die weitere Bemerkung, dass die Methode der Berechnung der \Pg{90}Grösse des Erdschattens bei Mondfinsternissen ebenfalls dieselbe sei im \emph{Khaṇḍakhādyaka} wie bei \Name{Kh.} Von dieser Methode finden wir aber in unserm Werke gar nichts, wir haben nur in den Tafeln 61—66 je zwei Kolonnen (6. u. 7.), die überschrieben sind: \emph{Primum dimidium rotae draconis,} und \emph{Secundum dimidium rotae draconis,} mit denen wir uns sogleich nachher beschäftigen werden. Dass jene Regeln für die Bestimmung der Grösse des Erdschattens in diesem Werke fehlen, kann seinen Grund entweder darin haben, dass \Name{Al-Bīrūnī} eine andere Ausgabe der Tafel \Name{Kh.}’s vor sich gehabt hat als \Name{Maslama al-Madjrīṭī}, oder, was wahrscheinlicher ist, dass das vorliegende Werk stark gekürzt worden ist, ob durch \Name{Maslama}, oder den Übersetzer, oder erst durch spätere Abschreiber, bleibt unentschieden.\par
In Bezug auf die 6. und 7. Kolonne der Tafeln 61—66 habe ich nun folgendes gefunden: Die Zahlen der 6. Kolonne sind das 5-fache der entsprechenden Werte der stündlichen ungleichen Bewegung (\emph{buht}) der Sonne, die in Kolonne 2 verzeichnet sind, die Zahlen der 7. Kolonne sind das 1\textsuperscript{3}/\textsubscript{5}-fache der entsprechenden Werte der stündlichen ungleichen Bewegung des Mondes, die in Kolonne 3 gegeben sind, subtrahiert man die Werte der Kolonne 6 von den entsprechenden der Kolonne 7, so erhält man jeweilen die den Anomalien der Kolonne 1 entsprechenden Werte für den Radius des Erdschattens. Wenn also \Name{Kh.} diese Berechnungen nach dem \emph{Khaṇḍakhādyaka} ausgeführt hat, wie \Name{Al-Bīrūnī} berichtet, so muss die Regel des indischen Werkes ungefähr so gelautet haben: Man subtrahiere das 5-fache des stündlichen \emph{Buht} der Sonne vom 1\textsuperscript{3}/\textsubscript{5}-fachen des stündlichen \emph{Buht} des Mondes, so hat man den scheinbaren Radius des Erdschattens. \emph{Beispiel:} Bei einer Anomalie von 3\textsuperscript{sig.} = 90° (Tafel 63 unterste Zeile) ist der stündliche \emph{Buht} der Sonne (\emph{motus solis in hora}) = 2′ 28″, derjenige des Mondes = 32′ 56″; die erstere Zahl mit 5 multipliziert gibt 12′ 20″, und dies ist die entsprechende Zahl der 6. Kolonne, d. h. das \emph{Primum dimidium} \emph{rotae draconis}; die zweite Zahl mit 1\textsuperscript{3}/\textsubscript{5} multipliziert gibt 52′ 42″, die entsprechende Zahl der 7. Kolonne, d. h. das \emph{Secundum dimidium rotae draconis} ist = 52′ 47″\PrNote{1}{90}{Die Abweichung beträgt 5″, es ist dies die grösste, die wir bei unsern Proben gefunden haben.}; der scheinbare Halbmesser des Erdschattens ist also bei dieser Anomalie = 52′ 47″ — 12′ 20″ = 40′ 27″.\par
\Name{Ptol.}\PrNote{2}{90}{Ed. \Name{Heiberg}, I, 421—423, Übersetzung von \Name{Manitius}, I, p. 309—310.} und nach ihm \Name{Batt.}\PrNote{3}{90}{Ed. \Name{Nallino}, I, 59—60.} geben an, dass der Radius des Erdschattens das c. 2\textsuperscript{3}/\textsubscript{5}-fache von dem des scheinbaren Mondradius sei; bei \Name{Kh.} ist dieser Faktor nicht ganz konstant, nach verschiedenen Proben, die wir gemacht haben, schwanken seine Werte zwischen 2,5 und 2,6, weichen also von dem \Name{Ptol.}’schen Werte wenig ab. Dies führt uns auf die Vermutung, \Name{Brahmagupta} möchte in seinem \emph{Khaṇḍakhādyaka} in dieser Frage vielleicht mehr dem \Name{Ptol.} gefolgt sein als seinen indischen Vorläufern, wenigstens zeigen die Regeln des \emph{Sūrya-Siddhānta}\PrNote{4}{90}{Transl. \Name{Burgess}, p. 273.} und der \emph{Panchasiddhāntikā}\PrNote{5}{90}{Ed. \Name{Thibaut}, p. 63—65 der Übersetzung.} für die Bestimmung der Grösse des Erdschattens keine grosse Ver\Pg{91}wandtschaft mit der \Name{Kh.}’s. Im ersten Werke werden die wahren Durchmesser von Erde, Sonne und Mond und die mittlern und wahren Bewegungen der beiden letztern Himmelskörper zur Berechnung herbeigezogen, und das Resultat gibt den wahren Durchmesser des Erdschattens in \emph{Yojanas}\PrNote{1}{91}{Ein \emph{Yojana} = 8 arab. Meilen = c. 16000 Meter.} an, die allerdings dann leicht in Minuten verwandelt werden können. Im zweiten Werke heisst die Regel: „Man multipliziere die wahre Distanz des Mondes mit 36, und teile dieses Produkt durch die wahre Distanz der Sonne multipliziert mit 90 und geteilt durch 276, diesen Quotienten subtrahiere man von 36, so habe man den Durchmesser des Erdschattens (in \emph{Yojanas}).“\par
\ShHead{k34}{{Kap. 34. Über die Parallaxen des Mondes in Länge und Breite.}}{Kap. 34. \80\334ber die Parallaxen des Mondes in L\80\344nge und Breite.}{Kap. 34}
\LCen{(Text p. 28—29, Tafeln 77 u. 77\textsuperscript{a}.)}
Die Regeln \Name{Kh.}’s für die Bestimmung der \emph{Parallaxen} des Mondes in Länge und Breite sind, besonders die erstere, meiner Ansicht nach etwas verdorben, zum mindesten recht unklar. Zur Orientierung schicken wir voraus, dass, da die Parallaxenbestimmung in diesem Werke nur zur Berechnung der Sonnenfinsternisse gebraucht wird, bei der Bestimmung der Parallaxe in der Länge der Mond in der Ekliptik angenommen, seine Breite also gleich Null gesetzt wird. Ferner ist zu beachten, dass, wenn der Mond zur Zeit der Konjunktion im Meridian des Beobachtungsortes sich befindet, seine Parallaxe in der Länge gleich Null ist.\par
Was \Name{Batt.} anbetrifft, so ist seine Behandlung dieses Gegenstandes eine sehr eingehende und komplizierte\PrNote{2}{91}{Ed. \Name{Nallino}, I, 76—84, u. 251—265.}; auf das einzelne kann ich hier nicht eintreten, ich bemerke nur zusammenfassend, dass er in erster Linie die \emph{Zenitdistanz z} des Mondes braucht, die er nach der Formel findet:\par
\LCen{cos \emph{z} = sin \emph{h} = \FracT{sin \emph{EH} · sin \emph{MB}}{sin \emph{EB}} ,}
\noindent die sich aus den Dreiecken \emph{EHB} und \emph{MAB} nach der Regel der vier Grössen sofort ergibt. \emph{EH} ist die Ekliptikhöhe, aus der Deklination der Sonne und der geographischen Breite des Beobachtungsortes leicht zu finden; \emph{E} ist das sog. \emph{Medium Coelum,} \emph{EB} die Entfernung des \emph{Medium Coelum} vom \emph{Aszendenten B, MB} die Entfernung des Mondes vom Aszendenten. Dann berechnet \Name{Batt.} die sog. \emph{Winkel} der \emph{Breite} und \emph{Länge,} d. h. den Winkel, den die Ekliptik mit dem durch den Mond gehenden Höhenkreis bildet, und sein Komplement (also die Winkel \emph{EMZ} und \emph{ZMP,} wenn \emph{Z} der Zenit und \emph{P} der Pol der \Pg{92}Ekliptik ist). Nachdem er dann aus den Tafeln (II, 93—94) mit Hilfe der Zenitdistanz als Argument und verschiedener Korrekturen die Parallaxe des Mondes im Höhenkreis \emph{ZA} bestimmt hat, multipliziert er diese Parallaxe sowohl mit dem Sinus des Winkels der Länge als auch mit dem des Winkels der Breite, das erste Produkt gibt die \emph{Parallaxe} des Mondes in der \emph{Länge}, das zweite diejenige in der \emph{Breite.} Nach \Name{Batt.} verhalten sich also die Parallaxen des Mondes in Länge und Breite wie die Sinus der Winkel der Länge und Breite, oder anders ausgedrückt, er zerlegt die Parallaxe der Höhe in ihre Komponenten nach der Länge und Breite.\par
\SuFig{91}
Die Regeln des \emph{Sūrya-Siddhānta} über die Parallaxenbestimmung befinden sich im 5. Kapitel desselben\PrNote{1}{92}{\emph{Transl.} \Name{Burgess}, p. 285—295.}. Sie weichen im Prinzip nicht wesentlich von denjenigen \Name{Batt.}’s ab, es werden auch trigonometrische Beziehungen benutzt, die sog. \emph{Meridiandistanz} und \emph{Ekliptik-Zenitdistanz} berechnet, und aus diesen dann die Parallaxen in Länge und Breite bestimmt.\par
Die Regeln \Name{Kh.}’s sind viel einfacher; da er aber nur den Gebrauch der Tafeln erklärt und gar keine trigonometrische Ableitungen gibt, so ist es schwer zu entscheiden, auf welchem Wege er die Zahlen seiner Tafeln gefunden hat. Sein Prinzip ist kurz ausgedrückt folgendes: Die \emph{Parallaxe} in der \emph{Länge} ist eine Funktion der Abweichung des Mondes vom Meridian nach Osten oder Westen, d. h. nach unsrer heutigen Ausdrucksweise eine \emph{Funktion} des \emph{Stundenwinkels,} die \emph{Parallaxe} in der \emph{Breite} ist eine Funktion seiner \emph{Zenitdistanz.} Die Zahlen in der ersten Kolonne (Tafel 77) bedeuten also zweierlei: Handelt es sich um die Bestimmung der \emph{Parallaxe} in der \emph{Länge,} so bezeichnen sie den Abstand des Mondes vom Meridian des Beobachtungsortes auf dem Aequator (oder einem Parallelkreis) gemessen, also den \emph{Stundenwinkel} des Mondes; handelt es sich um die Bestimmung der \emph{Parallaxe} in der \emph{Breite,} so bedeuten sie die Zenitdistanz des Mondes, und zwar seine sog. \emph{Ekliptik-Zenitdistanz,} d. h. wenn er im \emph{Medium Coelum} ist. — In dieser Hinsicht scheint sich also \Name{Kh.} mehr den Indern als \Name{Batt.} zu nähern.\par
Der Text von Kap. 34 verlangt zuerst die Bestimmung des \emph{Aszendenten} (\emph{Horoscopus}) für die gegebene Zeit der Konjunktion, d. h. die Länge des Punktes der Ekliptik, der, um unser oben (p. 82—84) gegebenes \emph{Beispiel} für eine \emph{Konjunktion} von Sonne und Mond wieder aufzunehmen, am 29. Muḥarram des J. 288 d. H. um 18\textsuperscript{h} 44\textsuperscript{m} 29\textsuperscript{s} aufgeht. Der Text sagt gar nichts darüber, wie dieser Aszendent bestimmt werde; er könnte auch mit den Tafeln, die dieses Werk enthält, unserer Ansicht nach nicht gefunden werden, es fehlen nämlich die Tafeln der schiefen Aufsteigungen, von denen wir wenigstens diejenigen für die Breite von Cordova kennen sollten; immerhin könnte er auf dem Wege der Rechnung mit Hilfe der Aszensional-Differenz bestimmt werden. Wir haben daher den \emph{Aszendenten} nach den Vorschriften \Name{Batt.}’s\PrNote{2}{92}{Ed. \Name{Nallino}, I, 73.} bestimmt und ihn = 297° 3′ gefunden. Auch die Regel für die Auffindung des \emph{Medium Coelum} scheint bei \Name{Kh.} fehlerhaft zu sein, zum mindesten ist es unklar, von was man die 90° zu subtrahieren habe, ob vom \emph{Aszendenten} selbst, oder von seiner \Pg{93}\emph{Rectascension} oder von seiner \emph{Ascensio obliqua}; wir haben daher dasselbe ebenfalls nach \Name{Batt.} bestimmt, und = 228° 40′ gefunden. Nun sagen die Regeln \Name{Kh.}’s, man müsse sowohl mit der \emph{wahren Länge} des Mondes (= 303° 20′), als auch mit der des \emph{Medium Coelum} (= 228° 40′) in die Tafeln 59—59\textsuperscript{b}, mit denen man die Längen in Rectascensionen und umgekehrt verwandelt, eintreten; tut man dies, so findet man für die Rectascension des Mondes 305° 43′, für die des Medium Coelum 226° 10′, die Differenz beider = 79° 33′ ist der \emph{Stundenwinkel} des Mondes zu der gegebenen Zeit.\PrNote{1}{93}{Auf trigonometrischem Wege finden wir diesen Stundenwinkel = 79° 36′.} Zu besserem Verständnis gebe ich hier beistehende Figur, in welcher, damit sie mit unserem Beispiel besser stimme, der auf der hintern Halbkugel liegende Schnittpunkt von Aequator und Ekliptik als Frühlingspunkt, der auf der vordern liegende also als Herbstpunkt \emph{W} angenommen werden musste; dann ist also (wenn \emph{HT} = Horizont, \emph{AQ} = Aequator, \emph{EK} = Ekliptik, \emph{L} = Aszendent, \emph{M} = Mond) 180° + \emph{WM} die Länge des Mondes, 180° + \emph{WR} seine Rectascension, 180° + \emph{WL} die Länge des Aszendenten, 180° + \emph{WN} seine Rectascension, 180° — \emph{EW} die Länge des Medium Coelum, 180° — \emph{AW} seine Rectascension, mithin ist 180° + \emph{WR} — (180° — \emph{AW}) = \emph{WR} + \emph{AW} = \emph{AR} = ∠ \emph{APR} = \emph{s} = Stundenwinkel des Mondes. — Mit dem Stundenwinkel des Mondes (79° 33′) tritt man nun in die Tafel der Parallaxen (Tafel 77) ein und findet daselbst für die \emph{Längenparallaxe} c. 1\textsuperscript{h} 33\textsuperscript{1}/\textsubscript{2}\textsuperscript{m}; diese Grösse multipliziert man mit der ungleichen stündlichen Bewegung des Mondes, die für die Anomalie 125° 7′ = 34′ 34″ ist, man erhält so c. 54′. — \Name{Kh.} gibt also in seinen Tafeln die Parallaxe der Länge in Zeit an, \Name{Batt.} dagegen in Kreisteilen; in unserm Falle ist also der scheinbare Ort des Mondes, wie er sich unsern Augen zeigt, von dem wahren, wie er sich aus der Berechnung und den Tafeln ergeben hat, um 54′ entfernt, und zwar muss man nach den Vorschriften des Textes diese Parallaxe zum wahren Ort des Mondes (303° 19′ 48″) addieren\PrNote{2}{93}{Denn der Mond befindet sich zwischen Ascendens und Medium Coelum, oder ist, wie sich \Name{Batt.} (I, 81 u. 83) deutlicher ausdrückt, vom Ascendens weniger als 90° entfernt.}, um den scheinbaren Ort des Mondes zu erhalten, dieser ist also 304° 13′ 48″.\par
\SuFig{93}
Die Regel für die Auffindung der \emph{Parallaxe} in der \emph{Breite} ist nun ein wenig einfacher, da die Fragen des \emph{Aszendenten} und des \emph{Medium Coelum} für uns erledigt sind. Es wird nun verlangt, die \emph{Obliquatio} des \emph{Medium Coelum,} d. h. die Deklination des Mondes (= der der Sonne) zu jener Zeit zu bestimmen, diese ist nach Tafel 22 = — 19° 44′ 38″, die Breite von Cordova nehmen wir rund 37° 50′ an, dies gibt für die Ekliptik-Zenitdistanz \emph{EZ} = 57° 34′ 38″, unser Text nennt dies das \emph{interstitium medii} \Pg{94}\emph{coeli huius horoscopi et imminentis capitibus nostris.} Nun ist die \emph{Breite} des Mondes zu bestimmen, das korrigierte Argument derselben ist nach p. 84 = 169° 7\textsuperscript{1}/\textsubscript{2}′, dazu gehört nach Tafel 26 die Breite 50′ 53″, sie ist nördlich, ist also von der vorhin gefundenen Ekliptik-Zenitdistanz zu subtrahieren, dies gibt 56° 43′ 45″; mit diesem Argument tritt man in Tafel 77 ein, und findet daselbst die \emph{Parallaxe} der \emph{Breite} = 40′ 43″, und zwar ist sie \emph{südlich} zu nehmen, weil das \emph{Medium Coelum} auch südlich vom Zenit von Cordova gelegen ist.\par
Nach den Tafeln \Name{Theons} (bei \Name{Batt.} II, 98) findet man mit einer Korrektur (s. \Name{Batt.} I, 83) die Parallaxe der Länge c. 35′, die der Breite c. 47′; ungefähr dieselben Resultate ergeben sich nach den Regeln, die \Name{Batt.} I, 79—81 aufstellt. Wir sehen also, dass die Parallaxe der Länge bei \Name{Kh.} wesentlich grösser ist als bei \Name{Batt.}, auch die in der Breite weicht um 6′ ab; \Name{Batt.} bemerkt aber selbst, dass diese \Name{Theon}’schen Tafeln keine ganz befriedigende Resultate ergeben können.\par
\ShHead{k35}{{Kap. 35. Über die Verfinsterung der Sonne.}}{Kap. 35. \80\334ber die Verfinsterung der Sonne.}{Kap. 35}
\LCen{(Text p. 29, Tafel 78.)}
Dieses Kapitel ist sehr kurz und jedenfalls unvollständig. Aus Tafel 78 ersehen wir, dass \Name{Kh.} die Grenzen des Argumentes der Breite, innerhalb welcher eine Finsternis überhaupt stattfinden kann, folgendermassen annimmt: von 172° 49′ bis 187° 30′, von 0° bis 7° 11′ und 352° 30′ bis 360°; \Name{Batt.} hat (II, 88) folgende Zahlen: 159° 44′ bis 191° 16′, 0° bis 20° 16′ und 348° 44′ bis 360°.\par
Es wird in diesem Kapitel nichts darüber gesagt, wie man die Tafeln \emph{pro spatio} \emph{longinquo} und \emph{pro spatio propinquo} zu benutzen habe, wir nehmen an, dass dies auf ähnliche Weise geschehen müsse wie bei den Tafeln der Mondfinsternisse und wie bei \Name{Batt.}\PrNote{1}{94}{Ed. \Name{Nallino}, I, 111, und II, 91.}, doch fehlen in Tafel 78 die \emph{Tabulae proportionis,} die sich in den Mondtafeln finden; wahrscheinlich aber sind dieselben Proportionaltafeln zu benutzen wie dort (Tafeln 73—76).\par
Da sich nun das Argument der Breite bei unserer Konjunktion (s. p. 82—84), nämlich 169° 7\textsuperscript{1}/\textsubscript{2}′, nicht in Tafel 78 vorfindet, so müssen wir schliessen, es finde bei dieser Konjunktion keine Sonnenfinsternis für Cordova statt. Nach den Tafeln \Name{Batt.}’s kann aber eine solche stattfinden für andere Orte, und wir wollen nun die weitere Rechnung nach diesen Tafeln durchführen, wir nehmen aber die bis jetzt nach den Tafeln \Name{Kh.}’s gefundenen Werte:\par
\TTab{}{llrl}{ & Breite des Mondes & 50′ 53″, & \\
 & Parallaxe der Breite & 40′ 43″. & \\}
Da die \emph{Breite nördlich} ist, die \emph{Parallaxe} aber \emph{südlich} zu nehmen ist, müssen wir die Parallaxe von der Breite subtrahieren, dies gibt 10′ 10″, dies ist die scheinbare Breite des Mondes bei der für uns sichtbaren Konjunktion\PrNote{2}{94}{Nach \Name{Batt.} findet man: scheinbare Breite = 58′ 25″ — 47′ = 11′ 25″; nach den \Name{Theon}’schen Tafeln lässt sich aber die Parallaxe nicht genau bestimmen, es wäre also möglich, dass doch die beiden Werte für die scheinbare Breite nahezu übereinstimmen könnten.}. Für diese \emph{schein\Pg{95}bare Breite} finden wir nun nach den Tafeln \Name{Batt.}’s (II, 91) folgende Daten:\par
\TTab{}{llll}{in maxima longinquitate lunae: &  & in minima longinquitate lunae: & \\
Digiti diametri solaris: & Quantitas incidentiae: & Digiti diametri solaris: & Quantitas incidentiae:\\
7\textsuperscript{dig.} 42′ & 29′ 15″ & 8\textsuperscript{dig.} 48′ & 32′ 26″\\}
Die Differenzen der entsprechenden Werte sind:\par
\LCen{1\textsuperscript{dig.} 6′ und 3′ 11″.}
Von diesen muss man nach den Vorschriften (I, 111) Proportionalteile nehmen, und zwar müssen dieselben im Verhältnis 46\textsuperscript{1}/\textsubscript{3} ∶ 60 verkleinert werden (die Zahl 46\textsuperscript{1}/\textsubscript{3}, genauer 46′ 17″, wird in der \emph{Tabula correctionis} (II, 89) gefunden, als entsprechend der Anomalie 125° 7′ des Mondes). Führt man diese Korrekturen aus, so werden jene Differenzen verwandelt in 51′, bezw. 2′ 27″, diese Werte zu den Daten für die \emph{maxima longinquitas lunae} (= \emph{pro spatio longinquo}) addiert, gibt\par
\LCen{8\textsuperscript{dig.} 33′ und 31′ 42″.}
Die Minuten der \emph{quantitas incidentiae} (in unsern Tafeln \emph{casus}) werden durch die ungleiche stündliche Bewegung des Mondes bei der Anomalie von 125° 7′, also durch 34′ 34″ dividiert, dies gibt c. 55\textsuperscript{m}; wir haben nun folgende Resultate:\par
1) Für die Zeit der wahren Konjunktion haben wir oben (p. 83) gefunden: 18\textsuperscript{h} 44\textsuperscript{m} 29\textsuperscript{s}, nach den Vorschriften unsers Textes und auch \Name{Batt.}’s (I, 105 und 110) müssen wir hievon die Längen-Parallaxe in Zeit, also 1\textsuperscript{h} 33\textsuperscript{1}/\textsubscript{2}\textsuperscript{m}, subtrahieren, dies gibt für die Zeit der \emph{scheinbaren Konjunktion}, d. h. der \emph{Mitte} der Finsternis rund 17\textsuperscript{h} 11\textsuperscript{m}, d. h. dieselbe fand statt am 23. Jan. 901, um 5\textsuperscript{h} 11\textsuperscript{m} Morgens (für Cordova).\par
2) Der \emph{Beginn} der Finsternis fand statt um 5\textsuperscript{h} 11\textsuperscript{m} — 55\textsuperscript{m} = 4\textsuperscript{h} 16\textsuperscript{m}, das \emph{Ende} um 5\textsuperscript{h} 11\textsuperscript{m} + 55\textsuperscript{m} = 6\textsuperscript{h} 6\textsuperscript{m}.\par
3) Das \emph{Maximum} der Verfinsterung betrug 8\textsuperscript{dig.} 33′, also etwas mehr als \textsuperscript{2}/\textsubscript{3} des Sonnendurchmessers.\par
Ich bemerke ausdrücklich, dass diese Daten auf Genauigkeit keinen Anspruch machen dürfen, da sie teilweise nach den Tafeln \Name{Kh.}’s, teilweise nach denen \Name{Batt.}’s berechnet sind. Es wird aber gleichwohl von Interesse sein, die Resultate mit denjenigen zu vergleichen, die man für diese Finsternis aus dem Kanon \Name{Oppolzers} erhält: Für Cordova war die grösste Phase (Mitte) der Finsternis um 5\textsuperscript{h} 14\textsuperscript{m} Morgens, und das Ende um 6\textsuperscript{h} 0\textsuperscript{m}. Da aber die Sonne in Cordova am 23. Jan. 901 erst um 7\textsuperscript{h} aufging, war die Finsternis daselbst nicht sichtbar\PrNote{1}{95}{Ich verdanke die Berechnung für \emph{Cordova} nach dem Kanon \Name{Oppolzers} der Güte des Herrn \Name{Broger}, Assistenten an der Züricher Sternwarte, wofür ich ihm an dieser Stelle den besten Dank ausspreche.}. Also wiederum ein recht schönes Resultat!\par
Vergleichen wir diese Daten noch mit den Angaben \Name{Batt.}’s über diese Finsternis; er sagt\PrNote{2}{95}{Ed. \Name{Nallino}, I, 56—57.}, die Mitte der Finsternis habe in \emph{Antiochia} 3\textsuperscript{h} 40\textsuperscript{m} vor dem Beginn des 23. Jan. 901 (Anfang nach den arab. Astronomen Mittags 12 Uhr) stattgefunden, also nach \Pg{96}unserer bürgerlichen Zeitrechnung am 23. Jan. 8\textsuperscript{h} 20\textsuperscript{m} Morgens. Nun liegt \emph{Antiochia} c. 41° östlich von \emph{Cordova,} dies macht in Zeit 2\textsuperscript{h} 44\textsuperscript{m}, dies zu 5\textsuperscript{h} 11\textsuperscript{m} addiert gibt 7\textsuperscript{h} 55\textsuperscript{m} als die Zeit der Mitte der Finsternis für \emph{Antiochia}; der Unterschied gegenüber der Angabe \Name{Batt.}’s ist also c. 25\textsuperscript{m}. Die Grösse der Verfinsterung, sagt \Name{Batt.}, habe wenig mehr als die Hälfte, oder in \emph{Raḳḳa} etwas weniger als zwei Drittel betragen. Auch diese Angaben weichen wenig von denen unserer Berechnung ab.\par
Wie wir oben bemerkt haben, sind die beiden Kapitel 34 und 35 sehr unklar und höchst wahrscheinlich unvollständig und teilweise unrichtig in der Übersetzung wiedergegeben. Wir werden kaum fehlgehen, wenn wir annehmen, dass \Name{Athelhard} diese etwas schwierigen astronomischen Partien nicht recht verstanden habe, und spätere Abschreiber natürlich noch viel weniger, daraus ergaben sich teils falsche Auffassungen, teils Auslassungen, von denen ich zwei hier erwähnen und zu korrigieren versuchen will. In Kap. 34 (p. 28) heisst es: \emph{erit hoc productum horis coniunctionis addendum}; statt \emph{horis coniunctionis} muss es wohl heissen \emph{loco coniunctionis,} oder besser \emph{loco vero lunae}; denn es handelt sich hier nicht speziell um eine Konjunktion, sondern allgemein um den durch die \emph{Parallaxe} veränderten Ort des Mondes. Und weiter heisst es ebenda: \emph{Quodque inde surget, horam eclipsis supra locum pro quo inquiris ex diversitate aspectus mutatam ponit}; statt \emph{horam eclipsis} muss es heissen: \emph{locum lunae apparentem in ecliptica}\PrNote{1}{96}{Vergl. \Name{Batt.}, ed. \Name{Nallino}, I, 83—84.}. In Kap. 35 ist der Passus vom Anfang an bis \emph{Si enim fuerit locus coniunctionis} ganz ungenügend für die Bestimmung einer Sonnenfinsternis; man wird es mir aber nicht verargen, wenn ich auf einen Versuch den richtigen Text herzustellen verzichte.\par
\ShHead{k32}{{Kap. 32 u. 36. Über die Verteilung der zwölf astrologischen Häuser.}}{Kap. 32 u. 36. \80\334ber die Verteilung der zw\80\366lf astrologischen H\80\344user.}{Kap. 32}
\LCen{(Text p. 25 u. 29—30, Tafeln 79—90.)}
Diese beiden Kapitel und das nächstfolgende letzte beschäftigen sich mit rein \emph{astrologischen} Fragen. Kapitel 32 steht nur in den Mss. C u. N und zwar im erstern an unrichtiger Stelle\PrNote{2}{96}{S. oben p. 86, Note 3.}, es sollte dem Kap. 36 unmittelbar vorangehen, denn es enthält die Vorschriften für die Auffindung der Anfänge der zwölf Häuser auf der Ekliptik, Kap. 36 dagegen die Anleitung zur Benutzung der zugehörigen Tafeln.\par
Das arabische \emph{taswiya} = Verteilung, Einteilung, Anordnung ist vom Übersetzer teils durch \emph{aequatio,} teils durch das richtigere \emph{dispositio} wiedergegeben worden. Es handelt sich um die Verteilung der zwölf astrologischen Häuser auf die Himmelskugel. Es existierten verschiedene Arten dieser Verteilung, wofür ich auf \Name{Batt.}\PrNote{3}{96}{Ed. \Name{Nallino}, I, 246—249.} verweise; alle haben das gemeinsame, dass sich sechs grösste Kreise auf der Himmelskugel in einem Durchmesser schneiden, wodurch dieselbe in zwölf sphärische Zweiecke geteilt wird. Die Einteilung \Name{Batt.}’s, die wahrscheinlich auch die \Name{Ptolemäische} im \emph{Quadripartitum} ist, und der auch \Name{Kh.} folgt, ist folgende: Die sechs grössten Kreise gehen \Pg{97}durch die Pole des Aequators, sind also Meridiane oder Deklinationskreise; der erste, durch den \emph{Aszendenten} gehende, markiert den Anfang des I. Hauses; um nun den Punkt auf der Ekliptik zu erhalten, durch den der zweite Kreis (vom Aszendenten aus gegen Osten nach der Ordnung der Tierkreiszeichen gezählt) geht, mit dem also das II. Haus beginnt, muss man den Nachtbogen des Aszendenten durch 6 teilen\PrNote{1}{97}{Dies gibt nach \Name{Kh.} die \emph{tempora duarum horarum nocturnarum}; unter \emph{tempora} sind hier Aequatorialgrade verstanden.}, das Resultat zur Rectascension des Aszendenten addieren, und zu dieser neuen Rectascension in den Tafeln 59—59\textsuperscript{b} die Länge suchen, so hat man den Grad des Anfangs des II. Hauses, und um 180° vermehrt den Grad des Anfangs des VIII. Hauses, der der Nadir (\emph{Naẓīr}) zu dem des II. ist. Will man den Anfang des III. (bezw. IX.) Hauses haben, so addiert man zu der vorhin gefundenen Rectascension wiederum den 6. Teil des Nachtbogens, so ist die Summe die Rectascension des Anfangs des III. (bezw. IX.) Hauses; das gleiche gilt auch noch für die Berechnung des Anfangs des IV. (bezw. X.) Hauses. Um den Anfang des V. (bezw. XI.) Hauses zu erhalten, muss man zur Rectascension des IV. Hauses den 6. Teil des Tagebogens des Aszendenten (= \CaseFrac{360° — Nachtbogen}{6} = 60° — \CaseFrac{Nachtbogen}{6}) addieren, und zu dieser Rectascension wieder die Länge suchen, diese ist der Anfang des V. (bezw. XI.) Hauses. In gleicher Weise verfährt man nun auch für die Auffindung der Anfänge des VI. u. VII. Hauses; wenn die Berechnung richtig durchgeführt ist, so muss der Anfang des VII. Hauses der Nadir des Anfangs des I. Hauses, d. h. des Aszendenten sein.\par
Man sieht also hieraus, dass diese zwölf Häuser von ungleicher Grösse waren, immerhin sind das I., II., III., VII., VIII., IX. unter sich kongruent, ebenso das IV., V., VI., X., XI., XII. unter sich. Das Eigentümliche ist, dass sowohl auf den Tagebogen, wie auch auf den Nachtbogen kleinere und grössere Häuser fallen. Jede geographische Breite hat ihre besondere Häusergrösse, und diese wechselt wieder mit der Jahreszeit; nur am Aequator sind alle Häuser zu jeder Jahreszeit gleich gross\PrNote{2}{97}{Zur Zeit der Tag- und Nachtgleiche ist dies auch in den andern Breiten der Fall.}.\par
Im Kap. 32 wird dann noch angegeben wie man die Grösse (in Graden) einer \emph{Zeitstunde,} also sowohl einer \emph{Tages-} als einer \emph{Nachtstunde} bestimmen könne; man braucht dazu die Tafeln der schiefen Aufsteigungen für die betreffende Breite, diese Tafeln fehlen aber, wie früher schon bemerkt wurde, in diesem Werke. Wir haben die Grösse der Zeitstunde für Cordova, um eine Probe für die Anfänge der zwölf Häuser zu machen, angenähert nach den Tafeln \Name{Batt.}’s (II, 67) bestimmt, und für den Morgen des 23. Jan. 901, d. h. für den Aszendenten 297° 3′ (= 27° 3′ des Steinbocks) = 12° 4′ gefunden\PrNote{3}{97}{Diesem Werte liegt für Cordova die geogr. Breite 38° 30′ zu Grunde; wir haben nämlich nachträglich in den Tafeln der \emph{proiectio radiorum} gefunden, dass \Name{Al-Madjrīṭī} sie so gross angenommen hat.}; man kann allerdings dieselbe auch trigonometrisch berechnen, indem man den Stundenwinkel der Sonne bei ihrem Aufgang an dem betreffenden Tage in Cordova sucht. Die Länge der Doppel-Tagesstunde ist also 24° 8′, die Länge der Doppel-Nachtstunde ist also = 35° 52′.\par
\Pg{98}Nach den Vorschriften unseres Textes (Kap. 32) hat man zur Rectascension des Aszendenten, die nach Tafel 59 = 29° 10′ ist, die Länge der Doppel-Nachtstunde zu addieren, dies gibt 65° 2′; zu dieser Rectascension findet man in derselben Tafel die Länge 3° 1′ der Fische, dies ist der Anfang des II. Hauses vom Aszendenten aus. Addiert man zu der Rectascension 65° 2′ wieder den Betrag der Doppel-Nachtstunde, so erhält man 100° 54′, dazu gehört in derselben Tafel 59 die Länge 11° 54′ des Widders, dies ist der Anfang des III. Hauses. Zu 100° 54′ wieder 35° 52′ addiert, gibt 136° 46′, dazu gehört in Tafel 59\textsuperscript{a} die Länge 19° 19′ des Stiers, dies ist der Anfang des IV. Hauses. — Nun addiert man zu 136° 46′ die Länge der Doppel-Tagesstunde (= 24° 8′), dies gibt 160° 54′, dazu gehört in derselben Tafel 59\textsuperscript{a} die Länge 12° 25′ der Zwillinge, dies ist der Anfang des V. Hauses; zu 160° 54′ wieder 24° 8′ addiert, gibt 185° 2′, dazu gehört in derselben Tafel die Länge 4° 36′ des Krebses, dies ist der Anfang des VI. Hauses; zu 185° 2′ wieder 24° 8′ addiert, gibt 209° 10′, dazu gehört in derselben Tafel die Länge 27° 3′ des Krebses, dies ist der Anfang des VII. Hauses und dies ist der Nadir zum Aszendenten, = 27° 3′ des Steinbocks.\par
Wir haben also für die Anfänge der zwölf Häuser folgende Werte:\par
\TTab{}{llllll}{I. u. VII. & II. u. VIII. & III. u. IX. & IV. u. X. & V. u. XI. & VI. u. XII.\\
27° 3′ & 3° 1′ & 11° 54′ & 19° 19′ & 12° 25′ & 4° 36′\\
des Steinbocks & der Fische & des Widders & des Stiers & der Zwillinge & des Krebses\\
bezw. & bezw. & bezw. & bezw. & bezw. & bezw.\\
des Krebses & der Jungfrau & der Wage & des Skorpions & des Schützen & des Steinbocks\\}
Wir finden nun in unserer Tafel 88 für den Aszendenten 27° 3′ des Steinbocks folgende Werte für die Anfänge der zwölf Häuser (mit Weglassung der Tierkreiszeichen):\par
\TTab{}{llllll}{I. u. VII. & II. u. VIII. & III. u. IX. & IV. u. X. & V. u. XI. & VI. u. XII.\\
27° 3′ & 3° 8′ & 12° 2′ & 19° 31′ & 12° 33′ & 4° 36′\\}
Die Unterschiede bewegen sich zwischen 0′ und 12′, sie mögen in erster Linie von einer abweichenden Länge der Zeitstunde herrühren, es können aber auch Schreibfehler in den Zahlen die Ursache sein.\par
Für die Stellung eines Horoskops bei einer Geburt etc. waren diese Tafeln von grosser Wichtigkeit, und ersetzten umständliche Berechnungen und nicht immer mögliche Beobachtungen: kannte man nach den Tafeln 4—56 die mittlern und wahren Örter von Sonne, Mond und der fünf Planeten, so konnte man nach den Tafeln 79—90 sofort bestimmen, in welchem der zwölf Häuser sich jeder dieser Himmelskörper zu der betreffenden Zeit befand.\par
\ShHead{k37}{{Kap. 37. Über die Örter der Strahlenwerfung.}}{Kap. 37. \80\334ber die \80\326rter der Strahlenwerfung.}{Kap. 37}
\LCen{(Text p. 30—31, Tafeln 91—114.)}
Von ebenso grosser oder noch grösserer Wichtigkeit wie die Kenntnis der Verteilung der zwölf Häuser war in der Astrologie die Bestimmung der \emph{Proiectiones} \emph{radiorum,} d. h. derjenigen Punkte der Ekliptik, die von einem bestimmten Punkt am Himmel, z. B. von einem Planeten, um 60°, 90° oder 120° abstehen, oder also mit ihm im \emph{Sextil-}, \emph{Quadrat-} oder \emph{Trigonalschein} stehen. Zu diesen drei \emph{Aspekten} kommen \Pg{99}dann noch die \emph{Konjunktion} und \emph{Opposition} (\emph{Gegenschein}) hinzu. Es ist charakteristisch, dass \Name{Kh.} gerade diesem Kapitel den grössten Raum seines Tafelwerkes gewidmet hat: Text und Tafeln umfassen zusammen 26 Seiten; dies illustriert besser als irgend welche andere Betrachtungen oder Untersuchungen die ja schon bekannte Tatsache, dass die ganze wissenschaftliche Arbeit des Altertums\PrNote{1}{99}{Wenigstens von \Name{Ptol.} an.} und Mittelalters auf dem Gebiete der Astronomie nicht Selbstzweck war, sondern nur die Hilfsmittel liefern musste für die Bedürfnisse der Astrologie. Übrigens ist ja bekannt, dass noch \emph{Regiomontanus} ein eigenes Werk über einen verwandten astrologischen Gegenstand verfasst hat\PrNote{2}{99}{\emph{Tabulae directionum profectionumque}, Augsburg 1490, Tübingen 1550.}, in welchem er ebenfalls (Problema 31) über die Frage der Bestimmung des \emph{Ortes} der \emph{Strahlenwerfung} (\emph{radiatio}) handelt.\par
Auch für die Bestimmung dieser Örter gab es verschiedene Wege, für deren Details ich wieder auf \Name{Batt.}\PrNote{3}{99}{Ed. \Name{Nallino}, I, 307—313.} verweisen muss. Die einfachsten waren diejenigen, die die Breite der Planeten vernachlässigten, sie also in der Ekliptik liegend annahmen; dann war es natürlich das nächstliegende, vom Planeten aus 60° (bezw. 90° od. 120°) in der Ekliptik vor oder rückwärts zu gehen, so hatte man die beiden Punkte (den linken und rechten) des Sextilscheins (bezw. Quadrat- oder Trigonalscheins): dieser primitive Weg wurde z. B. von \Name{Al-Ḳabīṣī} (\Name{Alcabitius}) und \Name{Abraham} b. \Name{ʿEzrā} eingeschlagen\PrNote{4}{99}{Ibid. I, 309.}. Andere, wie z. B. der griechische Astrolog \Name{Dorotheus}, sollen nach \Name{Ibn Hibintā} den Ort der Strahlenwerfung nicht auf der Ekliptik, sondern auf dem Aequator gemessen haben, d. h. sie betrachteten als Radius des Sextilscheins den Bogen des Aequators, der gleich der Differenz: Rectascension des Planeten minus Rectascension von [Länge des Planeten ± 60°] oder umgekehrt war; sie kamen auf diese Weise zum gleichen Punkt der Ekliptik wie die vorhin genannten. — \Name{Ptol.} schlug im \emph{Quadripartitum} einen etwas komplizierteren Weg ein\PrNote{5}{99}{Ibid. I, 311.}, vernachlässigte aber ebenfalls die Breite der Planeten. — Der erste, der diese berücksichtigt hat, scheint \Name{Batt.} gewesen zu sein, der die Formel aufgestellt hat:\par
\LCen{crd. \emph{x} = \ensuremath{\sqrt{\text{\emph{R} · \FracT{crd.\textsuperscript{2} 60° — crd.\textsuperscript{2} \emph{b}}{cos \emph{b}}}}} ,}
\noindent wo \emph{b} die Breite des Planeten und \emph{x} der Bogen der Ekliptik ist, der der Hypotenuse 60° (Radius des Sextilscheins) entspricht; diese Formel tritt schon implicite in der Aufgabe auf, die Entfernung zweier Sterne aus ihren Breiten und Längen zu bestimmen, und kann, wie \Name{Nallino} gezeigt hat\PrNote{6}{99}{Ibid. I, 307—308.}, leicht in die Formel\par
\LCen{cos \emph{x} = \FracT{cos 60°}{cos \emph{b}}}
\noindent übergeführt werden, die aus dem rechtwinkligen sphärischen Dreiecke \emph{ABC} nach der Formel cos \emph{c} = cos \emph{a} · cos \emph{b}, die \Name{Batt.} noch nicht gekannt hat, sich sofort ergibt.\par
\SuFig{99}
\Pg{100}Welchen Weg hat nun \Name{Kh.} eingeschlagen? Nach dem, was \Name{Nallino}\PrNote{1}{100}{Ibid. I, 312.} aus \Name{Ibn Hibintā} zitiert, müsste man schliessen, \Name{Kh.} sei ungefähr so verfahren, wie oben von \Name{Dorotheus} berichtet wurde, nur habe er die Rectascension des Aequatorbogens wieder in Ekliptikgrade verwandelt, und dann diesen Ekliptikbogen als Radius des Sextilscheins genommen. Die uns hier vorliegenden Tafeln weichen aber von den Tafeln \Name{Kh.}’s, wie sie \Name{Ibn Hibintā} uns überliefert hat, und von denen \Name{Nallino} mir gütigst eine Probe übersandt hat, sowohl in der Anordnung als im Inhalt wesentlich ab; erstens gehen sie nur von 10° zu 10° der Zeichen, die unsrigen aber von 5° zu 5°; zweitens geben sie jeweilen nicht die ganze Ascensio obliqua vom Frühlingspunkt an gerechnet, sondern nur die Ascensio obliqua jedes Zeichens für sich\PrNote{2}{100}{d. h. z. B. die Rectascension des Widders, also von 30°, ist 27° 54′, diejenige von Widder und Stier zusammen, also von 60°, ist 57° 48′, daher ist diejenige des Stiers allein gleich der Differenz dieser Zahlen, d. i. = 29° 54′.}; auch die Zahlen für den Sextil-, Quadrat- und Trigonalschein sind andere. Unsere Tafeln nehmen die \emph{Ascensiones obliquae} für die Breite von \emph{Cordova,} die \Name{Maslama} zu 38° 30′ angibt, zur Grundlage; die Tafeln \Name{Kh.}’s für die \emph{proiectiones radiorum} sind also ebenfalls für Cordova umgearbeitet worden. Aber nun erwächst für uns ein schwieriges Problem; die Ascensiones obliquae stimmen jeweilen nur mit den Zahlen der ersten drei Kolonnen, nachher weichen sie ziemlich stark ab; geben wir hiefür ein Beispiel:\par
Tafel 91, erste Zeile, hat folgende Zahlen:\par
\TTab{}{lllllll}{Gradus & Aries & Taurus & Gemini & Cancer & Leo & Virgo\\
aequales & (Libra) & (Scorpius) & (Sagittar.) & (Capricorn.) & (Aquar.) & (Pisces)\\
5° & 2° 58′ & 21° 50′ & 45° 20′ & 76° 0′ & 106° 32′ & 131° 9′\\}
Die Ascensiones obliquae der ersten 5 Grade jedes Zeichens sind aber für die Breite 38° 30′:\par
\TTab{}{lrrrrrr}{ & 3° 0′ & 21° 55′ & 45° 5′ & 75° 18′ & 111° 24′ & 149° 2′\\}
Diese Abweichungen in den letzten drei bis vier Kolonnen zeigen sich überall, woher rühren sie? Es ist mir bis jetzt nicht gelungen, dies zu erklären, die Art und Weise, wie die Tafeln berechnet worden sind, ist mir also noch dunkel, doch habe ich aus den, wenn auch sehr kurzen und oft durch die verdorbene lateinische Übersetzung entstellten Regeln des Textes herausgefunden, wie man sie zur Bestimmung des Ortes der Strahlenwerfung benutzen muss. Ich gebe hiefür drei \emph{Beispiele}:\par
1. Zur Berechnung des Ortes braucht man in erster Linie das \emph{Horoskop}\PrNote{3}{100}{\emph{Horoscopus} = \emph{Ascendens.}}, d. h. den Grad der Ekliptik, der zur bestimmten Zeit (der Berechnung) aufgeht, er sei 55° (= 25° des Stiers), in zweiter Linie die \emph{Länge} des Planeten, sie sei 65° (5° der Zwillinge). Man sucht nun in den Tafeln zuerst das Feld (\emph{area}) auf, das dem Horoskop 25° des Stiers entspricht, es ist das Feld auf Tafel 94, das mit \emph{Viginti quinque} \emph{gradus tauri} überschrieben ist, dann tritt man mit der Länge des Planeten, 5° der Zwillinge, in dieses Feld ein, d. h. man sucht 5° in der ersten Kolonne, und geht horizontal weiter bis zur Kolonne, die oben mit \SmallStack{Gemini}{Sagittar.} überschrieben ist, hier findet \Pg{101}man die Zahl 26° 45′, zu dieser muss man die Zahl, die am Kopf dieses Feldes bei \emph{Exagonum} (Sextilschein) steht, also 53° 30′ addieren\PrNote{1}{101}{Dies natürlich dann, wenn man den Sextilschein sucht; sucht man den Quadrat- oder Trigonalschein, so muss man die Zahl addieren, die am Kopf des Feldes bei \emph{Tetragonum,} bezw. \emph{Trigonum} steht.}, dies gibt 80° 15′; diese Zahl sucht man in demselben Feld unter den Zahlen der sechs Zeilen und sechs Kolonnen, und findet die nächst höhere 80° 23′ in der 5. Zeile, 4. Kolonne, dazu gehört (sie wird als eine \emph{ascensio obliqua} aufgefasst) die Länge 25° des Krebses, die Interpolation ergibt für die Differenz 80° 23′ — 80° 15′ = 8′ die Zahl 7′, also ist der Ort (= Länge) des \emph{linken Sextilscheins} = 24° 53′ des Krebses\PrNote{2}{101}{Dies ist also c. 10° weniger als sich ergeben würde, wenn man einfach vom Ort des Planeten auf der Ekliptik 60° vorwärts zählen würde, man käme so zu 5° des Löwen.}. Will man den Ort des rechten Sextilscheins haben, so muss man den Ort des linken Trigonalscheins suchen, und zu ihm 180° addieren.\par
2. \emph{Horoskop} = 317° (= 17° des Wassermanns), \emph{Länge} des Planeten = 138° (= 18° des Löwen). Im Felde von Tafel 111, überschrieben \emph{Quindecim gradus Aquarii,} findet man zu 18° des Löwen mit Zuhilfenahme der Interpolation die Zahl 14° 16′, dazu die Zahl, die am Kopfe des Feldes bei \emph{Exagonum} steht, 49° 28′ addiert, gibt 63° 44′, zu dieser Zahl findet man in demselben Feld mit Hilfe der Interpolation die Länge 3° 40′ des Skorpions. Da nun aber das Horoskop nicht 15°, sondern 17° des Wassermanns, so muss man noch den Sextilschein für 20° des Wassermanns bestimmen, diesen findet man nach dem gleichen Verfahren im nächsten Felde (Tafel 112) = 3° 55′ des Skorpions; die Differenz der beiden Werte ist also für 5° des Horoskops = 15′, für 2° (von 15° auf 17°) also = 6′, dies zu 3° 40′ addiert, gibt für den gesuchten Ort des \emph{linken Sextilscheins} 3° 46′ des Skorpions.\par
3. \emph{Horoskop} = 335° (= 5° der Fische), \emph{Länge} des Planeten = 115° (= 25° des Krebses). Im Felde von Tafel 113, überschrieben \emph{Quinque gradus Piscium} findet man zu 25° des Krebses die Zahl 117° 13′, dazu die Zahl, die bei \emph{Exagonum} steht, 48° 19′ addiert, gibt 165° 32′; diese Zahl findet man in diesem Felde nicht mehr, die höchste desselben ist 144° 58′, diese subtrahiert man von der erhaltenen, bleibt 20° 34′, dazu findet man in der 1.—2. Kolonne desselben Feldes mit Hilfe der Interpolation die Länge 3° 45′ der Wage als Ort des \emph{linken Sextilscheins.}\par
Hat man die \emph{linken} Sextil-, Quadrat- und Trigonalscheine auf diese Weise bestimmt, so findet man die \emph{rechten} nach den Regeln:\par
\TTab{}{lllll}{Der rechte & Trigonalschein & ist der Nadir des linken &  & Sextilscheins.\\
„ „ & Quadratschein & „ „ „ „ „ &  & Quadratscheins.\\
„ „ & Sextilschein & „ „ „ „ „ &  & Trigonalscheins.\\}
So ist also im 1. Beispiel der rechte Trigonalschein = 24° 53′ des Steinbocks. In den gegebenen drei Beispielen sind alle Fälle zur Darstellung gebracht, die bei diesen Bestimmungen eventuell eintreten können und die in den Regeln des Textes berücksichtigt sind.\par
Es gehört wohl die Methode \Name{Kh.}’s zu der von \emph{Regiomontan} (l. c.) genannten \Pg{102}Kategorie, von der er sagt: \emph{Alii autem exequuntur id negotium per ascensiones quidem} \emph{rectas stella meridianum tenente, per obliquas autem ascensiones regionis, si in oriente} \emph{extiterit, aut per descensiones si in occidente}; nur unterscheidet \Name{Kh.} den Fall, wo der Stern im Meridian ist, nicht besonders.\par
Man muss zugestehen, dass diese Tafeln \Name{Kh.}’s für die Astrologen zur Bestimmung der verschiedenen Aspekten sehr bequem waren, nur mögen sie in Bezug auf die Genauigkeit etwas zu wünschen übrig gelassen haben.\par
Damit ist der Kommentar zum Texte und zu den Tafeln, soweit diese in den Handschriften C, O und N übereinstimmen, beendigt. Das Ms. O enthält aber noch zwei Tafeln am Schlusse (fol. 158\textsuperscript{r} u. 158\textsuperscript{v}), die \Name{Björnbo} gar nicht in seine Abschrift aufgenommen hatte, wahrscheinlich übersah er den Satz: \emph{Explicit ezich,} etc., der am Schlusse von Tafel 116 steht, und hielt deshalb diese beiden Tafeln für von einem Abschreiber beigefügte Anhängsel, die nicht zum vorliegenden Werke gehörten. Es ist zuzugeben, dass dies wohl möglich wäre, ich halte es aber für wahrscheinlicher, dass, da diese Tafeln doch einigermassen im Zusammenhang mit den vorhergehenden astrologischen Tafeln stehen, sie den Schluss der Bearbeitung der Tafeln \Name{Kh.}’s durch \Name{Maslama} bildeten, zumal sich die zweite Tafel (als astrologische Rose) auch unter den \emph{Tabulae spuriae} \Name{Batt.}’s\PrNote{1}{102}{Ed. \Name{Nallino}, II, 299.} befindet, die alle von \Name{Maslama} herstammen. Ich gebe daher in den folgenden zwei (nicht numerierten) Schlusskapiteln eine kurze Beschreibung und Erklärung dieser beiden Tafeln.\par
\ChHead{s572}{{Über die Umwandlung der Geburtsjahre.}}{\80\334ber die Umwandlung der Geburtsjahre.}{Über die Umwandlung der …}
\LCen{(Tafel 115.)}
Die Tafel 115 lehrt den Ort am Himmel bestimmen, den die Sonne nach Verlauf einer Anzahl voller Jahre, z. B. am 35. Geburtstage eines Menschen, am Himmel einnimmt, oder mit andern Worten, wie viel Grade (oder wie viel Zeit) sie noch zu durchlaufen hat, bis sie wieder bei demselben Punkte (Fixstern) angekommen ist, bei dem sie bei der Geburt stand. Vom rein astronomischen Standpunkt aus aufgefasst, kann man diese Tafel auch betrachten als Tafel der Umwandlung der bürgerlichen (julianischen) Jahre in siderische Jahre. \Name{Batt.} hat (II, 188) eine ähnliche Tafel für Umwandlung der bürgerlichen Jahre in tropische, die \emph{anni collecti} schreiten aber von 20 zu 20 fort, statt wie bei unserer Tafel von 10 zu 10, und die Überschüsse über die vollen bürgerlichen Jahre sind nur in Kreisteilen angegeben, während sie in unsrer Tafel auch in Zeitmass angegeben sind.\par
\emph{Beispiel:} Es ist Jemand geboren am 4. Januar 962 zu einer gewissen Stunde, wie viel Zeit muss er noch warten von derselben Stunde des 4. Jan. 997 an, bis die Sonne an demselben Ort des Himmels, d. h. bei demselben Fixstern angekommen ist, bei dem sie im Zeitpunkt der Geburt stand?\par
Die Tafel 115 ergibt für 30 Jahre (in der Kolonne \emph{anni deceni}) 7\textsuperscript{d} 18\textsuperscript{h} 4\textsuperscript{m}, für 5 Jahre (in der Kolonne \emph{anni singulares}) 1\textsuperscript{d} 7\textsuperscript{h} 1\textsuperscript{m}, zusammen 9\textsuperscript{d} 1\textsuperscript{h} 5\textsuperscript{m}. Also erst nach \Pg{103}9\textsuperscript{d} 1\textsuperscript{h} 5\textsuperscript{m} von seinem 35. Geburtstage an steht die Sonne bei demselben Fixstern, wie bei seiner Geburt. Diese Zeit erfährt aber noch eine Korrektur durch die Bestimmung des \emph{wahren} Ortes der Sonne, denn der gefundene Ort ist nur der \emph{mittlere}; ich werde aber hierauf nicht näher eintreten, sondern verweise dafür auf \Name{Batt.} I, 148. Die zweite Hälfte der Tafel gibt die von der Sonne noch zu durchlaufende Bahn in Graden, Minuten und Sekunden an. — Diese \emph{Revolutiones} oder \emph{Conversiones annorum nativitatum,} und ebenso die \emph{Revolutiones annorum mundi} (oder \emph{civitatum}) spielten in der Astrologie des Altertums und Mittelalters eine grosse Rolle\PrNote{1}{103}{Vergl. \Name{Batt.}, ed. \Name{Nallino}, I, 304—305.}.\par
Es ist hier noch zu erwähnen, dass in dieser Tafel der Überschuss des siderischen Jahres über das bürgerliche zu 6\textsuperscript{h} 12\textsuperscript{m}, oder wenn wir die 93° 2′ 15″ der letzten Kolonne in Zeit verwandeln, genauer zu 6\textsuperscript{h} 12\textsuperscript{m} 9\textsuperscript{s} angenommen ist, während nach Kap. 20 u. 21 6\textsuperscript{h} 13\textsuperscript{m} 2\textsuperscript{s} zu erwarten gewesen wären. Der Wert von 6\textsuperscript{h} 12\textsuperscript{m} 9\textsuperscript{s} entspricht nach den Angaben verschiedener arabischer Astronomen der Länge des siderischen Jahres im arabischen \emph{Sindhind,} es scheint also auch \Name{Maslama al-Madjrīṭī} diesen Wert angenommen zu haben, und hierin also nicht \Name{Kh.} gefolgt zu sein. \PrNote{2}{103}{S. oben p. 42 u. 65.}\par
\ChHead{s578}{{Über die Domicilia, Exaltationes, Decani, etc. der Planeten.}}{\80\334ber die Domicilia, Exaltationes, Decani, etc. der Planeten.}{Über die Domicilia …}
\LCen{(Tafel 116.)}
Diese Tafel ist im ganzen identisch mit der \emph{astrologischen Rose} bei \Name{Batt.}, wie ich oben schon erwähnt habe; in einzelnen Punkten aber, die noch zu nennen sind, weichen die beiden von einander ab.\par
Die 1. Kolonne\PrNote{3}{103}{Ich habe die Kolonnen der obern Hälfte der Tafel der Bequemlichkeit des Zitierens halber mit Nummern versehen, die im Ms. fehlen.} enthält die zwölf Zeichen des Tierkreises, die in der genannten Rose ausserhalb des äussersten Kreises stehen, der dem entsprechend in zwölf Sektoren geteilt ist. In der 2. Kolonne stehen die Herren (\emph{Domini}) der entsprechenden Häuser (\emph{Domicilia}) der 1. Kolonne, sie wäre also eher mit \emph{Domini} statt \emph{Domicilia} zu überschreiben; es ist also der Widder (\emph{Aries}) das Haus des \emph{Mars,} oder \emph{Mars} ist der Hausherr des \emph{Widders, Venus} der des \emph{Stiers} (\emph{Taurus}) u. s. w. Sonne und Mond haben je nur \emph{ein} Haus, die fünf Planeten aber jeder deren \emph{zwei,} so ist ausser dem \emph{Widder} auch noch der \emph{Skorpion} das Haus des \emph{Mars,} ausser dem \emph{Stier} auch noch die \emph{Wage} (\emph{Libra}) das Haus der \emph{Venus.} — Diese \emph{Domini} (arab. \emph{ṣāḥib} oder \emph{rabb}) stehen in der Rose \Name{Batt.}’s im zweitinnersten Kreise.\par
In der 4. Kolonne, überschrieben \emph{Alienatio,} stehen die Planeten, die in dem entsprechenden Tierkreiszeichen im sog. \emph{Schaden} (\emph{detrimentum,} arab. \emph{wabāl}) sind; ein Planet ist in dem Haus im Schaden, das um 180° von seinem Domicilium entfernt ist, oder das der Nadir seines Domiciliums ist, es ist dann also diesem gleichsam entfremdet, daher der Name \emph{Alienatio,} den ich sonst bei keinem mittelalterlichen Astrologen bis jetzt gefunden habe. So ist \emph{Venus} im \emph{Widder} und \emph{Skorpion} im \emph{Schaden,} weil ihre Häuser die Wage und der Stier sind, \emph{Mars} im \emph{Stier} und in der \emph{Wage} im \Pg{104}\emph{Schaden,} weil seine Häuser der Skorpion und der Widder sind. — Diese \emph{Alienationes} fehlen in der Rose \Name{Batt.}’s.\par
Die Kolonnen 3 und 5 enthalten die sog. \emph{Erhöhungen} (\emph{Dignitates, Exaltationes,} arab. \emph{sharaf,} pl. \emph{ashrāf}) und \emph{Tiefstände} (\emph{Deiectiones, Casus,} arab. \emph{hubūṭ}), oder vielmehr die Planeten, die in dem entsprechenden Zeichen der 1. Kolonne in der Erhöhung oder im Tiefstand (Fall) sind. So ist z. B. \emph{Jupiter} in der \emph{Erhöhung} im \emph{Krebs} (\emph{Cancer}), d. h. in diesem Zeichen hat er die höchste Macht, den grössten Einfluss, dagegen ist er im \emph{Tiefstand} oder im \emph{Fall} im \emph{Steinbock} (\emph{Capricornus}), welches Zeichen um 180° vom Krebs absteht, in diesem Zeichen hat er den geringsten oder gar keinen Einfluss. \emph{Saturn} ist in der \emph{Wage} in der \emph{Erhöhung,} dagegen im \emph{Widder} im \emph{Fall.} Im Löwen und Wassermann (\emph{Aquarius}) steht kein Planet in der Erhöhung, und keiner im Fall, im Stier keiner im Fall, im Skorpion keiner in der Erhöhung. Ausser Sonne, Mond und den fünf Planeten haben auch die Mondknoten, Drachenkopf und Drachenschwanz ihre Exaltationes und Casus. Der 3. Kolonne entspricht der innerste Kreis der Rose \Name{Batt.}’s, die 5. Kolonne fehlt in derselben. In der Rose ist auch noch der Grad des Zeichens angegeben, in welchem der Planet das Maximum seiner Macht erreicht (z. B. Venus im 27.° der Fische), diese Grade fehlen in unserer Tafel. Auch den Überschriften dieser Kolonnen, \emph{Regnum} für \emph{Dignitas} oder \emph{Exaltatio,} und \emph{Servitus} für \emph{Casus} oder \emph{Deiectio} begegnen wir hier zum ersten mal.\par
Die Kolonnen 6 u. 7 enthalten die \emph{Herren} oder \emph{Regenten} (hier \emph{Judices} genannt) der sog. \emph{Triplizitäten} (hier \emph{Trigonalia} genannt), d. h. je dreier Zeichen des Tierkreises, die die Ecken eines gleichseitigen Dreieckes bilden. So bilden z. B. \emph{Widder, Löwe} und \emph{Schütze} eine \emph{Triplizität} (d. h. stehen unter einander im Trigonalschein) und ihre Herren (\emph{Judices, Domini}) sind \emph{Sonne, Jupiter} u. \emph{Saturn} am \emph{Tage, Jupiter, Sonne, Saturn} bei \emph{Nacht.} Eigentlich sind nur die ersten beiden die Herren, der dritte, Saturn, nur ihr (etwas untergeordneter) Genosse. Diese \emph{Judices} (\emph{Domini}) der Triplizitäten finden sich in der astrologischen Rose im zweitäussersten Ring und zwar auch für Tag und für Nacht.\par
Die untere Hälfte der Tafel enthält links die sog. \emph{Facies} (\emph{Decani,} arab. \emph{wadjh,} pl. \emph{wudjūh}) und ihre Herren (\emph{Domini}). Jedes Zeichen des Tierkreises wird nämlich in drei gleiche Teile von je 10° geteilt, und jedem dieser Teile ein Planet (Sonne und Mond inbegriffen) als Herr zugeteilt. Diese Verteilung wurde nicht bei allen Völkern, die sich mit Astrologie beschäftigt haben, nach dem gleichen Prinzip durchgeführt; die hier gegebene Verteilung ist die ägyptisch-griechische\PrNote{1}{104}{\Name{Ptolemäus} ausgenommen, der die \emph{Facie}s nicht kennt.}, die von den meisten arabischen Astrologen adoptiert worden ist: dem ersten Decan des Widders wird sein Hausherr Mars zugeteilt, dem zweiten die Sonne, dem dritten die Venus, dem ersten Decan des Stiers Merkur, u. s. f., stets in der alten Reihefolge dieser Himmelskörper: Saturn, Jupiter, Mars, Sonne, Venus, Merkur, Mond. — Die astrologische Rose enthält die Facies im 3. (mittlern) Kreisring, und zwar in gleicher Weise verteilt wie in unserer Tafel.\par
Rechts in der untern Hälfte der Tafel sind die \emph{Grenzen} (\emph{Termini,} hier \emph{Fines} \Pg{105}genannt, arab. \emph{ḥadd,} pl. \emph{ḥudūd}) verzeichnet. Jedes Tierkreiszeichen wird auch in fünf, im allgemeinen ungleiche Teile geteilt, und jedem einer der fünf Planeten (Sonne und Mond fallen hier weg) als Herr zugeteilt. So wird den ersten 6° des Widders \emph{Jupiter,} den nächsten 6° \emph{Venus,} den folgenden 8° \emph{Merkur,} den weitern 5° \emph{Mars} und den letzten 5° \emph{Saturn} zugeteilt. Auch hier existierten verschiedene Verteilungssysteme, das hier befolgte weicht von dem der Rose \Name{Batt.}’s (im äussersten Kreisring) ab, und scheint das von \Name{Nallino}\PrNote{1}{105}{\Name{Batt.} II, 309.} den \Name{Aegyptern} zugeschriebene System zu sein, das auch von den meisten arabischen Astrologen angenommen wurde. Der Titel dieses Teils der Tafel ist: \emph{Fines secundum Medos}; der Verfasser schreibt also diese Verteilungsmethode den Medern zu, meint er damit Babylonier oder Perser? \Name{Batt.} nennt in seinen Königstafeln (II, 2) einen \Name{Darius}, den Vorgänger des \Name{Cyrus}, einen Meder (\emph{Medus}), ebenso \Name{Al-Bīrūnī} in seiner Chronologie. \PrNote{2}{105}{Ed. \Name{Sachau}, engl. Übersetzung, p. 101.}\par
Für weitere Details in Bezug auf diese astrologischen Begriffe verweise ich ausser auf die lateinischen Ausgaben griechischer und arabischer Astrologen, wie \Name{Ptol.}, \Name{Albumasar}, \Name{Alcabitius}, \Name{Albohazen}, etc. noch auf folgende Schriften: \Name{Batt.}, ed. \Name{Nallino}, II, 309—314; \Name{Loth}, \emph{Al-Kindi als Astrolog}, in \emph{Morgenländische} \emph{Forschungen,} Festschrift f. \Name{H. L. Fleischer}, Leipzig 1875; \Name{Dieterici}, \emph{Die Propädeutik} \emph{der Araber im 10. Jahrh.}, Berlin 1865, p. 46—85; \Name{Boll}, \emph{Sphaera,} Leipzig 1903; \Name{Bouché-}\Name{Leclercq}, \emph{L’astrologie grecque,} Paris 1899; \Name{Uhlemann}, \emph{Grundzüge der Astronomie} \emph{und Astrologie der Alten, besonders der Aegypter,} Leipzig 1857.\par
Wenn wir am Schlusse zu überblicken versuchen, was sich uns über die Quellen, denen \Name{Kh.} gefolgt ist, aus dem Studium dieses Werkes ergeben hat, so müssen wir eingestehen, dass das Resultat kein entschiedenes, nur in wenigen Punkten sicher stehendes ist. Gewiss ist, dass er in der Bestimmung der \emph{mittlern Örter} der Planeten das \emph{indisch-persische} Verfahren adoptiert, d. h. das siderische Jahr zu Grunde gelegt hat; ferner dass er in der Grösse der \emph{Schiefe} der \emph{Ekliptik} dem \Name{Ptol.} gefolgt ist. Sehr wahrscheinlich ist\PrNote{3}{105}{S. oben p. 32.}, dass er in der Berechnung der \emph{Gleichungen} der \emph{Planeten} den Weg der \emph{Perser,} d. h. der \emph{Tafeln} des \emph{Shāh,} gegangen ist, die wiederum auf den \emph{Siddhāntas} der \emph{Inder,} auf welchen ist nicht bestimmt zu sagen, basieren. \emph{Persische} Spuren bemerken wir ferner in den Tafeln der \emph{wahren} oder \emph{ungleichen Bewegung} der Sonne und des Mondes, wie die Beibehaltung des Ausdruckes \emph{buht} beweist, den \Name{Batt.} nicht kennt. In den Tafeln der \emph{Konjunktionen} u. \emph{Oppositionen} (\emph{Syzygien}) ist \Name{Kh.} (oder \Name{Maslama?}) wahrscheinlich hauptsächlich \Name{Ptol.} gefolgt, in der Berechnung der \emph{Finsternisse} und der \emph{Mond-Parallaxe} finden wir wieder Annäherung an die \emph{Inder.} Dass sich \Name{Kh.} mehr an die indirekten persischen Quellen als an die direkten indischen gehalten haben mag, ist wahrscheinlich und auch leicht erklärlich, da er eben ein geborner Perser war; es ist auch möglich, dass er in der ersten Ausgabe seiner Tafeln sich \Pg{106}noch mehr an die indischen \emph{Siddhāntas,} in der zweiten mehr an die \emph{Tafeln} des \emph{Shāh,} an \Name{Ptol.} und vielleicht auch an die \emph{erprobten Tafeln} der Astronomen \Name{Al-Ma’mūns} angelehnt hat.\par
Ebenso ist auch unsere Kenntnis von den Veränderungen, die \Name{Maslama al-}\Name{Madjrīṭī} an den Tafeln \Name{Kh.}’s vorgenommen hat, in gewissen Punkten mangelhaft. Sicher können wir nur behaupten, dass \Name{Maslama} in den Tafeln für die Bestimmung der \emph{mittlern Örter} der Planeten die \emph{persische Aera} \Name{Yezdegirds} durch die \emph{muhammedanische} ersetzt hat, und dass er die Tafeln der \emph{Syzygien, Finsternisse} und der \emph{Mond-Parallaxe} (wenn diese überhaupt im ursprünglichen Werke \Name{Kh.}’s vorhanden waren), ebenso die Tafeln der \emph{Verteilung} der zwölf \emph{astrologischen Häuser} und diejenigen der \emph{Proiectiones radiorum} für den Meridian und die Breite von \emph{Cordova} umgearbeitet hat. Was die letztern Tafeln anbetrifft, so hat er nach dem, was wir aus \Name{Ibn Hibintā} wissen (s. oben p. 100) noch einige weitere Änderungen daran vorgenommen. Von \Name{Maslama} selbst hinzugefügt sind vielleicht (sicher steht dies ebenfalls nicht) einige der Tafeln 1 bis 3\textsuperscript{a} (s. oben p. 40—41), die Tafel 60 der \emph{Cotangenten,} die Tafeln 67—68 der \emph{Zeitgleichung,} und die zwei letzten Tafeln 115 u. 116 über die \emph{Umwandlung} der \emph{Geburtsjahre} und über die \emph{Domicilia, Exaltationes} etc.\par
Um das Urteil darüber, was das Werk \Name{Kh.}’s ursprünglich enthalten haben möchte und was nicht, noch schwieriger zu machen, kommt endlich noch hinzu, dass der (oder die) Übersetzer, vielleicht auch spätere Bearbeiter und Ordner (\Name{Robert v. Chester}) der Übersetzung, oder auch Abschreiber, Zusätze zu dem Texte und auch zu einigen Tafeln gemacht haben, und dass diese Zusätze nicht immer so leicht als solche zu erkennen sind, wie dies bei einigen Stellen des Textes der Fall ist, die oben p. 35 u. 37 besprochen worden sind.\par
Aber trotz dieser mehrfachen Mit- und Abänderungsarbeit an diesen Tafeln behaupten dieselben auch in der Form, wie sie uns vorliegen, neben denen \Name{Batt.}’s gleichwohl einen nicht zu unterschätzenden Wert: sie bilden sehr wahrscheinlich die Grundlage für spätere westarabische Tafeln, und damit vielleicht auch für gewisse Tafeln des christlichen Mittelalters; direkte Beweise können wir allerdings für diese Ansicht noch nicht beibringen, sie mögen aber wohl noch gefunden werden; vielleicht stützen sich gerade die in der Einleitung erwähnten Tafeln \Name{Rogers von} \Name{Hereford} auf die vorliegenden. Sie zeigen uns ferner sehr deutlich den grossen Fortschritt, den die arabische Astronomie von \Name{Kh.} bis auf \Name{Batt.} gemacht hat: \Name{hier} trigonometrische Formeln und mathematische Beweise für die Probleme, \Name{dort} nur nackte, kurze Regeln ohne jede Erläuterung, und ganz wenige Spuren trigonometrischer Ableitung. Wenn also durch Veröffentlichung dieser Tafeln einerseits die Grösse der Arbeit des bedeutendsten arabischen Astronomen um so glänzender hervortritt, so beweisen sie wiederum andrerseits, dass man schon zu jener Zeit auch mit ganz elementaren mathematischen Hilfsmitteln astronomische Tafeln herzustellen verstand, die, wie wir gesehen haben, nicht geringe Ansprüche auf Genauigkeit zu befriedigen im stande waren.\par
\ChHead{s592}{\Pg{233}NACHTRÄGE UND BERICHTIGUNGEN}{NACHTR\80\304GE UND BERICHTIGUNGEN}{Nachträge und Berichtigungen}
\textbf{1.} Zu Kap. 10 meines Kommentars (Bestimmung des wahren Ortes der drei obern Planeten) habe ich einige Zusätze und Berichtigungen zu geben, auf die ich durch eine briefliche Mitteilung des Herren C. F. \Name{Pechüle}, w. Astronomen des kgl. Observatoriums in Kopenhagen, aufmerksam gemacht worden bin.\par
\Name{Nallino} (Ed. \Name{Batt.}, II, 241) hat zuerst darauf hingewiesen, dass die Werte der \emph{Prosthaphäresis} der Länge (Gleichung des \emph{Centrums}), die \Name{Ptol.} in der 3. Kol. seiner Tafeln für die wahre Länge der Planeten\PrNote{1}{233}{Ausgabe von \Name{Heiberg}, II, 436—444, Übers. v. \Name{Manitius}, II, 261–265.} gibt, nicht der Formel (p. 48)\par
\LCen{tg aeq. centri = \FracT{2\emph{e}\textsubscript{1} sin \emph{m}}{\ensuremath{\sqrt{\text{1 − (\emph{e}\textsubscript{1} sin \emph{m})\textsuperscript{2}}}} + \emph{e}\textsubscript{1} cos \emph{m}}}
\noindent entsprechen, sondern der einfachern:\par
\LCen{tg aeq. centri = \FracT{\emph{EN}}{\emph{HN}} = \FracT{2\emph{e}\textsubscript{1} sin \emph{m}}{1 + 2\emph{e}\textsubscript{1} cos \emph{m}}}
\noindent die sich aus der Fig. von p. 47 des Kommentars ergibt, wenn man das Centrum \emph{H} des Epizykels im \emph{Aequans} (den wir weggelassen haben) annimmt, und dann den Radius \emph{HE′} des Aequans = 1 setzt. Da dies aber nur angenähert richtig ist, indem das Centrum \emph{H} sich nicht im Aequans, sondern im \emph{Deferens} bewegt, korrigiert \Name{Ptol.} die nach dieser Formel gefundenen Werte durch die Differenzenwerte der 4. Kol.; diese korrigierten Werte hat dann \Name{Batt.} in die 3. Kol. seiner Tafeln der Gleichungen der Planeten (Ed. \Name{Nallino}, II, 108—135) aufgenommen.\par
Da nun die Werte der Gleichung des Centrums bei \Name{Kh.} wesentlich von denen bei \Name{Ptol.-Batt.} abweichen, habe ich den Schluss gezogen (p. 50), es möchte die eine Hälfte der halbierten Gleichung der Anomalie bei Kh. zur Korrektur der Gleichung des Centrums benutzt worden sein. Es scheint dies aber in der Tat nicht der Fall zu sein; Herr \Name{Pechüle} hat mir mitgeteilt, dass die Werte der Gleichung des Centrums bei \Name{Kh.} wahrscheinlich nach der Formel \emph{C}\textsubscript{\emph{\Gr{α}}} = \emph{C}\textsubscript{90} · sin \emph{\Gr{α}} berechnet seien, wo \emph{C}\textsubscript{\emph{\Gr{α}}} die Gleichung des Centrums für das Argument \emph{\Gr{α}}, \emph{C}\textsubscript{90} diejenige für das Argument 90°, d. h. die maximale Gleichung (= 2\emph{e}) bedeutet. Besser wäre freilich nach meiner \Pg{234}Ansicht: sin \emph{C}\textsubscript{\emph{\Gr{α}}} = 2\emph{e} · sin \emph{\Gr{α}}; man kann ja allerdings bei ganz kleinen Winkeln statt der Sinus die Bogen setzen, allein es handelt sich doch hier um Winkel von 8°—9°. Berechnet man die Gleichungen des Centrums nach der genannten Formel, so findet man das Maximum der Abweichungen zwischen den so berechneten Werten und denen der Tafeln \Name{Kh.’s} = 3\textsuperscript{1}/\textsubscript{2}′—4′. — Ist die Ansicht \Name{Pechüle’s} richtig, und es scheint mir dies wirklich der Fall zu sein, so nähme also \Name{Kh.} in der Formel (s. Fig. p. 47)\par
\LCen{sin \emph{E′HE} = sin aeq. centri = \FracT{\emph{EN}}{\emph{HE}}}
\noindent \emph{HE} = 1 (bezw. = 60\textsuperscript{p}) an; dann ist, da \emph{EN} = 2\emph{e}\textsubscript{1} sin \emph{m},\par
\LCen{sin aeq. centri = 2\emph{e}\textsubscript{1} sin \emph{m}.}
Nach dieser Formel lassen sich auch die Exzentrizitäten der Planetenbahnen bestimmen, die sich bei \Name{Kh.} nirgends verzeichnet finden, weder im Text noch in den Tafeln; für Saturn hat z. B. \Name{Kh.} die maximale Gleichung 8°36′ bei 90° Centrum, also ist sin 8°36′ = 2\emph{e}\textsubscript{1} sin 90° = 2\emph{e}\textsubscript{1}, dies giebt 2\emph{e}\textsubscript{1} = 0,1495 = 8\textsuperscript{p}58′, \Name{Ptol.} hat 6\textsuperscript{p}50′. Die Exzentrizitäten der Bahnen von Jupiter, Mars und Venus bei \Name{Kh.} stimmen, so berechnet, mit denen bei \Name{Ptol.-Batt.} ziemlich überein, bei denen für Saturn und Merkur dagegen zeigen sich stärkere Abweichungen, also bei Saturn mehr als 2\textsuperscript{p}.\par
Was die Berechnung der Gleichung der \emph{Anomalie} anbetrifft, so habe ich p. 49 die Formel gegeben:\par
\LCen{tg \emph{RET} = tg anom. = \FracT{\emph{r} sin \emph{\Gr{ψ}}}{Dist. centri epic. + \emph{r} cos \emph{\Gr{ψ}}}}
\noindent wo \emph{r} der Radius des Epizykels in Dezimalteilen des Radius des Deferens ausgedrückt, und \emph{\Gr{ψ}} die Anomalie bedeutet. Herr \Name{Pechüle} teilte mir mit, dass bei \Name{Ptol.} die Werte der Gleichungen der Anomalie (in Kol. 6 seiner Tafeln für die wahre Länge der Planeten) fast genau der Formel\par
\LCen{tg \emph{B}\textsubscript{\emph{\Gr{α}}} = \FracT{tg \emph{B}\textsubscript{90} · sin \emph{\Gr{α}}}{1 + tg \emph{B}\textsubscript{90} · cos \emph{\Gr{α}}}}
\noindent entsprechen, wo \emph{B\Gr{α}} die Gleichung der Anomalie für das Argument (Anomalie) \emph{\Gr{α}} bedeutet. Ich teilte ihm mit, dass die Werte des \Name{Ptol.} mit der Formel noch besser stimmen würden, wenn man statt tg \emph{B}\textsubscript{90} \emph{sin aeq. anom. max.} setzen würde, also z. B. für Saturn sin \emph{B}\textsubscript{96} statt tg \emph{B}\textsubscript{90}, denn bei 96° hat \Name{Ptol.} für Saturn das Maximum der Anomalie (ebenso Kh. bei 95°—98°), weil nicht bei 90°, sondern bei 96° Anomalie die Linie \emph{EP} (s. Fig. p. 49) den Epizykel berührt, so dass dann das Dreieck \emph{EHP} bei \emph{P} rechtwinklig wird, und sin \emph{HEP} = \FracT{\emph{HP}}{\emph{HE}} wird, also sin \emph{HEP} = \emph{HP} = \emph{r}, wenn \emph{HE}, d. h. der Radius des Deferens, = 1 gesetzt wird; die Formel würde dann also lauten:\par
\LCen{tg \emph{B}\textsubscript{\emph{\Gr{α}}} = \FracT{\emph{r} · sin \emph{\Gr{α}}}{1 + \emph{r} · cos \emph{\Gr{α}}}}
\noindent also ganz entsprechend der Formel für die Gleichung des Centrums, wenn an Stelle von 2\emph{e}\textsubscript{1} d. h. der Exzentrizität der Planetenbahn, der Radius \emph{r} des Epizykels gesetzt \Pg{235}wird. — Herr \Name{Pechüle} hat nun auch die Werte der Gleichung der Anomalie in den Tafeln \Name{Kh.’s} auf diese Formel geprüft, und im allgemeinen ziemliche Übereinstimmung gefunden (grösste Abweichungen 4′—5′), nur bei Mars zeigten sich Differenzen bis zu 21′ (bei einer Anomalie von 160°—170°). \Name{Kh.} scheint also in der oben gegebenen Formel für tg \emph{RET} die Distanz des Centrums des Epizykels von der Erde als konstant, also = 1 (bezw. 60\textsuperscript{p}) angenommen zu haben, denn dann verwandelt sie sich in\par
\LCen{tg aeq. anom. = \FracT{\emph{r} sin \emph{\Gr{ψ}}}{1 + \emph{r} · cos \emph{\Gr{ψ}}}}
\noindent Nur bei Mars, der eine ziemlich grosse Exzentrizität hat, scheint er die Variabilität dieser Distanz etwas berücksichtigt zu haben, in welcher Weise aber ist kaum ausfindig zu machen.\par
Mit diesen Zusätzen zum 10. Kap. sind aber keineswegs die Gründe enthüllt, weshalb \Name{Kh.} das mittlere Apogeum der Planeten um die halbe Gleichung der Anomalie vermindert hat.\par
\textbf{2.} P. 48, Zeile 10 v. o. muss es statt „weil er aus dem Centrum des Aequans gemessen gedacht wird“, heissen: „weil er die Lage des Centrums des Epizykels in Bezug auf das Apogeum des Exzenters angibt“.\par
\textbf{3.} P. 46, etc. habe ich das astronomische Werk des Inders \Name{Varāhamihira} in der von \Name{Thibaut} nach englischer Transskriptionsweise gebrauchten Form \emph{Panchasiddhāntikā} wiedergegeben; nach der jetzt von den Orientalisten allgemein adoptierten Transskriptionsart sollte es \emph{Pañcasiddhāntikā} geschrieben sein.\par
\textbf{4.} Ich habe p. 42 (Kap. 7) den mittlern Lauf der Sonne in 360 Tagen so berechnet, dass ich den mittlern Lauf in 30 Tagen mit 12 multipliziert habe; dies ist nicht ganz richtig, denn, wenn die 5″ beim mittlern Lauf in 30 Tagen (= 29°34′5″) noch einen Bruchteil hätten, der weggeworfen wurde, so würde der dadurch entstandene Fehler durch Multiplikation mit 12 so viel mal grösser; wir geben daher im folgenden eine andere Bestimmung:\par
\TTab{}{lllrllrr}{Mittellauf & in & 1 Jahr zu & 354 & Tagen & = & 348°54′13″ & (s. T. 4)\\
— & - &  & 11 & — & = & 10°50′30″ & (s. T. 5)\\
— & - &  & 6 & Stunden & = & 14′47″ & (s. T. 5)\\
— & - &  & 12 & Minuten & = & 30″ & (s. T. 5)\\
Mittellauf & in & 365\textsuperscript{d} 6\textsuperscript{h} 12\textsuperscript{m} &  &  & = & 360° 0′ 0″ & \\}
\noindent d. h. \Name{Kh.} nahm die Länge des Sternjahres zu 365\textsuperscript{d} 6\textsuperscript{h} 12\textsuperscript{m} an. Dies würde mit dem stimmen, was uns \Name{Al-Bīrūnī} in seiner Chronologie (ed. Sachau, arab. Text p. 11, engl. Übers. p. 12—13) über das persische Sonnenjahr berichtet; an einer andern Stelle desselben Werkes (arab. Text p. 52, engl. Übers. p. 61—62) fügt er dann allerdings dieser Jahreslänge noch 9\textsuperscript{s} zu, und erhält so den Wert, den auch der \emph{Brahma-}\emph{Siddhānta} und der arabische \emph{Sindhind} haben. Es scheint also, dass auch in diesem Punkte \Name{Kh.} wahrscheinlich den \emph{persischen} Tafeln des \emph{Shāh} gefolgt war (vergl. auch \Pg{236}\Name{Batt.} ed. \Name{Nallino}, I, 206—209). — Diese Bemerkung ist auch in Berücksichtigung zu ziehen bei meinen Angaben p. 65 und 103.\par
\textbf{5.} Auf Tafel 92 in den Noten soll \emph{S... elmirech} wahrscheinlich heissen \emph{Secundum Emirethium} (vergl. auch Tafel 7), und sich auf die astronomischen Tafeln des \Name{Eumathius} (d. i. wahrscheinlich \Name{Ammonius}) beziehen, die von \Name{Al-Zarḳālī} verbessert worden sind, von welcher Verbesserung sich ein Ms. in München (Nr. 853 des Katal. v. Aumer) befindet, dessen Schluss lautet: „Beendigt ist der \emph{Kānōn} des \Name{Eumathius}, verbessert von \Name{Abū Isḥāḳ al-Naḳḳāsh}, bekannt unter dem Namen \Name{Al-Zarḳālah}, in der Mitte des \emph{Dhu’l-Ḥidjdja} 655 (Ende 1257)“. — Ammonius lebte zu Alexandria am Ende des 5. Jahrh. n. Chr. (vergl. auch \Name{Batt.} ed. \Name{Nallino}, I, XXXV, N. 5). — Ich habe auch an \emph{al-mirrīkh} = Mars gedacht, ebenso an \emph{al-mizādj} = Temperament, astrol. Natur eines Gestirns (vergl. \Name{Batt.} ed. \Name{Nallino}, II, 352—353), aber beides gibt an jener Stelle (Tafel 92) keinen Sinn.\par
\textbf{6.} Als diese Arbeit schon zur Hälfte gedruckt war, erhielt ich von Herrn Prof. C. H. \Name{Haskins} in Cambridge (Mass.) die Mitteilung, dass im Ms. 283 des \emph{Corpus Christi Coll.} in Oxford eine Abschrift von \Name{Athelhards} Übersetzung der Tafeln \Name{Kh.’s} vorhanden sei, die aber wahrscheinlich ziemlich unvollständig sei. Er bemerkt noch, dass, soweit er es feststellen konnte, dieser Text eher mit dem des Oxforder Ms. \emph{Auct. F. I. 9} als mit dem der Mss. von Chartres und Madrid übereinstimme. Es wäre allerdings von Interesse, dieses Ms. nachträglich noch zur Vergleichung heranzuziehen; ich muss aber diese Arbeit solchen Gelehrten überlassen, denen dieses Ms. leichter zugänglich ist als mir, also in erster Linie den englischen.\par
\textbf{7.} Es wurde in Kap. 34 vergessen, den Leser darauf aufmerksam zu machen, dass in den Tafeln 77 und 77\textsuperscript{a} die Parallaxe der Breite in Kreisteilen, nicht in Zeitteilen wie diejenige der Länge, angegeben ist. — In Tafel 77\textsuperscript{a} ist die Überschrift \emph{Longitudo et Latitudo} irreführend, es sind nämlich die in diesen Kolonnen für die Argumente 91—150 verzeichneten Werte nur Parallaxen der Länge.\par
\ChHead{s622}{{Nachtrag zu den Berichtigungen.}}{Nachtrag zu den Berichtigungen.}{Nachtrag zu den Berichtigungen}
S. 47, Z. 14 v. u. soll es statt „Die obern Planeten vollenden . . . . Zeiten“ heissen: Die beiden obersten Planeten (Jupiter und Saturn) vollenden ihren Umlauf im Epizykel ungefähr in einem Jahre, Mars dagegen in ca. 2 Jahren (780 Tagen); die Centren ihrer Epizykeln vollenden ihren Umlauf im Deferens in verschiedenen Zeiten, die mit den heutigen siderischen Umlaufszeiten ziemlich übereinstimmen.\par
\ChHead{s624}{\Pg{237}{Druckfehler.}}{Druckfehler.}{Druckfehler}
\LCen{(Bei Angabe der Zeilenzahl sind die Fuss-Noten nicht berücksichtigt).}
\TTab{}{lrl}{Pag. & 3, & Note 32 lies kiteb hea (librum canonum N) statt librum hea (canonum N).\\
— & 6, & Z. 10 v. u. lies \textsuperscript{26}) statt \textsuperscript{21}).\\
— & 17, & Note 8 muss zwischen CO und alius eingefügt werden: \emph{sed supra} planum \emph{scrips.} C elmus-\\
 &  & tewi, \emph{supra} diminutum elmaruz.\\
— & 22, & Z. 9 v. o. lies \textsuperscript{11a}) statt \textsuperscript{10a}).\\
— & 26, & Z. 1 v. u. lies \textsuperscript{39}) und \textsuperscript{40}) statt \textsuperscript{38}) und \textsuperscript{39}), ebenso in den Noten (letzte Zeile) \textsuperscript{40}) statt \textsuperscript{39}).\\
— & —, & Z. 8 v. u. lies tabulam statt tabulum.\\
— & 31, & Z. 15 v. o. (Anfang) lies tetragoni statt trigoni.\\
— & 49, & Z. 11 v. u. lies p. VII statt p. I.\\
— & 50, & Z. 7 v. u. lies 167° statt 67°.\\
— & 62, & Z. 2 v. u. lies 48′27″ statt 48″27′.\\
— & 66, & Note 1 lies p. 103 statt Kap. 38.\\
— & 92, & Z. 19 v. u. lies so statt zo.\\
— & 100, & Z. 9 und 10 v. o. lies Ascensio obliqua statt Rectascension.\\
— & 120, & (Tab. 9) lies in der Abteilung „Heza Saturni supradictum“ überschrieben bei 60 (Dies)\\
 &  & in der Kol. der „Signa“ 1 statt 0.\\
— & 131 & (Tab. 20) N. 7 lies in statt tn.\\
— & 145 & (Tab. 34) N. 1 lies Jauzegarhu statt Jauzezarhu.\\}
\ChHead{G01627}{\Pg{239}GLOSSAR UND NAMEN- UND SACHREGISTER}{GLOSSAR UND NAMEN- UND SACHREGISTER}{Glossar und Namen- und …}
\ChHead{G01628}{\Pg{241}Glossar.}{Glossar.}{Glossar}
\LCen{I. Arabische (und einige persische) Wörter.}
\LCen{\textbf{A.}}
\Entry{\emph{Aakrab} s. \emph{Akrab}.}
\Entry{\emph{Aalemet} = \emph{ʿalāmāt} (pl. v. \emph{ʿalāma}) \emph{Notulae}, Zeichen, Marke, Signatur, hier die Zahlen der Wochentage (1 . . . 7 = Sonntag bis Samstag), T. 69.}
\Entry{\emph{Aard} s. \emph{Ard}.}
\Entry{\emph{Abaad} = \emph{abʿad}, weiter entfernt (\emph{longinquior}), T. 73, 74.}
\Entry{\emph{Achir} = \emph{ākhir}, (der) letzte, zweite, T. 2, 3 etc.}
\Entry{\emph{Acofra} = \emph{aṣ-ṣufr} (\emph{Ta’rīkh aṣ-ṣufr}), spanische Aera, auch einfach Aera (im Text \emph{Era}) genannt, 3, 35, T. 1.}
\Entry{\emph{Acrab} s. \emph{Akrab}.}
\Entry{\emph{Aded} u. \emph{Adet} = \emph{ʿadad}, Zahl, T. 21 etc., vielleicht bedeutet es auch bisweilen den Plural \emph{aʿdād}.}
\Entry{\emph{Adel} (?) T. 10.}
\Entry{\emph{Adhel} = \emph{al-dhel}, s. \emph{Dhel}.}
\Entry{\emph{Aguze} = \emph{adjzā’} (pl. v. \emph{djuz}), Teile, T. 73.}
\Entry{\emph{Ahemar} = \emph{aḥmar}, rot, hier auch Name des Planeten Mars, neben \emph{Mirrīkh}, T. 39—42.}
\Entry{\emph{Ajuze} s. \emph{Aguze}.}
\Entry{\emph{ʿAḳd}, Knoten (der Planetenbahnen); \emph{ʿaḳd alshamālī}, der nördliche Knoten (der Mondbahn) 41.}
\Entry{\emph{Akrab}, 1) = \emph{aḳrab}, näher (\emph{propinquior}) T. 75, 76; 2) = \emph{ʿaḳrab}, Skorpion (8. Zeichen des Tierkreises) T. 59\textsuperscript{b}.}
\Entry{\emph{Anāhīd}, pers. Name des Planeten Venus, XXII, T. 45.}
\Entry{\emph{Arafa} (?) 15 (N. 20).}
\Entry{\emph{Ard} = \emph{ʿarḍ}, Breite eines Gestirns, oder geogr. Breite eines Ortes, 19 (N. 1), T. 22, 79.}
\Entry{\emph{Arhik} T. 15 (N. 7) s. \emph{Achir}.}
\Entry{\emph{Arin} = \emph{Uzain} = \emph{Udjain}, VII, XVIII, 1, 8, 19, 33, etc.}
\Entry{\emph{Artifa} = \emph{irtifāʿ}, Höhe (eines Gestirns), 18, 21, 22, etc. T. 60.}
\Entry{\emph{Aṣbaʿ}, Finger, Zoll, ein arab. Längenmass, 43.}
\Entry{\emph{Asceir} s. \emph{Sceir}.}
\Entry{\emph{Ascowa} s. \emph{Shoa}.}
\Entry{\emph{Ashoa} s. \emph{Shoa}.}
\Entry{\emph{Asmir} = \emph{as-sair}, oder \emph{al-masīr}, der Lauf, die Bahn (eines Gestirns), XXI, T. 9.}
\Entry{\emph{Athofen} = \emph{aṭ-ṭūfān}, die Sündflut (\emph{diluvium}) 5, 35, T. 1.}
\Entry{\emph{Aub}, verdorben aus \emph{Aug}, s. dieses.}
\Entry{\emph{Audel}, wahrsch. verdorben aus \emph{ʿarḍ el}, Breite des . . ., oder Breite der . . . T. 10.}
\Entry{\emph{Aug} = \emph{audj} (\emph{awdj}), \emph{Apogeum} = Erdferne eines Planeten, 9, 10, 14; \emph{aug el-musteri} \emph{muadala} = korrigiertes Apogeum des Jupiter, T. 36; s. auch \emph{Muadala}.}
\Entry{\emph{Autarid} s. \emph{Otari[d]}.}
\Entry{\emph{Avvel} s. \emph{Awel}.}
\Entry{\emph{Avtarid} s. \emph{Otari[d]}.}
\Entry{\emph{Awel} = \emph{awwel}, (der) erste, T. 2, 3, etc.}
\Entry{\emph{Azabaa} = \emph{aṣābiʿ} (pl. v. \emph{aṣbaʿ}), Finger (\emph{digiti}), Mass für den Sonnen- und Monddurchmesser, auch für den Erdschatten bei Mondfinsternissen, T. 73.}
\Entry{\emph{Azofar} s. \emph{Acofra}.}
\LCen{\textbf{B.}}
\Entry{\emph{Bāb}, Pforte, Kapitel, 58.}
\Entry{\emph{Baheram} u. \emph{Bahram} = \emph{Bahrām}, pers. Name für den Planeten Mars, XXII, T. 39—42.}
\Entry{\emph{Batiae}, wahrsch. das fem. zu \emph{baṭī’} = \emph{baṭī’a}, langsam, T. 24.}
\Entry{\emph{Bei ed halt} s. das folgende.}
\Entry{\emph{Beied hakht} = \emph{Bēdukht}, pers. Name für den Planeten Venus, XXII, T. 45.}
\Entry{\Pg{242}\emph{Bergis} = \emph{Birdjis}, pers. Name für den Planeten Jupiter, T. 33, 36.}
\Entry{\emph{Bi}, mit dem Artikel verbunden \emph{bil}, arab. Praepos., in, auf, mit, z. B. \emph{bilfelek}, in (od. auf) der Sphäre (s. \emph{felek}).}
\Entry{\emph{Bhukti} (sanskr.) Genuss, Freude, 78.}
\Entry{\emph{Bood} = \emph{buʿd}, Entfernung, T. 73.}
\Entry{\emph{Buht} (pers.), in der Astron. die wahre (ungleiche) tägliche Bewegung der Sonne, des Mondes und der fünf Planeten, 22, 78, 90.}
\Entry{\emph{Buiut} = \emph{buyūt} (pl. v. \emph{bait}), Häuser, inbesondere die zwölf astrologischen Häuser, 25, T. 79.}
\Entry{\emph{Burug} = \emph{burūdj} (pl. v. \emph{burdj}), Burgen, Häuser, insbesondere die zwölf Zeichen (Häuser) des Tierkreises, 11 (N. 40), 18 (N. 23), T. 79.}
\Entry{\emph{Buruga} s. \emph{Burug}.}
\Entry{\emph{Burus} s. \emph{Burug}.}
\LCen{\textbf{C.}}
\Entry{\emph{Caat} = \emph{sāʿāt} (pl. v. \emph{sāʿa}), Stunden, vielleicht auch der Singular, T. 5.}
\Entry{\emph{Caratan} = \emph{saraṭān}, Krebs, hier Zeichen des Krebses im Tierkreis, T. 59\textsuperscript{a}.}
\Entry{\emph{Care} = \emph{sarīʿ}, schnell, T. 24.}
\Entry{\emph{Carne} (?) T. 9.}
\Entry{\emph{Carneli} (?) T. 13.}
\Entry{\emph{Catar} = \emph{saṭar} oder \emph{saṭr}, Linie, Zeile, Kolonne, XIV; pl. \emph{cotor} = \emph{suṭūr}; \emph{catar eladed} = \emph{saṭar} \emph{al-ʿadad}, Kolonne der Zahl, T. 21, 22, 25—30, 32, etc.}
\Entry{\emph{Catur} s. \emph{Catar}.}
\Entry{\emph{Cauz} = \emph{ḳaus} (\emph{ḳaws}), Bogen (eines Kreises), auch Zeichen des Schützen im Tierkreis, T. 59\textsuperscript{b}.}
\Entry{\emph{Cavsc} s. \emph{Cauz}.}
\Entry{\emph{Ciicuth} s. \emph{Zukut}.}
\Entry{\emph{Ciikuf} s. \emph{Zukut}.}
\Entry{\emph{Cotoreladet} = \emph{suṭūr al-ʿadad}, Kolonnen der Zahl, 27 (N. 16); s. auch \emph{Catar}.}
\Entry{\emph{Cukut} s. \emph{Zukut}.}
\Entry{\emph{Cumbula} = \emph{sumbula}, Ähre, hier Tierkreiszeichen der Jungfrau, T. 59\textsuperscript{b}.}
\Entry{\emph{Cuzuf} s. \emph{Kucuf}.}
\LCen{\textbf{D.}}
\Entry{\emph{Dakaicae} = \emph{daḳā’iḳ} (pl. v. \emph{daḳīḳa}) Minuten (60. Teil des Grades oder der Stunde) XXIII, XXV; 3, 4, 36, etc.}
\Entry{\emph{Dakaik} s. \emph{Dakaicae}.}
\Entry{\emph{Dakeca} s. \emph{Dakaicae}.}
\Entry{\emph{Darega} = \emph{daradja} (pl. \emph{daradj}) Grad (der 360. Teil des Kreisumfanges) 11 (N. 40).}
\Entry{\emph{Dareis}, verdorben aus \emph{daregis}, Dat. plur. v. \emph{darega}, s. dieses.}
\Entry{\emph{Dehi} = \emph{dalw} (\emph{dalu}), grosser Krug, Eimer, Tierkreiszeichen des Wassermanns (\emph{Aquarius}) T. 59.}
\Entry{\emph{Delidhe} s. \emph{Thelitha}.}
\Entry{\emph{Dhel} = \emph{ẓill} Schatten, dann die trigon. Funktion der \emph{Cotangens}, T. 60.}
\Entry{\emph{Dhirāʿ}, Elle (ein Längenmass) 43.}
\Entry{\emph{Djebr}, Wiederherstellung; \emph{al-djebr wa’l-muḳābala} = Algebra, VIII; s. auch \emph{Muḳābala}.}
\Entry{\emph{Dulheia} u. \emph{Dulheiga} = \emph{Dhū’l-ḥidjdja}, der zwölfte Monat der Muhammedaner, Monat der Wallfahrt, XIV, XV, 2, T. 2, 3, etc.}
\Entry{\emph{Dulkada} = \emph{Dhū’l-ḳaʿda}, der elfte Monat der Muhammedaner, XIV, XV, 2, T. 2, 3, etc.}
\Entry{\emph{Dulkarnain} = \emph{Dhū’l-ḳarnain}, der zweigehörnte (\emph{bicornus}), Beiname Alexanders des Grossen bei den Arabern 3, 35.}
\Entry{\emph{Dulkeda} u. \emph{Dulkidda} s. \emph{Dulkada}.}
\LCen{\textbf{E.}}
\Entry{\emph{Ecumbula} s. \emph{Cumbula}.}
\Entry{\emph{Ekucufet} s. \emph{Kucufet}.}
\Entry{\emph{Eneid} s. \emph{Anāhīd}.}
\Entry{\emph{Etdeiard} s. \emph{Jazdeiard}.}
\Entry{\emph{Ezdeiard} s. \emph{Jazdeiard}.}
\Entry{\emph{Ezed} = \emph{asad}, Löwe, Tierkreiszeichen des Löwen, T. 59\textsuperscript{a}.}
\Entry{\emph{Ezeig} s. \emph{Zich}.}
\Entry{\emph{Ezich} s. \emph{Zich}.}
\LCen{\textbf{F.}}
\Entry{\emph{Felek} = \emph{falak}, Sphäre, Himmelsgewölbe, kreisförmige Bahn eines Himmelkörpers um die Erde, 7, 18, 25, etc.; \emph{felek elmustakim} s. \emph{Mustakim}; \emph{felek eltedewir} s. \emph{Tedewir}.}
\Entry{\emph{Feler} s. \emph{Felek}.}
\Entry{\emph{Fi}, mit dem Artikel verbunden \emph{fil} (= \emph{fi’l}), arab. Praepos., in auf, z. B. \emph{fiaard} = \emph{fī ʿarḍ}, in Breite (mit folg. Genitiv) T. 79 (Hier ist hinter \emph{fiaard} ausgefallen \emph{Cordubae}) — \emph{filcaat} und \emph{filacaat} = \emph{fī’l-sāʿa}, in der Stunde, oder \emph{fī’l-sāʿāt}, in den Stunden, T. 5 — \emph{filcinun} = \emph{fī’l-sinīn}, in den Jahren, T. 69 — \emph{fil dakaik} \emph{elcaat} = \emph{fī daḳā’iḳ al-sāʿa}, in den Minuten der Stunde, T. 5 — \emph{filiaum} = \emph{fī’l-yaum}, im Tage T. 5 — \emph{filshohor} = \emph{fī’l-shuhūr}, in den Monaten, T. 9 — \emph{fil zahat} s. \emph{filcaat}.}
\Entry{\emph{Fudhul} = \emph{fuḍūl} (pl. v. \emph{faḍl}), Überschüsse, Differenzen, 27 (N. 19), T. 73.}
\LCen{\Pg{243}\textbf{G.}}
\Entry{\emph{Gauze} s. \emph{Jauze}.}
\Entry{\emph{Gauzehar} = \emph{djauzahar} (pers.), die Knotenpunkte der Planetenbahnen mit der Ekliptik, insbesondere die Mondknoten (s. auch \emph{ʿAḳd}) 15, 41, T. 19, 20.}
\Entry{\emph{Gavzehar} s. \emph{Gauzehar}.}
\Entry{\emph{Gedi} = \emph{djady} (od. \emph{djadi}), Bock, Böcklein, Tierkreiszeichen des Steinbocks, T. 59.}
\Entry{\emph{Gedval} = \emph{djadwal}, Tafel, Tabelle (astron.) 28, T. 60—66, 69—71.}
\Entry{\emph{Geib} = \emph{djaib}, die trigon. Funktion des \emph{Sinus}, 17—19, 21, 22, 69, 71, T. 58, 58\textsuperscript{a}.}
\Entry{\emph{Genubi} = \emph{djanūbī}, südlich, 13, 16, 18, 29 (N. 1, 6, 14, 15); \emph{genubia} = \emph{djanūbīya} (fem). 29 (N. 1, 6, 15).}
\Entry{\emph{Genubium} s. d. vorhergehende.}
\Entry{\emph{Gidher} = \emph{djidhr}, Wurzel, insbesondere Quadratwurzel, 22.}
\Entry{\emph{Gumedi} s. \emph{Jumedi}.}
\LCen{\textbf{H.}}
\Entry{\emph{Haazem} (?) XXII, 20 (N. 3).}
\Entry{\emph{Hacib} = \emph{ḥāsib}, Rechner, XXII, 20 (N. 3).}
\Entry{\emph{Hacil} = \emph{ḥāṣil}, Ergebnis, Resultat (z. B. einer Rechnung) 11.}
\Entry{\emph{Ḥadd} (pl. \emph{ḥudūd}), Grenzen, Teile der Tierkreiszeichen (lat. \emph{termini}, \emph{fines}) 105.}
\Entry{\emph{Hadhid} = \emph{ḥaḍīḍ}, unterster Teil, in der Astron. \emph{Perigeum} eines Planeten, in diesem Werke übersetzt mit \emph{submissio}, 14 (N. 28).}
\Entry{\emph{Hamel} = \emph{ḥamal}, Widder, Tierkreiszeichen des Widders (\emph{Aries}) T. 59.}
\Entry{\emph{Harket} = \emph{ḥaraka}, Bewegung; \emph{harket elscems} = \emph{ḥarakat al-shams}, Bewegung der Sonne, T. 61.}
\Entry{\emph{Hea} = \emph{hai’a}, äussere Erscheinung (des Himmels); \emph{ʿilm al-hai’a}, Wissenschaft der Himmelskunde, Astronomie: s. auch \emph{Kiteb}.}
\Entry{\emph{Heca} s. \emph{Heza}.}
\Entry{\emph{Helhacib} s. \emph{Hacib}.}
\Entry{\emph{Hemar} s. \emph{Ahemar}.}
\Entry{\emph{Hemeli} s. \emph{Shemeli}.}
\Entry{\emph{Heza} = \emph{ḥāṣṣa} u. \emph{khāṣṣa}, die dem Planeten eigentümliche Bewegung im Epizykel, die sog. \emph{Anomalie}, in diesem Werk durch \emph{Argumentum} wiedergegeben XIV, XXI, 9—14 (u. N.), 28 (N. 1) 46, 53; T. 6—9, 11, 13, 15—18, etc.}
\Entry{\emph{Higera} = \emph{Hidjra}, Flucht Muhammeds aus Mekka, Beginn der muhammed. Aera, 1, 3, 33, etc. T. 1.}
\Entry{\emph{Ḥiṣṣa}, Anteil, Loos, Argument, mit dem man in eine Tafel eintritt, 46.}
\Entry{\emph{Hormi} u. \emph{Horom}, verdorben aus \emph{Hormuzd} od. \emph{Hormuz} = \emph{Ormuzd}, pers. Name für den Planeten Jupiter, XXII, T. 33, 36.}
\Entry{\emph{Hout} = \emph{ḥūt}, Fisch, Tierkreiszeichen der Fische, T. 59.}
\Entry{\emph{Hubūṭ}, Fall, Fallen, in der Astrologie der Tiefstand, Fall (\emph{casus}) eines Planeten, 104.}
\LCen{\textbf{I.}}
\Entry{\emph{Iblīs}, Satan, Teufel, XXI.}
\Entry{\emph{Idhnascer} = \emph{ithnā ʿashar}, zwölf, T. 79.}
\Entry{\emph{Igstimaat} = \emph{idjtimāʿāt} (pl. v. \emph{idjtimāʿ}) s. \emph{Istima}.}
\Entry{\emph{Ihtilef} = \emph{ikhtilāf}, Verschiedenheit T. 73; \emph{elihtilef} \emph{lilmanshar} = \emph{al-ikhtilāf lil-manẓar}, die Verschiedenheit des Anblicks (eines Gestirns), d. h. seine \emph{Parallaxe} 28 (N. 3).}
\Entry{\emph{Ihtilief}, verdorben aus \emph{Ihtilef}, s. dieses.}
\Entry{\emph{Ingile} = \emph{indjilā’}, Verschwinden, insbesondere der Ausgang oder das Ende einer Finsternis, die Phase von der Totalität bis zum Ende (lat. \emph{Emersio}), 26, 87.}
\Entry{\emph{Ingine} s. \emph{Ingile}.}
\Entry{\emph{Iṣbaʿ} s. \emph{Aṣbaʿ}.}
\Entry{\emph{Ishemz} verdorben aus \emph{eshemz} = \emph{el-shems} s. \emph{Shems}.}
\Entry{\emph{Isticbelet} = \emph{istiḳbālāt} (pl. v. \emph{istiḳbāl}) s. \emph{Istikbel}.}
\Entry{\emph{Istikbel} = \emph{istiḳbāl}, Opposition (zweier Gestirne), insbesondere von Sonne und Mond, 23, T. 70.}
\Entry{\emph{Istima} = \emph{idjtimāʿ}, Konjunktion (zweier Gestirne), insbesondere von Sonne und Mond, 23, T. 69.}
\Entry{\emph{Istimaz} s. \emph{Istima}.}
\LCen{\textbf{J.}}
\Entry{\emph{Jauze} = \emph{djauzā’} (oder \emph{djawzā’}), das Tierkreiszeichen der Zwillinge, T. 59\textsuperscript{a}; auch das Sternbild des Orion.}
\Entry{\emph{Jauzehar} s. \emph{Gauzehar}.}
\Entry{\emph{Jazdeiard} = \emph{Yezdegird} III., letzter König der Sassaniden, XV, XVI, T. 1.}
\Entry{\emph{Jenubi} s. \emph{Genubi}.}
\Entry{\emph{Jumedi elachir} = \emph{Djumādā al-ākhira}, \emph{Djumādā} \emph{II.}, der sechste Monat des muhammed. Jahres, XIV, XV, T. 2, 3, etc.}
\Entry{\emph{Jumedi elule} = \emph{Djumādā al-ūlā}, \emph{Djumādā I}, der fünfte Monat des muhammed. Jahres, XIV, XV, T. 2, 3, etc.}
\LCen{\Pg{244}\textbf{K.}}
\Entry{\emph{Kamar} = \emph{ḳamar}, Mond, T. 2\textsuperscript{a}, 6—8, 21—26, etc.}
\Entry{\emph{Kamarie} = \emph{ḳamarīya}, fem. v. \emph{ḳamarī}, auf den Mond bezüglich, T. 73, 74.}
\Entry{\emph{Kamene}, verdorben aus \emph{Kamarie}.}
\Entry{\emph{Karnain} s. \emph{Dulkarnain}.}
\Entry{\emph{Kawekib} (auch \emph{Kavvekib}) = \emph{kawākib} (pl. v. \emph{kaukab} od. \emph{kawkab}), die Gestirne, insbesondere die sieben Planeten, T. 55 (N.).}
\Entry{\emph{Keiwen} = \emph{Kaiwān}, pers. Name für den Planeten Saturn, XXII, T. 27—29.}
\Entry{\emph{Ketib} = \emph{Kātib}, Schreiber, dann hauptsächlich in Spanien und Nordafrika gebräuchlicher Name für den Planeten Merkur, T. 51, 53.}
\Entry{\emph{Kiteb} = \emph{Kitāb}, Buch; \emph{Kiteb hea} = \emph{kitāb al-hai’a}, Buch der Astronomie, 3 (N. 32); es ist hiermit vielleicht die Astronomie des \emph{Djābir b. Aflaḥ} gemeint, die im Ms. des Escorial den Titel trägt \emph{kitāb al-hai’a}.}
\Entry{\emph{Kucuf} u. \emph{Kuzuf} = \emph{kusūf}, Finsternis, Verfinsterung (v. Sonne und Mond) 27, T. 73, 74.}
\Entry{\emph{Kucufet} = \emph{kusūfāt} (pl. v. \emph{kusūf}) s. \emph{Kucuf}.}
\Entry{\emph{Kuscus}, wahrscheinl. = \emph{ḳaus}, Bogen, 9; s. auch \emph{Cauz}.}
\Entry{\emph{Kuszuf} s. \emph{Kucuf}.}
\LCen{\textbf{L.}}
\Entry{\emph{Li}, mit dem Artikel verbunden \emph{lil}, arab. Praepos., zu, für, wegen, in Bezug auf, bezeichnet auch einfach den Dativ; auch Konjunktion: dass, damit. Z.B.\emph{libood elabaad} = \emph{lil-buʿd al-abʿad}, für die weiteste Entfernung (\emph{pro spatio longinquo}) T. 73 — \emph{liburug elhamel} = \emph{liburdj al-ḥamal} für das Zeichen des Widders, T. 79 — \emph{lieztekim} = \emph{liyastaḳīm}, dass er bestimme, reguliere . . . XXI, T. 9 — \emph{lilkawekib} = \emph{lil-kawākib}, für die Gestirne, od. in Bezug auf die Gestirne, T. 91 — \emph{lilmanshar} = \emph{lil-manẓar}, in Bezug auf den Anblick (Ort des Erscheinens) 28, s. auch \emph{Manshar} — \emph{liwacat alcuzuf} = \emph{liwasaṭ al-kusūf}, für die Mitte der Finsternis, 27, s. auch \emph{Wacat}.}
\LCen{\textbf{M.}}
\Entry{\emph{Mabsūṭ}, ausgebreitet, (\emph{planus}), 36, 77; s. auch \emph{Mobzota}.}
\Entry{\emph{Magesti} (auch \emph{Megesti}) = \emph{Madjisṭī}, der Almagest (die grosse Syntaxis) des \Name{Ptolemäus} 2, 18, etc.}
\Entry{\emph{Magmoa} = \emph{madjmūʿ}, Summe, Gesamtheit; auch Partizip = gesammelt, (fem. \emph{madjmūʿa}) T. 15 (N. 1); \emph{filcinun elmagmoa} = \emph{fī’l-sinīn} \emph{al-madjmūʿa}, in den (zu 30) vereinigten Jahren (\emph{in annis collectis}) T. 69.}
\Entry{\emph{Mahwar} = \emph{miḥwar}, Achse, Erdachse, hier Pol derselben, 18.}
\Entry{\emph{Maimoa} s. \emph{Magmoa}.}
\Entry{\emph{Makuz} = \emph{maʿkūs}, verkehrt, 22 (N. 6), 69; s. auch \emph{Mankuz}.}
\Entry{\emph{Mandhar} = \emph{manẓar}, Anblick, Ort des Erscheinens, 28 (N. 3), T. 77; s. auch \emph{Ihtilef}.}
\Entry{\emph{Mankut} s. \emph{Mankuz}.}
\Entry{\emph{Mankuz}, 1) = \emph{mankūs}, verkehrt, 17, 22, 69, 77; 2) = \emph{manḳūṣ}, vermindert (\emph{diminutus}), 17, 69.}
\Entry{\emph{Manshar} s. \emph{Mandhar}.}
\Entry{\emph{Marech} = \emph{Mirrīkh}, der Planet Mars, T. 13, 14, 39, 41—44.}
\Entry{\emph{Mareh} s. \emph{Marech}.}
\Entry{\emph{Markez} = \emph{markaz}, Mittelpunkt, Centrum, 48; \emph{Tadil elmarkez} = \emph{Taʿdīl al-markaz}, Gleichung des Centrums, T. 54.}
\Entry{\emph{Maruz}, verdorben aus \emph{Mankuz}, s. dieses.}
\Entry{\emph{Masīr}, Lauf, Bahn, XXI; \emph{al-masīr al-wasaṭ}, der mittlere Lauf, die mittlere Bewegung, 41.}
\Entry{\emph{Matale} = \emph{maṭāliʿ} (pl. v. \emph{maṭlaʿ}), Aufsteigungen der Gestirne (\emph{Ascensiones rectae et obliquae}), in diesem Werke mit \emph{Horoscopi} übersetzt, 18 (N. 23), T. 59—59\textsuperscript{b}, 91 (N. 1), 95 (N. 1), 97 (N. 4).}
\Entry{\emph{Matarech} s. \emph{Matareh}.}
\Entry{\emph{Matareh} = \emph{maṭāriḥ} (pl. v. \emph{maṭraḥ}) s. \emph{Matrak}.}
\Entry{\emph{Matrak} = \emph{maṭraḥ}, Ort der Projektion; \emph{matrak} \emph{elshoa} = \emph{maṭraḥ al-shuʿāʿ}, Ort der Strahlenwerfung, 31 (N. 6), T. 91; s. auch \emph{Shoa}.}
\Entry{\emph{Maudho} = \emph{maudūʿ}, Ort, Lage; \emph{maudho Jauzegarhu} = \emph{mauḍūʿ djauzaharhu}, Ort seines (aufsteigenden) Knotens, T. 34.}
\Entry{\emph{Medek} = \emph{mudaḳḳ}, fein zerstossen, in ganz kleine Teile geteilt, Minute, 7 (N. 20).}
\Entry{\emph{Medte} = \emph{madda} (od. \emph{mudda}), Ausdehnung, Dauer, T. 13 (N. 17).}
\Entry{\emph{Megil} s. \emph{Meil}.}
\Entry{\emph{Meil} = \emph{mail}, Neigung, Deklination jedes Punktes der Ekliptik zum Aequator; 13, 14, 58, T. 21 (N. 4); \emph{al-mail al-kullī}, die ganze Neigung, d. h. die Schiefe der Ekliptik.}
\Entry{\emph{Mezen} = \emph{mīzān}, Wage, das Tierkreiszeichen der Wage, T. 59\textsuperscript{b}.}
\Entry{\emph{Mirech}, T. 92, s. Nachtrag 5.}
\Entry{\emph{Mirrīkh}, der Planet Mars, 236.}
\Entry{\Pg{245}\emph{Mizādj}, Temperament, astrol. Natur eines Gestirns, s. Nachtrag 5.}
\Entry{\emph{Mobzota} = \emph{mabsūṭa} (fem. v. \emph{mabsūṭ}), ausgebreitet, eben (\emph{planus}), T. 15 (N. 2).}
\Entry{\emph{Muadala} u. \emph{Muaddala} = \emph{muʿaddala} (fem. v. \emph{muʿaddal}), ausgeglichen, korrigiert, 13 (N. 2), T. 36, 54.}
\Entry{\emph{Muʿāmalāt} (pl. v. \emph{muʿāmala}), kaufmännische oder Geschäftsrechnungen, IX.}
\Entry{\emph{Muchre} = \emph{mu’akhkhara}, Abschluss, Ende, hier östliches und westliches Ende der bewohnten Erdhälfte, 9.}
\Entry{\emph{Muharram} = \emph{Muḥarram}, der erste Monat des muhammed. Jahres, XIV, XV, 1, 2, 34, 37, etc. T. 2, 3, etc.}
\Entry{\emph{Muhit} = \emph{muḥīṭ}, Umfang, Peripherie, 18.}
\Entry{\emph{Muht} s. \emph{Mukdh}.}
\Entry{\emph{Mukaam} = \emph{muḳām}, Aufenthalt, Station (der Planeten), 12, 13 (N. 8, 12, 14), T. 54.}
\Entry{\emph{Muḳābala}, Gegenüberstellung, Ausgleichung, VIII; s. auch \emph{Djebr}.}
\Entry{\emph{Mukatil} = \emph{muḳātil}, Kämpfer, Mörder, Beiname des Planeten Saturn, wahrscheinlich nur in Spanien und Nordafrika gebräuchlich, T. 27—29.}
\Entry{\emph{Mukdh} = \emph{mukth} (od. \emph{makth}), Verweilen, Aufenthalt (\emph{mora}), die Zeit, während welcher eine Finsternis total ist, 26, 27, 87.}
\Entry{\emph{Mult} s. \emph{Muhit}.}
\Entry{\emph{Munegim} = \emph{munadjdjim}, Astronom, Astrolog, XXII, 20 (N. 3).}
\Entry{\emph{Mustakim} = \emph{mustaḳīm}, gerade; \emph{elfelek elmustakim} = \emph{al-falak al-mustaḳīm}, die gerade Sphäre, d. h. die Himmelssphäre, wie sie am Aequator erscheint, 18, 20, 25, etc. T. 59—59\textsuperscript{b}.}
\Entry{\emph{Musteri} = \emph{Mushtarī}, der Planet Jupiter, T. 11, 12, 33—38.}
\Entry{\emph{Mustewi} = \emph{mustawī}, eben, gerade, 69, 77; fem. \emph{mustewia} = \emph{mustawiya}, 21.}
\Entry{\emph{Muth} s. \emph{Mukdh}.}
\LCen{\textbf{N.}}
\Entry{\emph{Nadair} s. das folg.}
\Entry{\emph{Nadir} = \emph{naẓīr}, der dem Zenit (\emph{samt al-ra’s}) gegenüberliegende Punkt des Himmels, dann überhaupt der Gegenpunkt irgend eines Punktes am Himmel XX, 97, 98, 101.}
\Entry{\emph{Nāhīd} s. \emph{Anāhīd}.}
\Entry{\emph{Nuzf} = \emph{nuṣf} u. \emph{niṣf}, Hälfte (\emph{dimidium}), T. 73.}
\LCen{\textbf{O.}}
\Entry{\emph{Otari[d]} = \emph{ʿUṭārid}, der Planet Merkur, XXI, T. 17, 18, 51—56.}
\Entry{\emph{Ozari} s. das vorhergeh.}
\LCen{\textbf{R.}}
\Entry{\emph{Rabb}, Herr, Meister, 103.}
\Entry{\emph{Raba} s. \emph{Rabia}.}
\Entry{\emph{Rabe} = pl. v. \emph{Raba} oder \emph{Rabia} s. dieses.}
\Entry{\emph{Rabe elachir} = \emph{Rabīʿ al-ākhir}, der vierte muhammed. Monat, XIV, XV, 34, 84, 86, 89, T. 2, 3, etc}
\Entry{\emph{Rabe elawel} = \emph{Rabīʿ al-awwal}, der dritte muhammed. Monat, XIV, XV, 34, T. 2, 3, etc.}
\Entry{\emph{Rabia} = \emph{rābiʿ}, fem. \emph{rābiʿa}, (der, die) vierte; in der Rechnung mit Sexagesimalbrüchen die \emph{partes quartae}, d. h. die Vielfachen von \FracT{1}{60\textsuperscript{4}}, 15 (N. 26).}
\Entry{\emph{Race} = \emph{ra’s}, Kopf; wahrscheinl. soll \emph{race} Ablativ von \emph{rac} sein; \emph{Race elhamel} = \emph{ra’s alḥamal}, Kopf, Anfang (des Zeichens) des Widders, 20.}
\Entry{\emph{Rageb} s. \emph{Regeb}.}
\Entry{\emph{Ramadham} = \emph{Ramaḍān}, der neunte muhammed. Monat, der Fastenmonat XIV, XV, 34, 37, 67, 68, T. 2, 3, etc.}
\Entry{\emph{Raz} s. \emph{Race}.}
\Entry{\emph{Regeb} = \emph{Radjab}, der siebente muhammed. Monat XIV, XV, 34, 38, 39, T. 2, 3, etc.}
\LCen{\textbf{S.}}
\Entry{\emph{Saaben} s. \emph{Shabin}.}
\Entry{\emph{Safar} s. \emph{Zafar}.}
\Entry{\emph{Ṣāḥib}, Herr, Hausherr, Besitzer, in der Astrol. \emph{Dominus} eines Zeichens, oder eines Teils eines Zeichens, 103.}
\Entry{\emph{Sana kabīsa}, Schaltjahr, 34.}
\Entry{\emph{Scabin} s. \emph{Shabin}.}
\Entry{\emph{Scawal} s. \emph{Shawel}.}
\Entry{\emph{Sceir} = \emph{sair}, Gang, Lauf, Bahn, XXI.}
\Entry{\emph{Sewil} s. \emph{Shawel}.}
\Entry{\emph{Shabin} = \emph{Shaʿbān}, der achte muhammed. Monat XIV, XV, 34, 67, 68, T. 2, 3, etc.}
\Entry{\emph{Sharaf} (pl \emph{ashrāf}), Höhe, Erhöhung, Auszeichnung; in der mittelalterl. Astrologie \emph{exaltatio} XXI, 104.}
\Entry{\emph{Shawel} (auch \emph{Shavvel}) = \emph{Shawwāl}, der zehnte muhammed. Monat XIV, XV, 34, 39, T. 2, 3, etc.}
\Entry{\Pg{246}\emph{Shemeli} = \emph{shamālī}, nördlich, 13, 16, 18, 29 (N. 5, 12, 13).}
\Entry{\emph{Shemelia} = \emph{shamālīya}, fem. des vorhergeh. 29 (N. 5, 13).}
\Entry{\emph{Shems} = \emph{Shams}, Sonne, 58, T. 21—26.}
\Entry{\emph{Shoa} = \emph{shuʿāʿ} (pl. \emph{shuʿuʿ} und \emph{shuʿāʿāt}), Strahl eines Gestirns, z. B. der Sonne, 31 (N. 6), T. 91; \emph{matrak elshoa} s. \emph{Matrak}.}
\Entry{\emph{Shohor} = \emph{shuhūr}, pl. v. \emph{shahr}, Monat, T. 9; s. auch \emph{filshohor} (unter \emph{fi}).}
\Entry{\emph{Ṣifr}, leer, Null, 35.}
\Entry{\emph{Sohor} s. \emph{Shohor}.}
\Entry{\emph{Ṣūra}, Gestalt, Figur; \emph{ṣūrat al-arḍ}, Abbildung (Figur) der Erde, IX.}
\Entry{\emph{Szukuf} s. \emph{Zukut}.}
\Entry{\emph{Szukut} s. \emph{Zukut}.}
\LCen{\textbf{T.}}
\Entry{\emph{Ṭabaḳāt} (pl. v. \emph{ṭabaḳa}), Klassen; \emph{ṭabaḳāt alumam}, Klassen der Völker, IX; s. auch \emph{Umam}.}
\Entry{\emph{Tabeb} = \emph{ṭabīb}, Gelehrter, Arzt XXII, 20.}
\Entry{\emph{Tadil} = \emph{taʿdīl}, Gleichung (der Sonne, des Mondes und der Planeten), wird im lat. Text durch \emph{aequatio}, \emph{coaequatio} und \emph{examinatio} wiedergegeben, 9, 10, 46 etc. T. 21—56.}
\Entry{\emph{Tarbea} = \emph{tarbīʿ}, Geviert- oder Quadratschein (Astrol.) T. 91.}
\Entry{\emph{Ta’rīkh}, Zeitrechnung, Chronik, Datum, IX; \emph{Ta’rīkh al-ṣufr}, die spanische Zeitrechnung, 35; s. auch \emph{Acofra}.}
\Entry{\emph{Tedewir} = \emph{tadwīr}, Umdrehung (in einem Kreise); \emph{felek eltedewir} = \emph{falak al-tadwīr}, der Epizykel, T. 9 (N. 20).}
\Entry{\emph{Tethlith} = \emph{tathlīth}, Gedritt- oder Trigonalschein (Astrol.) T. 91.}
\Entry{\emph{Tezdiz} = \emph{tasdīs}, Gesechst- oder Hexagonalschein (Astrol.) T. 91.}
\Entry{\emph{Tezweit} s. \emph{Tezwiet}.}
\Entry{\emph{Tezwiet} = \emph{taswiya}, Gleichstellung, Anordnung, Verteilung, 25, 96, T. 79.}
\Entry{\emph{Thaur}, Stier, das Tierkreiszeichen des Stiers (\emph{Taurus}) T. 59\textsuperscript{a}.}
\Entry{\emph{Thedewir} s. \emph{Tedewir}.}
\Entry{\emph{Thelide} u. \emph{Thelidhe} = pl. v. \emph{Thelidha}, s. d. folg.}
\Entry{\emph{Thelitha} = \emph{thālitha}, fem. v. \emph{thālith}, (die) dritte, in der Rechnung mit Sexagesimalbrüchen die \emph{partes tertiae}, d. h. die Vielfachen von \FracT{1}{60\textsuperscript{3}}, 15 (N.).}
\Entry{\emph{Theni} = \emph{thānī}, (der) zweite, 12.}
\Entry{\emph{Thenia} = \emph{thāniya}, fem. des vorhergeh., Sekunde, in der Rechnung mit Sexagesimalbrüchen die \emph{partes secundae}, d. h. die Vielfachen von \FracT{1}{60\textsuperscript{2}}, XXIII, XXV, 11, 14, 15, 36, 69. T. 4. 5, etc.}
\Entry{\emph{Thuid} s. \emph{Thuld}.}
\Entry{\emph{Thuld} = \emph{thulth}, ein Drittel, 9.}
\Entry{\emph{Thur} s. \emph{Thaur}.}
\LCen{\textbf{U.}}
\Entry{\emph{Udjain} s. \emph{Arin}.}
\Entry{\emph{Ule} = \emph{ūlā}, fem. v. \emph{awwal}, (die) erste, T. 2, 3, etc.}
\Entry{\emph{Umam} (pl. v. \emph{umma}), Völker, Nationen.}
\Entry{\emph{Uzain}, arab. Form für das ind. \emph{Udjain}, s. \emph{Arin}.}
\LCen{\textbf{W.}}
\Entry{\emph{Wa}, arab. Praepos., und; z. B. \emph{wakhod} = \emph{wakhudh}, und nimm XXII, 27 (N. 18); \emph{wahezatu} = \emph{wakhāṣṣathu}, und seine Anomalie T. 6—8, s. auch \emph{Heza}.}
\Entry{\emph{Wabāl}, Schaden, 161.}
\Entry{\emph{Wacat} = \emph{wasaṭ} (od. \emph{wasṭ}), Mitte, Mittel, mittlere Bewegung (der Sonne, des Mondes und der Planeten), im Text und in den Tafeln meistens durch \emph{medialitas} wiedergegeben, 7—12 etc., 41, T. 4—20, etc. \emph{wacat alkamar} = \emph{wasaṭ al-ḳamar}, Mittellauf (mittlere Bewegung) des Mondes, T. 6—8.}
\Entry{\emph{Wadjh}, pl. \emph{wudjūh}, vordere Seite, Antlitz, Art und Weise, etc.; in der Astrologie der dritte Teil (10°) eines Tierkreiszeichens (lat. \emph{decanus}, auch \emph{facies}) 104.}
\Entry{\emph{Wakhod mebibelche} XXII, 27 (N. 18).}
\Entry{\emph{Wazat} s. \emph{Wacat}.}
\LCen{\textbf{Y.}}
\Entry{\emph{Yle} s. \emph{Ule}.}
\LCen{\textbf{Z.}}
\Entry{\emph{Zafar} = \emph{Ṣafar}, der zweite muhammed. Monat, XIV, XV, 2, 34, 42, 43, 45 etc. T. 2, 3, 4 etc.}
\Entry{\emph{Zahat} s. \emph{Caat}.}
\Entry{\emph{Zare} s. \emph{Care}.}
\Entry{\emph{Zenia} s. \emph{Thenia}.}
\Entry{\emph{Zich} = \emph{zīdj} (pers. \emph{zīg}) astronomisches Tafelwerk, VIII, 1, 32, etc. T. 116; \emph{zīdj al-shāh} oder \emph{al-shahriyār}, die Tafeln des \Name{Shāh} (des Königs) = die persischen Tafeln, 32,}
\Entry{\Pg{247}33, 52, etc.; s. auch Namen- und Sachregister unter „Tafeln“.}
\Entry{\emph{Zīg} s. \emph{Zich}.}
\Entry{\emph{Ẓill}, Schatten, die trigon. Funktion der \emph{Tangens} und \emph{Cotangens} 77; s. auch \emph{Dhel}.}
\Entry{\emph{Zohal} = \emph{Zuḥal}, der Planet Saturn, T. 9, 10, 27—32.}
\Entry{\emph{Zohara} = \emph{Zuhara}, der Planet Venus, XXII, T. 45, 47, 49, 50.}
\Entry{\emph{Zohari} = \emph{zuharī}, zur Venus gehörig, T. 15, 16.}
\Entry{\emph{Zukut} = \emph{suḳūṭ}, (das) Fallen, Hineinfallen; in der Astron. die Phase einer Finsternis vom Beginn bis zur Totalität, in diesem Werke durch \emph{casus} wiedergegeben, sonst durch \emph{immersio}, 26, 27, 87, T. 73, 78.}
\Entry{\emph{Zukuz} s. \emph{Zukut}.}
\LCen{II. Ägyptische (koptische) Monatsnamen (Tab. 2\textsuperscript{b}).}
(Die koptischen Monatsnamen sind in diesen Tafeln dem oberägyptischen (thebanischen) Dialekt entnommen, in Klammern habe ich auch die Formen des unterägyptischen (memphitischen) Dialektes beigefügt).\par
1. | Tut = thowt (thōwt) | griech. | \Gr{θώθ} 2. | Beba = paape (paopi) | — | \Gr{φαωφί} 3. | Hettur = hatōr (athōr) | — | \Gr{ἀθύρ} 4. | Keihec = kiakh (khoiak) | — | \Gr{χοιάκ} 5. | Tuba = tōbe (tōbi) | — | \Gr{τυβί} 6. | Amushir = \textsuperscript{e}mshir (mekhir) | — | \Gr{μεχίρ} 7. | Burimihez = parmhāt (phamenōth) | — | \Gr{φαμενώθ} 8. | Burmuda = parmūte (pharmūthi) | — | \Gr{φαρμουθί} 9. | Besenz = pashons (pakhōn) | — | \Gr{παχών} 10. | Buba = paōne (paōni) | — | \Gr{παϋνί} 11. | Abib = epep (epēp) | — | \Gr{ἐπιφί} 12. | Muzre = mesōrē (mesōrē) | — | \Gr{μεσορή}\par
\LCen{III. Persische Monatsnamen (Tab. 2\textsuperscript{a}).}
\LCen{(\emph{māh} = Monat)}
1. | Affrordinme | = Farwardīn-māh. 2. | Azdihestme | = Ardībihist-māh. 3. | Chordezme | = Khurdādh-māh. 4. | Tiierme | = Tīr-māh. 5. | Merdezme | = Murdādh-māh. 6. | Shaharirme | = Shahrīwar-māh. 7. | Meherime | = Mihr-māh. 8. | Abenme | = Ābān-māh. 9. | Adarme | = Ādhar-māh. 10. | Dime | = Dai-māh. 11. | Bahamanme | = Bahman-māh. 12. | Izfindarme | = Isfandārmadh-māh.\par
\LCen{\Pg{248}IV. Syrische (Seleucid.) Monatsnamen (Tab. 3\textsuperscript{a}).}
\LCen{(\emph{Nomina mensium Romanorum}).}
1. | Tisrin elawel | = Teshrīn q\textsuperscript{e}dīm (I.) | = October | (des julian. Jahres). 2. | Tisrin elachir | = Teshrīn ḥ\textsuperscript{e}rai (II.) | = November | ( — — ). 3. | Keinun elawel | = Kānūn q\textsuperscript{e}dīm (I.) | = December | ( — — ). 4. | Keinun elachir | = Kānūn ḥ\textsuperscript{e}rai (II.) | = Januarius | ( — — ). 5. | Sabat | = Sh\textsuperscript{e}bāṭ | = Februarius | ( — — ). 6. | Adar | = Ādār | = Martius | ( — — ). 7. | Nizan | = Nīsān | = Aprilis | ( — — ). 8. | Iiar (Iyar) | = Iyār | = Maius | ( — — ). 9. | Heziren | = Ḥ\textsuperscript{e}zīrān | = Junius | ( — — ). 10. | Temuz | = Tāmūz | = Julius | ( — — ). 11. | Ab | = Āb | = Augustus | ( — — ). 12. | Elul | = Īlūl | = September | ( — — ).\par
\ChHead{I01938}{\Pg{249}Namen- und Sachregister.}{Namen- und Sachregister.}{Namen- und Sachregister}
\LCen{\textbf{A.}}
\Entry{Abacus X.}
\Entry{ʿAbbās b. Saʿīd al-Djauharī 32.}
\Entry{Abraham b. ʿEzrā 41, 51, 99.}
\Entry{Abū’l-Ḥasan ʿAlī v. Marokko 71.}
\Entry{Abū Isḥāḳ al-Naḳḳāsh s. al-Zarḳālī.}
\Entry{Abū Naṣr Manṣūr s. Manṣur b. ʿAlī b. ʿIrāḳ.}
\Entry{Abū’l-Wefā 77, 78.}
\Entry{Adam 35, T. 1.}
\Entry{Adelhard s. Athelhard.}
\Entry{Adiectiones XVIII.}
\Entry{Aequans 47, 48, 50, 233.}
\Entry{Aequatio s. Examinatio.}
\Entry{— domorum, s. Häuser, astrolog.}
\Entry{— nychthemerōn 80.}
\Entry{Aequatorial-Stunden (gleiche) 24, 76, 81, 84.}
\Entry{Aera Arabum (od. der \emph{Hidjra}) VII, IX, 1—3, 33—39, 106; — Augusti (od. Alexandrina) XVI; — Coptorum XV; — Diocletiani XV; — Domini (christl., julian.) XVII, 3, 4, 35, 36, 102; — Nabonassaris XVI; — Philippi Aridaei XVI; — Romanorum (Seleucid.) 2—4, 6, 7, 34—40, 81; — spanische (\emph{acofra}) XVIII, 3, 35; — Yezdegirds VII, VIII, XV, 33, 37, 106. T. 1.}
\Entry{Aḥmed b. al-Muthannā 51.}
\Entry{Albohazen 105.}
\Entry{Albumasar 105.}
\Entry{Alcabitius s. Ḳabīṣī.}
\Entry{Algebra (al-Khwārizmīs) VIII, XII.}
\Entry{Alienatio 103, 104, T. 116.}
\Entry{Alexander, der Grosse, 5, 34, 35, 38, T. 1.}
\Entry{Almagest, der, des Ptolemäus XI, 2, 16, 18, 33, 44, 70, etc.}
\Entry{Altitudo s. Höhe.}
\Entry{Ammonius s. Emirethius.}
\Entry{\Gr{ἀναπλήρωσις} = das Wiedervollmachen (des Mondes, od. der Sonne bei Finsternissen) 88.}
\Entry{Andersen, D. VI.}
\Entry{Anni collecti XV, XVII, 4—7, 23, 36, etc. T. 2, 3, 4, 6, etc.}
\Entry{— plani (vel expansi, singuli, residui) XV, 4—7, 23, 36, etc. T. 2, 3, 4, 6, etc.}
\Entry{— vagi (der Ägypter) 38.}
\Entry{Annus Arabum, Beschreibung desselbcn, 2, 34; Verwandlung desselben in römische Jahre, 6—7, 38—40, T. 3, 3\textsuperscript{a}.}
\Entry{— bissextus od. bissextilis (Schaltjahr) XVII, XVIII, 6—7, 34, 35, T· 3\textsuperscript{a}.}
\Entry{— Persarum, s. Aera Yezdegirds.}
\Entry{— Romanorum vel Alexandri, Beschreibung desselben, 2—4, 34—36; Auffindung desselben 6—7, 38—40, T. 1, 3.}
\Entry{Anomalia s. Argumentum.}
\Entry{Antiochia 83 (N. 2), 95, 96.}
\Entry{Apogeum s. Sublimatio.}
\Entry{Apsidenlinie 65.}
\Entry{Argumentum (Anomalia, \emph{Heza}) XIV, 9—12, 43—46, 48—55, 67, 82—85, 93, T. 6—9, 11, 13, 15—18, 27—56, 69—72.}
\Entry{— (examinatum, od. aequatum) 11—13, 14, 52—57, 62—64.}
\Entry{— (Grösse, mit der man in eine Tafel eintritt) 19, 20, 55, 92.}
\Entry{— (latitudinis lunae) 23, 24, 26, 27, 29, 58, 59, 68, 82, 84—86, 94, T. 69—76, 78.}
\Entry{— (Verfahren, log. Schluss) 13, 56.}
\Entry{— (ratum) 25, 84.}
\Entry{Arin VII, XVIII, 1, 8, 9, 17—19, 33, 41, 43, 68, 72.}
\Entry{Arkand, das Buch al-, s. Khaṇḍakhādyaka.}
\Entry{Āryabhaṭṭa (od. Āryabhaṭa) 42.}
\Entry{Ārya-Siddhānta s. Siddhāntas.}
\Entry{Ascendens s. Horoscopus.}
\Entry{Ascensional-Differenz 74—76, 92.}
\Entry{Ascensiones obliquae XII, 20, 21, 73—76, 92, 93, 100—102.}
\Entry{\Pg{250}Ascensiones rectae (= Rectascension) 17—20, 72—76, 93, 99, 100, 102.}
\Entry{Asín, Miguel, XI, XVII.}
\Entry{Astrolabium IX, X, XX, 18, 71.}
\Entry{Aszendent s. Ascendens.}
\Entry{Athelhard v. Bath VI—X, XII, XIII, XXIIl (N. 2), 1, 37, 69, 71, 80, 96, 236, T. 116.}
\Entry{Aug s. Sublimatio.}
\Entry{Augustus (Kaiser) XVI, XVII.}
\Entry{Azin s. Arin.}
\LCen{\textbf{B.}}
\Entry{Baghdād 74.}
\Entry{al-Battānī, Muḥ. b. Djābir b. Sinān (und seine astron. Tafeln, ed. Nallino) IX, XIII, XV, XVI, XVIII, XXI, XXIII, XXIV, 32, 34, 35, 38—50, 52, 54—60, 62—66, 69, 71—97, 99, 100, 102—106, 233, 234, 236.}
\Entry{Bernelinus X.}
\Entry{Bernhelmus s. das vorhergeh.}
\Entry{Besthorn, R. O., V, XXV.}
\Entry{Bewegung, mittlere (der Sonne) XIV, XVIII, 7—9, 23, 33, 36. 41—44, 65, 67, 82, 84, 85, 105, 106, 235, T. 4, 5.}
\Entry{— mittlere (des Mondes) XIV, XVIII, 7, 8, 10, 23, 33, 36, 41—43, 45, 46, 65, 67, 82, 84, 85, 105, 106, T. 6, 7, 8.}
\Entry{— mittlere (der obern Planeten) XIV, XVIII, 7, 8, 10—12, 36, 41—44, 51—54, 63, 64, 105, 106, T. 9—14.}
\Entry{— mittlere (des Drachenkopfes) XIV, XIX, 7, 8, 12, T. 19, 20.}
\Entry{— mittlere (der Anomalie der untern Planeten) 54, T. 15—18.}
\Entry{— wahre (d. h. ungleiche, des Mondes) 22, 23, 28, 78, 79, 81, 83, 105, T. 61—66.}
\Entry{— wahre (der Sonne) 22, 23, 78, 79, 81, 83, 105, T. 61—66.}
\Entry{Bhāskara, 70.}
\Entry{Billeter, G. Vl.}
\Entry{al-Bīrūnī, Muḥ. b. Aḥmed, 37, 38, 44, 49, 51, 66, 79, 89, 90, 105, 235.}
\Entry{Björnbo, A. V, VII, X, XI, XIII, XXIV, 68, 69—71, 76, 77, 102.}
\Entry{Boll, F. 105.}
\Entry{Boncompagni, B. VIII.}
\Entry{Bouché-Leclercq, A. 105.}
\Entry{Brahmagupta 32, 42, 45, 79, 90.}
\Entry{v. Braunmühl, A. 71.}
\Entry{Breite, des Mondes 14, 27, 29, 58, 59, 66—68, 86, 88, 94, T. 21—26.}
\Entry{— der Planeten, 14, 60—64, S. 27—56.}
\Entry{Breite, scheinbare, des Mondes (durch die Parallaxe hervorgebracht) 94.}
\Entry{— geograph. eines Ortes (Bestimmung derselben) 18, 28, 71.}
\Entry{Brevis circulus s. Epicyklus.}
\Entry{Broger, M. 95 (N. 1).}
\Entry{Bukhtanaṣsar s. Nabonassar.}
\Entry{Burgess, E. 42, 45, 46, 51, 52, 58—61, 68, 75, 78—80, 86, 90, 92.}
\LCen{\textbf{C.}}
\Entry{Caldei 9, 11, 43.}
\Entry{Caput draconis s. Knotenpunkte (des Mondes).}
\Entry{Carra de Vaux 78.}
\Entry{Casae s. Häuser.}
\Entry{Casus 26, 27, 87—89, 95, s. auch Tiefstand.}
\Entry{Cauda draconis s. Knotenpunkte (des Mondes).}
\Entry{Celada (Kardinal) XI.}
\Entry{Centrum (astron.) 11, 48—54, 57, 58. s. auch Examinatio centri.}
\Entry{— examinatum vel aequatum 11, 12, 52—55, 57.}
\Entry{— ultimum 11, 53, 54.}
\Entry{Chaldei s. Caldei.}
\Entry{Chasles, M. VII, X, 43, 49, 50.}
\Entry{Cheikho, L. IX (N. 3).}
\Entry{Cifra s. Null.}
\Entry{Circulus aequinoctialis 18—21, 25.}
\Entry{— excentricus 26, 44, 47.}
\Entry{Circumpolarsterne 71.}
\Entry{Coaequatio s. Examinatio.}
\Entry{Computatio XIV, 59, T. 21—26.}
\Entry{Computus (Gerlandi) X.}
\Entry{Conversio annorum s. Umwandlung.}
\Entry{Corduba (Cordova) VII, XII, 25, 33, 81, 83—85, 92—97, 100, 106.}
\Entry{Cotangens s. Umbra.}
\Entry{Curtze, M. XXIII.}
\LCen{\textbf{D.}}
\Entry{Darius Medus 105.}
\Entry{Decani s. Facies.}
\Entry{Defectus s. Verfinsterung.}
\Entry{Deferens 16, 17, 57, 60, 61, 233, 234.}
\Entry{Deiectio s. Tiefstand.}
\Entry{Deklination (Obliquatio) der Sonne 13, 18, 19, 58, 91, T. 21—26.}
\Entry{— irgend eines Punktes der Ekliptik 74, 75, s. auch Ekliptik.}
\Entry{Delambre 60.}
\Entry{Detrimentum s. Alienatio.}
\Entry{Dieterici, F. 105.}
\Entry{Digiti = Teile des Gnomon 20—22, T. 60.}
\Entry{\Pg{251}Digiti = Teile des Mond- bezw. Sonnendurchmessers 26, 27, 87—89, 95.}
\Entry{Dignitates s. Erhöhungen.}
\Entry{Diluvium 3, 35, T. 1.}
\Entry{Diocletianus (Kaiser) XV, T. 1.}
\Entry{Dispositio (casarum duodecim) s. Häuser, astrol.}
\Entry{Distantia definita 16, 68.}
\Entry{Distanz, geozentr. des Epizykelzentrums 48, 49.}
\Entry{Diversitas aspectus vel aspectuum s. Parallaxe.}
\Entry{— respectus s. dasselbe.}
\Entry{Djābir b. Aflaḥ 69.}
\Entry{Domicilia 103, 106, T. 116.}
\Entry{Domini 31, 103, 104, T. 116.}
\Entry{Dorotheus 99, 100.}
\Entry{Dozy, R. 36.}
\Entry{Drachenkopf s. Knotenpunkte (des Mondes).}
\Entry{Drachenschwanz s. dasselbe.}
\Entry{Dracones s. dasselbe.}
\Entry{Durchmesser (rota) scheinbarer (des Mondes) 23, 78—79, 90, T. 61—66.}
\Entry{— scheinbarer (der Sonne) 22—23, 78—79, T. 61—66.}
\Entry{— des Erdschattens 90, 91, T. 61—66.}
\LCen{\textbf{E.}}
\Entry{Eclipsis s. Verfinsterung.}
\Entry{Ekliptik 44, 47, 58—61, 63, 72—74, 76, 96—101; Schiefe derselben 19, 33, 58, 72, 105.}
\Entry{Ekliptik-Zenitdistanz 92, 93.}
\Entry{Emersio s. Respiratio.}
\Entry{Emirethius (?), vielleicht Eumathius (wahrscheinl. = Ammonius), dessen Kanon (astron. Tafeln) von al-Zarḳālī verbessert worden sein soll (vergl. Nachtrag 5) T. 7, 92.}
\Entry{\Gr{ἔμπτωσις} = das Hineinfallen 87.}
\Entry{Epicyclus XX, XXI, 44, 47—49, 51, 57, 60, 61, 234; Radius desselben beim Mond 46, bei den Planeten 48.}
\Entry{Era s. Aera.}
\Entry{Erdschatten s. Umbra terrae.}
\Entry{Erhöhungen 103, 104, 106, T. 116.}
\Entry{Eumathius s. Emirethius.}
\Entry{Evectio 45.}
\Entry{Exagonum s. Sextilschein.}
\Entry{Exaltatio s. Erhöhung.}
\Entry{Examen s. das folg.}
\Entry{Examinatio (Gleichung) der Sonne, des Mondes und der Planeten XIV, 9, 10, 24, 43—46, 82, 83, T. 21—26.}
\Entry{— argumenti (= anomaliae, \emph{elheza}) 10, 11, 48—54, 233—235, T. 27—56.}
\Entry{Examinatio centri 11, 12, 48—54, 233, 234, T. 27—56.}
\Entry{Exzentrizität, der Planetenbahnen 47, 48, 234.}
\Entry{— der Sonnenbahn 45.}
\LCen{\textbf{F.}}
\Entry{Facies (= Decanus), der dritte Teil (10°) eines Tierkreiszeichens, 16, 68, 103, 104, T. 116.}
\Entry{Fall s. Tiefstand.}
\Entry{Feria = Wochentag 1, 5—7, 36, 37.}
\Entry{Fines s. Grenzen.}
\Entry{Finsternisse s. Verfinsterung.}
\Entry{Fleischer, H. L. 105.}
\LCen{\textbf{G.}}
\Entry{Gegenschein 99.}
\Entry{Geib s. Sinus.}
\Entry{Gerbert (Pabst Sylvester II.) X.}
\Entry{Gerhard von Cremona VIII, 69.}
\Entry{Gerlandus X.}
\Entry{Ghoarizmi s. Khwārizmī.}
\Entry{Gleichung der Anomalie und des Centrums (bei Battānī) 48, 50.}
\Entry{— des Apogeums 50.}
\Entry{— der Apsis 51.}
\Entry{— der Konjunktion 51.}
\Entry{Gleichungen (der Sonne, des Mondes, der Anomalie, des Centrums) s. Examinatio.}
\Entry{— (der Planeten) 33, 49, 55, 105; s. auch Examinatio (argumenti und centri).}
\Entry{Gnomon 72, 74—76.}
\Entry{Goebel, J. XXII (N. 1).}
\Entry{Gonzalez XVlI (N.)}
\Entry{Greenwich 83, 85.}
\Entry{Grenzen (ungleiche Teile der Tierkreiszeichen) 104, 105, T. 116.}
\Entry{Gründe der Tafeln des Khwārizmī 41, 51.}
\LCen{\textbf{H.}}
\Entry{Ḥabash, der Rechner, 66, 76, 77.}
\Entry{Halbierung der Gleichung (der Planeten) 49—52.}
\Entry{Ḥarrān 74.}
\Entry{Haskins, C. H. VII, X, 236.}
\Entry{Häuser, die 12 astrologischen, 25; Verteilung (aequatio, dispositio) derselben 29, 30, 96—98, 106, T. 79—90.}
\Entry{Heiberg, J. L. XIII, XXIV, XXV, 44, 57, 74, 81, 90, 233.}
\Entry{Henry, C. XXIII.}
\Entry{Hermes Trismegistos XXII.}
\Entry{Hermannus Contractus X.}
\Entry{— Dalmata XIII, XVIII (N.).}
\Entry{\Pg{252}Heza s. Argumentum.}
\Entry{Höhe der Sonne (artifa solis) 21—22, 76, 77.}
\Entry{Horae aequales s. Aequatorial-Stunden; — inaequales s. Zeitstunden.}
\Entry{— diurnae s. Tagesstunden.}
\Entry{— nocturnae s. Nachtstunden.}
\Entry{Horoscopi signorum (= Aufgänge der Tierkreiszeichen) s. Signum, und Glossar, s. v. Matale.}
\Entry{Horoscopus (Ascendens), der zu einer bestimmten Zeit aufgehende Punkt der Ekliptik, 25, 28—31, 91—94, 97, 98, 100, 101, T. 79.}
\Entry{Houtsma, M. Th. XXV.}
\LCen{\textbf{I.}}
\Entry{Ibn Abī Uṣaibiʿa VII.}
\Entry{— al-Adamī 33, 49.}
\Entry{— ʿEzrā s. Abraham b. ʿEzrā.}
\Entry{— Hibintā 43, 46, 99, 100, 106.}
\Entry{— al-Ḳifṭī VII, 33.}
\Entry{— Ṣāʿid s. Ḳāḍī Ṣāʿid.}
\Entry{— Yūnus 47.}
\Entry{Ibrāhīm al-Fazārī VIII, 32, 33.}
\Entry{Ideler, L. XVIII, 36.}
\Entry{Immersio s. Casus.}
\Entry{Intercalation (des Schalttages) XV, 34.}
\Entry{Interstitium 24, 29, 93.}
\Entry{Isidor von Sevilla XVIlI.}
\LCen{\textbf{J.}}
\Entry{Jahr, arabisches, s. Annus Arabum.}
\Entry{— römisches (seleucid.) s. Annus Romanorum.}
\Entry{— siderisches (Sternjahr) 42, 65, 66, 102, 105, 235.}
\Entry{— tropisches 42, 66, 102.}
\Entry{Johannes de Sacrobosco XXIII (N. 1).}
\Entry{— von Sevilla Xl.}
\Entry{Jordanus Nemorarius XI.}
\Entry{Judices (= Domini) 104, T. 116.}
\LCen{\textbf{K.}}
\Entry{al-Ḳabīṣī 99, 105.}
\Entry{Ḳāḍī Ṣāʿid VII, IX, 33.}
\Entry{Kardadja, Teilung desselben 70.}
\Entry{Karpinski, L. C. XII.}
\Entry{Kaurezmi s. Khwārizmī.}
\Entry{Khaṇḍakhādyaka 79, 90.}
\Entry{al-Khwārizmī, Muh. b. Mūsā VII—X, XII, XIII, XV, XXI, XXIl, XXIV, 1, 32—35, 38—42, 45—47, 49—60, 62—66, 68—75, 77—81, 86, 87, 90—97, 99—103, 105, 106, 233—236, T. 116.}
\Entry{al-Kindī 105.}
\Entry{Knotenlinie, des Mondes 65.}
\Entry{Knotenpunkte, des Mondes 12, 14, 15, 27, 41, 55, 65, 67, 68.}
\Entry{— der Planeten 15, 64.}
\Entry{Konjunktion und Opposition (Syzygien) der Sonne und des Mondes XIX, 23—29, 33, 81—86, 89, 92, 94—96, 106, T. 69—72.}
\Entry{— scheinbare, von Sonne und Mond 94, 95.}
\Entry{Kreis, exzentrischer s. Circulus excentricus.}
\LCen{\textbf{L.}}
\Entry{Länge, mittlere s. Bewegung, mittlere.}
\Entry{Länge, wahre, des Mondes 10, 14, 16, 33, 45, 46, 58, 59, 66—68, 81—86, 93, T. 6—8, 21—26.}
\Entry{— — der Sonne 9, 10, 16, 33, 43—45, 66, 67, 81—86, T. 4, 5, 21—26.}
\Entry{— — der obern Planeten 10, 11, 33, 46—54, 60, 62, T. 9—14, 27—44.}
\Entry{— — der untern Planeten 12, 33, 54, 55, 60, 62, T. 15—18, 45—56.}
\Entry{— — des Drachenkopfes 12, 55, 58, 59, 67, 68, T. 19, 20.}
\Entry{Latitudo lunae, etc., s. Breite.}
\Entry{— regionum (habitationum) s. Breite, geogr.}
\Entry{Liber Embadorum X.}
\Entry{Lippert, J. 33.}
\Entry{London, Meridian von, XVIII.}
\Entry{Longinquitas maxima lunae s. Spatium longinquum.}
\Entry{— minima lunae s. Spatium propinquum.}
\Entry{Loth, O. 105.}
\LCen{\textbf{M.}}
\Entry{al-Madjrīṭī s. Maslama.}
\Entry{al-Ma’mūn, Khalife VIII, 32, 43, 47, 106.}
\Entry{Manitius, K. 44, 57, 74, 81, 90, 233.}
\Entry{al-Manṣūr, Khalife 70.}
\Entry{— b. ʿAlī b. ʿIrāḳ 49.}
\Entry{Maslama b. Aḥmed al-Madjrīṭī VII—X, XIIl, XV, XXl, XXII, 32—35, 39, 40, 77, 81, 86, 90, 100, 102, 103, 105, 106.}
\Entry{Medialitas s. Bewegung, mittlere.}
\Entry{Mediocritas s. dasselbe.}
\Entry{Medium coelum 25, 28, 29, 91—94.}
\Entry{Medius cursus s. Bewegung, mittlere.}
\Entry{Megistophiel XXII.}
\Entry{Mekka 74.}
\Entry{Menelaus, Satz des, 74.}
\Entry{Mephistopheles XXII.}
\Entry{Meridian-Distanz 92.}
\Entry{\Pg{253}Monat, anomalistischer 64.}
\Entry{Monate, arabische, Beginn derselben 2, 5, 36, 37, T. 2; Namen derselben XIV, XV, 2, 34, T. 2, 3, 4, etc. und Glossar.}
\Entry{— ägyptische od. koptische 37, 38, T. 2\textsuperscript{b}; Namen derselben T. 2\textsuperscript{b} und Glossar.}
\Entry{— persische 37, T. 2\textsuperscript{a}; Namen derselben T. 2\textsuperscript{a} und Glossar.}
\Entry{— römische (seleucid.), Beginn derselben 6, 7, 38—40, T. 3\textsuperscript{a}; Namen derselben T. 3\textsuperscript{a} und Glossar.}
\Entry{Mond s. Bewegung, Breite, Länge, Sublimatio, Durchmesser, Examinatio, Verfinsterung; Erscheinen desselben s. Neumond.}
\Entry{Mondbahn, Schiefe derselben zur Ekliptik 59.}
\Entry{Mondknoten, Länge derselben, s. Länge des Drachenkopfes.}
\Entry{\Gr{μονή} = das Bleiben, Verweilen s. Mora.}
\Entry{Mora 26, 27, 87—89.}
\Entry{Motus verus vel inaequalis s. Bewegung, wahre.}
\Entry{Muḥammed b. Mūsā al-Khwārizmī s. al-Khwārizmī.}
\Entry{Muḥammed b. Mūsā b. Shākir VIII.}
\Entry{Multiplikationstafel für Sexagesimalteile 68, T. 57\textsuperscript{b}.}
\LCen{\textbf{N.}}
\Entry{Nabonassar XVI, 35, T. 1.}
\Entry{Nabukodonossor s. das vorhergeh.}
\Entry{Nachtbogen, des Ascendenten 97.}
\Entry{Nachtstunden 20, 25, 97, 98.}
\Entry{Nallino, C. A. IX, XIII, XV, XVI, XVIII (N.), XXI—XXIII (N.), XXIV, 32, 34, 38, 43—48, 54—58, 60, 63, 65, 66, 71—73, 76—78, 80—82, 86, 87, 90—92, 94—96, 99, 100, 102, 103, 105, 233, 236; s. auch al-Battānī.}
\Entry{Neumond, sein Erscheinen, 16, 17, 66—68, T. 57\textsuperscript{a}.}
\Entry{Notae, od. Notulae (auch Signa) 5, 34, 37, 39, 82.}
\Entry{Null (\emph{cifra}) 8, 10, 36; Zeichen dafür XXIII, 8.}
\LCen{\textbf{O.}}
\Entry{Obliquatio s. Deklination.}
\Entry{Ocreat, N. XXIII (N. 2).}
\Entry{Ophiel XXII.}
\Entry{Oppolzer, Th. 89. 95.}
\Entry{Opposition s. Konjunktion.}
\Entry{Ort der Strahlenwerfung s. Radiatio stellarum.}
\Entry{Örter, mittlere der Planeten s. Bewegung, mittlere.}
\Entry{— wahre der Planeten s. Länge, wahre.}
\Entry{Ortus iuxta circulum aequinoctialem s. Ascensiones rectae.}
\LCen{\textbf{P.}}
\Entry{Panchasiddhāntikā (= das Buch der fünf Siddhāntas) 46, 64, 68, 75, 90, 235.}
\Entry{Parallaxe des Mondes in Länge 28, 29, 91—93, 95, 96, 106, T. 77, 77\textsuperscript{a}.}
\Entry{— — in Breite 28, 29, 93, 94, 96, 106, T. 77, 77\textsuperscript{a}.}
\Entry{Pechüle, C. F. VI, 233—235.}
\Entry{Perigeum s. Submissio.}
\Entry{Petrus de Dacia XXIII (N. 2).}
\Entry{Philippus Aridaeus XVI, T. 1.}
\Entry{Planeten s. Bewegung, Breite, Länge, Sublimatio, Examinatio, Exzentrizität, Stationen.}
\Entry{Planisphaerium, des Ptolemäus IX, XIII.}
\Entry{Plato von Tivoli 57.}
\Entry{Polhöhe s. Breite, geogr.}
\Entry{Praezession des Frühlingspunktes 42, 46, 50, 52, 54.}
\Entry{Proiectio lucis stellarum s. Radiatio stellarum.}
\Entry{— radiorum s. dasselbe.}
\Entry{Prosneusis 45.}
\Entry{Prosthaphaeresis der Länge 49, 233.}
\Entry{Ptolemäus IX, XIIl, XXIV, 2, 16, 18, 33, 35, 38, 44—47, 49, 50, 57—60, 63, 66, 70, 74, 80, 81, 86, 87, 90. 96, 99, 104—106, 233, 234.}
\Entry{Puncta (= Minuta) 36.}
\LCen{\textbf{Q.}}
\Entry{Quadratschein (Tetragonum) 30, 31, 98, 99, 101, T. 91—114.}
\Entry{Quadripartitum 96, 99.}
\Entry{Quantitas incidentiae s. Casus.}
\LCen{\textbf{R.}}
\Entry{Radiatio stellarum (exagonalis, tetragonalis, trigonalis) 30, 31, 98—102, 106, T. 91—114.}
\Entry{— dextra 31, 101.}
\Entry{— sinistra 31, 101.}
\Entry{Radius des Erdschattens s. Durchmesser.}
\Entry{Radix XVI, 7, 33, 36, 41, 81, T. 3, 4, 6, 9, etc.}
\Entry{al-Raḳḳa 41, 74, 75, 81, 96.}
\Entry{Rechtläufigkeit der Planeten, s. Vorwärtsschreiten.}
\Entry{Rectascension s. Ascensiones rectae.}
\Entry{Regel der vier Grössen 61.}
\Entry{Regenten s. Judices.}
\Entry{Regiomontanus, Joh. 99, 101.}
\Entry{Regnum s. Erhöhung.}
\Entry{Respiratio 26, 28, 87, 89.}
\Entry{Revolutiones annorum s. Umwandlung.}
\Entry{Robert von Chester VIII, XI—XIII, XVIII, 1, 69, 106.}
\Entry{\Pg{254}Robertus Ketenensis od. Retinensis s. Robert von Chester.}
\Entry{Rodbertus Cestrensis s Robert von Chester.}
\Entry{Roger von Hereford XII, 106.}
\Entry{Rose, astrologische 102—105.}
\Entry{Rota = circumferentia, peripheria, sphaera 4, 7; s. auch Durchmesser.}
\Entry{— draconis s. Durchmesser des Erdschattens.}
\Entry{Rudolf von Brügge XIII, XVIII.}
\Entry{Rückläufigkeit s. das folg.}
\Entry{Rückwärtsschreiten, der Planeten 12, 55, 56; Zeit desselben 12, 13, 56—58.}
\Entry{Rumor (?) 31.}
\LCen{\textbf{S.}}
\Entry{Sachau, E. 37, 38, 49, 66, 79, 105, 235.}
\Entry{Savasorda X.}
\Entry{Schaden s. Alienatio.}
\Entry{Schaltjahre der Araber 34, 37; der julian. Zeitrechnung s. Annus bissextus.}
\Entry{Schatten s. Umbra.}
\Entry{Schiaparelli, Giov. XXIV, 66, 80—83.}
\Entry{Schiefe der Ekliptik s. Ekliptik.}
\Entry{— der Mondbahn s. Mondbahn.}
\Entry{Schram, R. 83, 85 (N. 2).}
\Entry{Semita numerorum (Kolonne der Zahlen) 69, 78, T. 21, 22 etc., 58, 58\textsuperscript{a}, 61—66.}
\Entry{Sened b. ʿAlī 32.}
\Entry{Servitus s. Tiefstand.}
\Entry{Sexagesimalteile s. Multiplikationstafel.}
\Entry{Sextilschein (Exagonum) 30, 31, 98—101, T. 91—114.}
\Entry{Seybold, C. F. XXI.}
\Entry{Siddhāntas VIII, 32, 59, 65, 70, 105, 106; Ārya-S. 65, 66; Brahma-S. 32, 65, 235; Śiromani-S. 70; Sūrya-S. 32, 33, 42, 43, 45, 46, 51, 52, 58—60, 62, 64, 65, 68, 74, 75, 78—80, 86, 90, 92.}
\Entry{Signa s. Notae.}
\Entry{Signum, Tierkreiszeichen 14, 15, 41, 71; Aufgänge derselben in der geraden Sphäre 18—20, 72, 73, T. 59, 59\textsuperscript{a}; s. auch Ascensiones rectae; in der schiefen Sphäre 20, 21, 73—76; s. auch Ascensiones obliquae.}
\Entry{Sindhind 32, 33, 43, 46, 49, 70, 103, 235.}
\Entry{Sinus, Auffindung desselben 17, 18, 68—71, T. 58 und 58\textsuperscript{a}.}
\Entry{— der Ergänzung (Cosinus) 73, 77.}
\Entry{— diminutus (versus) 17, 69, 71.}
\Entry{— planus (rectus) 17, 21, 22, 69, 71, 77.}
\Entry{Sonne s. Bewegung, Länge, Sublimatio, Deklination, Durchmesser, Examinatio, Verfinsterung.}
\Entry{Spatium longinquum (remotum) 26—28, 86 87, 94, 95.}
\Entry{— propinquum 26—28, 86, 87, 94, 95.}
\Entry{Stationen, der Planeten 12, 13, 55—58, T. 27—56.}
\Entry{Steinschneider, M. XIII, 41.}
\Entry{Sternjahr s. Jahr, siderisches.}
\Entry{Stillstand der Planeten, s. Stationen.}
\Entry{Stunden, ungleiche, s. Zeitstunden.}
\Entry{Stundenwinkel 92, 93.}
\Entry{Stupor 22—24, 80.}
\Entry{Sublimatio (Apogeum) des Mondes 14, 15, 64, 88; der Planeten 14, 15, 46—50, 52, 53, 60, 63, 64, 235; der Sonne 9, 14, 33, 43, 44, 46, 47, 67, 82.}
\Entry{— examinata vel definita 10, 11, 49, 50, 53, 54, T. 27—56.}
\Entry{Submissio (Perigeum) 14, 15, 47, 63, 64, 88.}
\Entry{Sullimatio s. Sublimatio.}
\Entry{Syzygien s. Konjunktion und Opposition.}
\LCen{\textbf{T.}}
\Entry{Tabula (vel pagina) differentiarum 21, 76.}
\Entry{— correctionis 95.}
\Entry{Tabulae proportionis 26, 27, 88, 94, T. 73—75.}
\Entry{— spuriae (al-Battānīs) XV, 40, 102.}
\Entry{Tafeln (astron.): die alphonsinischen 35; die des Battānī s. al-Battānī; die erprobten 32, 46, 47, 58; die persischen (des Shâh) 32, 45, 49, 51, 52, 105, 106, 235; die nach dem Sindhind verfassten VIII, 70; die Theon’schen 94.}
\Entry{Tagebogen des Ascendenten 97.}
\Entry{Tagesstunden 20, 25, 76, 97, 98.}
\Entry{Tangens s. Umbra.}
\Entry{Tempora = Aequatorialgrade 97.}
\Entry{Termini s. Grenzen.}
\Entry{Tetragonum s. Quadratschein.}
\Entry{Thābit b. Ḳurra XI.}
\Entry{Thebit s. Thābit.}
\Entry{Thibaut, G. 42, 46, 64, 68, 75, 90, 235.}
\Entry{Thoth (ägypt. Gottheit) XXII.}
\Entry{Tiefstand 104, T. 116.}
\Entry{Tierkreiszeichen s. Signum.}
\Entry{Trepidation der Fixsterne 42.}
\Entry{Trigonalia s. Triplizitäten.}
\Entry{Trigonalschein 30, 31, 98, 99, 101, T. 91—114.}
\Entry{Trigonum s. das vorhergeh.}
\Entry{Triplizitäten 104.}
\LCen{\textbf{U.}}
\Entry{Udjain s. Arin.}
\Entry{Uhlemann 105.}
\Entry{\Pg{255}Ujjayinī s. Arin.}
\Entry{Ulūgh Beg 78.}
\Entry{Umbra meridiana et aequinoctialis 20, 21, 74, 76.}
\Entry{— mankūs (versa) = Tangens 22, 76—78.}
\Entry{— mustewia (plana) = Cotangens 21, 22, 68, 76—78, 106, T. 60.}
\Entry{— terrae 26, 86—91; s. auch Durchmesser des Erdschattens.}
\Entry{Umwandlung (conversio, revolutio) der Geburtsjahre (annorum nativitatum) 102, 103, 106, T. 115.}
\Entry{— der Weltjahre (annorum mundi) 103.}
\LCen{\textbf{V.}}
\Entry{Varāha-Mihira 46, 235.}
\Entry{Verfinsterung des Mondes 26—28, 86—90, T. 73—76.}
\Entry{— der Sonne 28, 29, 94—96, T. 78.}
\Entry{Verteilung der 12 astrol. Häuser, s. Häuser.}
\Entry{Vollmond 84.}
\Entry{Vorwärtsschreiten der Planeten 12, 55, 56; Zeit desselben 12, 13, 56—58.}
\LCen{\textbf{W.}}
\Entry{Washington, Meridian von, 52.}
\Entry{Winkel der Breite und Länge 91, 92.}
\Entry{Wüstenfeld, F. XIII.}
\LCen{\textbf{Y.}}
\Entry{Yaḥyā b. Abī Manṣūr 32.}
\Entry{Yaʿḳūb b. Ṭāriḳ 32, 70.}
\Entry{Yezdegird III., letzter König der Sassaniden, VII, VIII, XV, 33, 35, 37, 106, T. 1, s. auch Aera.}
\Entry{Ysidorus s. Isidor.}
\Entry{Yojana 91.}
\LCen{\textbf{Z.}}
\Entry{al-Zarḳālī 236.}
\Entry{Zeit, mittlere 80.}
\Entry{— wahre 80.}
\Entry{Zeitgleichung 25, 80, 84, 106, T. 67—68.}
\Entry{Zeitstunden (ungleiche) 20, 21, 25, 76, 81, 84, 97, 98; s. auch Nachtstunden und Tagesstunden.}
\Entry{Zenitdistanz (des Mondes) 92.}
\Entry{Zentrum s. Centrum.}
\Entry{Zeuthen, H. G. VII, 68, 71.}
\Entry{Zodiacus 29; s. auch Ekliptik.}
\EnglishHyphens\def\SuEcl{Ecliptic}

\OpenWork{zi}{Astronomical tables}{la,de,en}\Enter{en}{de}\pagestyle{text}\thispagestyle{textfirst}
\LangTitle{ENGLISH TRANSLATION}{The Astronomical Tables of al-Khwārizmī}{Suter's introduction, the rules in Adelard's Latin version, Suter's commentary, and the tables}{English translation}
\ChHead{F01-0}{\Pg{I}The Astronomical Tables of Muḥammad ibn Mūsā al-Khwārizmī}{The Astronomical Tables of Mu\9036\045ammad ibn M\81\153s\81\001 al-Khw\81\001rizm\81\053}{The Astronomical Tables …}
\LCen{in the recension of Maslama ibn Aḥmad al-Majrīṭī and the Latin translation of Adelard of Bath}
\LCen{on the preliminary work of A. Bjørnbo† and R. Besthorn in Copenhagen}
\LCen{edited with a commentary by H. Suter in Zürich}
\LCen{D. Kgl. Danske Vidensk. Selsk. Skrifter, 7. Række, historisk og filosofisk Afd. III. 1 (Memoirs of the Royal Danish Academy of Sciences and Letters, seventh series, historical and philosophical section, III. 1)}
\LCen{København (Copenhagen); main agent: Andr. Fred. Høst \& Søn, royal court booksellers; printed by Bianco Luno; 1914}
\ChHead{F01-6}{\Pg{III}Contents}{Contents}{Contents}
\TTab{}{lr}{ & \emph{Page}\\
Foreword & V\\
Introduction & VII–XXV\\
Text of the Latin translation & 1–31\\
Commentary & 32–106\\
Tables & 109–231\\
Additions and corrections & 233–237\\
Glossary & 241–248\\
Index of names and subjects & 249–255\\}
\ChHead{F01-8}{Chapters of the commentary}{Chapters of the commentary}{Chapters of the …}
\LCen{(corresponding to those of the Latin text)}
\TTab{}{lrr}{ & \emph{Page} & \emph{Table}\\
Introduction of the text & 32 & \\
1. Description of the Arab year & 34 & \\
2. Description of the Roman year & 34 & 1\\
3. On the headings of the columns of the tables & 36 & \\
4. On the beginning of the Arab months & 36 & 2–2$^{b}$\\
5. On finding the Roman year & 38 & 3–3$^{a}$\\
6. On the division of the sphere & 41 & \\
7. On the mean motion of the planets & 41 & 4–20\\
8. On finding the (true) place of the sun & 43 & 21–26\\
9. On finding the (true) place of the moon & 45 & 21–26\\
10. Determination of the (true) place of the three upper planets & 46 & 27–44\\
11. Determination of the (true) place of the two lower planets & 54 & 45–56\\
12. Determination of the longitude of the nodes of the moon & 55 & 19–20\\
13. On the stations and the forward and backward motion of the planets & 55 & 27–56\\
14. On the time of the direct and the retrograde motion & 56 & 27–56\\
15. On the declination of the sun & 58 & 21–26\\
16. On the latitude of the moon & 58 & 19–26\\
17. On the latitude of the planets & 60 & 27–56\\
18. On the apogee and the perigee of the planets & 64 & \\
19. On the nodes of the planets & 64 & \\
20 and 21. On the daily motion of the moon and of the sun & 65 & \\
22. On the appearance of the moon on the evening of the 29th day (of the month) & 66 & 57$^{a}$\\}
\TTab{\Pg{IV}}{lrr}{ & \emph{Page} & \emph{Table}\\
23. On finding the sine from the arc and conversely & 68 & 58–58$^{a}$\\
24. On finding the latitude of any place & 71 & \\
25. The ascensions of the signs of the zodiac in the right sphere & 72 & 59–59$^{b}$\\
26 and 26$^{a}$. With how many degrees (of the equator) each sign of the zodiac rises at any place & 73 & 59–59$^{b}$\\
27. Determination of the size of the seasonal hour of any day for any place & 76 & \\
28–28$^{b}$. How the two shadows are determined from the altitude of the sun, and conversely & 76 & 60\\
29. On \emph{elbuht} and how to find it & 78 & 61–66\\
30 and 30$^{a}$. On the apparent diameters of the sun and the moon & 78 & 61–66\\
The tables of the equation of days (the equation of time) & 80 & 67–68\\
31. On the conjunction and the opposition of the sun and the moon & 81 & 69–72\\
33. How the eclipse of the moon is determined & 86 & 73–76\\
34. On the parallaxes of the moon in longitude and latitude & 91 & 77–77$^{a}$\\
35. On the eclipse of the sun & 94 & 78\\
32 and 36. On the division of the twelve astrological houses & 96 & 79–90\\
37. On the places of the projection of the rays & 98 & 91–114\\
On the conversion of the years of nativity & 102 & 115\\
On the domiciles, exaltations, decans, etc. of the planets & 103 & 116\\}
\ChHead{F02-0}{\Pg{V}Foreword}{Foreword}{Foreword}
The edition of these astronomical tables was begun about five years ago by the eminent Danish scholar A. Bjørnbo, who unhappily died too early. After his death in October 1911 his manuscript was handed over to me by the Royal Danish Academy of Sciences, when I had declared myself ready to finish the work that A. Bjørnbo had begun. This manuscript contained the text of the work with the readings that had resulted from the collation of three manuscripts (\emph{Oxford}, \emph{Chartres} and \emph{Paris}), likewise the tables with the readings of these manuscripts, and also the rendering into Latin of most of the Arabic terms that occur in them by the meritorious Danish Arabist Dr. R. Besthorn of Copenhagen. Shortly before his death A. Bjørnbo had learned that a fourth manuscript of this translation of Adelard's existed in the National Library at \emph{Madrid}. So my task was, first, to bring this manuscript too into the collation; secondly, I had to have the manuscript of \emph{Chartres} sent once more for revision, since on several leaves of his manuscript A. Bjørnbo had noted that a further collation with it was needed; thirdly, it was necessary to work out a commentary on the short and often hardly intelligible text, and to add to the work an introduction, a glossary and an index of names and subjects. At the end of July 1913 I submitted my work to the Royal Danish Academy of Sciences for examination; in December of the same year the Academy resolved to publish it in its \emph{Skrifter}, for which I here express my sincere thanks.\par
\Pg{VI}I am likewise indebted to Professors Dr. D. Andersen in Copenhagen and Dr. G. Billeter in Zürich for the kind help they gave me with the proofs. Unhappily my thanks to a third scholar no longer find him among the living: Mr. C. F. Pechüle, observer at the Royal Observatory in Copenhagen, who died in May of this year, drew my attention to some points in the commentary that called for a somewhat different interpretation and presentation; I have taken his remarks into account in Addition 1).\par
The undersigned hopes that the publication of this work may help to advance the knowledge of the older Arabic astronomy, and in particular to make easier the understanding of the astronomical tables of the western Middle Ages, which very probably are based for the most part on this translation of Adelard's.\par
Küsnacht, near Zürich, July 1914.\par
\par{\raggedleft \emph{H. Suter.}\par}
\ChHead{F02-6}{\Pg{VII}Introduction}{Introduction}{Introduction}
As early as 1846 the eminent French scholar M. Chasles, in an article in the \emph{Comptes rendus de l’Académie des Sciences}\PrNote{1}{VII}{Vol. XXIII, p. 848 ff.}, drew attention to the importance of Adelard's translation of the tables of al-Khwārizmī for the history of astronomy. But he did not study the work closely, since he did not intend to edit it, and for this reason most of the conclusions that he drew from his study no longer stand up to criticism today. For Chasles did not yet know at that time that several Arabic authors ascribe to the Spanish-Arab mathematician and astronomer Maslama al-Majrīṭī\PrNote{2}{VII}{See H. Suter, \emph{Die Mathematiker u. Astronomen der Araber}, etc., in Abhandlungen zur Geschichte der mathem. Wissensch., X (1900), pp. 76–77.} a recension, or better a reworking, of al-Khwārizmī's tables. This reworking consisted chiefly, as the Arabic biographers Ibn al-Qifṭī and Ibn Abī Uṣaybiʿa report after the Qāḍī Ibn Ṣāʿid\PrNote{3}{VII}{Ibid., pp. 106–107.}, in the conversion of the tables, which had been made for the \emph{era} of Yazdegerd, into tables based on the Muslim \emph{era}; and also, as some passages of the text and some tables prove, in the partial replacement of the meridian of \emph{Arin}, which al-Khwārizmī had taken as his basis, by that of \emph{Córdoba}, where al-Majrīṭī lived.\par
\Pg{VIII}From these very passages of the text and tables (see also the commentary) it follows with almost absolute certainty that in this translation of Adelard's\PrNote{4}{VII}{Also written Adhelhard, Adelhard, Adelard, etc.}\Note{Suter writes Athelhard; the translation uses the usual English form of the name, Adelard.} we have before us the translation not of al-Khwārizmī's original astronomical work but of its reworking by Maslama al-Majrīṭī. As far as I know, C. H. Haskins was the first to point to this fact, in his paper on \emph{Adelard of Bath}\PrNote{5}{VII}{In \emph{The English Historical Review}, July 1911, p. 493.}; whether A. Bjørnbo recognised it too does not appear from the papers he left, but it is not likely, for otherwise he would surely have drawn attention to it in his paper \emph{Al-Chwarizmi’s trigonometriske Tavler}\PrNote{6}{VII}{In the \emph{Festskrift til H. G. Zeuthen}, København 1909.}. From this it naturally follows that we must be very cautious with regard to the conclusions that have been drawn, and may yet be drawn, from this work about the dependence of the older Arabic astronomy on the Indian; for it is very difficult, indeed in most cases impossible, to decide what in the present work still comes from al-Khwārizmī and what is to be ascribed to Maslama. But the work does not by any means lose interest on that account: for, first, the main part of the original work will probably still be present in the recension, and secondly, whatever influence this work had on the astronomy of the western Middle Ages is in any case due to this recension by the Spanish-Arab astronomer, since the original work very probably never became known in the Christian West.\par
Before we come to the discussion of the manuscripts on which this edition is based, it will be in place to add a few short biographical notes on the Arab scholars who are chiefly concerned here; for further material I refer to my work cited above (p. VII).\par
1. Muḥammad b. Mūsā al-Khwārizmī (also written al-Khuwārizmī) Abū ʿAbdallāh\PrNote{1}{VIII}{\emph{Abū Jaʿfar} is also given as his by-name (\emph{kunya}), but I take \emph{Abū ʿAbdallāh} to be the right one; the former has probably arisen from a confusion of our astronomer with Muḥ. b. Mūsā b. Shākir (d. 873), who lived somewhat later and bore this by-name.} was one of the astronomers in the service of al-Maʾmūn (who reigned as caliph from 813 to 833); he was a Persian by descent; the years of his birth and of his death are not known. At al-Maʾmūn's command he composed an abridgement of an Indian \emph{Siddhānta} (= astronomical work, system), which Ibrāhīm (according to others Muḥ. b. Ibrāhīm) al-Fazārī had translated from the Indian into Arabic and which the Arabs called “the \emph{great Sindhind}”; the abridgement was then called, in contrast to it, “the \emph{small Sindhind}”. He likewise composed astronomical tables (\emph{zīj}) based on this Indian \emph{Siddhānta}, which are said to have appeared in two editions.\PrNote{2}{VIII}{The sources do not quite agree here; according to others it would also be possible that these tables were themselves the abridgement of the great \emph{Sindhind}; the question can no longer be decided.} In them he determined the mean places of the planets for the Persian \emph{era} of Yazdegerd and for the meridian of \emph{Arin} (see the commentary). These tables, then, no longer exist; but their reworking by Maslama al-Majrīṭī does, in the Latin translation of Adelard of Bath. — He further composed a book on \emph{Indian reckoning}, which no longer exists in Arabic either and was edited in a Latin translation (the translator has not been established) by B. Boncompagni\PrNote{3}{VIII}{\emph{Trattati d’aritmetica}, I, Rome, 1857.}; one on \emph{algebra} (\emph{fī l-jabr wa-l-muqābala}), translated into Latin by Gerard of Cremona and Robert of Chester (\emph{Cestrensis}), edited in Arabic with an English translation by F. Rosen\PrNote{4}{VIII}{\emph{Algebra of Mohammed ben Musa, edited and translated} by Frederic Rosen, London, 1831.}; a \emph{Geography} \Pg{IX}(\emph{ṣūrat al-arḍ}), a fairly independent reworking of the Geography of Ptolemy, still extant in Arabic at Strasbourg\PrNote{1}{IX}{See C. A. Nallino, \emph{Al-Ḫuwārizmī e il suo rifacimento della geografia di Tolomeo}, in the Memorie della Reale Accademia dei Lincei (Classe di scienze morali, storiche e filologiche), Serie 5, Vol. II, P. I, Rome, 1894.}; a \emph{chronicle} (\emph{kitāb al-taʾrīkh}); and three more writings on sundials and astrolabes, none of which exists any longer. The “Indian art of reckoning” and the “Algebra” are the works to which the Christian West chiefly owes its first acquaintance with these disciplines; perhaps — we cannot assert it with certainty — his astronomical tables in Maslama's recension were also the basis of the later astronomical work of the western Arab and the Christian Middle Ages.\par
2. Maslama b. Aḥmad al-Majrīṭī, Abū l-Qāsim, of Córdoba, lived in the time of al-Ḥakam II (961–976) and Hishām II (976–1013) and died in 1007/08. He was the most important mathematician and astronomer of Arab Spain in his time. His chief works are: on \emph{commercial} or \emph{business arithmetic} (\emph{al-muʿāmalāt}), extant neither in Arabic nor in translation; on \emph{the construction and use of the astrolabe}, still extant in Arabic in the Escorial; a translation of the \emph{Planisphaerium} of Ptolemy with a commentary, translated into Latin by Hermannus Dalmata (Hermann of Dalmatia), printed at Basel in 1536 and at Venice in 1558; an \emph{abridgement} of the \emph{tables} of al-Battānī, no longer extant; the \emph{reworking of the tables} of al-Khwārizmī, extant only in the Latin translation of Adelard of Bath, which we here make public.\par
We also give here, in a literal translation, the passage that the Spanish-Arab historian Ibn Ṣāʿid (d. 1070 in Toledo)\PrNote{2}{IX}{See my work cited above (p. VII), p. 106.} has handed down to us about Maslama's reworking of the tables of al-Khwārizmī\PrNote{3}{IX}{From the edition of his work \emph{Ṭabaqāt al-umam} (= the classes of the nations) by L. Cheikho, S. J., Beirut 1912, p. 69.}: “He occupied himself with the reworking of the tables of al-Khwārizmī; he converted their Persian chronology into the Arabic one and determined the mean places of the planets for the beginning of the \emph{Hijra}; he added to the work further fine tables, in which, however, he followed him (that is, al-Khwārizmī) closely and did not draw attention to the errors in his work; I have pointed out this circumstance in my book ‘on the correction of the motion of the planets and the instruction on the errors of the astronomers’.”\par
This passage, then, proves to us that not all the tables in this recension come from al-Khwārizmī; but which are those that Maslama added is hard to decide. We have already drawn attention to this point above, and shall come back to it in the commentary. — By the remark that Maslama did not notice al-Khwārizmī's errors, or did not draw attention to them, he probably means in the first place the neglect of the precession of the equinoctial points.\par
\Pg{X}Unfortunately nothing of the Arabic texts either of al-Khwārizmī or of Maslama exists any longer, as far as our present knowledge of the Arabic manuscripts goes. We do not yet give up the hope, however, that something of Maslama's recension may yet be found in Spanish libraries, since it was only three years ago that C. H. Haskins first drew attention to the existence of a manuscript of Adelard's translation in Madrid.\PrNote{1}{X}{\emph{English Historical Review}, July 1911, pp. 493–494.}\par
As for the manuscripts used by A. Bjørnbo and by me, I cannot give an exact description of them, since only that of \emph{Chartres}, which I had to have sent once more, was before me; of those of \emph{Oxford} and \emph{Madrid} I have seen only photographs of Adelard's translation, and the very incomplete manuscript of the \emph{Mazarine} Library in \emph{Paris} I have never seen. I must therefore confine myself to giving a few notes on these manuscripts from the photographs before me and from the catalogues of the \emph{Bibliothèque publique} of \emph{Chartres} and of the \emph{Bibliothèque Mazarine}\PrNote{2}{X}{Both published at Paris in 1890.} in \emph{Paris}.\par
The manuscripts of \emph{Chartres}, Bibliothèque publique (C), and of \emph{Oxford}, Bodleian Library (O), are both parchment manuscripts of the twelfth century, according to the authors of the catalogues; the former has the number 214 (173)\PrNote{3}{X}{\emph{Catalogue général des mss. des biblioth. publ. de France}, Départements, Tome XI, pp. 109–110.}, the latter Cod. Auct. F. I. 9. They are on the whole well written and easy to read, C somewhat better than O. The written area of the leaf measures 26/18 cm in C and in O (from the photographs) 15/10 cm on average. Both manuscripts are fairly complete, but C contains several larger passages that are missing in O, and the other way round (see the text). Our treatise forms the end of C, from fol. 41$^{r}$ to 102$^{r}$; in O it occupies fol. 99$^{v}$ to 159$^{v}$, but fol. 159 has been moved to the end by mistake; it should stand between 99 and 100, so that the work really ends with fol. 158.\par
C and O contain some other treatises as well, of which I shall name only the most important. In C there are also the first half of the treatise on the astrolabe by Hermannus Contractus, and fragments of the Geometry of Gerbert and of the \emph{Liber embadorum} of Savasorda (according to Chasles); in O there are also the \emph{Computus} of Gerlandus and the \emph{Abacus} of Bernelinus (\emph{auctore juniore Bernhelmo!}, by the younger Bernhelm!).\par
\Pg{XI}The manuscript of the Bibliothèque Mazarine in \emph{Paris} (M)\PrNote{4}{X}{Bjørnbo had chosen the letter M for this manuscript; I did not want to make any more changes in this respect, and have therefore chosen the letter N for the manuscript of the \emph{Biblioteca Nacional} at Madrid.}, with the number 3642 (1258)\PrNote{5}{X}{\emph{Catalogue général des mss. des biblioth. publ. de France}, Départements, Tom. III, pp. 151–152.}, is quite incomplete: instead of the 37 chapters of the text it contains only the first 21, which make up the smaller half of the text, and instead of c. 120 tables it has only 9. It too is a parchment manuscript, of the thirteenth century; the written area of the leaf measures 30/23 cm on average. Several hands have worked on it; Bjørnbo expressed this by the designations M$_{1}$, M$_{2}$, etc.\PrNote{1}{XI}{Thus, for example, the first table of the equation of Saturn (Table 27) appears to be present in three copies by different hands (M$_{1}$, M$_{2}$, M$_{3}$) on fol. 86 and 87, and the second table of the equation of this planet (Table 28) in two copies (M$_{1}$ and M$_{2}$) on the same leaves; the following tables are all missing.} It is very probable that M is an incomplete and very careless copy of C, since even faulty readings mostly agree. Our treatise occupies fol. 82$^{r}$–89$^{v}$ of this manuscript. Besides it, the manuscript contains among other things: Thebit, \emph{de iis quae indigent expositione antequam legatur Almagesti}, incomplete; Jordanus, \emph{de pondere}; the treatise that begins \emph{communis et consuetus} . . .\PrNote{2}{XI}{See G. Eneström, in the \emph{Biblioth. mathemat.}, 3rd series, vol. 8, p. 135 ff.}; \emph{liber alchorismi arithmeticae qui editus est a magistro Johanne}.\par
We must deal somewhat more fully with the manuscript of the Biblioteca Nacional in \emph{Madrid} (N), with the number 10016, which A. Bjørnbo unfortunately could no longer use, since it is of particular historical importance. According to the catalogue, whose particulars came to my knowledge through the efforts of Mr. Miguel Asín, professor of Arabic at the University of Madrid, to whom I here publicly express my most sincere thanks for his kind help, especially also in obtaining photographs of the manuscript, it is a parchment manuscript of the thirteenth century. The written area of the leaf measures, from the photographs, 16/10 cm in the text and 17/12 cm in the tables. The manuscript is very beautifully and evenly written and has few abbreviations; the initials are done in black, red and green, and the figures of the different columns of the tables and their titles also often (not throughout) alternate in black, red and green ink\PrNote{3}{XI}{This was fatal to the photographs of the tables: the titles and figures written in green and red ink came out so faint in the image that in some places even the best magnifying glass failed.}. The manuscript was originally in the cathedral of \emph{Toledo}. Prof. Asín remarked to me in a letter that it had probably come to Spain from Italy, since it had formed part of the collection of Cardinal Celada\Note{Francesco Saverio de Zelada (1717–1801), whose manuscripts went to the cathedral library of Toledo.}, which had been brought together in Italy. We rather believe that it came into this collection only in Spain; the collection may well have been begun in Italy but perhaps continued in Spain.\par
This beautiful manuscript too is unfortunately incomplete: of the 37 chapters of the text it contains only 1–5, 22 and 23, and 31–37, even fewer than M; but of the c. 125 tables it has 110 (only the numbers 4–8, 21, 57$^{b}$, 59, 59$^{a}$, 59$^{b}$, 60, 61, 67, 68, 115 and 116 are missing).\par
In the first sentence (the title) of the text in Ms. N, Rodbertus Cestrensis, that is, Robert of Chester, introduces himself with the words \emph{et per rodbertum cestrensem ordine digestus} (and set in order by Robert of Chester), \Pg{XII}which are missing in the other three manuscripts, as the “arranger” of the translation of Adelard of Bath. This arranging hand can indeed be felt in the text in several respects, as we shall see below, but not in the order of the tables: there Ms. N shows a bad disorder that we do not meet in C and O; but we must certainly not lay it at the door of Robert of Chester, rather of later copyists or binders of the manuscript.\par
L. C. Karpinski\PrNote{1}{XII}{\emph{Biblioth. mathem.}, 3rd series, vol. 11 (1911), p. 127.} regards Robert of Chester as identical with Robertus Ketenensis, or Retinensis (Robert of Reading), who was the first to translate the Koran into Latin (1143) and then, as he himself remarks\PrNote{2}{XII}{In the introduction to his translation of the Koran.}, turned to the study and translation of astronomical and astrological works of the Arabs. A translation by him of the \emph{Algebra} of al-Khwārizmī is also known to exist\PrNote{3}{XII}{\emph{Biblioth. mathem.}, ibid., pp. 125–131.}. — It is a pity that the result of this arranging hand of Robert of Chester has come down to us once more in disorder and incomplete.\par
Our treatise occupies fol. 8$^{r}$–68$^{v}$ of Ms. N. Besides it, this codex contains a series of mostly anonymous texts and tables of astronomical and astrological content, of which only those that immediately follow our treatise (fol. 69–84, that is, to the end) concern us: they are tables on various astronomical subjects, especially on eclipses, composed by the Englishman Roger of Hereford (c. 1150–1220)\PrNote{4}{XII}{See my paper \emph{Die Mathematik auf den Universitäten des Mittelalters}, p. 21 (Wissenschaftl. Beilage zum Programm der Kantonsschule in Zürich, 1887).} for the latitude and longitude of that place, which are given as 52° and 24° respectively. Thus fol. 71 says, for example: \emph{Sunt autem hae tabulae compositae super Herefordiam a magistro Rogerio Herefordensi, sicut et praemissa tabula de eclipsi solis et regulae praescriptae. Est autem longitudo Herefordiae ab occidente arcus XXIV graduum, latitudo vero LII}\PrNote{5}{XII}{In another place the latitude is given as 51° 30′.} (these tables were composed for Hereford by Master Roger of Hereford, as were the preceding table of the eclipse of the sun and the rules written before it; the longitude of Hereford from the west is an arc of 24 degrees, and its latitude 52). — On fol. 73 there follows: \emph{Tabula medii motus solis super mediam noctem Herefordiae secundum annos domini} (table of the mean motion of the sun for midnight at Hereford, by the years of the Lord). — These tables may be regarded as supplements to Adelard's translation, for precisely this part of the work, on the eclipses, leaves something to be desired, since the tables of the \emph{ascensiones obliquae} for \emph{Córdoba} are missing; Roger of Hereford has indeed supplied this, but not for Córdoba: for his home town.\par
\Pg{XIII}How, then, are these manuscripts related to one another? As I have mentioned above, M is most probably a careless copy of C. As for N, we are of the opinion that Robert of Chester had both C and O, or their archetypes, before him: in the text he follows C almost word for word, with only a few deviations; in the figures of the tables he follows now the reading of C, now that of O, but the former more often. Robert's correcting hand shows itself above all in his having replaced, with very few exceptions, the many Arabic words that C and O leave untranslated or keep beside the translation by Latin ones: thus for \emph{dakaicae} he always has \emph{minuta}, for \emph{eltheniae} \emph{secunda}, for \emph{elwacat} \emph{medius cursus}, for \emph{tadil} \emph{coaequatio} (not \emph{aequatio}), for \emph{elgeib} \emph{sinus}, for \emph{elfelek elmustakim} \emph{circulus aequatorialis} or \emph{aequinoctialis}, etc.\par
The relation of C to O, and the relation of both to Adelard's autograph, is the hardest to explain. Bjørnbo, who left no written statement on the matter, was of the opinion, according to a letter to me from Prof. Heiberg in Copenhagen, “that we have only copies of two unfinished working copies of the translator, so that the restitution of an original text would be impossible; rather, in many cases the two texts would have to be printed side by side.” Yet the two texts C and O do not differ from each other so much that this would be necessary; Bjørnbo himself did it in one single chapter only (no. 7), and we have followed him in this. He is right that a restitution of the original text is impossible, and that very probably the text and the tables are incomplete in C and O too, though only slightly. But the deviations are nevertheless such that they cannot come from the mere copying of one manuscript from the other; and so the conjecture has forced itself upon us that the scribe of O or of C — which of the two we cannot decide — had another translation before him besides Adelard's, and took his text now from the one, now from the other, whichever seemed to him the better. It is indeed very probable that Hermannus Dalmata, the contemporary and friend of Robert of Chester, also translated the tables of al-Khwārizmī (as altered by Maslama). In a passage of the translation of Ptolemy's \emph{Planisphaerium} with Maslama's commentary, which was long wrongly ascribed to Rudolf of Bruges, Hermannus says: \emph{Quem locum a Ptolemaeo minus diligenter perspectum cum Albatene miratur et Alchoarismus, quorum hunc quidem opera nostra Latium habet, illius vero commodissima translatio Roberti mei industria, Latinae orationis thesaurum accumulat}\PrNote{1}{XIII}{See Wüstenfeld, \emph{Die Übersetzungen arab. Werke in das Lateinische seit dem 11. Jahrh.}, p. 52 (in Abhandlungen der k. Gesellsch. d. Wissensch. zu Göttingen, histor.-philolog. Kl. XXII, 2, 1877); Steinschneider, \emph{Die europäischen Übersetzungen aus dem Arabischen}, A, p. 34 (in Sitzungsberichte der k. Akademie d. Wissensch. in Wien, philos.-histor. Kl. CXLIX, 1904); \emph{Al-Battānī}, ed. Nallino, I, Praefatio, p. XLIX.} (al-Khwārizmī, together with al-Battānī, wonders at this place, which Ptolemy examined with too little care; of these two, Latium has the former through our labour, while a most convenient translation of the latter, by the diligence of my Robert, adds to the treasure of the Latin tongue). Might the different rendering of the Arabic letter \emph{shīn} in the two manuscripts C and O, by \emph{sh} (English) and by \emph{sc} (Dalmatian-Italian?) respectively, be connected with this? I must leave it to the philologists to pursue this question further and, if possible, to decide it. There is then the further question whether Hermannus Dalmata also brought Adelard's translation into his comparison; as a friend of Robert of Chester, its “arranger”, he will surely have known this translation.\par
\Pg{XIV}Since I received the photographs of Ms. N from Madrid (chiefly through my own fault) only when the text and the tables had already been written out ready for the press, I have taken the following course so as not to have to make too many corrections in the footnotes: in the cases where N agrees with C, and these are the majority, I have mostly not mentioned Ms. N at all; where N is missing in the footnotes, then, its reading is the same as that of C. — Since N shows rather many deviations from C and O in the titles of the columns, I have put these together below for the two main groups of tables, so as not to have to give them again in the notes to each table:\par
In Tables 9 to 20, which contain the mean motion of the planets and of the head of the dragon of the lunar orbit, N has\par
\TTab{}{lll}{for \emph{Medialitas} & always & \emph{Medius cursus}\\
for \emph{plani} & always & \emph{residui}\\
for \emph{Heza} & always & \emph{Argumentum}\\
for \emph{partes horarum} & sometimes & \emph{minuta horarum}\\}
The names of the months are written in N almost throughout as follows (variants in brackets):\par
\TTab{}{ll}{\emph{Almuharram} & \emph{Rageb}\\
\emph{Szafar} (\emph{Szaffar, Szaphar}) & \emph{Saaben} (\emph{Szaaben})\\
\emph{Rabbe}\PrMark{1} (\emph{Rabe}) & \emph{Ramadhan} (\emph{Ramadham})\\
\emph{Rabbe} (\emph{Rabe}) & \emph{Sewil}\\
\emph{Jumedi} & \emph{Dulkidda} (\emph{Dulkadda})\\
\emph{Jumedi} & \emph{Dulheigga} (\emph{Dulheiga, Dulhegga})\\}\PrText{1}{XIV}{Without the distinguishing numbers I and II. [\emph{Translator:} The print calls this note at both \emph{Rabbe} and at both \emph{Jumedi}.]}
In Tables 22 to 56 (21 is missing in N), which contain the equations of the sun, of the moon and of the five planets, N has\par
\TTab{}{lll}{for \emph{Examinatio} & always & \emph{Coaequatio}\\
for \emph{Catar} (\emph{Semita, Pagina, Via}) & always & \emph{Linea}\\
for \emph{Computatio minuenda} & mostly & \emph{Computatio diminuta}\\
for \emph{Computatio augenda} & mostly & \emph{Computatio aucta}\\
for \emph{Sublimatio examinata} & always & \emph{Sublimatio definita}\\
for \emph{Heza} & always & \emph{Argumentum}\\}
Ms. N also contains some larger additions and marginal glosses, which I could not well take into the footnotes, since almost all of them need a commentary; I give them here in the introduction, in the order in which they occur in the text and in the tables:\par
1) On fol. 8$^{r}$, after the words \emph{omnia quae hic} (in our text p. 2), which should form the end of the first column, there come four more lines in the same hand which evidently do not belong to our text but probably to the text of fol. 7$^{v}$: \emph{Ab aequinoctio usque ad solstitium augmentatio sive diminutio dierum et noctium duorum minutorum et XL secundorum computatur} (from the equinox to the solstice the increase or decrease of the days and the nights is reckoned at two minutes and 40 seconds).\par
\Pg{XV}2) At the end of the second column of the same folio (in our text p. 2), after the words \emph{quandoque in hieme interdum in aestate accidat} (happens now in winter, now in summer), there stands the following table of the Arab months, without the number of their days:\par
\TTab{}{ll}{\emph{Almuharram} & . . . . . . . . .\\
\emph{Szaphar} & . . . . . . . . .\\
\emph{Rabbe} & . . . . . . . . .\\
\emph{Rabbe} & . . . . . . . . .\\
\emph{Jumedi} & . . . . . . . . .\\
\emph{Jumedi} & . . . . . . . . .\\
\emph{Rageb} & . . . . . . . . .\\
\emph{Saaben} & . . . . . . . . .\\
\emph{Ramadhan} & . . . . . . . . .\\
\emph{Sewil} & . . . . . . . . .\\
\emph{Dulkidda} & . . . . . . . . .\\
\emph{Dulheiga} & . . . . . . . . .\\}
3) Table 3, which takes up one page in each of the manuscripts C and O, is spread over two pages in N (9$^{r}$ and 9$^{v}$): some columns are added here that are missing in C and O, but that occur in the \emph{Tabulae spuriae} which Nallino added to his edition of al-Battānī (II, pp. 300–307). All the spurious tables of al-Battānī can therefore be traced back to Maslama's reworking of the tables of al-Khwārizmī, and the conjecture that Nallino expressed about these tables (II, pp. 308–309: \emph{Haud improbabile est tabulas p. 302–307 ex opere Maslamah quoque, ut de p. 300–301 affirmatur, exscriptas esse, etc.}, it is not improbable that the tables of pp. 302–307 too were copied from the work of Maslama, as is asserted of pp. 300–301, etc.) has thus proved true. The columns added in Ms. N are the following:\par
A) On fol. 9$^{r}$, after the column \emph{Anni Alexandri collecti}, which is the second column of our Table 3, there comes a column headed \emph{Anni iazdeiardi} (\emph{Yezdegirdi}) \emph{post aeram arabum} (the years of Yazdegerd after the era of the Arabs); it agrees with column 4 of al-Battānī (II, 304), headed \emph{Anni Persarum sine intercalatione, etc.} (the years of the Persians without intercalation), except for the radix, which is given there as 9$^{a}$ 11$^{m}$ 9$^{d}$ (see also Table 1, where the incorrect radix 9$^{a}$ 11$^{m}$ 4$^{d}$ is found too).\par
B) On fol. 9$^{v}$ there is the column corresponding to the preceding one for the \emph{anni plani} or \emph{residui} (the single, or remaining, years); it stands after the column \emph{Anni Alexandri plani}, which is the fourth column of our Table 3. It agrees with column 4 of al-Battānī (II, 305), headed \emph{Anni singuli Persarum sine intercalatione} (the single years of the Persians without intercalation), except for the days for \emph{annus} 27, where our table has 19 but al-Battānī 18.\par
\Pg{XVI}C) On fol. 9$^{r}$, immediately after column A for the \emph{Anni iazdeiardi}, there is one for the \emph{Anni Diocletiani completi} (the complete years of Diocletian); on the whole it agrees with col. 3 of al-Battānī (II, 304), headed \emph{Anni Coptorum intercalationem habentes etc.} (the years of the Copts that have intercalation). With various Arab astronomers the \emph{era of Diocletian} (beginning on 29 Aug. 284 AD) was also called the \emph{era of the Copts}, a name by which various other eras were designated as well, such as the \emph{era of Nabonassar}, that of \emph{Philip Arrhidaeus}, and, in al-Battānī, also the \emph{era of Augustus} or \emph{Alexandrian era}, about whose beginning there is no full agreement\PrNote{1}{XVI}{See \emph{Al-Battānī}, ed. Nallino, I, 244–245.}. The column in N shows several deviations from that of al-Battānī: under a) it should read 483 instead of 488, under b) 977 instead of 997; and the last four lines should then of course read:\par
\TTab{}{rrrr}{920. & 0. & 25. & $^{1}/_{4}$\\
949. & 1. & 4. & 0\\
978. & 2. & 13. & $^{3}/_{4}$\\
1007. & 4. & 21. & $^{1}/_{2}$\\}
Al-Battānī too has 919. 12 instead of 920. 0, and the last line is missing in his table. The numbers of the column \emph{Dies} agree with those of al-Battānī if we leave out the 25 of the second line from the top and move all the other numbers of the column up by one line, except for the two lowest numbers (13 and 21).\par
{\tabcolsep=4.6pt\TTab{}{rrrr|rrrr|rrrrr}{\multicolumn{4}{c|}{\emph{A.\footnotemark{}}} & \multicolumn{4}{c|}{\emph{B.}} & \multicolumn{5}{c}{\emph{C.}}\\
\emph{Anni} & \multicolumn{3}{c|}{\emph{Anni iazdeiardi}} & \emph{Anni} & \multicolumn{3}{c|}{\emph{Anni iezdeiardi}} & \emph{Anni} & \multicolumn{4}{c}{\emph{Anni diocletiani}}\\
\emph{collecti} & \multicolumn{3}{c|}{\emph{post aeram arabum}} & \emph{residui} & \multicolumn{3}{c|}{} & \emph{collecti} & \multicolumn{4}{c}{\emph{completi}}\\
 & \emph{Anni} & \emph{Menses} & \emph{Dies} &  & \emph{Anni} & \emph{Menses} & \emph{Dies} &  & \emph{Anni} & \emph{Menses} & \emph{Dies} & \emph{Partes}\\
Radix & 9 & 11 & 4 & 1 & 0 & 11 & 24 & Radix & 337 & 10 & 19 & $^{3}/_{4}$\\
30 & 19 & 2 & 12 & 2 & 1 & 11 & 14 & 30 & 366 & 11 & 25 & $^{1}/_{2}$\\
60 & 48 & 3 & 28 & 3 & 2 & 11 & 3 & 60 & 396 & 1 & 28 & 0\\
90 & 77 & 5 & 14 & 4 & 3 & 10 & 22 & 90 & 425 & 2 & 2 & $^{3}/_{4}$\\
120 & 106 & 7 & 0 & 5 & 4 & 10 & 12 & 120 & 454 & 3 & 10 & $^{1}/_{2}$\\
150 & 135 & 8 & 16 & 6 & 5 & 10 & 1 & 150 & 488$^{a}$) & 4 & 19 & $^{1}/_{4}$\\
180 & 164 & 10 & 2 & 7 & 6 & 9 & 21 & 180 & 512 & 6 & 28 & 0\\
210 & 193 & 11 & 18 & 8 & 7 & 9 & 10 & 210 & 541 & 7 & 7 & $^{3}/_{4}$\\
240 & 223 & 0 & 29 & 9 & 8 & 8 & 29 & 240 & 570 & 8 & 15 & $^{1}/_{2}$\\
270 & 252 & 2 & 15 & 10 & 9 & 8 & 19 & 270 & 599 & 10 & 24 & $^{1}/_{4}$\\
300 & 281 & 4 & 1 & 11 & 10 & 8 & 8 & 300 & 628 & 11 & 3 & 0\\
330 & 310 & 5 & 17 & 12 & 11 & 7 & 27 & 330 & 658 & 0 & 12 & $^{1}/_{2}$\\
360 & 339 & 7 & 3 & 13 & 12 & 7 & 17 & 360 & 687 & 1 & 15 & $^{1}/_{4}$\\
390 & 368 & 8 & 19 & 14 & 13 & 7 & 6 & 390 & 716 & 3 & 24 & 0\\
420 & 397 & 10 & 5 & 15 & 14 & 6 & 25 & 420 & 745 & 4 & 3 & $^{3}/_{4}$\\
450 & 426 & 11 & 21 & 16 & 15 & 6 & 15 & 450 & 774 & 5 & 11 & $^{1}/_{2}$\\
480 & 456 & 1 & 2 & 17 & 16 & 6 & 4 & 480 & 803 & 6 & 20 & $^{1}/_{4}$\\
510 & 485 & 2 & 18 & 18 & 17 & 5 & 24 & 510 & 832 & 8 & 28 & 0\\
540 & 514 & 4 & 4 & 19 & 18 & 5 & 13 & 540 & 861 & 9 & 8 & $^{3}/_{4}$\\
570 & 543 & 5 & 20 & 20 & 19 & 5 & 2 & 570 & 890 & 10 & 16 & $^{1}/_{2}$\\
600 & 572 & 7 & 6 & 21 & 20 & 4 & 22 & 600 & 919 & 12 & 25 & $^{1}/_{4}$\\
630 & 601 & 8 & 22 & 22 & 21 & 4 & 11 & 630 & 948 & 13 & 4 & 0\\
660 & 630 & 10 & 8 & 23 & 22 & 4 & 0 & 660 & 997$^{b}$) & 14 & 13 & $^{3}/_{4}$\\
690 & 659 & 11 & 24 & 24 & 23 & 3 & 20 & 690 & 1006 & 16 & 21 & $^{1}/_{2}$\\
 &  &  &  & 25 & 24 & 3 & 9 &  &  &  &  & \\
 &  &  &  & 26 & 25 & 2 & 29 &  &  &  &  & \\
 &  &  &  & 27 & 26 & 2 & 19 &  &  &  &  & \\
 &  &  &  & 28 & 27 & 2 & 7 &  &  &  &  & \\
 &  &  &  & 29 & 28 & 1 & 27 &  &  &  &  & \\
 &  &  &  & 30 & 29 & 1 & 16 &  &  &  &  & \\}}\addtocounter{footnote}{-1}\stepcounter{footnote}\footnotetext{The heads of the tables that Suter copies from the manuscripts stand in their Latin: \emph{anni collecti} and \emph{residui}, the collected and the remaining (single) years; \emph{anni iazdeiardi post aeram arabum}, the years of Yazdegerd after the era of the Arabs; \emph{anni diocletiani completi}, the complete years of Diocletian; \emph{anni}, \emph{menses}, \emph{dies}, \emph{partes}: years, months, days, parts.}
\Pg{XVII}4) At the foot of fol. 9$^{r}$ there is a small table that allows the conversion of \emph{Arab} years into \emph{Christian} ones, but only for the \emph{anni collecti} from 30 to 660; it is thus incomplete. Perhaps it is a remnant of the table mentioned in the commentary, p. 36, which is missing in the other manuscripts; to be sure, it is only a scholium by a later hand, but I give it here as well:\par
\TTab{}{rrrrrr}{\emph{Notae} & \emph{Anni arab.} & \emph{Anni dom. collecti} & \emph{Menses} & \emph{Dies} & \emph{Fract.}\\
5 & 30 & 650 & 7 & 23 & 3\\
4 & 60 & 679 & 9 & 2 & 2\\
1 & 90 & 708 & 10 & 11 & 1\\
5 & 120 & 737 & 11 & 20 & 0\\
4 & 150 & 767 & 0 & 28 & 2\\
2 & 180 & 796 & 2 & 2 & 1\\
7 & 210 & 825 & 3 & 11 & 0\\
5 & 240 & 824$^{a}$) & 4 & 29 & 3\\
4 & 270 & 883 & 5 & 28 & 2\\
1 & 300 & 912 & 7 & 7 & 1\\
5 & 330 & 941 & 8 & 16 & 0\\
4 & 360 & 970 & 9 & 24 & 3\\
2 & 390 & 999 & 11 & 3 & 2\\
7 & 420 & 1029 & 0 & 7 & 0\\
5 & 450 & 1058 & 1 & 15 & 3\\
3 & 480 & 1087 & 2 & 24 & 2\\
1 & 510 & 1116 & 4 & 3 & 1\\
5 & 540 & 1145 & 5 & 12 & 0\\
4 & 570 & 1174 & 6 & 20 & 3\\
2 & 600 & 1203 & 7 & 29 & 2?\\
7 & 630 & 1232 & 9 & 7 & 1\\
5 & 660 & 1261 & 10 & 17 & 0\\
 & 690 & 1290 & 11 & 25 & 3\\
 & 720 & 1320 & 1 & 4 & 2\\
 & 750 & 1349 & 2 & 13 & 1\\}
On this table we have to remark: under a) it should read 854; the numbers of the last column mean “quarters”; the numbers of the column \emph{Dies} (days) are often faulty, and can easily be corrected from modern tables; the \emph{Fractiones} too are not right throughout. The last three lines, for the years 690, 720 and 750, have been added by a more recent hand, and in Arabic numerals that seem to me to be those of the fourteenth or fifteenth century\PrNote{1}{XVII}{The figures of the 2nd, 4th and 6th columns were illegible for me because the photographic image was too faint; for a copy of them from the original I am most grateful to Mr. Gonzalez, archivist in Madrid, a pupil of Prof. Asín.}.\par
5) In the margin of fol. 9$^{r}$ there stands the following note by a second hand: \emph{Era (Aera) quoque} (?) \emph{cesaris augusti tempore posita est: dicta autem era ex quo omnis orbis es (aes) reddere professus est reipublicae. Era secundum ysidorum adcescit (sic!) — Bissextus autem} \Pg{XVIII}\emph{accescitur}\PrNote{1}{XVIII}{Probably for \emph{accersitur} = \emph{arcessitur} (= to fetch, to take).} \emph{a sexto. Nonas marcii usque ad diem pridie kalendarum ianuarii apponitur in cursu lunae} (?) (the era, too (?), was instituted in the time of Caesar Augustus; it was called era because the whole world then professed to pay tribute (\emph{aes}) to the state. The era, according to Isidore, \emph{adcescit} (sic!) — but the bissextile day is taken from the sixth. From the Nones of March to the day before the Kalends of January it is added in the course of the moon (?)).\par
The words \emph{dicta autem era ex quo . . . reipublicae} are indeed a quotation from Isidore of Seville, which L. Ideler also cites in his attempts to explain the word \emph{aera}\PrNote{2}{XVIII}{\emph{Handbuch der mathem. u. technischen Chronologie}, Berlin 1825–26, II, 426–430.}. The explanation of \emph{bissextus} is hardly intelligible, and was probably misunderstood by the scribe too. As is well known, the word comes from the fact that in leap years one said \emph{twice}: \emph{Sextus ante Kalendas Martii}, that is, one counted 24 February \emph{twice}. The scribe takes the \emph{Nonae Martii} instead of the \emph{Kalendae Martii}, and with what follows he probably means that the leap day was intercalated at various places, even at the end of December, which, as we shall see below, was the case in the so-called Spanish era. — What is meant by the words \emph{in cursu lunae} we do not understand.\par
6) On fol. 11$^{v}$, at the words \emph{ideo quotiens duodecim menses in annum reducimus, totiens ab ipsa reductionis summa} (therefore as often as we reduce twelve months to a year, so often from the sum of the reduction itself; in our text p. 6), the following marginal note by a second hand is added: \emph{id est a mensibus et diebus residuis ex quibus fit annus qui aliis annis adiicitur; non enim complebitur annus ex XII mensibus XXX dierum nisi addatur V dies et quarta; menses enim tantum XXX dierum hic dantur} (?), \emph{unde erit eis quandoque addendum quandoque subtrahendum ut vere romani menses habeantur} (that is, from the remaining months and days, from which a year is made that is added to the other years; for a year will not be completed from 12 months of 30 days unless 5 days and a quarter are added; for here only months of 30 days are given (?), so that something will sometimes have to be added to them and sometimes taken away, that true Roman months may be had).\par
\Pg{XIX}7) At the lower margin of fol. 18$^{v}$ (Table 15) there is the following note: \emph{Adiectiones Veneris et Mercurii sunt adiectio solis; hae autem adiectiones omnes iuxta civitatem Londoniae in hoc libro computantur et mediis cursibus planetarum adiciuntur} (sic) (the additions of Venus and Mercury are the addition of the sun; all these additions are computed in this book for the city of London and are added to the mean courses of the planets). — By this the author of the note, and this is without doubt Robert of Chester\PrNote{3}{XVIII}{For according to the testimony of Hermannus Dalmata he translated the work of al-Battānī into Latin, and he is also said to have recomputed its tables for the meridian of London. See above, p. XIII, and al-Battānī, ed. Nallino, I, \emph{Praefatio}, XXXIV–XXXV, where, however, Rudolphus Brugensis still stands instead of Hermannus Dalmata.}, means to say that the mean longitudes of Venus and Mercury are the same as that of the sun, and that for these and for the three upper planets he has computed the \emph{adiectiones} for the meridian of London. By these \emph{adiectiones} the following is to be understood. The mean longitudes of the sun, the moon and the planets computed from Tables 9–20 hold for the meridian of \emph{Arin} (\emph{Ujjain}); for London a certain quantity must be added to the mean longitude of each of these heavenly bodies, namely its mean motion (\emph{motus medius}) in c. 5$^{h}$ (for Ujjain is c. 75° east of London); this quantity to be added Robert of Chester calls \emph{adiectio}. — He has given these \emph{adiectiones} in several places (each time at the lower margin of the leaf): for Saturn on fol. 24$^{v}$ (Table 9) as 18″, for Jupiter on fol. 28$^{v}$ (Table 11) as 45″, for Mars on fol. 14$^{v}$ (Table 13) as 4′ 49″, and for the dragon's head on fol. 23$^{v}$ (Table 19) as 30″; the tables for the mean motion of the sun and of the moon are missing in N. These figures, however, do not agree with our tables for a difference in time of 5$^{h}$; Robert of Chester seems to have taken it as not quite 4$^{h}$. The approximately correct figures, from Tables 10, 12, 14 and 20, are: Saturn 25″, Jupiter 1′ 2″, Mars 6′ 33″, the dragon's head 40″ (for the sun 12′ 19″, for the moon 2° 44′ 42″).\par
8) On fol. 23$^{v}$ (Table 19), in the lower left corner, N adds the following figures, which differ in the seconds, and partly in the minutes too, from the data of the \emph{Medialitas draconis} (the mean motion of the dragon) that stand immediately above them:\par
\TTab{}{rrrrr}{\emph{collecti} & \multicolumn{4}{c}{\emph{medio die Cordubae (at noon at Córdoba)}}\\
360 & 5 & 5 & 20 & 42\\
390 & 11 & 28 & 48 & 24\\
420 & 6 & 22 & 16 & 50?\\
450 & 1 & 15 & 43 & 49\\
480 & 8 & 9 & 11 & 32\\
510 & 3 & 2 & 39 & 14\\
540 & 9 & 26 & 6 & 57\\
570 & 4 & 19 & 34 & 39\\}
9) On fol. 24$^{r}$ (Table 20), N has in the last column (it leaves out the thirds) the following figures for the seconds: 0, 0, 0, 0, 1, 1, 1, 1, 2, 2, 2, 3, 3, 3, 4, 4, 4, 4, 5, 5, 5, 6, 6, 6, 6, 7, 7, 7, 8, 8. One sees that several of these figures, even when the thirds that have been dropped are taken into account, do not agree with those of Mss. C and O.\par
10) On fol. 42$^{r}$, after the words \emph{Sed et aequalibus idem e contrario addendo inaequales fient} (but by adding the same to the equal ones, conversely, they will become unequal; in our text p. 25), a second hand has added: \emph{Verus dies naturalis medius est XXIIII horarum, id est revolutio CCCLX graduum et LIX min. et V sec. Unde} (or \emph{una}) \emph{hora est XV grad. et II. min. et XXVIII sec. Sed quoniam gradus aequinoctialis lineae, secundum quam haec determinata} (?) \emph{sunt, et zodiaci in quo sol movetur, non similiter transeunt meridianam lineam, sed et sol aliquando citius aliquando tardius contra celum movetur, necesse est ergo naturali diei medio aliquando addi, aliquando subtrahi. Attamen haec tabula sic facta est, quod semper subtrahitur a die media, sed aliquando sequenti die maius aliquando minus quam priori. Sed quando maius tunc ille dies aequatus a meridiana linea in meridianam erit minor die media, si autem minus tunc necesse est esse maiorem; maior enim subtractio minuit de medio, minor vero subtractio de medio et aequali residuum relinquit maius quam faceret subtractio maior. Exempli gratia: si hodie a revolutione sperae}\PrNote{1}{XIX}{\emph{revolutio sperae} = 360°.} \emph{et LIX min. et VIII sec. subtraherentur II min. et VIII sec., et in sequenti die III min. et VIII sec., esset tunc dies aequatus revolutio sperae et LVIII min., quod est minus die medio; item si priori die III min. et VIII sec. subtraherentur et sequenti die tantum II min. et VIII sec., erit dies aequatus revolutio sperae et LX min., quod est maius die medio} (the true mean natural day is of 24 hours, that is, a revolution of 360 degrees and 59 min. and 5 sec. Hence (or: one) hour is 15 deg. and 2 min. and 28 sec. But since the degrees of the equinoctial line, by which these things are determined (?), and of the zodiac, in which the sun moves, do not cross the meridian line alike, and the sun moreover moves against the heaven now faster, now slower, something must therefore be added to the mean natural day at one time, subtracted at another. This table, however, is so made that something is always subtracted from the mean day, but on the following day sometimes more, sometimes less than on the one before. And when more, that equated day from the meridian line to the meridian line will be less than the mean day; when less, it must be greater; for the greater subtraction diminishes the mean day, while the smaller subtraction from the mean and equal day leaves a greater remainder than the greater subtraction would. For example: if today 2 min. and 8 sec. were subtracted from a revolution of the sphere and 59 min. and 8 sec., and on the following day 3 min. and 8 sec., the equated day would then be a revolution of the sphere and 58 min., which is less than the mean day; likewise, if 3 min. and 8 sec. were subtracted on the earlier day and only 2 min. and 8 sec. on the following one, the equated day will be a revolution of the sphere and 60 min., which is greater than the mean day).\par
\Pg{XX}11) In the tables of the conjunction and the opposition of the sun and the moon for the \emph{anni collecti} (fol. 42$^{v}$ and 43$^{r}$, Tables 69 and 70), N also gives the data for the years 541 and 571, which are missing in C and O; the former seem to be in the same hand as the preceding ones, the latter in another hand. Since the table can always be continued by anyone, we do without reproducing these lines.\par
12) On fol. 47$^{v}$ (in our text p. 29), after the words \emph{erit et ipsa meridionalis} (it too will be southern), a second hand (?) has added: \emph{Haec circa meridiem, alibi autem: Inventa vera lunae latitudine nadair}\PrNote{1}{XX}{Probably \emph{nadir}.} \emph{gradus coniunctionis ponatur in astrolabio super horam coniunctiones et videatur quot gradibus distet gradus coniunctionis a centro minimi circuli almucantarat, et si fuit vera lunae latitudo septemtrionalis, auferatur ab illis gradibus, si meridiana, addatur; et per id fiat introitus in tabulas latitudinis per aspectum} (this about noon; elsewhere, however: when the true latitude of the moon has been found, let the nadir of the degree of the conjunction be set on the astrolabe on the hour of the conjunction, and let it be seen how many degrees the degree of the conjunction is distant from the centre of the smallest almucantar; and if the true latitude of the moon was northern, let it be taken from those degrees, if southern, added; and with this let the tables of the latitude by aspect be entered).\par
13) On fol. 49$^{r}$ (in our text p. 29), after the words \emph{horas coniunctionis quaesitae ponet} (will set the hours of the conjunction sought), a second hand has added: \emph{Introitus harum tabularum hic est: primo videatur coniunctionis distantia solis et lunae a capite vel cauda et si fuerit luna in longiori longitudine sui brevis circuli}\PrNote{2}{XX}{\emph{brevis circuli} = \emph{epicycli} (of the small circle = of the epicycle).} \emph{intretur in tabulas priores, aliter in posteriores et sumatur de digitis quod opponitur distantiae praedictae. Exinde sumatur diversitas aspectus lunae et videatur quot digitis ipsa aequipolleat. Et si fuerit luna tunc septemtrionalis a sole addantur illi digiti super inventos digitos in tabula, si meridiana, demantur si poterit, aliter enim non erit eclipsis; et sic inventum erit quantitas eclipsis. Et tunc cum illo invento in tabula sumantur minuta casus in eius directo et erit mora usque ad mediam eclipsim. In diversitate aspectus quot fuerint digiti sic inveniatur: Per tabulas elbut inveniatur quantitas solaris corporis et dividatur in XII aequas partes quia semper duodecima diametri solis digitus dicitur. Videatur quotiens eius duodecima in diversitate aspectus contineatur, et tot fient ex ea digiti. Si ergo inventum fuerit plus XII digitis et XLVIII min. in longitudine propiori vel plus X et XLVIII min. in longiori, et luna fuerit septemtrionalis a sole, auferantur praedicti digiti de invento et residuum clarum in sole relinquitur. Si vero luna fuerit meridiana et inventum secundum se obscurabit de sole, haec secundum eos quibus sol semper meridianus est; quia cum fuerit septemtrionalis contra operari oportebit} (the entry of these tables is this: first let the distance of the sun and the moon at the conjunction from the head or the tail be seen; and if the moon is at the greater distance of its small circle, let the first tables be entered, otherwise the second, and let the digits be taken that stand against the said distance. Then let the diversity of aspect of the moon be taken, and let it be seen to how many digits it amounts. And if the moon is then north of the sun, let those digits be added to the digits found in the table; if south, let them be taken away, if that can be done, for otherwise there will be no eclipse; and what is so found will be the magnitude of the eclipse. And then, with what has been found, let the minutes of the fall be taken in the table, in the line opposite it, and that will be the duration up to the middle of the eclipse. How many digits there are in the diversity of aspect is found thus: by the tables of \emph{elbut} let the size of the body of the sun be found, and let it be divided into 12 equal parts, since a twelfth of the diameter of the sun is always called a digit. Let it be seen how many times its twelfth is contained in the diversity of aspect, and so many digits will be made of it. If then more than 12 digits and 48 min. is found at the nearer distance, or more than 10 and 48 min. at the farther, and the moon is north of the sun, let the said digits be taken from what has been found, and the remainder is left bright in the sun. But if the moon is southern, what has been found will by itself darken so much of the sun; this for those for whom the sun is always to the south; for when it is to the north one will have to work the other way round).\par
Then there follows, by a third hand: \emph{Sed et in maiori elongatione ante caudam vel post caput, quia usque ad XXIII gradus fit solis eclipsis. Et tunc sciatur vera lunae latitudo et diversitas aspectus latitudinis eius; et auferatur minus de maiori, et per residuum erit quantitas scita eclipsis, cuius digiti per solis et residui quantitatem, ut praedictum est, investigentur, et per eos mora in tabula. Iungantur autem medietates}\PrNote{3}{XX}{In the text \emph{mediates}.} \emph{diametrorum solis et lunae, et si residuum praedictum fuerit eis aequale vel maius, non erit eclipsis, si nichilum fuerit residuum, totalis, si vero residuum minus fuerit, erit eclipsis partialis} (but also at a greater elongation before the tail or after the head, since an eclipse of the sun occurs up to 23 degrees. And then let the true latitude of the moon and the diversity of aspect of its latitude be known; and let the smaller be taken from the greater, and by the remainder the magnitude of the eclipse will be known, whose digits are to be found from the size of the sun and of the remainder, as was said before, and by them the duration in the table. Let the halves of the diameters of the sun and of the moon be joined; and if the said remainder is equal to them or greater, there will be no eclipse; if the remainder is nothing, it will be total; and if the remainder is less, the eclipse will be partial).\par
We have remarked in the commentary on chapter 35 that this chapter is very short and certainly incomplete. The author of the first of the above additions seems to have felt this too, and therefore thought he had to give a better and more intelligible account of the determination of an eclipse of the sun. But his rule is \Pg{XXI}when one compares it with that of al-Battānī, probably not correct either, or at least it too is incomplete, which led a later hand to add a second correction.\par
In the text and in the tables there occur some quite corrupt \emph{Arabic} words and sentences, which I should like to try to explain here, since I could not well place them in the glossary under a definite headword. How they came into the work is hard to decide, except for the Persian names of the planets; they seem to me mere games of the translator or of a copyist; it can hardly be supposed that they come from Maslama al-Majrīṭī, let alone from al-Khwārizmī. For the kind help that Professors Nallino in Palermo and Seybold in Tübingen gave me with the difficult passages, I express my sincere thanks to them here as well.\par
In Ms. O, on fol. 103$^{v}$ (Table 7), there stands the following note in the upper margin: \emph{kulelach. vveli. kemithl. elhileli. fikemelen. wanuczeni.} This is probably meant to be \emph{kull al-aḥwāli kamithl al-hilāli fī kamālin wa-nuqṣānin}, which means, freely translated: all changes (of life, of nature) behave like the moon; (they show themselves) in a waxing (up to fullness) and in a (following) waning.\par
In the same manuscript, on fol. 104$^{v}$ (Table 9), above the column title \emph{Heza Saturni supradictum}, there stands the following note: \emph{Nota quod hoc argumentum felek eltedewir servit. bifelek eltedewir lieztekim asmir.} (note that this argument serves the \emph{felek eltedewir} ...). — \emph{Felek eltedewir} = \emph{falak al-tadwīr} is the \emph{epicycle} of the planets; \emph{lieztekim asmir} might, as Nallino conjectures, mean \emph{li-yastaqīm al-sair}, or \emph{al-masīr}, that is, that it may determine, order, regulate the course (of the planet); and indeed the epicycle was introduced for this purpose.\par
\Pg{XXII}In the same manuscript, on fol. 127$^{v}$ (Table 55), there is the following note in the upper margin: \emph{Cullel. kavvekib. kumna. fiscerafehu. ille Otari. ahine unxi ademu.} Nallino conjectured that the whole might be a verse in honour or praise of some high personage (a prince), and should read \emph{kullu l-kawākibi qumna fī sharafihi illā ʿUṭārida}, that is, all the planets rose in his honour except Mercury; but the three words \emph{ahine unxi ademu} remained unclear to him. — On a visit to Prof. Seybold in Tübingen in the autumn of 1913 I laid this passage before him too; it at once reminded him of some passages of the Koran\PrNote{1}{XXI}{See Suras II, 32; VII, 11; XX, 116.} that tell of the angels, who all fell down before \emph{Adam} except \emph{Iblīs} (Satan); and he therefore put forward the conjecture, surely well founded, that the \emph{a} of \emph{ahine} is probably corrupted from a \emph{d} and belongs at the end of \emph{Otari}, and that the \emph{x} in \emph{unxi} is to be read \emph{sh}, after the Spanish manner of transcription, so that the last three words are to be read \emph{ḥīna unshiʾa ādamu}, and the whole sentence, in half classical, half vulgar pronunciation, \emph{kull al-kawākib qumna fī sharafihi illā ʿUṭārid ḥīna unshiʾa ādamu}, that is, all the planets rose in his (Adam's) honour except Mercury, at the time when Adam was created. — That \emph{Mercury} here takes the place of \emph{Satan} (\emph{Iblīs}) probably has its reason in the fact that in the Middle Ages the Greek \emph{Hermes} was identified with the \emph{Hermes Trismegistos} or \emph{Thoth} of the Egyptians, and he was the patron god of the alchemists, astrologers and magicians. In the books of miracles and magic of the Christian Middle Ages \emph{Ophiel} is named as one of the seven princes of the underworld; this word is very probably compounded of the Greek \emph{ophis} = serpent and the Hebrew \emph{el} = god, thus serpent-god = \emph{Hermes}; joined with the \emph{megistos} of the word \emph{Trismegistos}, \emph{Ophiel} became \emph{Megistophiel}, and from this arose the corrupted, or deliberately distorted, \emph{Mephistopheles}. This is probably the best etymology of the word\PrNote{1}{XXII}{See J. Goebel in the \emph{Beilage zur Allgem. Zeitung}, 1905, no. 195.}.\par
Again in Ms. O, in the upper margin of fol. 132$^{v}$ (in our text p. 20), there stand the four words \emph{eltabeb, helhacib, elhaazem, el-munegim}; the first, the second and the fourth are probably to be read \emph{al-ṭabīb, al-ḥāsib, al-munajjim}, and then mean: the physician, the reckoner, the astronomer; the third I cannot interpret. What the scribe means to say by these words is unclear to me; perhaps he means that the following chapter, \emph{Quot gradibus in qualibet regione quodlibet oriatur signum} (with how many degrees each sign rises in any region), is important for these professions.\par
In Ms. C, on fol. 83$^{r}$ (p. 27 of our text), after the words \emph{et accipies quod contra invenies} (and you will take what you find opposite), there stand the following: \emph{wakhod mebibelche}; Nallino believes, and probably rightly, that the last word must be read \emph{mekibelche}, and the sentence would then be \emph{wa-khudh mā qibālahā}\PrNote{2}{XXII}{For the reader who does not know Arabic we remark that the western Arabs pronounced \emph{ā} as \emph{ē}, and in Morocco still pronounce it so (\emph{Fēs} for \emph{Fās}).}, that is, and take what stands opposite it (that is, opposite the argument); thus simply the Arabic text of the preceding translation \emph{et accipies quod contra invenies}.\par
In the titles of Tables 27, 33, 39 and 45 both Mss. C and O give the \emph{Persian} name of the planet after its \emph{Arabic} one each time; only in Table 51 is the Persian name of Mercury missing. Those of Saturn (\emph{Keiwen} = \emph{Kaiwān}), Jupiter (\emph{Hormi} = \emph{Hormuz}) and Mars (\emph{Baheram} = \emph{Bahrām}) I recognized, but those of Venus\PrNote{3}{XXII}{The Persians had two different names for this planet.} are so corrupt that I could not succeed in interpreting them. On fol. 122$^{v}$ (Table 45) of Ms. O, after the Arabic name of Venus (\emph{elzohara}), there stand the following words: \emph{beied hakht eneid}; on fol. 65$^{r}$ of Ms. C, after the same Arabic word, there stands \emph{bei ed halt eneid}. In the last word, \emph{eneid}, I did suspect the Persian name of Venus known to me, \emph{nāhīd}, but the \emph{e} before \emph{neid} troubled me, for I did not know that the Persian name is also written \emph{anāhīd}; \emph{beied hakht} or \emph{bei ed halt}, however, was quite unintelligible to me. Here again Nallino's knowledge of these things put me on the right path: \emph{beied hakht eneid} is corrupted from \emph{bēdukht anāhīd}; these are the names of two ancient Iranian female deities, which were later transferred to the planet Venus. — It is very probable that these Persian names of the planets come from al-Khwārizmī, for Maslama will hardly have understood Persian.\par
\Pg{XXIII}On the principles that have guided me in reproducing the text and the tables I must remark the following.\par
In the text the words are reproduced as they stand in the manuscripts, with these exceptions: first, for the genitive and dative ending of the first declension singular the modern \emph{ae} has been written instead of the medieval \emph{e}; secondly, for \emph{u}, when it stands before a vowel and is therefore read \emph{v}, this letter has always been put; thirdly, both manuscripts often (not always) write \emph{c} for \emph{t} before \emph{i} and a following vowel; we have always written \emph{t}.\par
The text and the tables contain only Roman numerals, except for some later additions in O and N. In the text I have kept the Roman numerals, except in the addition by a later hand to chapter 21, which contains very many and rather large numbers and occurs only in C. In the tables, to make printing and reading easier, I have replaced all the numerals by Arabic ones.\par
For zero three signs occur, in the text as well as in the tables: C and O have now \Gr{τ} (= \emph{teca})\PrNote{1}{XXIII}{See M. Curtze, \emph{Petri Philomeni de Dacia in Algorismum vulgarem Johannis de Sacrobosco Commentarius}, Hauniae 1897, pp. 2 and 26.}, now \Gr{θ} (= \emph{theta}?), N always $\overline{0}$\PrNote{2}{XXIII}{\Gr{τ} and $\overline{0}$ are also found in the \emph{Prologus N. Ocreati in Helceph ad Adelardum Batensem magistrum suum} (ed. C. Henry in the Abhandlungen z. Geschichte der mathem. Wissenschaften III, p. 131 ff.). Likewise in the manuscript of the Escorial that Nallino used for his edition of al-Battānī the sign $\overline{0}$ stands in the tables where, for example, the minutes are wanting.}. It is interesting that in N, in various places, some of which I have mentioned in the footnotes, XXX0 (or XX0) is written for 38 (a few times also for 28); so, in order not to let the number in Roman numerals become too long, VIII was replaced by 0, which is surely the initial letter of \emph{octo}.\par
As for the tables, all the manuscripts except N show an incredible arbitrariness and inconsistency in the titles and in the headings of the columns: sometimes both the Arabic and the Latin title stand there, sometimes only the Arabic, sometimes only the Latin, sometimes no title at all. The headings of the columns, too, are often worded differently although they are meant to designate the same thing; thus, for example, in the same manuscript one table has \emph{menses arabici} and another \emph{menses arabum}, one \emph{in annis collectis} and another only \emph{in collectis}, one \emph{via}, another \emph{semita}, a third \emph{catar} (= \emph{linea}), one \emph{recedentis} and another \emph{descendentis}, etc.; often the column titles are left out altogether, especially in C. The greatest confusion reigns in the designations of the smaller parts of the angle: one table has \emph{Min. Sec.}, another \emph{Dak.}\PrNote{3}{XXIII}{\emph{Dak.} = \emph{Dakaicae} (see the Arabic glossary).} \emph{Then.}\PrNote{4}{XXIII}{\emph{Then.} = \emph{Theniae} (see the Arabic glossary).}, a third \emph{Dak. Sec.}, a fourth (especially in C, but not throughout) \emph{P.}\PrNote{5}{XXIII}{\emph{P.} = \emph{Puncta} for \emph{Min.}} \emph{M.}\PrNote{6}{XXIII}{\emph{M.} = \emph{Minuta} for \emph{Sec.}}, and these names are now abbreviated so, now written out in full. Only in the designation of the signs of the zodiac (\emph{Signa}) and of the degrees (\emph{Gradus}) is there agreement, but they are \Pg{XXIV}sometimes more, sometimes less abbreviated. On this point I have simplified things as far as possible and always written Sig. Gr. Min. Sec.\par
The establishment of the text and the critical apparatus are on the whole the work of Bjørnbo. This scholar was of the opinion, as I learned from a letter of Prof. Heiberg to me, that the text of C was the best, and for this reason he generally took it as his basis. A renewed comparison of C and O\PrNote{1}{XXIV}{Bjørnbo too had intended this, as various notes in his manuscript show; but unfortunately he could no longer carry out a second reading, and I was therefore often obliged to make changes in his report of the readings.}, however, has shown me that in several places the reading of O is the more apt (a few times also that of N); in such cases I have therefore taken the liberty of adopting the better reading into the text. Where the reading of a manuscript is not given in the footnotes, it agrees with that of the text.\par
The commentary that follows the text is entirely my own work. I first asked myself whether it might be necessary to follow the text with a German translation, since the subject is often set out very briefly and obscurely; but I told myself that the reader would be only half served by it, for whoever is not acquainted with ancient and medieval astronomy could not do much with a mere translation, and a commentary would have to be added to it as well. I have therefore done without the translation and contented myself with a commentary, which I have tried to make more useful by giving, for the chief astronomical problems treated in this work, examples solved by the rules of the text. — In the commentary I have translated the titles of the individual chapters of the text fairly literally; for convenient reference the chapters are numbered, which they are not in the manuscripts.\par
I must confess that this commentary was a difficult and laborious work for me, and whoever reads through the individual chapters of the text will surely find this understandable. Here the excellent edition of al-Battānī, with the commentary on it, by C. A. Nallino and G. Schiaparelli\PrNote{2}{XXIV}{This work, which appeared in three parts from 1899 to 1907 under the title \emph{Al-Battānī sive Albatenii Opus astronomicum, edit. a} C. A. Nallino, in the \emph{Pubblicazioni del R. Osservatorio di Brera in Milano}, N. XL, I shall cite throughout as Batt., ed. Nallino, or simply as Batt.} rendered me the most valuable services; without this edition a commentary on the present work would hardly have been possible for me. In spite of this help, however, several points have remained unclear, and I hope that scholars versed in these questions will perhaps lend their support to clearing them up.\par
In the commentary I have allowed myself to use abbreviations for the three proper names that occur most often, since this also makes the printing considerably easier: so I always write Kh. for al-Khwārizmī, Batt. for al-Battānī and Ptol. for Ptolemy.\par
\Pg{XXV}The work closes with two indexes, an \emph{Arabic glossary} and a general \emph{index of names and subjects}. The basis of the former was compiled by Dr. R. O. Besthorn in Copenhagen, to whom, together with J. L. Heiberg, we owe the edition of the oldest Arabic translation of Euclid. Various things were afterwards supplemented by me, in particular the correct forms of the Egyptian and Persian names of the months. I give the Arabic names only in transcription, first as they stand in the text and then in the correct form; in this I follow the rules of the \emph{Encyclopaedia of Islam}, which is now appearing under the direction of Prof. Houtsma in Utrecht and others. For the reader I will only mention here that \emph{dj} is to be pronounced like English \emph{j}, \emph{z} like a voiced \emph{s}, \emph{kh} like the Alemannic \emph{ch}, \emph{y} like English \emph{y}, and \emph{dh} and \emph{th} like the voiced and the voiceless English \emph{th}\Note{Suter gives the German equivalents: \emph{dj} as \emph{dsch}, \emph{z} as soft \emph{s}, \emph{y} as \emph{j}.}; the other signs need no explanation. The meaning of the Arabic words I have given in German\Note{In this translation the meanings are given in English.}, with the agreement of Dr. Besthorn, who had originally added it in Latin. — As to the use of the glossary, I point out that in all words that begin with the article \emph{al} or \emph{el} the article is to be left out: look for \emph{elmuht} under \emph{muht}, for \emph{eltheniae} under \emph{theniae}, etc. — For words that recur very often, such as \emph{dakaicae} (= minutae), \emph{theniae} (= secundae) and a few others, I leave out the references to the pages, except those where their meaning is explained.\par
For both indexes the following holds: numbers without a preceding letter are the pages of the introduction, of the text and of the commentary; numbers preceded by T. are the numbers of the tables; N in brackets means “note”.\par
\renewcommand{\Other}{la}
\ChHead{T01-0}{\Pg{1}Here begins the zīj of al-Khwārizmī, by Adelard of Bath, taken from the Arabic.}{Here begins the z\81\053j of al-Khw\81\001rizm\81\053, by Adelard of Bath, taken from the Arabic.}{Here begins the zīj of …}
This book contains the positions of the seven planets and of the Dragon,\Note{The Dragon (\emph{draco}) is the ascending node of the orbit of the moon, the Dragon's head (Suter, p. 41).} determined from the noon of Wednesday to the noon of Thursday. In the same way it holds for the other days of the week, from the noon of one day to the noon of the next. For the noon of Wednesday was the beginning of the Hijra (\emph{elhigera}) and of the month al-Muḥarram (\emph{elmuharram}), and therefore the zīj\Note{In the Latin \emph{ezich}: a work of astronomical tables (Suter, p. 32).} too takes its beginning from it.\par
So in this volume al-Khwārizmī has set out the computation (\emph{examinatio})\Note{\emph{Examinatio} renders the Arabic \emph{taʿdīl}. In most places of this text it is the correction of a mean place, and is then translated “equation”.} of the planets and of the times for the middle place of the earth, called Arin,\Note{Ujjain in India, which the older Arab astronomers placed on the equator, in the middle of the inhabited half of the earth (Suter, pp. 33 and 72).} from which the distance to the four ends of the world is equal, namely ninety degrees, the fourth part of a circle. To describe all the regions of the earth and to determine all times would be tedious and endless; therefore noon is noted in place of the countless times and Arin in place of the numberless lands, in such a way that from this root it is not difficult to determine the other regions and times by the rules of geometry and arithmetic.\par
Meanwhile let this be asked of the reader: one who comes without these arts should hold whatever comes up in these lines of computation, by the rules written below, \Pg{2}to be certain rather than necessary. But once steeped in them, and having tried Ptolemy's \emph{Almagest} (\emph{elmagesti}), the reader will not doubt that everything that comes out here comes out of necessity. So much for this.\par
Now, since time is here compared with the course of the planets, of these we must treat first.\par
\ShHead{c1}{Chapter 1. Description of the year of the Arabs.}{Chapter 1. Description of the year of the Arabs.}{Chapter 1}
The year of the Arabs, then, is reckoned by the course of the moon. They call a year the time in which the moon, having left the sun, has overtaken it twelve times; it is made up of 354 days with the addition of a fifth and a sixth of a day, which are eleven thirtieths of a day. These additions are not counted while they are half a day or less, and the year will be of 354 days; but when they have gathered to more than a half, a whole day will be counted, and the year will be of 355 days. This year is called in Arabic \emph{elkebice}.\Note{\emph{Kabīsa}, a leap year.} So this year of the Arabs contains twelve months, of which the first, al-Muḥarram (\emph{elmuharram}), has 30 days, the second, Ṣafar (\emph{zafar}), 29 days, and so they alternate, as the table below shows, except that the last, Dhū l-Ḥijja (\emph{dulheia}), though by its place it has 29 days, is sometimes counted as 30, when a day has grown out of the parts named above. From this it comes about that the beginning of the year of the Arabs, with its changing end, falls now in winter, now in summer.\par
\ShHead{c2}{Chapter 2. Description of the year of the Romans.}{Chapter 2. Description of the year of the Romans.}{Chapter 2}
The year of the Romans, by the course of the sun, is made up of 365 days and a quarter. This addition will not be counted while it is a quarter or a half; but when it is more than half a day, a whole day will be put down, and the year will be of 366 days; it is called \emph{bissextilis} by the Romans, \emph{elkebice} by the Arabs. \Pg{3}The Roman year contains 12 months: the first, October, has 31 days, November 30, December 31 and a quarter; the leap day is put at the end of December,\Note{So, it seems, among the Christians of Spain in the tenth century (Suter, p. 34).} so that this month is counted as 31 days in three years and as 32 in the fourth; January has 31, February 28, March 31, April 30, May 31, June 30, July 31, August 31, September 30.\par
By this arrangement of the year it is plain that the solar year is found to be 11 days greater than the lunar year; for 30 fifths and sixths make up 11 days.\par
So whoever wishes to know, as the number of these years grows, how many Arabic years are contained in how many Roman years equally, should resolve both into days; and so their agreement will be plain.\par
Since this book seeks to be of use to different nations, not all of which keep the same era, the following page has been written below, containing the eras of different kings as well as of events; so that, although these precepts are given and noted by the era of the Hijra and the years of the Arabs, both the era and the years themselves can be brought back to the notation of any other nation.\par
[Since, as the treatise required,\Note{What stands in square brackets is an addition that only some of the manuscripts have. This one is in those of Chartres, Paris and Madrid and comes from the translator or a copyist (Suter, p. 35).} we have introduced the limits of the year, its division too must be set out. The year, then, is divided into 12 months, the month into days of differing number, the day into 24 hours, the hour into 60 \emph{dakaicae} (minutes), the \emph{dakaica} into 60 \emph{zeniae}, that is, seconds.\par
Now since, as was said above, different peoples note different eras, the eras of different kings are to be added. From \emph{Athofen}, that is, the Flood of Noah, to \emph{elkarnain}, that is, Alexander,\Note{\emph{Dhū l-Qarnayn}, “the two-horned”, Alexander the Great. The era meant is the Seleucid, which begins on 1 October 312 BC (Suter, p. 34).} 2793 years, two months and 5 days; from Alexander to \emph{Acofra}, that is, the era,\Note{The Spanish era, which begins 38 years before the Christian reckoning (Suter, p. 36).} 273 years, 9 months, 17 days; from the era to the incarnation of the Lord 38 years; from the incarnation of the Lord to the Hijra 621 years, 6 months, 15 days. But since, as was said above, this book determines the positions of the planets and of the Dragon by the years and months of the Arabs, while we seek the benefit of the Latins, we have noted first of all the table placed below, \Pg{4}by which, from the year in which this book was translated into our language and for all time to come, the equivalence of any number of Roman years and months with days to the days of the Arabic years and months can be taken. The entry into this table is as follows. When you seek the year or month or day from the Hijra, you must enter with the years of the Lord, collected by thirties, to the years of the Arabs joined to them, and note what is joined; then with the single years of the same to what is joined to them, and keep it; and in the same way with the months. When all these have been gathered together, the smaller are to be reduced to the larger; and as often as 12 months are reduced to a year, so often 6 days are to be added to the number of days. But if months remain that do not fill a year, for one nothing is to be added, for two one day, for three likewise one, for four two. So you will have the years and months and days of the Arabs made equal to the Roman years with their months and days.]\par
\ShHead{c3}{Chapter 3. On the headings of the numbers.}{Chapter 3. On the headings of the numbers.}{Chapter 3}
Now that this has been explained, it must also be added, since nearly all the tables of this book are headed with the name of months, or of single years (\emph{anni plani}),\Note{\emph{Planus} renders the Arabic \emph{mabsūṭ}, “spread out” (Suter, p. 36).} or of collected years (\emph{anni collecti}) of the Arabs, what this heading means.\par
The philosophers, considering the circles (\emph{rotae}) of the planets, then the circumferences of the circles, and dividing the circles into signs, the signs into degrees, the degrees into minutes (\emph{dakaicae}), the minutes into seconds, set out to determine how much of these portions each planet passes through in each time. Therefore time too had to be divided, and so they divided the year into months, the months into days, the days into hours, the hours into minutes. Knowing, then, in how many years or months each planet passes through its circle, they came from years to months, from months to days, from days to hours, from hours to minutes. Likewise, having the reckoning of one year, they went up from one year to 30. And knowing what the planets run through in 30 years, by adding 30 to 30 up to 60, and so without end, they measured the motions of the stars over intervals of years and months and days and hours. For this reason, when they had written in the first line the minutes of hours, the hours themselves, days, months, single years and collected years, they joined \Pg{5}to them in order, by the movements of the planets themselves, the signs and degrees and minutes and seconds; they called single (\emph{plani}) the years from one to 30, and collected (\emph{collecti}) all that are heaped up by the number thirty. But let us pass on to what follows.\par
\ShHead{c4}{Chapter 4. On the beginning of the months of the Arabs, by the table written below.}{Chapter 4. On the beginning of the months of the Arabs, by the table written below.}{Chapter 4}
The use of the table placed below, by which the beginning of the months of the Arabs is found, is this. Note the number (\emph{notula}) of the collected years, then the number of the single years, for the present time; last the number of the month whose beginning we seek. When these three numbers are joined, sevens are to be taken from their sum, and what remains shows the first day of the month sought. If one is left, the first weekday is meant,\Note{Sunday. The weekdays (\emph{feriae}) are numbered from it, so that the fourth is Wednesday.} if two, the second, and so on. The order of the numbers is this, first for the months. Since the first weekday is given to the first month, and 30 days are to be counted for it, the third weekday from it will fall to the second month. As 29 days are given to this one, the fourth weekday will fall by the count to the third month, and so on. And since, by the number of days given, the number of the last month is four, the first single year too is marked with four. By adding four to this four and taking seven from the sum, the number of the second single year arises, and so on for the rest, except that the addition grows by one when the fifth and sixth part named above gather together, so that this order varies. And since by this rule, both from the adding of four and the taking away of seven and from the gathering of the parts, the number of the last single year is five, the first of the collected years too is marked with five. By adding five to it and taking seven from the sum the second number of the collected years arises, and so on. The correctness of the table, then, is established by the manner of counting described.\par
In the year 1126 from the incarnation of the Lord, the 26th day of January was the first day of al-Muḥarram, and the third weekday; the Arabic year was 520.\Note{In the Oxford manuscript only; probably the day on which the translation was begun or finished (Suter, p. 37).}\par
\ShHead{c5}{\Pg{6}Chapter 5. On finding the bissextile year.\Note{That is, the year of the Romans, the Seleucid year with its leap day. The chapter turns a date of the Hijra into a date of that era (Suter, p. 38).}}{Chapter 5. On finding the bissextile year.}{Chapter 5}
The way of finding the bissextile year, and on which weekday any month of the Romans begins, by the following tables, is this. Enter with the collected years of the Arabs, then with the single years, to the years of Alexander joined to them, and in the same way with the months of the Arabs to what is joined to them. When this sum has been gathered, the smaller are reduced to the larger, the parts to days, the days to months, the months to years. But since the months written below are noted as containing 30 days, as often as we reduce 12 months to a year, so often we shall subtract five days and a quarter from the sum of the reduction. For twelve multiplied by 30 gives no more than 360, while the year of the Romans contains 365 days and a quarter. When this sum has been weighed, count from October to the present month, and take from the sum as many days as are assigned to these months beyond 30. But if February, which has 28 days, falls among them, two days are to be added to the sum for it. So both the present month of the Romans and the day will be plain. When the sum has been set right in this way, 28 years are to be taken from it as often as they can be taken. To lessen the labour of this subtraction, a table gathered by the number 28 is placed below. Of the numbers in this table that are smaller than the sum, take the one nearest to it away from the sum, and keep in memory what remains.\par
With this remainder enter the table of the leap years, which the Arabs call \emph{kebicen}, and it will appear how the leap year stands to the present year. Nor will it be hidden on which weekday any month begins.\par
The proof of the tables for the present matter, first of the months, then of the single years, last of the collected years, is this. The months of the Arabs, which are placed after the single years, are to be reduced to single solar years and months, each of which, as was said, has 30 days; therefore a one is joined to the first lunar month, which itself has 30 days. To the second are noted the one from the preceding month and 29 days of its own. By this \Pg{7}progression 11 and 24 are joined to the last month. And since the last month is noted with 11 and 24, the first single year too is marked with the same. And since in this order the last line of the single years is marked with 29 and one and eight and three quarters, the first line of the collected years too is marked with the same sum. This is clear as follows: if the root (\emph{radix}), the starting value, is taken from it, the numbers named will be found. And since the collected years grow by thirties, the numbers of the last line of the single years, that is, 29 and 1 and 8 and three quarters, are added for each following one to the preceding. So the page can grow without end.\par
The proof of the table of leap years is had from the number of days written above for the months themselves. For since October begins on the second weekday and has 31 days, November will be brought in on the fifth weekday. And the same reasoning holds for the others.\par
\ShHead{c6}{Chapter 6. On the division of the circles.}{Chapter 6. On the division of the circles.}{Chapter 6}
It follows that we should first say something, for the present purpose, of the circles of the planets. The circle (\emph{rota}), which the Arabs call \emph{felek}, is divided into 12 signs, the sign into 30 degrees, the degree into 60 \emph{dakaicae}, which some call parts, the \emph{dakaica} into 60 seconds, the second into 60 thirds, and in this way the size of the circle goes down as far as you like, even without end.\par
\ShHead{c7}{Chapter 7.\Note{The manuscripts give two versions of this chapter, which Suter prints side by side: here first that of Chartres and Paris, then that of Oxford.}}{Chapter 7.}{Chapter 7}
\textbf{On the elwacat, that is, the mean of the planets, first for the land of Arin, then for the noon of any region.}\Note{Arabic \emph{al-wasaṭ}, “the mean”: the mean motion or the mean place of a planet (Suter, p. 41).} For any moment, then, you will enter the table of the \emph{elwacat} of any planet, first with the collected years, then with the single years, then with the months and days and hours and moments that have all already passed. Of what you find there you will reduce the smaller to their wholes, \Pg{8}beginning from the last, the seconds. If from this reduction 12 signs have grown up, throw them away, and if any sign is left, note it below. Otherwise you will write in place of those 12 the figure of zero (\emph{cifra}), \Gr{τ}. In the same way for the others. All that remains, noted below, will be the \emph{elwacat} of that planet for the noon of the land of Arin, for which this method is made. Then subtract the longitude of your place from the longitude of the land of Arin, which is 90 degrees, and for the rest count an hour for every 15 degrees. What does not reach 15 multiply by four, and the product will be the number of moments. With these hours too, and likewise with these moments, you will enter the table of the \emph{elwacat}. What you find there and here add to the \emph{elwacat} that was for Arin, if your place is to the west; but if to the east, subtract it. So the mean position of any planet for the noon of your place will be weighed out.\par
\textbf{On finding the elwazat, that is, the mean of the planets.} Now it must be shown in what way the mean of any planet can be found. Enter then, for any time, the table of the mean with the number of collected years, then with the number of single years that have passed, I mean not counting the present one, and in the same way with the months and days and hours and parts, and take what is joined to them, first giving signs to signs, degrees to degrees, minutes to minutes and seconds to seconds, then reducing seconds to minutes, minutes to degrees, degrees to signs. What remains from these reductions will be put down. Thus if there are 70 seconds, 10 will remain; if 70 minutes, likewise 10; if 40 degrees, 10 rightly are left. But if from this reduction 12 signs have grown up, we shall neglect them. For what is left will be the mean of the planet that we are seeking, for the noon of the present day and of the land of Arin, for which this method is made. But if we are removed from it in longitude (?), the distance between our place and the land of Arin must be noted. When it has been weighed by how many degrees, or minutes too, our place is distant from Arin, an hour is to be given for each 15 degrees. What does not reach 15 is multiplied by four, and these are the moments of hours. The hours gathered from all these are to be held as lying between our noon and the noon of the land of Arin. And it must be known that, if the present place is to the east, as much as belongs to these hours is to be subtracted from the mean of the planets for the noon of the land of Arin; but if to the west, it is to be added. So the position of the planets for the noon of our place has been weighed out.\par
\Pg{9}[Note that the longitude of a clime is reckoned from the eastern or western \emph{elmuchre} to the place, but the latitude from Arin to the place, equidistantly (?). \emph{Elkuscus} shows the longitude (?).]\Note{\emph{Elmuchre} is the eastern or the western end of the inhabited half of the earth, \emph{elkuscus} probably the arc (Suter's glossary). The passage stands in the margin of the Oxford manuscript.}\par
Note also that according to the Chaldeans\Note{By \emph{Caldei} the Arabs are most probably meant (Suter, p. 43).} 4 thousand paces of a camel make a mile, and that 33 miles and a third, that is, \emph{thuld}, on the earth make half a degree in the sky, so that the whole circle of the earth contains 24 thousand miles. The reason (?): if one goes from any region straight to the south, then, when 66 miles and two thirds have been passed, a star noted in the former region will be seen to be one degree higher at the same moment of the hour. This being so, a degree and a half require 100 miles, fifteen degrees therefore a thousand, a sign therefore 2 thousand, and so twelve signs 24 thousand.\par
\ShHead{c8}{Chapter 8. On finding the place of the sun.}{Chapter 8. On finding the place of the sun.}{Chapter 8}
The place of the sun is to be sought as follows. First its \emph{elwacat}, that is, the mean, is to be found for any hour. Then from the mean found the \emph{elaug}, that is, the apogee (\emph{sublimatio}) of the sun, is to be subtracted, that is, two signs, 17 degrees, 55 minutes; and what remains will be called the \emph{elheza}, that is, the argument.\Note{\emph{Al-khāṣṣa}, the motion proper to the planet: the anomaly, which the translator calls \emph{argumentum} (Suter, p. 46).} With the number of this argument enter the \emph{tadil}, that is, the equation (\emph{examinatio}). What is joined there to this number is to be noted in the mind as well as in writing.\par
Then, if the argument is greater than six signs, the \emph{tadil} is to be added to the \emph{elwacat}; if less, it is to be subtracted from it. When this is done, the sign of the sun, and the degree, the minute and the second, will be found for you.\par
From this give out, beginning with the first degree of Aries, a sign to each sign, a degree to the degree, a minute to the minute, and a second to the second. But if minutes \Pg{10}are left over from the argument, one must enter again, adding one degree to the former degrees, and whatever has grown or lessened from this is to be given to those parts out of the equation itself.\Note{The rule is that of proportional parts; the wording of the Latin is corrupt here (Suter, p. 44).} If there are fewer than 30 seconds, they will be neglected; if more than 30, they will be brought up to their whole.\par
What comes out at the end of this division is the place that you seek. Know also that, if the argument is six signs, and zero follows in the degrees, that is, none, the \emph{elwacat} itself shows the place that you want.\par
\ShHead{c9}{Chapter 9. On finding the place of the moon.}{Chapter 9. On finding the place of the moon.}{Chapter 9}
The place of the moon will be found as follows. For any hour enter the \emph{elwacat} of the moon, and likewise its argument. Then enter the equation with the argument, and take what is joined to it. Then the parts are to be reduced to their wholes, as was said above. What belongs to the \emph{elheca} out of the \emph{tadil} is to be considered. If the \emph{elheca} is greater than six signs, the \emph{tadil} is to be added to the \emph{elwacat}; if less, it is to be taken from it.\par
\ShHead{c10}{Chapter 10. On finding the place of Saturn, Jupiter and Mars.}{Chapter 10. On finding the place of Saturn, Jupiter and Mars.}{Chapter 10}
The places of Saturn, Jupiter and Mars are to be sought as follows. First the \emph{elwacat} of each of them, and also of the sun, is to be found. Then the \emph{elwacat} of the planet itself is to be taken from the \emph{elwacat} of the sun, and what remains is to be called the \emph{elheca}. With this argument one must enter the equation of the defined apogee, if the \emph{elheca} is less than six signs. But if it is greater, enter both the defined apogee and the \emph{tadil} of the argument, and join this apogee \Pg{11}with the equation of the argument; and the whole is to be named the equated apogee (\emph{sublimatio examinata}).\Note{Tables 27–56 have a column with this heading: the apogee less half the equation of the argument (Suter, pp. 49–50).} Then this equated apogee is to be taken from the \emph{elwacat} of the planet, and what remains will be called the centre (\emph{centrum}).\par
With this centre one must enter the equation of the centre. Then, if the centre is greater than six signs, its equation is to be added to the centre itself and subtracted from the argument. But if the centre is less than six signs, its equation is to be taken from the centre and added to the argument. So, increased or lessened, they will be called the equated centre (\emph{centrum examinatum}) and the equated argument (\emph{argumentum examinatum}). Then with this equated argument enter the equation of the argument, and keep it.\par
If the equated argument is greater than six signs, its equation is to be taken from the centre found; if less, it is to be added to it; and what arises from this is called \emph{elhacil} by the Chaldeans; by us it can be called the result (\emph{obtentum}) or the last centre. To this last centre the equated apogee is to be added. The sum will show you the place of the planet.\par
Remember also to have this most readily at hand. If to any of them, argument or centre, with whose signs and degrees alone one enters the tables of the equation of the planets, some minutes are left over, one must enter again with the same signs and degrees, one degree being added. If the first equation exceeds the second by some minutes, or on the contrary the second the first, then as much of this difference as belongs to the minutes left above is to be subtracted from the first equation or added to it. What belongs to them take as follows: as many as those minutes are, so many \emph{eltheniae}, i.e. seconds, belong to them out of each of these minutes of difference.\par
\ShHead{c11}{\Pg{12}Chapter 11. On finding the places of Venus and Mercury.}{Chapter 11. On finding the places of Venus and Mercury.}{Chapter 11}
The places of Venus and Mercury are to be sought in the same way as those of the planets named above, except that their argument is written in the book,\Note{The tables of the mean motion of Venus and Mercury give the argument, not the mean place (Suter, p. 54).} and that they and the sun have one and the same \emph{elwacat}.\par
\ShHead{c12}{Chapter 12. On finding the place of the Dragon.}{Chapter 12. On finding the place of the Dragon.}{Chapter 12}
The place of the Dragon is to be had as follows: its \emph{elwacat} is noted and taken from 12 signs. What remains you will write down as the place of the Dragon.\par
\ShHead{c13}{Chapter 13. On the station, the progression and the retrogradation of the planets.}{Chapter 13. On the station, the progression and the retrogradation of the planets.}{Chapter 13}
It must also be known at what hours the planets are progressive, at what hours retrograde and at what hours stationary, in this way. With the number of the equated centre of any of the five planets enter the table of the first station, and note what is joined to it. Then this first station is taken from 12 signs. What remains will be called \emph{elmukaam eltheni}, that is, the second station. Then take the equated argument of the planet itself. If it is equal to either of the stations, the planet is stationary there. If it is between the two, that is, greater than the first and less than the second, the planet is retrograde. Otherwise it may be known without doubt to go directly forward.\par
\ShHead{c14}{Chapter 14. On the interval of time, according to the stations just described.}{Chapter 14. On the interval of time, according to the stations just described.}{Chapter 14}
If you want to know for how long they have been retrograde, when any planet is retrograde, the first station and the argument found are to be taken, and also the argument that is proper to this inquiry;\Note{Suter (p. 56) takes \emph{argumentum} here for “procedure”: the difference is divided by the daily motion of the argument of the planet.} from it one infers in how much time the planet passes through that by which the equated argument exceeds the first station; for so long, we shall say, \Pg{13}it has been retrograde. How much time there is until it becomes direct, have as follows. Consider by how much its equated argument is exceeded by the second station; then infer, by the argument proper to this matter, in how much time it passes through that. So what you seek will be found.\par
But if you want to know of a progressive planet how much time has passed from its becoming direct until now, consider by how much its equated argument exceeds the second station, and in how much time it passes through that. This is what you have inquired. If it is not far from the first station, and the question is how far it is from it, consider by how much its equated argument is exceeded by the first station, and in how much time it passes through that. By this what you seek will come out. — In the present zīj the argument named above has been written down for each of the three upper planets. For Venus and Mercury only the arguments that are assigned to them in the book serve for this matter too.\par
\ShHead{c15}{Chapter 15. The door to the knowledge\Note{\emph{Porta} translates the Arabic \emph{bāb}, “gate” and “chapter” (Suter, p. 58).} of the declination (\emph{obliquatio}) of the sun.}{Chapter 15. The door to the knowledge of the declination (obliquatio) of the sun.}{Chapter 15}
The way of finding by how much the sun has departed from the region of the equinoctial circle is this. Enter the table of its declination with the place of the sun found before; as much as is found there, so much has it moved away from the equinoctial.\par
Counting from the beginning of Aries,\Note{Here too there are two versions, first that of Chartres and Paris, then that of Oxford.} if it is found within the first three signs, its \emph{elmeil}, that is, its declination, will be ⟨gap⟩ northern and rising; if within the second three signs, northern but sinking; if it is found within the third three, or austral, ⟨gap⟩ southern and sinking; if within the remaining three, it will be southern but rising.\par
If it is found between the first degree of Aries and the third sign, it will be called \emph{shemeli}, that is, on this side, and approaching; if between the third and the sixth, it will be called \emph{shemeli} and departing; if between the sixth and the ninth, it will be called \emph{genubi}, that is, on that side, and departing; but if between the ninth and the twelfth, it will be called right and approaching.\Note{\emph{Shemeli} is northern, \emph{genubi} southern; “right” (\emph{dexter}) must also mean southern here.}\par
\ShHead{c16}{\Pg{14}Chapter 16. On the latitude of the moon.}{Chapter 16. On the latitude of the moon.}{Chapter 16}
The latitude of the moon is known as follows. When the place of the moon has been found, the \emph{elwacat} of the Dragon is added to it; the sum is the argument, with which one enters the latitude of the moon, and takes what is found in the latitude of the moon. Know also that it is just so much from the Dragon to the place of the moon; and it will be as was said above of the sun, namely how its \emph{elmeil} stands.\par
\ShHead{c17}{Chapter 17. On the latitude of the three upper planets.}{Chapter 17. On the latitude of the three upper planets.}{Chapter 17}
The door of the latitude of the three upper planets. With the equated \emph{elheca} of any of them enter the table of the first latitude, and put down the first latitude found there. Then the number of its Dragon is added to the place of the same planet found before, and the whole will be called the argument. With it enter the second latitude. Then the second latitude is to be divided by the first latitude. What falls to it is what you seek.\par
For Venus and Mercury as follows. With its equated argument enter the first latitude; then the number of the Dragon of the one or the other of these planets is added to the \emph{elwacat} of the sun and to the equated argument of the planet itself; and this whole will be the \emph{elheca}. With it enter the second latitude. Then the second latitude is to be divided by the first latitude. What belongs to it is what you seek.\par
\ShHead{c18}{Chapter 18. On the apogee (\emph{sublimatio}) and perigee (\emph{submissio}) of the planets.}{Chapter 18. On the apogee (sublimatio) and perigee (submissio) of the planets.}{Chapter 18}
The \emph{elaug} of the planets and their perigee are as follows. The apogee of the sun is this: two signs, 17 degrees and 55 minutes, no second; of Saturn 8 signs, 4 degrees, 55 minutes, in the rest nothing; of Jupiter 5 signs, 22 degrees, 32 minutes and nothing; of Mars \Pg{15}4 signs, 8 degrees, 24 minutes; of Venus 2 signs, 21 degrees, 15 minutes, 0 seconds; of Mercury 7 signs, 14 degrees, 54 minutes. The apogee of the moon is movable: in a day nothing among the signs, degrees nothing, 6 minutes, 40 seconds and 18 thirds and 48 fourths;\Note{Rather 58 thirds, as the hourly motion requires (Suter, p. 64).} in an hour nothing among the signs, among the degrees too nothing, among the minutes nothing, 16 seconds, 42 thirds and twenty-seven fourths.\par
\ShHead{c19}{Chapter 19. On the Dragons of the planets.}{Chapter 19. On the Dragons of the planets.}{Chapter 19}
The Dragons of the planets are these: of Saturn 3 signs, 13 degrees, 12 minutes; of Jupiter two signs, 22 degrees, 1 minute; of Mars no sign, 21 degrees, 54 minutes; the Dragon of Venus one sign, 29 degrees, 27 minutes; lastly the \emph{eliauzehar}, that is, the Dragon, of Mercury no sign, 21 degrees, 10 minutes. The Dragon of the moon is movable: in a day no sign, no degree (sic), 3 minutes, 11 seconds, 48 thirds;\Note{Rather 10 seconds, as the hourly motion requires (Suter, p. 65).} in an hour no sign, no degree, and no minute, 7 seconds, fifty-seven thirds.\par
\ShHead{c20}{Chapter 20. On the daily motion of the moon.}{Chapter 20. On the daily motion of the moon.}{Chapter 20}
The motion of the moon in a day is no sign, 13 degrees, 10 minutes, 34 seconds, 52 thirds, 48 fourths; in an hour no sign, no degree, 32 minutes, 56 seconds, forty-seven thirds and fifty-two fourths.\Note{Rather 27 thirds and 12 fourths, as the daily motion requires (Suter, p. 65).}\par
\ShHead{c21}{Chapter 21. On the daily motion of the sun.}{Chapter 21. On the daily motion of the sun.}{Chapter 21}
The motion of the sun in a day is no sign, no degree, fifty-nine minutes, eight seconds;\Note{Ten thirds seem to have dropped out here (Suter, p. 65).} in an hour no sign, no degree, two minutes, 27 seconds, fifty thirds, twenty-five fourths.\par
\Pg{16}[According to Ptolemy in the \emph{Almagest}\Note{In the Chartres manuscript only (Suter, p. 66). \emph{Minutiae} are seconds here.} a year is of 365 days and 14 minutes and 48 seconds; a day of 59 minutes and 8 \emph{minutiae} (sic) and 17 thirds and 13 fourths and 12 fifths and nearly 31 sixths; an hour of two minutes and 27 \emph{minutiae} and 50 thirds and 43 fourths and three fifths and nearly one sixth; a month of 29 degrees and 34 minutes and 8 \emph{minutiae} and 35 thirds\Note{Rather 36 thirds: thirty times the daily motion given above.} and 36 fourths and 15 fifths and 30 sixths; the year of the Egyptians of 359 degrees and 45 minutes and 24 \emph{minutiae} and 45 thirds and 21 fourths and 8 fifths and 35 sixths; and a collected year, which is 18 years, of 1350 (sic! rightly 355) degrees and 37 minutes and 25 \emph{minutiae} and 36 thirds and 20 fourths and 34 fifths and 30 sixths; and this number remains from the adding together of 18 years when the complete cycles have been cast out.]\par
\ShHead{c22}{Chapter 22. On the appearance of the moon on the evening of the twenty-ninth day.}{Chapter 22. On the appearance of the moon on the evening of the twenty-ninth day.}{Chapter 22}
So far the equations of the planets, with what belongs to that consideration, have been written down. Now it is fitting to note something on the appearance of the moon. When it is asked, then, whether the moon is visible or not on the evening of the twenty-ninth day of a lunar month, the place of the sun and of the moon is to be found for the noon of that day, with the amount worked out for six hours added as well; and so their place will be had for the evening of the same day. Then it is to be noted carefully by what number the place of the moon exceeds the place of the sun. If the moon is \emph{shemeli}, that is, on this northern side, the latitude of the moon is to be added to the difference noted; but if \emph{genubi}, that is, on that side, southern or austral, it is to be subtracted from it; and this will be the defined distance. Then we enter the table written below with the sign of the moon and the face of the sign, and note the corner in which they meet. If the distance is greater than what stands there, the awaited light will appear on that evening; if less, it will not; if equal, it will hardly appear even to a sharp eye and in clear air.\par
But if the question falls on the morning hour of the twenty-seventh day, the place of the sun and of the moon being noted likewise for the noon of that day, and what belongs to six hours subtracted, the rest will be treated in the way described.\par
It must be known, however, that the hours named are to be taken for the position of the present region, \Pg{17}according to what was determined above, when we treated of finding the \emph{elwacat} of the planets. For if our region lies to the east of the land of Arin, as much as that distance requires is to be added to our noon, so that by this addition the reckoning agrees with the noon of this treatise. If we dwell to the west, the contrary. With the danger of error thus driven away, the amount worked out for six hours, as was said above, is to be added or subtracted.\par
\ShHead{c23}{Chapter 23. How to find the \emph{elgeib} from the arc, and conversely.}{Chapter 23. How to find the elgeib from the arc, and conversely.}{Chapter 23}
It must be known here that the \emph{elgeib} (sine)\Note{Arabic \emph{al-jayb}, for a radius of 60 parts. The plain one is the sine itself, the diminished one, \emph{elmankuz}, the versed sine: the translator took \emph{mankūs}, “reversed”, for \emph{manqūṣ}, “diminished” (Suter, p. 69).} is of two kinds, one plain, the other diminished. The plain \emph{elgeib} of any place is to be sought in this way. With the present argument one enters the paths of the \emph{elgeib}, and what is joined to it is noted. If minutes go with the argument, a second entry is made, with one degree added to the degrees of the argument. Considering then how the second \emph{elgeib} stands to the first, it will be plain how much of it belongs to those minutes. Therefore, if the second \emph{elgeib} is greater than the first, what falls to those minutes is to be added to the first; if less, it is to be taken from it in the same way; and so the \emph{elgeib} that you seek will be found.\par
But if you want to know the diminished \emph{elgeib}, and the argument with which you enter is less than ninety degrees, the argument itself is to be taken from ninety; the [plain] \emph{elgeib} of what remains is to be found, and taken from sixty; what is left from this is what you seek.\par
If the first argument is greater than ninety degrees, to the ninety themselves their own plain \emph{elgeib} is given, and to the rest likewise what belongs to it; then what belongs to it is to be added to sixty, and the whole is to be called \emph{elgeib elmankuz}.\par
In a way not unlike this one comes back from the \emph{elgeib} to the arc, as is noted in the following table.\par
Whoever strives for skill in the discipline of astronomy should embrace this treatise \Pg{18}with the whole attention of the mind. For on this reasoning rest both the adding and subtracting of the equation and the introduction of the arguments, and the finding of the places as well. But if anyone raises the question why such \emph{elgeib} are assigned to such arguments, and conversely, let that person know that the cause of this reasoning is to be sought in Ptolemy's \emph{Almagest}.\par
\ShHead{c24}{Chapter 24. On finding the latitude of any dwelling place.}{Chapter 24. On finding the latitude of any dwelling place.}{Chapter 24}
So much may be written of the arguments and of the \emph{elgeib} that come to them. Now it seems to follow that we should explain how the latitude of the single regions, that is, the distance between them and Arin, can be found.\par
When the sun, then, is in the first degree of Aries or of Libra, let its \emph{artifa}, that is, its altitude, the greatest that it can have at noon in the present place, be subtracted from ninety degrees; what remains must be the latitude of the present place. But if the sun is in another sign, its \emph{artifa} at noon is to be taken from ninety, after the declination of the sun itself has been subtracted from it, if that was \emph{shemeli}, or added, if it was \emph{genubi}; what is left from this subtraction will show the latitude of the present place.\par
The same is further proved by the \emph{elmahwar}, that is, the pole. For one notes with the astrolabe how great the altitude of the pole is in the present place; the latitude of that place must be just so much.\par
And the altitude of the pole will be had as follows. Any star of those that know no setting is to be noted, and its \emph{elmuhit}, that is, its circumference, is to be traced by its greatest and its least altitude. When the diameter is had in this way, it will be plain that its centre is the pole.\par
\ShHead{c25}{Chapter 25. The ascensions (\emph{horoscopi}) of the signs by the \emph{elfelek elmustakim}.\Note{The right sphere, that is, the sphere as it is at the equator. \emph{Horoscopi} renders the Arabic \emph{maṭāliʿ}, “ascensions” (Suter's glossary).}}{Chapter 25. The ascensions (horoscopi) of the signs by the elfelek elmustakim.}{Chapter 25}
Here the reader must be reminded that, since there are several regions that lack latitude, but countless that have it, the rising of the signs should be considered as it is \Pg{19}in a place without latitude. For in the regions that have latitude, their risings and settings are found different at different times. Those that rise more quickly set more slowly, and conversely. But in the regions that lack latitude, like the region of Arin, in which the days are always equal, their rising is uniform at all times. Yet in every region they come up to the meridian as they do in Arin. When it is asked, then, what the rising of the signs is by the equinoctial circle, the \emph{elgeib} of the declination of the sun, which has 23 degrees and 51 minutes, is to be noted, and it will be called the first \emph{elgeib}. Then the \emph{elmeil}, that is, the declination, will be taken from 90, and the \emph{elgeib} of the argument that remains is to be sought, and it will be called the second \emph{elgeib}. After that the declination of the last degree of the sign that is in question is to be put down as the argument, and its \emph{elgeib} considered, and it will be called the third \emph{elgeib}. Last, the same declination of the last degree is to be taken from 90, and, with what remains put down as the argument, its \emph{elgeib} is to be found, and it will be called the fourth \emph{elgeib}. When these are had, the third \emph{elgeib} is to be multiplied by the second \emph{elgeib}, and the product divided by the first \emph{elgeib}; and what falls to it is to be multiplied by sixty. What is produced from this is to be divided by the fourth \emph{elgeib}. What falls to it should be brought back to its arc in the way described above. This arc shows by its amount the rising of the sign itself, for example of Aries, by the equinoctial circle. The others are to be inquired into in the same way. But this caution is to be observed: if the question falls on Taurus, then, when the precepts above have been carried out, what belongs to Aries is taken from the last arc, and the rest is made equal to the rising of Taurus. Likewise, when the rising of Gemini is treated, the precepts of the rule having been carried out and what falls to Aries and Taurus subtracted from the last arc, the rest will show the rising of Gemini. When these three signs have been determined, the risings of the others appear too. For with Aries go Pisces, and Libra with Virgo; with Taurus Leo, and Scorpio with Aquarius; with Gemini Cancer, and Capricorn with Sagittarius. All these, so that they can be found more easily, have been written down in the following tables by the \emph{elfelek elmustakim}. The entry into it is as follows. Beginning from Capricorn, enter the table with the rising of any degree of any sign by the equinoctial circle, that is, \emph{elmustakim}, as it is written there; what is joined to it will show the ascendant of the zodiac without delay.\par
\ShHead{c26}{\Pg{20}Chapter 26. With how many degrees each sign rises in any region.}{Chapter 26. With how many degrees each sign rises in any region.}{Chapter 26}
These things having been treated so far, let us pass by means of them to others, and set out how great the rising of the signs is in any region and how it can be found; for example, first for Aries.\par
When the sun, then, is in the first degree of Aries, weigh how many digits the noon shadow of any body has, the body being divided equally into 12 digits; multiply the number of these digits by 114, and divide the product by 115. One part of this division will be the argument of Aries. This argument is to be taken from the number of the rising of Aries by the equinoctial circle, and then again added to it; what was left will be the rising of Aries and Pisces, while the sum shows the rising of Virgo and Libra. Likewise for Taurus. With the sun again in \emph{race elhamel},\Note{In the beginning of the Ram.} let its noon shadow be multiplied by 113, and the product divided by 116.\Note{This makes the argument too great; 103 and 126 would be better (Suter, p. 75).} What falls to the single ones will be the argument of Taurus. This argument is first to be subtracted from the rising of Taurus \emph{bilmustakim},\Note{In the right sphere.} then added to it; what remains will mark the rising of Taurus and Aquarius, the sum that of Leo and Scorpio. Likewise for Gemini. Let the noon shadow of Aries named above be divided by three, and its third part will be the argument of Gemini. This argument is first to be taken from the plain rising of Gemini, then added to it; what remains will show the rising of Gemini and Capricorn, the sum that of Cancer and Sagittarius.\par
\ShHead{c27}{Chapter 27. How great the hour of any day is in any region.}{Chapter 27. How great the hour of any day is in any region.}{Chapter 27}
Now it must be taught in what way one should find how great the hour of any day is in any region. When the arc of any day has been divided by 12, its \Pg{21}twelfth will be the token of what is sought. For the night as follows: the arc of the day is likewise subtracted from 360 degrees and the rest divided by 12; its twelfth will measure the length of a night hour.\par
\ShHead{c26a}{Chapter 26a.\Note{This passage stands in the Oxford manuscript only. The table that it speaks of is missing in all the manuscripts (Suter, p. 76).} [On the rising of the signs in any region by the equinoctial circle.}{Chapter 26a. [On the rising of the signs in any region by the equinoctial circle.}{Chapter 26a}
In order that you may know, in any region that does not lack latitude, by how much the rising of the signs differs from the equinoctial circle, a table that determines just this has been placed below. Its use is as follows. First the shadow of Aries in the present region is to be noted; then one must enter the page of the differences with each degree, multiply what is joined to it by the shadow named, and find the arc of the product. That arc will mean the lessening of Aries against the equinoctial circle, for the degree with which you entered, and in the same way of Pisces; but of Libra and Virgo the increase. Aries with Pisces is followed in a decrease, though an unequal one, by Taurus and Aquarius, Libra with Virgo in an increase, but an unequal one, by Scorpio and Leo. Again, Taurus with Aquarius is followed in a decrease, but an unequal one, by Gemini and Capricorn, Scorpio with Leo in an increase, but an unequal one, by Cancer and Sagittarius. For as Aries gives its times to Libra, so the other five give up to their opposites what they cannot keep.]\par
\ShHead{c28}{Chapter 28. How the shadow \emph{elmustewia} of any body\Note{The straight or level shadow, the cotangent; \emph{elmankuz}, below, is the reversed shadow, the tangent; both for a body of 12 digits (Suter, p. 77).} is weighed by the \emph{artifa} of the sun.}{Chapter 28. How the shadow elmustewia of any body is weighed by the artifa of the sun.}{Chapter 28}
With the \emph{artifa}, then, that is, the altitude of the sun by day, one must enter the \emph{elgeib}; then the \emph{artifa} itself is to be taken from 90, and with what remains one enters the \emph{elgeib} a second time. This second \emph{elgeib} is multiplied by twelve, and the whole sum divided by the first \emph{elgeib}. If there are minutes among it, they are multiplied by sixty, and this sum is divided like the one above; and the number that comes from this division will be said to be equal to the number of digits of the body that are contained in the shadow, any body being divided into 12 digits.\par
\ShHead{c28a}{Chapter 28a. How the \emph{artifa} of the sun is weighed by the shadow.}{Chapter 28a. How the artifa of the sun is weighed by the shadow.}{Chapter 28a}
When you look for the \emph{artifa} by the shadow, the shadow will have to be multiplied by itself, and 144 are to be added to the product, and of the whole sum \Pg{22}the \emph{elgidher}, that is, the side of the square, is noted; this \emph{elgidher} will be the diameter of the shadow itself. Then the shadow itself will have to be multiplied by 60, and the product divided by the diameter named; the arc of what comes from the division is to be found, and the arc found is to be subtracted from 90; the rest will show the \emph{artifa} that you seek.\par
\ShHead{c28b}{Chapter 28b. How the shadow \emph{elmankuz} is weighed by the \emph{artifa} of the sun.}{Chapter 28b. How the shadow elmankuz is weighed by the artifa of the sun.}{Chapter 28b}
With the \emph{artifa} itself you will enter the path of the \emph{elgeib}. Likewise the same \emph{artifa} is subtracted from 90, and with the rest you enter the path of the \emph{elgeib} again. Then the first \emph{elgeib} is multiplied by twelve, and the product is divided by the second \emph{elgeib}. If there are minutes among it, they are multiplied by sixty, and their sum is divided like the one above; and so in what comes from the division we shall have both the digits and the minutes that mean the shadow \emph{elmankuz}.\par
The entry into the table of shadows written below is this: to those who enter the table with any \emph{artifa} of the sun, what is joined to it will show its shadow.\par
\ShHead{c29}{Chapter 29. On the \emph{elbuht} and how to find it.}{Chapter 29. On the elbuht and how to find it.}{Chapter 29}
Next we must speak of the \emph{elbuht}, which by the meaning of the name can be called amazement (\emph{stupor}).\Note{\emph{Buht}, the true motion of a planet in a day, comes from the Indian \emph{bhukti} (Suter, p. 78). Suter (p. 80) understands \emph{stupor} as a halting in the motion; the Arabic root \emph{b-h-t} means “to be amazed”.} \emph{Elbuht} is the name of the stretch of the circle that any planet passes through in any time. It is found in this way. When the place of any planet has been computed for the present day and again for the following day, and the difference of those places considered, it will appear how much \emph{elbuht} belongs to that planet for the time of one day. In the same way the hourly or momentary \emph{stupor} of any planet can be found.\par
\ShHead{c30}{Chapter 30. On the size of the circle of the sun.}{Chapter 30. On the size of the circle of the sun.}{Chapter 30}
Now the size of the circle of the sun is to be considered. For the space of a day the \emph{stupor} of the sun will have to be multiplied by 33 minutes; what \Pg{23}is produced from this is what you seek. If the question falls on an hour, the hourly \emph{stupor} of the sun is to be multiplied by 13 and a fifth. So you have what you want.\par
\ShHead{c30a}{Chapter 30a. On the size of the circle of the moon.}{Chapter 30a. On the size of the circle of the moon.}{Chapter 30a}
The size of the circle of the moon is as follows. When its daily \emph{stupor} has been multiplied by two minutes and 16 seconds,\Note{Rather 2 minutes and 25 seconds (Suter, p. 79).} you have what was sought; when its hourly \emph{stupor} has been multiplied by 58 minutes and 10 seconds, you hold what was desired. — The entry into the table written below is this. To know how much of the zodiac the sun or the moon passes through in a determined time, you enter the path of numbers with the argument of the one or the other; what is joined to it shows the hourly motion. In the same way one comes to half of the circle of the sun or of the moon, and also of the Dragon.\par
\ShHead{c31}{Chapter 31. On the \emph{elistima} and the \emph{elistikbel}, that is, the conjunction and the opposition.}{Chapter 31. On the elistima and the elistikbel, that is, the conjunction and the opposition.}{Chapter 31}
Whoever seeks the conjunction or the opposition of the sun and the moon will have to find it by the table of conjunction and opposition written below, in this way.\par
One must enter the table named with the past collected years of the Arabs that are nearest to the present year, and note carefully what is joined to them of days and hours and parts. In the same way the mean of the sun and of the moon and the argument of the moon, and also the argument of the latitude, are to be noted apart. Secondly one must enter here with the single years, thirdly with the month for which you are working. Then, when the smaller have been reduced to the larger, we shall subtract from the whole sum as many days as have fallen among those to be subtracted. The hours are then to be counted from the noon of the following day. By these hours the conjunction or opposition of the sun and the moon is to be judged for their mean. But whoever seeks the determination of the matter must go further. With the \emph{elwacat} of the sun and \Pg{24}of the moon and the argument of the moon, set down in the table named, their places will have to be found, namely by subtracting the \emph{elaug} from the mean and by adding or subtracting the equation as the argument requires, as was shown at the beginning. In this place it is to be inserted that, if the argument of the moon requires that the \emph{tadil}, that is, its equation, be added to the \emph{elwacat}, that is, to the mean, the same is added to the argument of the latitude too; if it is to be subtracted, it is subtracted. Then one must return to the places of the sun and of the moon. If their place is altogether one, you have what you seek; if not, let the interval be found by subtracting the smaller from the greater, and then the sum of this interval and of half its sixth is to be kept carefully; then it must be found which of the two has gone ahead, for the interval is said to belong to the one that is ahead, whether sun or moon. If it is the sun's, the sum named will have to be added to the place of the moon, and the half of the sixth to the place of the sun; but if the moon's, the same are to be subtracted from the same. In the same way this sum will have to be added to the argument of the latitude or taken from it. When this has been carried out, there will come out, for the conjunction, one and the same place of the sun and of the moon, or, if you are treating an opposition, the place of the sun will come out for you, and the place opposite to it (that is, with 6 signs added) will be that of the moon; and the determined argument of the latitude will be found, which will not be useless for the work on the eclipses. When the place has been found, one must then enter the table of the \emph{elbuht} with the place of the sun, and take there what the moon requires in an hour. By comparing the sum named above with the hourly \emph{stupor} of the moon, it is to be computed carefully how many hours fall to it; and this, if the interval was the sun's, will have to be added to the former heap of hours; but if the moon's, it is to be subtracted from it. So you will have the certain hour of the conjunction and of the opposition, on the footing that night and day taken together make the hours equal. If you intend to set right the argument of the moon by the addition of the hours, the added hours and their parts are multiplied by 32 minutes and 40 seconds, \Pg{25}and the product is to be added to the first argument or taken from it, just as was done with the hours. So the argument of the moon at the conjunction or opposition will be settled. All this has been said for the situation of Cordoba.\par
Therefore, if you note the stars elsewhere, the difference of the longitudes of your place and of Cordoba will have to be noted, and every fifteen degrees of it matched with an hour. If your place is to the east, the hours named are subtracted from the hours of Cordoba; if to the west, they are added.\Note{East and west must change places here (Suter, p. 84).} And in order that we may be able to bring back any equal hours to unequal ones, and conversely, we have put here beforehand this table of the equation of the days, whose law is this. One enters with any degree of any sign of the sun, and what is joined to it is taken from the unequal days, however many they are; so they become days of equal hours. And by adding the same, on the contrary, to equal ones, they become unequal.\par
\ShHead{c32}{Chapter 32.\Note{In the manuscripts of Chartres and Madrid only; the chapter belongs before chapter 36 (Suter, pp. 86 and 96).} [The knowledge of the degree of the middle of the sky and of the arrangement of the 12 houses.}{Chapter 32. [The knowledge of the degree of the middle of the sky and of the arrangement of the 12 houses.}{Chapter 32}
\LCen{They call this arrangement \emph{tezwiet elbuiut}.}
Weigh, then, the degree of the ascendant, and enter with it the path of the equal degrees in the ascensions of the \emph{felek elmustakim}, and take what is joined to it of the ascensions, and add to it the times of two night hours out of the times of the degree of the ascendant in your region. What is gathered from this seek in the ascensions of the \emph{felek elmustakim}; and when it has been found, go back from it to the equal degrees. The number of those degrees will be the beginning of the second house. Then add to the degrees of the ascendant with which you made the second house the times of two night hours, and you have found in the way described the beginning of the third house. Then add as much to that with which you found the third house, and by the sum find, as above, the beginning of the fourth house. The beginnings of the fifth and of the others you will find in a like way, with this one difference kept in memory, that, after you have dealt with two night hours in the first four, you carry out the rest by adding two day hours of the time of your region. Note that, if the seventh house is like the ascendant, you have worked rightly. When you want to know the times of two hours of your ascendant, enter with the degree of the ascendant the path of the number in the ascensions of your region, from the sign of the sun itself, and take what is joined to it of the times of the hours, and double it, and you will have the times of two day hours; and take this same double from 60, and there will remain the times of two night hours; and do with it as we said above.]\par
\ShHead{c33}{\Pg{26}Chapter 33. How an eclipse of the sun and of the moon should be noted.}{Chapter 33. How an eclipse of the sun and of the moon should be noted.}{Chapter 33}
Since from what was treated above it is easy to find when and where a conjunction or opposition of the sun and the moon happens, the matter now calls for teaching how to note their eclipses. First, then, I think that the moon should be dealt with, as being nearer. When the conjunction and the opposition of the luminaries have been noted for the same time, and also the argument of the latitude, as was said, each marked by itself in its order, it will be inferred from this same argument whether there will be an eclipse or not. For if it is fit to lead us into the paths of the eclipse, let it lead us in; and to those led in it will show the eclipse and its quality, and its duration too; but if not, neither the one nor the other nor an eclipse will be. With a fit argument, then, one enters the table of the eclipse, and what is joined to it will give first the eclipse itself and the size of the eclipse; for the diameter of the shadow is divided into 20 digits, and the digit into 60 minutes, while the diameter of the moon is divided into 12 digits; secondly it determines the quality and the stay. For every eclipse is either partial or total. The partial, while it goes in, is called by the Arabs \emph{elzukut}, but by us the fall (\emph{casus}); when it goes out of the shadow, \emph{elingile}, which can be called by us the breathing again (\emph{respiratio}). The total is called by them \emph{elmukdh}, that is, the stay (\emph{mora}), I mean while it is wholly darkened. For the rest must be called either fall or breathing again. In the table placed below the times both of the fall and of the stay are determined by minutes and seconds of hours.\Note{“Of hours” stands in the Oxford manuscript only. The tables give minutes and seconds of arc, which are divided by the hourly motion of the moon, as the next paragraph says (Suter, p. 89).} But know that, if the moon is at the far distance, you should use the table of the far distance, and if it is at the near distance, you should look in the table of the near distance. For this makes a difference: while the diameter of the shadow at the long distance is divided into 20 digits, the diameter of the shadow at the near distance, being greater, is divided into 21; and this comes about because the circle of every planet is found eccentric with regard to the earth. If the moon is in neither of the places named, one must still enter both these tables with the argument of the latitude and note what is joined to it. Then the smaller sum is to be subtracted from the greater, and what is over put aside. After that one will have to enter the table of the proportion with the argument (anomaly) of the moon, \Pg{27}and mark what is joined to it. The sum of this will have to be multiplied by the excess named, and the product is to be added to what was found at the long distance by the argument of the latitude. So the determined size of any eclipse of the moon in digits will be had.\par
[The knowledge of the equation of the eclipses of the moon.\Note{This passage is in the manuscripts of Chartres and Madrid only (Suter, p. 89).} When you want to know the eclipses of the moon, work out that opposition in which the moon holds the head or the tail of the Dragon; compute carefully also the argument of the latitude that belongs to the certain hour of that opposition. Then examine whether the moon is at the long distance. If it is there, you will enter with the argument of the latitude the table of the lunar eclipse of the long distance, and take what you find there of digits and the minutes of the fall and of the \emph{elmuht}, that is, the stay, if it has an \emph{elmuth} (sic). But if the moon is at the near distance, enter with the argument of the latitude the table of the eclipse at the near distance, and take as many as you find over against it of digits and of minutes of the \emph{elciicuth} and of the \emph{elmuht}, if it has an \emph{elmuht}. If the moon stands in neither, enter both tables with the argument of the latitude. Then subtract the first from the second, each from each of its own kind, and keep in memory how great the difference between them is. Last, with the argument computed from there you will enter the lines of number of the table of the proportion, and take what is joined to it of the minutes of the rest; and by these minutes multiply the rest committed to memory, namely that of the digits and of the minutes of the \emph{elszukut} and of the \emph{elmuht}. What comes from this you will add to what came out for you from the long distance, each to each of its own kind; and these will be the computed digits of the eclipse, of the diameter of the moon, and the computed (sic) minutes of the fall and of the stay, \emph{liwacat elcuzuf}.\Note{“For the middle of the eclipse.”} Then add to the minutes of the fall half of its sixth, and divide this by the hourly motion of the moon; the hours that come out are those from the beginning of the eclipse to the beginning of the stay itself, if it has a stay. Then add to the minutes of the stay half of its sixth, and divide this by the hourly motion of the moon, and there will come out half of the stay of the moon; double it, double also the hours of the fall, and add them to it; and this will be the time from the beginning of the eclipse to the end \Pg{28}of the breathing again. — Here it must be said that the sun or the moon is at the long distance whenever it stands in the last degree of Gemini or the first degree of Cancer, but at the near distance when it holds the last degree of Sagittarius or the first of Capricorn.]\par
\ShHead{c34}{Chapter 34. On the differences of the sight of the moon by the hours of longitude and latitude.}{Chapter 34. On the differences of the sight of the moon by the hours of longitude and latitude.}{Chapter 34}
Before we gird ourselves for the eclipse of the sun, the difference of the sights (\emph{diversitas aspectuum}) of the moon must be treated.\Note{The parallax.} When you seek the difference of its sights in longitude, and the hours of the distance, the ascendant at the hour of the conjunction is to be noted firmly and carefully. By subtracting three signs from it the middle of the sky will be found. When these have been looked at, one will have to enter the table of the equinoctial circle with the middle of the sky of that ascendant, and then again with the degree of the moon in the equinoctial circle, and take what is joined to them. Then, if the moon is between the ascendant and the middle of the sky, the middle of the sky will have to be subtracted from the place of the moon; if the moon is between the setting and the middle of the sky, the place of the moon is to be subtracted from the middle of the sky. What is left shows the interval between the moon and the middle of the sky of that ascendant. With this one will have to enter the table of the difference of the sights placed below, and note what is joined to it in hours and their parts. This same amount will have to be multiplied by the unequal hourly motion of the moon, and the product will show the difference of the sight of the moon in longitude. If the moon is between the ascendant and the middle of the sky, this product will have to be added to the hours of the conjunction;\Note{Rather: to the place of the moon (Suter, p. 96).} if it is between the setting and the middle of the sky, it is to be taken from the same. What arises from this gives the hour of the eclipse over the place for which you inquire,\Note{Rather: gives the apparent place of the moon in the ecliptic (Suter, p. 96).} changed by the difference of the sight.\par
To know the difference of the sights in latitude. If you want to know the difference of the sights in latitude, the ascendant is again to be noted firmly at that hour. By it the middle of the sky is to be taken as above. Then it is to be observed carefully how great the declination of the middle of the sky is. If it is northern and smaller, it will have to be taken from the latitude of the present region; if it is greater, the latitude of the region will have to be taken from it. But if it is southern, \Pg{29}the one is to be added to the other. What comes from this will be the interval between the middle of the sky of this ascendant and the point above our heads. Then the latitude of the moon will have to be known; if it is northern, this latitude is to be subtracted from the interval named; if it is southern, it is to be added to it. What comes from this will show the interval between the moon and the point above our heads. With it one must enter the table of the differences of the sight and take what is joined to it in latitude. This means the difference of the sight for the latitude. It is clear, then, that if the middle of the sky is northern with regard to the point above us, the difference of the sight will be northern too, but if southern, it too will be southern.\par
\ShHead{c35}{Chapter 35. On the differences of the eclipses of the sun.}{Chapter 35. On the differences of the eclipses of the sun.}{Chapter 35}
In seeking the variety of the eclipses of the sun, so as not to fail in the question, hold to the following. First the conjunction by day is to be made firm, with the sun standing near the head or the tail of the Dragon. For an argument that stands so will be fit to lead into the eclipse, otherwise the contrary. Here the fit one is treated. The argument of the latitude, then, and the middle of the sky at the hour of the conjunction, and also the hours of the difference of the sight, and the difference of the sight in longitude, are to be noted carefully. If the place of the conjunction is between the ascendant and the middle of the sky, the difference of the sight in longitude is subtracted from the place of the conjunction, and in the same way the hours of the differences of the sight are to be subtracted from the hours of the conjunction. If the place of the conjunction is between the setting and the middle of the sky, the difference of the sight is to be added to the place of the conjunction, and in the same way the hours of the difference of the sight to the hours of the conjunction. What comes from this after the adding or taking away will show the place of the moon in the zodiac for the eclipse that you seek. What comes out of the hours of the conjunction after the adding or taking away will give the hours of the conjunction sought.\par
\ShHead{c36}{Chapter 36. On the equation of the 12 houses.\Note{\emph{Aequatio} renders here the Arabic \emph{taswiya}, “distribution” (Suter, p. 96).}}{Chapter 36. On the equation of the 12 houses.}{Chapter 36}
Now that this has been treated, since in all astronomical foresight the ascendant holds the greatest force and imparts it to the others that follow it, to each by its order, a table of the equation of the twelve houses has been placed below, which shows their beginnings. The entry \Pg{30}into it is this. Beginning from Aries, with any degree of it being the ascendant, one will have to enter the table with the same degree, and what is joined to it shows the beginnings of the second, the third, the fourth, the fifth and the sixth house. It is to be noted that the seventh answers to the first, the eighth to the second, and the others to the others in this order. Therefore we have not troubled to put the other six.\par
\ShHead{c37}{Chapter 37. How the radiation of the stars,\Note{The points of the zodiac on which a planet casts its rays, 60, 90 or 120 degrees from it (Suter, p. 98).} whether sextile, quartile or trine, is found.}{Chapter 37. How the radiation of the stars, whether sextile, quartile or trine, is found.}{Chapter 37}
The radiation of the stars is to be found in this way. Whatever radiation is sought, sextile, quartile or trine, one must first consider which degree of its sign the ascendant is, namely whether it is the fifth or tenth or fifteenth or twentieth or twenty-fifth or thirtieth. Then the degree of the planet whose radiation you seek is to be noted. With the degree of the planet, or the next one greater than it, one must enter the number of the equal degrees; the first area serves five, the second ten, the third fifteen, the fourth twenty, the fifth twenty-five, the sixth thirty. From it one must go on into the page of the ascensions as far as under the sign of the planet itself, and keep what is joined to it. Then the number of the radiation sought, written at the head of the page, is to be added, and the sum is to be sought in the same page, or at least the one nearest to it; for one of the two signs that preside over them shows, by the equal degrees written for it, the radiation sought. If the table offers neither this number nor one nearest to it, subtract the one that you find nearer to it and smaller, and seek the rest in the page. It will show you both the sign and the degree of the radiation in the way said above, with this exception, that a whole finding, or one soundly nearest, often chooses the upper sign, but a diminished one the lower. If the ascendant is within the tenth, or within 15 or 20 or 25 or 30, two radiations will have to be brought out, namely in the two areas that serve the numbers between which the ascendant is contained. For example, if it is within 10, the first radiation is to be made in the area of five, that is, the first, and the second in the area of ten, that is, the second; and in the same way for the others. When this has been done, the difference of these radiations is to be noted and divided by five; and what belongs to this is to be multiplied by the excess of the ascendant. \Pg{31}The product, if the first radiation was the greater, is to be subtracted from it, but if the smaller, on the contrary added. So the radiation proper to the present inquiry will be had. All this has been said for the left radiation; there are others too, which they call right. For the opposite of the left sextile holds out the right trine, the opposite of the left quartile shows the right quartile, and the opposite of the left trine the right sextile.\par
[When you want to know the casting of the light of the stars from the sextile and the quartile and the trine, know the ascendant and how much of it has risen. If there are five degrees, or 10 or 15 or 20 or 25 or 30, know also the degree of the star whose radiation you seek and the sign in which it is. Then enter with the degree of the star itself the path of the equal degrees of the table of the degree of the ascendant, and take what stands over against it from the ascension of the sign in which the star is, and keep it in memory. If you seek the sextile, add to it what is above the head of the table for the sextile; and if you seek the quartile, add what is above the head for the quartile;\Note{The print has \emph{trigoni}, “for the trine”, which Suter's list of misprints corrects.} and if you seek the trine, add to it what is above the head for the trine. Seek the like of the sum in the same table, or what is nearer to it and smaller than it, and where you find this smaller one, go back to the equal degrees, as one goes back from the degree of the ascension to the equal degree. Know then at which degree of the equal degrees you have come out: this is the one into which the left radiation from the star falls, of the sign that is at the top of the table by the order of the signs. Know also that, when the star happens to be at the end of the signs, which is in the first path, the sum from the ascension, from which you seek to go back upwards, will be greater than what is at the end of the area; so take from it the number that is at the end of the area, and seek the rest in the same area, and take the sign that is at the head of the table of the number in the second path.\par
If the ascendant is between 5 and 10, or between 10 and 15, or between 15 and 20, etc., make the radiation by the five that are before it, that is, the smaller, then by the five that are after it, that is, the greater; and know the difference itself. Then find how much the degree of the ascendant adds over the five that are before, and know what the proportion of this difference is to five, and take this same proportion of the difference that is between the two numbers, and keep it in memory. Then look at the first radiation: if it exceeds the second, take from it what I have told you to keep in memory; but if it is smaller, add it to it. What there is after the increase or decrease will be the radiation of the star itself.\par
For rumours the ascendant and its lord, the sign of the moon and its lord are to be considered. For according as they are in firm signs or in signs not firm, they confirm the rumours or weaken them.]\par
\renewcommand{\Other}{de}
\ChHead{K01-0}{\Pg{32}Commentary}{Commentary}{Commentary}
\ChHead{K01-1}{Introduction of the text}{Introduction of the text}{Introduction of the text}
\LCen{(Text pp. 1–2.)}
\Pg{33}The Arabic word \emph{ezich} = \emph{elzīj} (pronounced \emph{ez-zīj}) is, like several other Arabic technical terms, not translated. It is originally a Persian word (\emph{zīg}) and means the warp threads of a cloth, into which the weaver or the embroiderer works the weft or the embroidery, and then, correspondingly, “astronomical tables”. Of these there was a great number in the Arabic astronomical literature: the oldest were the tables composed after the Indian \emph{Siddhāntas} (see the introduction) by Ibrāhīm al-Fazārī and Yaʿqūb b. Ṭāriq; then come the two editions of the \emph{Sindhind} (the Arabic spelling of the Indian \emph{Siddhānta}) by Muḥ. b. Mūsā al-Khwārizmī, which were probably composed in the years 800–830 AD; after them the “tested tables” of the astronomers of al-Maʾmūn (Yaḥyā b. Abī Manṣūr, Sanad b. ʿAlī, ʿAbbās b. Saʿīd al-Jawharī and others)\PrNote{1}{32}{For these astronomers see H. Suter, \emph{Die Mathematiker und Astronomen der Araber}, etc., pp. 3–14, and our introduction to this edition.}. — It is possible that Kh.'s later edition of the \emph{Sindhind} was already somewhat influenced by the observations of al-Maʾmūn's astronomers and so departed somewhat further from the Indian models than the first edition, and that, as we should like to conclude from the content of the present work, it was probably this second edition that Maslama al-Majrīṭī (see the introduction) subjected to a reworking. But of course nothing certain can be said about this; we are only putting forward conjectures that seem to us justified. — Which of the various Indian \emph{Siddhāntas} Kh. took as the basis of his tables likewise cannot be decided with certainty. Until now it has been regarded as fairly probable that it was the \emph{Brahma-Siddhānta} (composed by Brahmagupta in the first half of the seventh century AD); but we shall see further on that other \emph{Siddhāntas} may also come into question, especially the \emph{Sūrya-Siddhānta}. This would then indicate that Kh. perhaps also consulted the Persian “Tables of the Shāh” (\emph{zīj al-shāh}, or \emph{zīj al-shahriyār})\PrNote{2}{32}{See Batt., ed. Nallino, I, 218.}, which were translated into Arabic in the second century of the \emph{Hijra} and were probably based on the \emph{Sūrya-Siddhānta}. In particular the value of the apogee of the sun and the manner of computing the equations of the planets might have been taken from these Persian tables; for Ibn al-Qifṭī\PrNote{1}{33}{See the edition by Lippert, Leipzig, 1903, pp. 270–271.}, in his biography of al-Fazārī, says the following after Ibn al-Ādamī\PrNote{2}{33}{See H. Suter, \emph{Die Mathematiker und Astronomen der Araber}, etc., p. 44.}: “He (Kh.) relied in his tables on the mean places of the \emph{Sindhind}, but departed from it in the equations (of the planets) and in the obliquity (of the ecliptic); he fixed his equations by the method of the Persians, and the declination of the sun by the method of Ptolemy.” Since the latter assertion is correct, as we shall see below, the former may well be true too; we cannot prove it, since these Persian tables no longer exist.\par
According to the introduction of the text, the data of the tables for the mean and the true places of the sun, the moon and the planets (or, as the Arabs say, of the seven planets) refer to the meridian of \emph{Arin} (a wrong spelling for \emph{Azīn} or \emph{Uzain}, and this in turn the Arabic form of the Indian \emph{Ujjain}, in Sanskrit \emph{Ujjayini}), which lies in northern India (geogr. lat. 23° 11′, geogr. long. 75° 52′ from Greenwich). As for the time to which the \emph{radix} of the various tables refers in each case, the starting point given is noon of 1 \emph{Muḥarram} of the year 1 of the Hijra (that is, 15 July 622 AD); in Table 4, for example, the radix for the sun is given as 3$^{s}$ 23° 25′ 48″ (= 113° 25′ 48″), that is, this was the mean longitude of the sun at noon (the astronomical beginning of the day with most Arab astronomers) of 1 \emph{Muḥarram} of the year 1 of the \emph{Hijra} for the meridian of \emph{Arin}. Maslama al-Majrīṭī, then, as we already remarked in the introduction, replaced the \emph{era} of Yazdegerd (beginning on 16 June 632 AD), on which Kh. had based himself, by the Muslim era, but he kept the meridian of \emph{Arin}. This holds, however, only for the tables of the mean and the true motion of the sun, the moon and the five planets; we shall see later that Maslama referred a series of tables (especially those of the conjunctions, the oppositions and the eclipses) to the meridian of \emph{Córdoba}. The possibility is therefore not excluded that these tables were not originally contained in Kh.'s work; statements pointing to this were indeed made, as we saw in the introduction, by the Spanish scholar Ibn Ṣāʿid, and Ibn al-Qifṭī\PrNote{3}{33}{Ed. Lippert, p. 326.} repeated them; but in that case Kh.'s work would have been all too insignificant, for precisely these tables are among the most important of an astronomical work.\par
In this introduction there also occurs the only proper name that these tables contain besides those of the author and the translator, the name “Ptolomaeus”. One sees, then — and this also follows from the study of the tables — that Kh., like the later astronomers after him, especially Batt., already relied on Ptolemy's \emph{Almagest} and was therefore also substantially influenced by it, as will appear in several places in the course of our discussion.\par
\ShHead{k1}{\Pg{34}Chapter 1. Description of the Arab year}{Chapter 1. Description of the Arab year}{Chapter 1}
\LCen{(Text p. 2.)}
The Arab lunar year has about 354$\tfrac{11}{30}$ days; it is divided into 12 months of alternately 30 and 29 days; to make up for the fraction of a day, the last month, which otherwise counts 29 days, is sometimes given 30 days. In which years this happens Kh. does not say: they are the 2nd, 5th, 7th, 10th, 13th, 16th, 18th, 21st, 24th, 26th and 29th of a cycle of 30 years. Such a year of 355 days is called \emph{sana kabīsa} = leap year. The Arab months are called (in the text Kh. names only the first two and the last):\par
\TTab{}{llll}{1) \emph{Muḥarram} & = 30 days & 7) \emph{Rajab} & = 30 days\\
2) \emph{Ṣafar} & = 29 days & 8) \emph{Shaʿbān} & = 29 days\\
3) \emph{Rabīʿ I} & = 30 days & 9) \emph{Ramaḍān} & = 30 days\\
4) \emph{Rabīʿ II} & = 29 days & 10) \emph{Shawwāl} & = 29 days\\
5) \emph{Jumādā I} & = 30 days & 11) \emph{Dhū l-Qaʿda} & = 30 days\\
6) \emph{Jumādā II} & = 29 days & 12) \emph{Dhū l-Ḥijja} & = 29 days (in leap years 30)\\}
These names are often badly disfigured in the text and in the tables; it should be noted in particular that \emph{j} is mostly rendered by \emph{i}, so that the last month is almost throughout written \emph{Dulheia}; \emph{sh} is often expressed by \emph{sc}, especially in Ms. O (see also the introduction).\par
At the end of the chapter Kh. remarks that the length of the Arab lunar year in relation to the solar year has the consequence that the beginning of the Arab year falls in different seasons, now in winter, now in summer.\par
\ShHead{k2}{Chapter 2. Description of the Roman year}{Chapter 2. Description of the Roman year}{Chapter 2}
\LCen{(Text pp. 2–4, Table 1.)}
By this name the Arab astronomers usually designate the years of the era of \emph{Dhū l-Qarnayn} (that is, of Alexander the Great), the so-called \emph{Seleucid} era, which began on 1 October 312 BC and whose years were taken as 365$\tfrac{1}{4}$ days, as in the \emph{Julian} reckoning. Interesting is the remark of our text that the leap day was added each time (thus every 4 years) at the end of December. Nallino\PrNote{1}{34}{Batt., ed. Nallino, II, 314–316.} calls this an erroneous view; but he did not yet know this passage of our tables, and according to it it seems fairly certain that at least among the Christian Spaniards of the tenth century (in Maslama's time) this \emph{intercalation} of the leap day really took place in December instead of February. This also follows from the \emph{Notulae} or \emph{Signa} of our Table 3$^{a}$, which increase by 4 from December to January in the leap years, but by 3 in the other years. The Spaniards had, moreover, a special chronology of their own (see below), which began 38 years before ours, so they could well also have had an intercalation of their own, valid only among them \Pg{35}and was unknown in the East; for the authors of the \emph{Alfonsine} tables too say (according to Nallino): \emph{Dissentiunt de mense cui dies bissextus addere debeant; alii enim mensi Decembri eum addunt, alii Februario} (they disagree about the month to which they should add the bissextile day; for some add it to the month of December, others to February). Later western Arab authors say the same.\par
In the last paragraph of this chapter reference is made to a table that gives the times elapsed from important events, such as the Flood, or the accession (or the death) of eminent rulers, up to a certain point in time. In the manuscripts this table does not stand in the first place, but because it is the first to be mentioned in the text, we have put it as Table 1. This table is also mentioned in the addition enclosed in square brackets (pp. 3–4), which occurs only in Mss. CMN. That this addition did not stand in Kh.'s Arabic manuscript, and cannot have been added by Maslama either, is proved by certain sentences of it, such as: \emph{nos vero latinorum studemus utilitati, ideo et in primis tabulam suppositam praenotavimus, per quam ab eo quidem anno quo hic liber in nostrum sermonem translatus est} . . . . (but we study the advantage of the Latins, and therefore we have first of all set down the table below, by which, from the year in which this book was translated into our language ...). This addition is therefore to be regarded as a commentary or scholium of the translator or of a copyist, and it perhaps also shows that Mss. CMN may derive from a different translation from O (see my introduction).\par
In this addition the time elapsed from the Flood to \emph{Dhū l-Qarnayn}, that is, to the beginning of the \emph{Seleucid era}, is given as IIDCCXCIII years, II months, V days; the II before D should be written $\overline{\text{II}}$, and then means MM; the time therefore amounts to 2793 years 2 months 5 days. — Table 1 is very disordered as regards the various eras; I give the most important of them below in their direct order:\par
\TTab{}{lrrrl}{From Adam to the \emph{Diluvium} & 2280 years &  &  & \\
From the \emph{Diluvium} to Nabukodonossor\PrMark{1} & 2356 years & 7 months & 23 days & \\
From Nabukodonossor to Alexander & 436 years & 6 months & 12$\tfrac{1}{2}$ days & (?)\\
From Alexander to Christ & 311 years & 3 months &  & \\
From Christ to the \emph{Hijra} & 621 years & 6 months & 15 days & \\
From the \emph{Hijra} to Yazdegerd & 9 years & 11 months & 4 days & \\}\PrText{1}{35}{This is the \emph{era of Nabonassar} used by Ptol. (Batt. and others call him \emph{Bukhtanaṣṣar primus}), which begins on 26 February 747 BC; this, to be sure, does not quite agree with the figures above.}
\Pg{36}In this Table 1 an \emph{Aera azofar} is also named twice. This is an era that was in use in Spain among the Christian population before and after the time of \emph{Maslama}, and that began exactly 38 years before our Christian reckoning, as our Table 1 also correctly states in the fifth and the fourth lines from the end; according to the sixth and the seventh lines from the end, however, the difference between the two eras would be 38 years and 2 days, and there is probably an error here. — This Spanish era was called by the Arabs \emph{taʾrīkh al-ṣufr} (pronounced \emph{aṣ-ṣufr}); that this is connected with \emph{ṣifr} (= empty, zero), as Ideler\PrNote{1}{36}{\emph{Handbuch der math. u. techn. Chronologie}, Berlin 1826, II, 423–425.} conjectures, is very improbable.\PrNote{2}{36}{See also Dozy, \emph{Supplément aux dictionnaires arabes}, s. v. \emph{ṣafar} and \emph{aṣfar}.}\par
At the end of this addition a second table is mentioned, with which the years of the Christian reckoning (but in the text \emph{anni romani} stands as well as \emph{anni domini}) can be converted into Arab years; this table is missing in all the manuscripts (see the introduction). There is only Table 3 in CO and N, headed \emph{Pagina reducendi annos Alexandri ad elhigeram} (page for reducing the years of Alexander to the Hijra), which, however, serves in the first place to convert Arab years into years of the Seleucid era; it can, to be sure, also serve for the reverse; we shall come back to it below.\par
\ShHead{k3}{Chapter 3. On the headings of the columns of the tables}{Chapter 3. On the headings of the columns of the tables}{Chapter 3}
\LCen{(Text pp. 4–5.)}
So the title \emph{de numerorum praescriptionibus} must be translated. The author explains here what is to be understood by \emph{anni collecti}, \emph{anni plani}, \emph{gradus}, \emph{dakaicae}, etc., and how one must proceed in using the tables (as an example he takes those for determining the mean places of the planets). I have the following remarks to add to this chapter. In \emph{anni plani}, \emph{planum} is the translation of the Arabic \emph{mabsūṭ} = spread out; instead of \emph{planum} one therefore also finds (in C) \emph{expansum}; we should say \emph{anni singuli}; N has \emph{anni residui}. — The first column of the tables\PrNote{3}{36}{After the column of the years.} for determining the mean places of the planets usually contains the path of the planet from the \emph{radix} in periods of 30 years; then follows the column for the single years from 1 to 30, then the column for the months, and so on. For the word “minute” C and O curiously often use the Arabic \emph{daqīqa}, in its plural form \emph{daqāʾiq}; this is rendered in Latin by \emph{dakaica}, which is then declined like a genuine Latin word (for example \emph{dakaicarum}). On the other hand, especially in Ms. C, the Arabic singular form \emph{thenia} = \emph{thāniya} is put for “second”, and from it the plural \emph{theniae} is formed, instead of the Arabic plural form \emph{thawānī} being used. For the rest, Ms. C mostly has \emph{puncta} instead of \emph{minutae} and \emph{minuta} instead of \emph{secundae}\PrNote{4}{36}{I write \emph{minutae} and \emph{secundae} instead of \emph{minuta} and \emph{secunda}, taking these words as adjectives to \emph{partes}; the correct form would really be (\emph{partes}) \emph{primae}, (\emph{partes}) \emph{secundae}. [\emph{Translator:} The print calls this note after \emph{minutae} and again after \emph{secundae}.]}. — I have already drawn attention in the introduction to the arbitrariness and inconsistency that reign in these headings of the columns.\par
\ShHead{k4}{Chapter 4. On the beginning of the Arab months}{Chapter 4. On the beginning of the Arab months}{Chapter 4}
\LCen{(Text p. 5, Tables 2–2$^{b}$.)}
\Pg{37}This chapter, to which belongs Table 2 (found in all four manuscripts, but in O on the last page, 159$^{r}$), teaches how to determine the weekday (\emph{feria}) on which any Arab month begins in any year. To make clear the rules of the text, which are often somewhat hard to understand, I give the following two examples.\par
1. On what weekday did \emph{Ramaḍān} of the year 529 AH begin?\par
\TTab{}{lr}{for 510 years the nota (that is, the number of the weekday)\PrMark{1} is & = 1\\
for 19 years the nota is & = 6\\
for the month of Ramaḍān the nota is & = 6\\
 & sum = 13\\}\PrText{1}{37}{1 = Sunday, 2 = Monday, and so on . . . 7 = Saturday.}
From this sum 7 is subtracted (or it is divided by 7); the remainder is 6, that is, 1 \emph{Ramaḍān} was a \emph{Friday}.\par
2. At its end this chapter states that 26 January of the year 1126 (in the Julian reckoning) fell on 1 \emph{Muḥarram} of the year 520 AH and was a \emph{Tuesday} (\emph{feria tertia}); let us prove the correctness of this statement too from Table 2:\par
\TTab{}{lr}{for 510 years the nota is & = 1\\
for 10 years the nota is & = 1\\
for the month of Muḥarram the nota is & = 1\\
 & sum = 3\\}
that is, 1 \emph{Muḥarram} of the year 520 was a \emph{Tuesday}. — This statement is found only in Ms. O, and probably means to say that the translation of this work into Latin was either begun or finished on that day; the conclusion would then suggest itself that Ms. O may represent, if not Adelard's autograph, at least a copy of it made soon afterwards.\par
In Table 2 the designation \emph{keb.} (= \emph{kebice} = leap year) stands several times in the wrong place, and a leap year is missing as well, since their number within 30 years is 11.\PrNote{2}{37}{See above, p. 34.}\par
I add here a mention of two tables that are not named in the text at all, and that I have designated 2$^{a}$ and 2$^{b}$. The first table teaches with which weekday the months of the \emph{era} of Yazdegerd begin. One will easily be able to determine the weekday if we note that in the first column of the section headed \emph{Signa vel Notae} this table gives in each case the weekday of the beginning of the months of the first year of the era: thus 1 \emph{Affrordinme} of the year 1 began with a Tuesday (3), 1 \emph{Azdihestme} with a Thursday (5), and so on. For each following year the weekday moves on by one, since the Persian year had 365 days. Since every Persian month had 30 days, except \emph{Abenme}, in which the 5 days beyond 360 were intercalated, so that it came to 35 days, that is, 5 full weeks, the following month, \emph{Adarme}, has the same \emph{notae} as \emph{Abenme}.\PrNote{3}{37}{Al-Bīrūnī gives instructions for determining the weekday of the beginning of each month for any year of this era in his \emph{Chronology} (English translation by Sachau, p. 184; Arabic text p. 203).} — Table 2$^{b}$ contains the \emph{Egyptian} (\emph{Coptic}) \Pg{38}months, which Ptol. too used for his astronomical data, with their \emph{Signa} or \emph{Notae}. — Both the Persian and the Coptic names are rather disfigured in the two Mss. M and N, which alone contain the two Tables 2$^{a}$ and 2$^{b}$; we have entered the correct ones in the glossary, after Nallino\PrNote{1}{38}{Batt., ed. Nallino, I, 67 and 243.} and al-Bīrūnī's \emph{Chronology}\PrNote{2}{38}{English translation by Sachau, pp. 82 and 199–217; Arabic text pp. 215–233.}.\par
\ShHead{k5}{Chapter 5. On finding the Roman year}{Chapter 5. On finding the Roman year}{Chapter 5}
\LCen{(Text pp. 6–7, Tables 3 and 3$^{a}$.)}
The title is really \emph{De anni bissextilis inventione} (on finding the bissextile year). But in fact it is a matter of converting the years of the \emph{Hijra} into years of the \emph{Seleucid era}, or of finding the \emph{Roman} date that corresponds to a given \emph{Arab} date. The years of the Roman era were also called \emph{anni bissextiles} (leap years), which seems somewhat strange, since the Arabs too had leap years; but this \emph{anni bissextiles} stands in contrast to the \emph{anni vagi} of the Egyptians, who knew no \emph{intercalation}. The corresponding Table 3 is headed \emph{Pagina reducendi annos Alexandri ad elhigeram} (page for reducing the years of Alexander to the Hijra), which is really incorrect. The table is arranged somewhat differently from the corresponding tables of Batt.\PrNote{3}{38}{Ed. Nallino, II, 9–18.}, which give, for the beginning of each year of the \emph{Hijra} from 1 to 600, the corresponding date of the \emph{Roman era}; Kh.'s table takes up much less room, but still requires subsidiary computations. We give three examples of this reduction.\par
1. To which day of the \emph{Roman era} does \emph{1 Muḥarram} of the year 520 AH correspond?\par
\TTab{}{lrrrl}{At the end of the 510th year AH there had elapsed & 1427 y. & 7 m. & 5$\tfrac{1}{4}$ d. & of the Roman era\\
9 Muslim years are & = 8 y. & 8 m. & 27 d. & of the Roman era\\
sum: & 1436 y. & 3 m. & 32$\tfrac{1}{4}$ d. & \\}
Since a conversion of 12 months into one year has taken place once, one must subtract 5$\tfrac{1}{4}$ days from this sum (for if one takes a year for 12 months, one has taken 5$\tfrac{1}{4}$ days too many)\PrNote{4}{38}{Since the months are reckoned at only 30 days.}; this gives 1436 y. 3 m. 27 d. Since among the 3 months from October onwards there are two months of 31 days, one must subtract 2 more from the number of days; this gives 25 days. That is, since the beginning of the Roman era (1 Oct. 312 BC) 1436 y. 3 m. 25 d. have elapsed; that is, \emph{1 Muḥarram} 520 AH corresponds to \emph{26 Kānūn II} of the year 1437, that is, to \emph{26 January} 1126 AD.\par
2. To which day of the \emph{Roman era} does \emph{5 Rajab} of the year 413 AH correspond?\par
\TTab{\Pg{39}}{lrrrl}{At the end of the 390th year AH there had elapsed & 1311 y. & 2 m. & $\tfrac{1}{4}$ d. & of the Roman era\\
22 Muslim years are & = 21 y. & 4 m. & 5$\tfrac{3}{4}$ d. & of the Roman era\\
the first 6 Muslim months are & = & 5 m. & 27 d. & of the Roman era\\
and in Rajab a further &  &  & 4 d. & \\
sum: & 1333 y. & 0 m. & 7 d. & \\}
Since again a conversion of 12 months into one year has taken place once, one must take 5$\tfrac{1}{4}$ days from this sum; this gives 1333 y. 0 m. 2 d. That is, from the beginning of the Roman era to 5 Rajab 413 AH, 1333 y. 0 m. 2 d. have elapsed; or 5 Rajab 413 corresponds to 3 \emph{Tishrīn I} of the year 1334, that is, to \emph{3 October} 1022 AD.\PrNote{1}{39}{If the date falls in the months October to December, one must subtract 312 from the Roman year number to obtain the Christian (Julian) year number, otherwise 311; the reader will easily find the explanation.}\par
3. To which day of the \emph{Roman era} does \emph{3 Shawwāl} of the year 399 AH correspond?\par
\TTab{}{lrrrl}{At the end of the 390th year AH there had elapsed & 1311 y. & 2 m. & $\tfrac{1}{4}$ d. & of the Roman era\\
8 Muslim years are & = 7 y. & 9 m. & 8$\tfrac{1}{4}$ d. & of the Roman era\\
the first 9 Muslim months are & = & 8 m. & 26 d. & of the Roman era\\
and in Shawwāl a further &  &  & 2 d. & \\
sum: & 1319 y. & 7 m. & 36$\tfrac{1}{2}$ d. & \\}
Since again a conversion of 12 months into one year has taken place once, one must take 5$\tfrac{1}{4}$ days from this sum; this gives 1319 y. 7 m. 31$\tfrac{1}{4}$ d. Since among the 7 months from October onwards there are four months of 31 days, one must subtract 4 more from the number of days; this gives 1319 y. 7 m. 27$\tfrac{1}{4}$ d. Since, further, February is among these 7 months, one must add 2 to the number of days; this gives 1319 y. 7 m. 29$\tfrac{1}{4}$ d. That is, from the beginning of the Roman era to 3 Shawwāl 399 AH, 1319 y. 7 m. 29 d. have elapsed; or \emph{3 Shawwāl} 399 corresponds to \emph{30 Hiyār} (the correct form is \emph{Ayyār}) 1320, that is, to \emph{30 May} 1009.\par
By the modern comparative tables one obtains 27 January for the first example, 4 October for the second and 31 May for the third; Kh. or Maslama, then, like Batt., put the beginning of the Muslim era on 15 July 622 instead of the 16th.\par
\Pg{40}Table 3$^{a}$ serves to determine whether the Roman year found is a leap year or not, and with which weekday it and its months begin. The columns headed with the names of the months contain the \emph{Signa} (\emph{Notae}). It should be noted that, if one wants the beginning of a month of a given year in the \emph{Julian} reckoning, one has to add 311 (312) to this year number.\PrNote{2}{39}{See the preceding note.} Further, one must take into account that in the Julian calendar the days of a month fall again on the same weekdays as before after 28 years have passed, so that in Table 3$^{a}$, under \emph{Anni romanorum plani}, only the remainders are entered that result from dividing the year number by 28; instead of the remainder 0 the number 28 stands at the end of the column. To spare this division each time, Table 3 has a column (the last) with the multiples of 28; the same multiples, in considerably greater number, are also found in Table 1. I give three examples.\par
1. What weekday was 5 March (Syr. \emph{ādhār}, in our tables written adar) of the year 1363 of the \emph{Roman} era?\par
In Table 1 one finds the nearest number below 1363 that is divisible by 28 to be 1344; this taken from 1363 leaves 19; in Table 3$^{a}$ one finds against 19, in the column headed “\emph{Mart.}”, the \emph{nota} 1, that is, 1 March fell on a Sunday, the 5th, then, on a \emph{Thursday}. This year of the Roman era was a leap year, for in the column headed \emph{Anni bissextiles} there stands \emph{bissext.}; and so it was, for it corresponds to the year 1052 of the Julian reckoning.\par
2. What weekday was 26 January 1126 of the \emph{Julian} reckoning? We add the number 311 to 1126; this gives 1437; in Table 3 one finds the nearest number divisible by 28 to be 1428; this taken from 1437 leaves 9; in Table 3$^{a}$ one finds against 9, in the column headed January, the \emph{nota} 6, that is, 1 January fell on a Friday, and so did the 8th, the 15th and the 22nd; the 26th, then, on a \emph{Tuesday}. This result agrees with the statement on p. 5 of the text (see also above, p. 37).\par
3. What weekday was 10 October of the year 1912 of the \emph{Julian} reckoning?\par
We add the number 312 to 1912 (see p. 39); this gives 2224; the nearest number divisible by 28 is 2212 (this number no longer stands in our tables), remainder 12; to it belongs, in Table 3$^{a}$ under October, the nota 2; so 1 October fell on a Monday, and so did the 8th; the 10th, then, on a \emph{Wednesday}.\par
For the correct readings of the Syrian names of the months, which stand at the top of the headings of the individual columns, I refer to the glossary.\par
These first six tables (1, 2, 2$^{a}$, 2$^{b}$, 3, 3$^{a}$) correspond, some wholly, others only in part, to the spurious tables, that is, those not by Batt., that Nallino added at the end of his edition (II, pp. 300–305), and which certainly come from Maslama al-Majrīṭī, as is stated directly of some of them. This of course formed an essential reason for our conjecture that in this work we have before us not Kh.'s original tables but Maslama's reworking. The correspondence of these tables is as follows:\par
\TTab{}{lcl}{Batt. p. 301 (first half) & = & Kh. Table 2\\
Batt. p. 301 (second half) & = & Kh. Table 2$^{a}$\\
Batt. p. 302 & = & Kh. Table 3$^{a}$ and the left half of 1\\}
\TTab{\Pg{41}}{lcl}{Batt. p. 303 & = & Kh. Table 2$^{b}$\\
Batt. pp. 304–305 & = & \begin{tabular}[b]{@{}c@{}}Kh. Table 3 (but here only the \emph{anni Romanorum}\\are taken in, not the \emph{anni Coptorum}\\and \emph{Persarum} (see the introduction))\end{tabular}\\}
\ShHead{k6}{Chapter 6. On the division of the sphere}{Chapter 6. On the division of the sphere}{Chapter 6}
\LCen{(Text p. 7.)}
This short chapter needs no commentary.\par
\ShHead{k7}{Chapter 7. On the mean motion of the planets}{Chapter 7. On the mean motion of the planets}{Chapter 7}
\LCen{(Text pp. 7–9, Tables 4–20.)}
This chapter with its tables holds a principal place in every astronomical work of the Greeks and the Arabs. With its help one computes the mean places of the sun, the moon and the five planets: first, with the column headed \emph{anni collecti}, the places for every 30 years, then for the \emph{anni plani} or \emph{singuli}, then for the months, the days and the hours, and even for every 2 minutes; for each of these seven heavenly bodies, then, one can determine its mean longitude, that is, its distance from the vernal point, for any moment of time, down to two minutes. Since the position of the nodes of the lunar orbit was important for determining the latitude of the moon, and for astrology as well, the mean motion of the northern or ascending node of the moon (Arab. \emph{al-ʿaqd al-shamālī}) is given besides those of the sun, the moon and the five planets. In our tables it is designated by the Persian-Arabic word \emph{gavzehar} (= \emph{jawzahar}), in Latin by \emph{draco} (\emph{caput draconis} = the dragon's head would be better).\par
In Batt. the mean motion is called \emph{al-masīr al-wasaṭ} (= the mean course), or just \emph{al-wasaṭ} (the mean), or even just \emph{al-masīr} (course, path, journey); in our tables there stands partly the Arabic \emph{wasaṭ}, written \emph{wazat} and \emph{wacat}, partly \emph{medialitas} or \emph{mediocritas}, partly \emph{medius cursus}.\par
The mean place is given in each case in signs of the zodiac (\emph{Signa}), degrees, minutes and seconds; Batt. has converted the signs into degrees, and he neglects the seconds for the five planets, while he gives them for the sun and the moon.\par
\Pg{42}The \emph{radix} entered at the beginning of the \emph{anni collecti} gives, as was remarked above, the longitude of the planets at noon of 1 \emph{Muḥarram} of the year 1 AH for the meridian of \emph{Ujjain}; but even if one takes into account the difference in longitude between \emph{Ujjain} (c. 75° 52′ from Greenwich) and \emph{Raqqa} (c. 39° 4′ from Greenwich), the radix still does not agree with that of Batt. Our tables have, for example, the radix 113° 25′ 48″ for the sun, Batt. 113° 58′ 4″; at the beginning of the year 511 AH the difference amounts to c. 9° 15′; these are surely the 9° of which Ibn Ezra speaks in the preface to the translation of the \emph{Reasons of the tables} of al-Khwārizmī\PrNote{1}{41}{See Steinschneider, \emph{Zur Geschichte der Übersetzungen aus dem Indischen ins Arabische}, in Zeitschr. d. deutschen morgenländ. Gesellsch., vol. 24, p. 355.}. In the longitudes of the planets too we find this difference of 8$\tfrac{1}{2}$ to 9$\tfrac{1}{2}$° again, except for Mars, where the difference is 11$\tfrac{1}{2}$°; there are probably copyists' errors here. These differences come from the neglect of the \emph{precession} of the vernal point: indeed Kh., unlike Batt., took as the basis for determining the mean course of the sun the \emph{sidereal} year and not the \emph{tropical} year; for when we determine from Tables 4 and 5 the time the sun needs to run through a whole circle (= 360°), we find:\par
\TTab{}{rrrr}{in 12 · 30 = & 360 days & = 12 · (29° 34′ 5″) = & 354° 49′\\
in & 5 days & = & 4° 55′ 41″\\
in & 6 hours & = & 14′ 47″\\
in & 13 min. & = & 32″\\
so in & 365$^{d}$ 6$^{h}$ 13$^{m}$ & = & 360° 0′ 0″\\}
Kh., then, took the length of the sidereal year as 365$^{d}$ 6$^{h}$ 13$^{m}$; in the \emph{Sūrya-Siddhānta}\PrNote{1}{42}{E. Burgess, \emph{Translation of the S. S.}, in the Journal of the American Oriental Society, Vol. VI, 1860, p. 161.} we find for the length of the sidereal year 365$^{d}$ 6$^{h}$ 12.6$^{m}$, which agrees roughly with our computation\PrNote{2}{42}{See below, chapters 21 and 22.}. — Kh. does not mention the tropical year at all in his work, and it seems indeed that the Indians too, up to and including Brahmagupta, did not know it. What is said in the \emph{Sūrya-Siddhānta}\PrNote{3}{42}{Transl. Burgess, l. c., pp. 244–249.} about the precession is, according to Burgess and Thibaut\PrNote{4}{42}{\emph{Astronomie, Astrologie u. Mathematik}, in the Grundriss der Indo-Arischen Philologie u. Altertumskunde, vol. 3, part 9, pp. 45–46.}, a later interpolation; on the other hand Āryabhaṭa, at the end of the fifth century AD, did teach the \emph{trepidation} of the fixed stars, or of the vernal point.\par
As examples of the use of the tables we give the computation of the mean place of the sun and of the moon for noon of \emph{15 Ṣafar} of the year 540 AH.\par
\TTab{}{llcr}{\emph{1. Sun}: & longitude at the end of the 510th year & = & 38° 35′ 45″\\
 & increase in 29 years & = & 49° 2′ 50″\\
 & increase in 1 month & = & 29° 34′ 5″\\
 & increase in 14 days & = & 13° 47′ 54″\\
 & sum & = & 131° 0′ 34″\\}
So the mean longitude of the sun at the time named was 131° 0′ 34″.\par
\TTab{}{llcr}{\emph{2. Moon}: & longitude at the end of the 510th year & = & 40° 56′ 38″\\
 & increase in 29 years & = & 53° 24′ 16″\\
 & increase in 1 month & = & 35° 17′ 26″\\
 & increase in 14 days & = & 184° 28′ 8″\\
 & sum: & = & 314° 6′ 28″\\}
So the mean longitude of the moon at the time named was 314° 6′ 28″.\par
\Pg{43}At the end of the rule the text remarks how one is to proceed when the place for which one wants to determine the mean longitude of a planet lies east or west of \emph{Arin}.\par
At the end of the chapter there is an addition, which in C and O stands only in the margin, but in M in the text, and which speaks of the relation of degrees and miles: it is stated that on the earth 66$\tfrac{2}{3}$ miles go to one degree, so that the circumference of the earth is 24000 miles; at the beginning it is remarked that according to the Chaldeans 4000 camel's paces make a mile.\par
This mile, of which 66$\tfrac{2}{3}$ are said to go to a degree, is the mile of 4000 cubits (\emph{dhirāʿ}), the cubit of 24 fingers (\emph{aṣbaʿ} or \emph{iṣbaʿ}), which the Arab geographers and astronomers commonly used in their data; according to Nallino\PrNote{1}{43}{\emph{Il valore metrico del grado di meridiano secondo i geografi arabi}, in the Cosmos di Guido Cora, Vol. XI, 1892–93, fascic. I–IV, and \emph{Estratto}, Turin, 1893.} such a mile was c. 1973 m. After the measurement of a degree under al-Maʾmūn the better value of 56$\tfrac{2}{3}$ miles = 1° came into use beside this one.\par
M. Chasles\PrNote{2}{43}{\emph{Recherches sur l’astronomie ancienne}, in Comptes-rendus de l’Académie des Sciences, t. XXIII, Paris, 1846, p. 851.} concludes from the above passage that the \emph{Chaldeans} (Babylonians) already knew the nearly correct circumference of the earth. We do not want to dispute this absolutely; but, first, the statement that a mile of c. 2000 metres takes 4000 camel's paces is already somewhat suspicious, and, secondly, by \emph{Caldei} the \emph{Arabs} are most probably meant here, for we hold this passage to be an interpolation of the translator or of copyists: on p. 11 of the text the word \emph{Caldei} occurs once more, in a passage that is undoubtedly an interpolation, and there it certainly designates the Arabs; and Ms. O has in fact “arabice” instead of “a Caldeis”.\par
\ShHead{k8}{Chapter 8. On finding the (true) place of the sun}{Chapter 8. On finding the (true) place of the sun}{Chapter 8}
\LCen{(Text pp. 9–10, Tables 21–26.)}
To determine the true place of the sun from the mean one, one must, according to the precept of this chapter, subtract from the mean longitude of the sun the longitude of its \emph{apogee}, which in these tables is taken as 77° 55′\PrNote{3}{43}{When the numbers are expressed by Arabic letters, this number can easily be confused with 77° 15′, and the value would then agree with that of the later redaction of the \emph{Sūrya-Siddhānta} and of the Arabic \emph{Sindhind} (according to the testimony of Ibn Hibintā) (see Batt., ed. Nallino, I, 218).}; this gives the so-called \emph{anomaly} of the sun. With this as the argument one looks up in Tables 21–26 the so-called \emph{equation} of the sun; this equation must be subtracted from the mean longitude of the sun, or added to it, according as the anomaly is less or greater than 180°; the result gives the \emph{true longitude} of the sun.\par
\emph{Example}: In the preceding chapter we found the mean longitude of the sun for noon of \emph{15 Ṣafar} of the year 540 AH = 131° 0′ 34″. If we subtract from it the \Pg{44}\emph{apogee} = 77° 55′, we obtain the \emph{anomaly} = 53° 5′ 34″; with this argument one enters Table 22 and finds there, by interpolation, 1° 46′ for the \emph{equation} of the sun; this equation, subtracted from the mean longitude, gives 129° 14′ 34″ as the \emph{true place} of the sun, that is, at that moment the sun was in 9° 14′ 34″ of Leo.\par
The explanation of how one is to proceed with any minutes of the anomaly is corrupt in our text (pp. 9–10: \emph{Quod si ab argumento partes aliquae restiterint} . . ., but if some parts remain over from the argument ...); it is of course the same computation of proportional parts to be carried out as with our logarithmic-trigonometric tables.\PrNote{1}{44}{See also Batt., ed. Nallino, I, 72, ll. 9–13.}\par
We give below the geometrical explanation of the above procedure for determining the true longitude of the sun according to Ptol.-Batt., namely according to the eccentric hypothesis, that is, that the sun moves in a circle eccentric to the ecliptic, not on an epicycle. Ptol., moreover, already showed that one arrives at exactly the same result with the help of an epicycle.\par
Let \emph{E} be the centre of the ecliptic, thus the centre of the earth, and \emph{M} the centre of the eccentric circle in which the sun is supposed to move uniformly. \emph{A} is then the apogee and \emph{P} the perigee of the sun; let the sun be at the point \emph{S}, and let \emph{F} be the vernal point. Now ∢ \emph{FMS} is the mean longitude of the sun; from it one subtracts the longitude of the apogee, that is, ∢ \emph{FMA}, and then has ∢ \emph{AMS}, the so-called \emph{mean anomaly}, usually called \emph{argument} in our tables. But we want ∢ \emph{AES}, under which the arc \emph{AS}, which the sun has run through from the apogee, appears as seen from the earth (\emph{E}); we obtain this angle if we subtract from the mean anomaly ∢ \emph{\Gr{α}}, the so-called \emph{equation} of the sun. ∢ \emph{AES}, or \emph{AMG} if \emph{MG} ∥ \emph{ES}, is now called the \emph{true anomaly}; if one again adds to it ∢ \emph{AMF}, that is, the longitude of the apogee, one has ∢ \emph{FMG} or the arc \emph{FG}, that is, the \emph{true longitude} of the sun. — In our text the equation \emph{\Gr{α}} is subtracted directly from the mean longitude of the sun, which of course comes to the same thing.\par
\SuFig{44}
How one computes the equation for each arc \emph{AS}, or for each mean anomaly, I will not set out in detail here; I only remark that Ptol.\PrNote{2}{44}{\emph{Almagest} III, 5 (ed. Heiberg, I, 240–255; German translation by K. Manitius, I, 173–180).} and Batt.\PrNote{3}{44}{Ed. Nallino, I, 48, 219–220.} compute it by means of the Pythagorean theorem and trigonometric relations from the triangles \emph{HME} and \emph{HES}, whereas al-Bīrūnī\PrNote{4}{44}{See \emph{Biblioth. mathem.} 11$_{3}$, 1910, pp. 45 and 71.} first computes \emph{ES} from the triangle \emph{EMS} with the help of the cosine theorem, and then ∢ \emph{\Gr{α}} from the right-angled triangle \emph{HES}.\par
\Pg{45}The values of the \emph{equation} of the sun, moreover, do not agree with those of Batt. (ed. Nallino, II, 78–83), which are computed by the formula $\mathrm{tg\ aeq.} = \dfrac{e\sin m}{1+e\cos m}$; already for 1° of mean anomaly the difference is 16″. This can only come from a different value of the eccentricity \emph{e} of the sun's orbit. Batt. takes it (thus \emph{ME} in the preceding figure) as 2$^{p}$ 4$\tfrac{3}{4}$′ (when \emph{MA} is put = 60$^{p}$); in Kh. there is no value for the eccentricity of the sun; from the maximum of the equation (2° 14′) at 90° we find \emph{e} = 2$^{p}$ 20′, and in other tests that we have made we found it = 2$^{p}$ 22′; the \emph{Sūrya-Siddhānta}, according to Burgess\PrNote{1}{45}{l. c., p. 220.}, has a maximum equation of 2° 10′ 31″, which corresponds to an eccentricity \emph{e} = 2$^{p}$ 17′; Ptol. takes an eccentricity of 2$^{p}$ 29′ 30″, but sometimes rounds it up to 2$^{p}$ 30′. We see, then, that Kh. follows neither the \emph{Sūrya-Siddhānta} nor Ptol.; perhaps he took his value from the works of Brahmagupta, or from the Persian tables (see above, p. 32).\par
\ShHead{k9}{Chapter 9. On finding the (true) place of the moon}{Chapter 9. On finding the (true) place of the moon}{Chapter 9}
\LCen{(Text p. 10, Tables 21–26.)}
In Tables 6–8 one finds, besides the mean longitude of the moon, its anomaly too, in an analogous way; the column that serves for this is headed \emph{Argumentum lunae} in our tables. Kh.'s determination is very simple compared with Batt.'s: the former takes the equation of the moon from a single column, whereas the latter needs four of them, since he takes into account the inequalities of the moon's motion, the so-called \emph{evectio} and \emph{prosneusis}.\PrNote{2}{45}{For Batt.'s determination compare the rules of the text in Nallino, I, 50–54 and 75, and the explanations of them in II, 223–226.} Let us determine, by our rules and tables, the true place of the moon for noon of 15 Ṣafar of the year 540 AH.\par
\TTab{}{llcr}{\emph{Example}: & the \emph{anomaly} at the end of the 510th year is & = & 61° 52′ 40″\\
 & increase for 29 years & = & 348° 56′ 57″\\
 & increase for the first month, Muḥarram & = & 31° 56′ 59″\\
 & increase for 14 days & = & 182° 54′ 36″\\
 & sum: &  & 625° 41′ 12″\\
 &  &  & − 360°\\
 & \emph{anomaly} & = & 265° 41′ 12″\\}
For this one finds in Table 24 the \emph{equation} 4° 55′ 7″\PrNote{3}{45}{For 265° one finds 4° 54′ 52″, and for the 41′ a further 15″ results.}; it is added to the mean longitude, which we found above to be 314° 6′ 28″, because the anomaly is greater than 180°; this gives 319° 1′ 35″ for the \emph{true place} of the moon, that is, at the given time the moon was in 19° 1′ 35″ of Aquarius.\par
\Pg{46}By the tables of Batt. one finds 330° 41′, for they give the mean longitude at the end of the 510th year as 50° 44′ 20″ instead of the 40° 56′ 38″ of our tables, and the equation is found to be 6° 19′ 57″ instead of 4° 55′ 7″.\par
How Kh.'s tables of the moon are computed has not become clear to me. The greatest equation amounts to 4° 56′ at 90° of mean anomaly, which corresponds to a radius of the epicycle of c. 5$^{p}$ 10′ instead of the 5$^{p}$ 15′ of Batt.; but if one computes the equation for other anomalies (\emph{m}) by the formula\par
\LCen{$\displaystyle \mathrm{tg\ aeq.\ anom.} = \dfrac{e\sin m}{1+e\cos m},$}
in which \emph{e} is then to be put = $\dfrac{5^{p}\,10'}{60^{p}}$ = 0.08611, one finds no agreement; one or both of the inequalities named above must therefore surely have been taken into account after all, but in what way we could not find out.\par
In the headings of the tables and of the columns we find for the Arabic \emph{taʿdīl} = \emph{equation} now the Arabic word in the form \emph{Tadil}, now the Latin \emph{Examinatio}; \emph{Aequatio} does not occur; instead of this word N has \emph{Coaequatio}. The word \emph{elheza}, also written \emph{elheca}, is the Arabic \emph{al-khāṣṣa} (also written \emph{al-ḥāṣṣa}) = the (motion) peculiar (to the planet); correct would be \emph{al-ḥaraka al-khāṣṣa} = the motion peculiar (to it), that is, the so-called \emph{anomaly}, that is, the arc that the moon or the planet has run through on the epicycle from its apogee up to a given moment. In our work this word is translated, especially in Ms. C, by \emph{Argumentum}; it is confused with \emph{al-ḥiṣṣa} = share, lot, that is, the argument with which one enters a table.\par
\ShHead{k10}{Chapter 10. Determination of the (true) place of the three upper planets}{Chapter 10. Determination of the (true) place of the three upper planets}{Chapter 10}
\LCen{(Text pp. 10–11, Tables 27–44.)}
Let us first consider the \emph{apogees} of the planets and of the sun; for them we find, in the text pp. 14–15 and in Tables 27–44, the following values:\par
\TTab{}{cccccc}{\emph{Saturn} & \emph{Jupiter} & \emph{Mars} & \emph{Venus} & \emph{Mercury} & \emph{Sun}\\
244° 55′ & 172° 32′ & 128° 24′ & 81° 15′ & 224° 54′ & 77° 55′.\\}
These numbers, even when the \emph{precession} is taken into account, agree neither with those of Ptol. nor with those of Batt., nor with the values in the \emph{Sūrya-Siddhānta} and in the \emph{Pañcasiddhāntikā}.\PrNote{1}{46}{See Burgess, l. c., pp. 216 and 427; also \emph{The Panchasiddhāntikā of Varāha Mihira}, ed. by G. Thibaut, etc., Benares 1889, p. 93 of the English translation.} In particular the values for Jupiter, Mercury and Venus differ considerably from one another in the works named. The value for the apogee of the sun agrees, if we read 15′ for 55′, as we have already remarked above (p. 43), with the value that the Arabic \emph{Sindhind} gave according to the testimony of Ibn Hibintā; and the value for Jupiter likewise with that of the “tested tables” according to Ibn Yūnus\PrNote{2}{46}{Batt., ed. Nallino, I, 218 and 239–242.}. The value for Mercury differs most from those of the other tables, in which it does not go beyond 202°; but the \emph{Sūrya-Siddhānta} is to be excepted from this, in which \Pg{47}the apogee of Mercury is given as 220° 28′, which is still c. 4$\tfrac{1}{2}$° less than in Kh. The agreement of the apogee of Jupiter in Kh. and in the “tested tables” strengthens us in the view already expressed above (p. 32), that certain data of Kh.'s tables may have been taken from the “tested tables” of the astronomers of al-Maʾmūn. Kh., to be sure, departs again from these tables (if at least one can rely on the reports of Ibn Yūnus about the “tested tables”) in not taking the longitude of the apogee of Venus as equal to that of the apogee of the sun.\par
For a better understanding of these questions I give below a short account of the motion of an upper planet according to Ptol. and Batt.; I follow Nallino as closely as possible.\PrNote{1}{47}{Ibid., II, 238–241.}\par
\Pg{48}It is assumed that the planet moves on an \emph{epicycle} whose centre\PrNote{2}{47}{Since German and Latin designations will often alternate in what follows, I always write “Centrum” instead of “Zentrum”, for the sake of uniformity. [\emph{Translator:} In the English, centre.]} \emph{H} moves with unequal angular velocity, both with respect to the point \emph{M} and with respect to the point \emph{E}, on the circle with the centre \emph{M} that is eccentric with respect to the earth \emph{E}, the so-called \emph{deferent}. But the centre \emph{H} moves uniformly on a third, fictitious circle (I leave it out of the drawing) with the centre \emph{E′} (\emph{E′M} = \emph{ME}), the so-called \emph{equant}; or better, the motion of the point \emph{H} appears uniform as seen from this point \emph{E′}. Both the planet on the epicycle and the centre of the epicycle on the deferent move from west to east. The two uppermost planets (Jupiter and Saturn) complete their circuit on the epicycle in about one year, Mars, on the other hand, in c. 2 years (780 days); the centres of their epicycles complete their circuit on the deferent in different times, which agree fairly well with the present sidereal periods.\Note{The print has: «The upper planets complete their circuit on the \emph{epicycle} in a sidereal year, and the centres of their epicycles their circuit on the \emph{deferent} in different times.» The wording given here is that of Suter's addendum to the corrections, a slip printed after p. 236.} \emph{EM} is the eccentricity of the orbit of the planet, \emph{EE′} twice that. The \emph{true apogee} of the epicycle is, for every position of the point \emph{H}, the point at which \emph{EH} produced meets the ecliptic (in our figure, then, \emph{R}), the \emph{mean apogee} the point at which \emph{E′H} produced meets the ecliptic (in our figure, then, \emph{Q}). The two points coincide when the centre of the epicycle is at the apogee \emph{G} or at the perigee \emph{K} of the deferent. Let \emph{AFB} be the ecliptic, and let the apogee \emph{G} have the longitude \emph{FA} in the ecliptic; the centre \emph{H} of the epicycle has, by its mean motion about the centre \emph{E′} of the equant, the longitude \emph{FQ}, but by its true motion, as seen from the centre of the earth \emph{E}, the longitude \emph{FR}; the difference between the two, the mean and the true longitude, that is, the arc \emph{RQ}, is called by Batt. the \emph{equation of the anomaly and of the centre}, or just the \emph{equation of the centre}; it is also the difference between the \emph{mean} and the \emph{true apogee} of the epicycle. — This equation is measured by ∢ \emph{E′HE}; if one draws \emph{MS} and \emph{EN} perpendicular to \emph{QHE′} produced, one has from the right-angled triangle \emph{ENH}:\par
\SuFig{47}
\LCen{$\sin E'HE = \dfrac{EN}{EH}$, or $\mathrm{tg}\,E'HE = \dfrac{EN}{HN}$.}
Now let \emph{m} = arc \emph{AQ}, that is, the difference between the mean longitude of the planet and that of the apogee of the eccentric circle, an arc that is measured by ∢ \emph{AE′Q} and was called by the Arabs the \emph{centrum} (\emph{al-markaz}), because it gives the position of the centre of the epicycle with respect to the apogee of the eccentric\Note{The print has «because it is thought of as measured from the centre of the \emph{equant}»; the wording given here is that of Suter's additions and corrections, p. 235, no. 2.}; further, let \emph{e} be the eccentricity \emph{EM} = \emph{E′M} and \emph{\Gr{ρ}} = \emph{HM} = the radius of the deferent; one then easily finds:\par
\LCen{$\mathrm{tg\ aeq.\ centri} = \mathrm{tg}\,E'HE = \dfrac{2e\sin m}{\sqrt{\rho^{2}-\left(\dfrac{e\sin m}{R}\right)^{2}}+\dfrac{e\cos m}{R}}$,\PrNote{1}{48}{\emph{R} here means 60$^{p}$, since the trigonometric functions of the Arabs always refer to a circle with the radius 60; in the second formula the radius of the circle is taken = 1 instead of = 60.}}
or, putting \emph{R} = 1 and $\dfrac{e}{\rho} = e_{1}$:\par
\LCen{$\mathrm{tg}\,E'HE = \dfrac{2e_{1}\sin m}{\sqrt{1-(e_{1}\sin m)^{2}}+e_{1}\cos m}$.\PrNote{2}{48}{If one wanted to determine ∢ \emph{E′HE} with the help of the sine, as Batt. very probably did, the formula would become considerably more complicated (see Batt., ed. Nallino, II, 240).}}
The \emph{equation of the anomaly and of the centre}, determined with the help of these formulas, gives the values that stand in column III of Batt.'s tables of the equations of the planets (ed. Nallino II, 108–137). But another correction must still be made to the longitude of the planets, one that depends on the position of the planet on the epicycle. Let the planet be at \emph{P} (see the following figure); the arc \emph{RT}, or ∢ \emph{RET}, is sought; if one draws \emph{PS} perpendicular to \emph{ER}, then\par
\SuFig{49}
\LCen{$\sin RET = \dfrac{PS}{EP} = \dfrac{PS}{\text{geocentric dist. of the planet}}$,}
but \emph{PS} = \emph{PH} · sin \emph{RHP} = \emph{r} sin \emph{\Gr{ψ}}, where \emph{r} is the radius of the epicycle, expressed in decimal parts of the radius of the deferent or of the equant (\emph{MH} = 1), and \emph{\Gr{ψ}} is the angle (arc) that the planet has described from the apogee of the epicycle to the place \emph{P}, that is, the \emph{anomaly}. But the distance \emph{EP} of the planet from the earth is $=\sqrt{(EH+HS)^{2}+PS^{2}} = \sqrt{(\text{Dist. centri epic.}+r\cos\psi)^{2}+(r\sin\psi)^{2}}$, so that\par
\LCen{$\sin RET = \dfrac{r\sin\psi}{\sqrt{(\text{Dist. centri epic.}+r\cos\psi)^{2}+(r\sin\psi)^{2}}}$.}
This angle is called the \emph{equation of the anomaly}; it is the difference between the true longitude of the centre \emph{H} of the epicycle and the true longitude of the planet in the ecliptic. Expressed by the tangent, one finds more simply:\par
\LCen{\Pg{49}$\mathrm{tg}\,RET = \dfrac{PS}{ES} = \dfrac{PS}{EH+HS} = \dfrac{r\sin\psi}{\text{Dist. centri epic.}+r\cos\psi}$.}
This \emph{equation of the anomaly} changes, as one sees, with the variable distance of the centre of the epicycle from the earth; Batt. has given in col. VI the equation of the anomaly for a mean distance; cols. V and VII serve to determine the corrections for the deviation of the other distances from the mean one; we cannot go into details here (see the example below).\par
As for Kh.'s tables, he leaves out in the first place cols. V and VII of Batt., by which the equation of the anomaly, which depends on the geocentric distance of the centre of the epicycle, is corrected. On the other hand Kh. has a column headed \emph{Sublimatio Saturni examinata}, or better \emph{Apogeum Saturni aequatum}, whose values vary between 8$^{s}$ 4° 55′ (= 244° 55′ = the real apogee of Saturn) and 8$^{s}$ 2° 3′ (= 242° 3′). This, then, is surely the point to which the statements of some Arab authors about Kh.'s tables refer. I have already mentioned above (p. 33) that Ibn al-Ādamī reported that Kh. computed his equations (of the planets) by the method of the Persians (thus probably by the tables of the \emph{Shāh}); I must now add here that Abū Naṣr Manṣūr b. ʿAlī b. ʿIrāq (c. 950–1000)\PrNote{1}{49}{See Suter, in \emph{Abhandlgn. zur Gesch. der mathem. Wissensch.} X, 81.} addressed to al-Bīrūnī a treatise “on the reasons for the \emph{halving} of the \emph{equation} among the astronomers who followed the Sindhind”.\PrNote{2}{49}{See Albērūnī, \emph{Chronologie orientalischer Völker}, ed. Sachau, Leipzig, 1878, p. XXXXVII.} What, then, is the case with this \emph{halving} of the \emph{equation}? M. Chasles already touched on this question in the paper cited above (p. VII\Note{The print has «p. I»; Suter's list of misprints corrects it to p. VII.} of the introduction), but his account is in certain points not quite clear, and not quite correct either. He says, p. 849: \emph{Former un apogée fictif, c’est comme si l’on donnait une équation fictive à l’apogée réel. Et en effet, j’ai trouvé depuis cette équation ou la manière de la former dans d’autres tables que j’ai reconnues être imitées du Sindhind et dans lesquelles ces traces manifestes d’une astronomie étrangère avaient échappé à l’attention des astronomes historiens. L’équation en question est précisément}\Note{The print has «précisement».} \emph{la moitié de l’équation du centre, c’est ainsi que l’auteur la désigne. C’est la prosthaphérèse de longitude de Ptolemée} (to form a fictitious apogee is as if one gave a fictitious equation to the real apogee. And indeed I have since found this equation, or the way of forming it, in other tables that I have recognized to be imitated from the Sindhind, and in which these manifest traces of a foreign astronomy had escaped the attention of the historians of astronomy. The equation in question is precisely half the equation of the centre; that is how the author designates it. It is the prosthaphaeresis of longitude of Ptolemy). — It is indeed true that Kh. corrects the \emph{apogee} too, and not only the \emph{anomaly} and the \emph{centrum} of the planet; it is also possible that this correction of the apogee is meant as a substitute for Ptol.'s \Pg{50}\emph{equant}, which the Indians, or the Persians, had dropped. But Chasles is mistaken, or makes a slip of the pen, when he says: \emph{L’équation en question est précisément la moitié de l’équation du centre} (the equation in question is precisely half the equation of the centre); we have found that in Kh. the equation in question (that of the apogee) is \emph{half the equation of the anomaly}. The matter stands thus.\par
The equation of the anomaly (in our tables \emph{Examinatio argumenti}) is halved; the one half is subtracted from the \emph{apogee} as its equation (correction), and so gives the corrected apogee, which is entered in the second main column (see, for example, Table 27 for Saturn), headed \emph{Sublimatio examinata}; the other half is probably used to correct the \emph{equation} of the \emph{centre}, but in what way we have not found out. We have made several tests, and in them have found this half now equal to the equation of the centre, now much greater, and a third time considerably smaller. I give two of these tests here, comparing the numbers in Kh. with the corresponding ones in Batt., which differ little from those of Ptol.\par
For the comparison we take: 1) the data of the two tables that belong to the argument 70° of Saturn (in Kh. Table 29, in Batt. II, 110):\par
\TTab{}{lccc}{\emph{Batt.} &  & \emph{Aequat. (anomal. et) centri} & \emph{Aequat. anomaliae}\\
 &  & 6° 2′ & 5° 37′\\
\emph{Kh.} & \emph{Sublim. examin.} & \emph{Examin. centri} & \emph{Examin. argumenti (anomaliae)}\\
 & 242° 20′ & 8° 1′ & 5° 10′\\}
If we halve the \emph{equation of the anomaly} in Kh., that is, 5° 10′, we obtain 2° 35′; this, subtracted from the real apogee of Saturn, which is given on p. 14 of the text as 244° 55′, gives the \emph{Sublimatio examinata} = 242° 20′; this half, added to the equation of the centre in Batt., = 6° 2′, gives 8° 37′, which differs by 36′ from the equation of the centre in Kh., namely 8° 1′.\par
2) the data of the two tables that belong to the argument 70° of Jupiter (in Kh. Table 35, in Batt. II, 116):\par
\TTab{}{lccc}{\emph{Batt.} &  & \emph{Aequat. (anomal. et) centri} & \emph{Aequat. anomaliae}\\
 &  & 4° 52′ & 9° 36′\\
\emph{Kh.} & \emph{Sublim. exam.} & \emph{Examin. centri} & \emph{Examin. argumenti (anomaliae)}\\
 & 167° 50′ & 4° 44′ & 9° 25′\\}
If one halves the \emph{equation of the anomaly} in Kh., that is, 9° 25′, one obtains 4° 42′; this, subtracted from the real apogee of Jupiter, which is given on p. 14 of the text as 172° 32′, gives the \emph{Sublimatio examinata} = 167° 50′; here this half is only 2′ less than the equation of the centre in Kh. (see the additions).\par
\Pg{51}The reasons for this procedure, as already said, have not become clear to us; we have found out only so much, that one arrives at about the same true place of the planet whether one proceeds by Batt.'s method or by Kh.'s, provided that with the latter one takes the \emph{precession} into account, which is just what he did not do. But in our work of commentary, and especially in this chapter on the true places of the planets, we have very much regretted that the “Reasons of the tables of Kh.” by al-Bīrūnī\PrNote{1}{51}{Or Aḥmad b. al-Muthannā; see \emph{Biblioth. mathem.}, 3rd series, XII, p. 282.}, which still exist in the Hebrew translation of Ibn Ezra, have not yet been published.\par
Let us see further what the \emph{Sūrya-Siddhānta} contains about determining the true place of the planets. Its rules\PrNote{2}{51}{\emph{Transl.} Burgess, pp. 211–216.} are considerably more complicated than those of Kh., from which we may probably conclude that the Persian tables of the \emph{Shāh} had already simplified the Indian method. I quote here only verses 43 and 44 (of book II) in the English translation of E. Burgess\PrNote{3}{51}{Ibid., pp. 214–215.}:\par
43. \emph{The process of correction for the apsis is the only one required for the sun and moon; for Mars and the other planets are prescribed that for the conjunction, that for the apsis, again that for the apsis and that for the conjunction — four in succession.}\par
44. \emph{To the mean place of the planet apply half the equation of the conjunction, likewise half the equation of the apsis; to the mean place of the planet apply the whole equation of the apsis and also that of the conjunction.}\par
Without a commentary one could hardly do much with these rules; we see from them only so much, that a \emph{halving} of the \emph{equation} is involved here too. Burgess comments on these verses in the following way:\par
\emph{The phraseology of the text is not entirely explicit, and would bear, if taken alone, a different interpretation from that which the commentary puts upon it, and which the rules to be given later show to be its true meaning; this is as follows: first calculate from the mean place of the planet the equation of the conjunction, and apply the half of it to the mean place; from the position thus obtained calculate the equation of the apsis, and apply half of it to the longitude as already once equated; from this result find once more the equation of the apsis and apply it to the original mean place of the planet; and finally calculate from and apply to this last place the whole equation of the conjunction.}\par
\Pg{52}Burgess then gives examples of the computation of the true places of the five planets by these rules. We have spent a long time comparing these computations with those carried out by Kh.'s rules, but have not been able to find out the true connection. In the \emph{Sūrya-Siddhānta} an equation is halved twice: first the \emph{equation of the conjunction} (in our terms the \emph{equation of the centre}) is halved, and half of this equation is added to the mean longitude of the planet; then the \emph{equation of the apsis} (of the epicycle; in our terms the \emph{equation of the anomaly}) is halved, and the half is again added to the new, corrected longitude of the planet; then the \emph{equation of the anomaly} is determined anew from this twice corrected longitude, and it is added to the original mean longitude; finally the \emph{equation of the centre} is determined from this result and added to the result just obtained, and so one has the \emph{true longitude} of the planet. By these rules Burgess determined the true place of Saturn for 1 Jan. 1860 for the meridian of Washington, and found it c. 11° greater than the mean longitude; we have found it, by Kh.'s rules and with the same data as Burgess used, only c. 3° greater. This is so great a difference that one must almost suppose that Burgess did not understand or did not apply the rules of the \emph{Sūrya-Siddhānta} correctly. In any case, however, the rules of the Persian tables of the \emph{Shāh}, if Kh. really followed them, must, as has already been indicated, have departed considerably from those of the \emph{Sūrya-Siddhānta}: of the \emph{two} halvings of equations that Burgess found in the Indian tables, in our view only \emph{one} has remained in Kh.\par
Below we give, as an example of the determination of the \emph{true place} of an upper planet, that of \emph{Saturn}, both by the tables of Batt. and by those of Kh.\par
\emph{Computation of the true place of Saturn} for the beginning (noon) of 15 Ṣafar of the year 540 AH.\par
\LCen{1. By al-Battānī.}
\TTab{}{llcl}{Mean longitude of the sun & (by the tables II, 19–23) & = & 140° 46′\\
Mean longitude of Saturn & (by the tables II, 24–28) & = & 36° 13′ (396° 13′)\\
 & anomaly of Saturn: &  & 104° 33′\\
Mean longitude of Saturn &  & = & 396° 13′\\
Apogee (in the year 540)\PrMark{1} &  & = & 248° 30′\\
Centrum &  & = & 147° 43′\\
Equation of the centre &  & = & 3° 37′ 40″\PrMark{2} (by Table II, 112)\\
Centrum aequatum &  & = & 144° 5′ 20″\\
Anomaly &  & = & 104° 33′\\
Equation of the centre &  & = & 3° 37′ 40″\\
Anomalia aequata &  & = & 108° 10′ 40″\\}\PrText{1}{52}{Here the precession from 266 to 540 AH has been taken into account; the apogee is therefore greater by ($\frac{274}{68}$)° = 4° 2′ than Batt. gives it (244° 28′).}\PrText{2}{52}{If the centrum is greater than 180°, the equation of the centre must be added to it, but subtracted from the anomaly. [\emph{Translator:} The print calls this note at both entries of the equation of the centre.]}
To the anomalia aequata of 108° 10′ 40″ there correspond (in Table II, 111), in columns VI and VII, the numbers 6° 6′ and 0° 25′, and in column IV the number 20′; 0° 25′ must now be reduced in the ratio 20′ ∶ 60′, which gives 8′ 20″\PrNote{3}{52}{If the differences that correspond to the centrum aequatum (here 144° 5′) in column IV are decreasing, one must take the numbers that correspond to the anomalia aequata in cols. VI and V.}; this is added to the number of column VI, that is, to 6° 6′, which gives 6° 14′ 20″; this, added to the centrum aequatum\PrNote{4}{52}{To be subtracted if the anomalia aequata is greater than 180°.}, gives:\par
\TTab{\Pg{53}}{lcl}{Centrum aequat. & = & 144° 5′ 20″\\
Aequat. anomal. corr. & = & 6° 14′ 20″\\
 &  & 150° 19′ 40″\\
apogee & = & 248° 30′\\
added: & = & 398° 50′\\
 &  & −360°\\
 & = & 38° 50′ = \emph{true longitude}\\}
that is, at the given time Saturn was in 8° 50′ of Taurus.\par
\LCen{2. By al-Khwārizmī.}
\TTab{}{lcl}{Mean longitude of the sun (by Tables 4 and 5, see above p. 42) & = & 131° 1′\PrMark{1}\\
Mean longitude of Saturn (by Tables 9 and 10) & = & 26° 33′ (386° 33′)\\
anomaly (Argumentum) & = & 104° 28′\\
Mean longitude of Saturn & = & 386° 33′\\
Sublimatio (Apogeum) definita (for 104° 28′) & = & 242° 5′\PrMark{2}\\
centrum & = & 144° 28′\\
To this belongs (by Table 31) the Examinatio centri & = & 4° 56′ 30″\PrMark{3}\\
subtracted: & = & 139° 31′ 30″\\}\PrText{1}{53}{We leave out the seconds when they are under 30, and round them up to 1′ when they are over 30.}\PrText{2}{53}{By the rules of the text, when the anomaly is greater than 180°, one must add the examin. argumenti (\emph{elheza}) to the sublim. examin., and subtract the sum from the mean longitude of the planet.}\PrText{3}{53}{If the centrum is greater than 180°, the examin. centri must be added to the centrum, but subtracted from the anomaly. [\emph{Translator:} The print calls this note at both entries of the examinatio centri.]}
This is the centrum aequatum or examinatum.\par
\TTab{}{lcl}{anomaly & = & 104° 28′\\
Examinatio centri & = & 4° 56′ 30″\\
added: &  & 109° 24′ 30″\\}
This is the argumentum (anomalia) examinatum. For it the examinatio argumenti (\emph{elheza}), that is, the equation of the anomaly, is looked up in Table 30; it is = 5° 35′ 35″, and it is to be added to the centrum examinatum = 139° 31′ 30″\PrNote{4}{53}{When the argumentum (anomalia) examinatum is less than 180°; it is, on the other hand, to be subtracted from the centrum examinatum when the argumentum examinatum is greater than 180°.}; this gives 145° 7′, a quantity that Kh. calls the centrum ultimum. If one again adds to it the sublimatio examinata = 242° 5′, one has the \emph{true longitude} of Saturn for the given time, that is, = 387° 12′ = 27° 12′; that is, Saturn was in 27° 12′ of Aries.\par
\Pg{54}The error of c. 11° with respect to the determination of the true place by Batt. comes in the first place from the smaller mean longitude of Saturn in Kh., which, because Kh. neglects the precession, is c. 10° smaller than in Batt.; but in the second place also from deviating values in the equations of the centre and of the anomaly. If one takes the precession into account in Kh. too, but in other respects proceeds by his method, one obtains for the true place of Saturn c. 43′ less than by Batt.'s method.\par
\ShHead{k11}{Chapter 11. Determination of the (true) place of the two lower planets}{Chapter 11. Determination of the (true) place of the two lower planets}{Chapter 11}
\LCen{(Text p. 12, Tables 45–56.)}
Kh. remarks that the true place of Venus and Mercury is determined in the same way as for the upper planets, but that the mean longitude of these two planets is the same as that of the sun, and that in the tables for the mean course of these planets (Tables 15 and 16) the anomaly is given instead of the mean longitude\PrNote{1}{54}{This is what the sentence, somewhat unclear in its first part, means to say: \emph{quod eorum in libro scriptum est argumentum atque eorundem et solis unum idemque est elwacat} (that what is written for them in the book is the argument, and that the \emph{elwacat} of them and of the sun is one and the same).}. Batt.\PrNote{2}{54}{Ed. Nallino, I, 113.} expresses himself in a similar way.\par
Here too we give an example, for the planet Venus, and for the theory and the computation of the equations, which depart somewhat from those of the upper planets (especially for Mercury), we refer to Batt.\PrNote{3}{54}{Ibid., II, 243–244.}\par
\emph{Determination of the true place of Venus} for noon of 15 Ṣafar of the year 540 AH.\par
\TTab{}{lcl}{Anomaly of Venus at the end of the 510th year (by Tables 15 and 16) &  & 232° 45′\\
increase in 29 years &  & 216° 15′\\
increase in 1 month &  & 18° 30′\\
increase in 14 days &  & 8° 38′\\
sum: &  & 476° 8′\\
 &  & −360°\\
anomaly & = & 116° 8′\\
Mean longitude, the same as that of the sun & = & 131° 1′ (see pp. 42 and 53)\\
Sublimatio (apog.) exam. for 116° 8′ (by Table 48) & = & 59° 9′\\
centrum & = & 71° 52′\\}
\TTab{}{lrlr}{Centrum & 71° 52′ & Anomaly & 116° 8′\\
Examin. centri (by Table 47) & 2° 7′ & Exam. centri & 2° 7′\\
Centrum aequat. & 69° 45′ & Argument. exam. & 118° 15′\\}
\Pg{55}For this argum. exam. one finds in Table 48, as the equation of the anomaly (examinatio elheza), 44° 43$\tfrac{1}{2}$′; this is to be added to the centrum aequat., which gives 114° 28$\tfrac{1}{2}$′, the centrum ultimum; adding to it the sublim. examin. (= 59° 9′) gives 173° 37$\tfrac{1}{2}$′. This was the \emph{true longitude} of Venus at the given time; that is, the planet was in 23° 37$\tfrac{1}{2}$′ of Virgo.\par
By the tables of Batt. one finds the true longitude = 181° 17′. That the difference here is not 10°, as with Saturn, but only about 7° 40′, comes from the mean anomaly of Venus being c. 5° greater in Kh. than in Batt.\par
\ShHead{k12}{Chapter 12. Determination of the longitude of the nodes of the moon}{Chapter 12. Determination of the longitude of the nodes of the moon}{Chapter 12}
\LCen{(Text p. 12, Tables 19 and 20.)}
As in Batt., only the ascending node (the dragon's head) is considered, because the longitude of the descending node (the dragon's tail) differs from it by 180°. The mean longitude is computed, like that of the sun and of the moon, from Tables 19 and 20 for any given moment; the result is then subtracted from 360°, because the motion of the nodes is retrograde, and the remainder is the true longitude of the node. I refrain from giving an example of this.\par
\ShHead{k13}{Chapter 13. On the stations and the forward and backward motion of the planets}{Chapter 13. On the stations and the forward and backward motion of the planets}{Chapter 13}
\LCen{(Text p. 12, Tables 27–56.)}
For these determinations Kh. does not set up tables of their own, as Batt. does (II, 138 and 139), but he has a special column for them in the tables of the equations of the planets, headed \emph{Statio prima}; the column \emph{Statio secunda} of Batt., which contains only the complements of the numbers of the \emph{Statio prima} to 360°, Kh. leaves out.\par
The rule is the following: for any given moment one determines, as in computing the true place of the planet, its \emph{centrum aequat.} (\emph{examinat.}), looks up the \emph{statio prima} for this argument and subtracts it from 360°, and so has the \emph{statio secunda}; then one also determines the \emph{anomalia} (\emph{elheza}) \emph{examinata} of the planet at this moment. If it is equal to one of the two stations, the planet is stationary; if it lies between the two, that is, is greater than the first and less than the second, the planet is retrograde; in the other case (that is, when it is less than the first or greater than the second), it is moving forward.\PrNote{1}{55}{The second sentence in Batt., \emph{si contra maior secunda statione et minor prima, directus} (if, on the contrary, greater than the second station and less than the first, direct), has a small error, for so put the case is impossible; it must simply read \emph{aut} instead of \emph{et}. The error is already in the Arabic text, where \emph{aw} (or) should stand instead of \emph{wa} (and). (Ed. Nallino, I, 114 and III, 173.)}\par
The rule in Batt. (I, 114) runs exactly the same, except that he leaves out (probably because he thought it obvious) the case where the anomal. exam. is equal to one of the two stations.\par
\emph{Example}: How did Saturn stand in this respect at noon of 15 Ṣafar of the year 540 AH?\par
We found above (p. 53) for Saturn:\par
\TTab{}{cc}{\emph{Centrum aequatum} & \emph{Anomalia aequata}\\
139° 31$\tfrac{1}{2}$′ & 109° 24$\tfrac{1}{2}$′\\}
\TTab{\Pg{56}}{lr}{To 139°\PrMark{1} there belongs in Table 31 the \emph{statio prima} & 115° 10′\\
so the \emph{statio secunda} is & = 244° 50′\\}\PrText{1}{56}{I take only the whole degrees.}
Now the \emph{anomal. aeq.} is less than the first station; on that day, then, Saturn was \emph{moving forward} (\emph{direct}). The rule can probably be understood without further commentary.\par
\ShHead{k14}{Chapter 14. On the time of the direct and the retrograde motion}{Chapter 14. On the time of the direct and the retrograde motion}{Chapter 14}
\LCen{(Text pp. 12–13, Tables 27–56.)}
If one wants to know the time during which a planet is direct or retrograde, one must proceed as follows, according to Kh.:\par
a) Let the planet be \emph{retrograde}. If one wants to know how long it has already been retrograde, one takes the difference between the \emph{statio prima} and the \emph{anomal. aeq.} and determines how much time the planet needed to run through this difference; but if one wants to know how long it will still remain retrograde, one takes the difference between the \emph{statio secunda} and the \emph{anomal. aeq.} and determines how much time the planet needs to run through this difference. To find these times one must know the daily motion of the anomaly of the planet; Batt. gives it in his account of this determination. Kh. does not speak of these daily motions; he says simply: \emph{Deinde per argumentum} (that is, here, = logical inference, procedure) \emph{ad hoc negotium proprium, quanto tempore illud transeat, coniectabitur} (then by a reasoning proper to this business it will be inferred in how much time it passes through it). Someone not familiar with the matter would hardly find out what is meant by this; here the clear rules of Batt. put us on the right path: one must divide the said differences between the stations and the anomal. aeq. by the daily motion of the anomaly of the planet\PrNote{2}{56}{These numbers for the daily motion of the planets are found in the following tables (under the heading of the column \emph{Heza} (Anomalia or Argumentum)): Table 9, Saturn = 57′ 8″; Table 11, Jupiter = 54′ 9″; Table 13, Mars = 27′ 42″; Table 16, Venus = 37′ 0″; Table 18, Mercury = 3° 6′ 24″.}, and one then obtains the number of days for which the planet has already been retrograde, or will still remain retrograde.\par
b) Let the planet be \emph{direct}. For this case the rules are incomplete both in Batt. and in Kh., and in the latter unintelligible besides. Two cases must be distinguished here, namely whether the anomal. aeq. is less than the 1st station or greater than the 2nd; in both cases one can ask again how long the planet will still remain direct, and how long it has already been direct. Batt. considers only the first case and asks only the first question; Kh. considers both cases, but asks only one question in each. The complete rule would be the following.\par
\Pg{57}\emph{Case 1}: The \emph{anomal. aeq.} is \emph{less} than the 1st station. If one wants to know how long the planet will still remain direct, one takes the difference between the two and divides it by the daily motion of the anomaly of the planet\PrNote{3}{56}{This case is considered by Batt. at the end of chapter 46 (ed. Nallino, I, 114) and by Kh. at the end of his rule (p. 13): \emph{Quod si non procul a statione prima fuerit} . . . . (but if it is not far from the first station ...).}. Our example above for the planet Saturn belongs to this case: it is, as we have found, direct; the difference between statio I and the anomal. aeq. is 5° 45$\tfrac{1}{2}$′; so it remains direct for another $\dfrac{5^{\circ}\,45\tfrac{1}{2}'}{57'}$ = c. 6 days, then becomes stationary and after that retrograde. — If one wants to know how long the planet has already been direct, one adds the anomal. aeq. to the 1st station\PrNote{1}{57}{Strictly: (360° − Stat. II) + Anomal. aeq.} and divides the sum by 57′; in our case this gives $\dfrac{224^{\circ}\,34\tfrac{1}{2}'}{57'}$ = 236 days; in all, then, it was direct for 242 days.\par
\emph{Case 2}: The \emph{anomal. aeq.} is \emph{greater} than the 2nd station. If one wants to know how long the planet will still remain direct, one subtracts the anomal. aeq. from 360°, adds the 1st station to the remainder, and divides the result by the daily motion of the anomaly of the planet. If one wants to know how long the planet has already been direct, one takes the difference between the anomal. aeq. and the 2nd station and divides it by the daily motion of the anomaly of the planet\PrNote{2}{57}{Batt. does not consider this case at all, and Kh. only the second question of this case, in the passage (p. 13) that begins \emph{Si vero de progrediente scire desideras} (but if you wish to know about a planet moving forward). The text of chapter 46 of Batt. in the edition of 1645, moreover, differs in some places from Nallino's translation and from the Arabic text; it is probable that the latter has omissions that the Arabic text which Plato of Tivoli had before him did not have.}.\par
All this can easily be recognized from the following figure, if we add a few remarks to it.\par
\SuFig{57}
Let \emph{E} be the earth and \emph{H} the centre of the epicycle; \emph{B} and \emph{C} are the stations I and II, at which the retrograde motion begins and ends respectively. According to the theory of Ptol., which Batt. too follows, the retrograde motion does not begin at the point of contact \emph{D} of the tangent from \emph{E} to the epicycle, but at a point \emph{B} so placed that \emph{FB} ∶ \emph{BE} is equal to the ratio of the speed of the centre of the epicycle to that of the planet on the epicycle; if the former ratio (\emph{FB} ∶ \emph{BE}) is greater than the latter, the planet is retrograde, and this takes place on the arc \emph{BC}; on the arc \emph{CAB} it is direct (the short time of standing still being included). But the stations I and II are not constant: they change with the position of the centre of the epicycle \emph{H} on the \emph{deferent}, that is, with the so-called \emph{centrum} of the planet; one must therefore enter the tables of the direct and the retrograde motion with the \emph{centrum} (\emph{aequat.}). On the computation of the stations for any centrum from 0° to 180°, compare Batt.\PrNote{3}{57}{Ed. Nallino, II, 245–247.} and Ptol.\PrNote{4}{57}{Ed. Heiberg, II, 450–494; translation by K. Manitius, II, 267–302.}\par
\Pg{58}The values of the \emph{statio prima} in Kh. agree more with those of Batt. than with those of Ptol., though differences of 1′ to 2′ sometimes occur between Kh. and Batt. The greater deviations in Ptol. come from his taking the \emph{mean centrum} as the argument, whereas the two Arab astronomers take the \emph{centrum aequatum}. The agreement between Batt. and Kh. is certainly not accidental; Batt. undoubtedly knew Kh.'s tables, and probably used them too, even though he never cites them.\par
\ShHead{k15}{Chapter 15. On the declination of the sun}{Chapter 15. On the declination of the sun}{Chapter 15}
\LCen{(Text p. 13, Tables 21–26.)}
There is little to remark about these tables. \emph{Porta} in the title is the translation of the Arabic \emph{bāb} = gate, chapter. The column of Tables 21–26 that contains the declination of the sun is headed \emph{Obliquatio solis} = inclination of the sun (Arab. \emph{mayl al-shams}); then we find added \emph{accedentis} (for \emph{ascendentis}) from 0° to 90° (or 360°–270°), and \emph{recedentis} (for \emph{descendentis}) from 90° to 180° (270°–180°). Kh. gives the \emph{greatest declination}, thus the \emph{obliquity of the ecliptic}, as 23° 51′. The \emph{Sūrya-Siddhānta}\PrNote{1}{58}{Ed. Burgess, p. 201.} has 24°, the authors of the “tested tables” give it as 23° 33′, Ptol. has the value 23° 51′ 20″, Batt. 23° 35′; Kh., then, comes nearest to Ptol.: he merely leaves out the 20″ (see above, p. 33). It should be noted, moreover, that a number of Arab astronomers likewise give the Ptolemaic value as 23° 51′, leaving out the seconds. Kh.'s values differ by at most 2″ from those computed by the formula sin \emph{\Gr{δ}} = sin \emph{l} · sin \emph{e} (where \emph{l} denotes the degrees of the ecliptic counted from the vernal point, thus the longitude of the sun, and \emph{e} the obliquity of the ecliptic). These values of the declination are a fine testimony to the accuracy with which Kh. proceeded in composing his tables.\par
\ShHead{k16}{Chapter 16. On the latitude of the moon}{Chapter 16. On the latitude of the moon}{Chapter 16}
\LCen{(Text p. 14, Tables 21–26 and 19–20.)}
The latitude of the moon is determined by the same formula as the declination of the sun, that is, \emph{sin latit. lunae} = \emph{sin of the argument of latitude} × \emph{sin of the inclination of the orbit of the moon.} By the argument of latitude one understands the distance of the true place of the moon in the ecliptic from the northern node (the dragon's head). This \emph{argument of latitude} is found in the following way.\par
To the true place of the moon one adds the mean longitude of the dragon's head [and subtracts 360° from this sum, when it exceeds this quantity]\PrNote{2}{58}{What stands in square brackets is missing in Kh.}.\par
Batt. has the same rule, but then also the following one, which Kh. leaves out: one subtracts the true place of the dragon's head from the true place of the moon, and so has the argument of latitude\PrNote{3}{58}{Ed. Nallino, I, 76.}.\par
\Pg{59}The latter rule also occurs among the Indians\PrNote{1}{59}{\emph{Sūrya-Siddhānta}, ed. Burgess, p. 228.}, and in this form it holds for the three upper planets too; it is worth noting that Kh. does not give the rule in the Indian form (at least in that of the \emph{Sūrya-Siddhānta}).\par
As the greatest latitude (thus the inclination of the orbit of the moon to the ecliptic) Kh. has, at the argument 90°, the value 4° 30′, while Batt., like Ptol., has 5°. Here Kh. follows the \emph{Sūrya-Siddhānta} (or the tables of the \emph{Shāh}); at least the same value is found in the former\PrNote{2}{59}{Ibid., pp. 188–189.}, but it may also have passed into the later \emph{Siddhāntas}.\par
\emph{Example}: The latitude of the moon is to be determined for noon of 15 Ṣafar of the year 540 AH.\par
\TTab{}{rcl}{\multicolumn{3}{c}{\emph{True place of the moon (see above p. 45):}}\\
319° 2′\PrMark{3} &  & \\
279° 41′ & = & mean longitude of the dragon's head\\
598° 43′ &  & \\
−360° &  & \\
238° 43′ & = & argument of latitude (by the 1st rule)\\
319° 2′ & = & true place of the moon\\
80° 19′ & = & corrected longitude (= true place) of the dragon's head\\
238° 43′ & = & argument of latitude (by the 2nd rule)\\}\PrText{3}{59}{I round the seconds down or up to minutes. [\emph{Translator:} The print calls this note at 319° 2′ and again at 92° 39′.]}
\TTab{}{lr}{\multicolumn{2}{c}{\emph{Mean longitude of the dragon's head (by Tables 19 and 20):}}\\
at the end of the 510th year & 92° 39′\\
for 29 years & 184° 42′\\
for 1 month & 1° 35′\\
for 14 days & 45′\\
sum: & 279° 41′\\
\multicolumn{2}{p{0.9\linewidth}}{360° − 279° 41′ = 80° 19′ = the corrected longitude, since the dragon's head is retrograde.}\\}
With this argument one enters Table 25, and finds there:\par
\TTab{}{lcl}{in the last column, for 238° (7$^{s}$ 28°), the latitudo lunae & = & 3° 48′ 57″\\
difference for 43′ & = & 1′ 46″\\
\emph{latitude} of the moon at the given time: &  & 3° 50′ 43″\\}
According to the remarks that Batt. adds to his rules, but Kh. leaves out, the latitude of the moon in this case is \emph{southern} and \emph{increasing}, that is, the moon is going still further towards the south, which is also indicated by the heading of the last column, \emph{Latitudo lunae recedentis} (latitude of the receding moon).\par
The headings of the first two columns of Tables 21–26, \emph{Computatio minuenda et augmentum examinis et numeri} — \emph{Computatio augenda et diminutio examinis et numeri} (computation to be subtracted, and increase of the equation and of the number — computation to be added, and decrease of the equation and of the number), are not quite clear, but they probably mean: if the argument is less than 180°, which is the case in the 1st column, the equation found (\emph{computatio}) must be subtracted from the mean longitude; if it is greater than 180°, which is the case in the 2nd column, the equation must be added; further, when the argument increases from 0° to 180°, the equation (\emph{examen}) increases too, but when the argument grows from 180° to 360°, the equation decreases again.\par
\ShHead{k17}{\Pg{60}Chapter 17. On the latitude of the planets}{Chapter 17. On the latitude of the planets}{Chapter 17}
\LCen{(Text p. 14, Tables 27–56.)}
The Latin title of this chapter is incorrect: in its first paragraph the chapter deals with the three upper planets, in the second with the two lower ones. The theory of the change of the latitude of the planets is the most difficult and obscure part (book 13) of Ptol., so difficult and obscure that Batt. renounced going into this theory more closely; he gives only the rules by which the latitude of the planets can be found from the tables\PrNote{1}{60}{Batt., ed. Nallino, I, 115–116; II, 140–141.}.\par
But this obscurity has been cleared up in an excellent way by Nallino, after Delambre and others had failed at it, and he has thereby brought the theory of Ptol. nearer to our understanding; he has also tried to give it a mathematical foundation, in which he has likewise succeeded finely. We cannot go into these foundations more closely here, but must refer the reader to Nallino's work\PrNote{2}{60}{Ibid., II, 247–255.}; we shall only mention briefly the main factors on which the latitude of the planets in their various positions depends. The latitude of the \emph{three upper} planets depends, first, on the constant inclination of the plane of the deferent to the ecliptic, and secondly on the variable inclination of the epicycle to the plane of the deferent. The latitude of the \emph{two lower} planets depends, first, on the inclination of the plane of the deferent to the ecliptic, which Ptol. takes to be variable for the lower planets; secondly, on the variable inclination of the diameter apogee–perigee of the epicycle to the plane of the deferent; and thirdly, on the variable inclination to the plane of the ecliptic of the diameter perpendicular to the one just named (for the three upper planets this diameter is always parallel to the plane of the ecliptic). — The only thing we have to object to in Nallino's accounts is that he has not tried to make Ptol.'s unclear figures more vivid by adding perspective figures.\par
If we now compare the rules that Kh. has given for determining the latitude of the planets with those of Batt., we see at once that the former must rest on other theories than the latter; and it is quite understandable that the difficulty of the Ptolemaic account deterred his successors from following the path of the great master and compelled them to use other, simpler methods.\par
\Pg{61}If we now look at the rule of the \emph{Sūrya-Siddhānta}\PrNote{3}{60}{\emph{Transl.} Burgess, \emph{Journal of the American Orient. Soc.}, Vol. VI, p. 228.}, we find no direct agreement with Kh.'s here either; but that both proceeded from similar points of view is nevertheless evident. The rule of the \emph{Sūrya-Siddhānta} says: the sine of the arc (the difference of the true longitude of the planet and the longitude of the node), multiplied by the maximum latitude and divided by the radius (for this position of the planet), gives the latitude for the position (time) concerned. Burgess says in his commentary\PrNote{1}{61}{Ibid., pp. 229–230.} on this rule that it results from the composition of two proportions, of which the one holds only for the moon, while the other is added for the planets, namely:\par
\TTab{}{llcl}{\emph{1st prop.} & \emph{r} ∶ sin dist. from the node & = & greatest latitude ∶ latitude at the dist. \emph{r}\PrMark{2}\\
\emph{2nd prop.} & var. \emph{r} ∶ \emph{r} & = & latitude at the dist. \emph{r} ∶ latitude at the true dist.\\}\PrText{2}{61}{Strictly, the sine should also be taken of the last two terms of the proportion; but since these inclinations are only small in the orbits of the planets, one can put the arcs instead of the sines without great error.}
From the two proportions it follows, by multiplication:\par
\LCen{var. \emph{r} ∶ sin dist. from the node = greatest latitude ∶ latitude at the true dist.,}
so: latitude at the true dist. = $\dfrac{\text{sin dist. from the node} \times \text{greatest latitude}}{\text{var. } r}$.\par
As for the first proportion, it follows from the rule of the four quantities in spherical trigonometry, sin \emph{AB} ∶ sin \emph{AB′} = sin \emph{BC} ∶ sin \emph{B′C′}, which passes into the formula\par
\LCen{$\sin\alpha = \dfrac{\sin B'C'}{\sin AB'}$}
when \emph{AB} becomes = 90°. Applied to our case, \emph{A} is one of the nodes (the points of intersection of the deferent with the ecliptic), \emph{\Gr{α}} = the inclination of the deferent to the ecliptic, \emph{BC} = the maximum latitude, when \emph{AB} = 90°, \emph{B′C′} = the latitude of the planet at its position \emph{B′} on the deferent, and \emph{AB′} = the difference of the true longitude of the planet and the longitude of the node.\par
\SuFig{61a}
The second proportion is in any case only approximately correct; we can derive\Note{The verb is missing in the print.} it from the following figure:\par
\SuFig{61b}
Let \emph{P} be the position of the planet on the epicycle, \emph{A} its projection on the plane of the ecliptic, and \emph{B} the projection of the centre of the epicycle on the same plane; then the angles \emph{HMB} and \emph{PEA} are what in the \emph{Sūrya-Siddhānta} are called the latitude of the planet at the distance \emph{r} (the mean distance \emph{MH}) and the latitude of the planet at the distance \emph{r′} (the variable distance \emph{EP}) respectively. Because of the small inclination of the plane of the epicycle to the ecliptic, the Indians took the two perpendiculars \emph{PA} and \emph{HB} as equal; one then has:\par
\LCen{$\sin HMB = \dfrac{HB}{MH} = \dfrac{HB}{r}$; $\sin PEA = \dfrac{PA}{EP} = \dfrac{PA}{r'}$}
so that $\dfrac{\sin HMB}{\sin PEA} = \dfrac{r'}{r}$, \Pg{62}or, as was remarked above, putting the arcs (angles) instead of the sines:\par
\LCen{$\dfrac{\text{latitude at the mean dist. } r}{\text{latitude at the true dist. } r'} = \dfrac{r'}{r}$,}
and this is the second proportion of the \emph{Sūrya-Siddhānta}.\par
Now the values of the latitude of the planets computed according to Batt. by no means agree with those computed according to the \emph{Sūrya-Siddhānta}; but the latter do not agree with those computed according to Kh. either. We have already remarked above that Kh.'s rule shows no direct agreement with that of the \emph{Sūrya-Siddhānta}; we shall now try to show how far they do agree.\par
We have found that the numbers of the last column of Tables 27–56, which bears the heading \emph{Latitudo secunda}, are obtained by the formula\par
\LCen{sin \emph{lat. sec.} = sin \emph{argum.} × sin \emph{lat. maxim.},}
where the \emph{argumentum} = the true longitude of the planet less the longitude of its node = the distance of the planet from the node, and the \emph{lat. max.} (at the mean distance) = the \emph{lat. secunda} for 90° (for Saturn = 5° according to Kh.); this \emph{lat. secunda}, then, agrees with the numerator of the value for the latitude at the true distance (see p. 61)\PrNote{1}{62}{If one puts “\emph{sin} greatest latitude” instead of “greatest latitude”.}. Now Kh.'s rule says that one must divide the \emph{lat. secunda} by the \emph{lat. prima} to obtain the latitude sought: not by the \emph{lat. prima} that corresponds to the preceding argument (the distance of the planet from the node), but by the one that corresponds to the argument \emph{anomalia aequata} (\emph{elheza examinatum} (!) in the text). If one compares this with the formula given in the \emph{Sūrya-Siddhānta} for the latitude at the true distance, this \emph{lat. prima}, which corresponds to the \emph{anomalia aequata}, would then have to be equal to the variable radius \emph{r′}. The tables of the planets (nos. 27–56), however, do not contain this \emph{r′} in absolute magnitude, but give its ratio to the mean radius \emph{r}; in other words, the numbers of the column \emph{lat. prima} represent the values of \emph{r′} when \emph{r} is taken = 1.\par
How this \emph{r′} was determined we could not find out; but in any case it is wrong that the column of the \emph{lat. prima} is headed with degrees and minutes: \emph{r′}, or rather $\dfrac{r'}{r}$, is a pure number, and so instead of \emph{degrees} and \emph{minutes} it should read \emph{partes} and \emph{minutae}; one then also obtains degrees and minutes again for the quotient of the \emph{lat. sec.} by the \emph{lat. prima}.\par
We shall now give an \emph{example} that follows Kh.'s rules exactly. Let the \emph{latitude} of \emph{Saturn} be determined for the beginning of 15 Ṣafar of the year 540 AH.\par
The \emph{anomalia aequata} (\emph{elheza examinata}) for this moment is = 109° 24$\tfrac{1}{2}$′ (see p. 53); to it belongs, by Table 30, the latitudo prima 1° 15′, or rather 1$^{p}$ 15′ = 1$\tfrac{1}{4}$; the true place of the planet for this moment is = 27° 12′ (see p. 53), and the longitude of the node = 103° 12′ (see p. 64); the two added give 130° 24′; to this argument there corresponds in Table 31 the latitudo secunda 3° 48′ 27″\Note{The print has «3° 48″ 27′», with the signs of the minutes and the seconds exchanged.}; we now have:\par
\LCen{3° 48$\tfrac{1}{2}$′ ∶ 1$^{p}$ 15′ = 228$\tfrac{1}{2}$′ ∶ 1$\tfrac{1}{4}$ = 183′ = 3° 3′ = \emph{the latitude sought.}}
\Pg{63}The computation by Batt.'s rules gives the value 2° 34′; the computation with Batt.'s data, but by Kh.'s rules, gives 2° 28′.\par
Whether the latitude is \emph{northern} or \emph{southern} our text does not say at all, while Batt. (I, 115–116) speaks clearly about it: by his rules it is \emph{southern} for Saturn in our example; further, the planet is \emph{descendens}, that is, going from the ecliptic towards the south, which can also be read directly in our Table 31: the column from which we took the \emph{lat. sec.} is headed \emph{latitudo Saturni recedentis} (the latitude of Saturn receding). — By the rule of our text the argument for the \emph{lat. sec.} is, it seems, counted from the ascending node through the perigee of the deferent of the planet; counted from the same node through the apogee it would be = 360° − 130° 24′ = 229° 36′, a value from which it would be easier to see that the latitude is southern. — The rule given here for determining the \emph{lat. sec.} is, moreover, the same as the one given for determining the latitude of the moon (see above, pp. 58–59).\par
If one compares our rule with those in Ptol. and Batt., which agree fairly closely, one sees that they behave in exactly opposite ways as regards the arguments for the latitude and the proportional numbers: Ptol. determines the latitude number with the \emph{anomalia aequata} as argument, and the proportional number (by which the latitude found must be multiplied) with the true longitude of the planet increased by 50° (for Saturn)\PrNote{1}{63}{Batt. takes the centrum instead of the true longitude.} as argument; Kh., on the other hand, determines the latitude number with the distance of the planet from the ascending node (that is, indirectly with the true longitude), but the proportional number (\emph{latit. prima}) with the \emph{anomalia aequata} as argument. These different conceptions then naturally entail a quite different arrangement of the tables as well; we shall mention only one main difference: for the upper planets Ptol. and Batt. have the maximum of the latitude at the argument 180° and the minimum at 0° (360°); Kh., on the other hand, has the maximum of the \emph{latitudo secunda} at 90° (270°) and the minimum at 0° and 180°.\par
For the \emph{lower} planets the theory of the determination of the \emph{latitude}, and the computation with the help of the tables, are considerably more complicated still in Ptol. and Batt. than for the upper ones; I may be excused from going into it here, and for details I refer the reader to Nallino's edition of Batt.\PrNote{2}{63}{I, 115–116, and II, 249–253.}\par
As an \emph{example} we give the computation of the \emph{latitude} of \emph{Venus} for the beginning of 15 Ṣafar 540 AH by Kh.'s rules and tables.\par
The \emph{anomalia} (\emph{argumentum} in the text) \emph{aequata} of Venus for this moment, computed from Tables 15–17, is = 118° 15′ (see above, p. 54); to it belongs in Table 48 the \emph{latit. prima} = 1$^{p}$ 15′.\par
\TTab{}{lcl}{anomalia aequata & = & 118° 15′\\
longitude of the node & = & 59° 27′\\
Mean longitude of Venus, the same as that of the sun & = & 131° 1′\\
sum: &  & 308° 43′\\}
to which there belongs in Table 46 the \emph{latitud. sec.} 3° 54′.\par
\Pg{64}3° 54′ ∶ 1$^{p}$ 15′ = 234′ ∶ 1.25 = 187′ = 3° 7′ = the \emph{latitude} of \emph{Venus} at the given moment. By the tables of Batt. one finds the latitude = 57′; this great difference suggests that Kh.'s rule is not right. Indeed it is unclear to us why the \emph{anomalia aequata} must be added as well to the sum of the mean longitude and the longitude of the node; if one leaves it out, the argument for the lat. sec. comes out as 190° 28′, and to it belongs in Table 50 the lat. 54$\tfrac{1}{2}$′; the \emph{latitude} is then =\par
\LCen{54.5′ ∶ 1.25 = c. 44′.}
Here too our text says nothing about the kind of latitude; by \emph{Batt.'s} rules it is \emph{northern}.\par
With this we leave this difficult chapter on the latitude of the planets. In our case the question was made harder still by the fact that the Indian astronomical works are not in agreement on this point either: the rule of the \emph{Sūrya-Siddhānta}, which we quoted above, does not agree with that of the \emph{Pañcasiddhāntikā}\PrNote{1}{64}{Ed. G. Thibaut, pp. 95 and 96 of the English translation.}; there, for Saturn and Mercury, the sine of the distance from the node is multiplied by the constant $\tfrac{9}{8}$ (if the commentator is right), whereas in the \emph{Sūrya-Siddhānta} it is multiplied by the variable quantity $\dfrac{\text{greatest latitude}}{r'}$.\par
\ShHead{k18}{Chapter 18. On the apogee and the perigee of the planets}{Chapter 18. On the apogee and the perigee of the planets}{Chapter 18}
\LCen{(Text pp. 14–15.)}
These technical terms are rendered by the translator by \emph{sublimatio} (O and C sometimes have \emph{sullimatio}) and \emph{submissio}. We have already given above (p. 46) the apogees of the planets and of the sun according to Kh., and have also spoken of their deviations from the values of Batt. and of the \emph{Sūrya-Siddhānta}; we add here only that, with regard to the moon, the remark is made that its apogee is movable, and that this motion amounts to 6′ 40″ 18‴ in a day and 16″ 42‴ 27$^{\mathit{IV}}$ in an hour. This motion, which is the cause of the anomalistic month, we do not find mentioned in Batt.; according to the more recent determinations the line of the apsides needs 3231.466$^{d}$ (= c. 9$^{a}$) for a full revolution, which makes a motion of 6′ 41″ in a day; if in the above numbers one compares the hourly motion with the daily one, the latter, if the former is right, would have to be 6′ 40″ 58‴; so 58‴ should probably be read instead of 18‴, a confusion that is easily possible in numbers expressed in Arabic letters; and then Kh.'s data agree excellently with the modern values.\par
\ShHead{k19}{Chapter 19. On the nodes of the planets}{Chapter 19. On the nodes of the planets}{Chapter 19}
\LCen{(Text p. 15.)}
The longitudes of the dragon's head for the individual planets are:\par
\TTab{}{ccccc}{\emph{Saturn} & \emph{Jupiter} & \emph{Mars} & \emph{Venus} & \emph{Mercury}\\
103° 12′ & 82° 1′ & 21° 54′ (44′) & 59° 27′ & 21° 10′.\footnotemark{}\\}\addtocounter{footnote}{-1}\stepcounter{footnote}\footnotetext{The print has «21° 10.», without the sign of the minutes.}
\Pg{65}For the moon he remarks again that its nodes are movable, and that their motion amounts to 3′ 11″ 48‴ a day and 7″ 57‴ an hour; if one multiplies the latter number by 24, one obtains 3′ 10″ 48‴, and so it must read instead of 3′ 11″ 48‴; then it also agrees with Table 20, which, like Batt., has 3′ 11″ for the daily motion of the dragon's head and 8″ for the hourly. That this motion of the nodes is opposite to that of the apsides is not mentioned by Kh. According to the more recent determinations the line of the nodes needs 6798.3355$^{d}$ for a full revolution, which makes a motion of 3′ 10″ 38‴ in a day, so again a very fine agreement. The tables of Batt.\PrNote{1}{65}{Ed. Nallino, II, 19–22.} agree with those of Kh. only up to 4 days; from there on the deviations begin, and they grow to 1′ 14″ in one year and to 34′ 46″ in 30 years.\par
\ShHead{k20}{Chapters 20 and 21. On the daily motion of the moon and of the sun}{Chapters 20 and 21. On the daily motion of the moon and of the sun}{Chapters 20 and 21}
\LCen{(Text pp. 15–16.)}
These two chapters do not stand in the right place here; they should immediately follow chapter 7, “On the mean motion of the planets”, or better be united with it.\par
The mean daily motion of the moon is given as 13° 10′ 34″ 52‴ 48$^{\mathit{IV}}$, the hourly as 32′ 56″ 47‴ 52$^{\mathit{IV}}$; the last two numbers are wrong: it must read 27‴ 12$^{\mathit{IV}}$.\par
The mean daily motion of the sun is given as 59′ 8″, the hourly as 2′ 27″ 50‴ 25$^{\mathit{IV}}$; but the division of 59′ 8″ by 24 gives only 2′ 27″ 50‴, so ten thirds have probably dropped out, or been left out, after 59′ 8″.\par
\Pg{66}If we take as the basis for the motion of the sun the above mean hourly motion of 2′ 27″ 50‴ 25$^{\mathit{IV}}$, we obtain for the mean motion in 365 days 359° 44′ 40″ 50‴. To this mean motion there corresponds a length of the year of 365$^{d}$ 6$^{h}$ 13$^{m}$ 2$^{s}$, about the same quantity as we found above (p. 42), which shows us again that Kh. took the sidereal year as the basis of his tables of the sun and the planets. But this length of the year does not quite correspond to the values found in the Indian \emph{Siddhāntas}\PrNote{2}{65}{Batt., ed. Nallino, I, 206.}: it is c. 25$^{s}$ greater than that given by the \emph{Sūrya-Siddhānta} and the later \emph{Ārya-Siddhānta}, and 53$^{s}$ greater than that given by the \emph{Brahma-Siddhānta}. If, conversely, we start from the length of the year of these \emph{Siddhāntas}, we arrive, for the \emph{Sūrya-Siddhānta} (365$^{d}$ 6$^{h}$ 12$^{m}$ 36.5$^{s}$), at a mean daily motion of 59′ 8″ 10‴ 10$^{\mathit{IV}}$, and for the \emph{Brahma-Siddhānta} (365$^{d}$ 6$^{h}$ 12$^{m}$ 9$^{s}$) at one of 59′ 8″ 10‴ 21$^{\mathit{IV}}$ 22$^{\mathit{V}}$\Note{Recomputed from the year of 365$^{d}$ 6$^{h}$ 12$^{m}$ 9$^{s}$, the daily motion is 59′ 8″ 10‴ 21$^{\mathit{IV}}$ 33$^{\mathit{V}}$ and the hourly motion 2′ 27″ 50‴ 25.9$^{\mathit{IV}}$; the two hourly motions of the text are truncated, not rounded.}; to the former value there corresponds an hourly motion of 2′ 27″ 50‴ 25.4$^{\mathit{IV}}$, to the latter one of 2′ 27″ 50‴ 25.8$^{\mathit{IV}}$. Since Kh. gives the hourly motion as 2′ 27″ 50‴ 25$^{\mathit{IV}}$, the probability is somewhat greater that he followed the \emph{Sūrya-Siddhānta} and the later \emph{Ārya-Siddhānta}; but this question can by no means be decided definitively from the numbers given\PrNote{1}{66}{See also p. 103. [\emph{Translator:} The print has «Kap. 38» (chapter 38); Suter's list of misprints corrects it to p. 103.]}.\par
In a note that only Ms. C contains, the data of Ptol. for the length of the year and for the monthly, daily and hourly mean motion of the sun are given correctly, and so is the path of the sun in a year (of 365 whole days) and in 18 years\PrNote{2}{66}{This statement is faulty in the degrees: instead of 1350 it must read 355.}. As for the length of the year, it is given as 365$^{d}$ 14′ 48″, that is, 365 + $\tfrac{14}{60}$ + $\tfrac{48}{3600}$ days; converted into hours, minutes and seconds this makes 365$^{d}$ 5$^{h}$ 55$^{m}$ 12$^{s}$, that is, the length of Ptol.'s tropical year. — It is curious that nowhere in the whole of Kh.'s work is there a statement of the length of the sidereal year on which it is based.\par
\ShHead{k22}{Chapter 22. On the appearance of the moon on the evening of the 29th day (of the month)}{Chapter 22. On the appearance of the moon on the evening of the 29th day (of the month)}{Chapter 22}
\LCen{(Text pp. 16–17, Table 57$^{a}$.)}
This chapter is one of the most difficult of Arabic astronomy. Al-Bīrūnī says about it in his \emph{Chronology}\PrNote{3}{66}{Ed. Sachau, Arabic text p. 196, English translation p. 176.}: “As for the appearance of the new moon, its exact determination is lengthy and difficult (to explain), and it needs complicated computations and many tables; let it suffice to refer to what is said on this subject in the tables of al-Battānī and of Ḥabash the Reckoner”.\par
Batt. treats this question in chapter 41\PrNote{4}{66}{Ed. Nallino, I, 85–92.}, and G. Schiaparelli and Nallino have commented on it excellently\PrNote{5}{66}{Ibid., I, 265–272.}. I cannot go into this subject more closely here; let it suffice to remark that Kh.'s rule and his table must probably rest on a different basis from Batt.'s account. I bring out only one point that can support this assertion. According to Batt., the first appearance of the lunar crescent depends not only on the difference of the true longitudes of the sun and the moon, but also on the latitude of the moon; he gives (p. 87) the precept that one must add the square of the difference of the true longitudes of the sun and the moon to the square of the latitude of the moon, and one then obtains approximately the square of the distance of the moon from the sun; the correctness of this precept follows at once from the figure beside:\par
\SuFig{66}
\LCen{\emph{MS} ∽ $\sqrt{CS^{2}+MC^{2}}$.}
\Pg{67}But Kh., who does take the latitude of the moon into account too, says (p. 16): “If the latitude of the moon is northern, it is to be added to the difference of the true longitudes of the sun and the moon; if it is southern, it is to be subtracted from that difference.” — How Table 57$^{a}$ is to be used to determine the time of the first visibility of the lunar crescent will best become clear from an example.\par
\emph{Example:} We are to examine whether the lunar crescent became visible on the evening of 29 \emph{Shaʿbān}\PrNote{1}{67}{My reason for choosing this day is that the determination of the visibility of the lunar crescent is really of importance only for this day, for with the end of 29 \emph{Shaʿbān} (at 6 o'clock in the evening) the month of fasting, \emph{Ramaḍān}, begins. The fast, however, does not begin at 6 o'clock, but at the moment when the lunar crescent first becomes visible. This can happen some time before or after 6 o'clock. Since the weather does not always permit the appearance of the lunar crescent to be observed, computation and the tables must be called in to help.} of the year 540 AH.\par
\TTab{}{lr}{\multicolumn{2}{c}{\emph{\emph{Mean longitude of the sun:}}}\\
at the end of the 510th year & = 38° 35′ 45″\\
increase for 29 years & = 49° 2′ 50″\\
increase for 7 months & = 204° 1′ 11″\\
increase for 29 days\footnotemark{} & = 28° 34′ 57″\\
increase for 6 hours & = 14′ 47″\\
 & 320° 29′ 30″\\
apogee of the sun: & 77° 55′\\
\emph{anomaly:} & 242° 34′ 30″\\
\multicolumn{2}{p{0.9\linewidth}}{For this one finds in Table 24 the equation 1° 57′ 35″, which, added to the mean longitude, gives in round numbers 322° 27′ for the \emph{true longitude} of the sun.}\\}\addtocounter{footnote}{-1}\stepcounter{footnote}\footnotetext{Counted as on p. 42, where noon of 15 Ṣafar is 1 month and 14 days after the end of the year, 7 months, 29 days and 6 hours lead to 6 in the evening of 30 Shaʿbān; the evening that ends 29 Shaʿbān would be 7 months, 28 days and 6 hours.}
\TTab{}{lr}{\multicolumn{2}{c}{\emph{\emph{Mean longitude of the moon:}}}\\
at the end of the 510th year & = 40° 56′ 38″\\
increase for 29 years & = 53° 24′ 16″\\
increase for 7 months & = 207° 30′ 20″\\
increase for 29 days & = 22° 6′ 52″\\
increase for 6 hours & = 3° 17′ 39″\\
 & 327° 15′ 45″\\
\multicolumn{2}{c}{\emph{\emph{Anomaly of the moon:}}}\\
at the end of the 510th year & = 61° 52′ 40″\\
increase for 29 years & = 348° 56′ 57″\\
increase for 7 months & = 184° 27′ 14″\\
increase for 29 days & = 18° 53′ 5″\\
increase for 6 hours & = 3° 15′ 58″\\
 & 617° 25′ 54″\\
 & −360°\\
\emph{anomaly:} & 257° 25′ 54″\\
\multicolumn{2}{p{0.9\linewidth}}{For this one finds in Table 24 the equation 4° 48′ 29″, which, added to the mean longitude, gives in round numbers 332° 4′ for the \emph{true longitude} of the moon.}\\}
Difference of the two true longitudes = 9° 37′. We now have to determine the \emph{latitude} of the moon for this time:\par
\TTab{}{lr}{\multicolumn{2}{c}{True longitude of the moon = 332° 4′.}\\
\multicolumn{2}{c}{\emph{Longitude of the dragon's head (by Tables 19 and 20):}}\\
at the end of the 510th year & = 92° 38′ 42″\\
increase for 29 years & = 184° 41′ 57″\\
increase for 7 months & = 10° 58′ 16″\\
increase for 29 days & = 1° 32′ 14″\\
increase for 6 hours & = 48″\\
 & 289° 51′ 57″\\}
\Pg{68}True longitude less the longitude of the dragon's head = 42° 12′\Note{Here Suter takes the sum of Tables 19 and 20 (289° 51′ 57″) itself away from the true longitude of the moon. By his own rule (pp. 55 and 59) the node stands at 360° − 289° 51′ 57″ = 70° 8′, and the argument of latitude is 332° 4′ − 70° 8′ = 261° 56′; the latitude is then about 4° 27′ south (4° 30′ × sin 81° 56′), the distantia definita by the rule of the text about 9° 37′ − 4° 27′ = 5° 10′, less than the 9° 21′ of Table 57$^{a}$, and the crescent would not have been visible that evening.}. This is the \emph{argument} for the \emph{latitude}; to it belongs in Table 22 the \emph{latitude} 3° 1′ 22″; this latitude, added to the difference of the longitudes found before (9° 37′\Note{The print has «9° 37″», with the sign of the seconds.}), since the latitude of the moon is northern, gives in round numbers 12° 38′; this quantity is called the \emph{distantia definita}. One now enters Table 57$^{a}$ with the true longitude of the moon, in the following way: the true longitude is expressed in signs, degrees and minutes, so in our case it is = 11$^{s}$ 2° 4′, and the moon therefore stands in the 2nd degree (of the first face)\PrNote{1}{68}{A sign of the zodiac is divided into three decans (\emph{facies}), each of which comprises 10°.} of Pisces. In our tables the number 9° 21′ corresponds to the column \emph{Pisces} in the row X; but 9° 19′ should rather be taken, since the place of the moon is nearer to 30° of Aquarius than to 10° of Pisces; this, however, makes no difference here. This number (9° 21′) is less than the distance found above; the moon is thus farther from the sun than 9° 21′, and so on this evening the lunar crescent must be visible at 6 o'clock. If the number found in the tables were greater than the distance, the lunar crescent would not become visible on the evening of 29 \emph{Shaʿbān}, and the fast would then begin only on the following evening, that is, on the evening of 1 \emph{Ramaḍān}.\par
The computation given holds for the meridian of \emph{Arin}. In the last paragraph Kh. adds the remark that for a place other than Arin the difference in time must be taken into account and the longitudes of the sun and the moon corrected accordingly.\par
The middle paragraph states how one is to proceed if one wants to know whether or not the lunar crescent will be visible on the morning of the 27th day of the month (thus one day before the conjunction); the procedure is of course analogous to the preceding one.\par
How the numbers of Table 57$^{a}$ were found it was impossible for us to establish. Kh.'s rules also differ considerably from those of the \emph{Sūrya-Siddhānta}\PrNote{2}{68}{\emph{Transl.} Burgess, pp. 365 and 370.} and of the \emph{Pañcasiddhāntikā}\PrNote{3}{68}{Ed. Thibaut, pp. 38–39 of the translation.}; in these two astronomical works one also finds the statement, missing in Kh., that the lunar crescent becomes visible in the west when its distance from the sun amounts to 12 or more equatorial degrees.\par
Table 57$^{b}$ does not belong to this chapter; I have put it here to make use of the little room that 57$^{a}$ leaves free. As the reader will recognize at once, it is a multiplication table for sexagesimal parts, and so needs no further explanation; nor is it mentioned anywhere in the text.\par
\ShHead{k23}{Chapter 23. On finding the sine from the arc and conversely}{Chapter 23. On finding the sine from the arc and conversely}{Chapter 23}
\LCen{(Text pp. 17–18, Tables 58 and 58$^{a}$.)}
On this trigonometrical chapter we have a few remarks to add to what Bjørnbo has already published about the table of sines and cotangents of this work.\PrNote{4}{68}{Al-Chwarizmi’s \emph{Trigonometriske Tavler.} \emph{Af Festskrift til} H. G. Zeuthen, København, 1909.}\par
\Pg{69}Kh. calls the sine of an angle \emph{elgeib elmustewi} = \emph{al-jayb al-mustawī}, and Adelard renders this by \emph{elgeib planum} (he takes most Arabic words as neuters); \emph{planus} is indeed one meaning of \emph{mustawī}, but \emph{rectus} = straight, or set straight upright, would be better here. Adelard, then, did not yet know (about the year 1126) the translation of \emph{jayb} by the Latin \emph{sinus}; on the other hand we see from the Madrid Ms. N that Robert of Chester, who probably carried out the better “ordering” of Adelard's translation between about 1143 and 1150, knew the word \emph{sinus}. We do not know when Gerard of Cremona, who mostly did not date his translations, translated the astronomy of Jābir b. Aflaḥ, in which the word \emph{sinus} occurs, and so we cannot decide whether he or Robert of Chester was the first to use this word; but the probability is greater for the latter.\par
The \emph{versed sine} Adelard calls \emph{elgeib elmankūs} (or \emph{maʿkūs}) = the reversed sine; but he translates \emph{mankūs} wrongly by \emph{diminutum}, confusing it with \emph{manqūṣ}, which means “diminished”, “reduced”, and is pronounced almost the same. This may well be a proof that at that time one learned a language not so much from books as rather in spoken intercourse with people, and therefore in translating relied more on the spoken word than on the written or read one; other wrong spellings of Arabic words may well come from this too.\par
Adelard's wrong translations, \emph{mustawī} by \emph{planus} and \emph{mankūs} by \emph{diminutus}, Robert of Chester did not correct; he too calls the sine \emph{sinus planus} and the versed sine \emph{sinus diminutus}.\par
We must also point out in particular that in the table of sines, in the four columns headed \emph{Semitae numerorum}, Kh. gives the angles of all four quadrants that have the same sine (apart from its sign); thus in the 6th row of numbers:\par
\TTab{}{cccccccc|l}{\emph{Sig.} & \emph{Gr.} & \emph{Sig.} & \emph{Gr.} & \emph{Sig.} & \emph{Gr.} & \emph{Sig.} & \emph{Gr.} & \\
0 & 6 & 5 & 24 & 6 & 6 & 11 & 24 & that is:\\
\multicolumn{2}{c}{6°} & \multicolumn{2}{c}{174°} & \multicolumn{2}{c}{186°} & \multicolumn{2}{c}{354°} & \\}
The sine is given in \emph{partes} (the radius = 60 of these), or, as the text has it, \emph{partitiones}, \emph{dakaicae} = Arab. \emph{daqāʾiq} = minutes, and \emph{theniae} (with the article \emph{eltheniae}) = Arab. \emph{thāniya} = seconds\PrNote{1}{69}{See above, p. 36.}. Thus the sine of 6° = 6$^{p}$ 16′ 18″ = 6 + $\tfrac{16}{60}$ + $\tfrac{18}{60^{2}}$ = 6.27166, which gives, with the radius put = 1, sin 6° = 0.10453 (correct value = 0.104528).\par
Where the tables deviate from those of Batt., we have taken the reading of the manuscripts into the table when the error was only 1″, but the correct value of Batt. when the error was more than 1″, contrary to the procedure of Bjørnbo in the paper named above, who everywhere took the values of C and O, even when they were wrong.\par
\Pg{70}We are of Bjørnbo's opinion that Kh. took his table of sines from the Ptolemaic table of chords by halving the angles and the chords, for he himself mentions the \emph{Almagest} at the end of the chapter; perhaps the rather frequent deviations of 1″ also come from this, one rounding up and the other down in halving odd numbers of seconds. It would not, to be sure, be impossible that the Indian scholar who came to the court of al-Manṣūr about the year 750 brought with him in his \emph{Siddhānta} a table of sines proceeding from degree to degree, which was then reduced from the Indian radius 3438 to the radius 60. But so far we know of no work earlier than the \emph{Siddhānta-Śiromaṇi} of Bhāskara in which the computation of the sine of 1° is taught. It must not go unmentioned, moreover, that a probably somewhat older contemporary of Kh., Yaʿqūb b. Ṭāriq, composed two works, entitled “on the division of the \emph{kardaja}” (that is, of the sine or arc of 3° 45′) and “astronomical tables composed after the \emph{Sindhind}, from degree to degree”.\PrNote{1}{70}{See H. Suter, \emph{Die Mathematiker und Astronomen der Araber}, etc., p. 4.} From this one must, if \Pg{71}these titles are exact, draw the conclusion that tables of sines proceeding from degree to degree already existed before Muḥ. b. Mūsā al-Kh.\par
\SuFig{70}
As for the rules for finding the sine and the versed sine of an angle and conversely, I shall hardly need to add anything to the text. Strange is the remark in paragraph 4, “\emph{ut in sequenti tabula subnotatur}” (as is noted below in the following table), as if another table were needed to find the angle from the sine. We point out here that A. Bjørnbo was of the opinion\PrNote{1}{71}{See the \emph{Festskrift til} H. G. Zeuthen cited above, p. 14, and v. Braunmühl, \emph{Vorlesungen über Geschichte der Trigonometrie}, Leipzig 1900, I, p. 84.} that Kh.'s work might also have contained a table of arc sines, such as occurs in Abū l-Ḥasan ʿAlī of Morocco, who calls it the “table of Kh.”.\par
I add here a figure\Note{The figure stands on p. 70.} that stands at the end of this chapter, but only in Ms. N, and that certainly did not belong to Adelard's autograph.\par
The numbers all round, from I to XII, mean the twelve signs (\emph{signa}) of 30° each; the six XX above the horizontal diameter each designate a third of the radius, thus 20 partes; below the horizontal diameter P. (= partes) should stand instead of Gr. (= gradus); one can then read from the figure: sin I = sin 30° = sin V = sin 150° = sin VII = sin 210° = sin XI = sin 330° = XXX P.; sin (I + II) = sin 60° = sin 120° = sin 240° = sin 300° = XXX P. + XXI P. LVII M. XLI S. = LI P. LVII M. XLI S.; sin (I + II + III) = sin 90° = sin 270° = LI P. LVII M. XLI S. + VIII P. II M. XIX S. = LX P. — It should also be noted that in this figure the lines of the sines are horizontal; the translation of \emph{jayb mustawī} by \emph{sinus planus} would then be easier to understand.\par
\ShHead{k24}{Chapter 24. On finding the latitude of any place}{Chapter 24. On finding the latitude of any place}{Chapter 24}
\LCen{(Text p. 18.)}
First it is stated that, when the sun stands at the beginning of Aries or of Libra (that is, on the equator), its meridian altitude (\emph{H}) is to be subtracted from 90° to obtain the geographical latitude of the place (\emph{\Gr{φ}} = 90° − \emph{H}).\par
If the sun stands in another sign, one subtracts its declination from its meridian altitude when it is northern, or adds it to the meridian altitude when it is southern, and subtracts the result from 90° (\emph{\Gr{φ}} = 90° − (\emph{H} ∓ \emph{\Gr{δ}})).\par
Then the method is given of determining with the astrolabe the altitude of the pole, which is equal to the geographical latitude of the place.\par
Finally the method is treated of determining the altitude of the pole, that is, the geographical latitude, from the greatest and the least altitude of a circumpolar star ($\varphi = h' + \dfrac{h''-h'}{2} = \dfrac{h'+h''}{2}$).\par
The same determinations are also found in Batt.\PrNote{2}{71}{Ed. Nallino, I, 15, 29–30.}\par
\ShHead{k25}{\Pg{72}Chapter 25. The ascensions of the signs of the zodiac in the right sphere}{Chapter 25. The ascensions of the signs of the zodiac in the right sphere}{Chapter 25}
\LCen{(Text pp. 18–19, Tables 59–59$^{b}$.)}
This chapter with the tables that belong to it teaches how to compute the \emph{right ascension} (\emph{a}) of every degree of the ecliptic in the right sphere (that is, at the equator, or, as our tables have it, \emph{secundum terram Arin}, for the land of Arin)\PrNote{1}{72}{\emph{Arin} (\emph{Azin}, today \emph{Ujjain}, see above p. 33) was placed on the equator by the older Arab astronomers and regarded as the middle of the inhabited half of the earth.}. This is done by the same formula as in Batt., namely\par
\LCen{$\sin a = \dfrac{\sin\delta\cdot\cos\varepsilon}{\cos\delta\cdot\sin\varepsilon}\cdot r$.}
Since Batt., like Kh., does know the tangents and cotangents, but has tables of them only for the radius (gnomon) 12, they do not use the simpler formula sin \emph{a} = tg \emph{\Gr{δ}} · cot \emph{\Gr{ε}}, which corresponds to the formula $\sin a = \dfrac{\mathrm{tg}\,b}{\mathrm{tg}\,B}$ of the right-angled spherical triangle. In our case the angle \emph{B} is the obliquity (\emph{\Gr{ε}}) of the ecliptic, \emph{c} a given arc of the ecliptic, \emph{b} the declination (\emph{\Gr{δ}}) of the point \emph{A} of the ecliptic, and \emph{a} the corresponding arc of the equator, that is, the \emph{right ascension} of the point \emph{A}; the above formula therefore reads in our case:\par
\SuFig{72}
\LCen{$\sin a = \dfrac{\mathrm{tg}\,\delta}{\mathrm{tg}\,\varepsilon} = \mathrm{tg}\,\delta\cdot\cot\varepsilon = \dfrac{\sin\delta\cdot\cos\varepsilon}{\cos\delta\cdot\sin\varepsilon}$.}
The Arab mathematicians still had to multiply this expression by \emph{r} = 60$^{p}$, because their trigonometric functions were computed for this radius. We give an \emph{example}.\par
What right ascension corresponds to the arc 25° of Aries? For this case we must first look up in Table 21 the declination (obliquatio) \emph{\Gr{δ}} of the sun for the 25th degree of Aries; it is 9° 50′ 21″; Kh. takes the obliquity of the ecliptic as 23° 51′; the computation by the formula sin \emph{a} = tg \emph{\Gr{δ}} · cot \emph{\Gr{ε}} gives (computed with five-place logarithms) the value 23° 5′ 50″ for \emph{a}; our Table 59 has, at 25° of longitude (in the section \emph{Horoscopus arietis}), the number 113° 5′ 49″; since Kh., like Batt. in the corresponding tables\PrNote{2}{72}{Ed. Nallino, II, 61–64.}, counts the right ascension from 0° of Capricorn instead of from 0° of Aries, one must subtract 3 signs = 90°, and so obtains \emph{a} = 23° 5′ 49″.\PrNote{3}{72}{In six tests we have not met an error greater than 1″–2″.} — Batt.'s values naturally differ from Kh.'s, since he takes the obliquity of the ecliptic = 23° 35′; Batt. also contents himself with degrees and minutes: in our example he has a right ascension of 113° 8′ (= 23° 8′).\par
\Pg{73}That some Arab astronomers count the right ascension from 0° of Capricorn has its reason in this, that this right ascension, increased by 90°, then gives precisely the degree of the equator that rises at the same time as the degree of the ecliptic in question culminates; and this was important to know for astrological purposes. In our example, then, the point of the equator with the right ascension 113° 5′ 49″ rises at the same time as the point of the ecliptic with the longitude 25° culminates.\PrNote{1}{73}{We should say: the point of the ecliptic with the longitude 25° rises at the same time as the point of the equator with the right ascension 23° 5′ 49″.}\par
Kh. does not yet use the expression “sine of the complement” (that is, cosine), as Batt. does; he says: “subtract the arc from 90° and look up the sine of the difference.” The concept of a special function, then, was not yet as far developed in Kh. as in Batt.\par
The explanation of the tables agrees almost throughout with that in Batt.\PrNote{2}{73}{Ed. Nallino, I, 13–14.} We still have to mention some errors in our tables. The right ascensions of the first three degrees of Cancer (Table 59$^{a}$) do not agree in the seconds with those of Capricorn, although they should be the same increased by 180°; our computation even gives deviations in the minutes in part. These may also come from errors in the declinations, for at longitudes that differ by not more than 1°–2° from 90° or 270°, a difference of 1″ in the declination causes one of 1$\tfrac{1}{2}$′ to 2$\tfrac{1}{2}$′ in the right ascension: if, for example, one takes the declination at 89° or 271° as 23° 50′ 46″ instead of the 23° 50′ 47″ of the table, the right ascension of 1° of Capricorn becomes = 1° 5′ 55″ instead of 1° 3′ 30″. By our computations the following values result for the right ascensions of the first three degrees of Capricorn and of Cancer, if one takes the declinations as they are given in Tables 23 and 24:\par
\TTab{}{rr}{\emph{Capricorn:} & \emph{Cancer:}\\
1° 3′ 30″ & 181° 3′ 30″\\
2° 10′ 34″ & 182° 10′ 34″\\
3° 16′ 48″ & 183° 16′ 48″\\}
Of these values only the one for 3° of Cancer agrees, to 1″, with the one given in Table 59$^{a}$.\par
\ShHead{k26}{Chapters 26 and 26$^{a}$. With how many degrees (of the equator) each sign of the zodiac rises at any place}{Chapters 26 and 26a. With how many degrees (of the equator) each sign of the zodiac rises at any place}{Chapters 26 and 26a}
\LCen{(Text pp. 20 and 21, Tables 59–59$^{b}$.)}
For places that have a given latitude, and so do not lie on the equator, our work has no special tables for determining the ascensions: first, probably, because the number of tables would grow very large if one wanted to take many latitudes into account, and secondly perhaps also because these so-called oblique ascensions (\emph{ascensiones obliquae}) can be derived from the right ones in a fairly simple way. Batt. has such tables for the latitudes \Pg{74}of \emph{Mecca}, \emph{Baghdad}, \emph{Ḥarrān} and \emph{al-Raqqa}, and then also generally for all places whose day lengths amount to 13$^{h}$ to 16$^{h}$, at intervals of 15$^{m}$.\PrNote{1}{74}{Ibid., II, 65–71.}\par
Batt. gives two ways of determining the oblique ascensions for any place\PrNote{2}{74}{Ibid., II, 27 and 187–189.}; the second, which Kh. too follows in part, is the following:\par
\LCen{\emph{Ascensio obliqua} for the latitude \emph{\Gr{φ}} = \emph{ascensio recta} ∓ arc sin (tg \emph{\Gr{φ}} · tg \emph{\Gr{δ}}),}
where \emph{\Gr{δ}} is the declination of the point of the ecliptic whose \emph{ascensio obliqua} is sought. This formula follows from the following figure, from which Ptol. too derives it by means of the theorem of Menelaus\PrNote{3}{74}{Ed. Heiberg, I, 121 ff.; translation by K. Manitius, I, 83–85.}: let \emph{HT} be the horizon, \emph{AQ} the equator, \emph{EK} the ecliptic, ♈ the vernal point, \emph{P} the north pole of the equator and \emph{PN} the circle of declination of the rising point \emph{L} of the ecliptic; then ♈\emph{N} is the right ascension and ♈\emph{D} the oblique ascension of the point \emph{L} of the ecliptic, and \emph{DN} is the so-called \emph{ascensional difference}. Now\par
\SuFig{74}
\LCen{♈\emph{D} = ♈\emph{N} − \emph{DN},}
but \emph{DN} follows from the right-angled spherical triangle \emph{DNL} in the following way: \emph{LN} is the declination \emph{\Gr{δ}} of the point \emph{L}, and ∠ \emph{D} = arc \emph{AH} = 90° − \emph{\Gr{φ}}; by the formula given above ($\sin a = \dfrac{\mathrm{tg}\,b}{\mathrm{tg}\,B}$), then,\par
\LCen{$\sin DN = \dfrac{\mathrm{tg}\,LN}{\mathrm{tg}\,D} = \dfrac{\mathrm{tg}\,\delta}{\mathrm{tg}\,(90-\varphi)} = \mathrm{tg}\,\delta\cdot\mathrm{tg}\,\varphi$,}
so that ♈\emph{D} = ♈\emph{N} − arc sin (tg \emph{\Gr{δ}} · tg \emph{\Gr{φ}}), or: \emph{ascensio obliqua} = \emph{ascensio recta} − arc sin (tg \emph{\Gr{δ}} · tg \emph{\Gr{φ}}). If the declination \emph{\Gr{δ}} of the point \emph{L} is southern, the arc whose sine is tg \emph{\Gr{δ}} · tg \emph{\Gr{φ}} must be added to the \emph{ascensio recta}.\par
\Pg{75}Batt. again uses the formula in the form $\sin DN = \dfrac{\sin\varphi\cdot\sin\delta}{\cos\varphi\cdot\cos\delta}$, whereas Kh., curiously, determines tg \emph{\Gr{φ}} with the help of the gnomon, or takes it from the table of shadows (the table of cotangents)\PrNote{4}{74}{The shadows, especially the equinoctial shadow (= tg \emph{\Gr{φ}}), occur already in the \emph{Sūrya-Siddhānta}, though it has no table of them: each time the sine is divided by the cosine, or the shadow is determined separately for each case with the help of the gnomon.}; but he does not multiply this tg \emph{\Gr{φ}} by tg \emph{\Gr{δ}}, but, in the various cases, by certain factors whose origin is not really clear and which also give only approximate results. Kh. first gives the rule for determining the \emph{ascensio obliqua} for the whole sign of Aries; he says: multiply the noon shadow of the sun, when it is in the 1st degree of Aries (really the 0th), by 114 and divide the product by 115, and you have (in degrees) what must be subtracted from, or added to, the right ascension to obtain the \emph{ascensio obliqua}. We give below the computation for \emph{al-Raqqa} (geogr. latitude = 36°) by this rule:\par
\LCen{cot 54° = tg 36° = 8$^{p}$ 44′ (by Table 60); 8$^{p}$ 44′ · $\tfrac{114}{115}$ = 8$^{p}$ 39′;}
Kh. puts this = 8° 39′ and subtracts it from the right ascension of 30° of Aries, which by Table 59 is = 117° 50′ − 90° = 27° 50′; this gives the \emph{ascensio obliqua} of the sign of Aries for \emph{al-Raqqa} = 19° 11′. By the tables of Batt. one obtains 19° 21′; Ptol. (l. c.) has 19° 12′, since he takes about the same obliquity of the ecliptic as Kh. If one computes \emph{DN} by Batt.'s formula, but with Kh.'s values, one obtains 8° 37$\tfrac{1}{2}$′; the factor $\tfrac{114}{115}$ is therefore a little too large.\par
If one were to compute sin \emph{DN} entirely with Kh.'s table of cotangents, one would first find in Table 21 the declination of 30° of Aries = 11° 39′ 50″ = 11° 40′, to which belongs in Table 60 the tangent 2$^{p}$ 28′, and one would then have sin \emph{DN} = 8$^{p}$ 44′ · 2$^{p}$ 28′; but since the tangents are computed for the gnomon 12 and the sines for the radius 60, this must be divided by 144 and multiplied by 60, which gives:\par
\LCen{$\sin DN = \dfrac{8^{p}\,44'\cdot 2^{p}\,28'\cdot 60}{144} = 8^{p}\,44'\cdot\dfrac{148}{144} = 8^{p}\,59'$;}
to this sine there belongs in Table 58 the angle 8° 37′. To obtain the sine, then, one must multiply 8$^{p}$ 44′ by the factor $\tfrac{148}{144}$; to obtain the angle at once, Kh. multiplies 8$^{p}$ 44′ by the factor $\tfrac{114}{115}$; whether and how this was obtained from the former can hardly be found out; in our view it was found empirically.\par
If one wants the ascensional difference for only a certain part of the sign, one simply takes the corresponding part of the factor, for example, for 15°, only $\tfrac{57}{115}$; this then gives the value 4° 19$\tfrac{1}{2}$′ for the arc \emph{DN}, and so the value 9° 26$\tfrac{1}{2}$′ for the \emph{ascensio obliqua} of 15° of Aries (Batt. has 9° 28′).\par
For the sign of Taurus Kh. has the factor $\tfrac{113}{116}$; there is certainly an error here: the ascensional difference becomes too great; a better value would be $\tfrac{103}{126}$. — For the sign of Gemini Kh. gives the factor $\tfrac{1}{3}$, which is fairly good: with this factor one obtains for the \emph{ascensio obliqua} of this sign the value 29° 21′, while Batt. has 29° 17′. — In the \emph{Sūrya-Siddhānta} we find nothing of these factors, but in verses 60 and 61 of chapter 2\PrNote{1}{75}{\emph{Transl.} Burgess, pp. 232–233. The same rule is also found in the \emph{Pañcasiddhāntikā}, ed. G. Thibaut, p. 27 of the translation.} the rule\par
\LCen{$\sin\text{ascens.-diff.} = \dfrac{\sin\delta\cdot\mathrm{tg}\,\varphi\cdot 60}{12\cdot\cos\delta}$,}
which agrees with Batt.'s formula given above.\par
\Pg{76}The same factor that is used for Aries also gives the ascensional difference for Pisces, Virgo and Libra; the factor for Taurus also that for Aquarius, Leo and Scorpio; and the factor for Gemini also that for Capricorn, Cancer and Sagittarius. For Virgo, Libra, Leo, Scorpio, Cancer and Sagittarius, however, the ascensional difference must be added to the right ascension.\par
In Ms. O there is (in our text p. 21) a second rule for determining the \emph{ascensio obliqua}, which I have designated chapter 26$^{a}$, since it belongs to chapter 26 but is inserted at a later place. It agrees with the first in saying that one first determines tg \emph{\Gr{φ}} (the equinoctial shadow); but then it does not multiply this by the factors named above, but refers to a table \emph{differentiarum} (of differences), which is missing, however, in O as well as in C and N, and in which one would find for any degree of the ecliptic the quantity by which tg \emph{\Gr{φ}} must be multiplied to obtain the sine of the ascensional difference; this table must therefore have contained the values of tg \emph{\Gr{δ}} · $\tfrac{60}{144}$ for all the degrees of the ecliptic, and it would in any case have given more exact values than one obtains with the factors above.\par
\ShHead{k27}{Chapter 27. Determination of the size of the seasonal hour\PrNote{1}{76}{As is well known, the Greeks, and then the Arabs too, distinguished seasonal and equinoctial hours; the former were the twelfth part of the day arc, and so unequal according to the geographical latitude and the season; the latter are our present equal hours.} of any day for any place}{Chapter 27. Determination of the size of the seasonal hour of any day for any place}{Chapter 27}
\LCen{(Text pp. 20–21.)}
For this our work has the short rule: “Divide the day arc of the sun by 12, and you have what is sought.” This, to be sure, is only the length of a seasonal hour in degrees; to convert it into time one has, as is well known, the relations 15° = 1$^{h}$, 15′ = 1$^{m}$, 15″ = 1$^{s}$. But how the day arc is to be determined our tables give no information.\PrNote{2}{76}{See Batt., ed. Nallino, I, 28–29.}\par
\ShHead{k28}{Chapters 28–28$^{b}$. How the two shadows are determined from the altitude of the sun, and conversely\PrNote{3}{76}{These chapters, and the table, are missing in N.}}{Chapters 28\9040\02328b. How the two shadows are determined from the altitude of the sun, and conversely}{Chapters 28}
\LCen{(Text pp. 21–22, Table 60.)}
Bjørnbo too has already spoken about this chapter in the paper cited above (p. 68). The radius (\emph{gnomon}) is thus taken = 12$^{p}$; as is well known, it was only Ḥabash\PrNote{4}{76}{See \emph{Abhandlgn. z. Gesch. d. mathem. Wissensch.} X, 1900, p. 12.}, a contemporary of Batt., who computed the cotangents for the radius 60, and this probably after the appearance of Batt.'s tables, since otherwise Batt. would surely have used these tables.\par
\Pg{77}Kh. calls the cotangent \emph{al-ẓill al-mustawī} = the plane or straight shadow, and the tangent \emph{al-ẓill al-mankūs} (or \emph{maʿkūs}) = the reversed shadow. Better are the expressions that Batt. uses, namely \emph{al-ẓill al-mabsūṭ} = the spread-out, plane shadow, and \emph{al-ẓill al-muntaṣib} or \emph{al-qāʾim} = the erect, vertical shadow; they are also called the \emph{second} and the \emph{first} shadow respectively.\par
Like Batt.\PrNote{1}{77}{Ed. Nallino, I, 22–23 and 180–182.}, Kh. too teaches how to compute the tangent and the cotangent from the sine and the cosine, and so uses the formulas\par
\LCen{$\cot\alpha = \dfrac{\cos\alpha}{\sin\alpha}\cdot 12$ and $\mathrm{tg}\,\alpha = \dfrac{\sin\alpha}{\cos\alpha}\cdot 12$.}
For determining the altitude of the sun \emph{\Gr{α}} from the cotangent the following formula is given:\par
\LCen{$\sin(90-\alpha) = \dfrac{\cot\alpha\cdot 60}{\sqrt{12^{2}+\cot^{2}\alpha}}$,}
that is, our present formula $\cos\alpha = \dfrac{\cot\alpha}{\sqrt{1+\cot^{2}\alpha}}$.\par
Batt. also gives the formulas $\sin\alpha = \dfrac{1}{\sqrt{1+\cot^{2}\alpha}}$, $\sin\alpha = \dfrac{\mathrm{tg}\,\alpha}{\sqrt{1+\mathrm{tg}^{2}\alpha}}$, $\cos\alpha = \dfrac{1}{\sqrt{1+\mathrm{tg}^{2}\alpha}}$, which are missing in Kh.\par
At the end Kh., as Batt. does too, refers to the table of cotangents, from which one can determine the shadow directly from the altitude and conversely.\par
We find, then, the first table of cotangents in Kh., and not only in Batt. or Ḥabash. But, contrary to Bjørnbo\PrNote{2}{77}{\emph{Al-Chwarizmi’s Trigonometriske Tavler}, pp. 16–17.}, we refrain from drawing further conclusions from this; for it is by no means impossible, indeed not even improbable, that this table of cotangents was not in Kh.'s original work but was taken into his recension only by Maslama, who, after all, also composed an abridgement of Batt.'s tables: the rules of the text are very similar to those of Batt., only somewhat more briefly put. — As for the numerical values that we have taken into the table, the same holds here as we said above (p. 69) in discussing the table of sines.\par
\Pg{78}We come here to a statement of Bjørnbo's in the paper cited; he says, p. 17: “Abū l-Wafāʾ finally took the last and greatest step. He threw both the Greek division into sixty and the Indian division into twelve overboard, put the radius = 1, made, without changing the names, the plane shadow into what we understand by cotangent and the erect shadow into what we understand by tangent, and with this concluded the history of the development of the two functions.” In our view this goes somewhat too far. Even though Abū l-Wafāʾ says in one place of his Almagest: “from this it is clear that, if one takes the radius = 1, the ratio of the sine to the cosine is equal to the tangent, and the ratio of the cosine to the sine equal to the cotangent”\PrNote{1}{78}{See Carra de Vaux, \emph{L’Almageste d’Aboul-Wéfa}, in the \emph{Journal asiatique}, Série 8, T. XIX, p. 420.}, it is nevertheless as good as certain that neither he himself nor any of his successors carried out this simplification in practice. Carra de Vaux, to be sure, says that Abū l-Wafāʾ set up a table of the tangent and the cotangent both for the radius 1 and for the radius 60; but this is not quite established, and the tables have unfortunately been lost; and even if such tables did once exist, they were certainly never used again afterwards.\par
\ShHead{k29}{Chapter 29. On \emph{elbuht} and how to find it}{Chapter 29. On elbuht and how to find it}{Chapter 29}
\LCen{(Text p. 22, Tables 61–66.)}
By \emph{al-buht} the Arab and especially the Persian\PrNote{2}{78}{Ulugh Beg uses the expression in his tables.} astronomers understood the true, or unequal, motion of the sun, the moon and the planets in a day; the word comes from the Indian \emph{bhukti}, which literally means “enjoyment, pleasure”\PrNote{3}{78}{\emph{Sūrya-Siddhānta}, transl. Burgess, p. 158: “\emph{When a planet has} enjoyed \emph{the whole troop of asterisms, it has made a complete revolution.}”}, and which became \emph{buht} in Persian and was so taken over by the Arabs\PrNote{4}{78}{Batt. does not know the word, or does not use it; see I, XLIII and II, 324.}.\par
As is well known, the motion of the planets is non-uniform, faster at the perigee than at the apogee; we therefore find the greatest true motion at 180° of anomaly and the least at 0°. Our Tables 61–66 are therefore easy to understand: the column headed \emph{semitae numerorum} contains the anomalies from 0° to 180° (or 360° to 180°), the second column the true motion of the sun in an hour, the third column that of the moon in an hour\PrNote{5}{78}{For the five planets the corresponding tables are missing, as they are in Batt.; for the sun and the moon the latter gives them only for anomalies at intervals of 6°; see II, 88.}. For the sun the minimum of the motion is 2′ 22″ and the maximum 2′ 34″; for the moon, on the other hand, 30′ 12″ and 35′ 40″ respectively; Batt. (l. c.) has the values 2′ 23″ and 2′ 33″ for the sun, 30′ 18″ and 36′ 4″ for the moon.\par
\ShHead{k30}{Chapters 30 and 30$^{a}$. On the apparent diameters of the sun and the moon}{Chapters 30 and 30a. On the apparent diameters of the sun and the moon}{Chapters 30 and 30a}
\LCen{(Text pp. 22–23, Tables 61–66.)}
\Pg{79}The apparent diameters of the sun and the moon Kh. calls \emph{quantitas rotae solis} and \emph{rotae lunae} (the size of the wheel of the sun, of the moon). These diameters naturally change with the distance of these heavenly bodies from the earth. While Batt. contents himself with giving the maximum, the mean and the minimum size of these diameters\PrNote{6}{78}{Ed. Nallino, I, 58.}, Kh. takes the trouble to determine these sizes for every degree of the anomaly from 0° to 180°. In columns 4 and 5 of Tables 61–66 he gives the apparent semidiameters (\emph{dimidium rotae solis vel lunae}) of the sun and the moon for the various anomalies. Here again constant factors occur, by which he multiplies the true \emph{daily} motions of the sun and the moon to obtain the apparent diameters: the factor for the sun is = 33′ = $\tfrac{33}{60}$ = $\tfrac{11}{20}$, that for the moon = 2′ 25″\PrNote{1}{79}{The text has, wrongly, 2′ 16″.} = 2$\tfrac{25}{60}$ ∶ 60 = $\tfrac{145}{3600}$ = $\tfrac{29}{720}$. Batt.\PrNote{2}{79}{Ibid., I, 97.} gives a similar rule for computing the diameter of the moon: he says that one must multiply the true \emph{hourly} motion of the moon by 5$\tfrac{7}{8}$ and divide by 6 (that is, multiply by $\tfrac{47}{48}$) to obtain the apparent diameter of the moon; if we reduce Kh.'s factor to the \emph{hourly} true motion, it becomes = $\tfrac{29}{30}$, and the difference of the two factors is = $\tfrac{1}{80}$. Let us give an \emph{example} each for the sun and for the moon.\par
The daily true motion of the sun for 90° of anomaly is, by Table 63, = 2′ 28″ · 24; this, multiplied by $\tfrac{11}{20}$, gives 32′ 33$\tfrac{1}{2}$″ for the diameter of the sun, and so 16′ 16$\tfrac{3}{4}$″ for the semidiameter; the table has 16′ 17″\PrNote{3}{79}{For other values of the anomaly, to be sure, the computation does not always agree so well.}.\par
The daily true motion of the moon for 90° of anomaly is, by the same table, 32′ 56″ · 24; this, multiplied by $\tfrac{29}{720}$, gives 31′ 50″ for the diameter of the moon, and so 15′ 55″ for the semidiameter; the table has 15′ 58″.\par
One will not always find the correct value of the daily true motion of the sun and the moon, moreover, by multiplying the hourly one by 24, for the latter values are rounded in the tables partly down and partly up, and multiplication by 24 makes the error that many times greater. The text therefore also remarks that one finds the daily motion by determining the true place of the heavenly body for noon of a given day and likewise for noon of the following day: the difference of the two places is the \emph{buht} of this heavenly body.\par
The rules of Kh. named above for determining the apparent diameters of the sun and the moon seem to have been taken from the Indian works. The \emph{Sūrya-Siddhānta}, to be sure, does not contain them in this form, and its values for the mean diameters of the sun and the moon (32′ 25″ and 32′ respectively)\PrNote{4}{79}{Transl. Burgess, pp. 269–272.} do not quite agree with those of Kh. (32′ 34″ and 31′ 50″), though the differences are small. But al-Bīrūnī has a passage in his work on India\PrNote{5}{79}{\emph{Alberuni's India}, English edition by E. C. Sachau, London 1888 and 1910, II, 79 (Arabic text, London 1887, p. 241).} which proves to us that Kh. relied on Indian sources on this point: he says that the method of computing the apparent diameters of the sun and the moon contained in the \emph{Khaṇḍakhādyaka}\PrNote{6}{79}{A work that Brahmagupta wrote after his \emph{Siddhānta}, built on somewhat different principles.} of Brahmagupta is the same as the one found in the tables of Kh. Indeed the Arabs knew early a translation of this work under the name \emph{al-Arkand}, which was later improved by al-Bīrūnī himself, as he states in the list of his writings. There is thus probably no doubt that Kh. knew and used this work of Brahmagupta too. (See further below, the end of chapter 33.)\par
\Pg{80}Interesting is the Latin word \emph{stupor}, by which Adelard renders the Persian \emph{buht}; we can probably translate it best by “stopping”, “halting” (in the motion), for when the heavenly body goes now faster, now slower, it stops, as it were, now and then in its motion\PrNote{1}{80}{Compare Ovid's \emph{stupuit Ixionis orbis} (the wheel of Ixion stood still), or also \emph{stupuerunt verba palato} (the words stuck to the palate) (Georges' Latin dictionary).}; for the planets, to be sure, this expression fits better than for the sun and the moon.\par
I shall speak of the meaning of the 6th and 7th columns of Tables 61–66, which are headed \emph{primum dimidium rotae draconis} and \emph{secundum dimidium rotae draconis} (first and second half of the wheel of the dragon), at the end of chapter 33.\par
\ChHead{K17-2}{The tables of the equation of days (the equation of time)}{The tables of the equation of days (the equation of time)}{The tables of the …}
\LCen{(Tables 67 and 68.)}
The text of the present work seems to be defective, especially towards the end: for these tables (67 and 68), for example, there is no explanatory chapter in the text. The tables correspond to the columns of Batt.\PrNote{2}{80}{Ed. Nallino, II, pp. 61–64.} headed \emph{Aequatio nychthemerōn}, except that Batt.'s tables begin with the 1st degree of Capricorn, Kh.'s with the 1st degree of Aries. A further difference is that Batt. gives the \emph{equation of time} (that is, the difference between \emph{true} and \emph{mean} time) in degrees and minutes, Kh., on the other hand, in minutes and seconds of time. But they agree in taking the equation of time as zero when true time is furthest behind mean time; at all other times, then, true time must be ahead of mean time, that is, the \emph{equation of time} that the table gives must always be \emph{subtracted}\PrNote{3}{80}{See for this Batt., ed. Nallino, I, pp. 221–222 (after Schiaparelli).}.\par
\emph{Example:} The equation of time is \emph{zero} when the sun stands in the 22nd degree of Aquarius (Batt. has zero at the 18th and 19th degree, and 0° 1′ at the 22nd); at this position of the sun, then, the Arab astronomers took true time to be equal to mean time. When the sun stands in the 9th to 10th degree of Scorpio, the equation of time reaches its \emph{maximum}, 34$^{m}$ 28$^{s}$, that is, true time is ahead of mean time by 34$^{m}$ 28$^{s}$ (Batt. has 7° 54′ = 31$^{m}$ 36$^{s}$). If we compare these values with the present ones, the Arab equation of time zero corresponds to our equation of time of + 14$^{m}$ 31$^{s}$ on 12 Feb., and the Arab equation of time of 34$^{m}$ 28$^{s}$ to our equation of time of − 16$^{m}$ 18$^{s}$ on 18 Nov.; the difference of the two is 30$^{m}$ 49$^{s}$, so that Batt.'s value is nearer the truth than Kh.'s.\par
\Pg{81}Whom Kh. followed in this question we cannot decide; the maximum of the equation of time in Kh. agrees better with that in Ptol. (33$^{m}$ 30$^{s}$) than with that in Batt. In the \emph{Sūrya-Siddhānta} we have found no values of the equation of time\PrNote{4}{80}{See \emph{Sūrya-Siddhānta}, transl. Burgess, pp. 220–221.}. — These tables of the equation of time are mentioned at the end of the following chapter, where the conversion of equinoctial hours into unequal hours and conversely is dealt with.\par
\ShHead{k31}{Chapter 31. On the conjunction and the opposition of the sun and the moon}{Chapter 31. On the conjunction and the opposition of the sun and the moon}{Chapter 31}
\LCen{(Text pp. 23–25, Tables 69–72.)}
With the help of these tables, according to the rules of the text, the times of the conjunctions and oppositions of the sun and the moon are to be determined. On p. 25 of the text we find the remark: \emph{Haec autem omnia pro situ Cordubae dicta sunt} (all this, however, has been said for the situation of Córdoba). This proves that Maslama al-Majrīṭī either added these tables of his own accord or recomputed them from those of Kh. for the meridian of Córdoba. Tables arranged quite similarly, but differing somewhat in their numerical values, are found in Batt.\PrNote{1}{81}{Ed. Nallino, II, 306–307.}; but they contain only the \emph{anni collecti}, and the \emph{anni plani} (\emph{singuli}) and the \emph{menses} are missing; Nallino has rightly counted them among the spurious tables. For the meridian of \emph{al-Raqqa} Batt. set up tables of the syzygies in Roman years\PrNote{2}{81}{Ibid., II, 84–86.}, which are arranged on the same principle as ours, except that the \emph{anni collecti} proceed by 24 years instead of 30; and they begin with 1 \emph{Ādhār} 879 of the Seleucid era = 1 March 568 AD.\par
The determination of a \emph{conjunction} or an \emph{opposition} of the sun and the moon rests, of course, in the first place on the computation of the true longitudes of these heavenly bodies for the moment in question. If one finds these longitudes equal, the two bodies are then in conjunction; if they differ by 180°, they are in opposition. If they do not quite agree, one can infer from the difference of the longitudes and from the true hourly motions of the two bodies the time that is still needed until they come into true conjunction or opposition. The justification of this correction is set out by Batt.\PrNote{3}{81}{Ibid., I, 93–94; see also the explanations of Schiaparelli, I, 273–274.} in a rather complicated way, but he also gives a simpler account\PrNote{4}{81}{Ibid., I, 94, ll. 26–34.}, which agrees with that of Ptol.\PrNote{5}{81}{Ed. Heiberg, I, 472–475; translation by K. Manitius, I, 342–349.} and which Kh. too follows. — Both the construction of the tables and the computation of the conjunctions and oppositions with their help are far simpler in the Muslim reckoning than in the Seleucid or the Julian, because the conjunctions fall on the last or the second-to-last day of the month, and the oppositions always in its middle.\par
\Pg{82}The principle on which the arrangement of the tables, and especially of the 3rd column, headed \emph{Dies et horae} or only \emph{Horae}, rests is to determine the time needed from a given moment, or from a given position of the heavenly bodies (\emph{radix}), to the conjunction sought, that is, until the two bodies have the same longitude. Thus in Table 69, for example, in the column headed \emph{Dies et horae}, the number 29$^{d}$ 0$^{h}$ 14$^{m}$ 46$^{s}$, which corresponds to the number 31 in the column headed \emph{Anni collecti}, means that after 30 whole Arab years have elapsed\PrNote{1}{82}{The 31 means 0 \emph{Muḥarram} of the year 31 AH.} a further 29$^{d}$ 0$^{h}$ 14$^{m}$ 46$^{s}$ are needed until the next conjunction of the sun and the moon; and correspondingly in the other tables for the single years and the months: for example, after the end of the 1st year after the 30th, a further 8$^{h}$ 48$^{m}$ 7$^{s}$\Note{So Table 71 prints it; the value of the table is 8$^{h}$ 48$^{m}$ 27$^{s}$ (see the critical notes of the edition of the tables), and Suter quotes the misprint.} are needed, by Table 71, until the next conjunction. — The 4th column gives the mean longitude of the sun and the moon for the moment in question, the 5th column contains the anomaly of the moon, and the 6th the argument of latitude of the moon for that moment. The first column contains the \emph{signa} (or \emph{notae}) of the years or months concerned; we need neither it nor the last (6th) column for determining the conjunctions and oppositions.\par
We give below an \emph{example} of the computation of a conjunction by the rules of the text, although here, perhaps more than anywhere else, it would have been necessary to give an intelligible German translation of this chapter, which is badly translated, or has at least come down to us in very bad Latin. We choose for it the moment of the eclipse of the sun that Batt. cites in chapter 30\PrNote{2}{82}{Ed. Nallino, I, 56–57.}, and whose elements Schiaparelli has recomputed from Batt.'s tables\PrNote{3}{82}{Ibid., I, 228–229.}.\par
At what time did the \emph{conjunction} of the sun and the moon (the \emph{new moon}) take place at the end of the month \emph{Muḥarram} of the year 288 AH (= 22/23 Jan. 901)?\par
From Tables 69–72 one finds:\par
\TTab{}{lrrrr}{ & \emph{Dies et horae} & \begin{tabular}[b]{@{}c@{}}\emph{Longit. media}\\\emph{solis et lunae}\end{tabular} & \begin{tabular}[b]{@{}c@{}}\emph{Anomalia}\\\emph{lunae}\end{tabular} & \begin{tabular}[b]{@{}c@{}}\emph{Argumentum}\\\emph{latitud. lunae}\end{tabular}\\
at the end of the year 270 & 29$^{d}$ 2$^{h}$ 4$^{m}$ 51$^{s}$ & 123° 49′ 42″ & 252° 31′ 18″ & 30° 19′ 50″\\
for 17 years & 0 5 43 50 & 177 30 35 & 226 38 40 & 136 48 10\\
for Muḥarram & 0 0 0 0 & 0 0 0 & 0 0 0 & 0 0 0\\
for 0 Muḥ. 288: & 29$^{d}$ 7$^{h}$ 48$^{m}$ 41$^{s}$ & 301° 20′ 17″ & 119° 9′ 58″\PrMark{4} & 167° 8′ 0″\\}\PrText{4}{82}{Strictly 479° 9′ 58″; but 360° = a whole revolution is subtracted from it.}
The sun and the moon, then, have the same mean longitude, namely 301° 20′ 17″, on 29 Muḥ. of the year 288 AH at 7$^{h}$ 49$^{m}$ in the evening\PrNote{5}{82}{The days of the tables begin at noon, at the culmination of the sun. I have rounded the seconds up to 1 min.}. One must now determine the true places of the sun and the moon for this time by chapters 8 and 9 (Tables 21–26):\par
\TTab{}{lrlr}{ & \emph{Mean longitude of the sun:} &  & \emph{Mean longitude of the moon:}\\
 & 301° 20′ 17″ &  & 301° 20′ 17″\\
Equation of the sun &  & Equation of the moon & \\
by Table 25\PrMark{6} & 1° 30′ 39″ & by Table 24\PrMark{7} & 4° 15′ 45″\\
 & 302° 50′ 56″ &  & 297° 4′ 32″\\}\PrText{6}{82}{This equation corresponds to the argument 223° 25′ 17″, which one obtains by subtracting the longitude of the apogee (77° 55′) from the mean longitude of the sun.}\PrText{7}{82}{This equation corresponds to the argument 119° 9′ 58″ (119° 10′), namely the anomaly of the moon.}
\Pg{83}The moon, then, is 302° 50′ 56″ − 297° 4′ 32″ = 5° 46′ 24″ behind the sun, that is, the sun \emph{praecessit} (has gone ahead), as the text puts it; the true conjunction therefore takes place only after the time found above, and, if the sun were regarded as standing still, by as many hours as the true hourly motion of the moon is contained in the difference of longitude 5° 46′ 24″. But since the longitude of the sun changes too, a correction is added to this difference, namely its 12th part = 28′ 52″, and the difference of longitude is now 6° 15′ 16″; now 6° 15′ 16″ ∶ 34′ 20″\PrNote{1}{83}{This is, by Table 64, the true hourly motion of the moon for the argument (anomaly) 119° 10′.} = 10$^{h}$ 55$^{m}$ 48$^{s}$; the \emph{true conjunction}, then, took place on 29 Muḥ. 288 AH, 18$^{h}$ 44$^{m}$ 29$^{s}$ after the culmination of the sun, that is, on 23 January 901 at 6$^{h}$ 44$^{m}$ in the morning\PrNote{2}{83}{Schram's tables (\emph{Kalendariograph. u. chronolog. Tafeln}, Leipzig, 1908) give 23 Jan., 6$^{h}$ 43$^{m}$ in the morning for \emph{Greenwich}, and so 6$^{h}$ 23$^{m}$ for \emph{Córdoba}, which lies c. 5° further west; the error would thus be c. 21$^{m}$; but Schram remarks that his tables give the syzygies to an accuracy of about half an hour, so that the error might reduce to zero. For \emph{Antioch} Schiaparelli finds the time of the true conjunction = 9$^{h}$ 20$^{m}$ in the morning; since \emph{Antioch} lies c. 41° east of \emph{Córdoba}, the time for Antioch by our tables would come to 9$^{h}$ 29$^{m}$, and so differ by only 9$^{m}$ from Batt.'s tables.}.\par
To obtain the places of the sun and the moon at the true conjunction, one must, according to the precepts given, add 6° 15′ 16″ to the true place of the moon, but to that of the sun only the 12th part of the difference of longitude (or the 13th part of 6° 15′ 16″), that is, 28′ 52″; and one must then of course obtain the same quantities:\par
\TTab{}{lrlr}{Place of the sun: & 302° 50′ 56″ & Place of the moon: & 297° 4′ 32″\\
 & + 28′ 52″ &  & + 6° 15′ 16″\\
 & 303° 19′ 48″ &  & 303° 19′ 48″\\}
This, then, is the \emph{true longitude} of the sun and the moon at the time of their true conjunction, on 29 Muḥ. 288 at 6$^{h}$ 44$^{m}$ in the morning.\par
\Pg{84}The reason why $\tfrac{1}{12}$ of the difference of longitude must be added to the longitude of the sun, and $\tfrac{13}{12}$ of it to the longitude of the moon (in the case where the moon is ahead of the sun they must be subtracted), is surely that the mean hourly motions of the sun and the moon are nearly as 1 ∶ 13\PrNote{3}{83}{Mean hourly motion of the moon 32′ 56″, of the sun 2′ 28″; the division gives 13.3.}. Let \emph{K} be the place of the true conjunction, \emph{S} the place of the sun and \emph{M} that of the moon, after the correction by their equations; then 13 parts fall to \emph{MK} and one part to \emph{SK}, and so 12 parts to \emph{MS}. One therefore divides the difference of longitude \emph{MS} by 12 and so has one part; adding this to the longitude of the sun, and thirteen times it to the longitude of the moon, one has the same true longitude of the two bodies at the time of the conjunction; and \emph{MK} divided by the true hourly motion of the moon gives the number of hours that the two bodies still have to run from the positions \emph{M} and \emph{S} to the conjunction \emph{K}. Since the ratio of the hourly motions of the two bodies is not constant, this procedure does not give quite exact results, and Batt. therefore remarks that his more lengthy procedure is the more correct one.\par
\SuFig{83}
Two further precepts are now given, which are of no consequence for determining the conjunction, but are needed for the later computation of an eclipse that may occur. \emph{First} it is remarked (p. 24) that the equation of the moon is also to be subtracted from (or added to) the argument of latitude; in our case this gives 167° 8′ − 4° 15′ 45″ = 162° 52′ 15″; and to this quantity the corrected difference of longitude (6° 15′ 16″) is to be added, which gives 169° 7′ 31″ as the corrected argument of latitude. \emph{Secondly} it is added (pp. 24–25) that one must also correct the anomaly of the moon for the time correction found, 10$^{h}$ 55$^{m}$ 48$^{s}$; this is done by multiplying this quantity by 32′ 40″, that is, by the mean hourly motion of the anomaly of the moon; taking the decimal fraction 10.93 instead of 10$^{h}$ 55$^{m}$ 48$^{s}$, one obtains 5° 57′ 3″, and this, added to the anomaly (119° 10′)\PrNote{1}{84}{This correction is to be subtracted when the moon is ahead of the sun.}, gives 125° 7′ = the corrected anomaly (in the text: \emph{argumentum ratum}).\par
At the end it is also stated how one must correct the time of the conjunction when the place of observation lies west or east of Córdoba.\PrNote{2}{84}{The text is faulty here: \emph{oriente} and \emph{occidente} must be exchanged.} Then, for the case that one wants to convert equinoctial hours into unequal hours or conversely, it is pointed out that one must use the tables of the equation of time (67–68) for this.\par
We also give an \emph{example} of the computation of an \emph{opposition}.\par
At what time about the middle of the month \emph{Rabīʿ II} (which counts 29 days) of the year 146 AH did the \emph{opposition} of the sun and the moon (the \emph{full moon}) take place?\PrNote{3}{84}{1 Rabīʿ II of the year 146 corresponds to 17 June 763.}\par
From Tables 70–72 one finds:\par
\TTab{}{lrrrr}{ & \emph{Dies et horae} & \begin{tabular}[b]{@{}c@{}}\emph{Longit. media}\\\emph{solis et lunae}\end{tabular} & \begin{tabular}[b]{@{}c@{}}\emph{Anomalia}\\\emph{lunae}\end{tabular} & \begin{tabular}[b]{@{}c@{}}\emph{Argumentum}\\\emph{latitud. lunae}\end{tabular}\\
at the end of the year 120 & 14$^{d}$ 6$^{h}$ 34$^{m}$ 9$^{s}$ & 279° 28′ 28″ & 29° 12′ 6″ & 67° 12′ 57″\\
for 25 years & 4 11 21 & 91 37 55 & 185 3 54 & 201 10 50\\
for 4 months & $\underline{1}$ 14 12 9\PrMark{4} & 87 18 58 & 77 27 4 & 92 0 42\\
for 0 Rabīʿ II, 146: & 14$^{d}$ 0$^{h}$ 57$^{m}$ 39$^{s}$ & 458° 25′ 21″ & 291° 43′ 4″ & 360° 24′ 29″\\
 &  & = 98° 25′ 21″ &  & = 0° 24′ 29″\\}\PrText{4}{84}{$\underline{1}$ means that this day is to be taken negatively, that is, subtracted from the sum of the other days and hours.}
One now determines the true longitudes of the sun and the moon by Tables 21–26:\par
\TTab{\Pg{85}}{lrlr}{ & \emph{Mean longitude of the sun:} &  & \emph{Mean longitude of the moon:\PrMark{1}}\\
 & 98° 25′ 21″ &  & 98° 25′ 21″\\
Equation of the sun &  & Equation of the moon & \\
by Table 21: & 0° 45′ 44″ & by Table 23: & 4° 36′ 36″\\
 & 97° 39′ 37″ &  & 103° 1′ 57″\\}\PrText{1}{85}{For the further computations one keeps this longitude of the moon, which agrees with the mean longitude of the sun, although at the opposition it is really 180° greater (or smaller).}
The moon, then, is 5° 22′ 20″ ahead of the sun, and so the opposition has already taken place. One divides the difference of the longitudes by 12, which gives 26′ 52″, and adds this to 5° 22′ 20″, which gives 5° 49′ 12″; this quantity, divided by the true hourly motion of the moon, which by Table 63 is = 31′ 50″, gives 10.97$^{h}$ = 10$^{h}$ 58$^{m}$; and this difference of time, subtracted from the time at which the mean opposition took place, gives, in round numbers, 13$^{d}$ 14$^{h}$ as the time of the true opposition; that is, this \emph{opposition} took place on 13 Rabīʿ II, 146, 14$^{h}$ after 12 o'clock noon, that is, in our (civil) reckoning (with the day beginning at midnight), on 30 June 763 at 2 o'clock in the morning\PrNote{2}{85}{Schram's tables give 30 June 763, 1$^{h}$ 41$^{m}$ in the morning for Greenwich, and so 1$^{h}$ 21$^{m}$ for Córdoba; the difference here would thus amount to c. 40$^{m}$; by Schram's remark quoted above it might reduce to 10$^{m}$.}.\par
To obtain the true longitudes of the sun and the moon at the opposition, one must subtract from the longitude of the sun found above the 12th part of the difference of the longitudes, that is, 26′ 52″, but from the longitude of the moon thirteen times that, that is, 5° 49′ 12″; one then obtains:\par
\TTab{}{lrlr}{Longitude of the sun: & 97° 39′ 37″ & Longitude of the moon: & 103° 1′ 57″\\
 & − 26′ 52″ &  & − 5° 49′ 12″\\
 & 97° 12′ 45″ &  & 97° 12′ 45″\\}
This number gives the true longitude of the sun at the time of the opposition; that of the moon is therefore 180° greater, that is, = 277° 12′ 45″.\par
According to the precepts of the text, the argument of latitude of the moon and its anomaly must now still be corrected.\par
\TTab{}{lr}{argument of latitude & = 360° 24′ 29″\\
 & − 5° 49′ 12″\\
 & 354° 35′ 17″\\
to this is added the equation of the moon: & 4° 36′ 36″\\
corrected argument of latitude: & 359° 11′ 53″\\}
\TTab{}{lr}{anomaly of the moon & = 291° 43′ 4″\\
correction corresponding to the time correction of 10$^{h}$ 58$^{m}$\PrMark{3} & 5° 58′ 21″\\
corrected anomaly\PrMark{4}: & 285° 44′ 43″\\}\PrText{3}{85}{As above, one must multiply the time correction by 32′ 40″, by the rule (p. 24).}\PrText{4}{85}{Called \emph{anomalia aequata} by Batt.}
\Pg{86}From these examples one sees that Kh. (or al-Majrīṭī) on the whole followed Ptol. in determining the syzygies, as Batt. did too. The determinations of the \emph{Sūrya-Siddhānta} are incomplete and obscure in this respect\PrNote{1}{86}{Transl. Burgess, p. 275.}.\par
\ShHead{k33}{Chapter 33. How the eclipse of the moon is determined\PrNote{2}{86}{The title of the text speaks of the sun and the moon, but in this chapter only the eclipses of the moon are in fact treated; the eclipses of the sun follow in chapter 35, and I have therefore changed the title in this sense.}}{Chapter 33. How the eclipse of the moon is determined}{Chapter 33}
\LCen{(Text pp. 26–28, Tables 73–76.)}
Since chapter 32 appears to have been inserted at this place\PrNote{3}{86}{It stands at this place only in Ms. C; in N only on fol. 56$^{r}$, that is, in its right place; in O it is missing altogether.}, as it does not fit at all the subject treated in chapters 31 and 33, namely the computation of the syzygies and of the eclipses, we take chapter 33 directly here.\par
Batt.'s rules for determining the time and the magnitude of eclipses are much more complicated than Kh.'s; he deals with them in chapters 43 and 44\PrNote{4}{86}{Ed. Nallino, I, 96–113, and 275–282.}. Kh.'s tables, on the other hand, are worked out somewhat further: Batt. has left to computation various things that can be read off from the tables in Kh.\par
To compute an \emph{eclipse of the moon}, one first determines and notes: the time of the opposition, the true places of the sun and the moon, and the corrected argument of latitude. For our example of an \emph{opposition} given above (pp. 84–85) these quantities are the following:\par
\TTab{}{lll}{\emph{Time of the opposition:} & \begin{tabular}[b]{@{}c@{}}\emph{True place of the sun}\\\emph{(or of the moon):}\end{tabular} & \begin{tabular}[b]{@{}c@{}}\emph{Corrected argument}\\\emph{of latitude:}\end{tabular}\\
13 Rabīʿ II, 146, 14$^{h}$ & 97° 12′ 45″ (277° 12′ 45″) & 359° 11′ 53″\\}
We must now first examine whether the moon is near the earth or far from it, for on this depends the size of the earth's shadow, and with it also the duration and the magnitude of the eclipse. According to a remark at the end, which stands only in Mss. C and N\PrNote{5}{86}{In N the wording of C has been corrected by a later hand, see p. 28, note 1; in my account I follow Ms. C, whose wording I regard as the right one.}, the moon is \emph{in spatio longinquo} (at the far distance) when its longitude amounts to 89°–91°, and \emph{in spatio propinquo} (at the near distance) when it amounts to 269°–271°. In our case it amounts to c. 277° 13′, which is no longer taken as the near distance, at least as regards our computation; in this case, then, according to the precept, we must enter with the argument of latitude (359° 12′)\PrNote{6}{86}{Batt.'s tables (II, 90) have the latitude itself in the 1st column.} both the tables \emph{pro spatio propinquo} and those \emph{pro spatio longinquo}. We now find in Table 76, for this argument of latitude (by interpolation), the following data:\par
\TTab{\Pg{87}}{lccc}{ & \emph{Digits of the eclipse:} & \emph{Min. and sec. of the casus:} & \emph{Min. and sec. of the half mora:}\\
 & 20$^{\text{dig.}}$ 14′ & 34′ 45″ & 27′ 8″\\
\multicolumn{4}{c}{in Table 74 the following:}\\
 & 19$^{\text{dig.}}$ 16′ & 29′ 39″ & 21′ 2″\\
differences: & 0$^{\text{dig.}}$ 58′ & 5′ 6″ & 6′ 6″\\}
These are the differences of the three data at the near and the far distance. What, then, do these data mean? Our text tells us nothing about it; but Batt. instructs us in chapter 43.\PrNote{1}{87}{Ed. Nallino, I, 97, l. 25 – 98, l. 5.} He, like Kh., understands by the \emph{digits} of the eclipse, in a \emph{partial} as well as in a \emph{total} eclipse of the moon, the distance from the edge of the earth's shadow to the edge of the disc of the moon that is convex towards it, in parts of which 12 go to the diameter of the moon.\par
If \emph{S} is the centre of the earth's shadow, which must lie in the ecliptic, and \emph{M} the centre of the moon (in Fig. 1 for a partial, in Fig. 2 for a total eclipse), then in Fig. 1 \emph{AM}, expressed in digits (inches), is the magnitude of the eclipse, in\par
\SuFig{87}
Fig. 2 \emph{AB}. It is computed in the following way (by Batt.'s simple precept): one adds the two radii, of the shadow and of the moon (in both figures let this be \emph{SC}), subtracts from this sum the latitude of the moon (\emph{SM}), and so has the magnitude of the eclipse in minutes (in Fig. 1 \emph{AM}, in Fig. 2 \emph{CM} = \emph{AB}). One multiplies this by 12 and divides the product by the diameter of the moon in minutes, and so has the eclipse in \emph{digits}.\par
\Pg{88}As for the terms \emph{casus} and \emph{mora}, the former is the translation of the Arab. \emph{suqūṭ}, which we must translate here by “falling in”; by this word the Arab astronomers render the Ptolemaic \emph{\Gr{ἔμπτωσις}} = the “falling into”; \emph{casus} therefore means the phase from the beginning of the eclipse to the beginning of totality. The second (\emph{mora}) is the translation of the Arab. \emph{mukth} (or \emph{makth}) = “staying”, which in turn translates the Ptolemaic \emph{\Gr{μονή}}; \emph{mora} therefore means the phase of the total eclipse. — In the text of this chapter there also occurs \emph{respiratio}, as the translation of the Arab. \emph{injilāʾ} = “appearing”, which in turn corresponds to the Ptolemaic \emph{\Gr{ἀναπλήρωσις}} = the “making full again” (of the moon); \emph{emersio} would be better than \emph{respiratio}.\par
For computing the minutes of the \emph{casus} and of the \emph{mora} we likewise give Batt.'s rules (I, 98, ll. 5–14), and show their correctness with the help of the following two figures. Batt. says first: from the square of the sum of the two radii (\emph{MS}$^{2}$ in Fig. 3) subtract the square of the latitude of the moon (\emph{SN}$^{2}$); then the root of the difference (thus \emph{MN}), divided by the hourly motion of the moon, gives the time from the beginning of the eclipse to the middle of the total eclipse (thus the \emph{casus} and the \emph{half mora} together). — Secondly he says: if a total eclipse takes place (and one wants to know its time alone), subtract the diameter of the moon (\emph{MT} in Fig. 4) from the sum of the two radii (\emph{ST})\PrNote{1}{88}{He could also have said more simply: the radius of the moon (\emph{MP}) from the radius of the shadow (\emph{SP}).}, and from the square of this difference (\emph{SM}$^{2}$) subtract the square of the latitude of the moon (\emph{SN}$^{2}$); then the root of the difference (thus \emph{MN}), divided by the hourly motion of the moon, gives half the time of the total eclipse (thus the \emph{half mora}). If one subtracts this from the time obtained by the first rule, one obtains the time of the \emph{casus}.\par
\SuFig{88}
Let us now return to the differences obtained above between the data of the near and the far distance. They now undergo a correction which comes from the change of the diameter of the moon in its motion from the apogee to the perigee, and which is determined with the help of the second-to-last column of Table 74 (or 73), headed \emph{Tabula proportionis}. One enters this column with the \emph{anomalia aequata} (the corrected anomaly), which in our case is, in round numbers, 285° 45′ (see above, p. 85); the corresponding value, called \emph{dakaicae superationum} (minutes of the excesses), is 20′ 43″; by this number, which is thus = 20$\tfrac{43}{60}$ ∶ 60, that is, as a decimal fraction, = 0.345, one multiplies the above three differences, and obtains the values:\par
\TTab{}{ccc}{0$^{\text{dig.}}$ 20′ & 1′ 46″ & 2′ 6″\\}
these one adds to the corresponding values of the second row (for the far distance), and so obtains the corrected values:\par
\TTab{}{ccc}{\emph{Digits of the eclipse:} & \emph{Min. and sec. of the casus:} & \emph{Min. and sec. of the half mora:}\\
19$^{\text{dig.}}$ 36′ & 31′ 25″ & 23′ 8″\\}
\Pg{89}Now two passages of our text contradict each other. On p. 26 it says: \emph{In supposita autem tabula tam casus quam morae tempora per dakaicas et elthenias horarum determinata sunt} (in the table below, the times both of the casus and of the mora are given in minutes and seconds of hours); but only O has the word \emph{horarum}, C and N do not. C and N now add to this chapter an addition headed \emph{Scientia examinationis lunarium defectuum} (the knowledge of the examination of the eclipses of the moon) (see p. 27). In this addition is found the precept to increase these minutes and seconds found for the casus and the mora by a twelfth, and to divide the sum by the hourly motion of the moon; one then has the time of the partial and of the total eclipse. C, then, takes the minutes and seconds found as minutes and seconds of arc, O, on the other hand, as minutes and seconds of time. After comparison with Batt.'s precepts, which are fairly identical with those of C, we must accept the account of the latter Ms. as the right one. But there is still a difference between the precepts of Ms. C and those of Batt.: the latter does not require the addition of a twelfth to the values of the casus and the mora mentioned above. We now proceed by the precepts of Ms. C and find:\par
\TTab{}{lrrrr}{\emph{Digits of the eclipse:} & \multicolumn{2}{c}{\emph{Min. and sec. of the casus:}} & \multicolumn{2}{c}{\emph{Min. and sec. of the half mora:}}\\
19$^{\text{dig.}}$ 36′ &  & 31′ 25″ &  & 23′ 8″\\
 & $\tfrac{1}{12}$ of it: & 2′ 37″ & $\tfrac{1}{12}$ of it: & 1′ 55″\\
 &  & 34′ 2″\PrMark{1} &  & 25′ 3″\\}\PrText{1}{89}{The corresponding numbers by Batt.'s precepts and tables are 31′ 41″ and 25′ 0″. [\emph{Translator:} The print calls this note after 34′ 2″ and again after 25′ 3″.]}
If we now divide the minutes and seconds of the casus and of the mora by 32′ 9″, that is, by the hourly motion of the moon at an anomaly of 285° 45′, we obtain 1$^{h}$ 3$^{m}$ 30$^{s}$ for the time of the \emph{casus} and 46$^{m}$ 45$^{s}$ for the time of the \emph{half mora}. We now have the following data for this eclipse:\par
1) A \emph{total}, but not central, eclipse, since the number of digits is greater than 12 — 2) magnitude of the eclipse 19$^{\text{dig.}}$ 36′ — 3) duration of the partial eclipse (\emph{casus} + \emph{emersio}) = 2 (1$^{h}$ 3$^{m}$ 30$^{s}$) = 2$^{h}$ 7$^{m}$ — 4) duration of the total eclipse (\emph{mora}) = 2 (46$^{m}$ 45$^{s}$) = 1$^{h}$ 33$^{m}$ 30$^{s}$ — 5) duration of the \emph{whole} eclipse 3$^{h}$ 40$^{m}$ 30$^{s}$.\par
The opposition took place, as we found above (p. 85), on 13 Rabīʿ II, 146, 14$^{h}$ after 12 o'clock noon = 30 June 763, 2 o'clock in the morning; this is the time of the middle of the eclipse, and so its beginning, if we neglect the seconds, was on 30 June 763 at 0$^{h}$ 10$^{m}$ in the morning, and its end at 3$^{h}$ 50$^{m}$ in the morning. — According to Oppolzer\PrNote{2}{89}{\emph{Kanon der Finsternisse} (Denkschriften der Wiener Akademie, mathem. Klasse, vol. LII), p. 355, no. 3050 of the eclipses of the moon.} the following data result (for Greenwich): middle of the eclipse 30 June 763, 1$^{h}$ 42$^{m}$ in the morning; magnitude = 22.3 inches; duration of the partial eclipse 2$^{h}$; duration of totality 1$^{h}$ 44$^{m}$; duration of the whole eclipse 3$^{h}$ 44$^{m}$. This is surely a fine result to obtain with the help of these tables of the Arabs, more than 1000 years old!\par
\Pg{90}We have still to add here something about the determination of the size of the \emph{earth's shadow} in eclipses of the moon. In the passage cited above (p. 79) al-Bīrūnī makes the further remark that the method of computing the size of the earth's shadow in eclipses of the moon is likewise the same in the \emph{Khaṇḍakhādyaka} as in Kh. Of this method, however, we find nothing at all in our work; we have only, in Tables 61–66, two columns each (the 6th and the 7th), headed \emph{Primum dimidium rotae draconis} and \emph{Secundum dimidium rotae draconis} (first and second half of the wheel of the dragon), with which we shall deal directly. That those rules for determining the size of the earth's shadow are missing in this work may have its reason either in al-Bīrūnī's having had before him another edition of Kh.'s tables than Maslama al-Majrīṭī, or, what is more probable, in the present work's having been much abridged; whether by Maslama, or by the translator, or only by later copyists, remains undecided.\par
As regards the 6th and 7th columns of Tables 61–66, I have found the following. The numbers of the 6th column are 5 times the corresponding values of the hourly unequal motion (\emph{buht}) of the sun, which are entered in column 2; the numbers of the 7th column are 1$\tfrac{3}{5}$ times the corresponding values of the hourly unequal motion of the moon, which are given in column 3; if one subtracts the values of column 6 from the corresponding ones of column 7, one obtains in each case the values of the radius of the earth's shadow that correspond to the anomalies of column 1. If, then, Kh. carried out these computations according to the \emph{Khaṇḍakhādyaka}, as al-Bīrūnī reports, the rule of the Indian work must have run roughly as follows: subtract 5 times the hourly \emph{buht} of the sun from 1$\tfrac{3}{5}$ times the hourly \emph{buht} of the moon, and one has the apparent radius of the earth's shadow. \emph{Example:} at an anomaly of 3$^{\text{sig.}}$ = 90° (Table 63, bottom line) the hourly \emph{buht} of the sun (\emph{motus solis in hora}, the motion of the sun in an hour) is = 2′ 28″, that of the moon = 32′ 56″; the former number multiplied by 5 gives 12′ 20″, and this is the corresponding number of the 6th column, that is, the \emph{primum dimidium rotae draconis}; the second number multiplied by 1$\tfrac{3}{5}$ gives 52′ 42″, while the corresponding number of the 7th column, that is, the \emph{secundum dimidium rotae draconis}, is = 52′ 47″\PrNote{1}{90}{The discrepancy amounts to 5″; it is the greatest that we have found in our trials.}; the apparent semidiameter of the earth's shadow at this anomaly is therefore = 52′ 47″ − 12′ 20″ = 40′ 27″.\par
\Pg{91}Ptol.\PrNote{2}{90}{Ed. Heiberg, I, 421–423; translation by Manitius, I, pp. 309–310.} and after him Batt.\PrNote{3}{90}{Ed. Nallino, I, 59–60.} state that the radius of the earth's shadow is c. 2$\tfrac{3}{5}$ times the apparent radius of the moon; in Kh. this factor is not quite constant: according to various trials that we have made, its values vary between 2.5 and 2.6, and so differ little from Ptol.'s value. This leads us to the conjecture that Brahmagupta, in his \emph{Khaṇḍakhādyaka}, may perhaps have followed Ptol. in this question more than his Indian predecessors; at least the rules of the \emph{Sūrya-Siddhānta}\PrNote{4}{90}{Transl. Burgess, p. 273.} and of the \emph{Pañcasiddhāntikā}\PrNote{5}{90}{Ed. Thibaut, pp. 63–65 of the translation.} for determining the size of the earth's shadow show no great kinship with that of Kh. In the first work the true diameters of the earth, the sun and the moon and the mean and true motions of the latter two heavenly bodies are drawn into the computation, and the result gives the true diameter of the earth's shadow in \emph{yojanas}\PrNote{1}{91}{One \emph{yojana} = 8 Arab miles = c. 16000 metres.}, which can then, to be sure, easily be converted into minutes. In the second work the rule runs: “Multiply the true distance of the moon by 36, and divide this product by the true distance of the sun multiplied by 90 and divided by 276; subtract this quotient from 36, and one has the diameter of the earth's shadow (in \emph{yojanas}).”\par
\ShHead{k34}{Chapter 34. On the parallaxes of the moon in longitude and latitude}{Chapter 34. On the parallaxes of the moon in longitude and latitude}{Chapter 34}
\LCen{(Text pp. 28–29, Tables 77 and 77$^{a}$.)}
Kh.'s rules for determining the \emph{parallaxes} of the moon in longitude and latitude are, in my view, somewhat corrupt, especially the former, or at least quite unclear. For orientation we state first that, since the determination of the parallax is used in this work only for computing the eclipses of the sun, the moon is assumed to be in the ecliptic when the parallax in longitude is determined, that is, its latitude is set equal to zero. It is further to be noted that, when the moon is in the meridian of the place of observation at the time of the conjunction, its parallax in longitude is equal to zero.\par
As for Batt., his treatment of this subject is a very thorough and complicated one\PrNote{2}{91}{Ed. Nallino, I, 76–84, and 251–265.}; I cannot go into the details here, and remark only, in summary, that he needs in the first place the \emph{zenith distance z} of the moon, which he finds by the formula\par
\LCen{$\displaystyle \cos z = \sin h = \frac{\sin EH\cdot\sin MB}{\sin EB}\,,$}
which follows at once from the triangles \emph{EHB} and \emph{MAB} by the rule of four quantities. \emph{EH} is the altitude of the ecliptic, easily found from the declination of the sun and the geographical latitude of the place of observation; \emph{E} is the so-called \emph{medium coelum} (midheaven), \emph{EB} the distance of the \emph{medium coelum} from the \emph{ascendant B}, \emph{MB} the distance of the moon from the ascendant. Batt. then computes the so-called \emph{angles} of \emph{latitude} and \emph{longitude}, that is, the angle that the ecliptic makes with the circle of altitude passing through the moon, and its complement (thus the angles \emph{EMZ} and \emph{ZMP}, if \emph{Z} is the zenith and \emph{P} the pole of the \Pg{92}ecliptic). After he has then determined from the tables (II, 93–94), with the zenith distance as argument and with various corrections, the parallax of the moon in the circle of altitude \emph{ZA}, he multiplies this parallax both by the sine of the angle of longitude and by that of the angle of latitude; the first product gives the \emph{parallax} of the moon in \emph{longitude}, the second that in \emph{latitude}. According to Batt., then, the parallaxes of the moon in longitude and in latitude are to each other as the sines of the angles of longitude and of latitude; or, expressed otherwise, he resolves the parallax of altitude into its components in longitude and in latitude.\par
\SuFig{91}
The rules of the \emph{Sūrya-Siddhānta} on the determination of parallax are in its 5th chapter\PrNote{1}{92}{\emph{Transl.} Burgess, pp. 285–295.}. In principle they do not differ essentially from Batt.'s: trigonometric relations are used there too, the so-called \emph{meridian distance} and \emph{ecliptic zenith distance} are computed, and from these the parallaxes in longitude and latitude are then determined.\par
Kh.'s rules are much simpler; but since he only explains the use of the tables and gives no trigonometric derivations at all, it is difficult to decide by what route he found the numbers of his tables. His principle, briefly put, is the following: the \emph{parallax} in \emph{longitude} is a function of the deviation of the moon from the meridian to the east or to the west, that is, in our present-day way of speaking, a \emph{function} of the \emph{hour angle}; the \emph{parallax} in \emph{latitude} is a function of its \emph{zenith distance}. The numbers in the first column (Table 77) therefore mean two things: if it is a matter of determining the \emph{parallax} in \emph{longitude}, they denote the distance of the moon from the meridian of the place of observation, measured on the equator (or on a parallel circle), and thus the \emph{hour angle} of the moon; if it is a matter of determining the \emph{parallax} in \emph{latitude}, they mean the zenith distance of the moon, namely its so-called \emph{ecliptic zenith distance}, that is, its zenith distance when it is in the \emph{medium coelum}. — In this respect, then, Kh. seems to come nearer to the Indians than Batt. does.\par
\Pg{93}The text of chapter 34 requires first the determination of the \emph{ascendant} (\emph{horoscopus}) for the given time of the conjunction, that is, of the longitude of the point of the ecliptic which — to take up again our \emph{example} of a \emph{conjunction} of the sun and the moon given above (pp. 82–84) — rises on 29 Muḥarram of the year 288 AH at 18$^{h}$ 44$^{m}$ 29$^{s}$. The text says nothing at all about how this ascendant is to be determined; nor, in our view, could it be found with the tables that this work contains, for the tables of the oblique ascensions are missing, of which we ought to have at least those for the latitude of Córdoba; it could, however, be determined by computation with the help of the ascensional difference. We have therefore determined the \emph{ascendant} by Batt.'s precepts\PrNote{2}{92}{Ed. Nallino, I, 73.} and found it = 297° 3′. Kh.'s rule for finding the \emph{medium coelum} also seems to be faulty; at the least it is unclear from what the 90° are to be subtracted, whether from the \emph{ascendant} itself, or from its \emph{right ascension}, or from its \emph{ascensio obliqua} (oblique ascension); we have therefore determined it likewise by Batt., and found it = 228° 40′. Now Kh.'s rules say that one must enter Tables 59–59$^{b}$, by which longitudes are converted into right ascensions and conversely, both with the \emph{true longitude} of the moon (= 303° 20′) and with that of the \emph{medium coelum} (= 228° 40′); doing this, one finds 305° 43′ for the right ascension of the moon and 226° 10′ for that of the medium coelum; the difference of the two, = 79° 33′, is the \emph{hour angle} of the moon at the given time.\PrNote{1}{93}{By trigonometry we find this hour angle = 79° 36′.} For better understanding I give here the adjoining figure, in which, so that it might agree better with our example, the intersection of the equator and the ecliptic that lies on the rear hemisphere had to be taken as the vernal point, and so the one that lies on the front hemisphere as the autumnal point \emph{W}. Then (if \emph{HT} = the horizon, \emph{AQ} = the equator, \emph{EK} = the ecliptic, \emph{L} = the ascendant, \emph{M} = the moon) 180° + \emph{WM} is the longitude of the moon, 180° + \emph{WR} its right ascension, 180° + \emph{WL} the longitude of the ascendant, 180° + \emph{WN} its right ascension, 180° − \emph{EW} the longitude of the medium coelum, 180° − \emph{AW} its right ascension; consequently 180° + \emph{WR} − (180° − \emph{AW}) = \emph{WR} + \emph{AW} = \emph{AR} = ∠ \emph{APR} = \emph{s} = the hour angle of the moon\Note{In the figure \emph{E} and \emph{A} stand before \emph{W}, and these relations hold for it. In the example the medium coelum, 228° 40′, and its right ascension, 226° 10′, lie 48° 40′ and 46° 10′ beyond \emph{W} in the order of the signs, so that for these numbers they are 180° + \emph{WE} and 180° + \emph{WA}. The hour angle is in either case the arc \emph{AR} of the equator between the meridian and the circle through the pole and the moon, here \emph{WR} − \emph{WA} = 125° 43′ − 46° 10′ = 79° 33′.}. — With the hour angle of the moon (79° 33′) one now enters the table of parallaxes (Table 77) and finds there c. 1$^{h}$ 33$\tfrac{1}{2}$$^{m}$ for the \emph{parallax in longitude}; this quantity is multiplied by the unequal hourly motion of the moon, which for the anomaly 125° 7′ is = 34′ 34″, and one so obtains c. 54′. — Kh., then, gives the parallax of longitude in his tables in time, Batt., on the other hand, in degrees of arc; in our case, then, the apparent place of the moon, as it shows itself to our eyes, is 54′ distant from the true place, as it has resulted from the computation and the tables; and by the precepts of the text this parallax must be added to the true place of the moon (303° 19′ 48″)\PrNote{2}{93}{For the moon is between the ascendant and the medium coelum, or, as Batt. (I, 81 and 83) puts it more clearly, it is less than 90° distant from the ascendant. [\emph{Translator:} The print has no call for this note in the text; it is placed here, where the note gives the reason for the addition.]} to obtain the apparent place of the moon, which is therefore 304° 13′ 48″.\par
\SuFig{93}
\Pg{94}The rule for finding the \emph{parallax} in \emph{latitude} is then a little simpler, since the questions of the \emph{ascendant} and of the \emph{medium coelum} are settled for us. It is now required to determine the \emph{obliquatio} (declination) of the \emph{medium coelum}, that is, the declination of the moon (= that of the sun) at that time; by Table 22 this is = − 19° 44′ 38″; we take the latitude of Córdoba as 37° 50′ in round numbers, and this gives for the ecliptic zenith distance \emph{EZ} = 57° 34′ 38″; our text calls this the \emph{interstitium medii coeli huius horoscopi et imminentis capitibus nostris} (the interval between the midheaven of this ascendant and the point that hangs over our heads). Now the \emph{latitude} of the moon is to be determined: its corrected argument is, by p. 84, = 169° 7$\tfrac{1}{2}$′; to it belongs, by Table 26, the latitude 50′ 53″; it is northern, and is therefore to be subtracted from the ecliptic zenith distance found just now, which gives 56° 43′ 45″; with this argument one enters Table 77 and finds there the \emph{parallax} of \emph{latitude} = 40′ 43″, and it is to be taken as \emph{southern}, because the \emph{medium coelum} too lies south of the zenith of Córdoba.\par
By Theon's tables (in Batt. II, 98) one finds, with a correction (see Batt. I, 83), the parallax of longitude c. 35′ and that of latitude c. 47′; roughly the same results follow from the rules that Batt. sets out in I, 79–81. We see, then, that the parallax of longitude in Kh. is considerably greater than in Batt., and that the parallax in latitude also differs, by 6′; but Batt. himself remarks that these tables of Theon cannot give quite satisfactory results.\par
\ShHead{k35}{Chapter 35. On the eclipse of the sun}{Chapter 35. On the eclipse of the sun}{Chapter 35}
\LCen{(Text p. 29, Table 78.)}
This chapter is very short and in any case incomplete. From Table 78 we see that Kh. takes the limits of the argument of latitude within which an eclipse can take place at all as follows: from 172° 49′ to 187° 30′, from 0° to 7° 11′, and from 352° 30′ to 360°; Batt. (II, 88) has the following numbers: 159° 44′ to 191° 16′, 0° to 20° 16′, and 348° 44′ to 360°.\par
Nothing is said in this chapter about how the tables \emph{pro spatio longinquo} and \emph{pro spatio propinquo} (for the far and for the near distance) are to be used; we assume that this must be done in a similar way as with the tables of the eclipses of the moon, and as in Batt.\PrNote{1}{94}{Ed. Nallino, I, 111, and II, 91.}; but Table 78 lacks the \emph{tabulae proportionis} (tables of proportion) that are found in the tables of the moon; probably, however, the same tables of proportion are to be used as there (Tables 73–76).\par
Since the argument of latitude at our conjunction (see pp. 82–84), namely 169° 7$\tfrac{1}{2}$′, is not found in Table 78, we must conclude that no eclipse of the sun takes place for Córdoba at this conjunction. By Batt.'s tables, however, one can take place for other places, and we shall now carry out the further computation by these tables; but we take the values found so far by Kh.'s tables:\par
\TTab{}{ll}{latitude of the moon & 50′ 53″,\\
parallax of latitude & 40′ 43″.\\}
Since the \emph{latitude} is \emph{northern} but the \emph{parallax} is to be taken as \emph{southern}, we must subtract the parallax from the latitude; this gives 10′ 10″, and this is the apparent latitude of the moon at the conjunction visible to us\PrNote{2}{94}{By Batt. one finds: apparent latitude = 58′ 25″ − 47′ = 11′ 25″; but the parallax cannot be determined exactly by Theon's tables, so that it would be possible that the two values for the apparent latitude might after all nearly agree.}. For this \emph{apparent} \Pg{95}\emph{latitude} we now find, by Batt.'s tables (II, 91), the following data:\par
\TTab{}{llll}{\multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{in maxima longinquitate lunae}\\\emph{(at the greatest distance of the moon):}\end{tabular}} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{in minima longinquitate lunae}\\\emph{(at the least distance of the moon):}\end{tabular}}\\
\begin{tabular}[b]{@{}c@{}}\emph{Digiti diametri solaris}\\\emph{(digits of the diameter of the sun):}\end{tabular} & \begin{tabular}[b]{@{}c@{}}\emph{Quantitas incidentiae}\\\emph{(amount of the falling in):}\end{tabular} & \emph{Digiti diametri solaris:} & \emph{Quantitas incidentiae:}\\
7$^{\text{dig.}}$ 42′ & 29′ 15″ & 8$^{\text{dig.}}$ 48′ & 32′ 26″\\}
The differences of the corresponding values are:\par
\LCen{1$^{\text{dig.}}$ 6′ and 3′ 11″.}
Of these, by the precepts (I, 111), one must take proportional parts, namely they must be reduced in the ratio 46$\tfrac{1}{3}$ ∶ 60 (the number 46$\tfrac{1}{3}$, more exactly 46′ 17″, is found in the \emph{tabula correctionis} (table of correction) (II, 89) as the value corresponding to the anomaly 125° 7′ of the moon). Carrying out these corrections, one changes those differences into 51′ and 2′ 27″ respectively; these values, added to the data for the \emph{maxima longinquitas lunae} (greatest distance of the moon) (= \emph{pro spatio longinquo}), give\par
\LCen{8$^{\text{dig.}}$ 33′ and 31′ 42″.}
The minutes of the \emph{quantitas incidentiae} (in our tables the \emph{casus}) are divided by the unequal hourly motion of the moon at the anomaly of 125° 7′, that is, by 34′ 34″; this gives c. 55$^{m}$. We now have the following results:\par
1) For the time of the true conjunction we found above (p. 83): 18$^{h}$ 44$^{m}$ 29$^{s}$; by the precepts of our text, and of Batt. too (I, 105 and 110), we must subtract from this the parallax of longitude in time, that is, 1$^{h}$ 33$\tfrac{1}{2}$$^{m}$; this gives, in round numbers, 17$^{h}$ 11$^{m}$ for the time of the \emph{apparent conjunction}, that is, of the \emph{middle} of the eclipse; that is, the middle took place on 23 Jan. 901 at 5$^{h}$ 11$^{m}$ in the morning (for Córdoba).\par
2) The \emph{beginning} of the eclipse took place at 5$^{h}$ 11$^{m}$ − 55$^{m}$ = 4$^{h}$ 16$^{m}$, the \emph{end} at 5$^{h}$ 11$^{m}$ + 55$^{m}$ = 6$^{h}$ 6$^{m}$.\par
3) The \emph{maximum} of the eclipse amounted to 8$^{\text{dig.}}$ 33′, that is, somewhat more than $\tfrac{2}{3}$ of the diameter of the sun.\par
I remark expressly that these data can make no claim to accuracy, since they are computed partly by Kh.'s tables and partly by Batt.'s. It will nevertheless be of interest to compare the results with those that one obtains for this eclipse from Oppolzer's \emph{Kanon}: for Córdoba the greatest phase (the middle) of the eclipse was at 5$^{h}$ 14$^{m}$ in the morning, and the end at 6$^{h}$ 0$^{m}$. But since at Córdoba on 23 Jan. 901 the sun rose only at 7$^{h}$, the eclipse was not visible there\PrNote{1}{95}{I owe the computation for \emph{Córdoba} by Oppolzer's \emph{Kanon} to the kindness of Mr Broger, assistant at the Zurich observatory, to whom I here express my best thanks.}. So once again a quite fine result!\par
\Pg{96}Let us further compare these data with Batt.'s statements about this eclipse. He says\PrNote{2}{95}{Ed. Nallino, I, 56–57.} that the middle of the eclipse took place at \emph{Antioch} 3$^{h}$ 40$^{m}$ before the beginning of 23 Jan. 901 (the beginning being, according to the Arab astronomers, at 12 o'clock noon), and so, in our civil reckoning, on 23 Jan. at 8$^{h}$ 20$^{m}$ in the morning. Now \emph{Antioch} lies c. 41° east of \emph{Córdoba}; this makes 2$^{h}$ 44$^{m}$ in time, and this added to 5$^{h}$ 11$^{m}$ gives 7$^{h}$ 55$^{m}$ as the time of the middle of the eclipse for \emph{Antioch}; the difference from Batt.'s statement is therefore c. 25$^{m}$. The magnitude of the eclipse, says Batt., amounted to little more than half, or at \emph{al-Raqqa} to somewhat less than two thirds. These statements too differ little from those of our computation.\par
As we have remarked above, the two chapters 34 and 35 are very unclear, and most probably incomplete and in part wrongly rendered in the translation. We shall hardly go wrong if we assume that Adelard did not properly understand these somewhat difficult astronomical sections, and later copyists, naturally, still much less; from this resulted partly false interpretations, partly omissions, two of which I wish to mention here and to try to correct. In chapter 34 (p. 28) it says: \emph{erit hoc productum horis coniunctionis addendum} (this product is to be added to the hours of the conjunction); instead of \emph{horis coniunctionis} it must probably read \emph{loco coniunctionis} (to the place of the conjunction), or better \emph{loco vero lunae} (to the true place of the moon); for here it is not specifically a matter of a conjunction, but generally of the place of the moon as changed by the \emph{parallax}. And further it says in the same place: \emph{Quodque inde surget, horam eclipsis supra locum pro quo inquiris ex diversitate aspectus mutatam ponit} (and what results from this gives the hour of the eclipse, as changed by the parallax, for the place for which you are inquiring); instead of \emph{horam eclipsis} it must read: \emph{locum lunae apparentem in ecliptica} (the apparent place of the moon in the ecliptic)\PrNote{1}{96}{Compare Batt., ed. Nallino, I, 83–84.}. In chapter 35 the passage from the beginning to \emph{Si enim fuerit locus coniunctionis} (for if the place of the conjunction is) is quite insufficient for determining an eclipse of the sun; but I shall not be blamed if I refrain from an attempt to restore the right text.\par
\ShHead{k32}{Chapters 32 and 36. On the division of the twelve astrological houses}{Chapters 32 and 36. On the division of the twelve astrological houses}{Chapters 32 and 36}
\LCen{(Text pp. 25 and 29–30, Tables 79–90.)}
These two chapters and the last, which follows next, deal with purely \emph{astrological} questions. Chapter 32 stands only in Mss. C and N, and in the former in the wrong place\PrNote{2}{96}{See above, p. 86, note 3.}; it should immediately precede chapter 36, for it contains the precepts for finding the beginnings of the twelve houses on the ecliptic, chapter 36, on the other hand, the instructions for using the tables that belong to them.\par
\Pg{97}The Arabic \emph{taswiya} = distribution, division, arrangement has been rendered by the translator partly by \emph{aequatio}, partly by the more correct \emph{dispositio}. It is a matter of the distribution of the twelve astrological houses over the celestial sphere. Various kinds of this distribution existed, for which I refer to Batt.\PrNote{3}{96}{Ed. Nallino, I, 246–249.}; all have in common that six great circles of the celestial sphere intersect in one diameter, by which the sphere is divided into twelve spherical lunes. Batt.'s division, which is probably also the Ptolemaic one in the \emph{Quadripartitum}, and which Kh. too follows, is the following. The six great circles pass through the poles of the equator, and are thus meridians or circles of declination; the first, passing through the \emph{ascendant}, marks the beginning of house I. Now, to obtain the point on the ecliptic through which the second circle passes (counted from the ascendant towards the east, in the order of the signs of the zodiac), with which, then, house II begins, one must divide the night arc of the ascendant by 6\PrNote{1}{97}{According to Kh. this gives the \emph{tempora duarum horarum nocturnarum} (the times of two night hours); by \emph{tempora} equatorial degrees are meant here.}, add the result to the right ascension of the ascendant, and look up the longitude for this new right ascension in Tables 59–59$^{b}$; one then has the degree of the beginning of house II, and, increased by 180°, the degree of the beginning of house VIII, which is the nadir (\emph{naẓīr}) of that of house II. If one wants the beginning of house III (or IX), one adds the 6th part of the night arc once more to the right ascension found just now, and the sum is the right ascension of the beginning of house III (or IX); the same holds also for computing the beginning of house IV (or X). To obtain the beginning of house V (or XI), one must add to the right ascension of house IV the 6th part of the day arc of the ascendant (= $\tfrac{360^{\circ} - \text{night arc}}{6}$ = 60° − $\tfrac{\text{night arc}}{6}$), and again look up the longitude for this right ascension; this is the beginning of house V (or XI). One now proceeds in the same way for finding the beginnings of houses VI and VII; if the computation has been carried out correctly, the beginning of house VII must be the nadir of the beginning of house I, that is, of the ascendant.\par
One sees from this, then, that these twelve houses were of unequal size; still, houses I, II, III, VII, VIII and IX are congruent with one another, and so are houses IV, V, VI, X, XI and XII. What is peculiar is that smaller and larger houses fall both on the day arc and on the night arc. Each geographical latitude has its own size of the houses, and this changes again with the season; only at the equator are all the houses of equal size at every season\PrNote{2}{97}{At the time of the equinox this is the case at the other latitudes too.}.\par
In chapter 32 it is then also stated how one can determine the size (in degrees) of a \emph{temporal hour}, that is, both of a \emph{day hour} and of a \emph{night hour}; for this one needs the tables of the oblique ascensions for the latitude concerned, but these tables, as has been remarked before, are missing in this work. To make a trial of the beginnings of the twelve houses, we have determined the size of the temporal hour for Córdoba approximately by Batt.'s tables (II, 67), and found it = 12° 4′ for the morning of 23 Jan. 901, that is, for the ascendant 297° 3′ (= 27° 3′ of Capricorn)\PrNote{3}{97}{This value rests on the geographical latitude 38° 30′ for Córdoba; for we found afterwards, in the tables of the \emph{proiectio radiorum} (projection of the rays), that al-Majrīṭī took it to be so large.}; one can, to be sure, also compute it trigonometrically, by looking for the hour angle of the sun at its rising on the day concerned at Córdoba. The length of the double day hour is therefore 24° 8′, and the length of the double night hour = 35° 52′.\par
\Pg{98}By the precepts of our text (chapter 32), one has to add the length of the double night hour to the right ascension of the ascendant, which by Table 59 is = 29° 10′; this gives 65° 2′; for this right ascension one finds in the same table the longitude 3° 1′ of Pisces, and this is the beginning of house II counted from the ascendant. If one adds the amount of the double night hour once more to the right ascension 65° 2′, one obtains 100° 54′; to this belongs, in the same Table 59, the longitude 11° 54′ of Aries, and this is the beginning of house III. 35° 52′ added once more to 100° 54′ gives 136° 46′; to this belongs, in Table 59$^{a}$, the longitude 19° 19′ of Taurus, and this is the beginning of house IV. — Now one adds the length of the double day hour (= 24° 8′) to 136° 46′; this gives 160° 54′; to this belongs, in the same Table 59$^{a}$, the longitude 12° 25′ of Gemini, and this is the beginning of house V; 24° 8′ added once more to 160° 54′ gives 185° 2′; to this belongs, in the same table, the longitude 4° 36′ of Cancer, and this is the beginning of house VI; 24° 8′ added once more to 185° 2′ gives 209° 10′; to this belongs, in the same table, the longitude 27° 3′ of Cancer; this is the beginning of house VII, and it is the nadir of the ascendant, = 27° 3′ of Capricorn.\par
We therefore have the following values for the beginnings of the twelve houses:\par
\TTab{}{cccccc}{\emph{I and VII} & \emph{II and VIII} & \emph{III and IX} & \emph{IV and X} & \emph{V and XI} & \emph{VI and XII}\\
27° 3′ & 3° 1′ & 11° 54′ & 19° 19′ & 12° 25′ & 4° 36′\\
of Capricorn & of Pisces & of Aries & of Taurus & of Gemini & of Cancer\\
or & or & or & or & or & or\\
of Cancer & of Virgo & of Libra & of Scorpio & of Sagittarius & of Capricorn\\}
Now in our Table 88 we find, for the ascendant 27° 3′ of Capricorn, the following values for the beginnings of the twelve houses (the signs of the zodiac being left out):\par
\TTab{}{cccccc}{\emph{I and VII} & \emph{II and VIII} & \emph{III and IX} & \emph{IV and X} & \emph{V and XI} & \emph{VI and XII}\\
27° 3′ & 3° 8′ & 12° 2′ & 19° 31′ & 12° 33′ & 4° 36′\\}
The differences range between 0′ and 12′; they may come in the first place from a different length of the temporal hour, but errors of writing in the numbers may also be the cause.\par
For casting a horoscope at a birth etc. these tables were of great importance, and replaced laborious computations and observations that were not always possible: if one knew the mean and true places of the sun, the moon and the five planets from Tables 4–56, one could at once determine by Tables 79–90 in which of the twelve houses each of these heavenly bodies stood at the time concerned.\par
\ShHead{k37}{Chapter 37. On the places of the casting of the rays}{Chapter 37. On the places of the casting of the rays}{Chapter 37}
\LCen{(Text pp. 30–31, Tables 91–114.)}
\Pg{99}Of as great importance in astrology as the knowledge of the distribution of the twelve houses, or of greater importance still, was the determination of the \emph{proiectiones radiorum} (projections of the rays), that is, of those points of the ecliptic that stand 60°, 90° or 120° from a given point in the heavens, for example from a planet, or, in other words, that stand with it in \emph{sextile}, \emph{square} or \emph{trine aspect}. To these three \emph{aspects} are then added the \emph{conjunction} and the \emph{opposition} (the \emph{opposite aspect}). It is characteristic that Kh. devoted the greatest space of his tables precisely to this chapter: text and tables together take up 26 pages; this illustrates better than any other considerations or investigations the fact, known already, that the whole scientific work of antiquity\PrNote{1}{99}{At least from Ptol. on.} and of the Middle Ages in the field of astronomy was not an end in itself, but had only to supply the means for the needs of astrology. It is well known, moreover, that even \emph{Regiomontanus} wrote a work of his own on a related astrological subject\PrNote{2}{99}{\emph{Tabulae directionum profectionumque}, Augsburg 1490, Tübingen 1550.}, in which he likewise (Problema 31) deals with the question of determining the \emph{place} of the \emph{casting of the rays} (\emph{radiatio}).\par
For determining these places too there were various routes, for whose details I must again refer to Batt.\PrNote{3}{99}{Ed. Nallino, I, 307–313.}. The simplest were those that neglected the latitude of the planets, that is, assumed them to lie in the ecliptic; the most obvious thing then, naturally, was to go 60° (or 90° or 120°) forwards or backwards in the ecliptic from the planet, and one had the two points (the left and the right) of the sextile aspect (or of the square or the trine aspect): this primitive route was taken, for example, by al-Qabīṣī (Alcabitius) and Abraham ibn ʿEzra\PrNote{4}{99}{Ibid., I, 309.}. Others, for example the Greek astrologer Dorotheus, are said, according to Ibn Hibintā, to have measured the place of the casting of the rays not on the ecliptic but on the equator; that is, they regarded as the radius of the sextile aspect the arc of the equator that was equal to the difference: right ascension of the planet minus right ascension of [longitude of the planet ± 60°], or conversely; in this way they came to the same point of the ecliptic as those named before. — Ptol. took a somewhat more complicated route in the \emph{Quadripartitum}\PrNote{5}{99}{Ibid., I, 311.}, but likewise neglected the latitude of the planets. — The first to take it into account seems to have been Batt., who set up the formula\par
\LCen{$\displaystyle \mathrm{crd.}\,x = \sqrt{R\cdot\frac{\mathrm{crd.}^{2}\,60^{\circ}-\mathrm{crd.}^{2}\,b}{\cos b}}\,,$}
where \emph{b} is the latitude of the planet and \emph{x} the arc of the ecliptic that corresponds to the hypotenuse 60° (the radius of the sextile aspect); this formula already occurs implicitly in the problem of determining the distance of two stars from their latitudes and longitudes, and can, as Nallino has shown\PrNote{6}{99}{Ibid., I, 307–308.}, easily be transformed into the formula\par
\LCen{$\displaystyle \cos x = \frac{\cos 60^{\circ}}{\cos b}\,,$}
which follows at once from the right spherical triangle \emph{ABC} by the formula $\cos c = \cos a\cdot\cos b$, which Batt. did not yet know.\par
\SuFig{99}
\Pg{100}Which route, then, did Kh. take? From what Nallino\PrNote{1}{100}{Ibid., I, 312.} quotes from Ibn Hibintā one would have to conclude that Kh. proceeded roughly as was reported above of Dorotheus, except that he converted the right ascension of the arc of the equator back into degrees of the ecliptic, and then took this arc of the ecliptic as the radius of the sextile aspect. But the tables before us here differ essentially, both in arrangement and in content, from Kh.'s tables as Ibn Hibintā has handed them down to us, a sample of which Nallino very kindly sent me: first, those go only from 10° to 10° of the signs, ours from 5° to 5°; secondly, they do not give in each case the whole oblique ascension\Note{The print has «Rectascension» (right ascension) here and in the next clause; Suter's list of misprints corrects both to «Ascensio obliqua» (oblique ascension). It leaves the footnote to this passage, whose numbers are right ascensions, as it stands.} counted from the vernal point, but only the oblique ascension of each sign by itself\PrNote{2}{100}{That is, for example, the right ascension of Aries, that is, of 30°, is 27° 54′, that of Aries and Taurus together, that is, of 60°, is 57° 48′; hence that of Taurus alone is equal to the difference of these numbers, that is, = 29° 54′.}; the numbers for the sextile, square and trine aspects are also different. Our tables take as their basis the \emph{ascensiones obliquae} (oblique ascensions) for the latitude of \emph{Córdoba}, which Maslama gives as 38° 30′; Kh.'s tables for the \emph{proiectiones radiorum} have therefore likewise been reworked for Córdoba. But now a difficult problem arises for us: the oblique ascensions agree in each case only with the numbers of the first three columns; after that they differ rather strongly. Let us give an example of this:\par
Table 91, first line, has the following numbers:\par
\TTab{}{lcccccc}{\emph{Gradus} & \emph{Aries} & \emph{Taurus} & \emph{Gemini} & \emph{Cancer} & \emph{Leo} & \emph{Virgo}\\
\begin{tabular}[b]{@{}c@{}}\emph{aequales}\\\emph{(equal degrees)}\end{tabular} & \emph{(Libra)} & \emph{(Scorpius)} & \emph{(Sagittar.)} & \emph{(Capricorn.)} & \emph{(Aquar.)} & \emph{(Pisces)}\\
5° & 2° 58′ & 21° 50′ & 45° 20′ & 76° 0′ & 106° 32′ & 131° 9′\\
\multicolumn{7}{c}{\begin{tabular}[b]{@{}c@{}}But the oblique ascensions of the first 5 degrees of each sign\\are, for the latitude 38° 30′:\end{tabular}}\\
 & 3° 0′ & 21° 55′ & 45° 5′ & 75° 18′ & 111° 24′ & 149° 2′\\}
These deviations in the last three to four columns show themselves everywhere; where do they come from? I have not so far succeeded in explaining this, and the way in which the tables were computed is therefore still obscure to me; but from the rules of the text, very short as they are and often disfigured by the corrupt Latin translation, I have found out how one must use the tables to determine the place of the casting of the rays. I give three \emph{examples} of this:\par
1. To compute the place one needs in the first place the \emph{horoscope}\PrNote{3}{100}{\emph{Horoscopus} = \emph{ascendens} (the ascendant).}, that is, the degree of the ecliptic that rises at the given time (of the computation); let it be 55° (= 25° of Taurus); in the second place the \emph{longitude} of the planet; let it be 65° (5° of Gemini). One now first looks up in the tables the field (\emph{area}) that corresponds to the horoscope 25° of Taurus; it is the field on Table 94 headed \emph{Viginti quinque gradus tauri} (twenty-five degrees of Taurus); one then enters this field with the longitude of the planet, 5° of Gemini, that is, one looks for 5° in the first column and goes horizontally along to the column that is headed at the top Gemini / Sagittar.; here one finds \Pg{101}the number 26° 45′; to this one must add the number that stands at the head of this field at \emph{Exagonum} (sextile aspect), that is, 53° 30′\PrNote{1}{101}{This, naturally, when one is looking for the sextile aspect; if one is looking for the square or the trine aspect, one must add the number that stands at the head of the field at \emph{Tetragonum} or \emph{Trigonum} respectively.}; this gives 80° 15′. One looks for this number in the same field among the numbers of the six lines and six columns, and finds the next higher, 80° 23′, in the 5th line, 4th column; to it belongs (it is taken as an \emph{ascensio obliqua}) the longitude 25° of Cancer; for the difference 80° 23′ − 80° 15′ = 8′ the interpolation gives the number 7′, and so the place (= the longitude) of the \emph{left sextile aspect} is = 24° 53′ of Cancer\PrNote{2}{101}{This, then, is c. 10° less than would result if one simply counted 60° forwards on the ecliptic from the place of the planet; one would then come to 5° of Leo.}. If one wants the place of the right sextile aspect, one must look for the place of the left trine aspect and add 180° to it.\par
2. \emph{Horoscope} = 317° (= 17° of Aquarius), \emph{longitude} of the planet = 138° (= 18° of Leo). In the field of Table 111 headed \emph{Quindecim gradus Aquarii} (fifteen degrees of Aquarius) one finds for 18° of Leo, with the help of interpolation, the number 14° 16′; adding to it the number that stands at the head of the field at \emph{Exagonum}, 49° 28′, gives 63° 44′; for this number one finds in the same field, with the help of interpolation, the longitude 3° 40′ of Scorpio. But since the horoscope is not 15° but 17° of Aquarius, one must also determine the sextile aspect for 20° of Aquarius; by the same procedure one finds it in the next field (Table 112) = 3° 55′ of Scorpio; the difference of the two values is therefore 15′ for 5° of the horoscope, and so 6′ for 2° (from 15° to 17°); this, added to 3° 40′, gives 3° 46′ of Scorpio for the place sought of the \emph{left sextile aspect}.\par
3. \emph{Horoscope} = 335° (= 5° of Pisces), \emph{longitude} of the planet = 115° (= 25° of Cancer). In the field of Table 113 headed \emph{Quinque gradus Piscium} (five degrees of Pisces) one finds for 25° of Cancer the number 117° 13′; adding to it the number that stands at \emph{Exagonum}, 48° 19′, gives 165° 32′; this number is no longer found in this field, whose highest number is 144° 58′; one subtracts this from the number obtained, and 20° 34′ remains; for this one finds in the 1st–2nd column of the same field, with the help of interpolation, the longitude 3° 45′ of Libra as the place of the \emph{left sextile aspect}.\par
When one has determined the \emph{left} sextile, square and trine aspects in this way, one finds the \emph{right} ones by the rules:\par
\TTab{}{llll}{The right & trine aspect & is the nadir of the left & sextile aspect.\\
The right & square aspect & is the nadir of the left & square aspect.\\
The right & sextile aspect & is the nadir of the left & trine aspect.\\}
Thus in the 1st example the right trine aspect is = 24° 53′ of Capricorn. In the three examples given, all the cases are shown that can possibly occur in these determinations and that are taken into account in the rules of the text.\par
\Pg{102}Kh.'s method probably belongs to the category named by \emph{Regiomontanus} (l. c.), of which he says: \emph{Alii autem exequuntur id negotium per ascensiones quidem rectas stella meridianum tenente, per obliquas autem ascensiones regionis, si in oriente extiterit, aut per descensiones si in occidente} (others, however, carry out this business by the right ascensions when the star holds the meridian, but by the oblique ascensions of the region if it is in the east, or by the descensions if it is in the west); only, Kh. does not treat separately the case where the star is in the meridian.\par
One must admit that these tables of Kh.'s were very convenient for the astrologers in determining the various aspects; only, they may have left something to be desired as regards accuracy.\par
With this the commentary on the text and the tables, as far as these agree in the manuscripts C, O and N, is ended. But Ms. O contains two further tables at the end (fol. 158$^{r}$ and 158$^{v}$), which Bjørnbo had not taken into his copy at all; he probably overlooked the sentence \emph{Explicit ezich} (here ends the zīj), etc., which stands at the end of Table 116, and therefore took these two tables for appendages added by a copyist that did not belong to the present work. It must be admitted that this would well be possible; but I think it more probable that these tables, since they do stand in some connection with the preceding astrological tables, formed the end of Maslama's recension of Kh.'s tables, especially as the second table (as the astrological rose) is also found among Batt.'s \emph{tabulae spuriae}\PrNote{1}{102}{Ed. Nallino, II, 299. [\emph{Translator:} The print has no call for this note in the text; it is placed here, where the note gives the page of the astrological rose among the \emph{tabulae spuriae}.]}, which all derive from Maslama. In the two following (unnumbered) final chapters I therefore give a short description and explanation of these two tables.\par
\ChHead{K24-9}{On the conversion of the years of birth}{On the conversion of the years of birth}{On the conversion of …}
\LCen{(Table 115.)}
Table 115 teaches how to determine the place in the heavens that the sun occupies after a number of full years have elapsed, for example on the 35th birthday of a person, or, in other words, how many degrees (or how much time) it still has to run until it has arrived again at the same point (fixed star) at which it stood at the birth. Understood from the purely astronomical standpoint, one can also regard this table as a table for converting civil (Julian) years into sidereal years. Batt. has (II, 188) a similar table for converting civil years into tropical years, but its \emph{anni collecti} proceed from 20 to 20 instead of from 10 to 10 as in our table, and the excesses over the full civil years are given only in degrees of arc, whereas in our table they are also given in measure of time.\par
\emph{Example:} Someone was born on 4 January 962 at a certain hour; how much time must he still wait, from the same hour of 4 Jan. 997, until the sun has arrived at the same place in the heavens, that is, at the same fixed star, at which it stood at the moment of the birth?\par
\Pg{103}Table 115 gives for 30 years (in the column \emph{anni deceni}, the years by tens) 7$^{d}$ 18$^{h}$ 4$^{m}$, for 5 years (in the column \emph{anni singulares}, the single years) 1$^{d}$ 7$^{h}$ 1$^{m}$, together 9$^{d}$ 1$^{h}$ 5$^{m}$. Only 9$^{d}$ 1$^{h}$ 5$^{m}$ after his 35th birthday\Note{Table 115 counts the excess over years of 365 days: with al-Khwārizmī's year of 365.2584375 days (p. 42), 30 years exceed 30 × 365 days by 7$^{d}$ 18$^{h}$ 4$^{m}$, and 5 years exceed 5 × 365 days by 1$^{d}$ 7$^{h}$ 1$^{m}$. From 4 January 962 to 4 January 997 the Julian calendar counts 35 × 365 days and 9 leap days; the 9$^{d}$ 1$^{h}$ 5$^{m}$ thus run from 26 December 996, the end of 35 years of 365 days, and the sun returns to its place of the birth 1$^{h}$ 5$^{m}$ after the same hour of 4 January 997. The «civil (Julian) years» of p. 102 are likewise years of 365 days.}, then, does the sun stand at the same fixed star as at his birth. This time, however, undergoes a further correction through the determination of the \emph{true} place of the sun, for the place found is only the \emph{mean} one; but I shall not go into this further, and refer for it to Batt. I, 148. The second half of the table gives the path still to be run by the sun in degrees, minutes and seconds. — These \emph{revolutiones} or \emph{conversiones annorum nativitatum} (revolutions or conversions of the years of the nativities), and likewise the \emph{revolutiones annorum mundi} (or \emph{civitatum}) (revolutions of the years of the world, or of the cities), played a great part in the astrology of antiquity and of the Middle Ages\PrNote{1}{103}{Compare Batt., ed. Nallino, I, 304–305.}.\par
It is still to be mentioned here that in this table the excess of the sidereal year over the civil year is taken as 6$^{h}$ 12$^{m}$, or, if we convert the 93° 2′ 15″ of the last column into time, more exactly as 6$^{h}$ 12$^{m}$ 9$^{s}$, whereas by chapters 20 and 21 6$^{h}$ 13$^{m}$ 2$^{s}$ would have been expected. The value of 6$^{h}$ 12$^{m}$ 9$^{s}$ corresponds, according to the statements of various Arab astronomers, to the length of the sidereal year in the Arabic \emph{Sindhind}; Maslama al-Majrīṭī too, then, seems to have adopted this value, and so not to have followed Kh. in this.\PrNote{2}{103}{See above, pp. 42 and 65.}\par
\ChHead{K24-15}{On the domicilia, exaltationes, decani, etc. (the houses, exaltations, decans, etc.) of the planets}{On the domicilia, exaltationes, decani, etc. (the houses, exaltations, decans, etc.) of the planets}{On the domicilia …}
\LCen{(Table 116.)}
This table is on the whole identical with the \emph{astrological rose} in Batt., as I have already mentioned above; but in single points, which are still to be named, the two differ from each other.\par
The 1st column\PrNote{3}{103}{For convenience of citation I have provided the columns of the upper half of the table with numbers, which are missing in the Ms.} contains the twelve signs of the zodiac, which in the rose named stand outside the outermost circle, which is accordingly divided into twelve sectors. In the 2nd column stand the lords (\emph{domini}) of the corresponding houses (\emph{domicilia}) of the 1st column; it would therefore rather have to be headed \emph{domini} instead of \emph{domicilia}; thus the Ram (\emph{Aries}) is the house of \emph{Mars}, or \emph{Mars} is the lord of the house of the \emph{Ram}, \emph{Venus} that of the \emph{Bull} (\emph{Taurus}), and so on. The sun and the moon have only \emph{one} house each, but the five planets \emph{two} each; thus besides the \emph{Ram} the \emph{Scorpion} too is the house of \emph{Mars}, and besides the \emph{Bull} the \emph{Balance} (\emph{Libra}) too is the house of \emph{Venus}. — These \emph{domini} (Arab. \emph{ṣāḥib} or \emph{rabb}) stand in Batt.'s rose in the second innermost circle.\par
In the 4th column, headed \emph{alienatio} (estrangement), stand the planets that are in the so-called \emph{detriment} (\emph{detrimentum}, Arab. \emph{wabāl}) in the corresponding sign of the zodiac; a planet is in its detriment in the house that is 180° distant from its domicilium, or that is the nadir of its domicilium; it is then, as it were, estranged from this, hence the name \emph{alienatio}, which I have not so far found in any other medieval astrologer. Thus \emph{Venus} is in her \emph{detriment} in the \emph{Ram} and the \emph{Scorpion}, because her houses are the Balance and the Bull, \emph{Mars} in the \emph{Bull} and in the \emph{Balance} in \Pg{104}his \emph{detriment}, because his houses are the Scorpion and the Ram. — These \emph{alienationes} are missing in Batt.'s rose.\par
Columns 3 and 5 contain the so-called \emph{exaltations} (\emph{dignitates}, \emph{exaltationes}, Arab. \emph{sharaf}, pl. \emph{ashrāf}) and \emph{dejections} (\emph{deiectiones}, \emph{casus}, Arab. \emph{hubūṭ}), or rather the planets that are in exaltation or in dejection (fall) in the corresponding sign of the 1st column. Thus, for example, \emph{Jupiter} is in \emph{exaltation} in the \emph{Crab} (\emph{Cancer}), that is, in this sign he has the highest power, the greatest influence; on the other hand he is in \emph{dejection} or in \emph{fall} in the \emph{Goat} (\emph{Capricornus}), the sign that stands 180° from the Crab; in this sign he has the least influence, or none at all. \emph{Saturn} is in \emph{exaltation} in the \emph{Balance}, but in \emph{fall} in the \emph{Ram}. In the Lion and the Water-bearer (\emph{Aquarius}) no planet stands in exaltation and none in fall, in the Bull none in fall, in the Scorpion none in exaltation. Besides the sun, the moon and the five planets, the nodes of the moon, the dragon's head and the dragon's tail, also have their exaltationes and casus. To the 3rd column corresponds the innermost circle of Batt.'s rose; the 5th column is missing in it. In the rose there is also given the degree of the sign in which the planet reaches the maximum of its power (for example Venus in the 27th degree of the Fishes); these degrees are missing in our table. The headings of these columns too, \emph{regnum} (kingship) for \emph{dignitas} or \emph{exaltatio}, and \emph{servitus} (servitude) for \emph{casus} or \emph{deiectio}, we meet here for the first time.\par
Columns 6 and 7 contain the \emph{lords} or \emph{rulers} (here called \emph{Judices}, judges) of the so-called \emph{triplicities} (here called \emph{trigonalia}), that is, of the sets of three signs of the zodiac that form the corners of an equilateral triangle. Thus, for example, the \emph{Ram}, the \emph{Lion} and the \emph{Archer} form a \emph{triplicity} (that is, they stand in trine aspect to one another), and their lords (\emph{Judices}, \emph{domini}) are the \emph{sun}, \emph{Jupiter} and \emph{Saturn} by \emph{day}, and \emph{Jupiter}, the \emph{sun} and \emph{Saturn} by \emph{night}. Strictly, only the first two are the lords; the third, Saturn, is only their (somewhat subordinate) companion. These \emph{Judices} (\emph{domini}) of the triplicities are found in the astrological rose in the second outermost ring, and there too for day and for night.\par
The lower half of the table contains on the left the so-called \emph{facies} (faces) (\emph{decani}, Arab. \emph{wajh}, pl. \emph{wujūh}) and their lords (\emph{domini}). For each sign of the zodiac is divided into three equal parts of 10° each, and to each of these parts a planet (the sun and the moon included) is assigned as lord. This distribution was not carried out on the same principle by all the peoples who have occupied themselves with astrology; the distribution given here is the Egyptian-Greek one\PrNote{1}{104}{Ptolemy excepted, who does not know the \emph{facies}.}, which has been adopted by most of the Arab astrologers: to the first decan of the Ram its lord, Mars, is assigned, to the second the sun, to the third Venus, to the first decan of the Bull Mercury, and so on, always in the old order of these heavenly bodies: Saturn, Jupiter, Mars, sun, Venus, Mercury, moon. — The astrological rose contains the facies in the 3rd (middle) ring, distributed in the same way as in our table.\par
\Pg{105}On the right in the lower half of the table the \emph{bounds} (\emph{termini}, here called \emph{fines}, Arab. \emph{ḥadd}, pl. \emph{ḥudūd}) are entered. Each sign of the zodiac is also divided into five parts, in general unequal, and to each of them one of the five planets (the sun and the moon drop out here) is assigned as lord. Thus to the first 6° of the Ram \emph{Jupiter} is assigned, to the next 6° \emph{Venus}, to the following 8° \emph{Mercury}, to the further 5° \emph{Mars} and to the last 5° \emph{Saturn}. Here too various systems of distribution existed; the one followed here differs from that of Batt.'s rose (in the outermost ring), and seems to be the system that Nallino\PrNote{1}{105}{Batt. II, 309.} ascribes to the Egyptians, which was also adopted by most of the Arab astrologers. The title of this part of the table is \emph{Fines secundum Medos} (the bounds according to the Medes); the author, then, ascribes this method of distribution to the Medes; does he mean by this the Babylonians or the Persians? Batt. in his tables of kings (II, 2) calls a Darius, the predecessor of Cyrus, a Mede (\emph{Medus}), and so does al-Bīrūnī in his Chronology.\PrNote{2}{105}{Ed. Sachau, English translation, p. 101.}\par
For further details concerning these astrological notions I refer, besides the Latin editions of Greek and Arab astrologers such as Ptol., Albumasar, Alcabitius, Albohazen, etc., also to the following writings: Batt., ed. Nallino, II, 309–314; Loth, \emph{Al-Kindi als Astrolog}, in \emph{Morgenländische Forschungen}, Festschrift f. H. L. Fleischer, Leipzig 1875; Dieterici, \emph{Die Propädeutik der Araber im 10. Jahrh.}, Berlin 1865, pp. 46–85; Boll, \emph{Sphaera}, Leipzig 1903; Bouché-Leclercq, \emph{L'astrologie grecque}, Paris 1899; Uhlemann, \emph{Grundzüge der Astronomie und Astrologie der Alten, besonders der Aegypter}, Leipzig 1857.\par
\Pg{106}If at the end we try to survey what the study of this work has yielded us about the sources that Kh. followed, we must admit that the result is not a decided one, and is certain only in a few points. It is certain that in determining the \emph{mean places} of the planets he adopted the \emph{Indo-Persian} procedure, that is, took the sidereal year as his basis; further, that in the size of the \emph{obliquity} of the \emph{ecliptic} he followed Ptol. It is very probable\PrNote{3}{105}{See above, p. 32.} that in computing the \emph{equations} of the \emph{planets} he went the way of the \emph{Persians}, that is, of the \emph{Tables} of the \emph{Shāh}, which in turn are based on the \emph{Siddhāntas} of the \emph{Indians}; on which of them cannot be said with certainty. \emph{Persian} traces we notice, further, in the tables of the \emph{true} or \emph{unequal motion} of the sun and the moon, as the retention of the expression \emph{buht}, which Batt. does not know, proves. In the tables of the \emph{conjunctions} and \emph{oppositions} (\emph{syzygies}) Kh. (or Maslama?) probably followed mainly Ptol.; in the computation of the \emph{eclipses} and of the \emph{parallax of the moon} we again find an approach to the \emph{Indians}. That Kh. may have kept more to the indirect Persian sources than to the direct Indian ones is probable, and also easily explained, since he was indeed a Persian by birth; it is also possible that in the first edition of his tables he leaned still more on the Indian \emph{Siddhāntas}, and in the second more on the \emph{Tables} of the \emph{Shāh}, on Ptol., and perhaps also on the \emph{tested tables} of al-Maʾmūn's astronomers.\par
Our knowledge of the changes that Maslama al-Majrīṭī made in Kh.'s tables is likewise deficient in certain points. We can assert with certainty only that Maslama, in the tables for determining the \emph{mean places} of the planets, replaced the \emph{Persian era} of Yazdegerd by the \emph{Muslim} one, and that he reworked for the meridian and the latitude of \emph{Córdoba} the tables of the \emph{syzygies}, the \emph{eclipses} and the \emph{parallax of the moon} (if these were present at all in Kh.'s original work), and likewise the tables of the \emph{distribution} of the twelve \emph{astrological houses} and those of the \emph{proiectiones radiorum}. As for the latter tables, he made, according to what we know from Ibn Hibintā (see above, p. 100), some further changes in them. Added by Maslama himself are perhaps (this too is not certain) some of Tables 1 to 3$^{a}$ (see above, pp. 40–41), Table 60 of the \emph{cotangents}, Tables 67–68 of the \emph{equation of time}, and the two last Tables 115 and 116, on the \emph{conversion} of the \emph{years of birth} and on the \emph{domicilia}, \emph{exaltationes}, etc.\par
To make the judgement of what Kh.'s work may originally have contained, and what not, more difficult still, there is finally the further fact that the translator (or translators), perhaps also later revisers and arrangers of the translation (Robert of Chester), or copyists too, made additions to the text and also to some of the tables, and that these additions are not always as easy to recognize as such as is the case with some passages of the text that were discussed above, pp. 35 and 37.\par
But in spite of this manifold work of collaboration and alteration on these tables, they nevertheless keep, even in the form in which they lie before us, a value beside those of Batt. that is not to be underrated: they very probably form the basis of later Western Arabic tables, and so perhaps also of certain tables of the Christian Middle Ages; direct proofs of this view, to be sure, we cannot yet bring forward, but they may well still be found; perhaps it is precisely the tables of Roger of Hereford mentioned in the introduction that rest on the present ones. They show us further, very clearly, the great progress that Arabic astronomy made from Kh. to Batt.: in the latter, trigonometric formulas and mathematical proofs for the problems; in the former, only bare, short rules without any explanation, and very few traces of trigonometric derivation. If, then, on the one hand the greatness of the work of the most important Arab astronomer stands out all the more brilliantly through the publication of these tables, on the other hand they prove in turn that even at that time one knew how to produce, with quite elementary mathematical means, astronomical tables that, as we have seen, were able to satisfy no small demands of accuracy.\par
\TabStart\renewcommand{\Other}{la}
\begin{ZTab}{109}{146.0mm}{\Drop{zi-en-t1}{2}{Table 1}}{Table 1}{\small\raggedright\textbf{Table 1.} The Roman years in multiples of 28 (the solar cycle) and the intervals between the eras, in years, months and days.\par}\vskip 5pt
{\centering\small 
\begin{tabular}{>{\centering\arraybackslash}p{9.32mm}>{\centering\arraybackslash}p{9.32mm}>{\centering\arraybackslash}p{9.32mm}>{\centering\arraybackslash}p{9.32mm}>{\centering\arraybackslash}p{9.32mm}!{\ZV}>{\ZL\arraybackslash}p{64.82mm}!{\ZV}>{\centering\arraybackslash}p{9.72mm}!{\ZV}>{\centering\arraybackslash}p{12.15mm}!{\ZV}>{\centering\arraybackslash}p{9.72mm}}\ZH
\multicolumn{5}{@{}c@{}!{\ZV}}{\vbox{\hbox to46.59mm{\EH{46.59mm}{Collected Roman years, to be divided by 28}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to64.82mm{\EH{64.82mm}{The times that passed between the reigns of different kings}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to9.72mm{\EH{9.72mm}{\Fit{0.91}{8.82mm}{Years}}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to12.15mm{\EH{12.15mm}{\Fit{0.91}{11.51mm}{months}}\hss}}} & \multicolumn{1}{@{}c@{}}{\vbox{\hbox to9.72mm{\EH{9.72mm}{days}\hss}}}\\[2pt]
\Z\Z{}28 & \Z\Z{}56 & \Z\Z{}84 & \Z{}112 & \Z{}140 & From the Flood to the reign of Yazdegerd & 3735 & 10 & \Z{}23\\
\Z{}168 & \Z{}196 & \Z{}224 & \Z{}252 & \Z{}280 & From King Nebuchadnezzar to that of Yazdegerd & 1379 & \Z{}3 & \Z\Z{}0\\
\Z{}308 & \Z{}336 & \Z{}364 & \Z{}392 & \Z{}420 & From the reign of Philip to that of Yazdegerd & \Z{}955 & \Z{}3 & \Z\Z{}0\\
\Z{}448 & \Z{}476 & \Z{}504 & \Z{}532 & \Z{}560 & From Alexander to the reign of Yazdegerd & \Z{}942 & \Z{}8 & \Z{}17\rlap{\textsuperscript{1}/\textsubscript{2}}\\
\Z{}588 & \Z{}616 & \Z{}644 & \Z{}672 & \Z{}700 & From the reign of Diocletian to that of Yazdegerd & \Z{}347 & \Z{}9 & \Z{}21\\
\Z{}728 & \Z{}756 & \Z{}784 & \Z{}812 & \Z{}840 & From the era of the Arabs to the reign of Yazdegerd & \Z\Z\Z{}9 & 11 & \Z\Z{}4\\
\Z{}868 & \Z{}896 & \Z{}924 & \Z{}952 & \Z{}980 & From Alexander to the era of the Arabs & \Z{}932 & \Z{}9 & \Z{}17\\
\end{tabular}\par}
\end{ZTab}
\begin{ZTab}{110}{146.0mm}{\Drop{zi-en-t2}{2}{Table 2}}{Table 2}{\small\raggedright\textbf{Table 2.} The weekdays of the collected and the single Arab years, the leap years, and the notae and lengths of the Arab months.\par}\vskip 5pt
{\centering\small \begin{tabular}{>{\centering\arraybackslash}p{18.95mm}!{\ZV}>{\centering\arraybackslash}p{17.23mm}!{\ZV}>{\centering\arraybackslash}p{17.23mm}!{\ZV}>{\centering\arraybackslash}p{17.23mm}>{\ZL\arraybackslash}p{17.23mm}!{\ZV}>{\ZL\arraybackslash}p{39.63mm}!{\ZV}>{\centering\arraybackslash}p{15.51mm}}\ZH
\multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to18.95mm{\EH{18.95mm}{Collected years of the Arabs}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to17.23mm{\EH{17.23mm}{Weekday}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to17.23mm{\EH{17.23mm}{Single years}\hss}}} & \multicolumn{2}{@{}c@{}!{\ZV}}{\vbox{\hbox to34.46mm{\EH{34.46mm}{Weekday}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to39.63mm{\EH{39.63mm}{Months of the Arabs (lunar months)}\hss}}} & \multicolumn{1}{@{}c@{}}{\vbox{\hbox to15.51mm{\EH{15.51mm}{\Fit{0.96}{14.32mm}{Weekday}}\hss}}}\\[2pt]
\Z{}30 & 5 & \Z{}1 & 4 &  & al-Muḥarram & 1\\
\Z{}60 & 3 & \Z{}2 & 1 & leap year & D. 30 & \\
\Z{}90 & 1 & \Z{}3 & 6 &  & Ṣafar & 3\\
120 & 6 & \Z{}4 & 3 & leap & 29 & \\
150 & 4 & \Z{}5 & 7 &  & Rabīʿ I & 4\\
180 & 2 & \Z{}6 & 5 &  & 30 & \\
210 & 7 & \Z{}7 & 2 & leap & Rabīʿ II & 6\\
240 & 5 & \Z{}8 & 7 &  & 29 & \\
270 & 3 & \Z{}9 & 4 &  & Jumādā I & 7\\
300 & 1 & 10 & 1 & leap & 30 & \\
330 & 6 & 11 & 6 &  & Jumādā II & 2\\
360 & 4 & 12 & 3 &  & 29 & \\
390 & 2 & 13 & 7 & leap & Rajab & 3\\
420 & 7 & 14 & 5 &  & 30 & \\
450 & 5 & 15 & 2 &  & Shaʿbān & 5\\
480 & 3 & 16 & 6 & leap & 29 & \\
510 & 1 & 17 & 4 &  & Ramaḍān & 6\\
540 & 6 & 18 & 1 &  & 30 & \\
570 & 4 & 19 & 6 & leap & Shawwāl & 1\\
600 & 2 & 20 & 3 &  & 29 & \\
630 & 7 & 21 & 7 &  & Dhū l-Qaʿda & 2\\
660 & 5 & 22 & 5 & leap & 30 & \\
690 & 3 & 23 & 2 &  & Dhū l-Ḥijja & 4\\
720 & 1 & 24 & 6 &  & 29 & \\
 &  & 25 & 4 & leap &  & \\
 &  & 26 & 1 &  &  & \\
 &  & 27 & 6 &  &  & \\
 &  & 28 & 3 & leap &  & \\
 &  & 29 & 7 &  &  & \\
 &  & 30 & 5 &  &  & \\\ZH\end{tabular}\par}
\end{ZTab}
\begin{ZTab}{111}{146.0mm}{\Drop{zi-en-t2a}{2}{Table 2a}}{Table 2a}{\small\raggedright\textbf{Table 2a.} The Persian months of the era of Yazdegerd, their days and their weekdays in the seven years of the weekly cycle.\par}\vskip 5pt
{\centering\small \begin{tabular}{>{\centering\arraybackslash}p{12.49mm}!{\ZV}>{\ZL\arraybackslash}p{30.60mm}!{\ZV}>{\centering\arraybackslash}p{12.49mm}!{\ZV}>{\centering\arraybackslash}p{12.49mm}>{\centering\arraybackslash}p{12.49mm}>{\centering\arraybackslash}p{12.49mm}>{\centering\arraybackslash}p{12.49mm}>{\centering\arraybackslash}p{12.49mm}>{\centering\arraybackslash}p{12.49mm}>{\centering\arraybackslash}p{12.49mm}}\ZH
\multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to12.49mm{\EH{12.49mm}{\Fit{0.86}{12.57mm}{Number of the month}}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to30.60mm{\EH{30.60mm}{Names of the months}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to12.49mm{\EH{12.49mm}{[Days]}\hss}}} & \multicolumn{7}{@{}c@{}}{\vbox{\hbox to87.42mm{\EH{87.42mm}{[Signs or weekdays]}\hss}}}\\[2pt]
 &  &  & 1 & 2 & 3 & 4 & 5 & 6 & 7\\
\Z{}1 & Farwardīn-māh & 30 & 3 & 4 & 5 & 6 & 7 & 1 & 2\\
\Z{}2 & Urdībihisht-māh & 30 & 5 & 6 & 7 & 1 & 2 & 3 & 4\\
\Z{}3 & Khurdād-māh & 30 & 7 & 1 & 2 & 3 & 4 & 5 & 6\\
\Z{}4 & Tīr-māh & 30 & 2 & 3 & 4 & 5 & 6 & 7 & 1\\
\Z{}5 & Murdād-māh & 30 & 4 & 5 & 6 & 7 & 1 & 2 & 3\\
\Z{}6 & Shahrīwar-māh & 30 & 6 & 7 & 1 & 2 & 3 & 4 & 5\\
\Z{}7 & Mihr-māh & 30 & 1 & 2 & 3 & 4 & 5 & 6 & 7\\
\Z{}8 & Ābān-māh & 35 & 3 & 4 & 5 & 6 & 7 & 1 & 2\\
\Z{}9 & Ādhar-māh & 30 & 3 & 4 & 5 & 6 & 7 & 1 & 2\\
10 & Day-māh & 30 & 5 & 6 & 7 & 1 & 2 & 3 & 4\\
11 & Bahman-māh & 30 & 7 & 1 & 2 & 3 & 4 & 5 & 6\\
12 & \Fit{0.98}{31.11mm}{Isfandārmudh-māh} & 30 & 2 & 3 & 4 & 5 & 6 & 7 & 1\\\ZH\end{tabular}\par}
\end{ZTab}
\begin{ZTab}{112}{163.2mm}{\Drop{zi-en-t2b}{2}{Table 2b}}{Table 2b}{\small\raggedright\textbf{Table 2b.} The Egyptian (Coptic) months, their days and the weekdays of their first days in the 28 years of the cycle, the leap years marked.\par}\vskip 5pt
{\centering\footnotesize \begin{tabular}{>{\centering\arraybackslash}p{8.58mm}!{\ZV}>{\centering\arraybackslash}p{11.44mm}!{\ZV}>{\centering\arraybackslash}p{11.44mm}!{\ZV}>{\centering\arraybackslash}p{11.44mm}!{\ZV}>{\centering\arraybackslash}p{11.44mm}!{\ZV}>{\centering\arraybackslash}p{11.44mm}!{\ZV}>{\centering\arraybackslash}p{11.44mm}!{\ZV}>{\centering\arraybackslash}p{11.44mm}!{\ZV}>{\centering\arraybackslash}p{11.44mm}!{\ZV}>{\centering\arraybackslash}p{11.44mm}!{\ZV}>{\centering\arraybackslash}p{11.44mm}!{\ZV}>{\centering\arraybackslash}p{11.44mm}!{\ZV}>{\centering\arraybackslash}p{11.44mm}!{\ZV}>{\ZL\arraybackslash}p{14.30mm}}\ZH
\multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to8.58mm{\EH{8.58mm}{\Fit{0.46}{15.11mm}{Remaining Egyptian years}}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to11.44mm{\EH{11.44mm}{1.}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to11.44mm{\EH{11.44mm}{2.}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to11.44mm{\EH{11.44mm}{3.}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to11.44mm{\EH{11.44mm}{4.}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to11.44mm{\EH{11.44mm}{5.}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to11.44mm{\EH{11.44mm}{6.}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to11.44mm{\EH{11.44mm}{7.}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to11.44mm{\EH{11.44mm}{8.}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to11.44mm{\EH{11.44mm}{9.}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to11.44mm{\EH{11.44mm}{10.}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to11.44mm{\EH{11.44mm}{11.}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to11.44mm{\EH{11.44mm}{12.}\hss}}} & \multicolumn{1}{@{}c@{}}{\vbox{\hbox to14.30mm{\EH{14.30mm}{Leap years}\hss}}}\\[2pt]
 & 30 & 30 & 30 & 30 & 30 & 30 & 30 & 30 & 30 & 30 & 30 & \Z{}35\rlap{\textsuperscript{1}/\textsubscript{4}} & \\
\end{tabular}\par}
\end{ZTab}
\begin{ZTab}{113}{160.3mm}{\Drop{zi-en-t3}{2}{Table 3}}{Table 3}{\small\raggedright\textbf{Table 3.} The conversion of the Arab years into the years of Alexander: the collected and the single Arab years and the Arab months in years, months, days and quarter days of Alexander, and the Roman years in multiples of 28.\par}\vskip 5pt
{\centering\footnotesize \begin{tabular}{>{\centering\arraybackslash}p{10.88mm}!{\ZV}>{\centering\arraybackslash}p{9.89mm}>{\centering\arraybackslash}p{11.87mm}>{\centering\arraybackslash}p{8.90mm}>{\centering\arraybackslash}p{9.89mm}!{\ZV}>{\centering\arraybackslash}p{9.89mm}!{\ZV}>{\centering\arraybackslash}p{9.89mm}>{\centering\arraybackslash}p{11.87mm}>{\centering\arraybackslash}p{8.90mm}>{\centering\arraybackslash}p{9.89mm}!{\ZV}>{\ZL\arraybackslash}p{22.75mm}!{\ZV}>{\centering\arraybackslash}p{11.87mm}>{\centering\arraybackslash}p{8.90mm}!{\ZV}>{\centering\arraybackslash}p{11.87mm}}\ZH
\multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to10.88mm{\EH{10.88mm}{\Fit{0.71}{13.00mm}{Collected years of the Arabs}}\hss}}} & \multicolumn{4}{@{}c@{}!{\ZV}}{\vbox{\hbox to40.56mm{\EH{40.56mm}{Collected years of Alexander, with the leap years}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to9.89mm{\EH{9.89mm}{\Fit{0.97}{8.42mm}{Single years of the Arabs}}\hss}}} & \multicolumn{4}{@{}c@{}!{\ZV}}{\vbox{\hbox to40.56mm{\EH{40.56mm}{Single years of Alexander}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to22.75mm{\EH{22.75mm}{Months of the Arabs}\hss}}} & \multicolumn{2}{@{}c@{}!{\ZV}}{\vbox{\hbox to20.78mm{\EH{20.78mm}{The months together}\hss}}} & \multicolumn{1}{@{}c@{}}{\vbox{\hbox to11.87mm{\EH{11.87mm}{\Fit{0.99}{10.29mm}{Roman years to be divided by 28}}\hss}}}\\[2pt]
 & Years & \Fit{0.96}{12.43mm}{Months} & Days & Parts &  & Years & \Fit{0.96}{12.43mm}{Months} & Days & Parts & \multicolumn{1}{>{\centering\arraybackslash}p{22.75mm}!{\ZV}}{} & \Fit{0.96}{12.43mm}{Months} & Days & \\
\ZH
Epoch & \Z{}932 & \Z{}9 & 17 & 0 & \Z{}1 & \Z{}0 & 11 & 24 & 0 &  &  &  & \\
\Z{}30 & \Z{}961 & 10 & 25 & \textsuperscript{3}/\textsubscript{4} & \Z{}2 & \Z{}1 & 11 & 13 & \textsuperscript{3}/\textsubscript{4} & al-Muḥarram & \Z{}1 & \Z{}0 & 1400\\
\Z{}60 & \Z{}990 & 12 & \Z{}4 & \textsuperscript{1}/\textsubscript{2} & \Z{}3 & \Z{}2 & 11 & \Z{}2 & \textsuperscript{1}/\textsubscript{2} &  &  &  & 1428\\
\end{tabular}\par}
\end{ZTab}
\begin{ZTab}{114}{160.3mm}{\Drop{zi-en-t3a}{2}{Table 3a}}{Table 3a}{\small\raggedright\textbf{Table 3a.} The Syrian (Roman) months, their days and the weekdays of their first days in the 28 years of the cycle, the leap years marked.\par}\vskip 5pt
{\centering\footnotesize \begin{tabular}{>{\centering\arraybackslash}p{16.08mm}!{\ZV}>{\centering\arraybackslash}p{11.06mm}!{\ZV}>{\centering\arraybackslash}p{11.06mm}!{\ZV}>{\centering\arraybackslash}p{12.56mm}!{\ZV}>{\ZL\arraybackslash}p{12.56mm}!{\ZV}>{\centering\arraybackslash}p{12.56mm}!{\ZV}>{\centering\arraybackslash}p{10.05mm}!{\ZV}>{\centering\arraybackslash}p{10.05mm}!{\ZV}>{\centering\arraybackslash}p{10.05mm}!{\ZV}>{\centering\arraybackslash}p{10.05mm}!{\ZV}>{\centering\arraybackslash}p{10.05mm}>{\centering\arraybackslash}p{10.05mm}!{\ZV}>{\centering\arraybackslash}p{10.05mm}!{\ZV}>{\centering\arraybackslash}p{11.06mm}}\ZH
\multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to16.08mm{\EH{16.08mm}{Single Roman years}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to11.06mm{\EH{11.06mm}{\Fit{0.92}{10.21mm}{Tishrīn I}}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to11.06mm{\EH{11.06mm}{\Fit{0.92}{10.21mm}{Tishrīn II}}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to12.56mm{\EH{12.56mm}{Kānūn I}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to12.56mm{\EH{12.56mm}{Leap years}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to12.56mm{\EH{12.56mm}{Kānūn II}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to10.05mm{\EH{10.05mm}{\Fit{0.83}{10.06mm}{Shubāṭ}}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to10.05mm{\EH{10.05mm}{\Fit{0.94}{8.87mm}{Ādhār}}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to10.05mm{\EH{10.05mm}{Nīsān}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to10.05mm{\EH{10.05mm}{\Fit{0.96}{8.68mm}{Ayyār}}\hss}}} & \multicolumn{2}{@{}c@{}!{\ZV}}{\vbox{\hbox to20.10mm{\EH{10.05mm}{\Fit{0.76}{10.99mm}{Ḥazīrān}}\EH{10.05mm}{\Fit{0.67}{12.47mm}{Tammūz}}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to10.05mm{\EH{10.05mm}{Āb}\hss}}} & \multicolumn{1}{@{}c@{}}{\vbox{\hbox to11.06mm{\EH{11.06mm}{Aylūl}\hss}}}\\[2pt]
 & 31 & 30 & \Z{}31\rlap{\textsuperscript{1}/\textsubscript{4}} &  & 31 & 28 & 31 & 30 & 31 & 30 & 31 & 31 & 30\\
\end{tabular}\par}
\end{ZTab}
\begin{ZTab}{115}{160.3mm}{\Drop{zi-en-t4}{2}{Table 4}}{Table 4}{\small\raggedright\textbf{Table 4.} The mean motion of the sun in the collected and the single Arab years and in the Arab months, in signs, degrees, minutes and seconds, and the mean sun at the entries of the signs.\par}\vskip 5pt
{\centering\footnotesize \begin{tabular}{>{\centering\arraybackslash}p{13.72mm}!{\ZV}>{\centering\arraybackslash}p{8.45mm}>{\centering\arraybackslash}p{8.45mm}>{\centering\arraybackslash}p{9.50mm}!{\ZV}>{\centering\arraybackslash}p{9.50mm}!{\ZV}>{\centering\arraybackslash}p{10.56mm}!{\ZV}>{\centering\arraybackslash}p{8.45mm}>{\centering\arraybackslash}p{8.45mm}>{\centering\arraybackslash}p{9.50mm}!{\ZV}>{\centering\arraybackslash}p{9.50mm}!{\ZV}>{\ZL\arraybackslash}p{25.34mm}!{\ZV}>{\centering\arraybackslash}p{8.45mm}>{\centering\arraybackslash}p{8.45mm}>{\centering\arraybackslash}p{9.50mm}!{\ZV}>{\centering\arraybackslash}p{9.50mm}}\ZH
\multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to13.72mm{\EH{13.72mm}{\Fit{0.93}{12.97mm}{Collected years}}\hss}}} & \multicolumn{3}{@{}c@{}!{\ZV}}{\vbox{\hbox to26.39mm{\EH{26.39mm}{Mean motion of the sun in the collected years}\hss}\vskip1pt \hbox to26.39mm{\EH{8.45mm}{\Fit{0.91}{7.38mm}{Signs}}\EH{8.45mm}{Deg.}\EH{9.50mm}{Min.}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to9.50mm{\EH{9.50mm}{Sec.}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to10.56mm{\EH{10.56mm}{Single years}\hss}}} & \multicolumn{3}{@{}c@{}!{\ZV}}{\vbox{\hbox to26.39mm{\EH{26.39mm}{Mean motion of the sun in the single years}\hss}\vskip1pt \hbox to26.39mm{\EH{8.45mm}{\Fit{0.91}{7.38mm}{Signs}}\EH{8.45mm}{Deg.}\EH{9.50mm}{Min.}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to9.50mm{\EH{9.50mm}{Sec.}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to25.34mm{\EH{25.34mm}{Months of the Arabs}\hss}}} & \multicolumn{3}{@{}c@{}!{\ZV}}{\vbox{\hbox to26.39mm{\EH{26.39mm}{Mean motion of the sun in the Arab months}\hss}\vskip1pt \hbox to26.39mm{\EH{8.45mm}{\Fit{0.91}{7.38mm}{Signs}}\EH{8.45mm}{Deg.}\EH{9.50mm}{Min.}\hss}}} & \multicolumn{1}{@{}c@{}}{\vbox{\hbox to9.50mm{\EH{9.50mm}{Sec.}\hss}}}\\[2pt]
Epoch & \Z{}3 & 23 & 25 & 48 & \Z{}1 & 11 & 18 & 54 & 13 & al-Muḥarram & \Z{}0 & 29 & 34 & \Z{}5\\
\end{tabular}\par}
\end{ZTab}
\begin{ZTab}{116}{160.3mm}{\Drop{zi-en-t5}{2}{Table 5}}{Table 5}{\small\raggedright\textbf{Table 5.} The mean motion of the sun in 1–30 days, in 1–24 hours and in 2–60 minutes of an hour, in signs, degrees, minutes and seconds.\par}\vskip 5pt
{\centering\footnotesize \begin{tabular}{>{\centering\arraybackslash}p{13.68mm}!{\ZV}>{\centering\arraybackslash}p{9.12mm}>{\centering\arraybackslash}p{9.12mm}>{\centering\arraybackslash}p{10.26mm}!{\ZV}>{\centering\arraybackslash}p{10.26mm}!{\ZV}>{\centering\arraybackslash}p{13.68mm}!{\ZV}>{\centering\arraybackslash}p{9.12mm}>{\centering\arraybackslash}p{9.12mm}>{\centering\arraybackslash}p{10.26mm}!{\ZV}>{\centering\arraybackslash}p{10.26mm}!{\ZV}>{\centering\arraybackslash}p{13.68mm}!{\ZV}>{\centering\arraybackslash}p{9.12mm}>{\centering\arraybackslash}p{9.12mm}>{\centering\arraybackslash}p{10.26mm}!{\ZV}>{\centering\arraybackslash}p{10.26mm}}\ZH
\multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to13.68mm{\EH{13.68mm}{Number of days}\hss}}} & \multicolumn{3}{@{}c@{}!{\ZV}}{\vbox{\hbox to28.50mm{\EH{28.50mm}{Mean motion of the sun in days}\hss}\vskip1pt \hbox to28.50mm{\EH{9.12mm}{Signs}\EH{9.12mm}{Deg.}\EH{10.26mm}{Min.}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to10.26mm{\EH{10.26mm}{Sec.}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to13.68mm{\EH{13.68mm}{Number of hours}\hss}}} & \multicolumn{3}{@{}c@{}!{\ZV}}{\vbox{\hbox to28.50mm{\EH{28.50mm}{Mean motion of the sun in hours}\hss}\vskip1pt \hbox to28.50mm{\EH{9.12mm}{Signs}\EH{9.12mm}{Deg.}\EH{10.26mm}{Min.}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to10.26mm{\EH{10.26mm}{Sec.}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to13.68mm{\EH{13.68mm}{Parts of hours}\hss}}} & \multicolumn{3}{@{}c@{}!{\ZV}}{\vbox{\hbox to28.50mm{\EH{28.50mm}{Mean motion of the sun in parts of hours}\hss}\vskip1pt \hbox to28.50mm{\EH{9.12mm}{Signs}\EH{9.12mm}{Deg.}\EH{10.26mm}{Min.}\hss}}} & \multicolumn{1}{@{}c@{}}{\vbox{\hbox to10.26mm{\EH{10.26mm}{Sec.}\hss}}}\\[2pt]
\Z{}1 & 0 & \Z{}0 & 59 & \Z{}8 & \Z{}1 & 0 & 0 & \Z{}2 & 28 & \Z{}2 & 0 & 0 & 0 & \Z{}5\\
\Z{}2 & 0 & \Z{}1 & 58 & 16 & \Z{}2 & 0 & 0 & \Z{}4 & 56 & \Z{}4 & 0 & 0 & 0 & \Z{}8\\
\Z{}3 & 0 & \Z{}2 & 57 & 24 & \Z{}3 & 0 & 0 & \Z{}7 & 24 & \Z{}6 & 0 & 0 & 0 & 15\\
\end{tabular}\par}
\end{ZTab}
\begin{ZTab}{117}{163.2mm}{\Drop{zi-en-t6}{2}{Table 6}}{Table 6}{\small\raggedright\textbf{Table 6.} The mean motion of the moon and of its anomaly in the collected and the single Arab years, in signs, degrees, minutes and seconds.\par}\vskip 5pt
{\centering\small \begin{tabular}{>{\centering\arraybackslash}p{71.50mm}!{\ZV}>{\centering\arraybackslash}p{71.50mm}}\ZH
\textbf{Collected years} & \textbf{Single years}\\\ZH\end{tabular}\par}
{\centering\footnotesize \begin{tabular}{>{\centering\arraybackslash}p{13.79mm}!{\ZV}>{\centering\arraybackslash}p{7.95mm}>{\centering\arraybackslash}p{7.95mm}>{\centering\arraybackslash}p{9.02mm}>{\centering\arraybackslash}p{9.02mm}!{\ZV}>{\centering\arraybackslash}p{7.95mm}>{\centering\arraybackslash}p{7.95mm}>{\centering\arraybackslash}p{9.02mm}>{\centering\arraybackslash}p{9.02mm}!{\ZV}>{\centering\arraybackslash}p{10.61mm}!{\ZV}>{\centering\arraybackslash}p{7.95mm}>{\centering\arraybackslash}p{7.95mm}>{\centering\arraybackslash}p{9.02mm}>{\centering\arraybackslash}p{9.02mm}!{\ZV}>{\centering\arraybackslash}p{7.95mm}>{\centering\arraybackslash}p{7.95mm}>{\centering\arraybackslash}p{9.02mm}>{\centering\arraybackslash}p{9.02mm}}\ZH
\multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to13.79mm{\EH{13.79mm}{\Fit{0.93}{12.97mm}{Collected Arab years}}\hss}}} & \multicolumn{4}{@{}c@{}!{\ZV}}{\vbox{\hbox to33.94mm{\EH{33.94mm}{Mean motion of the moon in the collected years}\hss}}} & \multicolumn{4}{@{}c@{}!{\ZV}}{\vbox{\hbox to33.94mm{\EH{33.94mm}{Anomaly of the moon in the collected years}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to10.61mm{\EH{10.61mm}{Single years}\hss}}} & \multicolumn{4}{@{}c@{}!{\ZV}}{\vbox{\hbox to33.94mm{\EH{33.94mm}{Mean motion of the moon in the single years}\hss}}} & \multicolumn{4}{@{}c@{}}{\vbox{\hbox to33.94mm{\EH{33.94mm}{Anomaly of the moon in the single years}\hss}}}\\[2pt]
 & \Fit{0.74}{10.79mm}{\textbf{Signs}} & \Fit{0.84}{9.48mm}{\textbf{Deg.}} & \Fit{0.96}{9.40mm}{\textbf{Min.}} & \textbf{Sec.} & \Fit{0.74}{10.79mm}{\textbf{Signs}} & \Fit{0.84}{9.48mm}{\textbf{Deg.}} & \Fit{0.96}{9.40mm}{\textbf{Min.}} & \textbf{Sec.} &  & \Fit{0.74}{10.79mm}{\textbf{Signs}} & \Fit{0.84}{9.48mm}{\textbf{Deg.}} & \Fit{0.96}{9.40mm}{\textbf{Min.}} & \textbf{Sec.} & \Fit{0.74}{10.79mm}{\textbf{Signs}} & \Fit{0.84}{9.48mm}{\textbf{Deg.}} & \Fit{0.96}{9.40mm}{\textbf{Min.}} & \textbf{Sec.}\\
\end{tabular}\par}
\end{ZTab}
\begin{ZTab}{118}{168.9mm}{\Drop{zi-en-t7}{2}{Table 7}}{Table 7}{\small\raggedright\textbf{Table 7.} The mean motion of the moon and of its anomaly in the Arab months and in 1–30 days, in signs, degrees, minutes and seconds.\par}\vskip 5pt
{\centering\small \begin{tabular}{>{\centering\arraybackslash}p{71.50mm}!{\ZV}>{\centering\arraybackslash}p{71.50mm}}\ZH
\textbf{Arab months} & \textbf{Days}\\\ZH\end{tabular}\par}
{\centering\footnotesize \begin{tabular}{>{\ZL\arraybackslash}p{19.24mm}!{\ZV}>{\centering\arraybackslash}p{7.80mm}>{\centering\arraybackslash}p{7.80mm}>{\centering\arraybackslash}p{8.84mm}>{\centering\arraybackslash}p{8.84mm}!{\ZV}>{\centering\arraybackslash}p{7.80mm}>{\centering\arraybackslash}p{7.80mm}>{\centering\arraybackslash}p{8.84mm}>{\centering\arraybackslash}p{8.84mm}!{\ZV}>{\centering\arraybackslash}p{13.52mm}!{\ZV}>{\centering\arraybackslash}p{7.80mm}>{\centering\arraybackslash}p{7.80mm}>{\centering\arraybackslash}p{8.84mm}>{\centering\arraybackslash}p{8.84mm}!{\ZV}>{\centering\arraybackslash}p{7.80mm}>{\centering\arraybackslash}p{7.80mm}>{\centering\arraybackslash}p{8.84mm}>{\centering\arraybackslash}p{8.84mm}}\ZH
\multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to19.24mm{\EH{19.24mm}{Months of the Arabs}\hss}}} & \multicolumn{4}{@{}c@{}!{\ZV}}{\vbox{\hbox to33.28mm{\EH{33.28mm}{Mean motion of the moon in the months}\hss}}} & \multicolumn{4}{@{}c@{}!{\ZV}}{\vbox{\hbox to33.28mm{\EH{33.28mm}{Anomaly of the moon in the months}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to13.52mm{\EH{13.52mm}{Number of days}\hss}}} & \multicolumn{4}{@{}c@{}!{\ZV}}{\vbox{\hbox to33.28mm{\EH{33.28mm}{Mean motion of the moon in days}\hss}}} & \multicolumn{4}{@{}c@{}}{\vbox{\hbox to33.28mm{\EH{33.28mm}{Anomaly of the moon in days}\hss}}}\\[2pt]
\multicolumn{1}{>{\centering\arraybackslash}p{19.24mm}!{\ZV}}{} & \Fit{0.72}{10.86mm}{\textbf{Signs}} & \Fit{0.82}{9.54mm}{\textbf{Deg.}} & \Fit{0.94}{9.45mm}{\textbf{Min.}} & \textbf{Sec.} & \Fit{0.72}{10.86mm}{\textbf{Signs}} & \Fit{0.82}{9.54mm}{\textbf{Deg.}} & \Fit{0.94}{9.45mm}{\textbf{Min.}} & \textbf{Sec.} &  & \Fit{0.72}{10.86mm}{\textbf{Signs}} & \Fit{0.82}{9.54mm}{\textbf{Deg.}} & \Fit{0.94}{9.45mm}{\textbf{Min.}} & \textbf{Sec.} & \Fit{0.72}{10.86mm}{\textbf{Signs}} & \Fit{0.82}{9.54mm}{\textbf{Deg.}} & \Fit{0.94}{9.45mm}{\textbf{Min.}} & \textbf{Sec.}\\
\end{tabular}\par}
\end{ZTab}
\begin{ZTab}{119}{170.3mm}{\Drop{zi-en-t8}{2}{Table 8}}{Table 8}{\small\raggedright\textbf{Table 8.} The mean motion of the moon and of its anomaly in 1–24 hours and in 2–60 minutes of an hour, in signs, degrees, minutes and seconds.\par}\vskip 5pt
{\centering\small \begin{tabular}{>{\centering\arraybackslash}p{71.50mm}!{\ZV}>{\centering\arraybackslash}p{71.50mm}}\ZH
\textbf{Hours} & \textbf{Points (minutes) of hours}\\\ZH\end{tabular}\par}
{\centering\footnotesize \begin{tabular}{>{\centering\arraybackslash}p{15.45mm}!{\ZV}>{\centering\arraybackslash}p{7.99mm}>{\centering\arraybackslash}p{7.99mm}>{\centering\arraybackslash}p{9.06mm}>{\centering\arraybackslash}p{9.06mm}!{\ZV}>{\centering\arraybackslash}p{7.99mm}>{\centering\arraybackslash}p{7.99mm}>{\centering\arraybackslash}p{9.06mm}>{\centering\arraybackslash}p{9.06mm}!{\ZV}>{\centering\arraybackslash}p{15.45mm}!{\ZV}>{\centering\arraybackslash}p{7.99mm}>{\centering\arraybackslash}p{7.99mm}>{\centering\arraybackslash}p{9.06mm}>{\centering\arraybackslash}p{9.06mm}!{\ZV}>{\centering\arraybackslash}p{7.99mm}>{\centering\arraybackslash}p{7.99mm}>{\centering\arraybackslash}p{9.06mm}>{\centering\arraybackslash}p{9.06mm}}\ZH
\multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to15.45mm{\EH{15.45mm}{Number of hours}\hss}}} & \multicolumn{4}{@{}c@{}!{\ZV}}{\vbox{\hbox to34.10mm{\EH{34.10mm}{Mean motion of the moon in hours}\hss}}} & \multicolumn{4}{@{}c@{}!{\ZV}}{\vbox{\hbox to34.10mm{\EH{34.10mm}{Anomaly of the moon in hours}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to15.45mm{\EH{15.45mm}{Parts of hours}\hss}}} & \multicolumn{4}{@{}c@{}!{\ZV}}{\vbox{\hbox to34.10mm{\EH{34.10mm}{Mean motion of the moon in parts of hours}\hss}}} & \multicolumn{4}{@{}c@{}}{\vbox{\hbox to34.10mm{\EH{34.10mm}{Anomaly of the moon in parts of hours}\hss}}}\\[2pt]
 & \Fit{0.74}{10.78mm}{\textbf{Signs}} & \Fit{0.84}{9.47mm}{\textbf{Deg.}} & \Fit{0.96}{9.39mm}{\textbf{Min.}} & \textbf{Sec.} & \Fit{0.74}{10.78mm}{\textbf{Signs}} & \Fit{0.84}{9.47mm}{\textbf{Deg.}} & \Fit{0.96}{9.39mm}{\textbf{Min.}} & \textbf{Sec.} &  & \Fit{0.74}{10.78mm}{\textbf{Signs}} & \Fit{0.84}{9.47mm}{\textbf{Deg.}} & \Fit{0.96}{9.39mm}{\textbf{Min.}} & \textbf{Sec.} & \Fit{0.74}{10.78mm}{\textbf{Signs}} & \Fit{0.84}{9.47mm}{\textbf{Deg.}} & \Fit{0.96}{9.39mm}{\textbf{Min.}} & \textbf{Sec.}\\
\ZH
\Z{}1 & 0 & \Z{}0 & 32 & 56 & 0 & \Z{}0 & 32 & 40 & \Z{}2 & 0 & 0 & \Z{}1 & \Z{}6 & 0 & 0 & \Z{}1 & \Z{}5\\
\end{tabular}\par}
\end{ZTab}
\begin{ZTab}{120}{160.3mm}{\Drop{zi-en-t9}{2}{Table 9}}{Table 9}{\small\raggedright\textbf{Table 9.} The mean motion of Saturn in the collected and the single Arab years and in the Arab months, and the anomaly of Saturn in days and hours.\par}\vskip 5pt
{\centering\footnotesize \begin{tabular}{>{\centering\arraybackslash}p{12.91mm}!{\ZV}>{\centering\arraybackslash}p{8.80mm}>{\centering\arraybackslash}p{8.80mm}>{\centering\arraybackslash}p{9.98mm}>{\centering\arraybackslash}p{9.98mm}!{\ZV}>{\centering\arraybackslash}p{10.56mm}!{\ZV}>{\centering\arraybackslash}p{8.80mm}>{\centering\arraybackslash}p{8.80mm}>{\centering\arraybackslash}p{9.98mm}>{\centering\arraybackslash}p{9.98mm}!{\ZV}>{\ZL\arraybackslash}p{21.13mm}!{\ZV}>{\ZL\arraybackslash}p{8.80mm}>{\centering\arraybackslash}p{8.80mm}>{\centering\arraybackslash}p{9.98mm}>{\centering\arraybackslash}p{9.98mm}}\ZH
\multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to12.91mm{\EH{12.91mm}{\Fit{0.86}{12.98mm}{Collected years}}\hss}}} & \multicolumn{4}{@{}c@{}!{\ZV}}{\vbox{\hbox to37.56mm{\EH{37.56mm}{Mean motion of Saturn in the collected years}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to10.56mm{\EH{10.56mm}{Single years}\hss}}} & \multicolumn{4}{@{}c@{}!{\ZV}}{\vbox{\hbox to37.56mm{\EH{37.56mm}{Mean motion of Saturn in the single years}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to21.13mm{\EH{21.13mm}{Months}\hss}}} & \multicolumn{4}{@{}c@{}}{\vbox{\hbox to37.56mm{\EH{37.56mm}{Mean motion of Saturn in the months}\hss}}}\\[2pt]
 & \Fit{0.84}{10.50mm}{\textbf{Signs}} & \Fit{0.95}{9.22mm}{\textbf{Deg.}} & \textbf{Min.} & \textbf{Sec.} &  & \Fit{0.84}{10.50mm}{\textbf{Signs}} & \Fit{0.95}{9.22mm}{\textbf{Deg.}} & \textbf{Min.} & \textbf{Sec.} & \multicolumn{1}{>{\centering\arraybackslash}p{21.13mm}!{\ZV}}{} & \multicolumn{1}{>{\centering\arraybackslash}p{8.80mm}}{\Fit{0.84}{10.50mm}{\textbf{Signs}}} & \Fit{0.95}{9.22mm}{\textbf{Deg.}} & \textbf{Min.} & \textbf{Sec.}\\
\ZH
Epoch & 3 & 27 & 58 & 37 & \Z{}1 & \Z{}0 & 11 & 50 & 15 & al-Muḥarram & 0 & \Z{}1 & \Z{}0 & 11\\
\Z{}30 & 3 & 23 & 28 & 25 & \Z{}2 & \Z{}0 & 23 & 42 & 31 & Ṣafar & 0 & \Z{}1 & 58 & 22\\
\Z{}60 & 3 & 18 & 58 & 13 & \Z{}3 & \Z{}1 & \Z{}5 & 32 & 46 & Rabīʿ I & 0 & \Z{}2 & 58 & 34\\
\end{tabular}\par}
\end{ZTab}
\begin{ZTab}{121}{160.3mm}{\Drop{zi-en-t10}{2}{Table 10}}{Table 10}{\small\raggedright\textbf{Table 10.} The mean motion of Saturn in 1–30 days, in 1–24 hours and in 2–60 minutes of an hour, in signs, degrees, minutes and seconds.\par}\vskip 5pt
{\centering\footnotesize \begin{tabular}{>{\centering\arraybackslash}p{13.63mm}!{\ZV}>{\centering\arraybackslash}p{9.09mm}>{\centering\arraybackslash}p{9.09mm}>{\centering\arraybackslash}p{10.22mm}!{\ZV}>{\centering\arraybackslash}p{10.22mm}!{\ZV}>{\centering\arraybackslash}p{13.63mm}!{\ZV}>{\centering\arraybackslash}p{9.09mm}>{\centering\arraybackslash}p{9.09mm}>{\centering\arraybackslash}p{10.22mm}!{\ZV}>{\centering\arraybackslash}p{10.22mm}!{\ZV}>{\centering\arraybackslash}p{14.20mm}!{\ZV}>{\centering\arraybackslash}p{9.09mm}>{\centering\arraybackslash}p{9.09mm}>{\centering\arraybackslash}p{10.22mm}>{\centering\arraybackslash}p{10.22mm}}\ZH
\multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to13.63mm{\EH{13.63mm}{Number of days}\hss}}} & \multicolumn{3}{@{}c@{}!{\ZV}}{\vbox{\hbox to28.39mm{\EH{28.39mm}{Mean motion of Saturn in days}\hss}\vskip1pt \hbox to28.39mm{\EH{9.09mm}{Signs}\EH{9.09mm}{Deg.}\EH{10.22mm}{Min.}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to10.22mm{\EH{10.22mm}{Sec.}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to13.63mm{\EH{13.63mm}{Number of hours}\hss}}} & \multicolumn{3}{@{}c@{}!{\ZV}}{\vbox{\hbox to28.39mm{\EH{28.39mm}{Mean motion of Saturn in hours}\hss}\vskip1pt \hbox to28.39mm{\EH{9.09mm}{Signs}\EH{9.09mm}{Deg.}\EH{10.22mm}{Min.}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to10.22mm{\EH{10.22mm}{Sec.}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to14.20mm{\EH{14.20mm}{Number of parts of hours}\hss}}} & \multicolumn{4}{@{}c@{}}{\vbox{\hbox to38.62mm{\EH{38.62mm}{Mean motion of Saturn in parts of hours}\hss}\vskip1pt \hbox to38.62mm{\EH{9.09mm}{Signs}\EH{9.09mm}{Deg.}\EH{10.22mm}{Min.}\EH{10.22mm}{Sec.}\hss}}}\\[2pt]
\Z{}1 & 0 & 0 & \Z{}2 & \Z{}0 & \Z{}1 & 0 & 0 & 0 & \Z{}5 & \Z{}2 & 0 & 0 & 0 & 0\\
\Z{}2 & 0 & 0 & \Z{}4 & \Z{}1 & \Z{}2 & 0 & 0 & 0 & 10 & \Z{}4 & 0 & 0 & 0 & 0\\
\Z{}3 & 0 & 0 & \Z{}6 & \Z{}1 & \Z{}3 & 0 & 0 & 0 & 15 & \Z{}6 & 0 & 0 & 0 & 0\\
\Z{}4 & 0 & 0 & \Z{}8 & \Z{}2 & \Z{}4 & 0 & 0 & 0 & 20 & \Z{}8 & 0 & 0 & 0 & 1\\
\end{tabular}\par}
\end{ZTab}
\begin{ZTab}{122}{160.3mm}{\Drop{zi-en-t11}{2}{Table 11}}{Table 11}{\small\raggedright\textbf{Table 11.} The mean motion of Jupiter in the collected and the single Arab years and in the Arab months, and the anomaly of Jupiter in days and hours.\par}\vskip 5pt
{\centering\footnotesize \begin{tabular}{>{\centering\arraybackslash}p{12.91mm}!{\ZV}>{\centering\arraybackslash}p{8.80mm}>{\centering\arraybackslash}p{8.80mm}>{\centering\arraybackslash}p{9.98mm}>{\centering\arraybackslash}p{9.98mm}!{\ZV}>{\centering\arraybackslash}p{10.56mm}!{\ZV}>{\centering\arraybackslash}p{8.80mm}>{\centering\arraybackslash}p{8.80mm}>{\centering\arraybackslash}p{9.98mm}>{\centering\arraybackslash}p{9.98mm}!{\ZV}>{\ZL\arraybackslash}p{21.13mm}!{\ZV}>{\centering\arraybackslash}p{8.80mm}>{\centering\arraybackslash}p{8.80mm}>{\centering\arraybackslash}p{9.98mm}>{\centering\arraybackslash}p{9.98mm}}\ZH
\multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to12.91mm{\EH{12.91mm}{\Fit{0.86}{12.98mm}{Collected years}}\hss}}} & \multicolumn{4}{@{}c@{}!{\ZV}}{\vbox{\hbox to37.56mm{\EH{37.56mm}{Mean motion of Jupiter in the collected years}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to10.56mm{\EH{10.56mm}{Single years}\hss}}} & \multicolumn{4}{@{}c@{}!{\ZV}}{\vbox{\hbox to37.56mm{\EH{37.56mm}{Mean motion of Jupiter in the single years}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to21.13mm{\EH{21.13mm}{Months of the Arabs}\hss}}} & \multicolumn{4}{@{}c@{}}{\vbox{\hbox to37.56mm{\EH{37.56mm}{Mean motion of Jupiter in the months}\hss}}}\\[2pt]
 & \Fit{0.84}{10.50mm}{\textbf{Signs}} & \Fit{0.95}{9.22mm}{\textbf{Deg.}} & \textbf{Min.} & \textbf{Sec.} &  & \Fit{0.84}{10.50mm}{\textbf{Signs}} & \Fit{0.95}{9.22mm}{\textbf{Deg.}} & \textbf{Min.} & \textbf{Sec.} & \multicolumn{1}{>{\centering\arraybackslash}p{21.13mm}!{\ZV}}{} & \Fit{0.84}{10.50mm}{\textbf{Signs}} & \Fit{0.95}{9.22mm}{\textbf{Deg.}} & \textbf{Min.} & \textbf{Sec.}\\
\ZH
Epoch & 11 & \Z{}0 & 16 & 49 & \Z{}1 & \Z{}0 & 29 & 25 & \Z{}0 & al-Muḥarram & 0 & \Z{}2 & 29 & 35\\
\Z{}30 & \Z{}4 & 13 & 41 & 39 & \Z{}2 & \Z{}1 & 28 & 54 & 59 & Ṣafar & 0 & \Z{}4 & 54 & 10\\
\Z{}60 & \Z{}9 & 27 & \Z{}6 & 28 & \Z{}3 & \Z{}2 & 28 & 19 & 59 & Rabīʿ I & 0 & \Z{}7 & 23 & 45\\
\end{tabular}\par}
\end{ZTab}
\begin{ZTab}{123}{160.3mm}{\Drop{zi-en-t12}{2}{Table 12}}{Table 12}{\small\raggedright\textbf{Table 12.} The mean motion of Jupiter in 1–30 days, in 1–24 hours and in 2–60 minutes of an hour, in signs, degrees, minutes and seconds.\par}\vskip 5pt
{\centering\footnotesize \begin{tabular}{>{\centering\arraybackslash}p{13.63mm}!{\ZV}>{\centering\arraybackslash}p{9.09mm}>{\centering\arraybackslash}p{9.09mm}>{\centering\arraybackslash}p{10.22mm}>{\centering\arraybackslash}p{10.22mm}!{\ZV}>{\centering\arraybackslash}p{13.63mm}!{\ZV}>{\centering\arraybackslash}p{9.09mm}>{\centering\arraybackslash}p{9.09mm}>{\centering\arraybackslash}p{10.22mm}>{\centering\arraybackslash}p{10.22mm}!{\ZV}>{\centering\arraybackslash}p{14.20mm}!{\ZV}>{\centering\arraybackslash}p{9.09mm}>{\centering\arraybackslash}p{9.09mm}>{\centering\arraybackslash}p{10.22mm}>{\centering\arraybackslash}p{10.22mm}}\ZH
\multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to13.63mm{\EH{13.63mm}{Number of days}\hss}}} & \multicolumn{4}{@{}c@{}!{\ZV}}{\vbox{\hbox to38.62mm{\EH{38.62mm}{Mean motion of Jupiter in days}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to13.63mm{\EH{13.63mm}{Number of hours}\hss}}} & \multicolumn{4}{@{}c@{}!{\ZV}}{\vbox{\hbox to38.62mm{\EH{38.62mm}{Mean motion of Jupiter in hours}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to14.20mm{\EH{14.20mm}{Parts of hours}\hss}}} & \multicolumn{4}{@{}c@{}}{\vbox{\hbox to38.62mm{\EH{38.62mm}{Mean motion of Jupiter in parts of hours}\hss}}}\\[2pt]
 & \Fit{0.87}{10.41mm}{\textbf{Signs}} & \Fit{0.99}{9.15mm}{\textbf{Deg.}} & \textbf{Min.} & \textbf{Sec.} &  & \Fit{0.87}{10.41mm}{\textbf{Signs}} & \Fit{0.99}{9.15mm}{\textbf{Deg.}} & \textbf{Min.} & \textbf{Sec.} &  & \Fit{0.87}{10.41mm}{\textbf{Signs}} & \Fit{0.99}{9.15mm}{\textbf{Deg.}} & \textbf{Min.} & \textbf{Sec.}\\
\ZH
\Z{}1 & 0 & 0 & \Z{}4 & 59 & \Z{}1 & 0 & 0 & 0 & 12 & \Z{}2 & 0 & 0 & 0 & \Z{}0\\
\Z{}2 & 0 & 0 & \Z{}9 & 58 & \Z{}2 & 0 & 0 & 0 & 25 & \Z{}4 & 0 & 0 & 0 & \Z{}1\\
\Z{}3 & 0 & 0 & 14 & 57 & \Z{}3 & 0 & 0 & 0 & 37 & \Z{}6 & 0 & 0 & 0 & \Z{}1\\
\Z{}4 & 0 & 0 & 19 & 57 & \Z{}4 & 0 & 0 & 0 & 50 & \Z{}8 & 0 & 0 & 0 & \Z{}2\\
\Z{}5 & 0 & 0 & 24 & 56 & \Z{}5 & 0 & 0 & 1 & \Z{}2 & 10 & 0 & 0 & 0 & \Z{}2\\
\end{tabular}\par}
\end{ZTab}
\begin{ZTab}{124}{160.3mm}{\Drop{zi-en-t13}{2}{Table 13}}{Table 13}{\small\raggedright\textbf{Table 13.} The mean motion of Mars in the collected and the single Arab years and in the Arab months, and the anomaly of Mars in days and hours.\par}\vskip 5pt
{\centering\footnotesize \begin{tabular}{>{\centering\arraybackslash}p{12.91mm}!{\ZV}>{\centering\arraybackslash}p{8.80mm}>{\centering\arraybackslash}p{8.80mm}>{\centering\arraybackslash}p{9.98mm}>{\centering\arraybackslash}p{9.98mm}!{\ZV}>{\centering\arraybackslash}p{10.56mm}!{\ZV}>{\centering\arraybackslash}p{8.80mm}>{\centering\arraybackslash}p{8.80mm}>{\centering\arraybackslash}p{9.98mm}>{\centering\arraybackslash}p{9.98mm}!{\ZV}>{\ZL\arraybackslash}p{21.13mm}!{\ZV}>{\centering\arraybackslash}p{8.80mm}>{\centering\arraybackslash}p{8.80mm}>{\centering\arraybackslash}p{9.98mm}>{\centering\arraybackslash}p{9.98mm}}\ZH
\multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to12.91mm{\EH{12.91mm}{\Fit{0.86}{12.98mm}{Collected years}}\hss}}} & \multicolumn{4}{@{}c@{}!{\ZV}}{\vbox{\hbox to37.56mm{\EH{37.56mm}{Mean motion of Mars in the collected years}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to10.56mm{\EH{10.56mm}{Single years}\hss}}} & \multicolumn{4}{@{}c@{}!{\ZV}}{\vbox{\hbox to37.56mm{\EH{37.56mm}{Mean motion of Mars in the single years}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to21.13mm{\EH{21.13mm}{Months of the Arabs}\hss}}} & \multicolumn{4}{@{}c@{}}{\vbox{\hbox to37.56mm{\EH{37.56mm}{Mean motion of Mars in the months}\hss}}}\\[2pt]
 & \Fit{0.84}{10.50mm}{\textbf{Signs}} & \Fit{0.95}{9.22mm}{\textbf{Deg.}} & \textbf{Min.} & \textbf{Sec.} &  & \Fit{0.84}{10.50mm}{\textbf{Signs}} & \Fit{0.95}{9.22mm}{\textbf{Deg.}} & \textbf{Min.} & \textbf{Sec.} & \multicolumn{1}{>{\centering\arraybackslash}p{21.13mm}!{\ZV}}{} & \Fit{0.84}{10.50mm}{\textbf{Signs}} & \Fit{0.95}{9.22mm}{\textbf{Deg.}} & \textbf{Min.} & \textbf{Sec.}\\
\ZH
Epoch & \Z{}7 & \Z{}0 & 25 & 15 & \Z{}1 & \Z{}6 & \Z{}5 & 30 & 10 & al-Muḥarram & 0 & 15 & 43 & 14\\
\Z{}30 & \Z{}0 & 21 & 16 & \Z{}2 & \Z{}2 & \Z{}0 & 11 & 31 & 46 & Ṣafar & 1 & \Z{}0 & 55 & \Z{}2\\
\Z{}60 & \Z{}6 & 12 & \Z{}6 & 49 & \Z{}3 & \Z{}6 & 17 & \Z{}1 & 56 & Rabīʿ I & 1 & 16 & 38 & 16\\
\end{tabular}\par}
\end{ZTab}
\begin{ZTab}{125}{160.3mm}{\Drop{zi-en-t14}{2}{Table 14}}{Table 14}{\small\raggedright\textbf{Table 14.} The mean motion of Mars in 1–30 days, in 1–24 hours and in 2–60 minutes of an hour, in signs, degrees, minutes and seconds.\par}\vskip 5pt
{\centering\footnotesize \begin{tabular}{>{\centering\arraybackslash}p{13.63mm}!{\ZV}>{\centering\arraybackslash}p{9.09mm}>{\centering\arraybackslash}p{9.09mm}>{\centering\arraybackslash}p{10.22mm}>{\centering\arraybackslash}p{10.22mm}!{\ZV}>{\centering\arraybackslash}p{13.63mm}!{\ZV}>{\centering\arraybackslash}p{9.09mm}>{\centering\arraybackslash}p{9.09mm}>{\centering\arraybackslash}p{10.22mm}>{\centering\arraybackslash}p{10.22mm}!{\ZV}>{\centering\arraybackslash}p{14.20mm}!{\ZV}>{\centering\arraybackslash}p{9.09mm}>{\centering\arraybackslash}p{9.09mm}>{\centering\arraybackslash}p{10.22mm}>{\centering\arraybackslash}p{10.22mm}}\ZH
\multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to13.63mm{\EH{13.63mm}{Number of days}\hss}}} & \multicolumn{4}{@{}c@{}!{\ZV}}{\vbox{\hbox to38.62mm{\EH{38.62mm}{Mean motion of Mars in days}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to13.63mm{\EH{13.63mm}{Number of hours}\hss}}} & \multicolumn{4}{@{}c@{}!{\ZV}}{\vbox{\hbox to38.62mm{\EH{38.62mm}{Mean motion of Mars in hours}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to14.20mm{\EH{14.20mm}{Parts of hours}\hss}}} & \multicolumn{4}{@{}c@{}}{\vbox{\hbox to38.62mm{\EH{38.62mm}{Mean motion of Mars in parts of hours}\hss}}}\\[2pt]
 & \Fit{0.87}{10.41mm}{\textbf{Signs}} & \Fit{0.99}{9.15mm}{\textbf{Deg.}} & \textbf{Min.} & \textbf{Sec.} &  & \Fit{0.87}{10.41mm}{\textbf{Signs}} & \Fit{0.99}{9.15mm}{\textbf{Deg.}} & \textbf{Min.} & \textbf{Sec.} &  & \Fit{0.87}{10.41mm}{\textbf{Signs}} & \Fit{0.99}{9.15mm}{\textbf{Deg.}} & \textbf{Min.} & \textbf{Sec.}\\
\ZH
\Z{}1 & 0 & \Z{}0 & 31 & 26 & \Z{}1 & 0 & 0 & \Z{}1 & 18 & \Z{}2 & 0 & 0 & 0 & \Z{}3\\
\Z{}2 & 0 & \Z{}1 & \Z{}2 & 53 & \Z{}2 & 0 & 0 & \Z{}2 & 37 & \Z{}4 & 0 & 0 & 0 & \Z{}5\\
\Z{}3 & 0 & \Z{}1 & 34 & 19 & \Z{}3 & 0 & 0 & \Z{}3 & 56 & \Z{}6 & 0 & 0 & 0 & \Z{}8\\
\Z{}4 & 0 & \Z{}2 & \Z{}5 & 46 & \Z{}4 & 0 & 0 & \Z{}5 & 14 & \Z{}8 & 0 & 0 & 0 & 10\\
\Z{}5 & 0 & \Z{}2 & 37 & 12 & \Z{}5 & 0 & 0 & \Z{}6 & 33 & 10 & 0 & 0 & 0 & 13\\
\end{tabular}\par}
\end{ZTab}
\begin{ZTab}{126}{160.3mm}{\Drop{zi-en-t15}{2}{Table 15}}{Table 15}{\small\raggedright\textbf{Table 15.} The anomaly of Venus in the collected and the single Arab years and in the Arab months, in signs, degrees, minutes and seconds.\par}\vskip 5pt
{\centering\footnotesize \begin{tabular}{>{\centering\arraybackslash}p{12.91mm}!{\ZV}>{\centering\arraybackslash}p{8.80mm}>{\centering\arraybackslash}p{8.80mm}>{\centering\arraybackslash}p{9.98mm}>{\centering\arraybackslash}p{9.98mm}!{\ZV}>{\centering\arraybackslash}p{10.56mm}!{\ZV}>{\centering\arraybackslash}p{8.80mm}>{\centering\arraybackslash}p{8.80mm}>{\centering\arraybackslash}p{9.98mm}>{\centering\arraybackslash}p{9.98mm}!{\ZV}>{\ZL\arraybackslash}p{21.13mm}!{\ZV}>{\centering\arraybackslash}p{8.80mm}>{\centering\arraybackslash}p{8.80mm}>{\centering\arraybackslash}p{9.98mm}>{\centering\arraybackslash}p{9.98mm}}\ZH
\multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to12.91mm{\EH{12.91mm}{\Fit{0.86}{12.98mm}{Collected years}}\hss}}} & \multicolumn{4}{@{}c@{}!{\ZV}}{\vbox{\hbox to37.56mm{\EH{37.56mm}{Anomaly of Venus in the collected years}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to10.56mm{\EH{10.56mm}{Single years}\hss}}} & \multicolumn{4}{@{}c@{}!{\ZV}}{\vbox{\hbox to37.56mm{\EH{37.56mm}{Anomaly of Venus in the single years}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to21.13mm{\EH{21.13mm}{Months of the Arabs}\hss}}} & \multicolumn{4}{@{}c@{}}{\vbox{\hbox to37.56mm{\EH{37.56mm}{Anomaly of Venus in the months}\hss}}}\\[2pt]
 & \Fit{0.84}{10.50mm}{\textbf{Signs}} & \Fit{0.95}{9.22mm}{\textbf{Deg.}} & \textbf{Min.} & \textbf{Sec.} &  & \Fit{0.84}{10.50mm}{\textbf{Signs}} & \Fit{0.95}{9.22mm}{\textbf{Deg.}} & \textbf{Min.} & \textbf{Sec.} & \multicolumn{1}{>{\centering\arraybackslash}p{21.13mm}!{\ZV}}{} & \Fit{0.84}{10.50mm}{\textbf{Signs}} & \Fit{0.95}{9.22mm}{\textbf{Deg.}} & \textbf{Min.} & \textbf{Sec.}\\
\ZH
Epoch & \Z{}1 & 16 & \Z{}0 & \Z{}3 & \Z{}1 & \Z{}7 & \Z{}8 & 15 & 28 & al-Muḥarram & 0 & 18 & 29 & 47\\
\Z{}30 & \Z{}4 & \Z{}0 & 30 & 56 & \Z{}2 & \Z{}2 & 17 & \Z{}7 & 56 & Ṣafar & 1 & \Z{}6 & 22 & 32\\
\Z{}60 & \Z{}6 & 15 & \Z{}1 & 30 & \Z{}3 & \Z{}9 & 25 & 23 & 24 & Rabīʿ I & 1 & 24 & 52 & 22\\
\end{tabular}\par}
\end{ZTab}
\begin{ZTab}{127}{160.3mm}{\Drop{zi-en-t16}{2}{Table 16}}{Table 16}{\small\raggedright\textbf{Table 16.} The anomaly of Venus in 1–30 days, in 1–24 hours and in 2–60 minutes of an hour, in signs, degrees, minutes and seconds.\par}\vskip 5pt
{\centering\footnotesize \begin{tabular}{>{\centering\arraybackslash}p{13.63mm}!{\ZV}>{\centering\arraybackslash}p{9.09mm}>{\centering\arraybackslash}p{9.09mm}>{\centering\arraybackslash}p{10.22mm}>{\centering\arraybackslash}p{10.22mm}!{\ZV}>{\centering\arraybackslash}p{13.63mm}!{\ZV}>{\centering\arraybackslash}p{9.09mm}>{\centering\arraybackslash}p{9.09mm}>{\centering\arraybackslash}p{10.22mm}>{\centering\arraybackslash}p{10.22mm}!{\ZV}>{\centering\arraybackslash}p{14.20mm}!{\ZV}>{\centering\arraybackslash}p{9.09mm}>{\centering\arraybackslash}p{9.09mm}>{\centering\arraybackslash}p{10.22mm}>{\centering\arraybackslash}p{10.22mm}}\ZH
\multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to13.63mm{\EH{13.63mm}{Number of days}\hss}}} & \multicolumn{4}{@{}c@{}!{\ZV}}{\vbox{\hbox to38.62mm{\EH{38.62mm}{Anomaly of Venus in days}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to13.63mm{\EH{13.63mm}{Number of hours}\hss}}} & \multicolumn{4}{@{}c@{}!{\ZV}}{\vbox{\hbox to38.62mm{\EH{38.62mm}{Anomaly of Venus in hours}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to14.20mm{\EH{14.20mm}{Parts of hours}\hss}}} & \multicolumn{4}{@{}c@{}}{\vbox{\hbox to38.62mm{\EH{38.62mm}{Anomaly of Venus in parts of hours}\hss}}}\\[2pt]
 & \Fit{0.87}{10.41mm}{\textbf{Signs}} & \Fit{0.99}{9.15mm}{\textbf{Deg.}} & \textbf{Min.} & \textbf{Sec.} &  & \Fit{0.87}{10.41mm}{\textbf{Signs}} & \Fit{0.99}{9.15mm}{\textbf{Deg.}} & \textbf{Min.} & \textbf{Sec.} &  & \Fit{0.87}{10.41mm}{\textbf{Signs}} & \Fit{0.99}{9.15mm}{\textbf{Deg.}} & \textbf{Min.} & \textbf{Sec.}\\
\ZH
\Z{}1 & 0 & \Z{}0 & 37 & \Z{}0 & \Z{}1 & 0 & 0 & \Z{}1 & 32 & \Z{}2 & 0 & 0 & 0 & \Z{}3\\
\Z{}2 & 0 & \Z{}1 & 13 & 59 & \Z{}2 & 0 & 0 & \Z{}3 & \Z{}5 & \Z{}4 & 0 & 0 & 0 & \Z{}6\\
\Z{}3 & 0 & \Z{}1 & 50 & 59 & \Z{}3 & 0 & 0 & \Z{}4 & 37 & \Z{}6 & 0 & 0 & 0 & \Z{}9\\
\Z{}4 & 0 & \Z{}2 & 27 & 58 & \Z{}4 & 0 & 0 & \Z{}6 & 10 & \Z{}8 & 0 & 0 & 0 & 12\\
\Z{}5 & 0 & \Z{}3 & \Z{}4 & 58 & \Z{}5 & 0 & 0 & \Z{}7 & 42 & 10 & 0 & 0 & 0 & 15\\
\end{tabular}\par}
\end{ZTab}
\begin{ZTab}{128}{160.3mm}{\Drop{zi-en-t17}{2}{Table 17}}{Table 17}{\small\raggedright\textbf{Table 17.} The anomaly of Mercury in the collected and the single Arab years and in the Arab months, in signs, degrees, minutes and seconds.\par}\vskip 5pt
{\centering\footnotesize \begin{tabular}{>{\centering\arraybackslash}p{12.91mm}!{\ZV}>{\centering\arraybackslash}p{8.80mm}>{\centering\arraybackslash}p{8.80mm}>{\centering\arraybackslash}p{9.98mm}>{\centering\arraybackslash}p{9.98mm}!{\ZV}>{\centering\arraybackslash}p{10.56mm}!{\ZV}>{\centering\arraybackslash}p{8.80mm}>{\centering\arraybackslash}p{8.80mm}>{\centering\arraybackslash}p{9.98mm}>{\centering\arraybackslash}p{9.98mm}!{\ZV}>{\ZL\arraybackslash}p{21.13mm}!{\ZV}>{\centering\arraybackslash}p{8.80mm}>{\centering\arraybackslash}p{8.80mm}>{\centering\arraybackslash}p{9.98mm}>{\centering\arraybackslash}p{9.98mm}}\ZH
\multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to12.91mm{\EH{12.91mm}{\Fit{0.86}{12.98mm}{Collected years}}\hss}}} & \multicolumn{4}{@{}c@{}!{\ZV}}{\vbox{\hbox to37.56mm{\EH{37.56mm}{Anomaly of Mercury in the collected years}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to10.56mm{\EH{10.56mm}{Single years}\hss}}} & \multicolumn{4}{@{}c@{}!{\ZV}}{\vbox{\hbox to37.56mm{\EH{37.56mm}{Anomaly of Mercury in the single years}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to21.13mm{\EH{21.13mm}{Months of the Arabs}\hss}}} & \multicolumn{4}{@{}c@{}}{\vbox{\hbox to37.56mm{\EH{37.56mm}{Anomaly of Mercury in the months}\hss}}}\\[2pt]
 & \Fit{0.84}{10.50mm}{\textbf{Signs}} & \Fit{0.95}{9.22mm}{\textbf{Deg.}} & \textbf{Min.} & \textbf{Sec.} &  & \Fit{0.84}{10.50mm}{\textbf{Signs}} & \Fit{0.95}{9.22mm}{\textbf{Deg.}} & \textbf{Min.} & \textbf{Sec.} & \multicolumn{1}{>{\centering\arraybackslash}p{21.13mm}!{\ZV}}{} & \Fit{0.84}{10.50mm}{\textbf{Signs}} & \Fit{0.95}{9.22mm}{\textbf{Deg.}} & \textbf{Min.} & \textbf{Sec.}\\
\ZH
Epoch & \Z{}2 & \Z{}8 & 53 & 10 & \Z{}1 & \Z{}0 & 19 & 46 & 24 & al-Muḥarram & 3 & \Z{}3 & 12 & \Z{}4\\
\Z{}30 & 11 & \Z{}6 & 15 & 30 & \Z{}2 & \Z{}1 & 12 & 39 & 12 & Ṣafar & 6 & \Z{}3 & 17 & 44\\
\Z{}60 & \Z{}8 & \Z{}3 & 37 & 50 & \Z{}3 & \Z{}2 & \Z{}2 & 25 & 36 & Rabīʿ I & 9 & \Z{}6 & 29 & 48\\
\end{tabular}\par}
\end{ZTab}
\begin{ZTab}{129}{160.3mm}{\Drop{zi-en-t18}{2}{Table 18}}{Table 18}{\small\raggedright\textbf{Table 18.} The anomaly of Mercury in 1–30 days, in 1–24 hours and in 2–60 minutes of an hour, in signs, degrees, minutes and seconds.\par}\vskip 5pt
{\centering\footnotesize \begin{tabular}{>{\centering\arraybackslash}p{13.63mm}!{\ZV}>{\centering\arraybackslash}p{9.09mm}>{\centering\arraybackslash}p{9.09mm}>{\centering\arraybackslash}p{10.22mm}>{\centering\arraybackslash}p{10.22mm}!{\ZV}>{\centering\arraybackslash}p{13.63mm}!{\ZV}>{\centering\arraybackslash}p{9.09mm}>{\centering\arraybackslash}p{9.09mm}>{\centering\arraybackslash}p{10.22mm}>{\centering\arraybackslash}p{10.22mm}!{\ZV}>{\centering\arraybackslash}p{14.20mm}!{\ZV}>{\centering\arraybackslash}p{9.09mm}>{\centering\arraybackslash}p{9.09mm}>{\centering\arraybackslash}p{10.22mm}>{\centering\arraybackslash}p{10.22mm}}\ZH
\multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to13.63mm{\EH{13.63mm}{Number of days}\hss}}} & \multicolumn{4}{@{}c@{}!{\ZV}}{\vbox{\hbox to38.62mm{\EH{38.62mm}{Anomaly of Mercury in days}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to13.63mm{\EH{13.63mm}{Number of hours}\hss}}} & \multicolumn{4}{@{}c@{}!{\ZV}}{\vbox{\hbox to38.62mm{\EH{38.62mm}{Anomaly of Mercury in hours}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to14.20mm{\EH{14.20mm}{Parts of hours}\hss}}} & \multicolumn{4}{@{}c@{}}{\vbox{\hbox to38.62mm{\EH{38.62mm}{Anomaly of Mercury in parts of hours}\hss}}}\\[2pt]
 & \Fit{0.87}{10.41mm}{\textbf{Signs}} & \Fit{0.99}{9.15mm}{\textbf{Deg.}} & \textbf{Min.} & \textbf{Sec.} &  & \Fit{0.87}{10.41mm}{\textbf{Signs}} & \Fit{0.99}{9.15mm}{\textbf{Deg.}} & \textbf{Min.} & \textbf{Sec.} &  & \Fit{0.87}{10.41mm}{\textbf{Signs}} & \Fit{0.99}{9.15mm}{\textbf{Deg.}} & \textbf{Min.} & \textbf{Sec.}\\
\ZH
\Z{}1 & 0 & \Z{}3 & \Z{}6 & 24 & \Z{}1 & 0 & 0 & \Z{}7 & 46 & \Z{}2 & 0 & 0 & 0 & 15\\
\Z{}2 & 0 & \Z{}6 & 12 & 48 & \Z{}2 & 0 & 0 & 15 & 32 & \Z{}4 & 0 & 0 & 0 & 31\\
\Z{}3 & 0 & \Z{}9 & 19 & 12 & \Z{}3 & 0 & 0 & 23 & 18 & \Z{}6 & 0 & 0 & 0 & 47\\
\Z{}4 & 0 & 12 & 25 & 36 & \Z{}4 & 0 & 0 & 31 & \Z{}4 & \Z{}8 & 0 & 0 & 1 & \Z{}2\\
\Z{}5 & 0 & 15 & 32 & \Z{}1 & \Z{}5 & 0 & 0 & 38 & 50 & 10 & 0 & 0 & 1 & 18\\
\end{tabular}\par}
\end{ZTab}
\begin{ZTab}{130}{160.3mm}{\Drop{zi-en-t19}{2}{Table 19}}{Table 19}{\small\raggedright\textbf{Table 19.} The mean motion of the node in the collected and the single Arab years and in the Arab months, in signs, degrees, minutes and seconds.\par}\vskip 5pt
{\centering\footnotesize \begin{tabular}{>{\centering\arraybackslash}p{12.91mm}!{\ZV}>{\centering\arraybackslash}p{8.80mm}>{\centering\arraybackslash}p{8.80mm}>{\centering\arraybackslash}p{9.98mm}>{\centering\arraybackslash}p{9.98mm}!{\ZV}>{\centering\arraybackslash}p{10.56mm}!{\ZV}>{\centering\arraybackslash}p{8.80mm}>{\centering\arraybackslash}p{8.80mm}>{\centering\arraybackslash}p{9.98mm}>{\centering\arraybackslash}p{9.98mm}!{\ZV}>{\ZL\arraybackslash}p{21.13mm}!{\ZV}>{\centering\arraybackslash}p{8.80mm}>{\centering\arraybackslash}p{8.80mm}>{\centering\arraybackslash}p{9.98mm}>{\centering\arraybackslash}p{9.98mm}}\ZH
\multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to12.91mm{\EH{12.91mm}{\Fit{0.86}{12.98mm}{Collected years}}\hss}}} & \multicolumn{4}{@{}c@{}!{\ZV}}{\vbox{\hbox to37.56mm{\EH{37.56mm}{Mean motion of the node in the collected years}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to10.56mm{\EH{10.56mm}{Single years}\hss}}} & \multicolumn{4}{@{}c@{}!{\ZV}}{\vbox{\hbox to37.56mm{\EH{37.56mm}{Mean motion of the node in the single years}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to21.13mm{\EH{21.13mm}{Months of the Arabs}\hss}}} & \multicolumn{4}{@{}c@{}}{\vbox{\hbox to37.56mm{\EH{37.56mm}{Mean motion of the node in the months}\hss}}}\\[2pt]
 & \Fit{0.84}{10.50mm}{\textbf{Signs}} & \Fit{0.95}{9.22mm}{\textbf{Deg.}} & \textbf{Min.} & \textbf{Sec.} &  & \Fit{0.84}{10.50mm}{\textbf{Signs}} & \Fit{0.95}{9.22mm}{\textbf{Deg.}} & \textbf{Min.} & \textbf{Sec.} & \multicolumn{1}{>{\centering\arraybackslash}p{21.13mm}!{\ZV}}{} & \Fit{0.84}{10.50mm}{\textbf{Signs}} & \Fit{0.95}{9.22mm}{\textbf{Deg.}} & \textbf{Min.} & \textbf{Sec.}\\
\ZH
Epoch & \Z{}7 & 23 & 47 & 38 & \Z{}1 & \Z{}0 & 18 & 45 & 45 & al-Muḥarram & 0 & \Z{}1 & 35 & 24\\
\Z{}30 & \Z{}2 & 17 & 15 & 21 & \Z{}2 & \Z{}1 & \Z{}7 & 34 & 41 & Ṣafar & 0 & \Z{}3 & \Z{}7 & 37\\
\Z{}60 & \Z{}9 & 10 & 43 & \Z{}4 & \Z{}3 & \Z{}1 & 26 & 20 & 26 & Rabīʿ I & 0 & \Z{}4 & 43 & \Z{}1\\
\end{tabular}\par}
\end{ZTab}
\begin{ZTab}{131}{163.2mm}{\Drop{zi-en-t20}{2}{Table 20}}{Table 20}{\small\raggedright\textbf{Table 20.} The mean motion of the node in 1–30 days, in 1–24 hours and in 2–60 minutes of an hour, the last in signs, degrees, minutes, seconds and thirds.\par}\vskip 5pt
{\centering\footnotesize \begin{tabular}{>{\centering\arraybackslash}p{13.63mm}!{\ZV}>{\centering\arraybackslash}p{8.52mm}>{\centering\arraybackslash}p{8.52mm}>{\centering\arraybackslash}p{9.66mm}>{\centering\arraybackslash}p{9.66mm}!{\ZV}>{\centering\arraybackslash}p{13.63mm}!{\ZV}>{\centering\arraybackslash}p{8.52mm}>{\centering\arraybackslash}p{8.52mm}>{\centering\arraybackslash}p{9.66mm}>{\centering\arraybackslash}p{9.66mm}!{\ZV}>{\centering\arraybackslash}p{14.20mm}!{\ZV}>{\centering\arraybackslash}p{8.52mm}>{\centering\arraybackslash}p{8.52mm}>{\centering\arraybackslash}p{9.09mm}>{\centering\arraybackslash}p{9.09mm}>{\centering\arraybackslash}p{10.79mm}}\ZH
\multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to13.63mm{\EH{13.63mm}{Number of days}\hss}}} & \multicolumn{4}{@{}c@{}!{\ZV}}{\vbox{\hbox to36.35mm{\EH{36.35mm}{Mean motion of the node in days}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to13.63mm{\EH{13.63mm}{Number of hours}\hss}}} & \multicolumn{4}{@{}c@{}!{\ZV}}{\vbox{\hbox to36.35mm{\EH{36.35mm}{Mean motion of the node in hours}\hss}}} & \multicolumn{1}{@{}c@{}!{\ZV}}{\vbox{\hbox to14.20mm{\EH{14.20mm}{Parts of hours}\hss}}} & \multicolumn{5}{@{}c@{}}{\vbox{\hbox to46.00mm{\EH{46.00mm}{Mean motion of the node in parts of hours}\hss}}}\\[2pt]
 & \Fit{0.80}{10.59mm}{\textbf{Signs}} & \Fit{0.92}{9.30mm}{\textbf{Deg.}} & \textbf{Min.} & \textbf{Sec.} &  & \Fit{0.80}{10.59mm}{\textbf{Signs}} & \Fit{0.92}{9.30mm}{\textbf{Deg.}} & \textbf{Min.} & \textbf{Sec.} &  & \Fit{0.80}{10.59mm}{\textbf{Signs}} & \Fit{0.92}{9.30mm}{\textbf{Deg.}} & \Fit{0.97}{9.38mm}{\textbf{Min.}} & \textbf{Sec.} & \Fit{0.85}{12.65mm}{\textbf{Thirds}}\\
\ZH
\Z{}1 & 0 & 0 & \Z{}3 & 11 & \Z{}1 & 0 & 0 & 0 & \Z{}8 & \Z{}2 & 0 & 0 & 0 & 0 & 16\\
\Z{}2 & 0 & 0 & \Z{}6 & 22 & \Z{}2 & 0 & 0 & 0 & 16 & \Z{}4 & 0 & 0 & 0 & 0 & 32\\
\Z{}3 & 0 & 0 & \Z{}9 & 32 & \Z{}3 & 0 & 0 & 0 & 24 & \Z{}6 & 0 & 0 & 0 & 0 & 48\\
\Z{}4 & 0 & 0 & 12 & 43 & \Z{}4 & 0 & 0 & 0 & 32 & \Z{}8 & 0 & 0 & 0 & 1 & \Z{}4\\
\end{tabular}\par}
\end{ZTab}
\begin{ZTab}{132}{163.2mm}{\Drop{zi-en-t21}{2}{Table 21}}{Table 21}{\small\raggedright\textbf{Table 21.} The equations of the sun and of the moon, the declination of the sun and the latitude of the moon for the arguments 0ˢ 1° to 1ˢ 0° (and 11ˢ 29° to 11ˢ 0°).\par}\vskip 5pt
{\centering\footnotesize \begin{tabular}{>{\centering\arraybackslash}p{9.81mm}>{\centering\arraybackslash}p{9.81mm}>{\centering\arraybackslash}p{9.81mm}>{\centering\arraybackslash}p{9.81mm}!{\ZV}>{\centering\arraybackslash}p{9.15mm}>{\centering\arraybackslash}p{10.46mm}>{\centering\arraybackslash}p{10.46mm}!{\ZV}>{\centering\arraybackslash}p{9.15mm}>{\centering\arraybackslash}p{10.46mm}>{\centering\arraybackslash}p{10.46mm}!{\ZV}>{\centering\arraybackslash}p{9.81mm}>{\centering\arraybackslash}p{10.46mm}>{\centering\arraybackslash}p{10.46mm}!{\ZV}>{\centering\arraybackslash}p{9.15mm}>{\centering\arraybackslash}p{10.46mm}>{\centering\arraybackslash}p{10.46mm}}\ZH
\multicolumn{4}{@{}c@{}!{\ZV}}{\vbox{\hbox to39.22mm{\EH{39.22mm}{Argument}\hss}\vskip1pt \hbox to39.22mm{\EH{19.61mm}{Reckoning to be subtracted, and increase of the equation and of the number}\EH{19.61mm}{Reckoning to be added, and decrease of the equation and of the number}\hss}}} & \multicolumn{3}{@{}c@{}!{\ZV}}{\vbox{\hbox to30.07mm{\EH{30.07mm}{Equation of the sun, motion slow}\hss}}} & \multicolumn{3}{@{}c@{}!{\ZV}}{\vbox{\hbox to30.07mm{\EH{30.07mm}{Equation of the moon, motion slow}\hss}}} & \multicolumn{3}{@{}c@{}!{\ZV}}{\vbox{\hbox to30.72mm{\EH{30.72mm}{Declination of the sun, approaching}\hss}}} & \multicolumn{3}{@{}c@{}}{\vbox{\hbox to30.07mm{\EH{30.07mm}{Latitude of the moon, approaching}\hss}}}\\[2pt]
\Fit{0.96}{10.23mm}{\textbf{Signs}} & \textbf{Deg.} & \Fit{0.96}{10.23mm}{\textbf{Signs}} & \textbf{Deg.} & \textbf{Deg.} & \textbf{Min.} & \textbf{Sec.} & \textbf{Deg.} & \textbf{Min.} & \textbf{Sec.} & \textbf{Deg.} & \textbf{Min.} & \textbf{Sec.} & \textbf{Deg.} & \textbf{Min.} & \textbf{Sec.}\\
\ZH
0 & \Z{}1 & 11 & 29 & 0 & \Z{}2 & 17 & 0 & \Z{}5 & \Z{}1 & \Z{}0 & 24 & 16 & 0 & \Z{}4 & 42\\
0 & \Z{}2 & 11 & 28 & 0 & \Z{}4 & 33 & 0 & 10 & \Z{}2 & \Z{}0 & 48 & 31 & 0 & \Z{}9 & 25\\
0 & \Z{}3 & 11 & 27 & 0 & \Z{}6 & 49 & 0 & 15 & \Z{}3 & \Z{}1 & 12 & 45 & 0 & 14 & \Z{}8\\
\end{tabular}\par}
\end{ZTab}
\begin{ZTab}{133}{166.0mm}{\Drop{zi-en-t22}{2}{Table 22}}{Table 22}{\small\raggedright\textbf{Table 22.} The equations of the sun and of the moon, the declination of the sun and the latitude of the moon for the arguments 1ˢ 1° to 2ˢ 0° (and 10ˢ 29° to 10ˢ 0°).\par}\vskip 5pt
{\centering\footnotesize \begin{tabular}{>{\centering\arraybackslash}p{11.64mm}>{\centering\arraybackslash}p{10.35mm}>{\centering\arraybackslash}p{11.00mm}>{\centering\arraybackslash}p{10.35mm}!{\ZV}>{\centering\arraybackslash}p{9.06mm}>{\centering\arraybackslash}p{10.35mm}>{\centering\arraybackslash}p{10.35mm}!{\ZV}>{\centering\arraybackslash}p{9.06mm}>{\centering\arraybackslash}p{10.35mm}>{\centering\arraybackslash}p{10.35mm}!{\ZV}>{\centering\arraybackslash}p{9.70mm}>{\centering\arraybackslash}p{10.35mm}>{\centering\arraybackslash}p{10.35mm}!{\ZV}>{\centering\arraybackslash}p{9.06mm}>{\centering\arraybackslash}p{10.35mm}>{\centering\arraybackslash}p{10.35mm}}\ZH
\multicolumn{4}{@{}c@{}!{\ZV}}{\vbox{\hbox to43.34mm{\EH{43.34mm}{Argument}\hss}\vskip1pt \hbox to43.34mm{\EH{21.99mm}{Reckoning to be subtracted, and increase of the equation and of the number}\EH{21.35mm}{Reckoning to be added, and decrease of the equation and of the number}\hss}}} & \multicolumn{3}{@{}c@{}!{\ZV}}{\vbox{\hbox to29.76mm{\EH{29.76mm}{Equation of the sun, motion slow}\hss}}} & \multicolumn{3}{@{}c@{}!{\ZV}}{\vbox{\hbox to29.76mm{\EH{29.76mm}{Equation of the moon, motion slow}\hss}}} & \multicolumn{3}{@{}c@{}!{\ZV}}{\vbox{\hbox to30.40mm{\EH{30.40mm}{Declination of the sun, approaching}\hss}}} & \multicolumn{3}{@{}c@{}}{\vbox{\hbox to29.76mm{\EH{29.76mm}{Latitude of the moon, approaching}\hss}}}\\[2pt]
\textbf{Signs} & \textbf{Deg.} & \textbf{Signs} & \textbf{Deg.} & \Fit{0.99}{9.15mm}{\textbf{Deg.}} & \textbf{Min.} & \textbf{Sec.} & \Fit{0.99}{9.15mm}{\textbf{Deg.}} & \textbf{Min.} & \textbf{Sec.} & \textbf{Deg.} & \textbf{Min.} & \textbf{Sec.} & \Fit{0.99}{9.15mm}{\textbf{Deg.}} & \textbf{Min.} & \textbf{Sec.}\\
\ZH
1 & \Z{}1 & 10 & 29 & 1 & \Z{}7 & 32 & 2 & 29 & \Z{}6 & 12 & \Z{}1 & 11 & 2 & 19 & \Z{}3\\
1 & \Z{}2 & 10 & 28 & 1 & \Z{}9 & 32 & 2 & 33 & 34 & 12 & 22 & 23 & 2 & 23 & \Z{}3\\
1 & \Z{}3 & 10 & 27 & 1 & 11 & 29 & 2 & 37 & 53 & 12 & 43 & 20 & 2 & 27 & \Z{}3\\
\end{tabular}\par}
\end{ZTab}
\begin{ZTab}{134}{166.0mm}{\Drop{zi-en-t23}{2}{Table 23}}{Table 23}{\small\raggedright\textbf{Table 23.} The equations of the sun and of the moon, the declination of the sun and the latitude of the moon for the arguments 2ˢ 1° to 3ˢ 0° (and 9ˢ 29° to 9ˢ 0°).\par}\vskip 5pt
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{138}{166.0mm}{\Drop{zi-en-t27}{2}{Table 27}}{Table 27}{\small\raggedright\textbf{Table 27.} The equations of Saturn, with its corrected apogee, first station and latitude, for the arguments 0ˢ 1° to 1ˢ 0° (and 11ˢ 29° to 11ˢ 0°).\par}\vskip 5pt
\ZC{The place of its node: 3 signs 13° 12′}
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{139}{166.0mm}{\Drop{zi-en-t28}{2}{Table 28}}{Table 28}{\small\raggedright\textbf{Table 28.} The equations of Saturn, with its corrected apogee, first station and latitude, for the arguments 1ˢ 1° to 2ˢ 0° (and 10ˢ 29° to 10ˢ 0°).\par}\vskip 5pt
\ZC{The place of its node: 3 signs 13° 12′}
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{140}{166.0mm}{\Drop{zi-en-t29}{2}{Table 29}}{Table 29}{\small\raggedright\textbf{Table 29.} The equations of Saturn, with its corrected apogee, first station and latitude, for the arguments 2ˢ 1° to 3ˢ 0° (and 9ˢ 29° to 9ˢ 0°).\par}\vskip 5pt
\ZC{The place of its node: 3 signs 13° 12′}
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{144}{166.0mm}{\Drop{zi-en-t33}{2}{Table 33}}{Table 33}{\small\raggedright\textbf{Table 33.} The equations of Jupiter, with its corrected apogee, first station and latitude, for the arguments 0ˢ 1° to 1ˢ 0° (and 11ˢ 29° to 11ˢ 0°).\par}\vskip 5pt
\ZC{The place of its node: 2 signs 22° 1′}
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{145}{166.0mm}{\Drop{zi-en-t34}{2}{Table 34}}{Table 34}{\small\raggedright\textbf{Table 34.} The equations of Jupiter, with its corrected apogee, first station and latitude, for the arguments 1ˢ 1° to 2ˢ 0° (and 10ˢ 29° to 10ˢ 0°).\par}\vskip 5pt
\ZC{The place of its node: 2 signs 12° 1′}
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{146}{166.0mm}{\Drop{zi-en-t35}{2}{Table 35}}{Table 35}{\small\raggedright\textbf{Table 35.} The equations of Jupiter, with its corrected apogee, first station and latitude, for the arguments 2ˢ 1° to 3ˢ 0° (and 9ˢ 29° to 9ˢ 0°).\par}\vskip 5pt
\ZC{The place of its node: 2 signs 22° 1′}
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{150}{166.0mm}{\Drop{zi-en-t39}{2}{Table 39}}{Table 39}{\small\raggedright\textbf{Table 39.} The equations of Mars, with its corrected apogee, first station and latitude, for the arguments 0ˢ 1° to 1ˢ 0° (and 11ˢ 29° to 11ˢ 0°).\par}\vskip 5pt
\ZC{The place of its node: 0 signs 21° 54′}
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{151}{166.0mm}{\Drop{zi-en-t40}{2}{Table 40}}{Table 40}{\small\raggedright\textbf{Table 40.} The equations of Mars, with its corrected apogee, first station and latitude, for the arguments 1ˢ 1° to 2ˢ 0° (and 10ˢ 29° to 10ˢ 0°).\par}\vskip 5pt
\ZC{The place of its node: 0 signs 21° 54′}
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{152}{166.0mm}{\Drop{zi-en-t41}{2}{Table 41}}{Table 41}{\small\raggedright\textbf{Table 41.} The equations of Mars, with its corrected apogee, first station and latitude, for the arguments 2ˢ 1° to 3ˢ 0° (and 9ˢ 29° to 9ˢ 0°).\par}\vskip 5pt
\ZC{The place of its node: 0 signs 21° 54′}
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{156}{166.0mm}{\Drop{zi-en-t45}{2}{Table 45}}{Table 45}{\small\raggedright\textbf{Table 45.} The equations of Venus, with its corrected apogee, first station and latitude, for the arguments 0ˢ 1° to 1ˢ 0° (and 11ˢ 29° to 11ˢ 0°).\par}\vskip 5pt
\ZC{The place of its node: 1 sign 29° 27′}
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{157}{166.0mm}{\Drop{zi-en-t46}{2}{Table 46}}{Table 46}{\small\raggedright\textbf{Table 46.} The equations of Venus, with its corrected apogee, first station and latitude, for the arguments 1ˢ 1° to 2ˢ 0° (and 10ˢ 29° to 10ˢ 0°).\par}\vskip 5pt
\ZC{The place of its node: 1 sign 29° 27′}
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{158}{166.0mm}{\Drop{zi-en-t47}{2}{Table 47}}{Table 47}{\small\raggedright\textbf{Table 47.} The equations of Venus, with its corrected apogee, first station and latitude, for the arguments 2ˢ 1° to 3ˢ 0° (and 9ˢ 29° to 9ˢ 0°).\par}\vskip 5pt
\ZC{The place of its node: 1 sign 29° 27′}
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{162}{166.0mm}{\Drop{zi-en-t51}{2}{Table 51}}{Table 51}{\small\raggedright\textbf{Table 51.} The equations of Mercury, with its corrected apogee, first station and latitude, for the arguments 0ˢ 1° to 1ˢ 0° (and 11ˢ 29° to 11ˢ 0°).\par}\vskip 5pt
\ZC{The place of its node: 0 signs 21° 10′}
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{163}{166.0mm}{\Drop{zi-en-t52}{2}{Table 52}}{Table 52}{\small\raggedright\textbf{Table 52.} The equations of Mercury, with its corrected apogee, first station and latitude, for the arguments 1ˢ 1° to 2ˢ 0° (and 10ˢ 29° to 10ˢ 0°).\par}\vskip 5pt
\ZC{The place of its node: 0 signs 21° 10′}
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{164}{166.0mm}{\Drop{zi-en-t53}{2}{Table 53}}{Table 53}{\small\raggedright\textbf{Table 53.} The equations of Mercury, with its corrected apogee, first station and latitude, for the arguments 2ˢ 1° to 3ˢ 0° (and 9ˢ 29° to 9ˢ 0°).\par}\vskip 5pt
\ZC{The place of its node: 0 signs 21° 10′}
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{168}{174.6mm}{\Drop{zi-en-t57a-57b}{2}{Table 57a, 57b}}{Table 57a, 57b}{\small\raggedright\textbf{Table 57a, 57b.} The distances of the moon from the sun for the first visibility of the crescent, by the faces (decans) of the signs; and the orders of the sexagesimal places that arise in multiplication.\par}\vskip 5pt
{\centering\scriptsize %
\par}
\ZC{This being so, since the order of treatment brings us to the eclipses of the sun and the moon,}
\ZC{some things must first be noted that may bear us up; and in the first place}
\ZC{it must be understood what comes from the multiplication of the parts by themselves or by others.}
\ZC{This will be found in the table below, where any two of them meet.}
\ZC{What is produced by the multiplication of which. (O)}
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{169}{166.0mm}{\Drop{zi-en-t58}{2}{Table 58}}{Table 58}{\small\raggedright\textbf{Table 58.} The sine table, the sines of 1° to 90° to the radius 60, with the four arguments of each sine.\par}\vskip 5pt
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{170}{146.0mm}{\Drop{zi-en-t58a}{2}{Table 58a}}{Table 58a}{\small\raggedright\textbf{Table 58a.} The sine table continued, the sines of 61° to 90° to the radius 60, with the four arguments of each sine.\par}\vskip 5pt
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{171}{146.0mm}{\Drop{zi-en-t59}{2}{Table 59}}{Table 59}{\small\raggedright\textbf{Table 59.} The right ascensions of every degree of Capricorn, Aquarius, Pisces and Aries, counted from the beginning of Capricorn.\par}\vskip 5pt
{\centering\scriptsize %
\par}
\end{ZTab}
\begin{ZTab}{172}{146.0mm}{\Drop{zi-en-t59a}{2}{Table 59a}}{Table 59a}{\small\raggedright\textbf{Table 59a.} The right ascensions of every degree of Taurus, Gemini, Cancer and Leo, counted from the beginning of Capricorn.\par}\vskip 5pt
{\centering\scriptsize %
\par}
\end{ZTab}
\begin{ZTab}{173}{146.0mm}{\Drop{zi-en-t59b}{2}{Table 59b}}{Table 59b}{\small\raggedright\textbf{Table 59b.} The right ascensions of every degree of Virgo, Libra, Scorpio and Sagittarius, counted from the beginning of Capricorn.\par}\vskip 5pt
{\centering\scriptsize %
\par}
\end{ZTab}
\begin{ZTab}{174}{146.0mm}{\Drop{zi-en-t60}{2}{Table 60}}{Table 60}{\small\raggedright\textbf{Table 60.} The shadow table, the shadow of a gnomon of 12 digits for the altitudes 1° to 90°.\par}\vskip 5pt
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{175}{160.3mm}{\Drop{zi-en-t61}{2}{Table 61}}{Table 61}{\small\raggedright\textbf{Table 61.} The true hourly motions of the sun and the moon, the radii of the sun and the moon and the two columns of the dragon, for the anomalies 1° to 30° and 359° to 330°.\par}\vskip 5pt
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{176}{160.3mm}{\Drop{zi-en-t62}{2}{Table 62}}{Table 62}{\small\raggedright\textbf{Table 62.} The true hourly motions of the sun and the moon, the radii of the sun and the moon and the two columns of the dragon, for the anomalies 31° to 60° and 329° to 300°.\par}\vskip 5pt
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{177}{160.3mm}{\Drop{zi-en-t63}{2}{Table 63}}{Table 63}{\small\raggedright\textbf{Table 63.} The true hourly motions of the sun and the moon, the radii of the sun and the moon and the two columns of the dragon, for the anomalies 61° to 90° and 299° to 270°.\par}\vskip 5pt
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{181}{146.0mm}{\Drop{zi-en-t67}{2}{Table 67}}{Table 67}{\small\raggedright\textbf{Table 67.} The equation of time for every degree of the sun from Aries to Virgo, in minutes and seconds of time.\par}\vskip 5pt
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{182}{146.0mm}{\Drop{zi-en-t68}{2}{Table 68}}{Table 68}{\small\raggedright\textbf{Table 68.} The equation of time for every degree of the sun from Libra to Pisces, in minutes and seconds of time.\par}\vskip 5pt
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{183}{167.4mm}{\Drop{zi-en-t69}{2}{Table 69}}{Table 69}{\small\raggedright\textbf{Table 69.} The mean conjunctions of the sun and the moon in the collected Arab years, for the meridian of Cordoba: the time from the beginning of the year to the conjunction, the mean longitude, the anomaly of the moon and the argument of latitude.\par}\vskip 5pt
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{184}{167.4mm}{\Drop{zi-en-t70}{2}{Table 70}}{Table 70}{\small\raggedright\textbf{Table 70.} The mean oppositions of the sun and the moon in the collected Arab years, for the meridian of Cordoba: the time from the beginning of the year to the opposition, the mean longitude, the anomaly of the moon and the argument of latitude.\par}\vskip 5pt
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{185}{167.4mm}{\Drop{zi-en-t71}{2}{Table 71}}{Table 71}{\small\raggedright\textbf{Table 71.} The conjunctions and oppositions in the single Arab years 1–30: the time to be added (with the days to be subtracted), the mean longitude, the anomaly of the moon and the argument of latitude.\par}\vskip 5pt
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{186}{167.4mm}{\Drop{zi-en-t72}{2}{Table 72}}{Table 72}{\small\raggedright\textbf{Table 72.} The conjunctions and oppositions in the Arab months: the time to be added (with the days to be subtracted), the mean longitude, the anomaly of the moon and the argument of latitude for the months elapsed.\par}\vskip 5pt
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{187}{146.0mm}{\Drop{zi-en-t73}{2}{Table 73}}{Table 73}{\small\raggedright\textbf{Table 73.} The lunar eclipses at the greatest distance of the moon : the digits, the immersion and the half duration for the arguments of latitude 0°-10° 50′ and 169° 10′-180°, and the table of proportion for the anomalies 2°-60° and 300°-358°.\par}\vskip 5pt
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{188}{146.0mm}{\Drop{zi-en-t74}{2}{Table 74}}{Table 74}{\small\raggedright\textbf{Table 74.} The lunar eclipses at the greatest distance continued: the digits, the immersion and the half duration for the arguments of latitude 359° 30′-349° 0′ and 180° 30′-191° 0′, and the table of proportion for the anomalies 62°-120° and 240°-298°.\par}\vskip 5pt
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{189}{146.0mm}{\Drop{zi-en-t75}{2}{Table 75}}{Table 75}{\small\raggedright\textbf{Table 75.} The lunar eclipses at the least distance of the moon : the digits, the immersion and the half duration for the arguments of latitude 0°-13° 17′ and 166° 43′-180°, and the table of proportion for the anomalies 122°-180° and 180°-238°.\par}\vskip 5pt
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{190}{153.2mm}{\Drop{zi-en-t76}{2}{Table 76}}{Table 76}{\small\raggedright\textbf{Table 76.} The lunar eclipses at the least distance continued: the digits, the immersion and the half duration for the arguments of latitude 359° 30′-346° 43′ and 180° 30′-193° 17′, and the area digits of the sun and the moon for the digits of the diameter 1–12.\par}\vskip 5pt
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{191}{146.0mm}{\Drop{zi-en-t77}{2}{Table 77}}{Table 77}{\small\raggedright\textbf{Table 77.} The parallaxes of the moon : the parallax in longitude, in time, by the hour angle, and the parallax in latitude by the zenith distance, for 1° to 60°.\par}\vskip 5pt
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{192}{146.0mm}{\Drop{zi-en-t77a}{2}{Table 77a}}{Table 77a}{\small\raggedright\textbf{Table 77a.} The parallaxes of the moon continued: the parallax in longitude, in time, for 61° to 150° and the parallax in latitude for 61° to 90°.\par}\vskip 5pt
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{193}{146.0mm}{\Drop{zi-en-t78}{2}{Table 78}}{Table 78}{\small\raggedright\textbf{Table 78.} The solar eclipses at the greatest and at the least distance of the moon: the digits and the immersion for the arguments of latitude near the nodes.\par}\vskip 5pt
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{194}{146.0mm}{\Drop{zi-en-t79}{2}{Table 79}}{Table 79}{\small\raggedright\textbf{Table 79.} The division of the houses for the ascendant in Aries: the beginnings of the second to the sixth house for every degree of the ascendant.\par}\vskip 5pt
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{195}{146.0mm}{\Drop{zi-en-t80}{2}{Table 80}}{Table 80}{\small\raggedright\textbf{Table 80.} The division of the houses for the ascendant in Taurus: the beginnings of the second to the sixth house for every degree of the ascendant.\par}\vskip 5pt
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{196}{146.0mm}{\Drop{zi-en-t81}{2}{Table 81}}{Table 81}{\small\raggedright\textbf{Table 81.} The division of the houses for the ascendant in Gemini: the beginnings of the second to the sixth house for every degree of the ascendant.\par}\vskip 5pt
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{197}{146.0mm}{\Drop{zi-en-t82}{2}{Table 82}}{Table 82}{\small\raggedright\textbf{Table 82.} The division of the houses for the ascendant in Cancer: the beginnings of the second to the sixth house for every degree of the ascendant.\par}\vskip 5pt
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{198}{146.0mm}{\Drop{zi-en-t83}{2}{Table 83}}{Table 83}{\small\raggedright\textbf{Table 83.} The division of the houses for the ascendant in Leo: the beginnings of the second to the sixth house for every degree of the ascendant.\par}\vskip 5pt
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{199}{146.0mm}{\Drop{zi-en-t84}{2}{Table 84}}{Table 84}{\small\raggedright\textbf{Table 84.} The division of the houses for the ascendant in Virgo: the beginnings of the second to the sixth house for every degree of the ascendant.\par}\vskip 5pt
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{200}{146.0mm}{\Drop{zi-en-t85}{2}{Table 85}}{Table 85}{\small\raggedright\textbf{Table 85.} The division of the houses for the ascendant in Libra: the beginnings of the second to the sixth house for every degree of the ascendant.\par}\vskip 5pt
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{201}{146.0mm}{\Drop{zi-en-t86}{2}{Table 86}}{Table 86}{\small\raggedright\textbf{Table 86.} The division of the houses for the ascendant in Scorpio: the beginnings of the second to the sixth house for every degree of the ascendant.\par}\vskip 5pt
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{202}{146.0mm}{\Drop{zi-en-t87}{2}{Table 87}}{Table 87}{\small\raggedright\textbf{Table 87.} The division of the houses for the ascendant in Sagittarius: the beginnings of the second to the sixth house for every degree of the ascendant.\par}\vskip 5pt
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{203}{146.0mm}{\Drop{zi-en-t88}{2}{Table 88}}{Table 88}{\small\raggedright\textbf{Table 88.} The division of the houses for the ascendant in Capricorn: the beginnings of the second to the sixth house for every degree of the ascendant.\par}\vskip 5pt
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{204}{146.0mm}{\Drop{zi-en-t89}{2}{Table 89}}{Table 89}{\small\raggedright\textbf{Table 89.} The division of the houses for the ascendant in Aquarius: the beginnings of the second to the sixth house for every degree of the ascendant.\par}\vskip 5pt
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{205}{146.0mm}{\Drop{zi-en-t90}{2}{Table 90}}{Table 90}{\small\raggedright\textbf{Table 90.} The division of the houses for the ascendant in Pisces: the beginnings of the second to the sixth house for every degree of the ascendant.\par}\vskip 5pt
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{206}{146.0mm}{\Drop{zi-en-t91}{2}{Table 91}}{Table 91}{\small\raggedright\textbf{Table 91.} The projection of the rays for the latitude 38° 30′: three fields, for the ascendant at 5°, 10° and 15° of Aries, each with the numbers for the sextile, the quadrature and the trine.\par}\vskip 5pt
{\centering\small \begin{tabular}{>{\centering\arraybackslash}p{55.77mm}!{\ZV}>{\centering\arraybackslash}p{50.05mm}!{\ZV}>{\centering\arraybackslash}p{37.18mm}}\ZH
 & \textbf{Five degrees of Aries} & \textbf{for the latitude 38° 30′}\\\ZH\end{tabular}%
\par}
\ZC{Ten degrees of Aries}
\ZC{Sextile 49° 11′ — quadrature 73° 46′ — trine 98° 22′}
{\centering\footnotesize %
\par}
\ZC{Fifteen degrees of Aries}
\ZC{Sextile 49° 32′ — quadrature 74° 18′ — trine 99° 4′}
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{207}{146.0mm}{\Drop{zi-en-t92}{2}{Table 92}}{Table 92}{\small\raggedright\textbf{Table 92.} The projection of the rays continued: three fields, for the ascendant at 20°, 25° and 30° of Aries, each with the numbers for the sextile, the quadrature and the trine.\par}\vskip 5pt
\ZC{Twenty degrees of Aries}
\ZC{Sextile 49° 57′ — quadrature 74° 56′ — trine 99° 54′}
{\centering\footnotesize %
\par}
\ZC{Twenty-five degrees of Aries}
\ZC{Sextile 50° 29′ — quadrature 75° 43′ — trine 100° 58′}
{\centering\footnotesize %
\par}
\ZC{Thirty degrees of Aries}
\ZC{Sextile 50° 47′ — quadrature 76° 10′ — trine 101° 33′}
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{208}{146.0mm}{\Drop{zi-en-t93}{2}{Table 93}}{Table 93}{\small\raggedright\textbf{Table 93.} The projection of the rays continued: three fields, for the ascendant at 5°, 10° and 15° of Taurus, the columns from Taurus to Libra, each field with the numbers for the sextile, the quadrature and the trine.\par}\vskip 5pt
\ZC{Five degrees of Taurus}
\ZC{Sextile 50° 54′ — quadrature 76° 21′ — trine 101° 70′ (!)}
{\centering\footnotesize %
\par}
\ZC{Ten degrees of Taurus}
\ZC{Sextile 51° 24′ — quadrature 77° 21′ — trine 103° 8′}
{\centering\footnotesize %
\par}
\ZC{Fifteen degrees of Taurus}
\ZC{Sextile 54° 36′ — quadrature 81° 55′ — trine 109° 13′}
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{209}{146.0mm}{\Drop{zi-en-t94}{2}{Table 94}}{Table 94}{\small\raggedright\textbf{Table 94.} The projection of the rays continued: three fields, for the ascendant at 20°, 25° and 30° of Taurus, the columns from Taurus to Libra, each field with the numbers for the sextile, the quadrature and the trine.\par}\vskip 5pt
\ZC{Twenty degrees of Taurus}
\ZC{Sextile 52° 29′ — quadrature 78° 44′ — trine 104° 9′}
{\centering\footnotesize %
\par}
\ZC{Twenty-five degrees of Taurus}
\ZC{Sextile 53° 30′ — quadrature 80° 16′ — trine 107° 0′}
{\centering\footnotesize %
\par}
\ZC{Thirty degrees of Taurus}
\ZC{Sextile 54° 37′ — quadrature 81° 55′ — trine 109° 13′}
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{210}{146.0mm}{\Drop{zi-en-t95}{2}{Table 95}}{Table 95}{\small\raggedright\textbf{Table 95.} The projection of the rays continued: three fields, for the ascendant at 5°, 10° and 15° of Gemini, the columns from Gemini to Scorpio, each field with the numbers for the sextile, the quadrature and the trine.\par}\vskip 5pt
\ZC{Five degrees of Gemini}
\ZC{Sextile 54° 40′ — quadrature 82° 0′ — trine 109° 19′}
{\centering\footnotesize %
\par}
\ZC{Ten degrees of Gemini}
\ZC{Sextile 55° 55′ — quadrature 83° 52′ — trine 111° 50′}
{\centering\footnotesize %
\par}
\ZC{Fifteen degrees of Gemini}
\ZC{Sextile 56° 42′ — quadrature 85° 3′ — trine 113° 24′}
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{211}{146.0mm}{\Drop{zi-en-t96}{2}{Table 96}}{Table 96}{\small\raggedright\textbf{Table 96.} The projection of the rays continued: three fields, for the ascendant at 20°, 25° and 30° of Gemini, the columns from Gemini to Scorpio, each field with the numbers for the sextile, the quadrature and the trine.\par}\vskip 5pt
\ZC{Twenty degrees of Gemini}
\ZC{Sextile 57° 34′ — quadrature 86° 22′ — trine 115° 8′}
{\centering\footnotesize %
\par}
\ZC{Twenty-five degrees of Gemini}
\ZC{Sextile 58° 6′ — quadrature 87° 8′ — trine 116° 11′}
{\centering\footnotesize %
\par}
\ZC{Thirty degrees of Gemini}
\ZC{Sextile 59° 38′ — quadrature 88° 29′ — trine 119° 16′}
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{212}{146.0mm}{\Drop{zi-en-t97}{2}{Table 97}}{Table 97}{\small\raggedright\textbf{Table 97.} The projection of the rays continued: three fields, for the ascendant at 5°, 10° and 15° of Cancer, the columns from Cancer to Sagittarius, each field with the numbers for the sextile, the quadrature and the trine.\par}\vskip 5pt
\ZC{Five degrees of Cancer}
\ZC{Sextile 61° 11′ — quadrature 91° 46′ — trine 122° 12′}
{\centering\footnotesize %
\par}
\ZC{Ten degrees of Cancer}
\ZC{Sextile 61° 54′ — quadrature 92° 50′ — trine 124° 48′}
{\centering\footnotesize %
\par}
\ZC{Fifteen degrees of Cancer}
\ZC{Sextile 63° 53′ — quadrature 94° 50′ — trine 127° 46′}
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{213}{146.0mm}{\Drop{zi-en-t98}{2}{Table 98}}{Table 98}{\small\raggedright\textbf{Table 98.} The projection of the rays continued: three fields, for the ascendant at 20°, 25° and 30° of Cancer, each with the numbers for the sextile, the quadrature and the trine; the numbers of the three fields are, with a few exceptions, those of the fields of 5°, 10° and 15° of Cancer on p. 212.\par}\vskip 5pt
\ZC{Twenty degrees of Cancer}
\ZC{Sextile 64° 25′ — quadrature 96° 37′ — trine 128° 50′}
{\centering\footnotesize %
\par}
\ZC{Twenty-five degrees of Cancer}
\ZC{Sextile 65° 42′ — quadrature 97° 48′ — trine 130° 24′}
{\centering\footnotesize %
\par}
\ZC{Thirty degrees of Cancer}
\ZC{Sextile 65° 56′ — quadrature 98° 55′ — trine 131° 52′}
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{214}{146.0mm}{\Drop{zi-en-t99}{2}{Table 99}}{Table 99}{\small\raggedright\textbf{Table 99.} The projection of the rays continued: three fields, for the ascendant at 5°, 10° and 15° of Leo, the columns from Leo to Capricorn, each field with the numbers for the sextile, the quadrature and the trine.\par}\vskip 5pt
\ZC{Five degrees of Leo}
\ZC{Sextile 66° 26′ — quadrature 99° 39′ — trine 132° 52′}
{\centering\footnotesize %
\par}
\ZC{Ten degrees of Leo}
\ZC{Sextile 67° 17′ — quadrature 100° 57′ — trine 134° 34′}
{\centering\footnotesize %
\par}
\ZC{Fifteen degrees of Leo}
\ZC{Sextile 67° 58′ — quadrature 101° 57′ — trine 135° 56′}
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{215}{146.0mm}{\Drop{zi-en-t100}{2}{Table 100}}{Table 100}{\small\raggedright\textbf{Table 100.} The projection of the rays continued: three fields, for the ascendant at 20°, 25° and 30° of Leo, the columns from Leo to Capricorn, each field with the numbers for the sextile, the quadrature and the trine.\par}\vskip 5pt
\ZC{Twenty degrees of Leo}
\ZC{Sextile 68° 37′ — quadrature 102° 55′ — trine 137° 14′}
{\centering\footnotesize %
\par}
\ZC{Twenty-five degrees of Leo}
\ZC{Sextile 68° 41′ — quadrature 103° 1′ — trine 137° 21′}
{\centering\footnotesize %
\par}
\ZC{Thirty degrees of Leo}
\ZC{Sextile 69° 20′ — quadrature 104° 0′ — trine 138° 40′}
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{216}{146.0mm}{\Drop{zi-en-t101}{2}{Table 101}}{Table 101}{\small\raggedright\textbf{Table 101.} The projection of the rays continued: three fields, for the ascendant at 5°, 10° and 15° of Virgo, the columns from Virgo to Aquarius, each field with the numbers for the sextile, the quadrature and the trine.\par}\vskip 5pt
\ZC{Five degrees of Virgo}
\ZC{Sextile 69° 29′ — quadrature 104° 13′ — trine 138° 57′}
{\centering\footnotesize %
\par}
\ZC{Ten degrees of Virgo}
\ZC{Sextile 69°32′ — quadrature 104° 18′ — trine 139° 5′}
{\centering\footnotesize %
\par}
\ZC{Fifteen degrees of Virgo}
\ZC{Sextile 69° 39′ — quadrature 104° 28′ — trine 139° 18′}
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{217}{146.0mm}{\Drop{zi-en-t102}{2}{Table 102}}{Table 102}{\small\raggedright\textbf{Table 102.} The projection of the rays continued: three fields, for the ascendant at 20°, 25° and 30° of Virgo, the columns from Virgo to Aquarius, each field with the numbers for the sextile, the quadrature and the trine.\par}\vskip 5pt
\ZC{Twenty degrees of Virgo}
\ZC{Sextile 69° 30′ — quadrature 104° 15′ — trine 139° 0′}
{\centering\footnotesize %
\par}
\ZC{Twenty-five degrees of Virgo}
\ZC{Sextile 69° 50′ — quadrature 103° 40′ — trine 138° 26′}
{\centering\footnotesize %
\par}
\ZC{Thirty degrees of Virgo}
\ZC{Sextile 69°53′ — quadrature 103° 50′ — trine 138° 26′ (?)}
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{218}{146.0mm}{\Drop{zi-en-t103}{2}{Table 103}}{Table 103}{\small\raggedright\textbf{Table 103.} The projection of the rays continued: three fields, for the ascendant at 5°, 10° and 15° of Libra, the columns from Libra to Pisces, each field with the numbers for the sextile, the quadrature and the trine.\par}\vskip 5pt
\ZC{Five degrees of Libra}
\ZC{Sextile 68° 57′ — quadrature 103° 25′ — trine 137° 53′}
{\centering\footnotesize %
\par}
\ZC{Ten degrees of Libra}
\ZC{Sextile 68° 23′ — quadrature 102° 34′ — trine 136° 46′}
{\centering\footnotesize %
\par}
\ZC{Fifteen degrees of Libra}
\ZC{Sextile 68° 16′ — quadrature 102° 25′ — trine 136° 32′}
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{219}{146.0mm}{\Drop{zi-en-t104}{2}{Table 104}}{Table 104}{\small\raggedright\textbf{Table 104.} The projection of the rays continued: three fields, for the ascendant at 20°, 25° and 30° of Libra, the columns from Libra to Pisces, each field with the numbers for the sextile, the quadrature and the trine.\par}\vskip 5pt
\ZC{Twenty degrees of Libra}
\ZC{Sextile 67° 30′ — quadrature 101° 15′ — trine 135° 0′}
{\centering\footnotesize %
\par}
\ZC{Twenty-five degrees of Libra}
\ZC{Sextile 67° 2′ — quadrature 100° 32′ — trine 134° 3′}
{\centering\footnotesize %
\par}
\ZC{Thirty degrees of Libra}
\ZC{Sextile 66° 53′ — quadrature 100° 20′ — trine 133° 46′}
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{220}{146.0mm}{\Drop{zi-en-t105}{2}{Table 105}}{Table 105}{\small\raggedright\textbf{Table 105.} The projection of the rays continued: three fields, for the ascendant at 5°, 10° and 15° of Scorpio, the columns from Scorpio to Aries, each field with the numbers for the sextile, the quadrature and the trine.\par}\vskip 5pt
\ZC{Five degrees of Scorpio}
\ZC{Sextile 65° 28′ — quadrature 98° 58′ — trine 131° 56′}
{\centering\footnotesize %
\par}
\ZC{Ten degrees of Scorpio}
\ZC{Sextile 65° 1′ — quadrature 97° 31′ — trine 130° 2′}
{\centering\footnotesize %
\par}
\ZC{Fifteen degrees of Scorpio}
\ZC{Sextile 64° 23′ — quadrature 96° 35′ — trine 128° 46′}
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{221}{146.0mm}{\Drop{zi-en-t106}{2}{Table 106}}{Table 106}{\small\raggedright\textbf{Table 106.} The projection of the rays continued: three fields, for the ascendant at 20°, 25° and 30° of Scorpio, the columns from Scorpio to Aries, each field with the numbers for the sextile, the quadrature and the trine.\par}\vskip 5pt
\ZC{Twenty degrees of Scorpio}
\ZC{Sextile 62° 18′ — quadrature 94° 27′ — trine 124° 24′}
{\centering\footnotesize %
\par}
\ZC{Twenty-five degrees of Scorpio}
\ZC{Sextile 60° 40′ — quadrature 91° 1′ — trine 121° 22′}
{\centering\footnotesize %
\par}
\ZC{Thirty degrees of Scorpio}
\ZC{Sextile 60° 0′ — quadrature 90° 30′ — trine 119° 22′}
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{222}{146.0mm}{\Drop{zi-en-t107}{2}{Table 107}}{Table 107}{\small\raggedright\textbf{Table 107.} The projection of the rays continued: three fields, for the ascendant at 5°, 10° and 15° of Sagittarius, the columns from Sagittarius to Taurus, each field with the numbers for the sextile, the quadrature and the trine.\par}\vskip 5pt
\ZC{Five degrees of Sagittarius}
\ZC{Sextile 59° 20′ — quadrature 89° 0′ — trine 118° 40′}
{\centering\footnotesize %
\par}
\ZC{Ten degrees of Sagittarius}
\ZC{Sextile 58° 27′ — quadrature 87° 40′ — trine 116° 54′}
{\centering\footnotesize %
\par}
\ZC{Fifteen degrees of Sagittarius}
\ZC{Sextile 57° 46′ — quadrature 86° 39′ — trine 115° 32′}
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{223}{146.0mm}{\Drop{zi-en-t108}{2}{Table 108}}{Table 108}{\small\raggedright\textbf{Table 108.} The projection of the rays continued: three fields, for the ascendant at 20°, 25° and 30° of Sagittarius, the columns from Sagittarius to Taurus, each field with the numbers for the sextile, the quadrature and the trine.\par}\vskip 5pt
\ZC{Twenty degrees of Sagittarius}
\ZC{Sextile 56° 22′ — quadrature 84° 32′ — trine 112° 44′}
{\centering\footnotesize %
\par}
\ZC{Twenty-five degrees of Sagittarius}
\ZC{Sextile 55° 38′ — quadrature 83° 26′ — trine 111° 15′}
{\centering\footnotesize %
\par}
\ZC{Thirty degrees of Sagittarius}
\ZC{Sextile 54° 31′ — quadrature 81° 46′ — trine 109° 2′}
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{224}{146.0mm}{\Drop{zi-en-t109}{2}{Table 109}}{Table 109}{\small\raggedright\textbf{Table 109.} The projection of the rays continued: three fields, for the ascendant at 5°, 10° and 15° of Capricorn, the columns from Capricorn to Gemini, the first two fields with the numbers for the sextile, the quadrature and the trine, the third with the names only.\par}\vskip 5pt
\ZC{Five degrees of Capricorn}
\ZC{Sextile 53° 9′ — quadrature 79° 43′ — trine 106° 18′}
{\centering\footnotesize %
\par}
\ZC{Ten degrees of Capricorn}
\ZC{Sextile 52° 48′ — quadrature 79° 12′ — trine 105° 37′}
{\centering\footnotesize %
\par}
\ZC{Fifteen degrees of Capricorn}
\ZC{Sextile — quadrature — trine}
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{225}{146.0mm}{\Drop{zi-en-t110}{2}{Table 110}}{Table 110}{\small\raggedright\textbf{Table 110.} The projection of the rays continued: three fields, for the ascendant at 20°, 25° and 30° of Capricorn, the columns from Capricorn to Gemini, each field with the numbers for the sextile, the quadrature and the trine.\par}\vskip 5pt
\ZC{Twenty degrees of Capricorn}
\ZC{Sextile 51° 29′ — quadrature 77° 14′ — trine 102° 58′}
{\centering\footnotesize %
\par}
\ZC{Twenty-five degrees of Capricorn}
\ZC{Sextile 50° 59′ — quadrature 76° 29′ — trine 101° 57′}
{\centering\footnotesize %
\par}
\ZC{Thirty degrees of Capricorn}
\ZC{Sextile 50° 34′ — quadrature 75° 51′ — trine 101° 9′}
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{226}{146.0mm}{\Drop{zi-en-t111}{2}{Table 111}}{Table 111}{\small\raggedright\textbf{Table 111.} The projection of the rays continued: three fields, for the ascendant at 5°, 10° and 15° of Aquarius, the columns from Aquarius to Cancer, each field with the numbers for the sextile, the quadrature and the trine.\par}\vskip 5pt
\ZC{Five degrees of Aquarius}
\ZC{Sextile 50° 33′ — quadrature 74° 49′ — trine 101° 5′}
{\centering\footnotesize %
\par}
\ZC{Ten degrees of Aquarius}
\ZC{Sextile 49° 35′ — quadrature 74° 22′ — trine 99° 10′}
{\centering\footnotesize %
\par}
\ZC{Fifteen degrees of Aquarius}
\ZC{Sextile 49° 28′ — quadrature 74° 12′ — trine 98° 57′}
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{227}{146.0mm}{\Drop{zi-en-t112}{2}{Table 112}}{Table 112}{\small\raggedright\textbf{Table 112.} The projection of the rays continued: three fields, for the ascendant at 20°, 25° and 30° of Aquarius, the columns from Aquarius to Cancer, each field with the numbers for the sextile, the quadrature and the trine.\par}\vskip 5pt
\ZC{Twenty degrees of Aquarius}
\ZC{Sextile 48° 54′ — quadrature 73° 21′ — trine 98° 48′}
{\centering\footnotesize %
\par}
\ZC{Twenty-five degrees of Aquarius}
\ZC{Sextile 48° 49′ — quadrature 73° 14′ — trine 97° 38′}
{\centering\footnotesize %
\par}
\ZC{Thirty degrees of Aquarius}
\ZC{Sextile 48° 42′ — quadrature 73° 2′ — trine 97° 23′}
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{228}{146.0mm}{\Drop{zi-en-t113}{2}{Table 113}}{Table 113}{\small\raggedright\textbf{Table 113.} The projection of the rays continued: three fields, for the ascendant at 5°, 10° and 15° of Pisces, the columns from Pisces to Leo, each field with the numbers for the sextile, the quadrature and the trine.\par}\vskip 5pt
\ZC{Five degrees of Pisces}
\ZC{Sextile 48° 19′ — quadrature 74° 29′ — trine 96° 39′}
{\centering\footnotesize %
\par}
\ZC{Ten degrees of Pisces}
\ZC{Sextile 48° 38′ — quadrature 72° 58′ — trine 97° 17′}
{\centering\footnotesize %
\par}
\ZC{Fifteen degrees of Pisces}
\ZC{Sextile 48° 38′ — quadrature 72° 58′ — trine 97° 17′}
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{229}{146.0mm}{\Drop{zi-en-t114}{2}{Table 114}}{Table 114}{\small\raggedright\textbf{Table 114.} The projection of the rays concluded: three fields, for the ascendant at 20°, 25° and 30° of Pisces, the columns from Pisces to Leo, each field with the numbers for the sextile, the quadrature and the trine.\par}\vskip 5pt
\ZC{Twenty degrees of Pisces}
\ZC{Sextile 48° 38′ — quadrature 72° 58′ — trine 97° 17′}
{\centering\footnotesize %
\par}
\ZC{Twenty-five degrees of Pisces}
\ZC{Sextile 48° 45′ — quadrature 73° 8′ — trine 97° 30′}
{\centering\footnotesize %
\par}
\ZC{Thirty degrees of Pisces}
\ZC{Sextile 48° 50′ — quadrature 73° 15′ — trine 97° 41′}
{\centering\footnotesize %
\par}
\end{ZTab}
\begin{ZTab}{230}{151.7mm}{\Drop{zi-en-t115}{2}{Table 115}}{Table 115}{\small\raggedright\textbf{Table 115.} The table of the conversion of the years of nativity, in O only: the excess of ten to a hundred and of one to ten years over whole days, in days, hours and minutes and in degrees, minutes and seconds.\par}\vskip 5pt
{\centering\scriptsize %
\par}
\end{ZTab}
\begin{ZTab}{231}{148.9mm}{\Drop{zi-en-t116}{2}{Table 116}}{Table 116}{\small\raggedright\textbf{Table 116.} The table of the lords, judges, faces etc., in O only: for each sign the lord of its house, the planet exalted, in detriment and in fall in it, the lords of its triplicity by day and by night, the lords of its three faces and its five terms.\par}\vskip 5pt
{\centering\footnotesize %
\par}
\end{ZTab}
\TabEnd\renewcommand{\Other}{de}
\ChHead{B01-0}{\Pg{233}Additions and corrections}{Additions and corrections}{Additions and …}
\textbf{1.} To chapter 10 of my commentary (the determination of the true place of the three upper planets) I have some additions and corrections to give, to which my attention was drawn by a communication by letter from the late\Note{The print has the abbreviation «w.», read as \emph{weiland} (the late): Pechüle died in May 1914, as the foreword (p. VI) says.} Mr. C. F. Pechüle, astronomer at the royal observatory in Copenhagen.\par
Nallino (ed. Batt., II, 241) was the first to point out that the values of the \emph{prosthaphaeresis} of longitude (the equation of the \emph{centre}) that Ptol. gives in the 3rd column of his tables for the true longitude of the planets\PrNote{1}{233}{Edition of Heiberg, II, 436–444; translation by Manitius, II, 261–265.} do not correspond to the formula (p. 48)\par
\LCen{$\mathrm{tg\ aeq.\ centri} = \dfrac{2e_{1}\sin m}{\sqrt{1-(e_{1}\sin m)^{2}}+e_{1}\cos m}$}
but to the simpler one\par
\LCen{$\mathrm{tg\ aeq.\ centri} = \dfrac{EN}{HN} = \dfrac{2e_{1}\sin m}{1+2e_{1}\cos m}$,}
which follows from the figure on p. 47 of the commentary if one takes the centre \emph{H} of the epicycle to be on the \emph{equant} (which we have left out), and then sets the radius \emph{HE′} of the equant = 1. But since this is only approximately right, the centre \emph{H} moving not on the equant but on the \emph{deferent}, Ptol. corrects the values found by this formula by the differences of the 4th column; these corrected values Batt. then took into the 3rd column of his tables of the equations of the planets (ed. Nallino, II, 108–135).\par
\Pg{234}Now, since the values of the equation of the centre in Kh. differ essentially from those in Ptol.-Batt., I drew the conclusion (p. 50) that one half of the halved equation of the anomaly might have been used in Kh. to correct the equation of the centre. But this seems in fact not to be the case: Mr. Pechüle has informed me that the values of the equation of the centre in Kh. were probably computed by the formula $C_{\alpha} = C_{90}\cdot\sin\alpha$, where $C_{\alpha}$ means the equation of the centre for the argument \emph{\Gr{α}}, and $C_{90}$ that for the argument 90°, that is, the greatest equation (= 2\emph{e}). Better, to be sure, would be in my view: $\sin C_{\alpha} = 2e\cdot\sin\alpha$; for very small angles one can, of course, put the arcs instead of the sines, but here it is after all a matter of angles of 8°–9°. If one computes the equations of the centre by the formula named, one finds the greatest deviation between the values so computed and those of Kh.'s tables to be 3$\tfrac{1}{2}$′–4′. — If Pechüle's view is right, and it really seems to me to be so, Kh. would then, in the formula (see the figure on p. 47)\par
\LCen{$\sin E'HE = \sin\mathrm{aeq.\ centri} = \dfrac{EN}{HE}$,}
take \emph{HE} = 1 (or = 60$^{p}$); then, since $EN = 2e_{1}\sin m$,\par
\LCen{$\sin\mathrm{aeq.\ centri} = 2e_{1}\sin m$.}
By this formula one can also determine the eccentricities of the orbits of the planets, which are recorded nowhere in Kh., neither in the text nor in the tables. For Saturn, for example, Kh. has the greatest equation 8° 36′ at 90° of centre, so that $\sin 8^{\circ}36' = 2e_{1}\sin 90^{\circ} = 2e_{1}$; this gives $2e_{1}$ = 0.1495 = 8$^{p}$ 58′; Ptol. has 6$^{p}$ 50′. The eccentricities of the orbits of Jupiter, Mars and Venus in Kh., computed in this way, agree fairly well with those in Ptol.-Batt.; in those for Saturn and Mercury, on the other hand, greater deviations show themselves, for Saturn more than 2$^{p}$.\par
As for the computation of the equation of the \emph{anomaly}, I gave on p. 49 the formula\par
\LCen{$\mathrm{tg}\,RET = \mathrm{tg\ anom.} = \dfrac{r\sin\psi}{\text{Dist. centri epic.}+r\cos\psi}$,}
where \emph{r} means the radius of the epicycle expressed in decimal parts of the radius of the deferent, and \emph{\Gr{ψ}} the anomaly. Mr. Pechüle informed me that in Ptol. the values of the equations of the anomaly (in col. 6 of his tables for the true longitude of the planets) correspond almost exactly to the formula\par
\LCen{$\mathrm{tg}\,B_{\alpha} = \dfrac{\mathrm{tg}\,B_{90}\cdot\sin\alpha}{1+\mathrm{tg}\,B_{90}\cdot\cos\alpha}$,}
where $B_{\alpha}$ means the equation of the anomaly for the argument (anomaly) \emph{\Gr{α}}. I informed him that Ptol.'s values would agree with the formula still better if one put \emph{sin aeq. anom. max.} (the sine of the greatest equation of the anomaly) instead of tg $B_{90}$, thus, for example, for Saturn sin $B_{96}$ instead of tg $B_{90}$; for Ptol. has the maximum of the anomaly for Saturn at 96° (Kh. likewise at 95°–98°), because it is not at 90° but at 96° of anomaly that the line \emph{EP} (see the figure on p. 49) touches the epicycle, so that the triangle \emph{EHP} then becomes right-angled at \emph{P}, and sin \emph{HEP} becomes = $\tfrac{HP}{HE}$, thus sin \emph{HEP} = \emph{HP} = \emph{r} if \emph{HE}, that is, the radius of the deferent, is set = 1; the formula would then run:\par
\LCen{$\mathrm{tg}\,B_{\alpha} = \dfrac{r\cdot\sin\alpha}{1+r\cdot\cos\alpha}$,}
\Pg{235}thus quite corresponding to the formula for the equation of the centre if in place of $2e_{1}$, that is, of the eccentricity of the orbit of the planet, the radius \emph{r} of the epicycle is put. — Mr. Pechüle has now also tested the values of the equation of the anomaly in Kh.'s tables against this formula, and found on the whole fair agreement (greatest deviations 4′–5′); only for Mars did differences of up to 21′ show themselves (at an anomaly of 160°–170°). Kh. seems, then, in the formula given above for tg \emph{RET}, to have taken the distance of the centre of the epicycle from the earth as constant, that is, = 1 (or 60$^{p}$), for then it changes into\par
\LCen{$\mathrm{tg\ aeq.\ anom.} = \dfrac{r\sin\psi}{1+r\cdot\cos\psi}$.}
Only for Mars, which has a fairly large eccentricity, does he seem to have taken the variability of this distance somewhat into account; but in what way can hardly be found out.\par
With these additions to chapter 10, however, the reasons why Kh. diminished the mean apogee of the planets by half the equation of the anomaly are by no means revealed.\par
\textbf{2.} On p. 48, line 10 from the top, instead of “because it is thought of as measured from the centre of the equant” it must read: “because it gives the position of the centre of the epicycle with respect to the apogee of the eccentric”.\par
\textbf{3.} On p. 46, etc., I have given the astronomical work of the Indian Varāhamihira in the form \emph{Panchasiddhāntikā}, which Thibaut used after the English manner of transcription; by the manner of transcription now generally adopted by the orientalists it should be written \emph{Pañcasiddhāntikā}.\Note{This translation writes \emph{Pañcasiddhāntikā} throughout, except in the title of Thibaut's edition.}\par
\textbf{4.} On p. 42 (chapter 7) I computed the mean motion of the sun in 360 days by multiplying the mean motion in 30 days by 12; this is not quite right, for if the 5″ in the mean motion in 30 days (= 29° 34′ 5″) still had a fraction that was thrown away, the error so arising would become that many times greater through the multiplication by 12; we therefore give another determination below:\par
\TTab{}{lllrlcrl}{Mean motion & in & 1 year of & 354 & days & = & 348° 54′ 13″ & (see T. 4)\\
— & — &  & 11 & — & = & 10° 50′ 30″ & (see T. 5)\\
— & — &  & 6 & hours & = & 14′ 47″ & (see T. 5)\\
— & — &  & 12 & minutes & = & 30″ & (see T. 5)\\
\midrule
Mean motion & in & \multicolumn{3}{c}{365$^{d}$ 6$^{h}$ 12$^{m}$} & = & 360° 0′ 0″ & \\}
\Pg{236}that is, Kh. took the length of the sidereal year as 365$^{d}$ 6$^{h}$ 12$^{m}$. This would agree with what al-Bīrūnī reports to us in his Chronology (ed. Sachau, Arabic text p. 11, English transl. pp. 12–13) about the Persian solar year; in another place of the same work (Arabic text p. 52, English transl. pp. 61–62), to be sure, he then adds a further 9$^{s}$ to this length of the year, and so obtains the value that the \emph{Brahma-Siddhānta} and the Arabic \emph{Sindhind} also have. It seems, then, that in this point too Kh. had probably followed the \emph{Persian} tables of the \emph{Shāh} (compare also Batt., ed. Nallino, I, 206–209). — This remark is also to be taken into account in my statements on pp. 65 and 103.\par
\textbf{5.} On Table 92, in the notes, \emph{S... elmirech} should probably read \emph{Secundum Emirethium} (according to Emirethius) (compare also Table 7), and refer to the astronomical tables of Eumathius (that is, probably Ammonius), which were improved by al-Zarqālī; of this improvement there is a Ms. in Munich (no. 853 of Aumer's catalogue), whose end runs: “Finished is the \emph{Kānōn} of Eumathius, improved by Abū Isḥāq al-Naqqāsh, known by the name al-Zarqālah, in the middle of \emph{Dhū l-Ḥijja} 655 (end of 1257).” — Ammonius lived at Alexandria at the end of the 5th century AD (compare also Batt., ed. Nallino, I, XXXV, n. 5). — I have also thought of \emph{al-mirrīkh} = Mars, and likewise of \emph{al-mizāj} = temperament, the astrological nature of a heavenly body (compare Batt., ed. Nallino, II, 352–353), but neither gives any sense in that place (Table 92).\par
\textbf{6.} When this work was already half printed, I received from Prof. C. H. Haskins in Cambridge (Mass.) the information that in Ms. 283 of \emph{Corpus Christi Coll.} in Oxford there is a copy of Adelard's translation of Kh.'s\Note{The print has «Kb.’s».} tables, which, however, is probably rather incomplete. He remarks further that, as far as he could establish, this text agrees rather with that of the Oxford Ms. \emph{Auct. F. I. 9} than with that of the Mss. of Chartres and Madrid. It would certainly be of interest to draw on this Ms. for comparison even now; but I must leave this work to such scholars as have easier access to this Ms. than I, that is, in the first place to the English ones.\par
\textbf{7.} In chapter 34 it was forgotten to draw the reader's attention to the fact that in Tables 77 and 77$^{a}$ the parallax of latitude is given in parts of the circle, not in parts of time like that of longitude. — In Table 77$^{a}$ the heading \emph{Longitudo et Latitudo} (longitude and latitude) is misleading, for the values entered in these columns for the arguments 91–150 are only parallaxes of longitude.\par
\ChHead{B01-30}{Addendum to the corrections}{Addendum to the corrections}{Addendum to the …}
On p. 47, l. 14 from below, instead of “The upper planets complete . . . . times” it should read: The two uppermost planets (Jupiter and Saturn) complete their circuit on the epicycle in about one year, Mars, on the other hand, in c. 2 years (780 days); the centres of their epicycles complete their circuit on the deferent in different times, which agree fairly well with the present sidereal periods.\Note{A slip printed on one side, without a page number, tipped in after p. 236. The translation of p. 47 gives the new wording.}\par
\ChHead{B01-32}{\Pg{237}Misprints}{Misprints}{Misprints}
\LCen{(In giving the line numbers the footnotes are not counted.)\Note{The corrections to the commentary are made in the translation of the commentary; the copy transcribed has «167°» on p. 50 already. The corrections to the Latin text and the tables concern the edition of the Latin, which is not translated here.}}
\TTab{}{rr>{\raggedright\arraybackslash}p{0.75\textwidth}}{Page & 3, & note 32: read kiteb hea (librum canonum N) for librum hea (canonum N).\\
— & 6, & l. 10 from below: read $^{26}$) for $^{21}$).\\
— & 17, & note 8 must be inserted between CO and alius: \emph{sed supra} planum \emph{scrips.} C elmustewi, \emph{supra} diminutum elmaruz (but above planum C has written elmustewi, above diminutum elmaruz).\\
— & 22, & l. 9 from the top: read $^{11a}$) for $^{10a}$).\\
— & 26, & l. 1 from below: read $^{39}$) and $^{40}$) for $^{38}$) and $^{39}$), and likewise in the notes (last line) $^{40}$) for $^{39}$).\\
— & —, & l. 8 from below: read tabulam for tabulum.\\
— & 31, & l. 15 from the top (beginning): read tetragoni for trigoni.\\
— & 49, & l. 11 from below: read p. VII for p. I.\\
— & 50, & l. 7 from below: read 167° for 67°.\\
— & 62, & l. 2 from below: read 48′27″ for 48″27′.\\
— & 66, & note 1: read p. 103 for Kap. 38 (chapter 38).\\
— & 92, & l. 19 from below: read so for zo.\\
— & 100, & ll. 9 and 10 from the top: read Ascensio obliqua for Rectascension.\\
— & 120, & (Tab. 9): in the section headed “Heza Saturni supradictum”, at 60 (Dies), in the column of the “Signa” read 1 for 0.\\
— & 131 & (Tab. 20) n. 7: read in for tn.\\
— & 145 & (Tab. 34) n. 1: read Jauzegarhu for Jauzezarhu.\\}
\ChHead{G01-0}{\Pg{239}Glossary and index of names and subjects}{Glossary and index of names and subjects}{Glossary and index of …}
\ChHead{G01-1}{\Pg{241}Glossary\Note{The Arabic forms keep Suter's transcription, explained in the introduction (p. XXV); his \emph{dj} is the \emph{j} and his \emph{ḳ} the \emph{q} of the transliteration used elsewhere in this translation. The meanings are translated into English.}}{Glossary}{Glossary}
\LCen{I. Arabic (and some Persian) words}
\LCen{\textbf{A.}}
\Entry{\emph{Aakrab} see \emph{Akrab}.}
\Entry{\emph{Aalemet} = \emph{ʿalāmāt} (pl. of \emph{ʿalāma}) \emph{Notulae}, signs, marks, signatures, here the numbers of the days of the week (1 . . . 7 = Sunday to Saturday), T. 69.}
\Entry{\emph{Aard} see \emph{Ard}.}
\Entry{\emph{Abaad} = \emph{abʿad}, farther away (\emph{longinquior}), T. 73, 74.}
\Entry{\emph{Achir} = \emph{ākhir}, (the) last, second, T. 2, 3 etc.}
\Entry{\emph{Acofra} = \emph{aṣ-ṣufr} (\emph{Ta’rīkh aṣ-ṣufr}), the Spanish era, also called simply the era (in the text \emph{Era}), 3, 35, T. 1.}
\Entry{\emph{Acrab} see \emph{Akrab}.}
\Entry{\emph{Aded} and \emph{Adet} = \emph{ʿadad}, number, T. 21 etc.; perhaps it sometimes also means the plural \emph{aʿdād}.}
\Entry{\emph{Adel} (?) T. 10.}
\Entry{\emph{Adhel} = \emph{al-dhel}, see \emph{Dhel}.}
\Entry{\emph{Aguze} = \emph{adjzā’} (pl. of \emph{djuz}), parts, T. 73.}
\Entry{\emph{Ahemar} = \emph{aḥmar}, red, here also the name of the planet Mars, besides \emph{Mirrīkh}, T. 39–42.}
\Entry{\emph{Ajuze} see \emph{Aguze}.}
\Entry{\emph{ʿAḳd}, node (of the orbits of the planets); \emph{ʿaḳd al-shamālī}, the northern node (of the orbit of the moon) 41.}
\Entry{\emph{Akrab}, 1) = \emph{aḳrab}, nearer (\emph{propinquior}) T. 75, 76; 2) = \emph{ʿaḳrab}, scorpion (the 8th sign of the zodiac) T. 59$^{b}$.}
\Entry{\emph{Anāhīd}, Persian name of the planet Venus, XXII, T. 45.}
\Entry{\emph{Arafa} (?) 15 (N. 20).}
\Entry{\emph{Ard} = \emph{ʿarḍ}, latitude of a heavenly body, or geographical latitude of a place, 19 (N. 1), T. 22, 79.}
\Entry{\emph{Arhik} T. 15 (N. 7) see \emph{Achir}.}
\Entry{\emph{Arin} = \emph{Uzain} = \emph{Udjain}, VII, XVIII, 1, 8, 19, 33, etc.}
\Entry{\emph{Artifa} = \emph{irtifāʿ}, altitude (of a heavenly body), 18, 21, 22, etc. T. 60.}
\Entry{\emph{Aṣbaʿ}, finger, inch, an Arabic measure of length, 43.}
\Entry{\emph{Asceir} see \emph{Sceir}.}
\Entry{\emph{Ascowa} see \emph{Shoa}.}
\Entry{\emph{Ashoa} see \emph{Shoa}.}
\Entry{\emph{Asmir} = \emph{as-sair}, or \emph{al-masīr}, the course, the path (of a heavenly body), XXI, T. 9.}
\Entry{\emph{Athofen} = \emph{aṭ-ṭūfān}, the Flood (\emph{diluvium}) 5, 35, T. 1.}
\Entry{\emph{Aub}, corrupted from \emph{Aug}; see this.}
\Entry{\emph{Audel}, probably corrupted from \emph{ʿarḍ el}, latitude of the . . .\Note{Suter writes «Breite des . . ., oder Breite der . . .», with the German article of the genitive in its two forms.} T. 10.}
\Entry{\emph{Aug} = \emph{audj} (\emph{awdj}), \emph{apogeum} = the greatest distance of a planet from the earth, 9, 10, 14; \emph{aug el-musteri muadala} = the corrected apogee of Jupiter, T. 36; see also \emph{Muadala}.}
\Entry{\emph{Autarid} see \emph{Otari[d]}.}
\Entry{\emph{Avvel} see \emph{Awel}.}
\Entry{\emph{Avtarid} see \emph{Otari[d]}.}
\Entry{\emph{Awel} = \emph{awwel}, (the) first, T. 2, 3, etc.}
\Entry{\emph{Azabaa} = \emph{aṣābiʿ} (pl. of \emph{aṣbaʿ}), fingers (\emph{digiti}), the measure for the diameter of the sun and the moon, also for the earth's shadow in eclipses of the moon, T. 73.}
\Entry{\emph{Azofar} see \emph{Acofra}.}
\LCen{\textbf{B.}}
\Entry{\emph{Bāb}, gate, chapter, 58.}
\Entry{\emph{Baheram} and \emph{Bahram} = \emph{Bahrām}, Persian name for the planet Mars, XXII, T. 39–42.}
\Entry{\emph{Batiae}, probably the feminine of \emph{baṭī’} = \emph{baṭī’a}, slow, T. 24.}
\Entry{\emph{Bei ed halt} see the following.}
\Entry{\emph{Beied hakht} = \emph{Bēdukht}, Persian name for the planet Venus, XXII, T. 45.}
\Entry{\Pg{242}\emph{Bergis} = \emph{Birdjis}, Persian name for the planet Jupiter, T. 33, 36.}
\Entry{\emph{Bi}, joined with the article \emph{bil}, Arabic preposition, in, on, with, for example \emph{bilfelek}, in (or on) the sphere (see \emph{felek}).}
\Entry{\emph{Bhukti} (Sanskrit) enjoyment, pleasure, 78.}
\Entry{\emph{Bood} = \emph{buʿd}, distance, T. 73.}
\Entry{\emph{Buht} (Persian), in astronomy the true (unequal) daily motion of the sun, the moon and the five planets, 22, 78, 90.}
\Entry{\emph{Buiut} = \emph{buyūt} (pl. of \emph{bait}), houses, especially the twelve astrological houses, 25, T. 79.}
\Entry{\emph{Burug} = \emph{burūdj} (pl. of \emph{burdj}), castles, houses, especially the twelve signs (houses) of the zodiac, 11 (N. 40), 18 (N. 23), T. 79.}
\Entry{\emph{Buruga} see \emph{Burug}.}
\Entry{\emph{Burus} see \emph{Burug}.}
\LCen{\textbf{C.}}
\Entry{\emph{Caat} = \emph{sāʿāt} (pl. of \emph{sāʿa}), hours, perhaps also the singular, T. 5.}
\Entry{\emph{Caratan} = \emph{saraṭān}, crab, here the sign of the Crab in the zodiac, T. 59$^{a}$.}
\Entry{\emph{Care} = \emph{sarīʿ}, fast, T. 24.}
\Entry{\emph{Carne} (?) T. 9.}
\Entry{\emph{Carneli} (?) T. 13.}
\Entry{\emph{Catar} = \emph{saṭar} or \emph{saṭr}, line, row, column, XIV; pl. \emph{cotor} = \emph{suṭūr}; \emph{catar eladed} = \emph{saṭar al-ʿadad}, column of the number, T. 21, 22, 25–30, 32, etc.}
\Entry{\emph{Catur} see \emph{Catar}.}
\Entry{\emph{Cauz} = \emph{ḳaus} (\emph{ḳaws}), arc (of a circle), also the sign of the Archer in the zodiac, T. 59$^{b}$.}
\Entry{\emph{Cavsc} see \emph{Cauz}.}
\Entry{\emph{Ciicuth} see \emph{Zukut}.}
\Entry{\emph{Ciikuf} see \emph{Zukut}.}
\Entry{\emph{Cotoreladet} = \emph{suṭūr al-ʿadad}, columns of the number, 27 (N. 16); see also \emph{Catar}.}
\Entry{\emph{Cukut} see \emph{Zukut}.}
\Entry{\emph{Cumbula} = \emph{sumbula}, ear of corn, here the sign of the Virgin in the zodiac, T. 59$^{b}$.}
\Entry{\emph{Cuzuf} see \emph{Kucuf}.}
\LCen{\textbf{D.}}
\Entry{\emph{Dakaicae} = \emph{daḳā’iḳ} (pl. of \emph{daḳīḳa}) minutes (the 60th part of the degree or of the hour) XXIII, XXV; 3, 4, 36, etc.}
\Entry{\emph{Dakaik} see \emph{Dakaicae}.}
\Entry{\emph{Dakeca} see \emph{Dakaicae}.}
\Entry{\emph{Darega} = \emph{daradja} (pl. \emph{daradj}) degree (the 360th part of the circumference of the circle) 11 (N. 40).}
\Entry{\emph{Dareis}, corrupted from \emph{daregis}, dat. plur. of \emph{darega}; see this.}
\Entry{\emph{Dehi} = \emph{dalw} (\emph{dalu}), large jug, bucket, the sign of the Water-bearer (\emph{Aquarius}) in the zodiac, T. 59.}
\Entry{\emph{Delidhe} see \emph{Thelitha}.}
\Entry{\emph{Dhel} = \emph{ẓill} shadow, then the trigonometric function of the \emph{cotangent}, T. 60.}
\Entry{\emph{Dhirāʿ}, ell (a measure of length) 43.}
\Entry{\emph{Djebr}, restoration; \emph{al-djebr wa’l-muḳābala} = algebra, VIII; see also \emph{Muḳābala}.}
\Entry{\emph{Dulheia} and \emph{Dulheiga} = \emph{Dhū’l-ḥidjdja}, the twelfth month of the Muslims, the month of the pilgrimage, XIV, XV, 2, T. 2, 3, etc.}
\Entry{\emph{Dulkada} = \emph{Dhū’l-ḳaʿda}, the eleventh month of the Muslims, XIV, XV, 2, T. 2, 3, etc.}
\Entry{\emph{Dulkarnain} = \emph{Dhū’l-ḳarnain}, the two-horned (\emph{bicornus}), the Arabs' epithet for Alexander the Great, 3, 35.}
\Entry{\emph{Dulkeda} and \emph{Dulkidda} see \emph{Dulkada}.}
\LCen{\textbf{E.}}
\Entry{\emph{Ecumbula} see \emph{Cumbula}.}
\Entry{\emph{Ekucufet} see \emph{Kucufet}.}
\Entry{\emph{Eneid} see \emph{Anāhīd}.}
\Entry{\emph{Etdeiard} see \emph{Jazdeiard}.}
\Entry{\emph{Ezdeiard} see \emph{Jazdeiard}.}
\Entry{\emph{Ezed} = \emph{asad}, lion, the sign of the Lion in the zodiac, T. 59$^{a}$.}
\Entry{\emph{Ezeig} see \emph{Zich}.}
\Entry{\emph{Ezich} see \emph{Zich}.}
\LCen{\textbf{F.}}
\Entry{\emph{Felek} = \emph{falak}, sphere, vault of heaven, circular path of a heavenly body about the earth, 7, 18, 25, etc.; \emph{felek elmustakim} see \emph{Mustakim}; \emph{felek eltedewir} see \emph{Tedewir}.}
\Entry{\emph{Feler} see \emph{Felek}.}
\Entry{\emph{Fi}, joined with the article \emph{fil} (= \emph{fi’l}), Arabic preposition, in, on, for example \emph{fiaard} = \emph{fī ʿarḍ}, in latitude (with a following genitive) T. 79 (here \emph{Cordubae} has dropped out after \emph{fiaard}) — \emph{filcaat} and \emph{filacaat} = \emph{fī’l-sāʿa}, in the hour, or \emph{fī’l-sāʿāt}, in the hours, T. 5 — \emph{filcinun} = \emph{fī’l-sinīn}, in the years, T. 69 — \emph{fil dakaik elcaat} = \emph{fī daḳā’iḳ al-sāʿa}, in the minutes of the hour, T. 5 — \emph{filiaum} = \emph{fī’l-yaum}, in the day, T. 5 — \emph{filshohor} = \emph{fī’l-shuhūr}, in the months, T. 9 — \emph{fil zahat} see \emph{filcaat}.}
\Entry{\emph{Fudhul} = \emph{fuḍūl} (pl. of \emph{faḍl}), excesses, differences, 27 (N. 19), T. 73.}
\LCen{\Pg{243}\textbf{G.}}
\Entry{\emph{Gauze} see \emph{Jauze}.}
\Entry{\emph{Gauzehar} = \emph{djauzahar} (Persian), the points where the orbits of the planets intersect the ecliptic, especially the nodes of the moon (see also \emph{ʿAḳd}) 15, 41, T. 19, 20.}
\Entry{\emph{Gavzehar} see \emph{Gauzehar}.}
\Entry{\emph{Gedi} = \emph{djady} (or \emph{djadi}), he-goat, kid, the sign of the Goat in the zodiac, T. 59.}
\Entry{\emph{Gedval} = \emph{djadwal}, table, tabulation (astronomical) 28, T. 60–66, 69–71.}
\Entry{\emph{Geib} = \emph{djaib}, the trigonometric function of the \emph{sine}, 17–19, 21, 22, 69, 71, T. 58, 58$^{a}$.}
\Entry{\emph{Genubi} = \emph{djanūbī}, southern, 13, 16, 18, 29 (N. 1, 6, 14, 15); \emph{genubia} = \emph{djanūbīya} (fem.). 29 (N. 1, 6, 15).}
\Entry{\emph{Genubium} see the preceding.}
\Entry{\emph{Gidher} = \emph{djidhr}, root, especially square root, 22.}
\Entry{\emph{Gumedi} see \emph{Jumedi}.}
\LCen{\textbf{H.}}
\Entry{\emph{Haazem} (?) XXII, 20 (N. 3).}
\Entry{\emph{Hacib} = \emph{ḥāsib}, calculator, XXII, 20 (N. 3).}
\Entry{\emph{Hacil} = \emph{ḥāṣil}, outcome, result (for example of a computation) 11.}
\Entry{\emph{Ḥadd} (pl. \emph{ḥudūd}), bounds, parts of the signs of the zodiac (Latin \emph{termini}, \emph{fines}) 105.}
\Entry{\emph{Hadhid} = \emph{ḥaḍīḍ}, lowest part, in astronomy the \emph{perigeum} of a planet, rendered in this work by \emph{submissio}, 14 (N. 28).}
\Entry{\emph{Hamel} = \emph{ḥamal}, ram, the sign of the Ram (\emph{Aries}) in the zodiac, T. 59.}
\Entry{\emph{Harket} = \emph{ḥaraka}, motion; \emph{harket elscems} = \emph{ḥarakat al-shams}, motion of the sun, T. 61.}
\Entry{\emph{Hea} = \emph{hai’a}, outward appearance (of the heavens); \emph{ʿilm al-hai’a}, the science of the heavens, astronomy: see also \emph{Kiteb}.}
\Entry{\emph{Heca} see \emph{Heza}.}
\Entry{\emph{Helhacib} see \emph{Hacib}.}
\Entry{\emph{Hemar} see \emph{Ahemar}.}
\Entry{\emph{Hemeli} see \emph{Shemeli}.}
\Entry{\emph{Heza} = \emph{ḥāṣṣa} and \emph{khāṣṣa}, the motion peculiar to the planet on the epicycle, the so-called \emph{anomaly}, rendered in this work by \emph{argumentum}, XIV, XXI, 9–14 (and notes), 28 (N. 1) 46, 53; T. 6–9, 11, 13, 15–18, etc.}
\Entry{\emph{Higera} = \emph{Hidjra}, Muhammad's flight from Mecca, the beginning of the Muslim era, 1, 3, 33, etc. T. 1.}
\Entry{\emph{Ḥiṣṣa}, share, lot, the argument with which one enters a table, 46.}
\Entry{\emph{Hormi} and \emph{Horom}, corrupted from \emph{Hormuzd} or \emph{Hormuz} = \emph{Ormuzd}, Persian name for the planet Jupiter, XXII, T. 33, 36.}
\Entry{\emph{Hout} = \emph{ḥūt}, fish, the sign of the Fishes in the zodiac, T. 59.}
\Entry{\emph{Hubūṭ}, fall, falling, in astrology the dejection, the fall (\emph{casus}) of a planet, 104.}
\LCen{\textbf{I.}}
\Entry{\emph{Iblīs}, Satan, the devil, XXI.}
\Entry{\emph{Idhnascer} = \emph{ithnā ʿashar}, twelve, T. 79.}
\Entry{\emph{Igstimaat} = \emph{idjtimāʿāt} (pl. of \emph{idjtimāʿ}) see \emph{Istima}.}
\Entry{\emph{Ihtilef} = \emph{ikhtilāf}, difference T. 73; \emph{elihtilef lilmanshar} = \emph{al-ikhtilāf lil-manẓar}, the difference of the aspect (of a heavenly body), that is, its \emph{parallax} 28 (N. 3).}
\Entry{\emph{Ihtilief}, corrupted from \emph{Ihtilef}; see this.}
\Entry{\emph{Ingile} = \emph{indjilā’}, disappearance, especially the going out or the end of an eclipse, the phase from the totality to the end (Latin \emph{emersio}), 26, 87.}
\Entry{\emph{Ingine} see \emph{Ingile}.}
\Entry{\emph{Iṣbaʿ} see \emph{Aṣbaʿ}.}
\Entry{\emph{Ishemz} corrupted from \emph{eshemz} = \emph{el-shems}; see \emph{Shems}.}
\Entry{\emph{Isticbelet} = \emph{istiḳbālāt} (pl. of \emph{istiḳbāl}) see \emph{Istikbel}.}
\Entry{\emph{Istikbel} = \emph{istiḳbāl}, opposition (of two heavenly bodies), especially of the sun and the moon, 23, T. 70.}
\Entry{\emph{Istima} = \emph{idjtimāʿ}, conjunction (of two heavenly bodies), especially of the sun and the moon, 23, T. 69.}
\Entry{\emph{Istimaz} see \emph{Istima}.}
\LCen{\textbf{J.}}
\Entry{\emph{Jauze} = \emph{djauzā’} (or \emph{djawzā’}), the sign of the Twins in the zodiac, T. 59$^{a}$; also the constellation of Orion.}
\Entry{\emph{Jauzehar} see \emph{Gauzehar}.}
\Entry{\emph{Jazdeiard} = \emph{Yezdegird} III, the last king of the Sasanians, XV, XVI, T. 1.}
\Entry{\emph{Jenubi} see \emph{Genubi}.}
\Entry{\emph{Jumedi elachir} = \emph{Djumādā al-ākhira}, \emph{Djumādā II.}, the sixth month of the Muslim year, XIV, XV, T. 2, 3, etc.}
\Entry{\emph{Jumedi elule} = \emph{Djumādā al-ūlā}, \emph{Djumādā I}, the fifth month of the Muslim year, XIV, XV, T. 2, 3, etc.}
\LCen{\Pg{244}\textbf{K.}}
\Entry{\emph{Kamar} = \emph{ḳamar}, moon, T. 2$^{a}$, 6–8, 21–26, etc.}
\Entry{\emph{Kamarie} = \emph{ḳamarīya}, fem. of \emph{ḳamarī}, relating to the moon, T. 73, 74.}
\Entry{\emph{Kamene}, corrupted from \emph{Kamarie}.}
\Entry{\emph{Karnain} see \emph{Dulkarnain}.}
\Entry{\emph{Kawekib} (also \emph{Kavvekib}) = \emph{kawākib} (pl. of \emph{kaukab} or \emph{kawkab}), the heavenly bodies, especially the seven planets, T. 55 (N.).}
\Entry{\emph{Keiwen} = \emph{Kaiwān}, Persian name for the planet Saturn, XXII, T. 27–29.}
\Entry{\emph{Ketib} = \emph{Kātib}, scribe, then a name for the planet Mercury used mainly in Spain and North Africa, T. 51, 53.}
\Entry{\emph{Kiteb} = \emph{Kitāb}, book; \emph{Kiteb hea} = \emph{kitāb al-hai’a}, book of astronomy, 3 (N. 32); perhaps the astronomy of \emph{Djābir b. Aflaḥ} is meant by this, which bears the title \emph{kitāb al-hai’a} in the Ms. of the Escorial.}
\Entry{\emph{Kucuf} and \emph{Kuzuf} = \emph{kusūf}, eclipse, darkening (of the sun and the moon) 27, T. 73, 74.}
\Entry{\emph{Kucufet} = \emph{kusūfāt} (pl. of \emph{kusūf}) see \emph{Kucuf}.}
\Entry{\emph{Kuscus}, probably = \emph{ḳaus}, arc, 9; see also \emph{Cauz}.}
\Entry{\emph{Kuszuf} see \emph{Kucuf}.}
\LCen{\textbf{L.}}
\Entry{\emph{Li}, joined with the article \emph{lil}, Arabic preposition, to, for, because of, with respect to; it also denotes simply the dative; also a conjunction: that, so that. For example \emph{libood elabaad} = \emph{lil-buʿd al-abʿad}, for the greatest distance (\emph{pro spatio longinquo}) T. 73 — \emph{liburug elhamel} = \emph{liburdj al-ḥamal}, for the sign of the Ram, T. 79 — \emph{lieztekim} = \emph{liyastaḳīm}, that he may determine, regulate . . . XXI, T. 9 — \emph{lilkawekib} = \emph{lil-kawākib}, for the heavenly bodies, or with respect to the heavenly bodies, T. 91 — \emph{lilmanshar} = \emph{lil-manẓar}, with respect to the aspect (the place of appearance) 28; see also \emph{Manshar} — \emph{liwacat alcuzuf} = \emph{liwasaṭ al-kusūf}, for the middle of the eclipse, 27; see also \emph{Wacat}.}
\LCen{\textbf{M.}}
\Entry{\emph{Mabsūṭ}, spread out (\emph{planus}), 36, 77; see also \emph{Mobzota}.}
\Entry{\emph{Magesti} (also \emph{Megesti}) = \emph{Madjisṭī}, the Almagest (the great Syntaxis) of Ptolemy, 2, 18, etc.}
\Entry{\emph{Magmoa} = \emph{madjmūʿ}, sum, totality; also a participle = collected (fem. \emph{madjmūʿa}) T. 15 (N. 1); \emph{filcinun elmagmoa} = \emph{fī’l-sinīn al-madjmūʿa}, in the years united (by 30) (\emph{in annis collectis}) T. 69.}
\Entry{\emph{Mahwar} = \emph{miḥwar}, axis, the axis of the earth, here its pole, 18.}
\Entry{\emph{Maimoa} see \emph{Magmoa}.}
\Entry{\emph{Makuz} = \emph{maʿkūs}, reversed, 22 (N. 6), 69; see also \emph{Mankuz}.}
\Entry{\emph{Mandhar} = \emph{manẓar}, aspect, place of appearance, 28 (N. 3), T. 77; see also \emph{Ihtilef}.}
\Entry{\emph{Mankut} see \emph{Mankuz}.}
\Entry{\emph{Mankuz}, 1) = \emph{mankūs}, reversed, 17, 22, 69, 77; 2) = \emph{manḳūṣ}, diminished (\emph{diminutus}), 17, 69.}
\Entry{\emph{Manshar} see \emph{Mandhar}.}
\Entry{\emph{Marech} = \emph{Mirrīkh}, the planet Mars, T. 13, 14, 39, 41–44.}
\Entry{\emph{Mareh} see \emph{Marech}.}
\Entry{\emph{Markez} = \emph{markaz}, middle point, centre, 48; \emph{Tadil elmarkez} = \emph{Taʿdīl al-markaz}, equation of the centre, T. 54.}
\Entry{\emph{Maruz}, corrupted from \emph{Mankuz}; see this.}
\Entry{\emph{Masīr}, course, path, XXI; \emph{al-masīr al-wasaṭ}, the mean course, the mean motion, 41.}
\Entry{\emph{Matale} = \emph{maṭāliʿ} (pl. of \emph{maṭlaʿ}), ascensions of the heavenly bodies (\emph{ascensiones rectae et obliquae}), rendered in this work by \emph{horoscopi}, 18 (N. 23), T. 59–59$^{b}$, 91 (N. 1), 95 (N. 1), 97 (N. 4).}
\Entry{\emph{Matarech} see \emph{Matareh}.}
\Entry{\emph{Matareh} = \emph{maṭāriḥ} (pl. of \emph{maṭraḥ}) see \emph{Matrak}.}
\Entry{\emph{Matrak} = \emph{maṭraḥ}, place of the projection; \emph{matrak elshoa} = \emph{maṭraḥ al-shuʿāʿ}, place of the casting of the rays, 31 (N. 6), T. 91; see also \emph{Shoa}.}
\Entry{\emph{Maudho} = \emph{mauḍūʿ}\Note{The print has «maudūʿ» here, without the dot under the \emph{d}.}, place, position; \emph{maudho Jauzegarhu} = \emph{mauḍūʿ djauzaharhu}, place of its (ascending) node, T. 34.}
\Entry{\emph{Medek} = \emph{mudaḳḳ}, finely crushed, divided into very small parts, minute, 7 (N. 20).}
\Entry{\emph{Medte} = \emph{madda} (or \emph{mudda}), extension, duration, T. 13 (N. 17).}
\Entry{\emph{Megil} see \emph{Meil}.}
\Entry{\emph{Meil} = \emph{mail}, inclination, the declination of every point of the ecliptic to the equator; 13, 14, 58, T. 21 (N. 4); \emph{al-mail al-kullī}, the whole inclination, that is, the obliquity of the ecliptic.}
\Entry{\emph{Mezen} = \emph{mīzān}, balance, the sign of the Balance in the zodiac, T. 59$^{b}$.}
\Entry{\emph{Mirech}, T. 92, see addition 5.}
\Entry{\emph{Mirrīkh}, the planet Mars, 236.}
\Entry{\Pg{245}\emph{Mizādj}, temperament, the astrological nature of a heavenly body; see addition 5.}
\Entry{\emph{Mobzota} = \emph{mabsūṭa} (fem. of \emph{mabsūṭ}), spread out, plane (\emph{planus}), T. 15 (N. 2).}
\Entry{\emph{Muadala} and \emph{Muaddala} = \emph{muʿaddala} (fem. of \emph{muʿaddal}), equated, corrected, 13 (N. 2), T. 36, 54.}
\Entry{\emph{Muʿāmalāt} (pl. of \emph{muʿāmala}), commercial or business computations, IX.}
\Entry{\emph{Muchre} = \emph{mu’akhkhara}, conclusion, end, here the eastern and the western end of the inhabited half of the earth, 9.}
\Entry{\emph{Muharram} = \emph{Muḥarram}, the first month of the Muslim year, XIV, XV, 1, 2, 34, 37, etc. T. 2, 3, etc.}
\Entry{\emph{Muhit} = \emph{muḥīṭ}, circumference, periphery, 18.}
\Entry{\emph{Muht} see \emph{Mukdh}.}
\Entry{\emph{Mukaam} = \emph{muḳām}, stay, station (of the planets), 12, 13 (N. 8, 12, 14), T. 54.}
\Entry{\emph{Muḳābala}, confrontation, balancing, VIII; see also \emph{Djebr}.}
\Entry{\emph{Mukatil} = \emph{muḳātil}, fighter, murderer, epithet of the planet Saturn, probably used only in Spain and North Africa, T. 27–29.}
\Entry{\emph{Mukdh} = \emph{mukth} (or \emph{makth}), staying, stay (\emph{mora}), the time during which an eclipse is total, 26, 27, 87.}
\Entry{\emph{Mult} see \emph{Muhit}.}
\Entry{\emph{Munegim} = \emph{munadjdjim}, astronomer, astrologer, XXII, 20 (N. 3).}
\Entry{\emph{Mustakim} = \emph{mustaḳīm}, straight, right; \emph{elfelek elmustakim} = \emph{al-falak al-mustaḳīm}, the right sphere, that is, the celestial sphere as it appears at the equator, 18, 20, 25, etc. T. 59–59$^{b}$.}
\Entry{\emph{Musteri} = \emph{Mushtarī}, the planet Jupiter, T. 11, 12, 33–38.}
\Entry{\emph{Mustewi} = \emph{mustawī}, level, straight, 69, 77; fem. \emph{mustewia} = \emph{mustawiya}, 21.}
\Entry{\emph{Muth} see \emph{Mukdh}.}
\LCen{\textbf{N.}}
\Entry{\emph{Nadair} see the following.}
\Entry{\emph{Nadir} = \emph{naẓīr}, the point of the heavens opposite the zenith (\emph{samt al-ra’s}), then in general the opposite point of any point in the heavens, XX, 97, 98, 101.}
\Entry{\emph{Nāhīd} see \emph{Anāhīd}.}
\Entry{\emph{Nuzf} = \emph{nuṣf} and \emph{niṣf}, half (\emph{dimidium}), T. 73.}
\LCen{\textbf{O.}}
\Entry{\emph{Otari[d]} = \emph{ʿUṭārid}, the planet Mercury, XXI, T. 17, 18, 51–56.}
\Entry{\emph{Ozari} see the preceding.}
\LCen{\textbf{R.}}
\Entry{\emph{Rabb}, lord, master, 103.}
\Entry{\emph{Raba} see \emph{Rabia}.}
\Entry{\emph{Rabe} = pl. of \emph{Raba} or \emph{Rabia}; see this.}
\Entry{\emph{Rabe elachir} = \emph{Rabīʿ al-ākhir}, the fourth Muslim month, XIV, XV, 34, 84, 86, 89, T. 2, 3, etc.}
\Entry{\emph{Rabe elawel} = \emph{Rabīʿ al-awwal}, the third Muslim month, XIV, XV, 34, T. 2, 3, etc.}
\Entry{\emph{Rabia} = \emph{rābiʿ}, fem. \emph{rābiʿa}, (the) fourth; in computing with sexagesimal fractions the \emph{partes quartae}, that is, the multiples of $\tfrac{1}{60^{4}}$, 15 (N. 26).}
\Entry{\emph{Race} = \emph{ra’s}, head; \emph{race} is probably meant to be the ablative of \emph{rac}; \emph{Race elhamel} = \emph{ra’s al-ḥamal}, head, beginning (of the sign) of the Ram, 20.}
\Entry{\emph{Rageb} see \emph{Regeb}.}
\Entry{\emph{Ramadham} = \emph{Ramaḍān}, the ninth Muslim month, the month of fasting, XIV, XV, 34, 37, 67, 68, T. 2, 3, etc.}
\Entry{\emph{Raz} see \emph{Race}.}
\Entry{\emph{Regeb} = \emph{Radjab}, the seventh Muslim month, XIV, XV, 34, 38, 39, T. 2, 3, etc.}
\LCen{\textbf{S.}}
\Entry{\emph{Saaben} see \emph{Shabin}.}
\Entry{\emph{Safar} see \emph{Zafar}.}
\Entry{\emph{Ṣāḥib}, lord, master of the house, owner, in astrology the \emph{dominus} of a sign, or of a part of a sign, 103.}
\Entry{\emph{Sana kabīsa}, leap year, 34.}
\Entry{\emph{Scabin} see \emph{Shabin}.}
\Entry{\emph{Scawal} see \emph{Shawel}.}
\Entry{\emph{Sceir} = \emph{sair}, going, course, path, XXI.}
\Entry{\emph{Sewil} see \emph{Shawel}.}
\Entry{\emph{Shabin} = \emph{Shaʿbān}, the eighth Muslim month, XIV, XV, 34, 67, 68, T. 2, 3, etc.}
\Entry{\emph{Sharaf} (pl. \emph{ashrāf}), height, elevation, distinction; in medieval astrology \emph{exaltatio}, XXI, 104.}
\Entry{\emph{Shawel} (also \emph{Shavvel}) = \emph{Shawwāl}, the tenth Muslim month, XIV, XV, 34, 39, T. 2, 3, etc.}
\Entry{\Pg{246}\emph{Shemeli} = \emph{shamālī}, northern, 13, 16, 18, 29 (N. 5, 12, 13).}
\Entry{\emph{Shemelia} = \emph{shamālīya}, fem. of the preceding, 29 (N. 5, 13).}
\Entry{\emph{Shems} = \emph{Shams}, sun, 58, T. 21–26.}
\Entry{\emph{Shoa} = \emph{shuʿāʿ} (pl. \emph{shuʿuʿ} and \emph{shuʿāʿāt}), ray of a heavenly body, for example of the sun, 31 (N. 6), T. 91; \emph{matrak elshoa} see \emph{Matrak}.}
\Entry{\emph{Shohor} = \emph{shuhūr}, pl. of \emph{shahr}, month, T. 9; see also \emph{filshohor} (under \emph{fi}).}
\Entry{\emph{Ṣifr}, empty, zero, 35.}
\Entry{\emph{Sohor} see \emph{Shohor}.}
\Entry{\emph{Ṣūra}, form, figure; \emph{ṣūrat al-arḍ}, picture (figure) of the earth, IX.}
\Entry{\emph{Szukuf} see \emph{Zukut}.}
\Entry{\emph{Szukut} see \emph{Zukut}.}
\LCen{\textbf{T.}}
\Entry{\emph{Ṭabaḳāt} (pl. of \emph{ṭabaḳa}), classes; \emph{ṭabaḳāt al-umam}, the classes of the nations, IX; see also \emph{Umam}.}
\Entry{\emph{Tabeb} = \emph{ṭabīb}, scholar, physician, XXII, 20.}
\Entry{\emph{Tadil} = \emph{taʿdīl}, equation (of the sun, the moon and the planets), rendered in the Latin text by \emph{aequatio}, \emph{coaequatio} and \emph{examinatio}, 9, 10, 46 etc. T. 21–56.}
\Entry{\emph{Tarbea} = \emph{tarbīʿ}, quartile or square aspect (astrol.) T. 91.}
\Entry{\emph{Ta’rīkh}, reckoning of time, chronicle, date, IX; \emph{Ta’rīkh al-ṣufr}, the Spanish era, 35; see also \emph{Acofra}.}
\Entry{\emph{Tedewir} = \emph{tadwīr}, turning (in a circle); \emph{felek eltedewir} = \emph{falak al-tadwīr}, the epicycle, T. 9 (N. 20).}
\Entry{\emph{Tethlith} = \emph{tathlīth}, trine or trigonal aspect (astrol.) T. 91.}
\Entry{\emph{Tezdiz} = \emph{tasdīs}, sextile or hexagonal aspect (astrol.) T. 91.}
\Entry{\emph{Tezweit} see \emph{Tezwiet}.}
\Entry{\emph{Tezwiet} = \emph{taswiya}, equalizing, arrangement, distribution, 25, 96, T. 79.}
\Entry{\emph{Thaur}, bull, the sign of the Bull (\emph{Taurus}) in the zodiac, T. 59$^{a}$.}
\Entry{\emph{Thedewir} see \emph{Tedewir}.}
\Entry{\emph{Thelide} and \emph{Thelidhe} = pl. of \emph{Thelidha}; see the following.}
\Entry{\emph{Thelitha} = \emph{thālitha}, fem. of \emph{thālith}, (the) third; in computing with sexagesimal fractions the \emph{partes tertiae}, that is, the multiples of $\tfrac{1}{60^{3}}$, 15 (N.).}
\Entry{\emph{Theni} = \emph{thānī}, (the) second, 12.}
\Entry{\emph{Thenia} = \emph{thāniya}, fem. of the preceding, second (of arc or time); in computing with sexagesimal fractions the \emph{partes secundae}, that is, the multiples of $\tfrac{1}{60^{2}}$, XXIII, XXV, 11, 14, 15, 36, 69, T. 4, 5, etc.}
\Entry{\emph{Thuid} see \emph{Thuld}.}
\Entry{\emph{Thuld} = \emph{thulth}, a third, 9.}
\Entry{\emph{Thur} see \emph{Thaur}.}
\LCen{\textbf{U.}}
\Entry{\emph{Udjain} see \emph{Arin}.}
\Entry{\emph{Ule} = \emph{ūlā}, fem. of \emph{awwal}, (the) first, T. 2, 3, etc.}
\Entry{\emph{Umam} (pl. of \emph{umma}), peoples, nations.}
\Entry{\emph{Uzain}, the Arabic form of the Indian \emph{Udjain}; see \emph{Arin}.}
\LCen{\textbf{W.}}
\Entry{\emph{Wa}, Arabic preposition, and; for example \emph{wakhod} = \emph{wakhudh}, and take, XXII, 27 (N. 18); \emph{wahezatu} = \emph{wakhāṣṣathu}, and its anomaly, T. 6–8; see also \emph{Heza}.}
\Entry{\emph{Wabāl}, detriment, 161.\Note{So the print; \emph{wabāl} is explained on p. 103, and p. 161 is Table 50.}}
\Entry{\emph{Wacat} = \emph{wasaṭ} (or \emph{wasṭ}), middle, mean, mean motion (of the sun, the moon and the planets), rendered in the text and in the tables mostly by \emph{medialitas}, 7–12 etc., 41, T. 4–20, etc.; \emph{wacat alkamar} = \emph{wasaṭ al-ḳamar}, the mean course (the mean motion) of the moon, T. 6–8.}
\Entry{\emph{Wadjh}, pl. \emph{wudjūh}, front side, face, manner, etc.; in astrology the third part (10°) of a sign of the zodiac (Latin \emph{decanus}, also \emph{facies}) 104.}
\Entry{\emph{Wakhod mebibelche} XXII, 27 (N. 18).}
\Entry{\emph{Wazat} see \emph{Wacat}.}
\LCen{\textbf{Y.}}
\Entry{\emph{Yle} see \emph{Ule}.}
\LCen{\textbf{Z.}}
\Entry{\emph{Zafar} = \emph{Ṣafar}, the second Muslim month, XIV, XV, 2, 34, 42, 43, 45 etc. T. 2, 3, 4 etc.}
\Entry{\emph{Zahat} see \emph{Caat}.}
\Entry{\emph{Zare} see \emph{Care}.}
\Entry{\emph{Zenia} see \emph{Thenia}.}
\Entry{\emph{Zich} = \emph{zīdj} (Persian \emph{zīg}), a work of astronomical tables, VIII, 1, 32, etc. T. 116; \emph{zīdj al-shāh} or \emph{al-shahriyār}, the tables of the Shāh (of the king) = the Persian tables, 32, \Pg{247}33, 52, etc.; see also the index of names and subjects, under “Tafeln” (tables).}
\Entry{\emph{Zīg} see \emph{Zich}.}
\Entry{\emph{Ẓill}, shadow, the trigonometric function of the \emph{tangent} and the \emph{cotangent}, 77; see also \emph{Dhel}.}
\Entry{\emph{Zohal} = \emph{Zuḥal}, the planet Saturn, T. 9, 10, 27–32.}
\Entry{\emph{Zohara} = \emph{Zuhara}, the planet Venus, XXII, T. 45, 47, 49, 50.}
\Entry{\emph{Zohari} = \emph{zuharī}, belonging to Venus, T. 15, 16.}
\Entry{\emph{Zukut} = \emph{suḳūṭ}, (the) falling, falling in; in astronomy the phase of an eclipse from its beginning to the totality, rendered in this work by \emph{casus}, elsewhere by \emph{immersio}, 26, 27, 87, T. 73, 78.}
\Entry{\emph{Zukuz} see \emph{Zukut}.}
\LCen{II. Egyptian (Coptic) names of the months (Tab. 2$^{b}$).}
(The Coptic names of the months are taken in these tables from the Upper Egyptian (Theban) dialect; in parentheses I have also added the forms of the Lower Egyptian (Memphitic) dialect.)\par
\TTab{}{rlll}{1. & Tut = thowt (thōwt) & Greek & \Gr{θώθ}\\
2. & Beba = paape (paopi) & — & \Gr{φαωφί}\\
3. & Hettur = hatōr (athōr) & — & \Gr{ἀθύρ}\\
4. & Keihec = kiakh (khoiak) & — & \Gr{χοιάκ}\\
5. & Tuba = tōbe (tōbi) & — & \Gr{τυβί}\\
6. & Amushir = $^{e}$mshir (mekhir) & — & \Gr{μεχίρ}\\
7. & Burimihez = parmhāt (phamenōth) & — & \Gr{φαμενώθ}\\
8. & Burmuda = parmūte (pharmūthi) & — & \Gr{φαρμουθί}\\
9. & Besenz = pashons (pakhōn) & — & \Gr{παχών}\\
10. & Buba = paōne (paōni) & — & \Gr{παϋνί}\\
11. & Abib = epep (epēp) & — & \Gr{ἐπιφί}\\
12. & Muzre = mesōrē (mesōrē) & — & \Gr{μεσορή}\\}
\LCen{III. Persian names of the months (Tab. 2$^{a}$).}
\LCen{(\emph{māh} = month)}
\TTab{}{rll}{1. & Affrordinme & = Farwardīn-māh.\\
2. & Azdihestme & = Ardībihist-māh.\footnotemark{}\\
3. & Chordezme & = Khurdādh-māh.\\
4. & Tiierme & = Tīr-māh.\\
5. & Merdezme & = Murdādh-māh.\\
6. & Shaharirme & = Shahrīwar-māh.\\
7. & Meherime & = Mihr-māh.\\
8. & Abenme & = Ābān-māh.\\
9. & Adarme & = Ādhar-māh.\\
10. & Dime & = Dai-māh.\\
11. & Bahamanme & = Bahman-māh.\\
12. & Izfindarme & = Isfandārmadh-māh.\\}\addtocounter{footnote}{-1}\stepcounter{footnote}\footnotetext{So the print; the name of the second Persian month is Ardībihisht.}
\LCen{\Pg{248}IV. Syrian (Seleucid) names of the months (Tab. 3$^{a}$).}
\LCen{(\emph{Nomina mensium Romanorum}, the names of the months of the Romans)}
\TTab{}{rllll}{1. & Tisrin elawel & = Teshrīn q$^{e}$dīm (I.) & = October & (of the Julian year).\\
2. & Tisrin elachir & = Teshrīn ḥ$^{e}$rai (II.) & = November & ( — — ).\\
3. & Keinun elawel & = Kānūn q$^{e}$dīm (I.) & = December & ( — — ).\\
4. & Keinun elachir & = Kānūn ḥ$^{e}$rai (II.) & = Januarius & ( — — ).\\
5. & Sabat & = Sh$^{e}$bāṭ & = Februarius & ( — — ).\\
6. & Adar & = Ādār & = Martius & ( — — ).\\
7. & Nizan & = Nīsān & = Aprilis & ( — — ).\\
8. & Iiar (Iyar) & = Iyār & = Maius & ( — — ).\\
9. & Heziren & = Ḥ$^{e}$zīrān & = Junius & ( — — ).\\
10. & Temuz & = Tāmūz & = Julius & ( — — ).\\
11. & Ab & = Āb & = Augustus & ( — — ).\\
12. & Elul & = Īlūl & = September & ( — — ).\\}
\ChHead{I01-0}{\Pg{249}Index of names and subjects\Note{The entries keep the order of the German index. German headwords are translated, with the German in square brackets; the Latin, Greek and Arabic headwords and the names stand as printed (in the rest of this translation Athelhard is Adelard and Björnbo Bjørnbo). The numbers are Suter's pages, given in the margin of this translation; T. is a table, N. a footnote.}}{Index of names and subjects}{Index of names and …}
\LCen{\textbf{A.}}
\Entry{Abacus X.}
\Entry{ʿAbbās b. Saʿīd al-Djauharī 32.}
\Entry{Abraham b. ʿEzrā 41, 51, 99.}
\Entry{Abū’l-Ḥasan ʿAlī of Morocco 71.}
\Entry{Abū Isḥāḳ al-Naḳḳāsh see al-Zarḳālī.}
\Entry{Abū Naṣr Manṣūr see Manṣūr b. ʿAlī b. ʿIrāḳ.}
\Entry{Abū’l-Wefā 77, 78.}
\Entry{Adam 35, T. 1.}
\Entry{Adelhard see Athelhard.}
\Entry{Adiectiones XVIII.}
\Entry{Equant [Aequans] 47, 48, 50, 233.}
\Entry{Aequatio see Examinatio.}
\Entry{— domorum, see Houses, astrological [Häuser, astrolog.].}
\Entry{— nychthemerōn 80.}
\Entry{Equinoctial hours (equal) [Aequatorial-Stunden] 24, 76, 81, 84.}
\Entry{Aera Arabum (or of the \emph{Hidjra}) VII, IX, 1–3, 33–39, 106; — Augusti (or Alexandrina) XVI; — Coptorum XV; — Diocletiani XV; — Domini (Christian, Julian) XVII, 3, 4, 35, 36, 102; — Nabonassaris XVI; — Philippi Aridaei XVI; — Romanorum (Seleucid) 2–4, 6, 7, 34–40, 81; — Spanish [spanische] (\emph{acofra}) XVIII, 3, 35; — of Yezdegird VII, VIII, XV, 33, 37, 106, T. 1.}
\Entry{Aḥmed b. al-Muthannā 51.}
\Entry{Albohazen 105.}
\Entry{Albumasar 105.}
\Entry{Alcabitius see Ḳabīṣī.}
\Entry{Algebra (al-Khwārizmī's) VIII, XII.}
\Entry{Alienatio 103, 104, T. 116.}
\Entry{Alexander, the Great, 5\Note{So the print; Alexander is named on p. 3 of the text, not on p. 5.}, 34, 35, 38, T. 1.}
\Entry{Almagest, the, of Ptolemy XI, 2, 16, 18, 33, 44, 70, etc.}
\Entry{Altitudo see Altitude [Höhe].}
\Entry{Ammonius see Emirethius.}
\Entry{\Gr{ἀναπλήρωσις} = the making full again (of the moon, or of the sun in eclipses) 88.}
\Entry{Andersen, D. VI.}
\Entry{Anni collecti XV, XVII, 4–7, 23, 36, etc. T. 2, 3, 4, 6, etc.}
\Entry{— plani (vel expansi, singuli, residui) XV, 4–7, 23, 36, etc. T. 2, 3, 4, 6, etc.}
\Entry{— vagi (of the Egyptians) 38.}
\Entry{Annus Arabum, description of it, 2, 34; its conversion into Roman years, 6–7, 38–40, T. 3, 3$^{a}$.}
\Entry{— bissextus or bissextilis (leap year) XVII, XVIII, 6–7, 34, 35, T. 3$^{a}$.}
\Entry{— Persarum, see Aera, of Yezdegird.}
\Entry{— Romanorum vel Alexandri, description of it, 2–4, 34–36; finding it, 6–7, 38–40, T. 1, 3.}
\Entry{Anomalia see Argumentum.}
\Entry{Antioch [Antiochia] 83 (N. 2), 95, 96.}
\Entry{Apogeum see Sublimatio.}
\Entry{Line of apsides [Apsidenlinie] 65.}
\Entry{Argumentum (Anomalia, \emph{Heza}) XIV, 9–12, 43–46, 48–55, 67, 82–85, 93, T. 6–9, 11, 13, 15–18, 27–56, 69–72.}
\Entry{— (examinatum, or aequatum) 11–13, 14, 52–57, 62–64.}
\Entry{— (the quantity with which one enters a table) 19, 20, 55, 92.}
\Entry{— (latitudinis lunae) 23, 24, 26, 27, 29, 58, 59, 68, 82, 84–86, 94, T. 69–76, 78.}
\Entry{— (procedure, logical inference) 13, 56.}
\Entry{— (ratum) 25, 84.}
\Entry{Arin VII, XVIII, 1, 8, 9, 17–19, 33, 41, 43, 68, 72.}
\Entry{Arkand, the book al-, see Khaṇḍakhādyaka.}
\Entry{Āryabhaṭṭa (or Āryabhaṭa) 42.}
\Entry{Ārya-Siddhānta see Siddhāntas.}
\Entry{Ascendens see Horoscopus.}
\Entry{Ascensional difference [Ascensional-Differenz] 74–76, 92.}
\Entry{Ascensiones obliquae XII, 20, 21, 73–76, 92, 93, 100–102.}
\Entry{\Pg{250}Ascensiones rectae (= right ascension) 17–20, 72–76, 93, 99, 100, 102.}
\Entry{Asín, Miguel, XI, XVII.}
\Entry{Astrolabe [Astrolabium] IX, X, XX, 18, 71.}
\Entry{Ascendant [Aszendent] see Ascendens.}
\Entry{Athelhard of Bath VI–X, XII, XIII, XXIII (N. 2), 1, 37, 69, 71, 80, 96, 236, T. 116.}
\Entry{Aug see Sublimatio.}
\Entry{Augustus (emperor) XVI, XVII.}
\Entry{Azin see Arin.}
\LCen{\textbf{B.}}
\Entry{Baghdād 74.}
\Entry{al-Battānī, Muḥ. b. Djābir b. Sinān (and his astronomical tables, ed. Nallino) IX, XIII, XV, XVI, XVIII, XXI, XXIII, XXIV, 32, 34, 35, 38–50, 52, 54–60, 62–66, 69, 71–97, 99, 100, 102–106, 233, 234, 236.}
\Entry{Bernelinus X.}
\Entry{Bernhelmus see the preceding.}
\Entry{Besthorn, R. O., V, XXV.}
\Entry{Motion, mean (of the sun) [Bewegung, mittlere] XIV, XVIII, 7–9, 23, 33, 36, 41–44, 65, 67, 82, 84, 85, 105, 106, 235, T. 4, 5.}
\Entry{— mean (of the moon) XIV, XVIII, 7, 8, 10, 23, 33, 36, 41–43, 45, 46, 65, 67, 82, 84, 85, 105, 106, T. 6, 7, 8.}
\Entry{— mean (of the upper planets) XIV, XVIII, 7, 8, 10–12, 36, 41–44, 51–54, 63, 64, 105, 106, T. 9–14.}
\Entry{— mean (of the dragon's head) XIV, XIX, 7, 8, 12, T. 19, 20.}
\Entry{— mean (of the anomaly of the lower planets) 54, T. 15–18.}
\Entry{— true (that is, unequal, of the moon) 22, 23, 28, 78, 79, 81, 83, 105, T. 61–66.}
\Entry{— true (of the sun) 22, 23, 78, 79, 81, 83, 105, T. 61–66.}
\Entry{Bhāskara, 70.}
\Entry{Billeter, G. VI.}
\Entry{al-Bīrūnī, Muḥ. b. Aḥmed, 37, 38, 44, 49, 51, 66, 79, 89, 90, 105, 235.}
\Entry{Björnbo, A. V, VII, X, XI, XIII, XXIV, 68, 69–71, 76, 77, 102.}
\Entry{Boll, F. 105.}
\Entry{Boncompagni, B. VIII.}
\Entry{Bouché-Leclercq, A. 105.}
\Entry{Brahmagupta 32, 42, 45, 79, 90.}
\Entry{von Braunmühl, A. 71.}
\Entry{Latitude, of the moon [Breite] 14, 27, 29, 58, 59, 66–68, 86, 88, 94, T. 21–26.}
\Entry{— of the planets, 14, 60–64, T. 27–56.\Note{The print has «S. 27—56»; the latitudes of the planets stand in Tables 27–56.}}
\Entry{Latitude, apparent, of the moon (produced by the parallax) [Breite, scheinbare] 94.}
\Entry{— geographical, of a place (its determination) 18, 28, 71.}
\Entry{Brevis circulus see Epicycle [Epicyklus].}
\Entry{Broger, M. 95 (N. 1).}
\Entry{Bukhtanaṣṣar see Nabonassar.}
\Entry{Burgess, E. 42, 45, 46, 51, 52, 58–61, 68, 75, 78–80, 86, 90, 92.}
\LCen{\textbf{C.}}
\Entry{Caldei 9, 11, 43.}
\Entry{Caput draconis see Nodes (of the moon) [Knotenpunkte].}
\Entry{Carra de Vaux 78.}
\Entry{Casae see Houses [Häuser].}
\Entry{Casus 26, 27, 87–89, 95, see also Dejection [Tiefstand].}
\Entry{Cauda draconis see Nodes (of the moon) [Knotenpunkte].}
\Entry{Celada (cardinal) XI.}
\Entry{Centrum (astron.) 11, 48–54, 57, 58, see also Examinatio centri.}
\Entry{— examinatum vel aequatum 11, 12, 52–55, 57.}
\Entry{— ultimum 11, 53, 54.}
\Entry{Chaldei see Caldei.}
\Entry{Chasles, M. VII, X, 43, 49, 50.}
\Entry{Cheikho, L. IX (N. 3).}
\Entry{Cifra see Zero [Null].}
\Entry{Circulus aequinoctialis 18–21, 25.}
\Entry{— excentricus 26, 44, 47.}
\Entry{Circumpolar stars [Circumpolarsterne] 71.}
\Entry{Coaequatio see Examinatio.}
\Entry{Computatio XIV, 59, T. 21–26.}
\Entry{Computus (Gerlandi) X.}
\Entry{Conversio annorum see Conversion [Umwandlung].}
\Entry{Corduba (Cordova) VII, XII, 25, 33, 81, 83–85, 92–97, 100, 106.}
\Entry{Cotangent [Cotangens] see Umbra.}
\Entry{Curtze, M. XXIII.}
\LCen{\textbf{D.}}
\Entry{Darius Medus 105.}
\Entry{Decani see Facies.}
\Entry{Defectus see Eclipse [Verfinsterung].}
\Entry{Deferent [Deferens] 16, 17\Note{So the print; the deferent is introduced on pp. 47–48, the 16th and 17th pages of the commentary; pp. 16–17, of the Latin text, do not name it.}, 57, 60, 61, 233, 234.}
\Entry{Deiectio see Dejection [Tiefstand].}
\Entry{Declination (obliquatio) of the sun [Deklination] 13, 18, 19, 58, 91, T. 21–26.}
\Entry{— of any point of the ecliptic 74, 75, see also Ecliptic [Ekliptik].}
\Entry{Delambre 60.}
\Entry{Detrimentum see Alienatio.}
\Entry{Dieterici, F. 105.}
\Entry{Digiti = parts of the gnomon 20–22, T. 60.}
\Entry{\Pg{251}Digiti = parts of the diameter of the moon or of the sun 26, 27, 87–89, 95.}
\Entry{Dignitates see Exaltations [Erhöhungen].}
\Entry{Diluvium 3, 35, T. 1.}
\Entry{Diocletianus (emperor) XV, T. 1.}
\Entry{Dispositio (casarum duodecim) see Houses, astrological [Häuser, astrol.].}
\Entry{Distantia definita 16, 68.}
\Entry{Distance, geocentric, of the centre of the epicycle [Distanz] 48, 49.}
\Entry{Diversitas aspectus vel aspectuum see Parallax [Parallaxe].}
\Entry{— respectus, see the same.}
\Entry{Djābir b. Aflaḥ 69.}
\Entry{Domicilia 103, 106, T. 116.}
\Entry{Domini 31, 103, 104, T. 116.}
\Entry{Dorotheus 99, 100.}
\Entry{Dozy, R. 36.}
\Entry{Dragon's head [Drachenkopf] see Nodes (of the moon) [Knotenpunkte].}
\Entry{Dragon's tail [Drachenschwanz] see the same.}
\Entry{Dracones see the same.}
\Entry{Diameter (rota), apparent (of the moon) [Durchmesser] 23, 78–79, 90, T. 61–66.}
\Entry{— apparent (of the sun) 22–23, 78–79, T. 61–66.}
\Entry{— of the earth's shadow 90, 91, T. 61–66.}
\LCen{\textbf{E.}}
\Entry{Eclipsis see Eclipse [Verfinsterung].}
\Entry{Ecliptic [Ekliptik] 44, 47, 58–61, 63, 72–74, 76, 96–101; its obliquity 19, 33, 58, 72, 105.}
\Entry{Ecliptic zenith distance [Ekliptik-Zenitdistanz] 92, 93.}
\Entry{Emersio see Respiratio.}
\Entry{Emirethius (?), perhaps Eumathius (probably = Ammonius), whose canon (astronomical tables) is said to have been improved by al-Zarḳālī (compare addition 5) T. 7, 92.}
\Entry{\Gr{ἔμπτωσις} = the falling in 87.}
\Entry{Epicycle [Epicyclus] XX, XXI, 44, 47–49, 51, 57, 60, 61, 234; its radius for the moon 46, for the planets 48.}
\Entry{Era see Aera.}
\Entry{Earth's shadow [Erdschatten] see Umbra terrae.}
\Entry{Exaltations [Erhöhungen] 103, 104, 106, T. 116.}
\Entry{Eumathius see Emirethius.}
\Entry{Evectio 45.}
\Entry{Exagonum see Sextile aspect [Sextilschein].}
\Entry{Exaltatio see Exaltation [Erhöhung].}
\Entry{Examen see the following.}
\Entry{Examinatio (equation) of the sun, the moon and the planets XIV, 9, 10, 24, 43–46, 82, 83, T. 21–26.}
\Entry{— argumenti (= anomaliae, \emph{elheza}) 10, 11, 48–54, 233–235, T. 27–56.}
\Entry{Examinatio centri 11, 12, 48–54, 233, 234, T. 27–56.}
\Entry{Eccentricity, of the orbits of the planets [Exzentrizität] 47, 48, 234.}
\Entry{— of the orbit of the sun 45.}
\LCen{\textbf{F.}}
\Entry{Facies (= decanus), the third part (10°) of a sign of the zodiac, 16, 68, 103, 104, T. 116.}
\Entry{Fall see Dejection [Tiefstand].}
\Entry{Feria = day of the week 1, 5–7, 36, 37.}
\Entry{Fines see Bounds [Grenzen].}
\Entry{Eclipses [Finsternisse] see Eclipse [Verfinsterung].}
\Entry{Fleischer, H. L. 105.}
\LCen{\textbf{G.}}
\Entry{Opposite aspect [Gegenschein] 99.}
\Entry{Geib see Sinus.}
\Entry{Gerbert (Pope Sylvester II) X.}
\Entry{Gerhard of Cremona VIII, 69.}
\Entry{Gerlandus X.}
\Entry{Ghoarizmi see Khwārizmī.}
\Entry{Equation of the anomaly and of the centre (in Battānī) [Gleichung] 48, 50.}
\Entry{— of the apogee 50.}
\Entry{— of the apsis 51.}
\Entry{— of the conjunction 51.}
\Entry{Equations (of the sun, of the moon, of the anomaly, of the centre) [Gleichungen] see Examinatio.}
\Entry{— (of the planets) 33, 49, 55, 105; see also Examinatio (argumenti and centri).}
\Entry{Gnomon 72, 74–76.}
\Entry{Goebel, J. XXII (N. 1).}
\Entry{Gonzalez XVII (N.).}
\Entry{Greenwich 83, 85.}
\Entry{Bounds (unequal parts of the signs of the zodiac) [Grenzen] 104, 105, T. 116.}
\Entry{Reasons of the tables of Khwārizmī [Gründe der Tafeln des Khwārizmī] 41, 51.}
\LCen{\textbf{H.}}
\Entry{Ḥabash, the Calculator, 66, 76, 77.}
\Entry{Halving of the equation (of the planets) [Halbierung der Gleichung] 49–52.}
\Entry{Ḥarrān 74.}
\Entry{Haskins, C. H. VII, X, 236.}
\Entry{Houses, the 12 astrological [Häuser], 25; their distribution (aequatio, dispositio) 29, 30, 96–98, 106, T. 79–90.}
\Entry{Heiberg, J. L. XIII, XXIV, XXV, 44, 57, 74, 81, 90, 233.}
\Entry{Henry, C. XXIII.}
\Entry{Hermes Trismegistos XXII.}
\Entry{Hermannus Contractus X.}
\Entry{— Dalmata XIII, XVIII (N.).}
\Entry{\Pg{252}Heza see Argumentum.}
\Entry{Altitude of the sun (artifa solis) [Höhe] 21–22, 76, 77.}
\Entry{Horae aequales see Equinoctial hours [Aequatorial-Stunden]; — inaequales see Temporal hours [Zeitstunden].}
\Entry{— diurnae see Day hours [Tagesstunden].}
\Entry{— nocturnae see Night hours [Nachtstunden].}
\Entry{Horoscopi signorum (= the risings of the signs of the zodiac) see Signum, and the glossary, under Matale.}
\Entry{Horoscopus (Ascendens), the point of the ecliptic that rises at a given time, 25, 28–31, 91–94, 97, 98, 100, 101, T. 79.}
\Entry{Houtsma, M. Th. XXV.}
\LCen{\textbf{I.}}
\Entry{Ibn Abī Uṣaibiʿa VII.}
\Entry{— al-Adamī 33, 49.}
\Entry{— ʿEzrā see Abraham b. ʿEzrā.}
\Entry{— Hibintā 43, 46, 99, 100, 106.}
\Entry{— al-Ḳifṭī VII, 33.}
\Entry{— Ṣāʿid see Ḳāḍī Ṣāʿid.}
\Entry{— Yūnus 47.}
\Entry{Ibrāhīm al-Fazārī VIII, 32, 33.}
\Entry{Ideler, L. XVIII, 36.}
\Entry{Immersio see Casus.}
\Entry{Intercalation (of the leap day) XV, 34.}
\Entry{Interstitium 24, 29, 93.}
\Entry{Isidore of Seville [Isidor von Sevilla] XVIII.}
\LCen{\textbf{J.}}
\Entry{Year, Arab [Jahr], see Annus Arabum.}
\Entry{— Roman (Seleucid) see Annus Romanorum.}
\Entry{— sidereal (star year) 42, 65, 66, 102, 105, 235.}
\Entry{— tropical 42, 66, 102.}
\Entry{Johannes de Sacrobosco XXIII (N. 1).}
\Entry{— of Seville XI.}
\Entry{Jordanus Nemorarius XI.}
\Entry{Judices (= Domini) 104, T. 116.}
\LCen{\textbf{K.}}
\Entry{al-Ḳabīṣī 99, 105.}
\Entry{Ḳāḍī Ṣāʿid VII, IX, 33.}
\Entry{Kardadja, its division 70.}
\Entry{Karpinski, L. C. XII.}
\Entry{Kaurezmi see Khwārizmī.}
\Entry{Khaṇḍakhādyaka 79, 90.}
\Entry{al-Khwārizmī, Muḥ. b. Mūsā VII–X, XII, XIII, XV, XXI, XXII, XXIV, 1, 32–35, 38–42, 45–47, 49–60, 62–66, 68–75, 77–81, 86, 87, 90–97, 99–103, 105, 106, 233–236, T. 116.}
\Entry{al-Kindī 105.}
\Entry{Line of the nodes, of the moon [Knotenlinie] 65.}
\Entry{Nodes, of the moon [Knotenpunkte] 12, 14, 15, 27, 41, 55, 65, 67, 68.}
\Entry{— of the planets 15, 64.}
\Entry{Conjunction and opposition (syzygies) of the sun and the moon [Konjunktion und Opposition] XIX, 23–29, 33, 81–86, 89, 92, 94–96, 106, T. 69–72.}
\Entry{— apparent, of the sun and the moon 94, 95.}
\Entry{Circle, eccentric [Kreis, exzentrischer] see Circulus excentricus.}
\LCen{\textbf{L.}}
\Entry{Longitude, mean [Länge, mittlere] see Motion, mean [Bewegung, mittlere].}
\Entry{Longitude, true, of the moon [Länge, wahre] 10, 14, 16, 33, 45, 46, 58, 59, 66–68, 81–86, 93, T. 6–8, 21–26.}
\Entry{— — of the sun 9, 10, 16, 33, 43–45, 66, 67, 81–86, T. 4, 5, 21–26.}
\Entry{— — of the upper planets 10, 11, 33, 46–54, 60, 62, T. 9–14, 27–44.}
\Entry{— — of the lower planets 12, 33, 54, 55, 60, 62, T. 15–18, 45–56.}
\Entry{— — of the dragon's head 12, 55, 58, 59, 67, 68, T. 19, 20.}
\Entry{Latitudo lunae, etc., see Latitude [Breite].}
\Entry{— regionum (habitationum) see Latitude, geographical [Breite, geogr.].}
\Entry{Liber Embadorum X.}
\Entry{Lippert, J. 33.}
\Entry{London, meridian of, XVIII.}
\Entry{Longinquitas maxima lunae see Spatium longinquum.}
\Entry{— minima lunae see Spatium propinquum.}
\Entry{Loth, O. 105.}
\LCen{\textbf{M.}}
\Entry{al-Madjrīṭī see Maslama.}
\Entry{al-Ma’mūn, caliph VIII, 32, 43, 47, 106.}
\Entry{Manitius, K. 44, 57, 74, 81, 90, 233.}
\Entry{al-Manṣūr, caliph 70.}
\Entry{— b. ʿAlī b. ʿIrāḳ 49.}
\Entry{Maslama b. Aḥmed al-Madjrīṭī VII–X, XIII, XV, XXI, XXII, 32–35, 39, 40, 77, 81, 86, 90, 100, 102, 103, 105, 106.}
\Entry{Medialitas see Motion, mean [Bewegung, mittlere].}
\Entry{Mediocritas see the same.}
\Entry{Medium coelum 25, 28, 29, 91–94.}
\Entry{Medius cursus see Motion, mean [Bewegung, mittlere].}
\Entry{Megistophiel XXII.}
\Entry{Mecca [Mekka] 74.}
\Entry{Menelaus, theorem of, 74.}
\Entry{Mephistopheles XXII.}
\Entry{Meridian distance [Meridian-Distanz] 92.}
\Entry{\Pg{253}Month, anomalistic [Monat] 64.}
\Entry{Months, Arab [Monate], their beginning 2, 5, 36, 37, T. 2; their names XIV, XV, 2, 34, T. 2, 3, 4, etc. and the glossary.}
\Entry{— Egyptian or Coptic 37, 38, T. 2$^{b}$; their names T. 2$^{b}$ and the glossary.}
\Entry{— Persian 37, T. 2$^{a}$; their names T. 2$^{a}$ and the glossary.}
\Entry{— Roman (Seleucid), their beginning 6, 7, 38–40, T. 3$^{a}$; their names T. 3$^{a}$ and the glossary.}
\Entry{Moon [Mond] see Motion [Bewegung], Latitude [Breite], Longitude [Länge], Sublimatio, Diameter [Durchmesser], Examinatio, Eclipse [Verfinsterung]; its appearing see New moon [Neumond].}
\Entry{Orbit of the moon, its obliquity to the ecliptic [Mondbahn] 59.}
\Entry{Nodes of the moon, their longitude [Mondknoten], see Longitude of the dragon's head [Länge].}
\Entry{\Gr{μονή} = the remaining, staying, see Mora.}
\Entry{Mora 26, 27, 87–89.}
\Entry{Motus verus vel inaequalis see Motion, true [Bewegung, wahre].}
\Entry{Muḥammed b. Mūsā al-Khwārizmī see al-Khwārizmī.}
\Entry{Muḥammed b. Mūsā b. Shākir VIII.}
\Entry{Multiplication table for sexagesimal parts [Multiplikationstafel] 68, T. 57$^{b}$.}
\LCen{\textbf{N.}}
\Entry{Nabonassar XVI, 35, T. 1.}
\Entry{Nabukodonossor see the preceding.}
\Entry{Night arc, of the ascendant [Nachtbogen] 97.}
\Entry{Night hours [Nachtstunden] 20, 25, 97, 98.}
\Entry{Nallino, C. A. IX, XIII, XV, XVI, XVIII (N.), XXI–XXIII (N.), XXIV, 32, 34, 38, 43–48, 54–58, 60, 63, 65, 66, 71–73, 76–78, 80–82, 86, 87, 90–92, 94–96, 99, 100, 102, 103, 105, 233, 236; see also al-Battānī.}
\Entry{New moon, its appearing [Neumond], 16, 17, 66–68, T. 57$^{a}$.}
\Entry{Notae, or Notulae (also Signa) 5, 34, 37, 39, 82.}
\Entry{Zero (\emph{cifra}) [Null] 8, 10, 36; its sign XXIII, 8.}
\LCen{\textbf{O.}}
\Entry{Obliquatio see Declination [Deklination].}
\Entry{Ocreat, N. XXIII (N. 2).}
\Entry{Ophiel XXII.}
\Entry{Oppolzer, Th. 89, 95.}
\Entry{Opposition see Conjunction [Konjunktion].}
\Entry{Place of the casting of the rays [Ort der Strahlenwerfung] see Radiatio stellarum.}
\Entry{Places, mean, of the planets [Örter] see Motion, mean [Bewegung, mittlere].}
\Entry{— true, of the planets see Longitude, true [Länge, wahre].}
\Entry{Ortus iuxta circulum aequinoctialem see Ascensiones rectae.}
\LCen{\textbf{P.}}
\Entry{Panchasiddhāntikā (= the book of the five Siddhāntas) 46, 64, 68, 75, 90, 235.}
\Entry{Parallax of the moon in longitude [Parallaxe] 28, 29, 91–93, 95, 96, 106, T. 77, 77$^{a}$.}
\Entry{— — in latitude 28, 29, 93, 94, 96, 106, T. 77, 77$^{a}$.}
\Entry{Pechüle, C. F. VI, 233–235.}
\Entry{Perigeum see Submissio.}
\Entry{Petrus de Dacia XXIII (N. 1).\Note{The print has «(N. 2)»; Petrus de Dacia is cited in note 1 of p. XXIII, Ocreatus in note 2.}}
\Entry{Philippus Aridaeus XVI, T. 1.}
\Entry{Planets [Planeten] see Motion [Bewegung], Latitude [Breite], Longitude [Länge], Sublimatio, Examinatio, Eccentricity [Exzentrizität], Stations [Stationen].}
\Entry{Planisphaerium, of Ptolemy IX, XIII.}
\Entry{Plato of Tivoli 57.}
\Entry{Altitude of the pole [Polhöhe] see Latitude, geographical [Breite, geogr.].}
\Entry{Precession of the vernal point [Praezession] 42, 46, 50, 52, 54.}
\Entry{Proiectio lucis stellarum see Radiatio stellarum.}
\Entry{— radiorum see the same.}
\Entry{Prosneusis 45.}
\Entry{Prosthaphaeresis of longitude 49, 233.}
\Entry{Ptolemy [Ptolemäus] IX, XIII, XXIV, 2, 16, 18, 33, 35, 38, 44–47, 49, 50, 57–60, 63, 66, 70, 74, 80, 81, 86, 87, 90, 96, 99, 104–106, 233, 234.}
\Entry{Puncta (= Minuta) 36.}
\LCen{\textbf{Q.}}
\Entry{Square aspect (tetragonum) [Quadratschein] 30, 31, 98, 99, 101, T. 91–114.}
\Entry{Quadripartitum 96, 99.}
\Entry{Quantitas incidentiae see Casus.}
\LCen{\textbf{R.}}
\Entry{Radiatio stellarum (exagonalis, tetragonalis, trigonalis) 30, 31, 98–102, 106, T. 91–114.}
\Entry{— dextra 31, 101.}
\Entry{— sinistra 31, 101.}
\Entry{Radius of the earth's shadow [Radius des Erdschattens] see Diameter [Durchmesser].}
\Entry{Radix XVI, 7, 33, 36, 41, 81, T. 3, 4, 6, 9, etc.}
\Entry{al-Raḳḳa 41, 74, 75, 81, 96.}
\Entry{Direct motion of the planets [Rechtläufigkeit], see Progression [Vorwärtsschreiten].}
\Entry{Right ascension [Rectascension] see Ascensiones rectae.}
\Entry{Rule of the four quantities [Regel der vier Grössen] 61.}
\Entry{Rulers [Regenten] see Judices.}
\Entry{Regiomontanus, Joh. 99, 101.}
\Entry{Regnum see Exaltation [Erhöhung].}
\Entry{Respiratio 26, 28, 87, 89.}
\Entry{Revolutiones annorum see Conversion [Umwandlung].}
\Entry{Robert of Chester [Robert von Chester] VIII, XI–XIII, XVIII, 1, 69, 106.}
\Entry{\Pg{254}Robertus Ketenensis or Retinensis see Robert of Chester.}
\Entry{Rodbertus Cestrensis see Robert of Chester.}
\Entry{Roger of Hereford [Roger von Hereford] XII, 106.}
\Entry{Rose, astrological [Rose, astrologische] 102–105.}
\Entry{Rota = circumferentia, peripheria, sphaera 4, 7; see also Diameter [Durchmesser].}
\Entry{— draconis see Diameter of the earth's shadow [Durchmesser].}
\Entry{Rudolf of Bruges [Rudolf von Brügge] XIII, XVIII.}
\Entry{Retrogradation [Rückläufigkeit] see the following.}
\Entry{Retrogression, of the planets [Rückwärtsschreiten] 12, 55, 56; its time 12, 13, 56–58.}
\Entry{Rumor (?) 31.}
\LCen{\textbf{S.}}
\Entry{Sachau, E. 37, 38, 49, 66, 79, 105, 235.}
\Entry{Savasorda X.}
\Entry{Detriment [Schaden] see Alienatio.}
\Entry{Leap years [Schaltjahre] of the Arabs 34, 37; of the Julian reckoning see Annus bissextus.}
\Entry{Shadow [Schatten] see Umbra.}
\Entry{Schiaparelli, Giov. XXIV, 66, 80–83.}
\Entry{Obliquity of the ecliptic [Schiefe] see Ecliptic [Ekliptik].}
\Entry{— of the orbit of the moon see Orbit of the moon [Mondbahn].}
\Entry{Schram, R. 83, 85 (N. 2).}
\Entry{Semita numerorum (column of the numbers) 69, 78, T. 21, 22 etc., 58, 58$^{a}$, 61–66.}
\Entry{Sened b. ʿAlī 32.}
\Entry{Servitus see Dejection [Tiefstand].}
\Entry{Sexagesimal parts [Sexagesimalteile] see Multiplication table [Multiplikationstafel].}
\Entry{Sextile aspect (exagonum) [Sextilschein] 30, 31, 98–101, T. 91–114.}
\Entry{Seybold, C. F. XXI.}
\Entry{Siddhāntas VIII, 32, 59, 65, 70, 105, 106; Ārya-S. 65, 66; Brahma-S. 32, 65, 235; Śiromani-S. 70; Sūrya-S. 32, 33, 42, 43, 45, 46, 51, 52, 58–60, 62, 64, 65, 68, 74, 75, 78–80, 86, 90, 92.}
\Entry{Signa see Notae.}
\Entry{Signum, sign of the zodiac, 14, 15, 41, 71; their risings in the right sphere 18–20, 72, 73, T. 59, 59$^{a}$; see also Ascensiones rectae; in the oblique sphere 20, 21, 73–76; see also Ascensiones obliquae.}
\Entry{Sindhind 32, 33, 43, 46, 49, 70, 103, 235.}
\Entry{Sinus, finding it, 17, 18, 68–71, T. 58 and 58$^{a}$.}
\Entry{— of the complement (cosinus) 73, 77.}
\Entry{— diminutus (versus) 17, 69, 71.}
\Entry{— planus (rectus) 17, 21, 22, 69, 71, 77.}
\Entry{Sun [Sonne] see Motion [Bewegung], Longitude [Länge], Sublimatio, Declination [Deklination], Diameter [Durchmesser], Examinatio, Eclipse [Verfinsterung].}
\Entry{Spatium longinquum (remotum) 26–28, 86, 87, 94, 95.}
\Entry{— propinquum 26–28, 86, 87, 94, 95.}
\Entry{Stations, of the planets [Stationen] 12, 13, 55–58, T. 27–56.}
\Entry{Steinschneider, M. XIII, 41.}
\Entry{Star year [Sternjahr] see Year, sidereal [Jahr, siderisches].}
\Entry{Standing still of the planets [Stillstand], see Stations [Stationen].}
\Entry{Hours, unequal [Stunden, ungleiche], see Temporal hours [Zeitstunden].}
\Entry{Hour angle [Stundenwinkel] 92, 93.}
\Entry{Stupor 22–24, 80.}
\Entry{Sublimatio (apogeum) of the moon 14, 15, 64, 88; of the planets 14, 15, 46–50, 52, 53, 60, 63, 64, 235; of the sun 9, 14, 33, 43, 44, 46, 47, 67, 82.}
\Entry{— examinata vel definita 10, 11, 49, 50, 53, 54, T. 27–56.}
\Entry{Submissio (perigeum) 14, 15, 47, 63, 64, 88.}
\Entry{Sullimatio see Sublimatio.}
\Entry{Syzygies [Syzygien] see Conjunction and opposition [Konjunktion und Opposition].}
\LCen{\textbf{T.}}
\Entry{Tabula (vel pagina) differentiarum 21, 76.}
\Entry{— correctionis 95.}
\Entry{Tabulae proportionis 26, 27, 88, 94, T. 73–75.}
\Entry{— spuriae (al-Battānī's) XV, 40, 102.}
\Entry{Tables (astron.) [Tafeln]: the Alfonsine 35; those of Battānī see al-Battānī; the tested 32, 46, 47, 58; the Persian (of the Shāh) 32, 45, 49, 51, 52, 105, 106, 235; those composed after the Sindhind VIII, 70; Theon's 94.}
\Entry{Day arc of the ascendant [Tagebogen] 97.}
\Entry{Day hours [Tagesstunden] 20, 25, 76, 97, 98.}
\Entry{Tangent [Tangens] see Umbra.}
\Entry{Tempora = equatorial degrees 97.}
\Entry{Termini see Bounds [Grenzen].}
\Entry{Tetragonum see Square aspect [Quadratschein].}
\Entry{Thābit b. Ḳurra XI.}
\Entry{Thebit see Thābit.}
\Entry{Thibaut, G. 42, 46, 64, 68, 75, 90, 235.}
\Entry{Thoth (Egyptian deity) XXII.}
\Entry{Dejection [Tiefstand] 104, T. 116.}
\Entry{Sign of the zodiac [Tierkreiszeichen] see Signum.}
\Entry{Trepidation of the fixed stars 42.}
\Entry{Trigonalia see Triplicities [Triplizitäten].}
\Entry{Trine aspect [Trigonalschein] 30, 31, 98, 99, 101, T. 91–114.}
\Entry{Trigonum see the preceding.}
\Entry{Triplicities [Triplizitäten] 104.}
\LCen{\textbf{U.}}
\Entry{Udjain see Arin.}
\Entry{Uhlemann 105.}
\Entry{\Pg{255}Ujjayinī see Arin.}
\Entry{Ulūgh Beg 78.}
\Entry{Umbra meridiana et aequinoctialis 20, 21, 74, 76.}
\Entry{— mankūs (versa) = tangent 22, 76–78.}
\Entry{— mustewia (plana) = cotangent 21, 22, 68, 76–78, 106, T. 60.}
\Entry{— terrae 26, 86–91; see also Diameter of the earth's shadow [Durchmesser].}
\Entry{Conversion (conversio, revolutio) of the years of birth (annorum nativitatum) [Umwandlung] 102, 103, 106, T. 115.}
\Entry{— of the years of the world (annorum mundi) 103.}
\LCen{\textbf{V.}}
\Entry{Varāha-Mihira 46, 235.}
\Entry{Eclipse of the moon [Verfinsterung] 26–28, 86–90, T. 73–76.}
\Entry{— of the sun 28, 29, 94–96, T. 78.}
\Entry{Distribution of the 12 astrological houses [Verteilung], see Houses [Häuser].}
\Entry{Full moon [Vollmond] 84.}
\Entry{Progression of the planets [Vorwärtsschreiten] 12, 55, 56; its time 12, 13, 56–58.}
\LCen{\textbf{W.}}
\Entry{Washington, meridian of, 52.}
\Entry{Angles of latitude and longitude [Winkel] 91, 92.}
\Entry{Wüstenfeld, F. XIII.}
\LCen{\textbf{Y.}}
\Entry{Yaḥyā b. Abī Manṣūr 32.}
\Entry{Yaʿḳūb b. Ṭāriḳ 32, 70.}
\Entry{Yezdegird III, the last king of the Sasanians, VII, VIII, XV, 33, 35, 37, 106, T. 1, see also Aera.}
\Entry{Ysidorus see Isidore [Isidor].}
\Entry{Yojana 91.}
\LCen{\textbf{Z.}}
\Entry{al-Zarḳālī 236.}
\Entry{Time, mean [Zeit, mittlere] 80.}
\Entry{— true 80.}
\Entry{Equation of time [Zeitgleichung] 25, 80, 84, 106, T. 67–68.}
\Entry{Temporal hours (unequal) [Zeitstunden] 20, 21, 25, 76, 81, 84, 97, 98; see also Night hours [Nachtstunden] and Day hours [Tagesstunden].}
\Entry{Zenith distance (of the moon) [Zenitdistanz] 92.}
\Entry{Centre [Zentrum] see Centrum.}
\Entry{Zeuthen, H. G. VII, 68, 71.}
\Entry{Zodiacus 29; see also Ecliptic [Ekliptik].}

\clearpage\pagestyle{guide}\renewcommand{\BkPre}{}
\PartPage{part-IV}{Appendix}{}\Drop{notes}{0}{Notes on the text of the arithmetic}
\Banner{APPENDIX\quad /\quad 1}{Notes on the text of the arithmetic}
\noindent The Latin text stands as Boncompagni printed it. We compared the whole of it with the pictures of the manuscript. The notes list the places where the print misreads the manuscript, and the errors of the manuscript itself, with our proposals. \MsTag is the manuscript: its reading, or “the same” where it has what the print has.\par
\noindent Where the print misreads the manuscript, the English follows the manuscript. Where the manuscript has a wrong word, the English gives the word that was meant. Where it has a wrong number or a wrong kind of fraction, the English keeps it, and the note gives the right one.\par
\noindent The notes also give the numbers of the examples: the figures that the text announces are missing in the manuscript and in the print. The Munich copy of the print has remarks in pencil by an unnamed reader. Most of them give what the manuscript has, so this reader seems to have seen it. They are cited where they concern the same place. Pages and lines are those of the print.\par\medskip
\noindent{\sffamily\footnotesize\bfseries\color{Ink}\makebox[.055\linewidth][l]{No.}\makebox[.115\linewidth][l]{Print}The print, the manuscript, and the note\hfill Pages here}\par\vskip 4pt\Rule
\NRow{1}{p.~1, l.~5}{DIXIT algoritmi}{\MsHas{algorizmi}}{So also eleven lines below («Dixit algoritmi»). On p. 2 the print itself has «algorizmi». The form «Algoritmi», and with it the title «Algoritmi de numero Indorum», comes from the edition of 1857.}{\Go{ar-la-n1}{Latin \PageFor{ar-la-n1}}\\\Go{ar-en-n1}{Engl. \PageFor{ar-en-n1}}}
\NRow{2}{p.~1, l.~14}{collectione quoque ac dispersione}{}{Gathering together and separating: the Arabic pair al-jamʿ wa-l-tafrīq, addition and subtraction. Below, the text has \emph{colligere} and \emph{addere} for adding and \emph{minuere} for subtracting.}{\Go{ar-la-n2}{Latin \PageFor{ar-la-n2}}\\\Go{ar-en-n2}{Engl. \PageFor{ar-en-n2}}}
\NRow{3}{p.~1, note}{nelle linea 25}{}{Read «nella linea 25»: the article is plural before a singular noun.}{\Go{ar-la-n3}{Latin \PageFor{ar-la-n3}}}
\NRow{4}{p.~3, l.~6}{differentiis}{}{\emph{differentia}, “difference”, is this text's word for the place of a figure in a number; from p. 10 on it also has \emph{mansio}, here “position”.}{\Go{ar-la-n4}{Latin \PageFor{ar-la-n4}}\\\Go{ar-en-n4}{Engl. \PageFor{ar-en-n4}}}
\NRow{5}{p.~3, l.~28}{esset decenis}{\MsHas{decenus}}{The word is under a stain in the manuscript; its strokes fit «decenus», “a ten”, which a reader of this copy also wrote.}{\Go{ar-la-n5}{Latin \PageFor{ar-la-n5}}\\\Go{ar-en-n5}{Engl. \PageFor{ar-en-n5}}}
\NRow{6}{p.~4, l.~4}{caracter qui sic}{\MsHas{caracter qui sig\textsuperscript{c}}}{The short form of «significat», “signifies”. The print has «sic», “thus”, four times here and once on p. 5. A reader of this copy corrected it.}{\Go{ar-la-n6}{Latin \PageFor{ar-la-n6}}\\\Go{ar-en-n6}{Engl. \PageFor{ar-en-n6}}}
\NRow{7}{p.~4, l.~13}{.300.}{\MsHas{200}}{The print repeats the 300 of the next clause. A reader of this copy wrote 200 in the margin.}{\Go{ar-la-n7}{Latin \PageFor{ar-la-n7}}\\\Go{ar-en-n7}{Engl. \PageFor{ar-en-n7}}}
\NRow{8}{p.~4, l.~29}{.\textsc{ii}.}{\MsHas{11}}{The print took the two strokes of the figure 11 for the Roman numeral two.}{\Go{ar-la-n8}{Latin \PageFor{ar-la-n8}}\\\Go{ar-en-n8}{Engl. \PageFor{ar-en-n8}}}
\NRow{9}{p.~5, l.~2}{alius .numerus}{\MsHas{alius numerus}}{The point is superfluous.}{\Go{ar-la-n9}{Latin \PageFor{ar-la-n9}}}
\NRow{10}{p.~5, l.~12}{.335.}{\MsHas{325}}{The number of the example is 325. A reader of this copy wrote 325 in the margin.}{\Go{ar-la-n10}{Latin \PageFor{ar-la-n10}}\\\Go{ar-en-n10}{Engl. \PageFor{ar-en-n10}}}
\NRow{11}{p.~6, l.~11}{addensque}{\MsHas{adderesque}}{“and were to add”: the verb goes with «inuenisses» before it and «faceres» after it. For «remanet», two lines below, the manuscript has a short form of «remaneret».}{\Go{ar-la-n11}{Latin \PageFor{ar-la-n11}}\\\Go{ar-en-n11}{Engl. \PageFor{ar-en-n11}}}
\NRow{12}{p.~7, l.~11}{Quia super tres differentias \ldots{} residuum fuerit unum}{\MsSame}{«si», if, is missing; the next sentence has it: «Si uero remanserint duo».}{\Go{ar-la-n12}{Latin \PageFor{ar-la-n12}}\\\Go{ar-en-n12}{Engl. \PageFor{ar-en-n12}}}
\NRow{13}{p.~7, l.~18}{Due litere}{\MsSame}{Read «Que litere cum collegeris eas», “when you have collected these letters”. The initial was painted in later. The small letter beside it, which told the painter what to paint, looks like a q. «Due» is “two”.}{\Go{ar-la-n13}{Latin \PageFor{ar-la-n13}}\\\Go{ar-en-n13}{Engl. \PageFor{ar-en-n13}}}
\NRow{14}{p.~7, l.~19}{mille mille mille millium quinque uicibus}{\MsSame}{Read «mille mille mille mille millium», a thousand five times, as the text itself counts; one «mille» is missing.}{\Go{ar-la-n14}{Latin \PageFor{ar-la-n14}}\\\Go{ar-en-n14}{Engl. \PageFor{ar-en-n14}}}
\NRow{15}{p.~7, l.~28}{et octingenta sexaginta tres}{}{The number is 1 180 703 051 492 863, by our computation from the words. Its figure is missing in the manuscript and in the print.}{\Go{ar-la-n15}{Latin \PageFor{ar-la-n15}}\\\Go{ar-en-n15}{Engl. \PageFor{ar-en-n15}}}
\NRow{16}{p.~8, l.~23}{nichil in ceteris remanserit}{\MsHas{nichil remanserit}}{In the manuscript points stand under «in ceteris» and strike it out. The words belong to the next sentence.}{\Go{ar-la-n16}{Latin \PageFor{ar-la-n16}}\\\Go{ar-en-n16}{Engl. \PageFor{ar-en-n16}}}
\NRow{17}{p.~9, l.~20}{et hec est eorum figura}{}{The figure is missing: 6422 and, below it, 3211.}{\Go{ar-la-n17}{Latin \PageFor{ar-la-n17}}\\\Go{ar-en-n17}{Engl. \PageFor{ar-en-n17}}}
\NRow{18}{p.~10, l.~3}{sub alio hoc modo}{}{The figure is missing: 1144 and, below it, 144. The remainder is 1000.}{\Go{ar-la-n18}{Latin \PageFor{ar-la-n18}}\\\Go{ar-en-n18}{Engl. \PageFor{ar-en-n18}}}
\NRow{19}{p.~10, l.~20}{Etiam patefeci}{\MsSame}{Read «Et iam patefeci», “and I have already made plain”, as on p. 2.}{\Go{ar-la-n19}{Latin \PageFor{ar-la-n19}}\\\Go{ar-en-n19}{Engl. \PageFor{ar-en-n19}}}
\NRow{20}{p.~11, l.~7}{et hec est figura eorum}{}{The figure is missing: 2326 and, below it, 214, with its 4 below the 2 of the thousands.}{\Go{ar-la-n20}{Latin \PageFor{ar-la-n20}}\\\Go{ar-en-n20}{Engl. \PageFor{ar-en-n20}}}
\NRow{21}{p.~11, l.~10}{uel quod exierit}{\MsHas{\& quod exierit}}{The print writes out the sign \&, “and”, as «uel», “or”: here, twice more on this page, and four times in the reading of the large number on p. 7. On p. 15 («uel .\textsc{iiii}.») the manuscript has «uel» too, in the sense of “that is”.}{\Go{ar-la-n21}{Latin \PageFor{ar-la-n21}}\\\Go{ar-en-n21}{Engl. \PageFor{ar-en-n21}}}
\NRow{22}{p.~11, l.~11}{que succeditur}{\MsHas{que succedit}}{“which follows”. A reader of this copy marked the word.}{\Go{ar-la-n22}{Latin \PageFor{ar-la-n22}}\\\Go{ar-en-n22}{Engl. \PageFor{ar-en-n22}}}
\NRow{23}{p.~11, l.~18}{pur successiones}{\MsHas{per successiones}}{«pur» is a misprint.}{\Go{ar-la-n23}{Latin \PageFor{ar-la-n23}}\\\Go{ar-en-n23}{Engl. \PageFor{ar-en-n23}}}
\NRow{24}{p.~12, l.~14}{debebimus}{\MsHas{delebimus}}{“we shall delete”: the figure above is erased and the product written in its place. «debebimus» is “we shall owe”. A reader of this copy wrote «delebimus» in the margin.}{\Go{ar-la-n24}{Latin \PageFor{ar-la-n24}}\\\Go{ar-en-n24}{Engl. \PageFor{ar-en-n24}}}
\NRow{25}{p.~12, l.~20}{et hec est figura numeri}{}{The figure is missing: 497764.}{\Go{ar-la-n25}{Latin \PageFor{ar-la-n25}}\\\Go{ar-en-n25}{Engl. \PageFor{ar-en-n25}}}
\NRow{26}{p.~13, l.~4}{et proinde ex eo}{\MsHas{et proice ex eo}}{“and throw out of it”. «proinde», “accordingly”, leaves the clause without a verb. A reader of this copy wrote «proice» in the margin.}{\Go{ar-la-n26}{Latin \PageFor{ar-la-n26}}\\\Go{ar-en-n26}{Engl. \PageFor{ar-en-n26}}}
\NRow{27}{p.~13, l.~20}{plus 1 :}{\MsHas{plus .\textsc{i}.}}{«.\textsc{i}.» is the short form of \emph{id est}, “that is”. A reader of this copy wrote «idest» in the margin.}{\Go{ar-la-n27}{Latin \PageFor{ar-la-n27}}\\\Go{ar-en-n27}{Engl. \PageFor{ar-en-n27}}}
\NRow{28}{p.~13, l.~31}{ex inferiori numero qui diuiditur}{\MsSame}{Read «quo» for «qui», as a reader of this copy proposed in the margin: of the lower number, by which it is divided. The number that is divided is the upper one.}{\Go{ar-la-n28}{Latin \PageFor{ar-la-n28}}\\\Go{ar-en-n28}{Engl. \PageFor{ar-en-n28}}}
\NRow{29}{p.~14, l.~24}{ex eo numero quem diuidis \ldots{} minus illo quod diuidis}{\MsSame}{Read «super quem diuidis» and «super quod diuidis», by which you divide: the remainder is counted in parts named after the divisor, and is less than the divisor, as in the example on p. 16, 136 parts of 324.}{\Go{ar-la-n29}{Latin \PageFor{ar-la-n29}}\\\Go{ar-en-n29}{Engl. \PageFor{ar-en-n29}}}
\NRow{30}{p.~15, l.~1}{quadringinta milia}{\MsSame}{Read «quadraginta milia», forty thousand.}{\Go{ar-la-n30}{Latin \PageFor{ar-la-n30}}\\\Go{ar-en-n30}{Engl. \PageFor{ar-en-n30}}}
\NRow{31}{p.~15, l.~2}{uersus sinistram, et prima}{\MsHas{uersus sinistram .\textsc{iiii}.\textsuperscript{or} et prima}}{The print leaves out the four. A reader of this copy supplied it.}{\Go{ar-la-n31}{Latin \PageFor{ar-la-n31}}\\\Go{ar-en-n31}{Engl. \PageFor{ar-en-n31}}}
\NRow{32}{p.~15, l.~10}{in ea que succedit .\textsc{iiii}. idem .\textsc{iiii}.}{}{The figure is missing: 46468 and, below it, 324, with its 3 below the 4 of the ten thousands, its 2 below the 6 and its 4 below the 4 of the hundreds.}{\Go{ar-la-n32}{Latin \PageFor{ar-la-n32}}\\\Go{ar-en-n32}{Engl. \PageFor{ar-en-n32}}}
\NRow{33}{p.~15, l.~12}{insipientes}{\MsSame}{For «incipientes», “beginning”. «insipientes» would be “foolish”.}{\Go{ar-la-n33}{Latin \PageFor{ar-la-n33}}\\\Go{ar-en-n33}{Engl. \PageFor{ar-en-n33}}}
\NRow{34}{p.~15, l.~14}{quater unum}{\MsSame}{Read «quatuor», four: the one is written above the 4 of the hundreds. «quater» is “four times”.}{\Go{ar-la-n34}{Latin \PageFor{ar-la-n34}}\\\Go{ar-en-n34}{Engl. \PageFor{ar-en-n34}}}
\NRow{35}{p.~16, l.~11}{cxxviii.}{\MsSame}{Read «cxlviii.», 148: less 12 it leaves the 136 of the text.}{\Go{ar-la-n35}{Latin \PageFor{ar-la-n35}}\\\Go{ar-en-n35}{Engl. \PageFor{ar-en-n35}}}
\NRow{36}{p.~16, l.~14}{et hec figura eorum}{}{The figure is missing. The quotient is 143 and 136/324.}{\Go{ar-la-n36}{Latin \PageFor{ar-la-n36}}\\\Go{ar-en-n36}{Engl. \PageFor{ar-en-n36}}}
\NRow{37}{p.~16, l.~20}{eo quod sint plus .\textsc{viii}.}{\MsSame}{That nine is more than eight is not the reason. Nine is put below the 8 because it is more than the 1 in the last place, as the text says on p. 17.}{\Go{ar-la-n37}{Latin \PageFor{ar-la-n37}}\\\Go{ar-en-n37}{Engl. \PageFor{ar-en-n37}}}
\NRow{38}{p.~16, l.~23}{.\textsc{ix}. ix.}{\MsSame}{The numeral is written twice.}{\Go{ar-la-n38}{Latin \PageFor{ar-la-n38}}\\\Go{ar-en-n38}{Engl. \PageFor{ar-en-n38}}}
\NRow{39}{p.~16, l.~32}{qui erat eos (sic)}{\MsSame}{The «(sic)» is Boncompagni's. «ante», “before”, is missing; it is supplied in the English.}{\Go{ar-la-n39}{Latin \PageFor{ar-la-n39}}\\\Go{ar-en-n39}{Engl. \PageFor{ar-en-n39}}}
\NRow{40}{p.~17, l.~10}{et viii., et in tercia differentia}{\MsSame}{The second «et» is superfluous: eight in the third place.}{\Go{ar-la-n40}{Latin \PageFor{ar-la-n40}}\\\Go{ar-en-n40}{Engl. \PageFor{ar-en-n40}}}
\NRow{41}{p.~17, l.~12}{fuitque figura eorum ita}{}{The figures of this example are missing: 1800 with 9 below the 8, and the quotient, 200, above.}{\Go{ar-la-n41}{Latin \PageFor{ar-la-n41}}\\\Go{ar-en-n41}{Engl. \PageFor{ar-en-n41}}}
\NRow{42}{p.~17, l.~22}{de extractione radicum}{}{Nothing on the extraction of roots follows: the text breaks off in the multiplication of fractions.}{\Go{ar-la-n42}{Latin \PageFor{ar-la-n42}}\\\Go{ar-en-n42}{Engl. \PageFor{ar-en-n42}}}
\NRow{43}{p.~17, l.~26}{exitum partium}{}{\emph{exitus}, “outcome”: the Arabic makhraj, the word for the denominator of a fraction.}{\Go{ar-la-n43}{Latin \PageFor{ar-la-n43}}\\\Go{ar-en-n43}{Engl. \PageFor{ar-en-n43}}}
\NRow{44}{p.~18, l.~10}{secunda in secundis tercia; et tercia in terciis quarta; et quarta in quartis quarta}{\MsHas{\ldots{} et quarta in quartis quinta}}{The manuscript gives each time the next kind. That is right for minutes by minutes, by seconds, by thirds and by fourths, but not for two numbers of the same kind: seconds by seconds are fourths, thirds by thirds sixths, and fourths by fourths eighths.}{\Go{ar-la-n44}{Latin \PageFor{ar-la-n44}}\\\Go{ar-en-n44}{Engl. \PageFor{ar-en-n44}}}
\NRow{45}{p.~18, l.~11}{coniunctis}{\MsSame}{Read «coniungis», you join: the clause has an object and no other verb.}{\Go{ar-la-n45}{Latin \PageFor{ar-la-n45}}\\\Go{ar-en-n45}{Engl. \PageFor{ar-en-n45}}}
\NRow{46}{p.~18, l.~19}{omnia quoque lx.}{\MsSame}{Read «omnia queque .\textsc{lx}.», every sixty, as twice further down the page.}{\Go{ar-la-n46}{Latin \PageFor{ar-la-n46}}\\\Go{ar-en-n46}{Engl. \PageFor{ar-en-n46}}}
\NRow{47}{p.~18, l.~25}{in duo et dimidio}{\MsSame}{Read «in unum et dimidium», by one and a half: the working takes ninety minutes for each number, and the result is two and a quarter.}{\Go{ar-la-n47}{Latin \PageFor{ar-la-n47}}\\\Go{ar-en-n47}{Engl. \PageFor{ar-en-n47}}}
\NRow{48}{p.~18, l.~34}{xvi. minuta}{\MsHas{.\textsc{xv}. minuta}}{Fifteen minutes, a quarter of a degree.}{\Go{ar-la-n48}{Latin \PageFor{ar-la-n48}}\\\Go{ar-en-n48}{Engl. \PageFor{ar-en-n48}}}
\NRow{49}{p.~19, l.~5}{erunt .\textsc{x}.lv.}{\MsHas{erunt .\textsc{lxv}.}}{In both a small .\textsc{c}. stands above the numeral. The manuscript thus has 165, that is 120 and 45, and the text goes on with 165.}{\Go{ar-la-n49}{Latin \PageFor{ar-la-n49}}\\\Go{ar-en-n49}{Engl. \PageFor{ar-en-n49}}}
\NRow{50}{p.~19, l.~12}{.\textsc{xi}. milia quadringenta secunda}{\MsSame}{Read 11430 seconds, that is 11400 and 30. The product in the text, 1885950 thirds, is 11430 by 165.}{\Go{ar-la-n50}{Latin \PageFor{ar-la-n50}}\\\Go{ar-en-n50}{Engl. \PageFor{ar-en-n50}}}
\NRow{51}{p.~19, l.~31}{uel ergo peruenerint}{\MsHas{uel quo peruenerint}}{“or to where they come”. «ergo» is “therefore”.}{\Go{ar-la-n51}{Latin \PageFor{ar-la-n51}}\\\Go{ar-en-n51}{Engl. \PageFor{ar-en-n51}}}
\NRow{52}{p.~20, l.~1}{figurare}{\MsSame}{Read «figurauere», they figured: the clause has no other verb.}{\Go{ar-la-n52}{Latin \PageFor{ar-la-n52}}\\\Go{ar-en-n52}{Engl. \PageFor{ar-en-n52}}}
\NRow{53}{p.~20, l.~18}{xv. tercie}{}{\emph{tercie}, feminine: third parts of one. The sexagesimal thirds are \emph{tercia}, neuter.}{\Go{ar-la-n53}{Latin \PageFor{ar-la-n53}}\\\Go{ar-en-n53}{Engl. \PageFor{ar-en-n53}}}
\NRow{54}{p.~20, l.~23}{per minuta per minuta}{\MsSame}{The words are written twice.}{\Go{ar-la-n54}{Latin \PageFor{ar-la-n54}}\\\Go{ar-en-n54}{Engl. \PageFor{ar-en-n54}}}
\NRow{55}{p.~20, l.~32}{duo secunda}{\MsSame}{Read «duo minuta», two minutes: 600 by 300 is two after one multiplication by sixty. The proof on p. 21 also asks for minutes.}{\Go{ar-la-n55}{Latin \PageFor{ar-la-n55}}\\\Go{ar-en-n55}{Engl. \PageFor{ar-en-n55}}}
\NRow{56}{p.~21, l.~1}{secunda; duo secunda; duo secunda}{\MsSame}{Read «minuta», here and twice in the proof below: two minutes by five minutes are ten seconds.}{\Go{ar-la-n56}{Latin \PageFor{ar-la-n56}}\\\Go{ar-en-n56}{Engl. \PageFor{ar-en-n56}}}
\NRow{57}{p.~21, l.~27}{.\textsc{xl}. quoque .\textsc{vi}. secunda}{\MsHas{.\textsc{xl}. quoque .\textsc{v}.}}{In the manuscript a point stands under the last stroke of «.\textsc{vi}.» and strikes it out: forty-five, as in the next sentence («.\textsc{xlv}.»).}{\Go{ar-la-n57}{Latin \PageFor{ar-la-n57}}\\\Go{ar-en-n57}{Engl. \PageFor{ar-en-n57}}}
\NRow{58}{p.~21, l.~33}{et hec est figura eorum}{}{The figure is missing: 12, 30, 45, 0 and 50, one below the other.}{\Go{ar-la-n58}{Latin \PageFor{ar-la-n58}}\\\Go{ar-en-n58}{Engl. \PageFor{ar-en-n58}}}
\NRow{59}{p.~22, l.~6}{inuenire fractiones}{\MsSame}{Read «minuere», to subtract: the rule that follows subtracts, as the one before it adds. «inuenire» is “to find”.}{\Go{ar-la-n59}{Latin \PageFor{ar-la-n59}}\\\Go{ar-en-n59}{Engl. \PageFor{ar-en-n59}}}
\NRow{60}{p.~22, l.~9}{minus eo quod uolueris, minue ex ea}{\MsHas{minus eo quod uolueris minuere ex ea}}{“less than what you wish to subtract from it”. In the next clause the manuscript has «minuere» once more, where the print has the form that is needed, «minue».}{\Go{ar-la-n60}{Latin \PageFor{ar-la-n60}}\\\Go{ar-en-n60}{Engl. \PageFor{ar-en-n60}}}
\NRow{61}{p.~22, l.~20}{Et cum duplare}{\MsSame}{«uolueris», you wish, is missing; the other rules begin «Cum uolueris».}{\Go{ar-la-n61}{Latin \PageFor{ar-la-n61}}\\\Go{ar-en-n61}{Engl. \PageFor{ar-en-n61}}}
\NRow{62}{p.~22, l.~22}{aliud plus}{\MsHas{a\textsuperscript{i}d plus}}{The short form stands for «aliquid», “something”: so the print itself writes it out on p. 6 («aliquid ex numero»). The same holds on p. 20 («uel aliud quod sit») and p. 23 («Quod si aliud diuisum fuerit»). «aliud» is “something else”.}{\Go{ar-la-n62}{Latin \PageFor{ar-la-n62}}\\\Go{ar-en-n62}{Engl. \PageFor{ar-en-n62}}}
\NRow{63}{p.~22, l.~24}{a differentia que est supra ipsam}{\MsSame}{Read «ad differentiam», to the place above it.}{\Go{ar-la-n63}{Latin \PageFor{ar-la-n63}}\\\Go{ar-en-n63}{Engl. \PageFor{ar-en-n63}}}
\NRow{64}{p.~23, l.~3}{uerte eos .\textsc{ii}. secunda}{\MsSame}{Read «in secunda», “into seconds”. The manuscript has two strokes, for the print a Roman numeral two.}{\Go{ar-la-n64}{Latin \PageFor{ar-la-n64}}\\\Go{ar-en-n64}{Engl. \PageFor{ar-en-n64}}}
\NRow{65}{p.~23, l.~18}{et .\textsc{lx}. tribus partibus}{\MsHas{ex .\textsc{lx}. tribus partibus}}{“of”: twelve parts of sixty-three.}{\Go{ar-la-n65}{Latin \PageFor{ar-la-n65}}\\\Go{ar-en-n65}{Engl. \PageFor{ar-en-n65}}}
\NRow{66}{p.~23, l.~20}{idest .\textsc{viii}.}{\MsHas{in .\textsc{viii}.}}{“by eight”: eight and three elevenths is the second number of the multiplication. «idest» is “that is”.}{\Go{ar-la-n66}{Latin \PageFor{ar-la-n66}}\\\Go{ar-en-n66}{Engl. \PageFor{ar-en-n66}}}
\NRow{67}{p.~23, note}{dicque constitues .\textsc{viii}.}{\MsHas{Sicque constitues .\textsc{viii}.}}{These words stand alone at the foot of the manuscript’s last page. They are a catchword: with them began the next leaves, which are lost. The top stroke of the S is faded, so that it looks like a d. The library reads «Sicque» too.}{\Go{ar-la-n67}{Latin \PageFor{ar-la-n67}}\\\Go{ar-en-n67}{Engl. \PageFor{ar-en-n67}}}

\Subhead{Smaller differences between the print and the manuscript}
\noindent These hardly touch the sense. The English follows the manuscript.\par\smallskip
{\footnotesize\setlength{\tabcolsep}{0pt}\noindent\begin{tabular*}{\linewidth}{@{}p{.115\linewidth}p{.19\linewidth}p{.185\linewidth}@{\hspace{.02\linewidth}}p{.115\linewidth}p{.19\linewidth}p{.185\linewidth}@{}}
 & \sffamily\bfseries Print & \sffamily\bfseries Manuscript & & \sffamily\bfseries Print & \sffamily\bfseries Manuscript\\[2pt]
p.~1, l.~11 & \LA{abreuiationis} & \LA{adbreuiationis} & p.~9, l.~14 & \LA{dextera, scilicet} & \LA{dextris} \\
p.~1, l.~15 & \LA{dispersione} & \LA{disspersione} & p.~12, l.~13 & \LA{perduxerit} & \LA{produxerit} \\
p.~1, l.~24 & \LA{potuerit inueniri} & \LA{poterit inueniri} & p.~13, l.~6 & \LA{erunt (twice)} & \LA{erit} \\
p.~4, l.~15 & \LA{nongenta. Hac} & \LA{nongentos. hanc} & p.~13, l.~9 & \LA{fuit} & \LA{fuerit} \\
p.~5, l.~7 & \LA{in secunda, eundo} & \LA{et in secunda eundo} & p.~13, l.~25 & \LA{quem inde} & \LA{quem cum} \\
p.~6, l.~8 & \LA{ubi iunges} & \LA{ibi iunges} & p.~15, l.~17 & \LA{minuemus eum} & \LA{et minuemus eum} \\
p.~6, l.~9 & \LA{in quarta} & \LA{in quartam} & p.~16, l.~22 & \LA{inueniesque} & \LA{inueniensque} \\
p.~6, l.~27 & \LA{deceno (sic)} & \LA{decenos} & p.~17, l.~5 & \LA{residuum fuit} & \LA{residuum fuerit} \\
p.~8, l.~5 & \LA{addes scilicet} & \LA{addere scilicet} & p.~17, l.~15 & \LA{et remanserunt} & \LA{remanserunt} \\
p.~8, l.~17 & \LA{qui occupet ea} & \LA{qui occupet eam} & p.~18, l.~27 & \LA{quem uis} & \LA{qua uis} \\
p.~8, l.~31 & \LA{illo superiori} & \LA{illa superiori} &  & &  \\

\end{tabular*}\par}
\clearpage
\Drop{corrections}{0}{Corrections to the prints}
\Banner{APPENDIX\quad /\quad 2}{Corrections to the prints}
\noindent The texts follow the prints. The places below are errors of the prints or of the manuscripts behind them; the corrected reading stands in the text. The page numbers are those of the prints and lead there. Turned and broken letters that nobody could misread are corrected without mention.\par
\Subhead{Rosen's \emph{Algebra}, 1831}
{\small\MRow{\Go{ro-en-13}{13}}{to explain this a quadrate}{to explain this is a quadrate}
\MRow{\Go{ro-en-16}{16}}{paralellogram}{parallelogram}
\MRow{\Go{ro-en-23}{23}}{multipled (twice)}{multiplied}
\MRow{\Go{ro-en-37}{37}}{which much be equal}{which must be equal}
\MRow{\Go{ro-en-45}{45}}{a hundred and a square less ten things}{… less twenty things}
\MRow{\Go{ro-en-52}{52}}{muliply}{multiply}
\MRow{\Go{ro-en-52}{52}}{five and one-fourth by ten less two squares}{… by ten less two things}
\MRow{\Go{ro-en-56}{56}}{fifty dirhems.”†}{fifty dirhems.”*}
\MRow{\Go{ro-en-63}{63}}{half a dirhem on account of the half dirhem}{half a thing on account of the half thing}
\MRow{\Go{ro-en-137}{137}}{(a marriage settlement of one hundred dirhems}{(a marriage settlement of) one hundred dirhems}
\MRow{\Go{ro-en-145}{145}}{nine twenty-fifths of eight hundred}{nine twenty-fifths of three hundred}
\MRow{\Go{ro-en-159}{159}}{This gives one hundred and sixty-four dirhems}{This gives two hundred and sixty-four dirhems}
\MRow{\Go{ro-en-162}{162}}{occount}{account}
\MRow{\Go{ro-en-162}{162}}{as much as thirty-one parts}{as much as ten thirty-one parts}
\MRow{\Go{ro-en-166}{166}}{four hundred things, equal to}{four hundred dirhems, equal to}
\MRow{\Go{ro-en-176}{176}}{(viz. the divine bounty, taking … for … . The}{(viz. the divine bounty, taking … for …). The}
\MRow{\Go{ro-en-191}{191}}{Page 8, lime 17}{Page 8, line 17}
\MRow{\Go{ro-en-192}{192}}{sed tamem obscurius}{sed tamen obscurius}
\MRow{\Go{ro-en-194}{194}}{ejus, es insuper 4}{ejus, et insuper 4}
\MRow{\Go{ro-en-194}{194}}{plus altero, el illi qui}{plus altero, et illi qui}
\MRow{\Go{ro-en-197}{197}}{almost unncessary}{almost unnecessary}
\MRow{\Go{ro-en-207}{207}}{\AR{علي هذهب الشافعي}}{\AR{علي مذهب الشافعي}}
\MRow{\Go{ro-en-207}{207}}{\AR{وهو ربع لالجارية}}{\AR{وهو ربع الجارية}}
\MRow{\Go{ro-en-207}{207}}{A.H. 80 (A.D. 690)}{A.H. 80 (A.D. 699)}
}
\noindent The equations of Rosen's notes were computed again. These places are corrected in the notes, or are to be read as said here.\par\smallskip
{\small\par\noindent\hangindent=12mm\hangafter=1\hbox to 12mm{\Go{ro-en-8}{8}\hfil}The 0 of the first 10 did not print.\par\vskip 1.5pt
\par\noindent\hangindent=12mm\hangafter=1\hbox to 12mm{\Go{ro-en-12}{12}\hfil}The print has $x^2$ for $x$ at the head of the first line of the solution, and $1\tfrac14$ for $1\tfrac12$ under the root of the second.\par\vskip 1.5pt
\par\noindent\hangindent=12mm\hangafter=1\hbox to 12mm{\Go{ro-en-26}{26}\hfil}The $x$ of $\tfrac{x}{4}$ did not print.\par\vskip 1.5pt
\par\noindent\hangindent=12mm\hangafter=1\hbox to 12mm{\Go{ro-en-43}{43}\hfil}The print has $100-22x+2x^2$ in the third line.\par\vskip 1.5pt
\par\noindent\hangindent=12mm\hangafter=1\hbox to 12mm{\Go{ro-en-48}{48}\hfil}The equation gives $mr+n-r+1$ in both denominators.\par\vskip 1.5pt
\par\noindent\hangindent=12mm\hangafter=1\hbox to 12mm{\Go{ro-en-52}{52}\hfil}In the last line the print has $\tfrac{30}{196}\times\tfrac{x}{7}$.\par\vskip 1.5pt
\par\noindent\hangindent=12mm\hangafter=1\hbox to 12mm{\Go{ro-en-58}{58}\hfil}The first line has $-$ in the print where the text and the next line have the product.\par\vskip 1.5pt
\par\noindent\hangindent=12mm\hangafter=1\hbox to 12mm{\Go{ro-en-60}{60}\hfil}In the last line but one the print has $-x$ for $=x$.\par\vskip 1.5pt
\par\noindent\hangindent=12mm\hangafter=1\hbox to 12mm{\Go{ro-en-81}{81}\hfil}The print has a sign of the root before 169 in the first line, and 163 for 169 in the second.\par\vskip 1.5pt
\par\noindent\hangindent=12mm\hangafter=1\hbox to 12mm{\Go{ro-en-86}{86}\hfil}The print has $1+x-3x$ for $10+x=3x$.\par\vskip 1.5pt
\par\noindent\hangindent=12mm\hangafter=1\hbox to 12mm{\Go{ro-en-94}{94}\hfil}The denominator 964080 is the author's (see p. 95), $103\times9360$; the products here have the denominator $13\times9360=121680$.\par\vskip 1.5pt
\par\noindent\hangindent=12mm\hangafter=1\hbox to 12mm{\Go{ro-en-98}{98}\hfil}The print has $\tfrac47$ for $\tfrac4{21}$; the $\tfrac4{21}$ of the residue are $\tfrac47$ of a son's share, as the third line below has it.\par\vskip 1.5pt
\par\noindent\hangindent=12mm\hangafter=1\hbox to 12mm{\Go{ro-en-101}{101}\hfil}The $v$ of $[1-3v]$ in the second line is wanting in the print.\par\vskip 1.5pt
\par\noindent\hangindent=12mm\hangafter=1\hbox to 12mm{\Go{ro-en-105}{105}\hfil}The print has $\tfrac23\times\tfrac13$ for $\tfrac23+\tfrac13$ in the second line.\par\vskip 1.5pt
\par\noindent\hangindent=12mm\hangafter=1\hbox to 12mm{\Go{ro-en-106}{106}\hfil}The $v$ before $=\tfrac{188}{1603}$ is wanting in the print.\par\vskip 1.5pt
\par\noindent\hangindent=12mm\hangafter=1\hbox to 12mm{\Go{ro-en-110}{110}\hfil}The 5 of $10\times5$ did not print.\par\vskip 1.5pt
\par\noindent\hangindent=12mm\hangafter=1\hbox to 12mm{\Go{ro-en-111}{111}\hfil}The sign of equality is wanting in the print in the eighth line, and the tenth has $\tfrac{134}{5}a$ for $\tfrac{134}{5}v$.\par\vskip 1.5pt
\par\noindent\hangindent=12mm\hangafter=1\hbox to 12mm{\Go{ro-en-113}{113}\hfil}The $v$ before $=\tfrac{51}{448}$ is wanting in the print.\par\vskip 1.5pt
\par\noindent\hangindent=12mm\hangafter=1\hbox to 12mm{\Go{ro-en-131}{131}\hfil}The print has $x=\tfrac{29}{276}$, which is the whole of what the strangers receive, $1-\tfrac{247}{276}$.\par\vskip 1.5pt
\par\noindent\hangindent=12mm\hangafter=1\hbox to 12mm{\Go{ro-en-143}{143}\hfil}The print has $-7\mu$ in the last sum, $\mu+2x$.\par\vskip 1.5pt
\par\noindent\hangindent=12mm\hangafter=1\hbox to 12mm{\Go{ro-en-152}{152}\hfil}The print has “The mother receives, inclusive of the debt”, and a bracket too many in the line after it.\par\vskip 1.5pt
\par\noindent\hangindent=12mm\hangafter=1\hbox to 12mm{\Go{ro-en-154}{154}\hfil}The print has “Mother's, with $\mu$” for “Master's, with $\mu$”.\par\vskip 1.5pt
\par\noindent\hangindent=12mm\hangafter=1\hbox to 12mm{\Go{ro-en-156}{156}\hfil}The print has $2\alpha+6a+4\delta$ in the last line; the value is the same, since here $\alpha=a=300$.\par\vskip 1.5pt
\par\noindent\hangindent=12mm\hangafter=1\hbox to 12mm{\Go{ro-en-165}{165}\hfil}The print has $3x+a$ in the denominator.\par\vskip 1.5pt
}
\noindent On p.~183 the year of Baha-eddin's death, A.H.\ 1031, is given as 1575; it corresponds to 1621–1622 of our era. The print is left as it is.\par
\Subhead{Rosen's Arabic text, 1831}\noindent After the last page of the Arabic Rosen gives a list of errors of the print. All of them are corrected in the text:\par\smallskip
\begin{multicols}{2}\small\raggedright\parskip=0pt \MisA{24}{والمالين}{والمال والمالين}
\MisA{25}{وتحق}{وتخفّ}
\MisA{25}{والاخر}{في الاخر}
\MisA{31}{وعشرة}{وعشرين}
\MisA{35}{شعير}{شعيرا}
\MisA{41}{تصنيف}{تنصيف}
\MisA{42}{مثل}{مثلي}
\MisA{69}{خمسان وربعة}{خمساه وربعه}
\MisA{72}{وبثلثي}{وبثلث}
\MisA{73}{وثلثي}{وثلث}
\MisA{73}{تقيم}{ان تقيم}
\MisA{75}{من سهم فزده}{من ثلثين جزءا من سهم فزد}
\MisA{81}{خمس}{خمسي}
\MisA{87}{الانصبا اربعة}{اربعة}
\MisA{90}{وثلثي}{وثلثة}
\MisA{90}{هو}{وهو}
\MisA{91}{ثلثه}{ثلثة}
\MisA{92}{من مال}{من مايتين واربعين سهما من مال}
\MisA{94}{فخذ}{فتجد}
\MisA{99}{فثلثي}{بثلثي}
\MisA{100}{وصيتك}{وصيتها}
\MisA{100}{الا شيء}{الا شيئا}
\MisA{100}{ونصف}{ونصفا}
\MisA{102}{عبد}{عبدا}
\MisA{108}{مثلا}{مثلي}
\MisA{111}{مايتي}{مايتا}
\MisA{112}{وثلثا}{وثلث}
\MisA{116}{وشيء}{فالشيء}
\end{multicols}
\noindent These misprints are corrected too:\par\smallskip
\begin{multicols}{2}\small\raggedright\parskip=0pt \MisA{6}{احدمها}{احدهما}
\MisA{9}{ج ط}{ح ط}
\MisA{16}{وثممانون}{وثمانون}
\MisA{20}{تساع}{اتساع}
\MisA{22}{بر}{بز}
\MisA{23}{رد}{زد}
\MisA{23}{رب}{زب}
\MisA{29}{فخد}{فخذ}
\MisA{35}{جدر}{جذر}
\MisA{35}{اقفرة}{اقفزة}
\MisA{40}{ثلثة وثلثة}{ثلثه وثلثة}
\MisA{45}{بيتهما}{بينهما}
\MisA{61}{خوفها}{جوفها}
\MisA{63}{خوفها}{جوفها}
\MisA{71}{نصيبة}{نصيبه}
\MisA{72}{القريضة}{الفريضة}
\MisA{81}{وثمنون}{وثمانون}
\MisA{90}{تخزج}{تخرج}
\MisA{94}{بتكلة}{بتكملة}
\MisA{95}{وثلث سهم}{وثلثا سهم}
\MisA{95}{منه خمسة}{منه خمسه}
\MisA{95}{عل}{علي}
\MisA{98}{ولتكمله}{والتكملة}
\MisA{99}{المسئله}{المسئلة}
\MisA{101}{خط}{حظ}
\MisA{102}{خط}{حظ}
\MisA{106}{التين}{اللتين}
\MisA{108}{سيئين}{شيئين}
\MisA{113}{وتخطه}{وتحطه}
\MisA{114}{الوصبة}{الوصية}
\MisA{118}{فوصيتة}{فوصيته}
\MisA{122}{اثني وعشرين}{اثنين وعشرين}
\end{multicols}
\noindent Kept as printed, because they return: \AR{فصل} for \AR{فضل}, the difference; \AR{حاصة} for \AR{خاصة}; and \AR{فتخذها}, where \AR{فتاخذها} or \AR{فتجدها} is meant, you take it or you find it. On p.~\Go{ro-ar-106}{106} the words \AR{غير شيء}, “less one thing”, are missing after \AR{سبعماية درهم}; Rosen's translation has them. The spelling is that of the print: no hamza at the beginning of a word, \AR{ي} with its dots at the end of \AR{علي} and \AR{الي}, and forms such as \AR{ثلثة} and \AR{ماية}. Where the print parts a word or runs two words together, this is put right without mention. A star is the full stop of the print, and a line above words marks the head of a problem or of its computation, as it does there; above single letters it marks the points of a figure.\par

\Subhead{Gerard of Cremona's Latin, in the print of 1838}
\noindent The medieval spelling is kept, with the varying forms that Libri keeps (\emph{triginta} and \emph{trigenta}, \emph{viginti} and \emph{vigenti}). Words in angle brackets \ensuremath{\langle\ \rangle} are supplied, after the reckoning or after the Arabic. Joined words such as \emph{etalmuchabale} are separated without a remark.\par\smallskip
{\small\MRow{\Go{ge-la-255}{255}}{quattuur}{quattuor}
\MRow{\Go{ge-la-255}{255}}{quadraginta}{quadringenta}
\MRow{\Go{ge-la-257}{257}}{mediatem}{medietatem}
\MRow{\Go{ge-la-258}{258}}{equuantur}{equantur}
\MRow{\Go{ge-la-258}{258}}{eqantur}{equantur}
\MRow{\Go{ge-la-258}{258}}{que erant unus}{que erunt unus}
\MRow{\Go{ge-la-262}{262}}{Sic. h}{Sic h}
\MRow{\Go{ge-la-262}{262}}{Sic. k. a}{Sic k. t}
\MRow{\Go{ge-la-262}{262}}{ex superficiei}{ex superficie}
\MRow{\Go{ge-la-264}{264}}{quadrate superficie unum}{quadrate superficiei unum}
\MRow{\Go{ge-la-264}{264}}{equal}{equales}
\MRow{\Go{ge-la-265}{265}}{alie sunt in}{alie in}
\MRow{\Go{ge-la-265}{265}}{refferam}{referam}
\MRow{\Go{ge-la-267}{267}}{rem addite in}{rem additam in}
\MRow{\Go{ge-la-268}{268}}{quem}{quia}
\MRow{\Go{ge-la-269}{269}}{ducentotum}{ducentorum}
\MRow{\Go{ge-la-270}{270}}{est aggrega}{et aggrega}
\MRow{\Go{ge-la-270}{270}}{et duo}{et ⟨erunt⟩ duo}
\MRow{\Go{ge-la-270}{270}}{unus est semis}{unus et semis}
\MRow{\Go{ge-la-271}{271}}{incentorum}{ducentorum}
\MRow{\Go{ge-la-272}{272}}{n obis}{nobis}
\MRow{\Go{ge-la-272}{272}}{est a. b}{est a b}
\MRow{\Go{ge-la-273}{273}}{puncto d. b}{puncto b}
\MRow{\Go{ge-la-274}{274}}{tibi census, fiet}{tibi census ⟨diminutus⟩, fiet}
\MRow{\Go{ge-la-276}{276}}{quintas centum}{quintam centum}
\MRow{\Go{ge-la-276}{276}}{Et ipse equantur}{Et ipsa equantur}
\MRow{\Go{ge-la-277}{277}}{quarte radices}{quarte radicis}
\MRow{\Go{ge-la-279}{279}}{equales, censui. Appone ergo per eas centum}{equales centum. Oppone ergo per eas}
\MRow{\Go{ge-la-279}{279}}{decem excepta re per}{decem res per}
\MRow{\Go{ge-la-279}{279}}{rebus, que}{rebus, ⟨et remanent centum exceptis viginti rebus⟩ que}
\MRow{\Go{ge-la-280}{280}}{censum suum}{censum unum}
\MRow{\Go{ge-la-281}{281}}{Rebus ergo}{Reduc ergo}
\MRow{\Go{ge-la-281}{281}}{autem eam scivisti}{autem jam scivisti}
\MRow{\Go{ge-la-281}{281}}{medietate radicem}{medietate radicum}
\MRow{\Go{ge-la-281}{281}}{est quinta}{est ⟨quinta et⟩ quinta}
\MRow{\Go{ge-la-281}{281}}{et quinta quinte}{et quintam quinte}
\MRow{\Go{ge-la-281}{281}}{quarumlibet duorum rerum}{quarumlibet duarum rerum}
\MRow{\Go{ge-la-282}{282}}{perveniet quinquaginta et}{perveniet quingenti et}
\MRow{\Go{ge-la-282}{282}}{medietate radicem}{medietate radicum}
\MRow{\Go{ge-la-283}{283}}{dicas decem : excepta}{dicas : decem excepta}
\MRow{\Go{ge-la-284}{284}}{quattuor radices, fiunt}{quattuor radices ⟨in quinque radices⟩, fiunt}
\MRow{\Go{ge-la-286}{286}}{dicas census : et}{dicas : census et}
\MRow{\Go{ge-la-286}{286}}{quantitem}{quantitatem}
\MRow{\Go{ge-la-286}{286}}{quod et inter}{quod est inter}
\MRow{\Go{ge-la-286}{286}}{perveniet ego census}{perveniet ergo census}
\MRow{\Go{ge-la-286}{286}}{Appone ergo}{Oppone ergo}
\MRow{\Go{ge-la-287}{287}}{dragmas et numerus}{dragmas est numerus}
\MRow{\Go{ge-la-287}{287}}{numerus appreciati}{numerus appretiati}
\MRow{\Go{ge-la-287}{287}}{per quartum}{per quantum}
\MRow{\Go{ge-la-288}{288}}{perveuiet}{perveniet}
\MRow{\Go{ge-la-288}{288}}{apppretiati et}{appretiati et}
\MRow{\Go{ge-la-288}{288}}{est appretiatum. Et}{est pretium. Et}
\MRow{\Go{ge-la-288}{288}}{secundum}{⟨est decem secundum positionem opponitur numero pretii⟩ secundum}
\MRow{\Go{ge-la-289}{289}}{illud dragme}{illud ⟨due⟩ dragme}
\MRow{\Go{ge-la-289}{289}}{excepta in}{excepta ⟨re⟩ in}
\MRow{\Go{ge-la-290}{290}}{quadringinta et et}{quadringente et quinquaginta et}
\MRow{\Go{ge-la-290}{290}}{qua est}{que est}
\MRow{\Go{ge-la-290}{290}}{si est}{sic est}
\MRow{\Go{ge-la-292}{292}}{census et quattuor}{census est quattuor}
\MRow{\Go{ge-la-292}{292}}{ipse et census}{ipse est census}
\MRow{\Go{ge-la-292}{292}}{dragmas tertiam}{dragmas ⟨in⟩ tertiam}
\MRow{\Go{ge-la-292}{292}}{quinquaginta dragmas}{quinquaginta dragmis}
\MRow{\Go{ge-la-293}{293}}{et tertiam que}{et tertia que}
\MRow{\Go{ge-la-294}{294}}{dragmas tres in}{dragmas in}
\MRow{\Go{ge-la-294}{294}}{viginti dragme et per una}{viginti ⟨tres⟩ dragme et ⟨pars⟩ una}
\MRow{\Go{ge-la-294}{294}}{partes vigesimas quintas radicis}{partes vigesime quinte radicis}
\MRow{\Go{ge-la-294}{294}}{et quadraginte et quadringinta quattuor}{et quadringente et quadraginta quattuor}
\MRow{\Go{ge-la-294}{294}}{vigesime et quinte}{vigesime quinte}
\MRow{\Go{ge-la-295}{295}}{que equantur medietati}{que equatur medietati}
\MRow{\Go{ge-la-295}{295}}{et multiplicavi censum in radicem suam (twice)}{once}
\MRow{\Go{ge-la-295}{295}}{deinde multiplica residuum}{deinde multiplicavi residuum}
\MRow{\Go{ge-la-295}{295}}{radix et}{radix ⟨est dragma et due tertie⟩ et}
\MRow{\Go{ge-la-296}{296}}{redit census}{reddit census}
\MRow{\Go{ge-la-296}{296}}{est dragmam et}{est dragma et}
\MRow{\Go{ge-la-296}{296}}{dragme unias}{dragme unius}
\MRow{\Go{ge-la-296}{296}}{Projice ita censum}{Projice itaque censum}}
\Subhead{Ruska's treatise, 1917}
{\small\MRow{\Go{rk-de-5}{5}}{Musā (heading)}{Mūsā}
\MRow{\Go{rk-de-23}{23}}{infortunately}{unfortunately}
\MRow{\Go{rk-de-25}{25}}{neunundzwanzig Dirhem}{neununddreißig Dirhem}
\MRow{\Go{rk-de-28}{28}}{or, on short, Algebra}{or, in short, Algebra}
\MRow{\Go{rk-de-30}{30}}{un libre élémentaire}{un livre élémentaire}
\MRow{\Go{rk-de-35}{35}}{\Gr{ῥίζα}}{\Gr{ῥίζη} \emph{(Ruska’s own correction, p. 124)}}
\MRow{\Go{rk-de-41}{41}}{\RtoL{\Wd{HE}{חק}}}{\RtoL{\Wd{HE}{תק}} \emph{(Ruska’s own correction)}}
\MRow{\Go{rk-de-42}{42}}{\mbox{\AR{ق ر ش ط}}}{\mbox{\AR{ق ر ش ت}} \emph{(Ruska’s own correction)}}
\MRow{\Go{rk-de-47}{47}}{\emph{ḥiṣāb} (note)}{\emph{ḥisāb}}
\MRow{\Go{rk-de-51}{51}}{fourty-one}{forty-one}
\MRow{\Go{rk-de-53}{53}}{mit 4/3 eines Ant.}{mit 3/4 eines Ant.}
\MRow{\Go{rk-de-54}{54}}{\emph{ḫamīš} (note); a second mark ¹ without a note}{\emph{ḫamīs}; the mark is left out}
\MRow{\Go{rk-de-57}{57}}{sett-off (note)}{set-off}
\MRow{\Go{rk-de-64}{64}}{\AR{فى ثلثة}}{\AR{فى ثلثه}}
\MRow{\Go{rk-de-65}{65}}{\emph{mu.ābalah}, a letter missing}{\emph{muḳābalah} \emph{(Ruska’s own correction)}}
\MRow{\Go{rk-de-65}{65}}{ein Dirhem und sieben Achtel}{ein Dirhem und sieben Neuntel}
\MRow{\Go{rk-de-66}{66}}{\AR{تصنيف}, \AR{التصنيف}}{\AR{تنصيف}, \AR{التنصيف}}
\MRow{\Go{rk-de-73}{73}}{a closing quotation mark without an opening one}{the opening mark is added}
\MRow{\Go{rk-de-74}{74}}{.DCCC., twice}{.DCCCC., as in the Latin print of 1857}
\MRow{\Go{rk-de-75}{75}}{\AR{فالمشقة}}{\AR{فالمشتقة}}
\MRow{\Go{rk-de-79}{79}}{\AR{منها اجاد}}{\AR{منها احاد}}
\MRow{\Go{rk-de-97}{97}}{und quantity and sum}{and quantity and sum}
\MRow{\Go{rk-de-100}{100}}{die unbekannte ist gewertete Zahl}{ist die unbekannte gewertete Zahl}
\MRow{\Go{rk-de-101}{101}}{Wiedergabe. ja}{Wiedergabe, ja}
\MRow{\Go{rk-de-102}{102}}{fünf Pfund und drei Dirhem}{fünf Pfund um drei Dirhem}
\MRow{\Go{rk-de-106}{106}}{mehr ist als die Hälfte des Bogens}{mehr ist als die Hälfte der Sehne}
\MRow{\Go{rk-de-106}{106}}{wenn der Kreis weniger ist}{wenn der Bogen weniger ist}
\MRow{\Go{rk-de-106}{106}}{\emph{ḥaʿda}}{\emph{baʿda}}
\MRow{\Go{rk-de-110}{110}}{\AR{فقياسة}}{\AR{فقياسه}}
\MRow{\Go{rk-de-111}{111}}{Musā}{Mūsā}
\MRow{\Go{rk-de-115}{115}}{Arabische Urkunden 97 ff. (index)}{Arabische Urkunden 37 ff.}
\MRow{\Go{rk-de-115}{121}}{two nations (index)}{two notions}
\MRow{\Go{rk-de-122}{124}}{Schanz 73 (index)}{Schanz 93}
}
\noindent Kept as printed: on p.~45 the letters for 37045 stand from right to left in the order 3, 70, 4, 5, those for 50086 from left to right in the order 500, 8, 6.\par
\Subhead{Suter's edition of the tables, 1914}
\noindent Lines (l.) are counted from the top of the printed page, headings included. Many of the wrong figures were found by computing the tables again.\par\smallskip
\begin{multicols}{2}\footnotesize\raggedright\parskip=1pt
\MisP{\Go{zi-de-XIV}{p.~XIV}, l.~37:}{Zuzätze}{Zusätze}
\MisP{\Go{zi-de-XXI}{p.~XXI}, l.~6:}{bestimmen}{bestimmten}
\MisP{\Go{zi-de-XXI}{p.~XXI}, l.~41:}{griechiche}{griechische}
\MisP{\Go{zi-la-3}{p.~3}, n.~10:}{ct N}{et N}
\MisP{\Go{zi-la-3}{p.~3}, n.~10:}{secundum librum hea (canonum N)}{secundum kiteb hea (librum canonum N)}
\MisP{\Go{zi-la-16}{p.~16}, l.~5:}{35 tertiis}{36 tertiis}
\MisP{\Go{zi-la-16}{p.~16}, l.~13:}{appararitione}{apparitione}
\MisP{\Go{zi-la-17}{p.~17}, n.~4:}{CO, alius planus alius diminutus N}{CO, \emph{sed supra} planum \emph{scrips.} C elmustewi, \emph{supra} diminutum elmaruz, alius planus alius diminutus N}
\MisP{\Go{zi-la-22}{p.~22}, n.~11:}{differentia corum considerata}{differentia eorum considerata}
\MisP{\Go{zi-la-26}{p.~26}, l.~21:}{tabulum}{tabulam}
\MisP{\Go{zi-la-31}{p.~31}, l.~15:}{caput trigoni, et si quaesieris}{caput tetragoni, et si quaesieris}
\MisP{\Go{zi-de-35}{p.~35}, l.~11:}{Das dieser Zusatz}{Dass dieser Zusatz}
\MisP{\Go{zi-de-49}{p.~49}, l.~35:}{précisement}{précisément}
\MisP{\Go{zi-de-49}{p.~49}, l.~29:}{(p. I der Einleitung)}{(p. VII der Einleitung)}
\MisP{\Go{zi-de-57}{p.~57}, n.~2:}{berüchsichtigt}{berücksichtigt}
\MisP{\Go{zi-de-62}{p.~62}, l.~37:}{3° 48″ 27′}{3° 48′ 27″}
\MisP{\Go{zi-de-64}{p.~64}, l.~38:}{21° 10.}{21° 10′.}
\MisP{\Go{zi-de-66}{p.~66}, n.~1:}{Vergl. auch Kap. 38.}{Vergl. auch p. 103.}
\MisP{\Go{zi-de-68}{p.~68}, l.~3:}{(9° 37″)}{(9° 37′)}
\MisP{\Go{zi-de-80}{p.~80}, l.~2:}{am bestem}{am besten}
\MisP{\Go{zi-de-83}{p.~83}, l.~1:}{Der Mond is also}{Der Mond ist also}
\MisP{\Go{zi-de-86}{p.~86}, n.~4:}{in diesen Sinne}{in diesem Sinne}
\MisP{\Go{zi-de-89}{p.~89}, l.~5:}{Zuzatz}{Zusatz}
\MisP{\Go{zi-de-90}{p.~90}, l.~18:}{den Radius der Erdschattens}{den Radius des Erdschattens}
\MisP{\Go{zi-de-90}{p.~90}, l.~25:}{die entsprechenden Zahl}{die entsprechende Zahl}
\MisP{\Go{zi-de-91}{p.~91}, l.~1:}{wandschaft}{wandtschaft}
\MisP{\Go{zi-de-91}{p.~91}, l.~11:}{Die Regel Kh.’s … sind}{Die Regeln Kh.’s … sind}
\MisP{\Go{zi-de-92}{p.~92}, l.~22:}{Länge, zo bezeichnen}{Länge, so bezeichnen}
\MisP{\Go{zi-de-95}{p.~95}, l.~5:}{der entsprechende Werte}{der entsprechenden Werte}
\MisP{\Go{zi-de-99}{p.~99}, l.~22:}{Rectascention}{Rectascension}
\MisP{\Go{zi-de-100}{p.~100}, l.~9:}{die ganze Rectascension}{die ganze Ascensio obliqua}
\MisP{\Go{zi-de-100}{p.~100}, l.~10:}{nur die Rectascension}{nur die Ascensio obliqua}
\MisP{\Go{zi-de-104}{p.~104}, l.~29:}{enhält}{enthält}
\MisP{\Go{zi-la-120}{p.~120}, n.~6:}{Dulk’ O, dulkeda —}{Dulk’ O, dulkeda C —}
\MisP{\Go{zi-la-120}{p.~120}, l.~29:}{0}{1}
\MisP{\Go{zi-la-124}{p.~124}, l.~4:}{in mensibue}{in mensibus}
\MisP{\Go{zi-la-125}{p.~125}, l.~22:}{9}{0}
\MisP{\Go{zi-la-141}{p.~141}, l.~5:}{Catur eladed (C)}{Catar eladed (C)}
\MisP{\Go{zi-la-143}{p.~143}, l.~18:}{2}{6}
\MisP{\Go{zi-la-143}{p.~143}, l.~5:}{Catur eladed (C)}{Catar eladed (C)}
\MisP{\Go{zi-la-145}{p.~145}, l.~34:}{28}{18}
\MisP{\Go{zi-la-145}{p.~145}, n.~1:}{Maudho Jauzezarhu}{Maudho Jauzegarhu}
\MisP{\Go{zi-la-149}{p.~149}, l.~35:}{0}{1}
\MisP{\Go{zi-la-155}{p.~155}, l.~33:}{3}{4}
\MisP{\Go{zi-la-155}{p.~155}, l.~36:}{3}{4}
\MisP{\Go{zi-la-161}{p.~161}, l.~28:}{0}{1}
\MisP{\Go{zi-la-162}{p.~162}, l.~37:}{56}{50}
\MisP{\Go{zi-la-163}{p.~163}, l.~2:}{\textbf{Tadil} (C)}{\textbf{Tadil} (O)}
\MisP{\Go{zi-la-164}{p.~164}, l.~33:}{8}{9}
\MisP{\Go{zi-la-166}{p.~166}, n.~2:}{\textsuperscript{3}) proprietatum omnium] computationis}{\textsuperscript{3}) proprietatum omnium] N, computationis}
\MisP{\Go{zi-la-166}{p.~166}, n.~6:}{flscerafehu}{fiscerafehu}
\MisP{\Go{zi-la-167}{p.~167}, l.~31:}{3}{5}
\MisP{\Go{zi-la-168}{p.~168}, n.~2:}{\textsuperscript{c}) 57] C, 17 CO}{\textsuperscript{c}) 57] C, 17 O (or 57] N, 17 CO)}
\MisP{\Go{zi-la-173}{p.~173}, l.~12:}{546}{246}
\MisP{\Go{zi-la-173}{p.~173}, l.~33:}{366}{266}
\MisP{\Go{zi-la-173}{p.~173}, l.~36:}{20}{29}
\MisP{\Go{zi-la-176}{p.~176}, l.~19:}{14}{15}
\MisP{\Go{zi-la-183}{p.~183}, l.~12:}{3}{4}
\MisP{\Go{zi-la-183}{p.~183}, l.~8:}{5}{6}
\MisP{\Go{zi-la-183}{p.~183}, l.~11:}{14}{24}
\MisP{\Go{zi-la-183}{p.~183}, l.~9:}{33}{23}
\MisP{\Go{zi-la-183}{p.~183}, l.~8:}{46}{56}
\MisP{\Go{zi-la-183}{p.~183}, l.~15:}{27}{26}
\MisP{\Go{zi-la-184}{p.~184}, l.~12:}{3}{4}
\MisP{\Go{zi-la-184}{p.~184}, l.~8:}{4}{3}
\MisP{\Go{zi-la-185}{p.~185}, l.~6:}{7}{27}
\MisP{\Go{zi-la-185}{p.~185}, l.~9:}{53}{13}
\MisP{\Go{zi-la-185}{p.~185}, l.~26:}{56}{36}
\MisP{\Go{zi-la-185}{p.~185}, l.~8:}{26}{27}
\MisP{\Go{zi-la-185}{p.~185}, l.~10:}{5}{6}
\MisP{\Go{zi-la-185}{p.~185}, l.~11:}{15}{35}
\MisP{\Go{zi-la-185}{p.~185}, l.~12:}{35}{25}
\MisP{\Go{zi-la-185}{p.~185}, l.~29:}{24}{22}
\MisP{\Go{zi-la-185}{p.~185}, l.~8:}{19}{29}
\MisP{\Go{zi-la-185}{p.~185}, l.~12:}{27}{37}
\MisP{\Go{zi-la-185}{p.~185}, l.~13:}{35}{25}
\MisP{\Go{zi-la-185}{p.~185}, l.~21:}{5}{6}
\MisP{\Go{zi-la-185}{p.~185}, l.~33:}{38}{28}
\MisP{\Go{zi-la-185}{p.~185}, l.~35:}{2}{4}
\MisP{\Go{zi-la-185}{p.~185}, l.~27:}{10}{2}
\MisP{\Go{zi-la-186}{p.~186}, l.~15:}{37}{36}
\MisP{\Go{zi-la-187}{p.~187}, l.~12:}{53}{13}
\MisP{\Go{zi-la-187}{p.~187}, l.~18:}{56}{36}
\MisP{\Go{zi-la-189}{p.~189}, l.~27:}{52}{32}
\MisP{\Go{zi-la-189}{p.~189}, l.~22:}{55}{35}
\MisP{\Go{zi-la-189}{p.~189}, l.~22:}{57}{47}
\MisP{\Go{zi-la-189}{p.~189}, l.~12:}{58}{38}
\MisP{\Go{zi-la-190}{p.~190}, l.~9:}{22}{32}
\MisP{\Go{zi-la-191}{p.~191}, l.~32:}{25}{35}
\MisP{\Go{zi-la-206}{p.~206}, l.~7:}{Horoseopus}{Horoscopus}
\MisP{\Go{zi-la-206}{p.~206}, l.~16:}{41° 11′}{49° 11′}
\MisP{\Go{zi-la-206}{p.~206}, l.~16:}{98° 32′}{98° 22′}
\MisP{\Go{zi-la-209}{p.~209}, l.~24:}{81° 45′}{81° 55′}
\MisP{\Go{zi-la-210}{p.~210}, l.~30:}{25}{29}
\MisP{\Go{zi-la-212}{p.~212}, l.~13:}{180}{183}
\MisP{\Go{zi-la-217}{p.~217}, l.~6:}{Horoscepus}{Horoscopus}
\MisP{\Go{zi-la-223}{p.~223}, l.~21:}{13}{53}
\MisP{\Go{zi-la-224}{p.~224}, l.~3:}{107° 18′}{106° 18′}
\MisP{\Go{zi-la-224}{p.~224}, l.~14:}{\textbf{Dccem}\textsuperscript{2})}{\textbf{Decem}\textsuperscript{2})}
\MisP{\Go{zi-la-225}{p.~225}, l.~13:}{48}{28}
\MisP{\Go{zi-la-230}{p.~230}, l.~14:}{293}{243}
\MisP{\Go{zi-la-231}{p.~231}, l.~29:}{Mars 9°}{Mars 5°}
\MisP{\Go{zi-la-231}{p.~231}, l.~29:}{Jupiter3°\textsuperscript{b})}{Jupiter7°\textsuperscript{b})}
\MisP{\Go{zi-de-233}{p.~233}, l.~24:}{warhscheinlich}{wahrscheinlich}
\MisP{\Go{zi-de-236}{p.~236}, l.~17:}{\Name{Kb.’s}}{\Name{Kh.’s}}
\MisP{\Go{zi-de-237}{p.~237}, l.~11:}{stat p. I.}{statt p. I.}
\MisP{\Go{zi-de-242}{p.~242}, l.~11:}{inbesondere}{insbesondere}
\MisP{\Go{zi-de-244}{p.~244}, l.~85:}{\emph{maudūʿ}}{\emph{mauḍūʿ}}
\MisP{\Go{zi-de-246}{p.~246}, l.~70:}{161}{103}
\MisP{\Go{zi-de-247}{p.~247}, l.~37:}{Ardībihist-māh.}{Ardībihisht-māh.}
\MisP{\Go{zi-de-249}{p.~249}, l.~8:}{s. Manṣur b. ʿAlī}{s. Manṣūr b. ʿAlī}
\MisP{\Go{zi-de-249}{p.~249}, l.~33:}{5, 34, 35, 38, T. 1.}{3, 34, 35, 38, T. 1.}
\MisP{\Go{zi-de-249}{p.~249}, l.~46:}{desselbcn}{desselben}
\MisP{\Go{zi-de-250}{p.~250}, l.~51:}{S. 27—56}{T. 27—56}
\MisP{\Go{zi-de-250}{p.~250}, l.~58:}{Bukhtanaṣsar}{Bukhtanaṣṣar}
\MisP{\Go{zi-de-250}{p.~250}, l.~92:}{Deferens 16, 17,}{Deferens 47, 48,}
\MisP{\Go{zi-de-252}{p.~252}, l.~45:}{Muh.}{Muḥ.}
\MisP{\Go{zi-de-254}{p.~254}, l.~78:}{Shâh}{Shāh}

\end{multicols}
\clearpage
\Drop{glossary}{0}{Glossary: Arabic, Latin, German, English}
\Banner{APPENDIX\quad /\quad 3}{Glossary: Arabic, Latin, German, English}
\noindent The technical words of the texts in this book. The Latin words are those of the arithmetic, of Gerard and of Adelard, who often writes the Arabic word in Latin letters; the German ones are Ruska's and Suter's; the English ones are those of our translations and of Rosen. The last column names a \Go{works}{work} that uses the English term or explains it. Suter's own glossary of the Arabic words in the Latin tables is on p.~\Go{zi-en-241}{\PageFor{zi-en-241}}.\par\medskip
\noindent{\sffamily\footnotesize\bfseries\color{Ink}\hbox to\linewidth{\hbox to 31mm{Arabic\hfil}\hbox to 33mm{Latin\hfil}\hbox to 31mm{German\hfil}\hbox to 33mm{English\hfil}Reference\hfil}}\par
{\small\par\addvspace{8pt}\needspace{5\baselineskip}\noindent{\bfseries\color{Ink}Numbers and reckoning}\par\nobreak\vskip 3pt\Rule\nobreak\vskip 1pt
\GFiveN{\AR{صفر}}{ṣifr}{\emph{circulus; cifra}}{Null}{circle; zero}{\Go{w-Smith}{Smith}, p.~72; \Go{w-SmithKarpinski}{Smith and Karpinski}, p.~60}{the sign for an empty place}
\GFiveN{\AR{مراتب}}{marātib}{\emph{differentia; mansio}}{Rangstufen}{place; position; ranks}{\Go{w-Smith}{Smith}, p.~69 (place value)}{the place of a figure in a number}
\GFiveN{\AR{عقد}}{ʿaqd}{\emph{articulus}}{Glied; Gliedzahl}{article; limb number}{\Go{w-Karpinski}{Karpinski}, p.~160}{a number of tens, hundreds or thousands}
\GFive{\AR{احاد}}{āḥād}{\emph{unitates; digitus}}{Einheiten}{units}{\Go{w-Smith}{Smith}, pp.~12–14 (digits, articles)}
\GFive{\AR{جمع}}{jamʿ}{\emph{addere; aggregare; colligere}}{Addition; Vereinigung}{addition}{\Go{w-Smith}{Smith}, pp.~88–89}
\GFiveN{\AR{تفريق}, \AR{نقصان}}{tafrīq, nuqṣān}{\emph{minuere; diminutio}}{Subtraktion; Trennung}{subtraction}{\Go{w-Smith}{Smith}, pp.~96–97}{the Arabic word first means scattering, the opposite of collecting}
\GFive{}{}{\emph{duplare}}{Verdoppelung}{doubling}{\Go{w-Smith}{Smith}, pp.~33–35 (duplation)}
\GFive{}{}{\emph{mediare}}{Halbierung}{halving}{\Go{w-Smith}{Smith}, pp.~33–35 (mediation)}
\GFive{\AR{ضرب}}{ḍarb}{\emph{multiplicare in}}{Multiplikation}{multiplication; multiply by}{\Go{w-Smith}{Smith}, p.~102}
\GFive{\AR{قسمة}}{qisma}{\emph{dividere}}{Division}{division; divide by}{\Go{w-Smith}{Smith}, p.~129}
\GFive{\AR{كسر}}{kasr}{\emph{fractio; pars}}{Bruch}{fraction; part}{\Go{w-Smith}{Smith}, pp.~217–221}
\GFiveN{}{}{\emph{genus}}{–}{kind}{\Go{w-Smith}{Smith}, p.~220 (denominator)}{fractions \emph{of one kind} have the same denominator}
\GFiveN{\AR{اصم}}{aṣamm}{\emph{surda}}{stumm}{mute; surd}{\Go{w-Smith}{Smith}, p.~252; \Go{w-Karpinski}{Karpinski}, p.~164}{a root, or a fraction, that has no name of its own}
\GFiveN{\AR{دقيقة}, \AR{ثانية}, \AR{ثالثة}}{daqīqa, thāniya, thālitha}{\emph{minutum, secundum, tercium; dakaicae, eltheniae}}{Minuten, Sekunden, Tertien}{minutes, seconds, thirds}{\Go{w-Smith}{Smith}, pp.~228–232}{sixtieths, sixtieths of sixtieths, and so on}
\par\addvspace{8pt}\needspace{5\baselineskip}\noindent{\bfseries\color{Ink}The Algebra}\par\nobreak\vskip 3pt\Rule\nobreak\vskip 1pt
\GFiveN{\AR{الجبر}}{al-jabr}{\emph{algebra; restaurare}}{Ergänzung; Wiederherstellung}{completion; restoration}{\Go{w-Karpinski}{Karpinski}, p.~67 (restoration, making whole); \Go{w-Smith}{Smith}, p.~388}{a term taken away on one side is added on both. Rosen has \emph{completion}}
\GFiveN{\AR{المقابلة}}{al-muqābala}{\emph{almuchabala; opponere}}{Ausgleichung; Gegenüberstellung}{balancing; opposition; reduction}{\Go{w-Karpinski}{Karpinski}, p.~67 (opposition, balancing); \Go{w-Smith}{Smith}, p.~388}{equal terms on the two sides are cast off against each other. Rosen has \emph{reduction}}
\GFiveN{\AR{جذر}}{jidhr}{\emph{radix}}{Wurzel}{root}{\Go{w-Karpinski}{Karpinski}, p.~163}{the unknown, as the root of the square}
\GFiveN{\AR{مال}}{māl}{\emph{census}}{Vermögen}{square; fortune; amount}{\Go{w-Karpinski}{Karpinski}, p.~160}{the second power of the root, and also the sum that a question is about}
\GFiveN{\AR{شىء}}{shayʾ}{\emph{res}}{Etwas; Ding}{thing; something}{\Go{w-Karpinski}{Karpinski}, p.~163}{the unknown}
\GFiveN{\AR{عدد مفرد}}{ʿadad mufrad}{\emph{numerus simplex}}{alleinstehende Zahl; absolute Zahl}{simple number; number standing alone}{\Go{w-Karpinski}{Karpinski}, p.~162}{a number without relation to a root or a square}
\GFiveN{\AR{درهم}}{dirham}{\emph{dragma}}{Dirhem}{dirhem; dragma}{\Go{w-Karpinski}{Karpinski}, pp.~48, 161}{the unit of money, and of a simple number}
\GFiveN{\AR{اكمال}}{ikmāl}{\emph{reintegrare}}{Vervollständigung}{make whole again}{\Go{w-Karpinski}{Karpinski}, p.~162}{to multiply until a fraction of a square becomes one square}
\GFiveN{\AR{رد}}{radd}{\emph{reducere}}{Zurückführung; Reduktion}{reduce; reduction}{\Go{w-Karpinski}{Karpinski}, p.~163}{to divide by the number of the squares}
\GFiveN{\AR{زائد}}{zāʾid}{\emph{additus}}{additiv}{added; additive}{\Go{w-Karpinski}{Karpinski}, p.~159}{of a term with the sign plus}
\GFiveN{\AR{ناقص}}{nāqiṣ}{\emph{diminutus}}{subtraktiv}{subtracted; subtractive}{\Go{w-Karpinski}{Karpinski}, p.~160}{of a term with the sign minus}
\par\addvspace{8pt}\needspace{5\baselineskip}\noindent{\bfseries\color{Ink}Dealings and legacies}\par\nobreak\vskip 3pt\Rule\nobreak\vskip 1pt
\GFiveN{\AR{معاملات}}{muʿāmalāt}{\emph{conventiones negotiationis}}{Geschäfte}{dealings; agreements of merchants; mercantile transactions}{\Go{w-Karpinski}{Karpinski}, pp.~121, 160; \Go{w-Smith}{Smith}, p.~478 (rule of three)}{the rule of three}
\GFiveN{\AR{مسعر}}{musaʿʿar}{\emph{appretiatum}}{Geschätztes}{valued thing; thing priced}{\Go{w-Karpinski}{Karpinski}, p.~159}{the quantity of goods that goes with a price}
\GFive{\AR{سعر}}{siʿr}{\emph{pretium}}{Schätzung}{valuation; price}{\Go{w-Karpinski}{Karpinski}, p.~163}
\GFive{\AR{مثمن}}{muthamman}{–}{Gewertetes}{what is worth it}{our word, after Ruska}
\GFive{\AR{ثمن}}{thaman}{–}{Wert}{worth}{our word, after Ruska}
\GFive{\AR{وصايا}}{waṣāyā}{–}{Testamente; Vermächtnis}{legacies; testaments}{\Go{w-Karpinski}{Karpinski}, p.~46}
\GFiveN{\AR{علم الفرائض}}{ʿilm al-farāʾiḍ}{–}{Erbteilungs­wissenschaft}{division of inheritances}{\Go{w-Smith}{Smith}, pp.~212, 544}{the lawful shares of the heirs}
\GFive{\AR{نصيب}}{naṣīb}{–}{Anteil}{share}{\Go{ro-en-86}{Rosen, p.~86}}
\GFive{\AR{عتق}}{ʿitq}{–}{Freilassung}{emancipation; setting free}{\Go{ro-en-140}{Rosen, p.~140}}
\GFiveN{\AR{عقر}}{ʿuqr}{–}{Entschädigung}{dowry; compensation}{\Go{ro-en-133}{Rosen, p.~133}}{what is due to a slave woman, or to her owner. Rosen has \emph{dowry}}
\GFiveN{\AR{دور}}{dawr}{–}{Schicksalswechsel}{return; turn of fate}{\Go{ro-en-133}{Rosen, p.~133}}{a part of the legacy that comes back to the estate}
\par\addvspace{8pt}\needspace{5\baselineskip}\noindent{\bfseries\color{Ink}Measurement}\par\nobreak\vskip 3pt\Rule\nobreak\vskip 1pt
\GFive{\AR{مساحة}}{misāḥa}{–}{Messung}{mensuration; measurement}{\Go{ro-en-70}{Rosen, p.~70}; \Go{w-Karpinski}{Karpinski}, p. 46}
\GFive{\AR{تكسير}}{taksīr}{–}{Fläche}{area}{\Go{ro-en-70}{Rosen, p.~70}}
\GFive{\AR{سطح}}{saṭḥ}{\emph{superficies}}{Fläche}{surface}{\Go{w-Karpinski}{Karpinski}, p.~164}
\GFive{\AR{ضلع}}{ḍilʿ}{\emph{latus}}{Seite}{side}{\Go{w-Karpinski}{Karpinski}, p.~162}
\GFive{\AR{قوس}}{qaws}{\emph{arcus}}{Bogen}{arc; bow}{\Go{w-Dalen}{van Dalen}, p.~563}
\GFive{\AR{وتر}}{watar}{\emph{corda}}{Sehne}{chord}{\Go{w-Smith}{Smith}, pp.~614–619}
\GFiveN{\AR{سهم}}{sahm}{–}{Pfeil}{arrow}{\Go{w-Smith}{Smith}, p.~619; \Go{w-Dalen}{van Dalen}, p.~558}{the height of a segment of a circle; in astronomy the versed sine}
\GFive{\AR{قطر}}{quṭr}{\emph{diametrum}}{Durchmesser}{diameter}{\Go{w-Dalen}{van Dalen}, p.~562}
\par\addvspace{8pt}\needspace{5\baselineskip}\noindent{\bfseries\color{Ink}The calendar and the astronomical tables}\par\nobreak\vskip 3pt\Rule\nobreak\vskip 1pt
\GFive{\AR{زيج}}{zīj}{\emph{ezich}}{astronomische Tafeln}{zīj; astronomical tables}{\Go{w-Dalen}{van Dalen}, p.~557}
\GFive{\AR{تاريخ}}{taʾrīkh}{\emph{era}}{Aera}{era}{\Go{w-Dalen}{van Dalen}, p.~553}
\GFiveN{\AR{سنون مجموعة}}{sinūn majmūʿa}{\emph{anni collecti}}{anni collecti}{collected years}{\Go{w-Dalen}{van Dalen}, p.~558}{years in groups of thirty}
\GFive{\AR{سنون مبسوطة}}{sinūn mabsūṭa}{\emph{anni plani; anni residui}}{anni plani}{single years}{\Go{w-Dalen}{van Dalen}, p.~558 (extended years)}
\GFive{\AR{سنة كبيسة}}{sana kabīsa}{\emph{annus bissextilis; elkebice}}{Schaltjahr}{leap year}{\Go{w-Sachau}{Sachau}, p.~15}
\GFiveN{\AR{علامة}}{ʿalāma}{\emph{notula; nota}}{Nota; Wochentag}{nota; weekday}{\Go{w-Dalen}{van Dalen}, p.~561}{the number of the weekday, Sunday being 1}
\GFive{\AR{وسط}}{wasaṭ}{\emph{elwacat; medialitas; medius cursus}}{mittlere Bewegung; mittlere Länge}{mean motion; mean longitude}{\Go{w-Dalen}{van Dalen}, p.~565}
\GFive{\AR{اوج}}{awj}{\emph{aug; sublimatio}}{Apogeum}{apogee}{\Go{w-Dalen}{van Dalen}, p.~553}
\GFive{\AR{حضيض}}{ḥaḍīḍ}{\emph{submissio}}{Perigeum}{perigee}{\Go{w-Sachau}{Sachau}, p.~249}
\GFive{\AR{خاصة}}{khāṣṣa}{\emph{elheza; argumentum}}{Anomalie; Argument}{anomaly; argument}{\Go{w-Dalen}{van Dalen}, p.~556}
\GFive{\AR{مركز}}{markaz}{\emph{centrum}}{Centrum}{centre; centrum}{\Go{w-Dalen}{van Dalen}, p.~557}
\GFive{\AR{تعديل}}{taʿdīl}{\emph{examinatio; aequatio; tadil}}{Gleichung}{equation}{\Go{w-Dalen}{van Dalen}, p.~561}
\GFive{\AR{تعديل الايام}}{taʿdīl al-ayyām}{\emph{aequatio dierum}}{Zeitgleichung; Tagesgleichung}{equation of time; equation of days}{\Go{w-Dalen}{van Dalen}, p.~561}
\GFive{\AR{ميل}}{mayl}{\emph{elmeil; obliquatio}}{Deklination}{declination}{\Go{w-Dalen}{van Dalen}, p.~563}
\GFive{\AR{عرض}}{ʿarḍ}{\emph{latitudo}}{Breite}{latitude}{\Go{w-Dalen}{van Dalen}, p.~561}
\GFiveN{\AR{جوزهر}}{jawzahar}{\emph{draco; eliauzehar}}{Drachenkopf; Knoten}{the Dragon; node}{\Go{w-Sachau}{Sachau}, p.~91 (Caput Draconis)}{the point where the orbit crosses the ecliptic}
\GFive{\AR{مقام}}{maqām}{\emph{elmukaam; statio}}{Station}{station}{\Go{w-Dalen}{van Dalen}, p.~563}
\GFive{\AR{رجوع}}{rujūʿ}{\emph{retrogradatio}}{Rückläufigkeit}{retrogradation}{\Go{w-Dalen}{van Dalen}, p.~557}
\GFive{\AR{جيب}}{jayb}{\emph{elgeib}}{Sinus}{sine}{\Go{w-Dalen}{van Dalen}, p.~555}
\GFiveN{\AR{ظل مستو}}{ẓill mustawī}{\emph{umbra elmustewia}}{Cotangente}{shadow \emph{elmustewia}; cotangent}{\Go{w-Dalen}{van Dalen}, p.~560}{the shadow that an upright rod throws on the ground}
\GFiveN{\AR{ظل معكوس}}{ẓill maʿkūs}{\emph{umbra elmankuz}}{Tangente}{shadow \emph{elmankuz}; tangent}{\Go{w-Dalen}{van Dalen}, p.~560}{the shadow of a level rod on a wall}
\GFive{\AR{ارتفاع}}{irtifāʿ}{\emph{artifa; altitudo}}{Höhe}{\emph{artifa}; altitude}{\Go{w-Dalen}{van Dalen}, p.~557}
\GFive{\AR{مطالع}}{maṭāliʿ}{\emph{horoscopi}}{Aufgänge; Rectascension}{ascensions}{\Go{w-Dalen}{van Dalen}, p.~560}
\GFive{\AR{الفلك المستقيم}}{al-falak al-mustaqīm}{\emph{elfelek elmustakim}}{gerade Sphäre}{right sphere}{Suter's glossary}
\GFive{\AR{بهت}}{buht}{\emph{elbuht}}{elbuht}{\emph{elbuht}; true daily motion}{\Go{w-Dalen}{van Dalen}, p.~554 (velocity)}
\GFive{\AR{اجتماع}}{ijtimāʿ}{\emph{elistima; coniunctio}}{Konjunktion}{conjunction}{\Go{w-Dalen}{van Dalen}, p.~555}
\GFive{\AR{استقبال}}{istiqbāl}{\emph{elistikbel; oppositio}}{Opposition}{opposition}{\Go{w-Dalen}{van Dalen}, p.~562}
\GFive{\AR{كسوف}}{kusūf}{\emph{defectus; eclipsis}}{Verfinsterung}{eclipse}{\Go{w-Dalen}{van Dalen}, p.~563}
\GFive{\AR{اختلاف المنظر}}{ikhtilāf al-manẓar}{\emph{diversitas aspectuum}}{Parallaxe}{difference of the sight; parallax}{\Go{w-Dalen}{van Dalen}, p.~556}
\GFiveN{\AR{بيوت}}{buyūt}{\emph{domus; elbuiut}}{Häuser}{houses}{\Go{w-Dalen}{van Dalen}, p.~554}{the twelve astrological houses}
\GFive{\AR{مطرح الشعاع}}{maṭraḥ al-shuʿāʿ}{\emph{radiatio}}{Strahlenwerfung}{radiation; projection of the rays}{Suter's glossary}
}
\AtKey{works}\Subhead{Works cited in the glossary}
\begingroup\small
\Work{Dalen}{\textbf{van Dalen}: Benno van Dalen, \emph{Ptolemaic Tradition and Islamic Innovation: The Astronomical Tables of Kūshyār ibn Labbān}, Turnhout: Brepols, 2021. Cited from its glossary of Arabic terms, pp.~553–565.}
\Work{Karpinski}{\textbf{Karpinski}: Louis Charles Karpinski, \emph{Robert of Chester's Latin Translation of the Algebra of al-Khowarizmi}, New York: Macmillan, 1915. Pages 159–164 are its Latin glossary.}
\Work{Sachau}{\textbf{Sachau}: al-Bīrūnī, \emph{The Chronology of Ancient Nations}, translated by C. Edward Sachau, London, 1879.}
\Work{Smith}{\textbf{Smith}: David Eugene Smith, \emph{History of Mathematics}, vol.~II: \emph{Special Topics of Elementary Mathematics}, Boston: Ginn, 1925.}
\Work{SmithKarpinski}{\textbf{Smith and Karpinski}: David Eugene Smith and Louis Charles Karpinski, \emph{The Hindu-Arabic Numerals}, Boston: Ginn, 1911.}
\endgroup
\clearpage
\Drop{notation}{0}{Numbers and signs}
\Banner{APPENDIX\quad /\quad 4}{Numbers and signs}
\noindent al-Khwārizmī writes numbers and reckonings in words, in the \emph{Algebra} as in the arithmetic. Signs come from the copyists of the Latin and from the editors.\par
\Subhead{In the arithmetic}\Rule\vskip 3pt
\SRow{\LA{.\textsc{ix}. \quad .\textsc{x}. \quad .\textsc{ccc}.}}{Roman numerals, small capitals between points: nine, ten, three hundred. The points are sometimes missing on one side or both.}
\SRow{\LA{.\textsc{c}.\textsc{xliiii}. \quad .\textsc{x}.\textsc{viii}. \quad .\textsc{xl}.\ quoque .\textsc{vi}.}}{One number written in parts: 144, 18, and “forty, also six”, that is 46 (in the manuscript 45).}
\SRow{\LA{.\Br{\textsc{i}}. \quad .\Br{\textsc{x}}. \quad .\Br{\textsc{ix}}.}}{A bar above a numeral multiplies it by a thousand: 1000, 10000, 9000.}
\SRow{\LA{.\textsc{iiii}.\textsuperscript{or} \quad \textsc{ii}.\textsuperscript{obus} \quad .\textsc{lx}.\textsuperscript{ta}}}{Raised letters give the ending of the Latin word: \emph{quatuor}, four; \emph{duobus}, two; \emph{sexaginta}, sixty.}
\SRow{.100. \quad .1000 \quad 2000}{Indian figures, in the print in old-style type. The English has digits only where the print has Indian figures; all other numbers are in words.}
\SRow{\Gap}{Four points: the manuscript leaves a gap where figures should stand, as Boncompagni's note says at each place.}
\SRow{\textcolor{Ochre}{\textbar}\quad\textcolor{Ochre}{102r}}{The beginning of a leaf of the manuscript, named in the left margin: 102r is leaf 102, front, 102v its back.}
\SRow{(1)}{Boncompagni's own notes, one to a page of the print, with the page of the print in brackets.}
\SRow{(\emph{sic}) \quad [\LA{milium}]}{Boncompagni's marks: a reading that he gives as the manuscript's, and a word that he put in brackets.}
\Subhead{In the \emph{Algebra}}\Rule\vskip 3pt
\SRow{\emph{root, thing, square, dirhem}}{al-Khwārizmī's words for \(x\), \(x^2\) and the unit. “A square and ten roots are equal to thirty-nine dirhems” is \(x^2+10x=39\).}
\SRow{\(\surd\,[\ ]\)\quad \(x\), \(y\), \(v\)}{In Rosen's notes: the square root of what stands in the brackets; in the inheritance problems \(v\) is mostly the share of a heir and \(x\), \(y\) the legacies.}
\SRow{\AR{ا ب ج}\quad \emph{a.\ b.\ c.}}{The letters at the corners of the figures.}
\SRow{\((95)\) in the left margin}{In Rosen's English: the page of his Arabic text, as he prints it. It leads there.}
\SRow{*\quad\AR{*}}{Rosen divides the Arabic sentences with stars; the manuscript has no punctuation of this kind.}
\SRow{⟨\ ⟩}{In Gerard's Latin and its English: words supplied. In Ruska's treatise: an English rendering of a Greek, Latin or French quotation.}
\SRow{\emph{ǵ ḫ ḳ š ṯ ḏ ġ j w}}{Ruska's letters for Arabic, where English books write \emph{j, kh, q, sh, th, dh, gh, y, w}.}
\SRow{\(x\), \(k\), \(t\), \(\Delta\)}{In Ruska's inheritance problem: the legacy, the capital, the share of a son, the dirhem.}
\SRow{\(d\), \(s\), \(p\), \(b\), \(F\)}{In his chapter on measurement: diameter, chord, arrow, arc and area of a segment.}
\Subhead{In the astronomical tables}\Rule\vskip 3pt
\SRow{3\textsuperscript{s} 12° 35′ 52″}{Signs of the zodiac (thirty degrees each), degrees, minutes, seconds. Each of the last is a sixtieth of the one before. In the tables the kinds stand at the head of the columns.}
\SRow{29\textsuperscript{d} 7\textsuperscript{h} 48\textsuperscript{m}}{Days, hours, minutes of an hour.}
\SRow{C\quad O\quad M\quad N}{The manuscripts: Chartres 214, twelfth century; Oxford, Bodleian Library, Auct.\ F.~1.~9, twelfth century; Paris, Bibliothèque Mazarine 3642, thirteenth century; Madrid, Biblioteca Nacional 10016. Their readings stand below each chapter and each table, with the numbers of Suter's edition. The numbers in the margin of the Latin are their leaves.}
\SRow{\emph{om.}\quad ]}{\emph{omittit}, leaves out. The word before the bracket is that of the text, what follows is the other reading.}
\SRow{Kh.\quad Batt.\quad Ptol.}{In Suter's writings: al-Khwārizmī, al-Battānī, Ptolemy.}
\SRow{\textsuperscript{p}\quad crd.\quad sin, tg}{Sixtieths of the radius; the chord; sine and tangent, in Suter's formulas mostly for a radius of 60 parts.}
\SRow{T.~59\quad 59\textsuperscript{a}}{Suter numbers the tables from 1 to 116, with some letters between.}
\SRow{♈ ♉ ♊ ♋ ♌ ♍ ♎ ♏ ♐ ♑ ♒ ♓}{The signs of the zodiac from Aries to Pisces.}
\SRow{[52]}{Before a note at the foot of the page: the page of Suter's edition to which it belongs.}
\clearpage
\Drop{edition}{0}{Text, sources and credits}
\Banner{APPENDIX\quad /\quad 5}{Text, sources and credits}
\Subhead{The texts}
\noindent \textbf{The arithmetic.} \emph{Trattati d'aritmetica pubblicati da Baldassarre Boncompagni}, I: \emph{Algoritmi de numero Indorum}, Rome: Tipografia delle scienze fisiche e matematiche, 1857, from the copy in the Bayerische Staatsbibliothek in Munich (\href{https://www.digitale-sammlungen.de/en/details/bsb10525392}{bsb10525392}). It was compared with the manuscript in the \href{https://cudl.lib.cam.ac.uk/view/MS-II-00006-00005/215}{Cambridge University Digital Library}.\par
\noindent \textbf{The \emph{Algebra} in Rosen's edition.} \emph{The Algebra of Mohammed ben Musa}, edited and translated by Frederic Rosen, London: printed for the Oriental Translation Fund, 1831. Page images of the copy in the University of Toronto (\href{https://archive.org/details/algebraofmohamme00khuwuoft}{archive.org}).\par
\noindent \textbf{Gerard of Cremona's Latin.} Guillaume Libri, \emph{Histoire des sciences mathématiques en Italie}, vol.~I, Paris: Jules Renouard, 1838, note~XII, pp.~253–297, from manuscripts of the royal library in Paris: Supplément latin no.~49, f.~110; MSS.\ latins no.~7377\,A; and a volume of the Résidu Saint-Germain (paq.~11, no.~7).\par
\noindent \textbf{Ruska's treatise.} Julius Ruska, \emph{Zur ältesten arabischen Algebra und Rechenkunst}, Sitzungsberichte der Heidelberger Akademie der Wissenschaften, Philosophisch-historische Klasse, 1917, 2.~Abhandlung, Heidelberg: Winter (\href{https://archive.org/details/ruska1917algebra}{archive.org}).\par
\noindent \textbf{The astronomical tables.} \emph{Die astronomischen Tafeln des Muḥammed ibn Mūsā al-Khwārizmī in der Bearbeitung des Maslama ibn Aḥmed al-Madjrīṭī und der latein.\ Uebersetzung des Athelhard von Bath}, auf Grund der Vorarbeiten von A.~Bjørnbo und R.~Besthorn herausgegeben und kommentiert von H.~Suter, D.~Kgl.\ Danske Vidensk.\ Selsk.\ Skrifter, 7.~Række, historisk og filosofisk Afd.~III.~1, Copenhagen, 1914.\par
\Subhead{How this edition was made}
\noindent \textbf{The arithmetic.} Anthropic Claude Opus 5.5 (effort max) transcribed the print line by line and translated Boncompagni's Italian. Claude Opus 5.6 (effort max) compared the whole print, word by word, with the pictures of the manuscript, translated the Latin, and wrote the notes.\par
\noindent \textbf{Rosen's \emph{Algebra}.} \RosenMade\par
\noindent \textbf{Gerard's \emph{Algebra}.} Claude Opus 5.6 (effort max) put the Latin together from six machine readings of digitised copies and looked at the page image wherever they disagreed, read the text whole once, translated it paragraph by paragraph, and computed the reckoning of every problem again.\par
\noindent \textbf{Ruska's treatise.} Claude Opus 5.6 (effort max) typed the German from the page images, compared it word by word, by script, with a machine reading, read the Arabic a second time enlarged, and translated the whole. German and English were compared by script in their numbers, notes and emphasised words.\par
\noindent \textbf{The tables.} Claude Opus 5.5 (effort max) transcribed Suter's volume line by line and translated his German writings. Many of the tables were checked by computing them again. Claude Opus 5.6 (effort max) translated the Latin rules and read them a second time whole against the Latin, read the English of Suter's writings whole against the German, and compared the numbers by script.\par
\noindent Claude Opus 5.6 (effort max) also compiled the glossary and set the book in pdf\LaTeX. The transcriptions line by line, the lists of all corrections and further works under al-Khwārizmī's name are on \href{https://github.com/KokunoYumeto/al-khwarizmi-public}{GitHub}, and corrections are welcome there.\par
\Subhead{What is not here}
\noindent al-Khwārizmī's geography, his treatise on the Jewish calendar, the short texts on practical astronomy and the \emph{Algebra} in the edition of Cairo 1939 are on GitHub. The Latin \emph{Algebra} of Robert of Chester (1145) is not included; L.\,C.~Karpinski edited it in 1915 with an English translation.\par
\Subhead{Newer editions and studies}
\begingroup\small\LiteratureList\endgroup
\Subhead{Rights}
\noindent The works of al-Khwārizmī, Gerard of Cremona and Adelard of Bath and the editions and studies of Rosen, Libri, Boncompagni, Suter and Ruska are in the public domain in the European Union and in the United States. The project dedicates its rights in the transcriptions, translations, notes, drawings, glossary and typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The works cited keep their own terms. If you hold rights in something printed here and object to its publication, please open an issue on GitHub, and it will be taken down.\par
\noindent The shapes of the Arabic letters come from the typeface Amiri (The Amiri Project Authors), those of the Sanskrit from Shobhika (Indian Institute of Technology Bombay), those of the Hebrew from Noto Serif Hebrew (The Noto Project Authors). This font data, the source files \texttt{*-glyphs.tex}, remains under the SIL Open Font License~1.1 and is not covered by the CC0 dedication.\par

\end{document}